\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Erich Hecke, Papers on Zeta Functions and Modular Forms, 1917–1928. Original text with an AI translation into English},
pdfsubject={Twelve papers by Erich Hecke: the zeta function of an arbitrary algebraic number field and its functional equation, L-functions, Kronecker's limit formula for real quadratic fields, Größencharaktere, Gauss sums and quadratic reciprocity, theta series of indefinite quadratic forms, elliptic modular functions, class number relations, periods of integrals, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Erich Hecke},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Hecke-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Hecke}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Hecke}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Zetafunktion beliebiger Zahlkörper}
\UnitName{or}{2}{2\enspace Neue Anwendung der Zetafunktionen}
\UnitName{or}{3}{3\enspace L-Funktionen und Primzahlsatz}
\UnitName{or}{4}{4\enspace Kroneckersche Grenzformel}
\UnitName{or}{5}{5\enspace Neue Art von Zetafunktionen I}
\UnitName{or}{6}{6\enspace Reziprozitätsgesetz und Gauss’sche Summen}
\UnitName{or}{7}{7\enspace Neue Art von Zetafunktionen II}
\UnitName{or}{8}{8\enspace Modulfunktionen und indefinite Formen}
\UnitName{or}{9}{9\enspace Theorie der Modulfunktionen}
\UnitName{or}{10}{10\enspace Klassenzahlrelationen}
\UnitName{or}{11}{11\enspace Verhalten bei Modulsubstitutionen}
\UnitName{or}{12}{12\enspace Perioden gewisser Integrale}
\UnitName{en}{1}{1\enspace Zeta function of any number field}
\UnitName{en}{2}{2\enspace A new application of zeta functions}
\UnitName{en}{3}{3\enspace L-functions and Dirichlet’s Theorem on Primes}
\UnitName{en}{4}{4\enspace Kronecker’s limit formula}
\UnitName{en}{5}{5\enspace A new kind of zeta function I}
\UnitName{en}{6}{6\enspace Reciprocity and Gauss sums}
\UnitName{en}{7}{7\enspace A new kind of zeta function II}
\UnitName{en}{8}{8\enspace Modular functions, indefinite forms}
\UnitName{en}{9}{9\enspace On the Theory of Elliptic Modular Functions}
\UnitName{en}{10}{10\enspace Class number relations}
\UnitName{en}{11}{11\enspace Behavior under modular substitutions}
\UnitName{en}{12}{12\enspace Periods of certain integrals}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Erich Hecke}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1917 to 1928}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Erich Hecke}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers on Zeta Functions and Modular Forms\par}
\vskip 3.5mm
\noindent{\large\color{Ink}twelve papers\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large Dedekind's zeta function of a number field was known only in half of the plane, until Hecke divided a theta series by the units of the field: thirteen pages, printed in 1917. From them he goes on to \(L\)-functions, to a new kind of character that knows not only residue classes but also directions, to prime numbers in every angle, and to the law of quadratic reciprocity. In the later papers the same number fields bring forth modular forms, and even the periods of integrals.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{German}
\ReadingChoice{en-1}{English translation}{AI translation of all twelve papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{The zeta function of any number field (1917)}\par\smallskip
\Go{en-5}{Gr\"o{\ss}encharaktere, first communication (1918)}\par\smallskip
\Go{en-7}{Second communication (1920)}\par\smallskip
\Go{en-9}{On the Theory of Elliptic Modular Functions (1926)}\par\smallskip
\Go{en-12}{Periods of certain integrals (1928)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Über die Zetafunktion beliebiger algebraischer Zahlkörper}{On the Zeta Function of Arbitrary Algebraic Number Fields}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~77--89}
\URow{2}{2}{Über eine neue Anwendung der Zetafunktionen auf die Arithmetik der Zahlkörper}{On a New Application of Zeta Functions to the Arithmetic of Number Fields}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~90--95}
\URow{3}{3}{Über die \(L\)-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper}{On the \(L\)-Functions and Dirichlet's Theorem on Primes for an Arbitrary Number Field}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~299--318}
\URow{4}{4}{Über die Kroneckersche Grenzformel für reelle quadratische Körper und die Klassenzahl relativ-Abelscher Körper}{On Kronecker's Limit Formula for Real Quadratic Fields and the Class Number of Relatively Abelian Fields}{\emph{Verh.\ Naturf.\ Ges.\ Basel} 28 (2) (1917), pp.~363--372}
\URow{5}{5}{Eine neue Art von Zetafunktionen und ihre Beziehungen zur Verteilung der Primzahlen}{A New Kind of Zeta Function and Its Relations to the Distribution of the Prime Numbers}{\emph{Math.\ Z.} 1 (1918), pp.~357--376}
\URow{6}{6}{Reziprozitätsgesetz und Gauss'sche Summen in quadratischen Zahlkörpern}{The Law of Reciprocity and Gauss Sums in Quadratic Number Fields}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1919), pp.~265--278}
\URow{7}{7}{Eine neue Art von Zetafunktionen und ihre Beziehungen zur Verteilung der Primzahlen}{A New Kind of Zeta Function and Its Relations to the Distribution of the Prime Numbers}{\emph{Math.\ Z.} 6 (1920), pp.~11--51}
\URow{8}{8}{Über einen neuen Zusammenhang zwischen elliptischen Modulfunktionen und indefiniten quadratischen Formen}{On a New Connection between Elliptic Modular Functions and Indefinite Quadratic Forms}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1925), pp.~35--44}
\URow{9}{9}{Zur Theorie der elliptischen Modulfunktionen}{On the Theory of Elliptic Modular Functions}{\emph{Math.\ Ann.} 97 (1926), pp.~210--242}
\URow{10}{10}{Neue Herleitung der Klassenzahlrelationen von Hurwitz und Kronecker}{A New Derivation of the Class Number Relations of Hurwitz and Kronecker}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1926), pp.~244--249}
\URow{11}{11}{Über das Verhalten von \(\sum\limits_{m,n}e^{2\pi i\tau\frac{|m^{2}-2n^{2}|}{8}}\) und ähnlichen Funktionen bei Modulsubstitutionen}{On the Behavior of \(\sum\limits_{m,n}e^{2\pi i\tau\frac{|m^{2}-2n^{2}|}{8}}\) and Similar Functions under Modular Substitutions}{\emph{J.\ reine angew.\ Math.} 157 (1927), pp.~159--170}
\URow{12}{12}{Bestimmung der Perioden gewisser Integrale durch die Theorie der Klassenkörper}{Determining the Periods of Certain Integrals by Class Field Theory}{\emph{Math.\ Z.} 28 (1928), pp.~708--727}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Hecke-or-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Zetafunktion beliebiger Zahlkörper (1917)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~77--89}
\PaperTitle{\NFolio{HE17a}{77}Über die Zetafunktion beliebiger algebraischer Zahlkörper.}
\Center{Von}
\Center{E. Hecke in Basel.}
\Center{Vorgelegt von D. Hilbert in der Sitzung vom 23. Dezember 1916.}
Ich beweise in dieser Arbeit folgenden Satz:

\emph{Ist \(k\) ein beliebiger algebraischer Zahlkörper und \(\zeta_k(s)\) die zu \(k\) gehörige Dirichlet-Dedekindsche Zetafunktion, so ist \((s-1)\zeta_k(s)\) eine ganze transzendente Funktion von \(s\) und genügt einer Funktionalgleichung, ähnlich der bekannten für die Riemannsche Funktion \(\zeta(s)\) gültigen.}

Die genaue Formulierung dieser Gleichung findet sich auf S. 88.

Außer für die \(k=k(1)\) entsprechende \(\zeta(s)\) ist dieser Satz bisher bewiesen nur in folgenden Spezialfällen:

1) Für alle Kreiskörper, d. h. für alle in bezug auf \(k(1)\) Abelschen Körper. Durch die --- im Prinzip wenigstens --- bekannte Zerlegung der rationalen Primzahlen in diesen Körpern kann man die zugehörige \(\zeta_k(s)\) als Produkte von Dirichletschen \(L\)-Funktionen
\[L(s,\chi)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^{s}}\]
darstellen, deren analytische Natur in ausreichendem Maße bekannt ist\Fn{Die erste genauere Untersuchung dieser \(L\)-Funktionen stammt von \emph{Kinkelin} (Programm der Gewerbeschule Basel 1861/62). Die Resultate wurden dann wiedergefunden von \emph{R. Lipschitz}, Crelles Journal Bd. 105/106, 1889/90. (Zitate nach \emph{Landaus} Handbuch).}. Die wirkliche Aufstellung der Funktionalgleichung\Fn{Vgl. eine Arbeit von \emph{L. Fuchs}, Crelles Journ. Bd. 65 (1866).} für die \NFolio{HE17a}{78}\(\zeta_k(s)\) ist meines Wissens bisher nicht geleistet, bietet aber keine prinzipiellen Schwierigkeiten.

2) Für die Klassenkörper der komplexen Multiplikation. Betrachtet man für einen imaginären quadratischen Körper \(k(\sqrt{-D})\) die Summen\Fn{\emph{Ch. de la Vallée Poussin}, Recherches analytiques sur la théorie des nombres premiers. Ann. de la Soc. scient. de Bruxelles, Bd. 20/21. 1896/97.}
\[\EqKey{or-eq-8-1}\sum_{\mathfrak{a}}\frac{1}{N(\mathfrak{a})^{s}}, \tag{1}\]
wobei nur über die Ideale einer einzigen Idealklasse zu summieren ist, so läßt sich auf Grund der Zerlegungssätze im Klassenkörper die \(\zeta\)-Funktion des Klassenkörpers durch diese Summen ausdrücken; das Gleiche gilt für die Ringideale eines Zahlringes in \(k(\sqrt{-D})\).

3) Für die Klassenkörper reeller quadratischer Körper --- soweit deren Existenz durch die Zahlentheorie bereits feststeht. Die zu \Go{or-eq-8-1}{(1)} analogen Summen, über die Ideale einer Klasse (oder Ringklasse) eines reellen quadratischen Körpers erstreckt, sind, wie auf sehr schwierigem und mühsamem Wege durch Herrn de la Vallée Poussin\Fn{S. das obige Zitat. Der Beweis ist dann vereinfacht worden durch \emph{E. Landau}, Neuer Beweis eines Satzes des Herrn de la Vallée Poussin (Jahresber. d. deutsch. Math. Ver. 24 (1915)). Er umfaßt immerhin noch 20 Seiten, ist aber auf andere Klassen von Funktionen anwendbar, die meinen Methoden nicht zugänglich sind.} gezeigt ist, bis auf den Pol \(s=1\) in der ganzen Ebene regulär. Aus ihnen läßt sich dann die \(\zeta\)-Funktion der Klassenkörper, wenn deren Existenz anderweitig dargetan ist, in einfacher Weise zusammensetzen.

4) Für den kubischen Zahlkörper, der durch die dritte Wurzel aus einer rationalen Zahl erzeugt wird. Durch die tiefgreifenden Untersuchungen von Dedekind\Fn{Crelles Journal Bd. 121 (1900).} über die Zerfällung der rationalen Primzahlen in diesen Körpern ist es möglich, zu zeigen, daß die \(\zeta\)-Funktion auf die Summen \Go{or-eq-8-1}{(1)} für imaginär quadratische Körper zurückführbar ist.

Bei all diesen Beweisen wird der Übergang von den direkt untersuchten Funktionen zu den \(\zeta_k(s)\) erst durch tiefliegende zahlentheoretische Sätze bewerkstelligt, indem nämlich die Zerfällung der Primzahlen in den betreffenden Körpern bekannt sein muß. Nur für die quadratischen Körper, die durch 1) schon erledigt sind, läßt sich auf Grund von 2) und 3) ein direkter Beweis für \NFolio{HE17a}{79}die Fortsetzbarkeit von \(\zeta_k(s)\) führen, ohne die Zerfällungsgesetze der Primzahlen zu benutzen\Fn{Über die vorhandenen Sätze betr. die allgemeine \(\zeta_k(s)\) vgl. etwa \emph{E. Landau}, Über die zu einem algebraischen Zahlkörper gehörige Zetafunktion \ldots Crelles Journal Bd. 125 (1903).}.

Bei der geringen Kenntnis, die wir gegenwärtig von der Zerlegung der Primzahlen in allgemeinen algebraischen Körpern besitzen, besteht wenig Aussicht, auf diesem Wege zur Beherrschung von \(\zeta_k(s)\) zu gelangen. Der Beweis, den ich hier für den oben formulierten Satz gebe, beruht denn auch auf funktionentheoretischen Überlegungen, er benutzt von den Eigenschaften des Zahlkörpers nur die Existenz der Grundeinheiten sowie die Endlichkeit der Klassenzahl. In sinngemäßer Erweiterung des zweiten Riemannschen Beweises für seine \(\zeta(s)\) erscheint hier als der eigentliche Kern eine besondere Klasse von Thetareihen mehrerer Variablen und eine Transformationsformel für diese. \emph{Es gelingt, jedem algebraischen Zahlkörper \(n\)-ten Grades eine bestimmte Klasse \(n\)-facher Thetareihen zuzuordnen.} Diese Reihen stehen mit dem Körper in engstem Zusammenhang und scheinen mir für die Beantwortung sehr vieler auf \(k\) bezüglichen Fragen eine ausschlaggebende Bedeutung zu besitzen. Für total reelle Körper sind es Thetareihen, wie sie Hilbert zuerst systematisch eingeführt hat und wie ich sie bereits mit Erfolg auf andere zahlentheoretische Fragen\Fn{Vgl. meine Arbeiten über Modulfunktionen von zwei Variabeln (Math. Ann. Bd. 71 u. 74), wo sich nähere Angaben über die Litteratur finden.}, insbesondere die Aufstellung von Klassenkörpern angewandt habe. Für imaginäre Körper dagegen sind es andersartig spezialisierte Thetareihen, die man bisher noch nicht betrachtet hat, deren Stellung innerhalb der allgemeinen Thetareihen zu untersuchen mir sehr nutzbringend erscheint. Ich gedenke in nächster Zeit die vielseitige Bedeutung und Verwendbarkeit dieser und ähnlicher Funktionen an verschiedenen Fragen zu erweisen.

Von der allgemeinen Theorie der Thetafunktionen mache ich im folgenden keinen Gebrauch. Im \emph{ersten Abschnitt} stelle ich einige --- nicht neue --- zahlentheoretische Hilfssätze über Ideale zusammen, im \emph{zweiten} führe ich die speziellen Thetafunktionen ein und beweise die Transformationsformel. Der Fall eines kubischen Körpers, wobei \(k\) reell und die konjugierten imaginär sind, ist bereits hinreichend allgemein, um den Beweis für jeden Körper erkennen zu lassen, weshalb ich mich in der Darstellung darauf beschränke. Im \emph{dritten Abschnitt} bringe ich dann genau nach der Riemannschen Methode den Beweis für den Satz über \NFolio{HE17a}{80}\(\zeta_k(s)\). Die Schwierigkeiten, welche von dem Vorhandensein der Einheiten herrühren, durch die bisher wohl die Untersuchung von \(\zeta_k(s)\) in erster Linie behindert war, werden durch eine sehr einfache Idee beseitigt. Endlich bringe ich im \emph{vierten Abschnitt} die Funktionalgleichung für den allgemeinen algebraischen Körper.

\Head{\SecKey{1-s1}1.}
Es sei \(k=k^{(1)}\) ein beliebiger algebraischer Zahlkörper \(n\)-ten Grades, dessen Konjugierte wir durch obere Indizes \((2)\), \(\ldots\) \((n)\) bezeichnen. Ebenso bezeichnen wir konjugierte Zahlen durch obere Indizes. Sind ferner \(\mathfrak{a}\) und \(\mathfrak{b}\) zwei Ideale aus \(k\), so soll unter dem Ideal \(\frac{\mathfrak{a}}{\mathfrak{b}}\) die Gesamtheit derjenigen Zahlen \(\omega\) aus \(k\) verstanden werden, welche die Eigenschaft haben:
\[\frac{\mathfrak{b}}{\mathfrak{a}}\cdot(\omega)\text{ ist ein ganzes Ideal.}\]
Die Gesamtheit dieser Zahlen hat die charakteristische Eigenschaft, daß, wenn \(\omega\) dazu gehört, auch \(\lambda\omega\) dazu gehört, wenn \(\lambda\) eine beliebige \emph{ganze} Zahl des Körpers ist.

Jedes gebrochene Ideal \(\frac{\mathfrak{a}}{\mathfrak{b}}\) hat wie das gewöhnliche ganze Ideal eine Basis, d. h. man kann ein System von \(n\) Zahlen \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) aus \(k\) so finden, daß durch
\[m_1\omega_1+m_2\omega_2+\cdots+m_n\omega_n\]
mit \emph{ganzen rationalen} \(m_i\) genau sämtliche Zahlen von \(\frac{\mathfrak{a}}{\mathfrak{b}}\) dargestellt werden.

Verstehen wir nämlich unter \(\mathfrak{c}\) ein Ideal derart, daß \(\mathfrak{c}\mathfrak{b}=\beta\) ein Hauptideal wird, so sind diese Zahlen aus \(\frac{\mathfrak{a}}{\mathfrak{b}}\) offenbar identisch mit den Zahlen des Ideals \(\mathfrak{c}\mathfrak{a}\), jede dividiert durch \(\beta\). Ist dann \(\alpha_1\) \(\ldots\) \(\alpha_n\) eine Basis von \(\mathfrak{c}\mathfrak{a}\), so ist
\[\EqKey{or-eq-17-2}\omega_1=\frac{\alpha_1}{\beta},\quad \omega_2=\frac{\alpha_2}{\beta},\quad \ldots\quad \omega_n=\frac{\alpha_n}{\beta} \tag{2}\]
eine Basis von \(\frac{\mathfrak{a}}{\mathfrak{b}}\). Jedes andere System von Basiszahlen geht aus diesem durch eine homogene lineare Transformation mit ganzen rationalen Koeffizienten und der Determinante \(\pm 1\) hervor. Bilden wir aus \Go{or-eq-17-2}{(2)} und den \(n\) konjugierten Zahlsystemen die Determinante, \NFolio{HE17a}{81}so ist deren absoluter Wert \(=\frac{1}{|N(\beta)|}\) multipliziert mit der Determinante der \(\alpha\), welche gleich \(|\sqrt{d}|.N(\mathfrak{a}\mathfrak{c})\) ist.

Hier bedeutet \(d\) die Grundzahl des Körpers und \(N\) die Norm. Für die Determinante der \(\omega_i\) ergibt sich daher wie bei ganzen Idealen der Wert
\[|\sqrt{d}|\cdot\frac{N(\mathfrak{a})}{N(\mathfrak{b})}.\]
Da endlich ersichtlich die Gleichheit zweier gebrochener Ideale
\[\frac{\mathfrak{a}}{\mathfrak{b}}=\frac{\mathfrak{a}_1}{\mathfrak{b}_1}\]
identisch ist mit der Gleichung zwischen ganzen Idealen
\[\mathfrak{a}\mathfrak{b}_1=\mathfrak{a}_1\mathfrak{b},\]
d. h. gemeinsame Idealfaktoren in \(\mathfrak{a}\) und \(\mathfrak{b}\) beliebig weggehoben werden können, so brauchen wir im folgenden in der Bezeichnung keinen Unterschied zwischen ganzen und gebrochenen Idealen zu machen. Die Kongruenz
\[\omega\equiv 0\Mod{\frac{\mathfrak{a}}{\mathfrak{b}}}\]
soll also wieder bedeuten: die Zahl \(\omega\) gehört dem Ideal \(\frac{\mathfrak{a}}{\mathfrak{b}}\) an, d. h. \(\omega\cdot\frac{\mathfrak{b}}{\mathfrak{a}}\) ist ein ganzes Ideal, oder \(\omega\) ist durch \(\frac{\mathfrak{a}}{\mathfrak{b}}\) teilbar.

Nunmehr sei \(\mathfrak{a}\) ein beliebiges Ideal aus \(k\), \(\alpha_1\) \(\ldots\) \(\alpha_n\) eine Basis desselben. Wir betrachten nun neben der Matrix
\[\begin{pmatrix} \alpha_1^{(1)} & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)} & \alpha_2^{(2)} & \ldots & \alpha_n^{(2)} \\ \hdotsfor{4} \\ & & & \alpha_n^{(n)} \end{pmatrix}\]
die reziproke Matrix
\[\begin{pmatrix} A_1^{(1)} & A_1^{(2)} & \ldots & A_1^{(n)} \\ A_2^{(1)} & A_2^{(2)} & \ldots & A_2^{(n)} \\ \hdotsfor{4} \\ A_n^{(1)} & & \ldots & A_n^{(n)} \end{pmatrix}.\]
Die Elemente der \(r\)-ten Spalte gehören dann ersichtlich dem Körper \(k^{(r)}\) an, die einzelnen Spalten sind zu einander konjugiert, und es gilt der Satz\Fn{\emph{G. Landsberg}, Über das Analogon des Riemann-Rochschen Satzes in der Theorie der algebraischen Zahlen. Math. Ann. Bd. 50 (1898).}:

\NFolio{HE17a}{82}\emph{Die Zahlen}
\[A^{(1)}\Sic{1},\quad A_2^{(1)},\quad \ldots\quad A_n^{(1)}\]
\emph{bilden die Basis eines neuen Ideals \(\mathfrak{A}\) und zwar ist}
\[\mathfrak{A}=\frac{1}{\mathfrak{d}\mathfrak{a}}.\]
\emph{Hierbei ist \(\mathfrak{d}\) die Differente des Körpers \(k\).}

Dieser Satz ist zuerst von G. Landsberg bewiesen worden und zwar für den Fall, daß \(\mathfrak{a}\) ein ganzes Ideal ist, jedoch bleibt der Beweis auch für ein gebrochenes Ideal \(\mathfrak{a}\) gültig.

Berücksichtigt man, daß
\[N(\mathfrak{d})=|d|,\]
so bestätigt sich, daß die Determinante der \(A_i^{(k)}\) wieder in die Gestalt
\[\frac{1}{\sqrt{|d|}N(\mathfrak{a})}=|\sqrt{d}|.N(\mathfrak{A})\]
gesetzt werden kann.

\Head{\SecKey{1-s2}2.}
Es sei jetzt \(k=k^{(1)}\) ein reeller kubischer Körper, dessen konjugierte \(k^{(2)}\) und \(k^{(3)}\) imaginär seien. Es durchlaufe \(\mu^{(1)}\) sämtliche Zahlen eines Ideals \(\mathfrak{a}\) aus \(k\), und \(\mu^{(2)}\), \(\mu^{(3)}\) mögen wieder die konjugierten bedeuten. Verstehen wir unter \(\tau_1\), \(\tau\) positive reelle Variable, so ist die Reihe
\[\sum_{\mu^{(1)}}e^{-\pi(\tau_1\mu^{(1)2}+2\tau\mu^{(2)}\mu^{(3)})}\]
konvergent. Denn wenn \(\alpha_1^{(1)}\), \(\alpha_2^{(1)}\), \(\alpha_3^{(1)}\) eine Basis von \(\mathfrak{a}\) ist, so ist
\[\mu^{(i)}=m_1\alpha_1^{(i)}+m_2\alpha_2^{(i)}+m_3\alpha_3^{(i)}\quad i=1,2,3\]
und die im Exponenten stehende quadratische Form der Summationsbuchstaben \(m_1\), \(m_2\), \(m_3\) ist positiv definit, da ja \(\mu^{(2)}\) und \(\mu^{(3)}\) konjugiert imaginär sind. Die Reihe ist offenbar eine Thetareihe für drei Variable, deren Moduln zahlentheoretisch spezialisiert sind. Wir wollen diese Reihe in eine ähnliche verwandeln, wo die \(\tau_1\), \(\tau\) durch ihre reziproken Werte ersetzt sind, was durch Benutzung der allgemeinen Transformationstheorie geschehen könnte. Ich ziehe es vor, die Formel direkt auf dem bekannten Wege abzuleiten.

Wir schreiben fortan
\[e^{x}=\exp(x),\] \NFolio{HE17a}{83}und setzen, unter \(x_1\), \(x_2\), \(x_3\) reelle Variable verstanden, zur Abkürzung
\[y_i=x_1\alpha_1^{(i)}+x_2\alpha_2^{(i)}+x_3\alpha_3^{(i)}\quad i=1,2,3.\]
Nun ist die Funktion
\[f(x_1,x_2,x_3)=\sum_{\mu}\exp\{-\pi(\mu^{(1)}+y_1)^{2}\tau_1-2\pi\tau(\mu^{(2)}+y_2)(\mu^{(3)}+y_3)\}\]
offenbar eine periodische Funktion der \(x_1\), \(x_2\), \(x_3\) mit den Perioden 1, 0, 0, bezw. 0, 1, 0, bezw. 0, 0, 1. Wir entwickeln sie in eine Fouriersche Reihe und erhalten so, indem wir die Argumente alle gleich Null setzen,
\[\begin{gathered} f(0,0,0) \\ =\sum_{m_1,m_2,m_3}\iiint\limits_{000}^{111}f(x_1,x_2,x_3)\exp\{2\pi i(m_1x_1+m_2x_2+m_3x_3)\}dx_1dx_2dx_3. \end{gathered}\]
Für das einzelne Glied dieser Summe findet man zunächst
\[J=\iiint\limits_{-\infty}^{+\infty}\exp\{-\pi\tau_1y_1^{2}-2\pi\tau y_2y_3+2\pi i(m_1x_1+m_2x_2+m_3x_3)\}dx_1dx_2dx_3.\]
Führt man hier erst als Integrationsvariable \(y_1\), \(u\), \(v\) durch
\[y_3=\frac{u+iv}{\sqrt{2}},\quad y_2=\frac{u-iv}{\sqrt{2}}\]
und sodann \(y_1+\text{const.}\), \(u+\text{const.}\), \(v+\text{const.}\) ein, so ergibt eine kleine Rechnung den Wert
\[J=\frac{1}{\sqrt{|d|}N(\mathfrak{a})}\frac{1}{\sqrt{\tau_1\tau^{2}}}\exp\left\{-\frac{\pi}{\tau_1}\lambda^{(1)2}-\frac{2\pi}{\tau}\lambda^{(2)}\lambda^{(3)}\right\}\]
Dabei ist
\[\lambda^{(1)}=\sum_{p=1}^{3}A_p^{(1)}m_p\]
eine Zahl des Ideals \((A_1^{(1)},A_2^{(1)},A_3^{(1)})\), welches, wie in 1. auseinandergesetzt, gleich \(\frac{1}{\mathfrak{a}\mathfrak{d}}\) ist. Somit gewinnen wir die Formel
\[\sum\exp\{-\pi\tau_1\mu^{(1)2}-2\pi\tau\mu^{(2)}\mu^{(3)}\}=\frac{\sum\exp\left\{-\frac{\pi}{\tau_1}\lambda^{(1)2}-\frac{2\pi}{\tau}\lambda^{(2)}\lambda^{(3)}\right\}}{\sqrt{|d|}N(\mathfrak{a})\sqrt{\tau_1\tau^{2}}}.\]
Links durchläuft \(\mu^{(1)}\) alle Zahlen aus \(\mathfrak{a}\), rechts \(\lambda^{(1)}\) alle Zahlen aus \(\frac{1}{\mathfrak{a}\mathfrak{d}}\), inkl. 0.

\NFolio{HE17a}{84}Statt \(\tau_1\), \(\tau\) führen wir noch \(\frac{\tau_1}{\sqrt[3]{|d|N(\mathfrak{a})^{2}}}\), \(\frac{\tau}{\sqrt[3]{|d|N(\mathfrak{a})^{2}}}\) ein, wodurch der Zahlfaktor rechts wegfällt. Man gelangt damit zu folgendem Satz:

Jedem Ideal \(\mathfrak{a}\) aus \(k\) ordne man folgende Funktion zu:
\[\vartheta(\tau_1,\tau;\mathfrak{a})=\sum_{\mu^{(1)}\equiv 0(\mathfrak{a})}\exp\left\{-\pi\frac{\tau_1\mu^{(1)2}+2\tau\mu^{(2)}\mu^{(3)}}{\sqrt[3]{|d|N(\mathfrak{a})^{2}}}\right\}.\]
Alsdann gilt die Transformationsformel
\[\EqKey{or-eq-27-3}\vartheta(\tau_1,\tau;\mathfrak{a})=\frac{1}{\sqrt{\tau_1\tau^{2}}}\vartheta\left(\frac{1}{\tau_1},\frac{1}{\tau};\frac{1}{\mathfrak{a}\mathfrak{d}}\right) \tag{3}\]

Die Verallgemeinerung auf einen beliebigen Körper \(n\)-ten Grades liegt auf der Hand. Befinden sich unter den konjugierten Körpern \(r_1\) reelle, etwa \(k^{(1)}\), \(k^{(2)}\) \(\ldots\) \(k^{(r_1)}\), während die übrigen \(2r_2\) zu je zweien konjugiert imaginär sind, so hat man eine Thetareihe von \(n=r_1+2r_2\) Variabeln anzusetzen. Der Exponent lautet
\[\frac{\pi}{\sqrt[n]{|d|N(\mathfrak{a})^{2}}}\Sic{2}\sum_{p=1}^{n}\tau_p|\mu^{(p)}|^{2},\]
wobei diejenigen \(\tau\), welche konjugiert imaginären Körpern zugeordnet sind, einander gleich sind.

\Head{\SecKey{1-s3}3.}
Um nun die \(\zeta\)-Funktion des Körpers \(k\) auf obige Thetareihe zurückzuführen, betrachten wir für \(s>1\) zunächst die Teilsumme
\[\zeta(s;\mathfrak{a})=\sum_{\mathfrak{a}\mathfrak{j}\sim 1}\frac{1}{N(\mathfrak{j})^{s}},\]
die über die verschiedenen Ideale \(\mathfrak{j}\) der Klasse \(\mathfrak{a}^{-1}\) zu erstrecken ist. Offenbar ist
\[\zeta(s;\mathfrak{a})=N(\mathfrak{a})^{s}\sum_{\substack{\mu\equiv 0(\mathfrak{a}) \\ (\mu)}}{}^{'}\frac{1}{N(\mu)^{s}},\]
worin nun \(\mu\) alle Zahlen des Ideals \(\mathfrak{a}\) außer Null durchläuft, die sich nicht bloß um Einheitsfaktoren unterscheiden, oder einfacher: Das Hauptideal \((\mu)\) durchläuft dabei alle durch \(\mathfrak{a}\) teilbaren Ideale genau einmal, excl. 0.

\NFolio{HE17a}{85}Ich setze nun, wenn \(\mu=\mu^{(1)}\) dem reellen Körper \(k^{(1)}\) zugeordnet ist,
\[\frac{c^{-\frac{s}{2}}}{|\mu|^{s}}=\frac{1}{\Gamma\left(\frac{s}{2}\right)}\int\limits_{0}^{\infty}e^{-c\mu^{(1)2}x}x^{\frac{s}{2}-1}dx,\]
dagegen für die konjugierten Zahlen aus \(k^{(2)}\) und \(k^{(3)}\)
\[\frac{2^{-s}c^{-}}{(\mu^{(2)}\mu^{(3)})^{s}}\Sic{3}=\frac{1}{\Gamma(s)}\int\limits_{0}^{\infty}e^{-2c\mu^{(2)}\mu^{(3)}y}y^{s-1}dy.\]
Unter \(c\) verstehe ich die positive Zahl
\[c=\frac{\pi}{\sqrt[3]{|d|N^{2}(\mathfrak{a})}}.\]
Dann ist also
\[\begin{gathered} \frac{2^{-s}c^{-\frac{3}{2}s}}{|N(\mu)|^{s}}=\frac{(2\pi^{\frac{3}{2}})^{-s}|d|^{\frac{1}{2}s}N(\mathfrak{a})^{s}}{|N(\mu)|^{s}} \\ =\frac{1}{\Gamma(s)\Gamma\left(\frac{s}{2}\right)}\int\limits_{0}^{\infty}\int\limits_{0}^{\infty}(xy^{2})^{\frac{s}{2}}\exp\{-c(\mu^{(1)2}x+2\mu^{(2)}\mu^{(3)}y)\}\frac{dxdy}{xy} \end{gathered}\]
und
\[\EqKey{or-eq-31-4}\begin{gathered} \mathrm{Z}(s;\mathfrak{a})=\Gamma(s)\Gamma\left(\frac{s}{2}\right)(2^{-1}\pi^{-\frac{3}{2}}\sqrt{|d|})^{s}\zeta(s;\mathfrak{a}) \\ =\sum_{(\mu^{(1)})}{}^{'}\iint\limits_{0}^{\infty}(xy^{2})^{\frac{s}{2}}\exp\{-c(\mu^{(1)2}x+2\mu^{(2)}\mu^{(3)}y)\}\frac{dxdy}{xy}. \end{gathered} \tag{4}\]
Die eine Schwierigkeit, an der bisher, wie es scheint, die Untersuchung dieser \(\mathrm{Z}(s;\mathfrak{a})\) gescheitert ist, ist die Summationsbeschränkung für die \(\mu\), die ja nur die \emph{verschiedenen Haupt-Ideale} durchlaufen sollen, welche durch \(\mathfrak{a}\) teilbar sind. Es gelingt nun, in einfachster Weise diese Schwierigkeit zu überwinden, indem man diese Beschränkung von der Summation auf die Integration schiebt, wodurch die Summation ausführbar wird und grade auf die Thetareihe führt.

Um dies einzusehen, bedenke man, daß, wenn \(\eta=\eta^{(1)}(>1)\) etwa die positive Grundeinheit von \(k\) ist, \(\eta^{(2)}\), \(\eta^{(3)}\) die konjugierten und daher
\[|\eta^{(2)}|^{2}=\eta^{(2)}\eta^{(3)}=\eta^{-1},\] \NFolio{HE17a}{86}die Einführung von \(\eta^{-2}x\) und \(\eta y\) für das einzelne Glied in \Go{or-eq-31-4}{(4)} denselben Effekt hat, als wenn man \(\mu^{(1)}\), \(\mu^{(2)}\), \(\mu^{(3)}\) durch die assoziierten Zahlen \(\eta^{(1)}\mu^{(1)}\), \(\eta^{(2)}\mu^{(2)}\), \(\eta^{(3)}\mu^{(3)}\) ersetzt.

Wir machen nun in dem Integral folgende Substitution:
\[x=e^{2v}u,\quad y=e^{-v}u.\]
Es ist
\[\frac{\partial(x,y)}{\partial(u,v)}=3ue^{v},\quad xy^{2}=u^{3},\quad xy=e^{v}u^{2}.\]
Also wird
\[\EqKey{or-eq-33-5}\begin{gathered} \iint\limits_{0}^{\infty}(xy^{2})^{\frac{s}{2}}\exp[-c(\mu^{(1)2}x+2\mu^{(2)}\mu^{(3)}y)]\frac{dxdy}{xy} \\ =3\int\limits_{v=-\infty}^{+\infty}\int\limits_{u=0}^{\infty}u^{\frac{3}{2}s-1}\exp[-c(\mu^{(1)2}e^{2v}+2\mu^{(2)}\mu^{(3)}e^{-v})u]dudv. \end{gathered} \tag{5}\]
Nun ist für irgend eine Funktion \(f\)
\[\begin{gathered} \int\limits_{v=-\infty}^{+\infty}f(e^{v})dv=\sum_{n=-\infty}^{+\infty}\int\limits_{(-\frac{1}{2}+n)\log\eta}^{(+\frac{1}{2}+n)\log\eta}f(e^{v})dv \\ =\sum_{n=-\infty}^{+\infty}\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}f(\eta^{n}e^{v})dv=\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\sum_{n=-\infty}^{+\infty}f(\eta^{n}e^{v})dv. \end{gathered}\]
Wenn also für \(f\) die Exponentialgröße eingesetzt wird, folgt
\[\begin{gathered} \int\limits_{v=-\infty}^{+\infty}\exp[-c(\mu^{(1)2}e^{2v}+2\mu^{(2)}\mu^{(3)}e^{-v})u]dv \\ =\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\sum_{n=-\infty}^{+\infty}\exp[-c(\eta^{2n}\mu^{(1)2}e^{2v}+2\eta^{-n}\mu^{(2)}\mu^{(3)}e^{-v})u]dv. \end{gathered}\]
In dieser Summe durchläuft jetzt \(\eta^{n}\mu^{(1)}\) alle zu \(\mu^{(1)}\) assoziierten Zahlen mit dem gleichen Vorzeichen. Da aber Vorzeichenänderung von \(\mu^{(1)}\) den Ausdruck unverändert läßt, ist das Integral über \(v\) von \(-\infty\) bis \(+\infty\)
\[=\frac{1}{2}\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\sum\exp(\ldots)dv,\]
summiert über \emph{sämtliche} zu \(\mu^{(1)}\) assoziierten Zahlen. Wird dann noch in \Go{or-eq-33-5}{(5)} die Summation über alle verschiedenen Ideale \(\mu^{(1)}\) genommen \NFolio{HE17a}{87}(außer 0), so erhalten wir endlich genau unsere Thetareihe, in der nur das Glied mit dem Exponenten Null fehlt. Somit ergibt sich
\[\mathrm{Z}(s;\mathfrak{a})=\frac{3}{2}\int\limits_{v=-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\int\limits_{u=0}^{\infty}u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}dudv.\]
Dieser Ausdruck ist überdies nicht von \(\mathfrak{a}\) selbst, sondern seiner Entstehung nach nur von der Klasse von \(\mathfrak{a}\) abhängig. Die weiteren Überlegungen verlaufen nun unter Benutzung der Transformationsformel \Go{or-eq-27-3}{(3)} genau wie bei Riemann. In dem Integral über \(u\) von 0 bis 1 führen wir als neue Variable \(\frac{1}{u}\) ein und erhalten durch Anwendung von \Go{or-eq-27-3}{(3)}
\[\begin{gathered} \int\limits_{u=0}^{\infty}\ldots du \\ =\int\limits_{u=1}^{\infty}\left[u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}+u^{-\frac{3}{2}s-1}\left\{\vartheta\left(\frac{e^{-2v}}{u}\Sic{4},\frac{e^{-v}}{u};\mathfrak{a}\right)-1\right\}\right]du \\ =\int\limits_{u=1}^{\infty}\left[u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}+u^{\frac{3}{2}(1-s)-1}\left\{\vartheta\left(e^{-2v}u,e^{v}u;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)-1\right\}\right]du \\ +\int\limits_{1}^{\infty}(u^{\frac{3}{2}(1-s)-1}-u^{-\frac{3}{2}s-1})du. \end{gathered}\]
Wird noch die Integration über \(v\) dazugenommen, so können wir in der zweiten \(\vartheta\)-Funktion \(v\) durch \(-v\) ersetzen, und wir erhalten folgende \emph{Schlußformel}
\[\EqKey{or-eq-33-6}\begin{gathered} \mathrm{Z}(s;\mathfrak{a})=\frac{\log\eta}{s(s-1)} \\ +\frac{3}{2}\int\limits_{v=\frac{1}{2}\log\eta}^{-\frac{1}{2}\log\eta}\Sic{5}\int\limits_{1}^{\infty}\left[u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}+u^{\frac{3}{2}(1-s)-1}\left\{\vartheta\left(e^{2v}u,e^{-v}u;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)-1\right\}\right]dudv. \end{gathered} \tag{6}\]
Hieraus folgt unmittelbar:

\emph{\(\mathrm{Z}(s,\mathfrak{a})\) ist abgesehen von den Polen \(s=0\), 1 eine in der ganzen endlichen Ebene reguläre Funktion und}
\[\mathrm{Z}(s;\mathfrak{a})+\mathrm{Z}\left(s;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)\]
\emph{bleibt bei Vertauschung von \(s\) mit \(1-s\) ungeändert.}

\NFolio{HE17a}{88}Lassen wir insbesondere nun \(\mathfrak{a}\) ein System von Repräsentanten aller Idealklassen in \(k\) durchlaufen, so gilt das Gleiche von \(\frac{1}{\mathfrak{a}\mathfrak{d}}\) und es ist
\[2\sum_{\mathfrak{a}}\mathrm{Z}(s;\mathfrak{a})=\sum_{\mathfrak{a}}\left[\mathrm{Z}(s,\mathfrak{a})+\mathrm{Z}\left(s;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)\right].\]
Bedeutet nun \(\zeta_k(s)\) die \(\zeta\)-Funktion des Körpers \(k\), so ist damit bewiesen:
\[s(1-s)(2^{-1}\pi^{-\frac{3}{2}}\sqrt{|d|})^{s}\Gamma(s)\Gamma\left(\frac{s}{2}\right)\zeta_k(s)=\mathrm{Z}(s)\]
\emph{ist eine ganze Funktion und ändert sich nicht, wenn man \(s\) durch \(1-s\) ersetzt.}

\Head{\SecKey{1-s4}4.}
Die Verallgemeinerung des Satzes auf beliebige Körper bietet nicht die geringsten Schwierigkeiten. Das Resultat lautet folgendermaßen:

Es sei \(\zeta_k(s)\) die \(\zeta\)-Funktion des Körpers \(k\) vom Grade \(n\) und der Grundzahl \(d\). Unter den konjugierten Körpern mögen \(r_1\) reelle und \(r_2\) imaginäre Körperpaare vorhanden sein (\(n=r_1+2r_2\)). Wir setzen
\[A=2^{-r_2}\pi^{-\frac{n}{2}}\sqrt{|d|}.\]
\emph{Dann ist die Funktion}
\[\mathrm{Z}(s)=s(1-s)A^{s}\Gamma(s)^{r_2}\Gamma\left(\frac{s}{2}\right)^{r_1}\zeta_k(s)\]
\emph{eine ganze Funktion, die bei \(s=0\), 1 nicht verschwindet, und überdies sich bei Vertauschung von \(s\) mit \((1-s)\) nicht ändert.}

Was die Nullstellen von \(\zeta_k(s)\) anlangt, so ist ersichtlich, daß die negativen graden und ungraden Zahlen je nach den Werten von \(r_1\) und \(r_2\) mehrfache Nullstellen von \(\zeta_k(s)\) sind. \(s=0\) ist \((r_1+r_2-1)\)-fache Nullstelle, also sovielfach, als der Körper unabhängige Einheiten hat.

Aus der Formel \Go{or-eq-33-6}{(6)} ergibt sich auch sofort die Aussage über das Geschlecht von \(\mathrm{Z}(s)\). Durch ganz primitive Abschätzungen findet man: Es gibt eine Konstante \(a\), sodaß für alle genügend großen \(|s|\)
\[|\mathrm{Z}(s)|<e^{a|s|\log|s|}\] \NFolio{HE17a}{89}Endlich ist \(\mathrm{Z}(s)\) auch wirklich transzendent, denn die Formel \Go{or-eq-33-6}{(6)} zeigt, daß für kein festes \(m\)
\[\lim_{s=\infty}\frac{\mathrm{Z}(s)}{s^{m}}=0.\]
Führen wir \(s=\frac{1}{2}+z\) ein, so wird \(\mathrm{Z}(s)\) eine grade Funktion von \(z\), also eine ganze transzendente Funktion von \(u=z^{2}\), für welche die Ungleichung
\[|\mathrm{Z}(\frac{1}{2}+\sqrt{u})|<e^{u^{\frac{1}{2}+\varepsilon}}\Sic{6}\]
für alle genügend großen \(|u|\) und alle \(\varepsilon>0\) gilt. Sie hat also unendlich viele Nullstellen \(u_1\), \(u_2\), \(\ldots\) und es gilt die konvergente Produktdarstellung
\[\mathrm{Z}(\frac{1}{2}+\sqrt{u})=Cu^{m}\prod_{n=1}^{\infty}\left(1-\frac{u}{u_n}\right).\]

Die ganze Beweismethode ist ersichtlich einer unmittelbaren Übertragung fähig auf Ringideale und überhaupt auf Moduln, ferner auch auf Zahlstrahlen in folgendem Sinne: Es sei \(\alpha\) eine feste ganze Zahl des Körpers. Man betrachte nun die Zahlen \(\mu\), welche die Kongruenz
\[\mu\equiv\alpha.\text{Einheit }\Mod{\mathfrak{a}}\]
für irgend eine Einheit befriedigen. Läßt man nun in
\[\sum\frac{1}{N(\mu)^{s}}\]
\(\mu\) nur diese Zahlen, und zwar von den assoziierten Zahlen nur je eine durchlaufen, so wird man bei entsprechender Umformung durch das \(\Gamma\)-Integral wieder auf die Thetareihen geführt, die aber dann nicht bloß für die Nullwerte der Argumente auftreten, für welche die Transformationsformel dann ein wenig komplizierter wird. Diese Reihen werden bei der Untersuchung der Primzahlen in Linearformen des algebraischen Körpers heranzuziehen sein\Fn{Siehe meine in diesen Nachr. erscheinende Arbeit: Über die \(L\)-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper, wo ich auch den ausführlichen Beweis für den allgemeinen algebraischen Körper bringe.}.

Ich erwähne schließlich noch, daß sich der Beweis für die Fortsetzbarkeit von \(\zeta_k(s)\) für total reelle und einige andere Arten von Körpern ohne Benutzung der Thetafunktionen führen läßt, was ich in anderem Zusammenhang zur Darstellung bringen werde.

\Right{Basel, Dezember 1916.}
\selectlanguage{german}\frenchspacing
\UnitStart{2}{No. 2}{2. Neue Anwendung der Zetafunktionen (1917)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~90--95}
\PaperTitle{\NFolio{HE17b}{90}Über eine neue Anwendung der Zetafunktionen auf die Arithmetik der Zahlkörper.}
\Center{Von}
\Center{E. Hecke in Basel.}
\Center{Vorgelegt von D. Hilbert in der Sitzung vom 13. Januar 1917.}
Die Anwendungen, welche bisher von der Dedekindschen Funktion \(\zeta_k(s)\) des algebraischen Körpers \(k\) auf die Theorie dieses Körpers gemacht worden sind, lassen sich wesentlich in zwei Arten scheiden:

Bei der einen spielt nur das Verhalten von \(\zeta_k(s)\) in der Umgebung von \(s=1\) eine Rolle; hierher gehört die Bestimmung der Klassenzahl von \(k\), und der Nachweis, daß es unendlich viele Primideale von gewisser Beschaffenheit gibt. Bei der andern Anwendungsart, deren Schöpfer Riemann durch seine Abhandlung über die Anzahl der Primzahlen vom Jahre 1859 ist, kommt es auf das genaue Verhalten der analytischen Funktion \(\zeta_k(s)\) in der ganzen Ebene an. Hierdurch wird dann eine scharfe Abschätzung der Anzahl der Primideale von vorgeschriebener Art erreicht, bei welcher bekanntlich die Nullstellen gewisser mit \(\zeta_k(s)\) in naher Beziehung stehenden Funktionen eine ausschlaggebende Rolle spielen. Aus dem feineren Verhalten von \(\zeta_k(s)\) als analytischer Funktion von \(s\) lassen sich also Aussagen über rein arithmetische Eigenschaften des Körpers \(k\) machen. Allerdings gelang die Erforschung von \(\zeta_k(s)\) bisher nur in wenigen Fällen und zwar erst durch Kenntnis der Zerlegungsgesetze der Primzahlen im Körper \(k\). Nachdem ich nun in einer in diesen Nachrichten vorstehend abgedruckten Note gezeigt habe, daß \((s-1)\zeta_k(s)\) stets eine ganze transzendente Funktion ist und einer einfachen Funktionalgleichung genügt, eröffnet sich die Möglichkeit, in viel größerem Umfange als bisher aus dem Verhalten \NFolio{HE17b}{91}von \(\zeta_k(s)\) Aussagen über arithmetische Eigenschaften von \(k\) herzuleiten.

In den Fällen nämlich, in welchen die Zerfällung der Primzahlen bekannt ist, stehen jetzt zwei wesentlich verschiedene Darstellungen von \(\zeta_k(s)\) zur Verfügung, einmal die aus der allgemeinen Theorie fließende und zweitens die aus den Zerlegungsgesetzen sich ergebende. Durch Vergleich der beiden Darstellungen wird man dann Aussagen über den Körper \(k\) gewinnen.

Es ist mir nun so gelungen, die \(\zeta\)-Funktion in dieser neuen Art auf die arithmetische Theorie des Zahlkörpers mit Erfolg anzuwenden. Die Funktionalgleichung erweist sich als eine reiche Quelle von arithmetischen Wahrheiten, deren Mannigfaltigkeit sich noch garnicht überblicken läßt. Die ersten Körper, auf die sich die Methode ohne Schwierigkeit anwenden läßt, sind die Klassenkörper, welche durch die Theorie der komplexen Multiplikation der elliptischen Funktionen geliefert werden. Für diese Körper sind die Zerlegungsgesetze der Primzahlen bekannt, mit Ausnahme endlich vieler Primzahlen. Die Diskriminante dieser Körper ist erst durch die tiefgehenden und sehr umfangreichen Entwicklungen von Herrn \emph{Fueter}\Fn{\emph{R. Fueter}, Abelsche Gleichungen in quadratisch imaginären Zahlkörpern. Math. Ann. Bd. 75 (1914), S. 177.} bestimmt worden, aus dessen Sätzen aber, soweit ich sehe, unmittelbar noch nichts über jene Ausnahmeprimzahlen folgt. Hier zeigt nun meine oben skizzierte Methode ihre Kraft, \emph{denn die Funktionalgleichung der \(\zeta\)-Funktion dieser Körper ist grade äquivalent mit der Tatsache, daß in der Diskriminante dieser Körper gewisse Primzahlen zu genau bestimmten Exponenten aufgehen und daß dies die einzigen Ausnahme-Primzahlen sind, übrigens mit einer ebenfalls genau angebbaren Zerlegung.}

Es dürfte dies wohl der einfachste Beweis für die angegebenen Sätze über die Klassenkörper werden. Um ihn durchzuführen, ist es nur notwendig, die Theorie der Ringideale in quadratischen Körpern und der zugehörigen Zetafunktionen noch zu vervollständigen. Betrachtet man statt der Ringideale die Strahlideale\Fn{Vgl. meine in diesen Nachrichten erscheinende Arbeit über die allgemeinen \(L\)-Funktionen.}, so gibt die analoge Überlegung die Sätze für die Teilungskörper der elliptischen Funktionen, sofern die funktionentheoretischen Vorarbeiten geleistet sind.

Im Folgenden will ich den Beweis für den einfachsten Fall auseinandersetzen, wo der Ring mit dem Grundkörper identisch \NFolio{HE17b}{92}ist und wir es also mit dem gewöhnlichen Idealbegriff zu tun haben.

Es sei \(k\) ein imaginärer quadratischer Zahlkörper mit der Diskriminante \(d\) und der Klassenzahl \(h\). Die elliptische Modulfunktion \(J(\tau)\) liefert nun, wie die Theorie der komplexen Multiplikation lehrt, für gewisse Argumente \(\tau\) einen algebraischen Zahlkörper \(K\), der folgende Eigenschaften besitzt:

1) \(K\) ist relativ-Abelsch bezüglich \(k\) vom Relativgrade \(h\).

2) Die Zerfällung der Primideale \(\mathfrak{p}\) aus \(k\) erfolgt in \(K\) nach folgender Regel: Ist \(f\) der kleinste positive Exponent derart, daß
\[\mathfrak{p}^{f}\sim 1\text{ in }k,\]
so zerfällt \(\mathfrak{p}\) in \(K\) in \(\frac{h}{f}\) verschiedene Faktoren gleichen Grades. Hiervon sind ausgenommen nur endlich viele Primideale, über deren Verhalten man nichts weiß.

Ich will nun mit meiner Methode zeigen, daß hieraus folgt: \emph{Die Relativdiskriminante von \(K\) bezüglich \(k\) ist 1 und das Zerlegungsgesetz 2) gilt für alle \(\mathfrak{p}\) ohne Ausnahme.}

Beweise für diese beiden Behauptungen gibt Herr \emph{Furtwängler}: Nämlich auf Grund des allgemeinen Existenzbeweises für den Klassenkörper ist leicht zu sehen, daß \(K\) der Klassenkörper ist. Um die Ausnahme-Primzahlen zu beherrschen, ist aber überdies noch das Reziprozitätsgesetz für \(l\)-te Potenzreste erforderlich\Fn{\emph{P. Furtwängler}, Allgemeiner Existenzbeweis f. d. Klassenkörper \ldots Math. Ann. Bd. 63 (1906) S. 1, sowie Allgemeiner Beweis des Zerlegungssatzes in diesen Nachr. 1911, S. 293.}. Nach Herrn \emph{Fueter} braucht man zum Beweise der Unverzweigtheit von \(K\) die ganze Theorie der Zahlstrahlen.

Um den Beweis zu führen, stellen wir uns zuerst nach bekannten Prinzipien die Funktion \(\zeta_K(s)\) für \(K\) her. Es ist (\(\mathfrak{R}(s)>1\))
\[\EqKey{or-eq-58-1}\zeta_K(s)=\prod_{\mathfrak{P}}(1-N(\mathfrak{P})^{-s})^{-1}, \tag{1}\]
worin \(\mathfrak{P}\) alle verschiedenen Primideale in \(K\) durchläuft und \(N\) die Norm in \(K\) bedeutet. Fassen wir in diesem Produkt diejenigen Faktoren ins Auge, welche von den Teilern \(\mathfrak{P}\) eines bestimmten Primideals \(\mathfrak{p}\) in \(k\) herrühren (\(\mathfrak{p}\) kein Ausnahme-Ideal), so kann man bekanntlich diese Faktoren auch so schreiben:
\[\EqKey{or-eq-58-2}\prod_{\chi}(1-\chi(\mathfrak{p})n(\mathfrak{p})^{-s})^{-1}, \tag{2}\] \NFolio{HE17b}{93}Hierin bedeutet \(n(\mathfrak{p})\) die Norm von \(\mathfrak{p}\) in \(k\), \(\chi(\mathfrak{p})\) ist ein Klassencharakter, welcher der Idealklasse von \(\mathfrak{p}\) in der Abelschen Gruppe der Idealklassen in \(k\) zugeordnet ist, und das Produkt ist über die \(h\) existierenden Charaktere \(\chi\) zu erstrecken (die \(\chi\) sind \(h\)-te Einheitswurzeln). Das Produkt \Go{or-eq-58-2}{(2)}, über alle dem Zerlegungsgesetz 2) folgenden Primideale \(\mathfrak{p}\) erstreckt, ist also in dem Produkt \Go{or-eq-58-1}{(1)} enthalten, letzteres enthält aber überdies noch endlich viele Faktoren, die sich auf die Ausnahme-Ideale beziehen.

Setzen wir nun
\[L(s,\chi)=\prod_{\mathfrak{p}}(1-\chi(\mathfrak{p})n(\mathfrak{p})^{-s})^{-1}=\sum_{\mathfrak{a}}\frac{\chi(\mathfrak{a})}{N(\mathfrak{a})^{s}}\Sic{7}.\]
Hier ist das Produkt über \emph{alle} Primideale \(\mathfrak{p}\) in \(k\), und die Summe über alle Ideale \(\mathfrak{a}\) aus \(k\) zu erstrecken. Ist \(\chi\) der Hauptcharakter (der für alle Klassen gleich 1 ist), so ist das zugehörige \(L=\zeta_k(s)\). Nunmehr sei \(\mathfrak{q}\) ein Ausnahme-Primideal in \(k\). Es zerfalle in \(K\) in \(e_1\) verschiedene Faktoren vom Relativgrad \(f_1\). Die in \Go{or-eq-58-1}{(1)} von diesen Faktoren herrührenden Bestandteile haben dann die Form
\[(1-n(\mathfrak{q})^{-f_1s})^{-e_1},\]
die entsprechenden in den \(L(s,\chi)\) vorkommenden Faktoren sind
\[(1-n(\mathfrak{q})^{-fs})^{-e}.\]
Hierbei ist \(ef=e_1f_1\), sofern \(\mathfrak{q}\) nicht in der Relativdiskriminante aufgeht. So ergibt sich
\[\EqKey{or-eq-59-3}\zeta_K(s)=\varphi(s)\prod_{\chi}L(s,\chi), \tag{3}\]
worin
\[\EqKey{or-eq-59-4}\varphi(s)=\prod_{\mathfrak{q}}\frac{(1-n(\mathfrak{q})^{-fs})^{e}}{(1-n(\mathfrak{q})^{-f_1s})^{e_1}}. \tag{4}\]
Hier ist das Produkt über die endlich vielen Ausnahme-Ideale \(\mathfrak{q}\) zu erstrecken. Nun gilt, wie bekannt\Fn{Vgl. etwa Epstein, Zur Theorie allgemeiner Zetafunktionen. Math. Ann. Bd. 63 (1907). Natürlich folgt das auch aus meinen allgemeineren Sätzen.}, für jedes \(L(s,\chi)\) der Satz:
\[(2^{-1}\pi^{-1}\sqrt{|d|})^{s}\Gamma(s)L(s,\chi)\]
ändert sich nicht, wenn man \(s\) durch \(1-s\) und \(\chi\) durch \(\chi^{-1}\) ersetzt. Andrerseits habe ich gezeigt\Fn{Vgl. meine vorstehende Arbeit.}: auch die Funktion
\NFolio{HE17b}{94}\[(2^{-h}\pi^{-h}\sqrt{|D|})^{s}\Gamma(s)^{h}\zeta_K(s)\]
bleibt bei Vertauschung von \(s\) mit \(1-s\) ungeändert. (\(D\) ist die Diskriminante von \(K\)). Denn \(K\) ist total imaginär und hat den Grad \(2h\). In Verbindung mit \Go{or-eq-59-3}{(3)} ergibt sich daher:
\[\varphi(s)\left(\frac{\sqrt{|d|}^{h}}{\sqrt{|D|}}\right)^{-s}\]
ändert sich ebenfalls nicht, wenn man \(s\) durch \(1-s\) ersetzt. Die Betrachtung der Nullstellen und Pole von \(\varphi(s)\) lehrt unmittelbar, daß das nur möglich ist, wenn \(\varphi\) und die Klammergröße von \(s\) unabhängig sind, also
\[\begin{gathered} \varphi(s)=1, \\ |D|=|d|^{h}. \end{gathered}\]
Die zweite Gleichung sagt aber, wenn wir die bekannten Sätze über die Diskriminanten benutzen --- aus, daß \(K\) in bezug auf \(k\) die Relativdiskriminante 1 hat.

Ferner folgt aus \(\varphi(s)=1\), daß die Faktoren in \Go{or-eq-59-4}{(4)}, welche denselben Wert \(n(\mathfrak{q})\) haben, für sich gleich 1 sein müssen. Es ist also
\[\EqKey{or-eq-60-5}(1-n(\mathfrak{q})^{-fs})^{e}=(1-n(\mathfrak{q})^{-f_1s})^{e_1}, \tag{5}\]
wenn nur \emph{ein} Ausnahmeprimideal \(\mathfrak{q}\) existiert, dessen Norm \(=n(\mathfrak{q})\) ist; oder
\[\EqKey{or-eq-60-6}(1-n(\mathfrak{q})^{-fs})^{2e}=(1-n(\mathfrak{q})^{-f_1s})^{e_1}(1-n(\mathfrak{q})^{-f_1's})^{e_1'}, \tag{6}\]
wenn zwei verschiedene Ausnahmeprimideale \(\mathfrak{q}\) und \(\mathfrak{q}'\) mit derselben Norm existieren, wobei die Exponenten \(e_1\) und \(e_1'\) für beide Ideale ersichtlich den gleichen Wert haben, weil \(K\) ein absolut Galoisscher Körper ist. Die Gleichung \Go{or-eq-60-5}{(5)} kann, wie man durch Betrachtung der Nullstellen wieder erkennt, nur stattfinden, wenn
\[f=f_1,\quad e=e_1\]
ist, d. h. \(\mathfrak{q}\) muß doch dem Zerlegungsgesetz 2) folgen. Ebenso kann \Go{or-eq-60-6}{(6)} nur stattfinden, wenn
\[f_1=f_1'=f,\quad 2e=e_1+e_1'.\]
Da aber
\[h=e_1f_1=e_1'f_1'=ef,\]
so ist \(e_1=e_1'=e\) und \(\mathfrak{q}\) ist wieder kein Ausnahme-Ideal.

Damit ist der Beweis der Behauptung erbracht. Naturgemäß lassen sich aus der \(\zeta\)-Funktion eines Körpers die Zerlegungsgesetze \NFolio{HE17b}{95}der Primideale im allgemeinen nicht \emph{eindeutig} ableiten, nur im Falle eines absolut-Galoisschen Körpers ist dies möglich. Deshalb ist diese Methode noch unverändert anwendbar auf die Ringklassenkörper, dagegen nicht mehr auf die Teilungskörper, weil diese keine Galoisschen Körper zu sein brauchen. Hier müssen noch einige zahlentheoretische Überlegungen hinzutreten.

Wie man sieht, ist der Beweis außerordentlich einfach. Man kann sagen, daß die Zerlegungsgesetze und die Sätze über die Faktoren der Relativdiskriminante der höheren Klassenkörper vielleicht ihren kürzesten und vollständigsten Ausdruck in dem Satze finden, daß für alle diese relativ-Abelschen Zahlkörper stets die Beziehung
\[\zeta_K(s)=\prod_{\chi}L(s,\chi)\]
besteht, wo das Charakterensystem aus dem vollständigen System eigentlicher Charaktere nach allen Teilern des zugehörigen Führers besteht.

\Right{Basel, Januar 1917.}
\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. L-Funktionen und Primzahlsatz (1917)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~299--318}
\PaperTitle{\NFolio{HE17c}{299}Über die \(L\)-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper.}
\Center{Von}
\Center{E. Hecke in Basel.}
\Center{Vorgelegt von E. Landau in der Sitzung vom 9. Juni 1917.}
In einer kürzlich erschienenen Arbeit\Fn{Über die Zetafunktion beliebiger algebraischer Zahlkörper. Diese Nachrichten 1917 (Sitzung vom 23. Dez. 1916).} habe ich gezeigt, daß die Dirichlet-Dedekindsche Funktion \(\zeta_k(s)\) eines beliebigen algebraischen Zahlkörpers die Eigenschaft hat: \((s-1)\zeta_k(s)\) ist eine ganze transzendente Funktion und genügt einer gewissen Funktionalgleichung. Im folgenden übertrage ich die dort angewendete Methode auf diejenigen Funktionen, welche in einem beliebigen Zahlkörper den bekannten \(L\)-Funktionen entsprechen, wobei für \(\mathfrak{R}(s)>1\)
\[L(s)=\sum_{n=1}^{\infty}\chi(n)n^{-s}\]
und \(\chi\) ein Charakter nach einem ganzzahligen Modul ist.

Die Fortsetzbarkeit der allgemeinen \(L\)-Funktionen wird in höchst einfacher Weise, ebenso wie die von \(\zeta_k(s)\), durch eine Transformationsformel gewisser Thetafunktionen bewiesen. Durch die bekannten Methoden gewinne ich hieraus den Beweis für die allgemeinste Formulierung des Satzes von Dirichlet über die Primzahlen einer arithmetischen Reihe, nämlich:

\emph{Sei \(\mathfrak{f}\) ein Ideal eines algebraischen Zahlkörpers, \(\mathfrak{r}\) ein beliebiges zu \(\mathfrak{f}\) primes Ideal. Dann gibt es in der durch \(\mathfrak{r}^{-1}\) bestimmten Idealklasse\Fn{Ich führe den Beweis nur für den weiteren Äquivalenzbegriff durch.} unendlich viele Primideale \(\mathfrak{p}\), derart, daß die Zahl}
\[\xi=\mathfrak{p}\mathfrak{r}\]
\emph{nach dem Modul \(\mathfrak{f}\) einer Einheit kongruent ist.}

\NFolio{HE17c}{300}Nimmt man \(\mathfrak{r}\) gleich einem zu \(\mathfrak{f}\) primen Hauptideal, so gibt es also unendlich viele Primzahlen \(\pi\) im Körper, welche der Kongruenz
\[\pi\equiv\varrho\Mod{\mathfrak{f}}\]
genügen.

Für diesen Satz braucht man nur die Fortsetzbarkeit der \(L\), nicht die Funktionalgleichung. Ich gebe in einer anderen Arbeit aber eine Anwendung dieser Funktionalgleichung auf die Teilungskörper der elliptischen Funktionen, und entwickele daher hier auch gleich diese Gleichung, deren Beweis zwar prinzipiell sehr einfach ist, aber eine Reihe formaler Überlegungen erfordert.

\Head{\SecKey{3-s1}\HeadMark{3-h72}{§ 1. Hilfssätze über algebraische Körper}§ 1.\NL Hilfssätze über algebraische Körper\Fn{Vgl. zu diesem Paragraphen die oben zitierte Arbeit, wo sich noch nähere Angaben finden.}.}
Es sei \(k\) ein algebraischer Zahlkörper vom Grade \(n\). Die konjugierten Körper und Zahlen unterscheiden wir durch obere Indizes. Wir legen den gewöhnlichen (weiteren) Äquivalenzbegriff zu Grunde, wonach zwei Ideale äquivalent sind, wenn ihr Quotient gleich einer Körperzahl ist. Wir betrachten Kongruenzen nach ganzen und nach gebrochenen Idealen. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei Ideale, so verstehen wir unter dem Ideal \(\mathfrak{j}=\frac{\mathfrak{a}}{\mathfrak{b}}\) die Gesamtheit der Zahlen \(\mu\), wofür \(\frac{\mathfrak{b}}{\mathfrak{a}}(\mu)\) ein ganzes Ideal ist, und setzen die rationale Zahl
\[\frac{N(\mathfrak{a})}{N(\mathfrak{b})}=N(\mathfrak{j}).\]

Jedes Ideal \(\mathfrak{j}\) hat eine Basis. Das Quadrat der Determinante, die aus den Basiszahlen und ihren Konjugierten gebildet ist, hat den Betrag \(d.N^{2}(\mathfrak{j})\), wenn \(d\) der absolute Betrag der Körperdiskriminante ist. Die Kongruenz
\[\mu_1\equiv\mu_2\Mod{\mathfrak{j}}\]
soll besagen, daß \(\mu_1-\mu_2\) eine Zahl aus \(\mathfrak{j}\) ist. Von grundlegender Bedeutung ist der folgende Satz\Fn{Herr \Sp{Landau} hat mich darauf aufmerksam gemacht, daß dieser zuerst von \emph{Landsberg} (Math. Ann. Bd. 50) ausgesprochene, aber dort recht kompliziert begründete Satz sich fast unmittelbar aus der Theorie von \emph{Dedekind} ergibt und deshalb richtig als Dedekindscher Satz zu bezeichnen ist. (Über die Diskriminanten endlicher Körper, Abh. d. Ges. d. Wiss. zu Göttingen, Bd. 29 [1882]).}:

\NFolio{HE17c}{301}Es sei \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) die Basis eines beliebigen Ideals \(\mathfrak{a}\). Betrachten wir die zu der Matrix
\[A=\begin{pmatrix} \alpha_1^{(1)} & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)} & \alpha_2^{(2)} & \ldots & \alpha_n^{(2)} \\ \hdotsfor{4} \\ \alpha_1^{(n)} & & \ldots & \alpha_n^{(n)} \end{pmatrix}\]
reziproke Matrix
\[A^{-1}=\begin{pmatrix} \mathrm{A}_1^{(1)} & \mathrm{A}_1^{(2)} & \ldots & \mathrm{A}_1^{(n)} \\ \mathrm{A}_2^{(1)} & \mathrm{A}_2^{(2)} & \ldots & \mathrm{A}_2^{(n)} \\ \hdotsfor{4} \\ \mathrm{A}_n^{(1)} & \mathrm{A}_n^{(2)} & \ldots & \mathrm{A}_n^{(n)} \end{pmatrix},\]
so sind die Zahlen
\[\mathrm{A}_1^{(1)},\quad \mathrm{A}_2^{(1)},\quad \ldots\quad \mathrm{A}_n^{(1)}\]
der ersten Spalte die Basiszahlen des Ideals \(\frac{1}{\mathfrak{a}\mathfrak{d}}\), wobei \(\mathfrak{d}\) die Differente des Körpers \(k=k^{(1)}\) bedeutet.

Hieraus folgt: Ist \(\eta\) eine ganze oder gebrochene Zahl aus \(k\), deren Nenner in der Differente \(\mathfrak{d}\) aufgeht, so ist die Spur von \(\eta\) eine ganze Zahl.

Setzen wir nämlich:
\[\xi^{(p)}=\sum_{r=1}^{n}m_r\alpha_r^{(p)},\quad p=1,\ldots n,\]
so wird wegen
\[\begin{gathered} \sum_{p=1}^{n}\mathrm{A}_q^{(p)}\alpha_r^{(p)}=\delta_{qr} \\ \sum_{p=1}^{n}\mathrm{A}_q^{(p)}\xi^{(p)}=m_q,\quad q=1,\ldots n. \end{gathered}\]

Nehmen wir nun das Ideal \(\mathfrak{a}=1\), so durchläuft \(\xi=\xi^{(1)}\) alle ganzen Zahlen aus \(k\), wenn die \(m_r\) alle ganzen rationalen Zahlen durchlaufen. Die letzte Gleichung sagt also dann aus, daß die Spur jeder Zahl des Ideals \(\frac{1}{\mathfrak{d}}\) eine ganze Zahl ist.

Die Spur einer Zahl \(\omega\) bezeichnen wir mit
\[S(\omega)=\omega^{(1)}+\omega^{(2)}+\cdots\omega^{(n)}.\]

Wir führen jetzt die bekannte Klasseneinteilung aller Ideale nach einem Modul \(\mathfrak{f}\) ein, der ein \Sp{ganzes} Ideal sein soll. Zwei \NFolio{HE17c}{302}zu \(\mathfrak{f}\) prime ganze Ideale \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) heißen äquivalent \(\mkern-8mu\mo{\mathfrak{f}}\), wenn es ein ganzes zu \(\mathfrak{f}\) primes Ideal \(\mathfrak{a}\) gibt, derart, daß
\[\mathfrak{a}\mathfrak{m}_1=(\alpha_1),\quad \mathfrak{a}\mathfrak{m}_2=(\alpha_2)\]
Hauptideale werden und
\[\alpha_1\equiv\alpha_2\Mod{\mathfrak{f}}.\]

Die Gesamtheit aller zu einem bestimmten Ideal \(\mkern-8mu\mo{\mathfrak{f}}\) äquivalenten Ideale bilden eine „Klasse \(\mkern-8mu\mo{\mathfrak{f}}\)“. (Unter „Klasse“ schlechthin verstehen wir auch weiterhin nur die Idealklassen im alten Sinn). Jedes ganze Ideal, welches zu \(\mathfrak{f}\) prim ist, gehört genau einer Klasse \(\mkern-8mu\mo{\mathfrak{f}}\) an.

Die Gesamtheit der Klassen \(\mkern-8mu\mo{\mathfrak{f}}\) läßt sich offenbar bei der Zusammensetzung durch gewöhnliche Multiplikation als eine Abelsche Gruppe auffassen. Die Hauptklasse oder Einheitsklasse \(\mkern-8mu\mo{\mathfrak{f}}\) besteht aus denjenigen Hauptidealen \((\alpha)\), wo
\[\alpha\equiv\text{ Einheit }\Mod{\mathfrak{f}}\]
ist. Der Grad der Gruppe ist
\[h(\mathfrak{f})=\frac{1}{w(\mathfrak{f})}h.\varphi(\mathfrak{f}).\]
Hierin ist \(h\) die Klassenzahl von \(k\), \(w(\mathfrak{f})\) ist die Anzahl der Einheiten in \(k\), welche inkongruent \(\mkern-8mu\mo{\mathfrak{f}}\) sind, und \(\varphi(\mathfrak{f})\) ist die Anzahl der inkongruenten Restklassen \(\mkern-8mu\mo{\mathfrak{f}}\), die zu \(\mathfrak{f}\) prim sind.

Äquivalenz \(\mkern-8mu\mo{\mathfrak{f}}\) bezeichnen wir durch \(\sim\Mod{\mathfrak{f}}\).

Auf gebrochene Ideale, deren Zähler und Nenner zu \(\mathfrak{f}\) prim ist, überträgt man den Äquivalenzbegriff so:
\[\frac{\mathfrak{a}_1}{\mathfrak{b}_1}\sim\frac{\mathfrak{a}_2}{\mathfrak{b}_2}\Mod{\mathfrak{f}},\]
wenn
\[\mathfrak{b}_2\mathfrak{a}_1\sim\mathfrak{a}_1\mathfrak{b}_2\Sic{8}\Mod{\mathfrak{f}}.\]

Es seien jetzt \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(w(\mathfrak{f})\) inkongruente Einheiten \(\mkern-8mu\mo{\mathfrak{f}}\). Ferner \(\mathfrak{m}_1\), \(\mathfrak{m}_2\), \(\ldots\) ein vollständiges System \(\mkern-8mu\mo{\mathfrak{f}}\) nicht äquivalenter ganzer Ideale, welche in einer festen Klasse liegen. Es gibt dann also ein Ideal \(\mathfrak{a}\), sodaß
\[\mathfrak{a}\mathfrak{m}_1=\mu_1,\quad \mathfrak{a}\mathfrak{m}_2=\mu_2\ldots\]
Zahlen aus \(k\) sind. Ihre Anzahl ist \(\frac{\varphi(\mathfrak{f})}{w(\mathfrak{f})}\). Wir bilden jetzt die \(\varphi(\mathfrak{f})\) Zahlen, welche entstehen, wenn man die \(\mu\) mit den \(w(\mathfrak{f})\) Einheiten \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) multipliziert. Derartige \(\varphi(\mathfrak{f})\) Zahlen nennen wir \NFolio{HE17c}{303}ein \emph{vollständiges Restsystem von Zahlen \(\mkern-8mu\mo{\mathfrak{f}}\), das durch \(\mathfrak{a}\) teilbar ist} und bezeichnen es zur Abkürzung mit
\[R(\mathfrak{a};\mo{\mathfrak{f}}).\]
Hierbei darf \(\mathfrak{a}\) ganz oder gebrochen sein, auch mit \(\mathfrak{f}\) gemeinsame Teiler besitzen. \(R\) hat also folgende Eigenschaften:

Es besteht aus \(\varphi(\mathfrak{f})\) durch \(\mathfrak{a}\) teilbaren Zahlen, die sich so anordnen lassen:
\[\begin{array}{ll} \varepsilon_1\mu_1, & \varepsilon_1\mu_2\ldots \\ \varepsilon_2\mu_1, & \varepsilon_2\mu_2\ldots \\ \varepsilon_3\mu_1, & \varepsilon_3\mu_2\ldots \\ \hdotsfor{2} \\ \varepsilon_{w(\mathfrak{f})}\mu_1 & \ldots \end{array}\]
und jedes zu \(\mathfrak{f}\) prime Ideal aus der Idealklasse \(\mathfrak{a}^{-1}\) ist mit einem Ideal \(\mu\mathfrak{a}^{-1}\) äquivalent \(\mkern-8mu\mo{\mathfrak{f}}\).

\Head{\SecKey{3-s2}\HeadMark{3-h87}{§ 2. Charaktere mod. f}§ 2.\NL Charaktere \(\mkern-8mu\mo{\mathfrak{f}}\).}
Nunmehr sei \(\chi\) ein Charakter der durch \(\mathfrak{f}\) bestimmten Abelschen Gruppe. Jedem zu \(\mathfrak{f}\) primen Ideal \(\mathfrak{j}\) ist dann eine Einheitswurzel \(\chi(\mathfrak{j})\) zugeordnet, die denselben Wert hat für alle Ideale, die mit \(\mathfrak{j}\) \(\mkern-8mu\mo{\mathfrak{f}}\) äquivalent sind. Falls \(\mathfrak{j}\) nicht prim zu \(\mathfrak{f}\) ist, definieren wir noch \(\chi(\mathfrak{j})=0\) und stets \(\chi(o\Sic{9})=0\).

Weiterhin sei \(\mathfrak{f}\neq 1\). Unter \(\mathfrak{c}\) verstehen wir ein festes ganzes Ideal derart, daß
\[\mathfrak{c}\mathfrak{f}=\omega\]
eine Zahl ist; \(\mathfrak{a}\) sei ein beliebiges Ideal und
\[\lambda=\frac{\mathfrak{l}}{\mathfrak{a}\mathfrak{d}}\]
eine Zahl, \(\mathfrak{l}\) ein ganzes Ideal. Dann betrachten wir folgende Summe:
\[F(\lambda)=\sum_{\mu}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)e^{2\pi iS\left(\frac{\mu\lambda}{\omega}\right)}\quad (\mu\sim R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})).\]

Wie in der Klammer angedeutet, soll \(\mu\) ein \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\) durchlaufen. Diese Zahl \(F(\lambda)\) entspricht den Wurzelzahlen aus der Theorie der Kreiskörper.

\NFolio{HE17c}{304}Zunächst hängt \(F(\lambda)\) nicht von den individuellen Repräsentanten \(\mu\) ab, sondern ist für alle Systeme \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\) dasselbe. Setzt man nämlich erstens in dem Exponenten \(\eta\mu\) an Stelle von \(\mu\), wo \(\eta\) eine beliebige Einheit ist, so wird für jede der \(w(\mathfrak{f})\)-Einheiten \(\varepsilon_i\)
\[\eta\varepsilon_i\equiv\varepsilon_{i'}\Mod{\mathfrak{f}}\]
und
\[S\left(\frac{\eta\varepsilon_i\mu\lambda}{\omega}\right)=S\left(\frac{\varepsilon_{i'}\mu\lambda}{\omega}\right)+S\left((\eta\varepsilon_i-\varepsilon_{i'})\frac{\mu\lambda}{\omega}\right).\]
Die zweite Zahl rechts ist aber offenbar eine Zahl des Ideals \(\frac{1}{\mathfrak{d}}\), deren Spur wegen des Dedekindschen Satzes eine ganze rationale Zahl ist, und diese kommt bei der Exponentialfunktion nicht in Betracht. Wird nun über die Einheiten \(\varepsilon_i\) summiert, so durchläuft \(\varepsilon_{i'}\) genau dieselben Einheiten, und es kommen also wieder in \(\Sigma\) genau dieselben Glieder vor.

Ersetzen wir zweitens in \(\mu=\mathfrak{m}\mathfrak{a}\mathfrak{c}\) \(\mathfrak{m}\) durch ein \(\mkern-8mu\mo{\mathfrak{f}}\) äquivalentes ganzes Ideal \(\mathfrak{n}\), so können wir setzen:
\[\nu=\mathfrak{n}\mathfrak{a}\mathfrak{c}\]
und
\[\mu\equiv\nu\Mod{\mathfrak{f}\mathfrak{a}\mathfrak{c}}\]
und aus demselben Grunde wie oben ändert sich nichts.

Ferner hängt \(F(\lambda)\) offenbar nicht von \(\lambda\) selbst, sondern nur von dem \emph{Ideal} \(\mathfrak{l}\) ab, da die Ersetzung von \(\mu\) durch \(\mu\eta\), die ja nichts ändert, auf dasselbe herauskommt, als wenn man \(\lambda\) durch \(\eta\lambda\) ersetzt. Endlich hängt \(F(\lambda)\) nur ab von der Klasse, welcher \(\mathfrak{l}\) \(\mkern-8mu\mo{\mathfrak{f}}\) angehört in folgendem Sinne: Wenn ein zu \(\mathfrak{f}\) primes Ideal \(\mathfrak{q}\) existiert, sodaß
\[\mathfrak{q}\mathfrak{l}_1=\gamma_1\quad \mathfrak{q}\mathfrak{l}_2=\gamma_2\]
und
\[\gamma_1\equiv\gamma_2\Mod{\mathfrak{f}},\]
(also, wenn die Ideale zu \(\mathfrak{f}\) prim sind, \(\mathfrak{l}_1\sim\mathfrak{l}_2\Mod{\mathfrak{f}}\)), so ist offenbar
\[F(\lambda_1)=F(\lambda_2),\]
wieder auf Grund des Dedekindschen Satzes.

Um diese Eigenschaften in der Bezeichnung auch zum Ausdruck zu bringen, können wir die Ideale \(\mathfrak{l}\), \(\mathfrak{m}\) selbst einführen, und ordnen jedem ganzen Ideal \(\mathfrak{l}\) folgende Größe zu:
\[F(\lambda)=G(\mathfrak{l})=\sum_{\mathfrak{m},\varepsilon_i}\chi(\mathfrak{m})e^{2\pi iS\left(\frac{\mathfrak{m}\mathfrak{l}}{\mathfrak{f}\mathfrak{d}}\right)}\] \NFolio{HE17c}{305}und darin ist die Summation also über irgend \(\frac{\varphi(\mathfrak{f})}{w(\mathfrak{f})}\) verschiedene ganzen\Sic{10} Ideale \(\mathfrak{m}\) zu erstrecken, die in der Idealklasse \(\frac{\mathfrak{f}\mathfrak{d}}{\mathfrak{l}}\) liegen und \(\mkern-8mu\mo{\mathfrak{f}}\) nicht äquivalent sind, und sodann noch über die Einheiten \(\varepsilon_i\).

Nun unterscheiden wir zwei Fälle:

1) \(\mathfrak{l}\) sei prim zu \(\mathfrak{f}\).

Dann sei \(\mathfrak{l}_1\) ein ganzes Ideal, wofür \(\mathfrak{l}_1\mathfrak{l}\sim 1\Mod{\mathfrak{f}}\). Setzen wir jetzt \(\mathfrak{n}\mathfrak{l}_1\) an Stelle von \(\mathfrak{m}\), so müssen wir \(\mathfrak{n}\) die \(\mkern-8mu\mo{\mathfrak{f}}\) nichtäquivalenten Ideale aus der Klasse \(\mathfrak{f}\mathfrak{d}\) durchlaufen lassen, und es ergibt sich:
\[G(\mathfrak{l})=\chi(\mathfrak{l}_1)\sum_{\mathfrak{n},\varepsilon_i}\chi(\mathfrak{n})e^{2\pi iS\left(\frac{\mathfrak{n}}{f\mathfrak{d}}\mathfrak{l}\mathfrak{l}_1\right)}\Sic{11}.\]
Wegen \(\mathfrak{l}_1\mathfrak{l}\sim 1\Mod{\mathfrak{f}}\) ist aber wieder die Summe von \(\mathfrak{l}\) ganz unabhängig und wir haben
\[\sum_{\mathfrak{n},\varepsilon_i}\chi(\mathfrak{n})e^{2\pi iS\left(\frac{\mathfrak{n}}{\mathfrak{f}\mathfrak{d}}\right)}=\sum_{\nu}\chi(\nu\cdot\mathfrak{f}\mathfrak{d})e^{2\pi iS(\nu)}=C(\chi),\]
worin nun \(\nu\) ein \(R\left(\frac{1}{\mathfrak{f}\mathfrak{d}};\mo{\mathfrak{f}}\right)\) durchläuft. Diese Zahl hängt außer von \(\mathfrak{f}\) nur von dem Charakter \(\chi\) ab, dagegen nicht von \(\mathfrak{l}\). Verstehen wir unter \(\overline{\chi}\) den zu \(\chi\) reziproken, d. h. den konjugiert-imaginären Wert von \(\chi\), so ist offenbar
\[\EqKey{or-eq-97-1}C(\chi)\text{ konjugiert imaginär zu }C(\overline{\chi}). \tag{1}\]

Wir haben also den Satz:

Ist \(\mathfrak{l}\) prim zu \(\mathfrak{f}\), so ist
\[\EqKey{or-eq-99-2}F\left(\frac{\mathfrak{l}}{\mathfrak{a}\mathfrak{d}}\right)=G(\mathfrak{l})=\overline{\chi}(\mathfrak{l})\cdot C(\chi). \tag{2}\]

2) Ist aber \(\mathfrak{l}\) nicht prim zu \(\mathfrak{f}\), so wollen wir über den Charakter \(\chi\) eine Voraussetzung machen. Wir unterscheiden in bekannter Weise zwischen eigentlichen und uneigentlichen Charakteren \(\mkern-8mu\mo{\mathfrak{f}}\). Ist nämlich \(\mathfrak{f}_1\) ein echter Teiler von \(\mathfrak{f}\) und hat der Charakter \(\chi(\mathfrak{j})\) für alle (zu \(\mathfrak{f}\) primen) Ideale, welche \(\mkern-8mu\mo{\mathfrak{f}_1}\) äquivalent sind, den gleichen Wert, so können wir \(\chi\) als Charakter \(\mkern-8mu\mo{\mathfrak{f}_1}\) betrachten. In diesem Fall nennen wir \(\chi\) einen uneigentlichen Charakter \(\mkern-8mu\mo{\mathfrak{f}}\).

Im andern Falle, wo also \(\chi\) kein Charakter nach einem echten \NFolio{HE17c}{306}Teiler von \(\mathfrak{f}\) ist, heißt \(\chi\) ein eigentlicher Charakter \(\mkern-8mu\mo{\mathfrak{f}}\). \(\mathfrak{f}\) ist bei dieser Unterscheidung immer von 1 verschieden angenommen. Wir zeigen nun:

\emph{Wenn \(\chi\) ein eigentlicher Charakter \(\mkern-8mu\mo{\mathfrak{f}}\) ist, so ist \(G(\mathfrak{l})=0\), sobald \(\mathfrak{l}\) zu \(\mathfrak{f}\) nicht prim ist.} D. h. die Formel \Go{or-eq-99-2}{(2)} gilt auch, wenn \(\mathfrak{l}\) mit \(\mathfrak{f}\) einen Teiler gemein hat, denn dann ist ja \(\overline{\chi}(\mathfrak{l})=0\).

Der Beweis ist wie im rationalen Körper zu führen: Sei \(\mathfrak{f}_1=(\mathfrak{f},\mathfrak{l})\). Nach Voraussetzung gibt es mindestens eine ganze Zahl \(\varrho\), sodaß:
\[\varrho\equiv\text{ Einheit }\Mod{\frac{\mathfrak{f}}{\mathfrak{f}_1}},\quad \varrho\not\equiv\text{ Einheit }\Mod{\mathfrak{f}},\quad \chi(\varrho)\neq 1.\]
Dann ist
\[\begin{aligned} G(\mathfrak{l})&=\sum_{\mu}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)e^{2\pi iS\left(\frac{\mu\lambda}{\omega}\right)}=\sum_{\mu}\chi\left(\frac{\mu\varrho}{\mathfrak{a}\mathfrak{c}}\right)e^{2\pi iS\left(\frac{\mu\varrho\lambda}{\omega}\right)} \\ &=\chi(\varrho)G(\varrho\mathfrak{l}). \end{aligned}\]
Andrerseits aber ist \(G(\varrho\mathfrak{l})=G(\mathfrak{l})\), weil \(\varrho\mathfrak{l}\) und \(\mathfrak{l}\) durch Multiplikation mit einem zu \(\mathfrak{f}\) primen Ideal in zwei Zahlen übergehen, die \(\mkern-8mu\mo{\mathfrak{f}}\) kongruent sind. Also muß wegen \(\chi(\varrho)\neq 1\) \(G(\mathfrak{l})=0\) sein.

\emph{Die Formel} \Go{or-eq-99-2}{(2)} \emph{gilt also für jeden eigentlichen Charakter und jedes ganze Ideal \(\mathfrak{l}\).}

Die Ausdrucksweise hätte sich bei diesen Fragen etwas vereinfachen lassen, wenn wir \(\mathfrak{a}\) als ganzes, zu \(\mathfrak{f}\) primes Ideal hätten annehmen können. Für die folgenden Anwendungen, wo \(\mathfrak{f}\) mit \(\mathfrak{d}\) auch gemeinsame Faktoren haben kann, wären diese Annahmen aber zu eng gewesen.

\Head{\SecKey{3-s3}\HeadMark{3-h106}{§ 3. Eine Thetaformel}§ 3.\NL Eine Thetaformel.}
Um die Thetaformel, auf welcher die Fortsetzbarkeit der \(L\)-Funktionen beruht, herleiten zu können, denken wir uns die konjugierten Körper \(k^{(1)}\), \(\ldots\) in eine bestimmte Reihenfolge gebracht. Es seien \(r_1\) reelle und \(2r_2\) imaginäre unter den \(n\) konjugierten Körpern \(k\) vorhanden; die reellen seien:
\[k^{(1)},\quad k^{(2)},\quad \ldots\quad k^{r_1}\Sic{12}:\]
sodann seien
\[k^{(r_1+1)},\quad k^{(r_1+2)},\quad \ldots\quad k^{(r_1+r_2)}\] \NFolio{HE17c}{307}imaginär und keine zwei der erzeugenden konjugierten Zahlen seien hierbei konjugiert imaginär, vielmehr sei immer
\[k^{(r_1+m)}\text{ konjugiert imaginär mit }k^{(r_1+r_2+m)}\text{ für }m=1,2,\ldots r_2.\]
Der gegebene Körper \(k\) ist also einer der \(k^{(p)}\) und die auf ihn bezüglichen Größen sollen weiterhin sowohl mit als auch ohne oberen Index bezeichnet werden. Wir ordnen ferner jedem Körper \(k^{(p)}\) eine positive reelle Variable \(t_p\) zu mit der Maßgabe, daß
\[\EqKey{or-eq-107-3}t_{r_1+m}=t_{r_1+r_2+m}\quad (m=1,2,\ldots r_2), \tag{3}\]
also konjugiert imaginäre Körper gleiche Variabelnwerte \(t\) erhalten. Es sind also unter ihnen \(r+1=r_1+r_2\) unabhängige Variable vorhanden.

Unter \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) verstehen wir die Basis eines Ideals \(\mathfrak{a}\) im Körper \(k\) und bilden mit den Zahlen aus \(\mathfrak{a}\)
\[\mu=m_1\alpha_1+m_2\alpha_2+\ldots m_n\alpha_n\]
die positiv definite quadratische Form:
\[\sum_{p=1}^{n}|\mu^{(p)}|^{2}t_p\]
der Größen \(m_1\), \(m_2\), \(\ldots\) \(m_n\). Mit dieser quadratischen Form als Exponent läßt sich eine \(n\)-fach unendliche Thetareihe bilden; unser Ziel ist die Herleitung einer Transformationsformel, welche man durch Spezialisierung auch aus der allgemeinen Transformationstheorie erhalten kann.

Ich setze der Vollständigkeit halber den Beweis hier noch auseinander. Die reelle Funktion der reellen Variabeln \(x_1\), \(x_2\), \(\ldots\) \(x_n\)
\[\EqKey{or-eq-109-4}f(x)=\sum_{\mu=0(\mathfrak{a})}\Sic{13}\exp\{-\pi\sum_{p=1}^{n}|\mu^{(p)}+u^{(p)}|^{2}t_p\}, \tag{4}\]
wobei zur Abkürzung steht:
\[\exp x=e^{x}\text{ und }u^{(p)}=\sum_{q=1}^{n}\alpha_q^{(p)}x_q,\]
ist offenbar nebst allen Ableitungen periodisch und läßt sich daher in eine Fouriersche Reihe
\[f=\sum_{m_1,\ldots m_n}g(m_1,m_2,\ldots m_n)e^{2\pi i\sum\limits_{q=1}^{n}m_qx_q} \tag{4a}\]
entwickeln. Dabei ist dann
\NFolio{HE17c}{308}\[\begin{gathered} g(m_1,\ldots m_n)=g((m))= \\ =\int\limits_{-\infty}^{+\infty}\cdots\int\exp\left\{-\pi\sum_{p=1}^{n}|\mu^{(p)}\Sic{14}|^{2}t_p-2\pi i\sum_{q=1}^{n}m_qx_q\right\}dx_1\ldots dx_n. \end{gathered}\]
Sei jetzt \(\sum\limits_{p,q=1}^{n}b_{pq}x_px_q\) eine positiv definite quadratische Form, \(B\) ihre Matrix. Um
\[\int\limits_{-\infty}\Sic{15}\cdots\int\exp\left\{-\pi\sum_{p,q}b_{pq}x_px_q-2\pi i\sum_{q}m_qx_q\right\}dx_1\ldots dx_n=J\]
zu berechnen, transformiere man die Form auf eine Quadratsumme, indem man setzt:
\[x_q=\sum_{r=1}^{n}l_{qr}y_r\quad q=1,\ldots n.\]
Ist \(L\) die Matrix dieser Transformation, so ist also:
\[L'BL=1\]
und der Integrand lautet, wenn \(|L|\) der Betrag der Determinante von \(L\) ist,
\[\begin{aligned} &|L|\exp\{-\pi\sum_{p}y_p^{2}-2\pi i\sum_{q,r}m_qy_rl_{qr}\}= \\ &|L|\exp\{-\pi\sum_{p}(y_p+i\sum_{q}m_ql_{qp})^{2}-\pi\sum_{p}(\sum_{q}m_ql_{qp})^{2}\}. \end{aligned}\]
Damit wird
\[\begin{aligned} J&=|L|\exp\{-\pi\sum_{p}(\sum_{q}m_ql_{qp})^{2}\}\int\limits_{-\infty}^{+\infty}\cdots\int\exp\{-\pi\sum_{p}(y_p+i\sum_{q}m_ql_{qp})^{2}\}dy_1\ldots dy_n \\ &=|L|\exp\{-\pi\sum_{p}(\sum_{q}m_ql_{qp})^{2}\}. \end{aligned}\]
Nun ist \(|L|=(\sqrt{|B|})^{-1}\); die quadratische Form in den \(m_q\), die hier auftritt, hat die Matrix \(LL'\); wegen
\[L'BL=1\text{ ist }B=L'^{-1}L^{-1},\quad LL'=B^{-1}.\]
Die quadratische Form im Exponenten von \(J\) ist also die zur ursprünglichen Form \(B\) reziproke Form.

In dem gesuchten Integral \(g((m))\) handelt es sich um die quadratische Form
\[\sum_{p}|\mu^{(p)}\Sic{16}|^{2}t_p=\sum_{p,q,r}x_rx_q\alpha_r^{(p)}\overline{\alpha}_q^{(p)}t_p.\] \NFolio{HE17c}{309}(Der Querstrich bedeutet die konjugiert imaginäre Größe). Wir wollen mit \(T\) die Matrix bezeichnen, die in der Hauptdiagonale die Elemente \(t_1\), \(t_2\), \(\ldots\) \(t_n\), sonst lauter Nullen hat. Der Koeffizient \(b_{rq}\) unserer Form hat den Wert:
\[b_{rq}=\frac{1}{2}(\sum_{p}t_p\alpha_r^{(p)}\overline{\alpha}_q^{(p)}+t_p\overline{\alpha}_r^{(p)}a_q^{(p)}\Sic{17})=\sum_{p}t_p\alpha_r^{(p)}\overline{\alpha}_q^{(p)}.\]
Daher läßt sich die Matrix \(B\) unter Benutzung von:
\[A=\begin{pmatrix} \alpha_1^{(1)} & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)} & \ldots & \ldots & \ldots \\ \hdotsfor{4} \\ \alpha_1^{(n)} & \ldots & \ldots & \alpha_n^{(n)} \end{pmatrix}\]
so schreiben:
\[B=A'T\overline{A}=\overline{A}'TA.\]
Folglich ist
\[B^{-1}=A^{-1}T^{-1}\overline{A'}^{-1}.\]
D. h. man erhält die Form \(B^{-1}\) aus \(B\), indem man statt der \(t_p\) die reziproken Werte und an Stelle des Ideals \(\mathfrak{a}\) das zur Matrix \(A'^{-1}\) gehörige Ideal setzt, welches nach den zitierten Sätzen gleich \(\frac{1}{\mathfrak{a}\mathfrak{d}}\) ist.

Endlich ist \(|B|=dN^{2}(\mathfrak{a}).t_1t_2\ldots t_n\). Damit wird
\[\EqKey{or-eq-111-5}g((m))=\frac{1}{\sqrt{dN^{2}(\mathfrak{a})t_1\ldots t_n}}\exp\left\{-\pi\sum_{p=1}^{n}\left|\sum_{q=1}^{n}\mathrm{A}_q^{(p)}m_q\right|^{2}\frac{1}{t_p}\right\} \tag{5}\]
und wegen \(x_q=\sum\limits_{p=1}^{n}\mathrm{A}_q^{(p)}u^{(p)}\) wird
\[\EqKey{or-eq-111-5a}\sum_{q=1}^{n}m_qx_q=\sum_{p=1}^{n}u^{(p)}\left(\sum_{q=1}^{n}m_q\mathrm{A}_q^{(p)}\right). \tag{5a}\]

Die sich aus \Go{or-eq-109-4}{(4)}, \Go{or-eq-111-5}{(5)}, \Go{or-eq-111-5a}{(5a)} ergebende Formel wollen wir nun gleich in etwas veränderter Schreibweise angeben, indem wir die Bezeichnungen der vorigen Paragraphen wieder aufnehmen.

Es sei \(\mathfrak{f}\) ein ganzes Ideal, \(\mathfrak{c}\) ein festes Ideal der Klasse \(\mathfrak{f}^{-1}\), also:
\[\mathfrak{c}\mathfrak{f}=\omega\]
eine Zahl. Nun setzen wir in den eben gefundenen Formeln erst
\[\mathfrak{a}\mathfrak{c}\mathfrak{f}\text{ an Stelle von }\mathfrak{a}\]
und dann:
\NFolio{HE17c}{310}\[\frac{t_p}{|\omega^{(p)}|}\frac{1}{\sqrt[n]{dN(\mathfrak{a}^{2}\mathfrak{c})}}\text{ an Stelle von }t_p.\]
Dabei bleibt die Bedingung \Go{or-eq-107-3}{(3)} bestehen. Endlich soll
\[\varrho\text{ eine Zahl aus }\mathfrak{a}\mathfrak{c}\text{ sein, }=\mathfrak{r}\mathfrak{a}\mathfrak{c}\]
also \(\mathfrak{r}\) ein ganzes Ideal, und
\[u^{(p)}=\varrho^{(p)}.\]
Zur Abkürzung setzen wir:
\[c=c(\mathfrak{a})=\frac{\pi}{\sqrt[n]{dN(\mathfrak{a}^{2}\mathfrak{c})}}.\]
Dann wird unser Ausdruck \Go{or-eq-109-4}{(4)}
\[\EqKey{or-eq-113-6}\Theta=\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{c}\mathfrak{f})}\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}+\varrho^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\} \tag{6}\]
und wir erhalten folgende Transformationsformel:
\[\EqKey{or-eq-113-7}\Theta=\frac{1}{\sqrt{N(\mathfrak{f})t_1\ldots t_n}}\sum_{\lambda\equiv 0\left(\frac{1}{\mathfrak{a}\mathfrak{d}}\right)}\exp\left\{-c'\sum_{p=1}^{n}\frac{|\lambda^{(p)}|^{2}}{|\omega^{(p)}|}\frac{1}{t_p}+2\pi iS\left(\frac{\lambda\varrho}{\omega}\right)\right\} \tag{7}\]
mit
\[c'=c\left(\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{c}}\right)=\frac{\pi}{\sqrt[n]{dN(\mathfrak{a}^{-2}\mathfrak{d}^{-2}\mathfrak{c}^{-1})}}.\]
Die Summation ist in allen Fällen über sämtliche Zahlen der betreffenden Ideale incl. 0 zu erstrecken.

Lassen wir in \Go{or-eq-113-7}{(7)} \(\varrho\) ein \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\) durchlaufen, so durchlaufen \(\mu+\varrho\) offenbar alle Zahlen des Ideals \(\mathfrak{a}\mathfrak{c}\), welche nach Division mit \(\mathfrak{a}\mathfrak{c}\) zu \(\mathfrak{f}\) prim sind.

Nun sei \(\mathfrak{f}\neq 1\) und \(\chi\) ein eigentlicher Charakter \(\mkern-8mu\mo{\mathfrak{f}}\). Wir multiplizieren \Go{or-eq-113-7}{(7)} mit \(\chi(\mathfrak{r})=\chi\left(\frac{\varrho}{\mathfrak{a}\mathfrak{c}}\right)\) und summieren über ein System \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\) für \(\varrho\). Diese Summe nennen wir
\[\EqKey{or-eq-115-8}\vartheta(t;\chi,\mathfrak{a})=\sum_{\varrho}\chi\left(\frac{\varrho}{\mathfrak{a}\mathfrak{c}}\right)\Theta=\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{c})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}. \tag{8}\]
Ihre Abhängigkeit von \(\mathfrak{c}\) und \(\mathfrak{f}\), die im folgenden fest bleiben, bringen wir in der Bezeichnung garnicht erst zum Ausdruck. \(c\) ist dabei die oben angegebene nur von \(\mathfrak{a}\) abhängige, von \(t\), \(\chi\) unabhängige Größe. Mit dieser Bezeichnung ergibt sich dann aus \Go{or-eq-113-7}{(7)} die fundamentale Transformationsformel:
\NFolio{HE17c}{311}\[\vartheta(t;\chi,\mathfrak{a})=\frac{C(\chi)}{\sqrt{N(\mathfrak{f})t_1t_2\ldots t_n}}\vartheta\left(\frac{1}{t};\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right). \tag{9}\]
Dabei haben wir die im vorigen Paragraphen untersuchten Summen und die für alle eigentlichen Charaktere \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\) gültige Formel \Go{or-eq-99-2}{(2)} benutzt. Setzen wir noch die von \(\mathfrak{a}\) unabhängige Größe
\[W(\chi)=\frac{C(\chi)}{\sqrt{N(\mathfrak{f})}},\]
so wird
\[\EqKey{or-eq-115-10}\vartheta(t;\chi,\mathfrak{a})=W(\chi)\frac{1}{\sqrt{t_1\ldots t_n}}\vartheta\left(\frac{1}{t};\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right), \tag{10}\]
woraus mit Benutzung von \Go{or-eq-97-1}{(1)} noch folgt, daß
\[|W(\chi)|=|W(\overline{\chi})|=1. \tag{11}\]
Die Gleichung \Go{or-eq-115-10}{(10)} gilt, um es noch einmal zu sagen, für jeden eigentlichen Charakter \(\mkern-8mu\mo{\mathfrak{f}}\) und jedes ganze oder gebrochene Ideal \(\mathfrak{a}\).

Ist dagegen \(\mathfrak{f}=1\), so definieren wir
\[\vartheta(t;\mathfrak{a})=\sum_{\mu\equiv 0(\mathfrak{a})}\exp\left\{-c\sum_{p=1}^{n}|\mu^{(p)}|^{2}t_p\right\} \tag{8a}\]
und erhalten aus \Go{or-eq-113-6}{(6)} und \Go{or-eq-113-7}{(7)} für \(\omega=1\), \(\varrho=0\) die Transformationsformel
\[\vartheta(t;\mathfrak{a})=\frac{1}{\sqrt{t_1t_2\ldots t_n}}\vartheta\left(\frac{1}{t};\frac{1}{\mathfrak{a}\mathfrak{d}}\right). \tag{10a}\]

\Head{\SecKey{3-s4}\HeadMark{3-h117}{§ 4. Die L-Funktionen und ihre Funktionalgleichung}§ 4.\NL Die L-Funktionen und ihre Funktionalgleichung.}
Es sei jetzt \(s\) eine komplexe Variable, deren reeller Teil \(\sigma>1\) ist. Für einen (eigentlichen oder uneigentlichen) Charakter \(\mkern-8mu\mo{\mathfrak{f}}\) ist dann
\[L(s,\chi)=\sum_{\mathfrak{r}}\frac{\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}, \tag{12}\]
summiert über alle ganzen Ideale \(\mathfrak{r}\) des Körpers \(k\), eine analytische Funktion von \(s\), welche auch die Produktdarstellung
\[\EqKey{or-eq-118-13}L(s,\chi)=\prod_{\mathfrak{p}}\frac{1}{1-\chi(\mathfrak{p})N(\mathfrak{p})^{-s}} \tag{13}\]
zuläßt, worin \(\mathfrak{p}\) alle Primideale des Körpers durchläuft. Ist \(\chi\) kein eigentlicher Charakter \(\mkern-8mu\mo{\mathfrak{f}}\), so ist er ein solcher \(\mkern-8mu\mo{\mathfrak{f}_1}\), \NFolio{HE17c}{312}wo \(\mathfrak{f}_1\) ein Teiler von \(\mathfrak{f}\) ist. D. h. es gibt einen eigentlichen Charakter \(\chi_1\) \(\mkern-8mu\mo{\mathfrak{f}_1}\), derart, daß für alle zu \(\mathfrak{f}\) primen Ideale \(\mathfrak{a}\)
\[\chi_1(\mathfrak{a})=\chi(\mathfrak{a})\]
ist, und diese Gleichung ist auch richtig, wenn \(\mathfrak{a}\) ein Ideal \(\neq 1\) ist, das gemeinsamer Teiler von \(\mathfrak{f}\), \(\mathfrak{f}_1\) ist, da \(\chi_1\) und \(\chi\) dann Null sind. Es unterscheiden sich in der Produktdarstellung \(L(s,\chi)\) und \(L(s,\chi_1)\) nur um die Faktoren, welche von den Primidealen \(\mathfrak{q}\) herrühren, welche in \(\mathfrak{f}\), aber nicht in \(\mathfrak{f}_1\) aufgehen und zwar wird
\[L(s,\chi)=\prod_{\mathfrak{q}|\mathfrak{f}}(1-\chi_1(\mathfrak{q})N(\mathfrak{q})^{-s})L(s,\chi_1). \tag{14}\]

Das Produkt ist über die endlich vielen Primideale \(\mathfrak{q}\) zu erstrecken, die in \(\mathfrak{f}\) aufgehen.

Es genügt also, die analytische Natur der Funktionen \(L\) nur für eigentliche Charaktere \(\chi\) nach einem Modul \(\mathfrak{f}\) zu untersuchen.

Von jetzt ab sei daher in diesem Paragraphen
\[\chi\text{ ein eigentlicher Charakter }\mo{\mathfrak{f}},\text{ wenn }\mathfrak{f}\neq 1.\]
Die Summe \(L(s,\chi)\) zerfällt nun in Partialsummen über die Ideale \(\mathfrak{r}\) der einzelnen Idealklassen. Wir setzen für \(\mathfrak{f}\neq 1\), wenn wieder \(\mathfrak{c}\mathfrak{f}=\omega\),
\[\zeta(s;\chi,\mathfrak{a})=\sum_{\mathfrak{r}\mathfrak{a}\mathfrak{c}\sim 1}\frac{\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}=N(\mathfrak{a}\mathfrak{c})^{s}\sum_{\substack{\mu\equiv 0(\mathfrak{a}\mathfrak{c}) \\ (\mu)}}\frac{\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)}{N(\mu)^{s}}. \tag{15}\]
Das ist die Summe, welche der Idealklasse
\[\mathfrak{a}^{-1}\mathfrak{c}^{-1}\]
entspricht; \(\mathfrak{a}\) ist ein ganzes oder gebrochenes Hilfsideal und die letzte Summe ist über die verschiedenen nicht assoziierten Zahlen des Ideals \(\mathfrak{a}\mathfrak{c}\) excl. 0 zu erstrecken. \(\zeta\) hängt nicht von \(\mathfrak{a}\) selbst, sondern nur von der Klasse von \(\mathfrak{a}\) ab. Entsprechend für \(\mathfrak{f}=1\)
\[\zeta(s;\mathfrak{a})=\sum_{\mathfrak{r}\mathfrak{a}\sim 1}\frac{1}{N(\mathfrak{r})^{s}}. \tag{15a}\]

Nun setzen wir für reelle Körper \(k^{(p)}\)
\[\frac{c^{-\frac{s}{2}}|\omega^{(p)}|^{\frac{s}{2}}}{|\mu^{(p)}|^{s}}=\frac{1}{\Gamma\left(\frac{s}{2}\right)}\int\limits_{0}^{\infty}\exp\left\{-c\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}t^{\frac{s}{2}-1}\Sic{18}dt_p\quad p=1,2\ldots r_1;\]
für imaginäre Körper \(k^{(p)}\):
\NFolio{HE17c}{313}\[\begin{gathered} \frac{2^{-s}c^{-s}|\omega^{(p)}|^{s}}{(\mu^{(p)}\overline{\mu}^{(p)})^{s}}= \\ =\frac{1}{\Gamma(s)}\int\limits_{0}^{\infty}\exp\left\{-2c\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}t_p^{s-1}dt_p\quad p=r_1+1,\ldots r_1+r_2=r+1 \end{gathered}\]
und indem wir das Produkt dieser \(r+1\)-Größen bilden:
\[\begin{gathered} \frac{N(\omega)^{\frac{s}{2}}c^{-\frac{ns}{2}}2^{-r_2s}}{|N(\mu)|_s}\Sic{19}= \\ \frac{1}{\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_1}}\Sic{20}\int\limits_{0}^{\infty}\cdots\int\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}(t_1t_2\ldots t_n)^{\frac{s}{2}}\frac{dt_1dt_2\ldots dt_{r+1}}{t_1t_2\ldots t_{r+1}}. \end{gathered} \tag{16}\]
\(c\) und \(\omega\) haben die frühere Bedeutung, vermöge der die linke Seite den Wert
\[\frac{N(\mathfrak{a}\mathfrak{c})^{s}}{N(\mu)^{s}}[d.N(\mathfrak{f})\pi^{-n}2^{-2r_2}]^{\frac{s}{2}}\]
erhält. Führen wir die Funktion
\[\mathrm{Z}(s;\chi,\mathfrak{a})=\zeta(s;\chi,\mathfrak{a})[dN(\mathfrak{f})\pi^{-n}2^{-2r_2}]^{\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2} \tag{17}\]
und entsprechend für \(\mathfrak{f}=1\)
\[\mathrm{Z}(s,\mathfrak{a})=\zeta(s;\mathfrak{a})[d\pi^{-n}2^{-2r_2}]^{\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2} \tag{17a}\]
ein, so ergibt sich also
\[\EqKey{or-eq-122-18}\begin{gathered} \mathrm{Z}(s;\chi,\mathfrak{a})= \\ \int\limits_{0}^{\infty}\cdots\int\sum_{(\mu)\equiv 0(\mathfrak{a}\mathfrak{c})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}\Sic{21}t_1\ldots t_n)^{\frac{s}{2}}\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \end{gathered} \tag{18}\]
Um von hier auf die Thetareihe \Go{or-eq-115-8}{(8)} zu kommen, bei der über \emph{alle} Zahlen \(\mu\) des Ideals \(\mathfrak{a}\mathfrak{c}\) summiert wird, führen wir ein System von Grundeinheiten des Körpers \(k\) ein, etwa \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_r\). Ist dann
\[\EqKey{or-eq-122-19}\eta=\eta_1^{a_1}\eta_2^{a_2}\ldots\eta_r^{a_r}\quad a_1,a_2,\ldots=0,\pm 1,\pm 2,\ldots \tag{19}\]
eine Einheit dieser Gruppe und führen wir die Substitution
\[\EqKey{or-eq-122-20}t_p=|\eta^{(p)}|^{2}t_p'\quad p=1,\ldots n \tag{20}\]
aus, wobei die Relationen \Go{or-eq-107-3}{(3)} erfüllt bleiben auch für die \(t'\), so hat das denselben Erfolg, als wenn wir unter dem Integralzeichen \NFolio{HE17c}{314}\(\mu\) durch die assoziierte Zahl \(\eta\mu\) ersetzen. In dem Raume der positiven Variabeln \(t_1\), \(t_2\), \(\ldots\) \(t_r\Sic{22}\) besitzt nun die durch \Go{or-eq-122-19}{(19)}, \Go{or-eq-122-20}{(20)} definierte Gruppe von linearen Transformationen bekanntlich einen Fundamentalbereich. Nennen wir ein bestimmt ausgewähltes Exemplar derselben \(B\), so liefert offenbar die Integration über \(B\) und die Summation über die Zahlen \(\mu\) und die nach der Gruppe äquivalenten Zahlen \(\eta\mu\) dasselbe Resultat wie die Integration und Summation in \Go{or-eq-122-18}{(18)}. Berücksichtigen wir endlich noch die \(w\) in \(k\) vorhandenen Einheitswurzeln, die ja nebst ihren konjugierten den Betrag 1 haben, so folgt wegen \Go{or-eq-115-8}{(8)}
\[wG\Sic{23}(s;\chi,\mathfrak{a})=\int\limits_{(B)}\cdots\int\vartheta(t;\chi,\mathfrak{a})(t_1\ldots t_n)^{\frac{s}{2}}\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \tag{21}\]

Wir teilen jetzt den Integrationsbereich \(B\) in zwei Teile:
\[B_1,\text{ wo }t_1t_2\ldots t_n>1\]
und
\[B_2,\text{ wo }t_1t_2\ldots t_n<1.\]
In dem Integral über \(B_2\) führen wir \(\frac{1}{t_p}\) an Stelle von \(t_p\) ein; dadurch geht bei unserer Auswahl von \(B\), wie wir nachher gleich zeigen wollen, \(B_2\) in \(B_1\) über und die Heranziehung der Formel \Go{or-eq-115-10}{(10)} liefert uns endlich das Ergebnis:
\[\begin{gathered} w\mathrm{Z}(s;\chi,\mathfrak{a})= \\ =\int\limits_{(B_1)}\cdots\int\left[\vartheta(t;\chi,\mathfrak{a})(t_1\ldots t_n)^{\frac{s}{2}}+W(\chi)\vartheta\left(t;\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)(t_1\ldots t_n)^{\frac{1-s}{2}}\right]\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \end{gathered}\]
Den Bereich \(B\) können wir durch Einführung neuer Koordinaten sehr einfach beschreiben: Wir führen \(u\), \(x_1\), \(x_2\) \(\ldots\) \(x_r\) an Stelle von \(t_1\) \(\ldots\) \(t_{r+1}\) ein durch die Gleichungen:
\[t_p=ue^{\sum\limits_{q=1}^{r}x_q\log|\eta_q^{(p)}|^{2}}\quad p=1,2\ldots r+1. \tag{22}\]

Es ist die Funktionaldeterminante
\[\frac{\partial(t_1,\ldots t_{r+1})}{\partial(u,x_1,\ldots x_r)}=\frac{t_1t_2\ldots t_{r+1}}{u}P\]
wo
\[P=\begin{vmatrix} 1, & \log|\eta_1^{(1)}|, & \log|\eta_2^{(1)}|, & \log|\eta_r^{(1)}| \\ 1, & \log|\eta_1^{(2)}|, & \log|\eta_2^{(2)}|, & \log|\eta_r^{(2)}| \\ \hdotsfor{4} \\ 1 & & & \log|\eta_r^{(r+1)}| \end{vmatrix}.2^{r}=\pm n2^{r_1-1}R\] \NFolio{HE17c}{315}und \(R\) der Regulator des Körpers ist. Ferner
\[t_1t_2\ldots t_n=u^{n},\]
und die Bereiche \(B\), \(B_1\), \(B_2\) sind durch die Ungleichungen
\[\begin{array}{lrll} B: & u>0, & |x_q|<\frac{1}{2} & \\ B_1: & u>1, & |x_q|<\frac{1}{2} & \quad (q=1,2\ldots r) \\ B_2: & 0<u<1, & |x_q|<\frac{1}{2} & \end{array}\]
charakterisiert. In diesen Variabeln wird dann
\[\begin{gathered} w.\mathrm{Z}(s;\chi,\mathfrak{a})=2^{r_1-1}nR\times \\ \int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\cdots\int\left[\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}+W(\chi)\vartheta\left(t;\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)u^{\frac{n(1-s)}{2}}\right]\frac{du}{u}dx_1\ldots dx_r. \end{gathered}\Sic{24}\]
In analoger Weise folgt bei \(\mathfrak{f}=1\), wo in den Thetareihen noch das Glied mit dem Exponenten Null zu berücksichtigen ist:
\[\begin{gathered} w\mathrm{Z}(s;\mathfrak{a})=\frac{2^{r_1}R}{s(s-1)}+2^{r_1-1}nR\times \\ \int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\cdots\int\left[(\vartheta(t;\mathfrak{a})-1)u^{\frac{ns}{2}}+(\vartheta\left(t;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)-1)u^{\frac{n(1-s)}{2}}\right]\frac{du}{u}dx_1\ldots dx_r. \end{gathered} \tag{23a}\]
Hieraus folgt wegen \(W(x\Sic{25})W(\overline{\chi})=1\)

1) \(\mathrm{Z}(s;\chi,\mathfrak{a})\) ist für \(\mathfrak{f}\neq 1\) eine ganze transzendente Funktion von \(s\).

2) Es besteht die Funktionalgleichung:
\[\mathrm{Z}\left(1-s;\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)=W(\overline{\chi})\mathrm{Z}(s;\chi,\mathfrak{a}).\]

1a) \(\mathrm{Z}(s;\mathfrak{a})\) ist außer bei 0, 1 überall im Endlichen regulär.

2a) Es besteht die Funktionalgleichung
\[\mathrm{Z}\left(1-s;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)=\mathrm{Z}(s;\mathfrak{a}).\]
Man erhält hieraus die \(L\), indem man über \(\mathfrak{a}\) summiert und \(\mathfrak{a}\) je ein Ideal aus jeder Idealklasse durchlaufen läßt, das Gleiche tut dann auch \(\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\). So ergeben sich die Sätze:

I. \emph{Für jeden Charakter \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\), der nicht der Hauptcharakter ist, und für \(\mathfrak{f}=1\) oder \(\neq 1\), ist \(L(s,\chi)\) eine ganze transzendente Funktion.}

\NFolio{HE17c}{316}II. \emph{Man setze \(A\) gleich der nur von \(\mathfrak{f}\) abhängigen Zahl}
\[A=[d.N(\mathfrak{f})\pi^{-n}2^{-2r_2}]^{\frac{1}{2}}.\]
\emph{Dann gilt für jeden eigentlichen Charakter \(\mkern-8mu\mo{\mathfrak{f}}(\neq 1)\) und bei \(\mathfrak{f}=1\) für jeden Charakter: Die Funktion}
\[A^{s}\Gamma\left(\frac{s}{2}\right)^{v_1}\Sic{26}\Gamma(s)^{r_2}L(s,\chi)=\xi(s,\chi)\]
\emph{ändert sich nur um einen von \(s\) unabhängigen Faktor vom Betrage 1, wenn man \(s\) durch \(1-s\) und \(\chi\) durch \(\overline{\chi}\) ersetzt. Insbesondere wird bei \(\mathfrak{f}=1\)}
\[\xi(1-s,\overline{\chi})=\overline{\chi}(\mathfrak{d})\xi(s,\chi).\]

III. \emph{Für jeden Charakter \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\) (\(\neq 1\) oder \(=1\)), der nicht der Hauptcharakter ist, haben die \(L(s,\chi)\) in der Halbebene \(\mathfrak{R}(s)<0\) Nullstellen nur bei den Polen der Funktion \(\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}\). Das Produkt \(\xi(s,\chi).\xi(s,\overline{\chi})\) ist als Funktion von \(\left(s-\frac{1}{2}\right)^{2}\) eine ganze transzendente Funktion vom Geschlechte Null, deren Nullstellen alle dem Streifen \(O\Sic{27}\leqq\mathfrak{R}(s)\leqq 1\) angehören.}

Da das Produkt aller \(L\)-Funktionen (vgl. den folgenden Paragraphen) eine Dirichletsche Reihe mit positiven Koeffizienten ist, so folgt nach einem bekannten Satz der Herren Hadamard und de la Vallée Poussin, daß auf der Graden \(\sigma=1\) keine Nullstelle von \(L\) liegt; wegen der Funktionalgleichung hat daher jedes einen\Sic{28} eigentlichen Charakter entsprechende \(L\) auch keine Nullstellen auf der imaginären Achse.

\Head{\SecKey{3-s5}\HeadMark{3-h133}{§ 5. Die Primideale in den Klassen mod. f}§ 5.\NL Die Primideale in den Klassen \(\mkern-8mu\mo{\mathfrak{f}}\).}
Die obigen Sätze über die analytische Natur der Funktionen \(L\) setzen uns in den Stand zu zeigen, daß in jeder Idealklasse \(\mkern-8mu\mo{\mathfrak{f}}\) unendlich viele Primideale liegen, ohne daß wir dazu die Existenz der zugehörigen „Klassenkörper“ zu kennen brauchen. Der Beweisgang darf gegenwärtig wohl als zur Genüge bekannt gelten. Ich bringe hier nur den Hauptpunkt des Beweises\Fn{Dieser Beweis entspricht dem Beweise von Herrn \Sp{Landau} für die \(L\)-Reihen im rationalen Körper. (Über das Nichtverschwinden einer Dirichletschen Reihe, Sitzungsber. d. königl. Akad. d. Wiss. zu Berlin 1906, S. 319), doch ist er bisher nur auf das Produkt \(L_0(s).L(s,\chi)\) für einen reellen Charakter \(\chi\) angewendet worden. Das Nichtverschwinden der \(L\)-Reihen für komplexe Charaktere läßt sich bekanntlich elementar leicht zeigen.}:

Für \(\chi\neq 1\) ist \(L(1,\chi)\neq 0\).

\NFolio{HE17c}{317}Zum Beweise setzen wir \(L(s,\chi)=L_0(s)\), wenn \(\chi\) der Hauptcharakter (d. h. \(\chi=1\)) ist. \(L_0(s)\) unterscheidet sich von der Funktion \(\zeta_k(s)\) nur um unwesentliche Faktoren und ist, außer beim Pole 1. Ordnung \(s=1\), eine für alle endlichen \(s\) reguläre Funktion.

Betrachten wir nun das über alle Charaktere \(\chi\neq 1\) zu erstreckende Produkt
\[\mathrm{Z}(s)=L_0(s)\prod_{\chi}L(s,\chi).\]
Vermöge der Bedeutung der Charaktere \(\chi\) gestattet nach \Go{or-eq-118-13}{(13)} dieses Produkt die Darstellung:
\[\EqKey{or-eq-137-24}\mathrm{Z}(s)=\prod\frac{1}{(1-N(\mathfrak{p})^{-fs})^{e}}\quad (\mathfrak{p},\mathfrak{f})=1, \tag{24}\]
worin \(e\), \(f\) ganze, von \(\mathfrak{p}\) abhängige Exponenten (mit \(e.f=h(\mathfrak{f})\)) sind. Hieraus geht hervor, daß
\[\EqKey{or-eq-137-25}\mathrm{Z}(s)=\sum_{n}\frac{c_n}{n^{s}} \tag{25}\]
für \(\mathfrak{R}(s)>1\) eine Dirichletsche Reihe mit ganzen rationalen Koeffizienten \(c_n\geqq 0\) ist.

Wäre nun für ein \(\chi\neq 1\) \(L(1,\chi)=0\), so wäre \(\mathrm{Z}(s)\) eine ganze transzendente Funktion. Nach dem Satze von Herrn Landau über Dirichletsche Reihen mit positiven Koeffizienten müßte dann die Reihe \Go{or-eq-137-25}{(25)} für alle \(s\) konvergent sein. Wegen der Ganzzahligkeit der \(c_n\) könnte sie also nur endlich viele Glieder \(\neq 0\) enthalten. Das ist aber nicht möglich, denn in dem Produkt \Go{or-eq-137-24}{(24)} kommen ja alle unendlich vielen in \(\mathfrak{f}\) nicht aufgehenden Primideale \(\mathfrak{p}\) vor. Damit ist die Behauptung bewiesen.

Zum Schluß erwähne ich, daß die obigen Beweismethoden natürlich nicht nur auf den Fall „weiterer Äquivalenz“ beschränkt sind. Wie im rationalen Grundkörper lassen sich auch für einen beliebigen Körper \(k\) die entsprechenden Formeln für den engeren Äquivalenzbegriff herleiten. Bei dem Übergang zu den Thetareihen hat man dann nur die Ableitungen der Thetas nach den Argumenten an Stelle der Thetas selbst zu benutzen. Ich habe die Rechnung indes nicht ausgeführt.

\NFolio{HE17c}{318}Das asymptotische Verteilungsgesetz für die Anzahl \(\varrho(x)\) der Primideale einer Klasse \(\mkern-8mu\mo{\mathfrak{f}}\), deren Norm \(\leqq x\) ist, wird nun sofort durch eine fertig vorliegende Formel von Herrn Landau\Fn{\emph{Landau}, Über die Verteilung der Primideale in den Idealklassen eines algebraischen Zahlkörpers. Math. Ann. 63 (1907) S. 197.} gegeben:
\[\varrho(x)=\frac{1}{h(\mathfrak{f})}\int\limits_{2}^{x}\frac{du}{\log u}+O(xe^{-\sqrt[a]{\log x}})\]
(\(a\) ist eine positive Konstante).

Diese Formel ist an der zitierten Stelle unter der Voraussetzung bewiesen, daß für die Hauptklasse
\[\sum_{\mathfrak{p}\sim 1(\mathfrak{f})}\frac{1}{N(\mathfrak{p})}\]
divergent ist, was bisher nur in einzelnen Fällen bekannt war, was aber auf Grund der obigen Sätze nun ganz allgemein gilt.

Für die über die Primideale \(\mathfrak{p}\) einer beliebigen Klasse \(\mkern-8mu\mo{\mathfrak{f}}\) erstreckte Summe ist, wenn \(\mathfrak{R}(s)>1\)
\[\sum_{\mathfrak{p}}N(\mathfrak{p})^{-s}=\frac{1}{h(\mathfrak{f})}\log\frac{1}{s-1}+G(s),\]
wo
\[G(s)\text{ bei }s=1\text{ regulär ist.}\]

\Right{\Sp{Basel}, Januar 1917.}
\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Kroneckersche Grenzformel (1917)}
\Source{\emph{Verh.\ Naturf.\ Ges.\ Basel} 28 (2) (1917), pp.~363--372}
\PaperTitle{\NFolio{HE17d}{363}Über die Kroneckersche Grenzformel für reelle quadratische Körper und die Klassenzahl relativ-Abelscher Körper.}
\Center{Von}
\Center{E. Hecke.}
Bekanntlich spielen die Dirichletschen Reihen
\[\EqKey{or-eq-146-1}f(s)=\sum_{m,n}{}^{'}\varphi(m,n)^{-s}, \tag{1}\]
wo \(\varphi(m,n)=am^{2}+bmn+cn^{2}\) eine positiv definite quadratische Form mit ganzen Zahlkoeffizienten ist, in der Theorie des imaginären Zahlkörpers \(k(\sqrt{b^{2}-4ac})\) eine grosse Rolle. Die Summation ist in \Go{or-eq-146-1}{(1)} über alle ganzen Zahlen \(m\), \(n\) zu erstrecken mit Ausnahme des Systems 0, 0 was durch den Akzent an dem Summenzeichen angedeutet sei. Nun weiss man, dass diese Reihen, als Funktionen von \(s\) betrachtet, eindeutige analytische Funktionen mit dem Pole \(s=1\) sind, also eine Entwickelung
\[f(s)=\frac{A_{-1}}{s-1}+A_0+A_1(s-1)+\cdots\]
besitzen. Der Koeffizient \(A_{-1}\), das Residuum, ist bereits durch \Sp{Dirichlet} bestimmt worden, durch seine klassische Methode zur Ermittelung der Klassenzahl des Zahlkörpers. Zu den schönsten Entdeckungen \Sp{Kroneckers} gehört die Bestimmung von \(A_0\). Es ist ihm gelungen --- sogar für den allgemeinen Fall, dass die Form \((a,b,c)\) beliebige reelle Koeffizienten mit \(b^{2}-4ac<o\Sic{29}\) hat --- eine Darstellung von \(A_0\) zu geben, in der als wesentlicher Term der Logarithmus der elliptischen Modulfunktion \(\eta(\omega)\) auftritt, wobei das Argument \(\omega\) (oder \(-\omega\)) Nullstelle der Funktion \(\varphi(\omega,1)\) ist. Die Bedeutung dieses Resultates liegt zunächst darin, dass hier die Zahlentheorie ein Prinzip zur Konstruktion interessanter analytischer Funktionen liefert. Die ganze Theorie der linearen Transformation der \(\eta\)\Sic{30}Funktion lässt sich aus dieser sog. Kroneckerschen Grenzformel entwickeln. Sodann aber enthält für den Fall ganzzahliger \(a\), \(b\), \(c\) diese Formel den Kern der Beziehungen zwischen elliptischen Funktionen und imaginär-quadratischen Zahlkörpern, welche als „Theorie der komplexen \NFolio{HE17d}{364}Multiplikation“ von \Sp{Abel} begründet, hauptsächlich von \Sp{Kronecker}, dann von \Sp{Weber} allgemein durchgeführt und neuerdings von Herrn \Sp{Fueter} durch seinen Vollständigkeitsbeweis zu einem ersten Abschluss gebracht worden ist. Diese Theorie ist von einem ganz bestimmenden Einfluss auf die neuere Zahlentheorie geworden, insofern hier der Keim zu dem von Herrn \Sp{Hilbert} geschaffenen Begriffe des Klassenkörpers liegt, der die moderne Zahlentheorie beherrscht.

Vom Standpunkt der allgemeinen Theorie der Klassenkörper aus sind nun ganz analoge Fragen für einen beliebigen Grundkörper an Stelle des oben auftretenden imaginär-quadratischen Körpers möglich. Für den Körper der rationalen Zahlen, der mit dem imaginär-quadratischen Körper die Eigenschaft teilt, nur endlich viele Einheiten zu besitzen, führt diese Frage auf die wohlbekannten \(L\)-Reihen, die sich aus Bestandteilen
\[\sum_{n=1}^{\infty}\frac{1}{(an+b)^{s}}\]
zusammensetzen (\(a\), \(b\) ganze Zahlen). Die Bestimmung des konstanten Gliedes, welches dem \(A_0\) von vorhin entspricht, hat \Sp{Kummer}\Fn{Zeitlich liegt das Kummersche Resultat vor dem Kroneckerschen. Die Auffassung aller derartigen Reihen als zu gewissen „Klassenkörpern“ gehörend, hat sich vorzugsweise im Anschluss an die Kroneckerschen Reihen \((^{1})\Sic{31}\) ausgebildet, weshalb ich diese voranstellte.} bei der Bestimmung der Klassenzahl des Körpers der \emph{\(a\)-ten} Einheitswurzeln durchgeführt. Diese Reihen führen von rein zahlentheoretischen Fragen her auf die Exponentialfunktion \(e^{2\pi iz}\), die für \(z=\frac{b}{a}\) gerade den betreffenden Zahlkörper liefert.

Hiernach erschien es also von grösster Wichtigkeit, nun für beliebige Zahlkörper das entsprechende Problem zu lösen; das führt auf die Untersuchung folgender Summen:
\[\EqKey{or-eq-148-2}\sum_{(\mu)}N(\mu)^{-s},\tag{2}\]
worin \(N(\mu)\) die Norm von \(\mu\) (absolut genommen) bedeutet und \(\mu\) alle ganzen durch ein bestimmtes Ideal \(\mathfrak{a}\) teilbaren Zahlen eines algebraischen Zahlkörpers \(k\) zu durchlaufen hat, dabei jedoch von jedem System assoziierter (sich nur um Einheitsfaktoren unterscheidender) Zahlen nur je ein Individuum. Das Ideal \((\mu)\) durchläuft also das System aller durch \(\mathfrak{a}\) teilbaren Hauptideale. Überdies hat \(\mu\) im allgemeinen noch gewisse lineare Kongruenzbedingungen zu erfüllen. Das Residuum dieser Funktion bei \(s=1\) hat \Sp{Dedekind} bei der Ermittelung der Klassenzahl von \(k\) bestimmt. Dagegen bietet die \NFolio{HE17d}{365}Bestimmung des konstanten Gliedes infolge der von den Einheiten herrührenden Summationsbeschränkung Schwierigkeiten dar, die nur in den oben genannten Fällen wegfallen. Auf die Bedeutung dieser Fragestellung haben unter anderen Herr \Sp{Hilbert} in seinem Pariser Vortrage über mathematische Probleme und \Sp{Dedekind} in einer seiner letzten Arbeiten hingewiesen.

Es ist mir nun gelungen, das genannte Problem zu lösen, d. h. den Koeffizienten \(A_0\) im Falle der Summe \Go{or-eq-148-2}{(2)} durch analytische Funktionen mehrerer Variablen vom Charakter automorpher Funktionen auszudrücken. Und zwar führt dabei derselbe einfache Gedanke zum Ziel, mit dessen Hilfe ich kürzlich die Fortsetzbarkeit aller \(\zeta_k(s)\) und verwandter Funktionen beweisen konnte.\Fn{Ueber die Zetafunktion beliebiger algebraischer Zahlkörper. Nachr. d. Kgl. Ges. d. Wissensch. zu Göttingen (math.-physikal. Klasse) 1917. (Sitzung vom 23. XII. 16).}

\emph{Für den reellen quadratischen Körper insbesondere ergibt sich das überraschende Resultat, dass wieder nur der Logarithmus der \(\eta\)-Funktion, allerdings unter dem Integralzeichen auftritt, indem nämlich die Formel für den reellen quadratischen Körper als unmittelbare Folge der Kroneckerschen Formel für definite Formen sich herausstellt} (s. Gl. \Go{or-eq-157-5}{(5)}). Im ersten Paragraphen werde ich diesen Zusammenhang entwickeln; im zweiten decke ich den Zusammenhang der Summen \Go{or-eq-148-2}{(2)} mit gewissen, besonders von Herrn \Sp{Epstein} untersuchten Zetafunktionen auf, woraus sich sogleich die allgemeine Grenzformel ergibt. Endlich bringe ich im letzten Paragraphen einige Erörterungen über die Bestimmung der Klassenzahl relativ-Abelscher Zahlkörper, welche durch diese Formeln ebenfalls geleistet wird.

Ich werde mich überall nur auf die einfachsten Fälle beschränken; ich beabsichtige an anderer Stelle diese Fragen in mehreren Richtungen ausführlicher zu behandeln.

\Head{\SecKey{4-s1}\HeadMark{4-h152}{§ 1. Reelle quadratische Körper}§ 1.\NL Reelle quadratische Körper.}
Es sei im reellen quadratischen Zahlkörper \(k\) ein Ideal \(\mathfrak{a}\) gegeben; \(\alpha_1\), \(\alpha_2\) sei eine Basis von \(\mathfrak{a}\). Ferner bezeichnen wir mit \(\varepsilon\) die positive Grundeinheit von \(k\), welche grösser als 1 ist. Endlich setzen wir
\[\mu=m_1\alpha_1+m_2\alpha_2\]
und haben nun die Summe
\[f(s)=\sum_{(\mu)}|\mu\mu'|^{-s}\tag{3}\] \NFolio{HE17d}{366}zu untersuchen. Dabei durchläuft \(\mu\) alle Zahlen (\(\neq o\Sic{32}\)) des Ideals \(\mathfrak{a}\), aber von jedem System assoziierten\Sic{33} Zahlen \(\pm\varepsilon^{n}\mu\) nur je ein Individuum. Der Akzent bedeutet wie auch weiterhin bei den Zahlen aus \(k\) die Konjugierte. Bekanntlich konvergiert die Reihe, wenn \(s>1\).

Ich setze nun
\[\begin{gathered}\Gamma\left(\frac{s}{2}\right)|\mu|^{-s}=\int\limits_{0}^{\infty}e^{-\mu^{2}t}t^{\frac{s}{2}-1}dt \\ \Gamma\left(\frac{s}{2}\right)|\mu'|^{-s}=\int\limits_{0}^{\infty}e^{-\mu'^{2}t'}t'^{\frac{s}{2}-1}dt'\end{gathered}\]
und führe in dem Doppelintegral
\[\Gamma\left(\frac{s}{2}\right)^{2}|\mu\mu'|^{-s}=\int\limits_{0}\int\limits^{\infty}e^{-\mu(^{2}t+\mu'^{2}t')}\Sic{34}(tt')^{\frac{s}{2}-1}dt\,dt'\]
neue Variable \(u\), \(v\) durch die Gleichungen
\[t=ue^{v},\quad t'=ue^{-v}\]
ein, wodurch man erhält
\[\Gamma\left(\frac{s}{2}\right)^{2}|\mu\mu'|^{-s}=2\int\limits_{v=-\infty}^{+\infty}\int\limits_{u=o}^{\infty}\Sic{35}e^{-u(\mu^{2}e^{v}+\mu'^{2}e^{-v})}u^{s-1}du\,dv.\]
Für das Integral nach \(u\) führen wir wieder die \(\Gamma\)-Funktion ein und erhalten so
\[\Gamma\left(\frac{s}{2}\right)^{2}|\mu\mu'|^{=s}\Sic{36}=2\Gamma(s)\int\limits_{v=-\infty}^{+\infty}\frac{dv}{(\mu^{2}e^{v}+\mu'^{2}e^{-v})^{s}}\]
Statt die Integration über alle \(v\) zu vollziehen, reduzieren wir, wie ich es in der zitierten Note getan habe, das Intervall auf die Strecke \(-\log\varepsilon\) bis \(+\log\varepsilon\) und erhalten dafür eine Summe über alle zu \(\mu\) assoziierten Zahlen, wodurch endlich für unsere Funktion \(f(s)\) folgende Darstellung sich ergibt
\[\frac{\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma(s)}f(s)=\int\limits_{-\log\varepsilon}^{+\log\varepsilon}\left\{\sum'_{m_1,m_2}(\mu^{2}e^{v}+\mu'^{2}e^{-v})^{-s}\right\}d\Sic{37}\]
Hierin ist jetzt die Summe über sämtliche ganzen Zahlen \(m_1\), \(m_2\) mit Ausschluss von 0,0 zu erstrecken. In dem einzelnen Summanden steht offenbar jetzt eine \emph{positiv definite quadratische Form} der Summationsbuchstaben.

\NFolio{HE17d}{367}Dieser Integrand ist nun eine analytische Funktion von \(s\), die bei \(s=1\) einen Pol erster Ordnung hat und sonst im Endlichen regulär ist. Die Kroneckersche Grenzformel\Fn{Vgl. etwa H. Weber, Ellipt. Funkt. u. algebr. Zahlen. 2. Aufl. (1908) pg. 531.} liefert folgende Entwickelung nach \(s-1\):
\[\sum'_{m_1,m_2}(Am_1^{2}+2Bm_1m_2+Cm_2^{2})^{-s}=\frac{A_{-1}}{s-1}+A_0+A_1(s-1)+\cdots,\]
mit den Werten
\[\begin{gathered}A_{-1}=\frac{\pi}{\sqrt{m}} \\ A_0=-\frac{2\pi\Gamma'(1)}{\sqrt{m}}-\frac{2\pi}{\sqrt{m}}\log\frac{2\eta(\omega)\eta(-\overline{\omega})\sqrt{m}}{\sqrt{A}}\end{gathered}\]
Zur Abkürzung ist hier gesetzt:
\[\begin{gathered}m=AC-B^{2},\quad \sqrt{m}>0 \\ \omega=\frac{B+i\sqrt{m}}{A},\quad -\overline{\omega}=\frac{-B+i\sqrt{m}}{A},\quad Am_1^{2}+2Bm_1m_2+Cm_2^{2}= \\ A(m_1+\omega m_2)(m_1+\overline{\omega}m_2).\end{gathered}\]
Für den Logarithmus ist der reelle Wert zu nehmen. \(\eta(\omega)\) bedeutet die „Diskriminante“:
\[\eta(\omega)=e^{\frac{\pi i\omega}{12}}\prod_{n=1}^{\infty}(1-e^{2\pi in\omega})\]

In unserm Falle haben wir die quadratische Form
\[\mu^{2}e^{v}+\mu'^{2}e^{-v}=(\mu e^{\frac{v}{2}}+i\mu'e^{-\frac{v}{2}})(\mu e^{\frac{v}{2}}-i\mu'e^{-\frac{v}{2}})\]

Nehmen wir \(\alpha_1\), \(\alpha_2\) so, dass die Determinante
\[\Delta=\alpha_1\alpha_2'-\alpha_2\alpha_1'>0,\]
so sind
\[\begin{gathered}\omega=\frac{\alpha_2e^{\frac{v}{2}}+i\alpha_2'e^{\frac{-v}{2}}}{\alpha_1e^{\frac{v}{2}}+i\alpha_1'e^{\frac{-v}{2}}}=\frac{\alpha_2e^{v}+i\alpha_2'}{\alpha_1e^{v}+i\alpha_1'} \\ -\overline{\omega}=\frac{-\alpha_2e^{v}+i\alpha_2'}{\alpha_1e^{v}-i\alpha_1'} \\ A=\alpha_1^{2}e^{v}+\alpha_1'^{2}e^{-v} \\ m=-A^{2}(\omega-\overline{\omega})^{2}=4(\alpha_1\alpha_2'-\alpha_2\alpha_1')^{2}=(2\Delta)^{2}\end{gathered}\tag{4}\]
Damit erhalten wir endlich für die Entwickelung unser\Sic{38} Funktion \(\frac{\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma(s)}f(s)\) um den Punkt \(s=1\) durch Integration nach \(v\): \NFolio{HE17d}{368}Das Residuum hat den Wert
\[\int\limits_{-\log\varepsilon}^{+\log\varepsilon}\frac{\pi}{2\Delta}dv=\frac{\pi}{(\alpha_1\alpha_2'-\alpha_2\alpha_1')}\log\varepsilon\]
Das konstante Glied hat den Wert
\[\EqKey{or-eq-157-5}\frac{-2\pi(\Gamma'(1)+\log 4)}{(\alpha_1\alpha_2'-\alpha_2\alpha_1')}\log\varepsilon-\frac{\pi}{(\alpha_1\alpha_2'-\alpha_2\alpha_1')}\int\limits_{-\log\varepsilon}^{+\log\varepsilon}\log\frac{\Delta\eta(\omega)\eta(-\overline{\omega})}{\sqrt{\alpha_1^{2}e^{v}+\alpha_1'^{2}e^{-v}}}dv\tag{5}\]
Dieses Integral ist eine Funktion allein von \(\alpha_1\), \(\alpha_2\), die sich ihrer Entstehung nach nicht ändert, wenn man \(\alpha_1\), \(\alpha_2\) einer linearen ganzzahligen Transformation mit Determinante \(+1\) unterwirft; es ist eine „\emph{arithmetische Invariante}“ im Sinne von Poincaré. Die Invarianz lässt sich auch direkt aus den Eigenschaften der \(\eta\)-Funktion herleiten.

Führt man in dem Integral etwa \(\omega\) an Stelle von \(v\) als Variable ein, so wird der Integrationsweg in der Ebene der komplexen Variabeln \(\omega\) ein Teilbogen des Halbkreises, der die beiden Punkte \(\frac{\alpha_2}{\alpha_1}\) und \(\frac{\alpha_2'}{\alpha_1'}\) der reellen Achse mit einander verbindet. Die Endpunkte dieses Teilbogens sind aequivalent vermöge einer solchen Transformation der Modulgruppe, welche die beiden reellen Punkte zu Fixpunkten hat. Wir gelangen so in den Kreis der Ideenbildungen von St. \Sp{Smith} über den Zusammenhang der elliptischen Modulfunktionen mit den indefiniten quadratischen Formen. Diese Theorie ist bisher wenig bearbeitet worden;\Fn{Vgl. insbesondere die Ausführungen in \emph{Klein-Fricke,} Ellipt. Modulfunktionen, Bd. II. pg. 165 ff. über die Smith'sche Kurve.} ihr Auftreten bei unserm Problem deutet darauf hin, dass ihr für die Untersuchung der reellen quadratischen Körper eine viel grössere Bedeutung zukommt, als man bisher bemerkt hat.

\Head{\SecKey{4-s2}\HeadMark{4-h159}{§ 2. Allgemeine Zahlkörper}§ 2.\NL Allgemeine Zahlkörper.}
Liegt an Stelle des reellen quadratischen Zahlkörpers ein beliebiger Zahlkörper \(k=k^{(1)}\) vom \(n\)-ten Grade zu Grunde, unter dessen konjugierten \(k^{(1)}\), \(k^{(2)}\), \(\cdots\) \(k^{(r_1)}\) reell sind (\(r_1\geqq 0\)), während die übrigen \(k^{(r_1+1)}\), \(\cdots\) \(k^{(n)}\) imaginär sind (ihre Anzahl \(2r_2\geqq 0\)), so lässt sich das entsprechende Problem, die Ermittelung des \(A_0\), vermöge der Methode zur Erledigung bringen, die ich an der oben zitierten Stelle bei Untersuchung der Funktionen \(\zeta_k(s)\) angewendet habe. \NFolio{HE17d}{369}Man gelangt indessen rascher zum Ziele, wenn man wie im vorigen Paragraphen die betr. Dirichletsche Reihe auf eine Klasse von Funktionen zurückführt, welche von mehreren Autoren, insbesondere Herrn Epstein\Fn{\emph{P. Epstein,} Zur Theorie allgemeiner Zetafunktionen. Math. Ann. 56. (1903). pg. 615 ff. (Für das Folgende insbesondere pg. 644).} bereits untersucht worden und von ihm als „allgemeine Zetafunktionen“ bezeichnet worden sind.

Es sei etwa \(\alpha_1\), \(\alpha_2\), \(\cdots\) \(\alpha_n\) ein System von Basiszahlen eines Ideals \(\mathfrak{a}\) im Körper \(k=k^{(1)}\), ferner \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\) \(\varepsilon_r\) (\(r=r_1+r_2-1\)) ein System von Grundeinheiten, endlich verstehen wir unter
\[\mu=m_1\alpha_1+m_2\alpha_2+\cdots+m_n\alpha_n\]
eine Zahl aus \(\mathfrak{a}\) (\(\neq 0\)). Die Nummerierung der konjugierten Körper sei ferner so getroffen, dass für einen imaginären Körper \(k^{(p)}\) (\(p\leqq r_1+r_2\)) stets \(k^{(p+r_2)}\) den konjugiert imaginären Körper bedeutet. Ist \(p\) Index eines reellen Körpers, so setzen wir
\[\Gamma\left(\frac{s}{2}\right)|\mu^{(p)}|^{-s}=\int\limits_{0}^{\infty}e^{-\mu^{(p)2}t_p}t_p^{\frac{s}{2}-1}dt_p;\]
dagegen wenn \(p\) Index eines imaginären Körpers ist (\(p\leqq r_1+r_2\))
\[2^{-s}\Gamma(s)|\mu^{(p)}\mu^{(p+r_2)}|^{-s}=2^{-s}\Gamma(s)|\mu^{(p)}|^{-2s}=\int\limits_{0}^{\infty}e^{-2|\mu^{(p)}|^{2}t_p}t_p^{s-1}dt_p\]
Für das Produkt aller \(\mu^{(p)}\) findet man so ein (\(r+1\))-faches Integral:
\[\begin{gathered}2^{-r_2s}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}|N(\mu)|^{-s}=\int\limits_{0}\cdots\int\limits^{\infty}e^{-\sum\limits_{p=1}^{m}|\mu^{(p)}|^{2}t_p}\Sic{39}(t_1\cdots t_{r_1}t_{r_1+1}\cdots t_n)^{\frac{s}{2}} \\ \frac{dt_1\cdots dt_{r+1}}{t_1\cdot t_2\cdots t_{r+1}}\end{gathered}\]
Hierbei ist zu vereinbaren, dass für \(r_1+1\leqq p\leqq r_2+r_1\) immer
\[t_p=t_{p+r_2}\]
zu setzen ist, also konjugiert imaginäre Körper dasselbe \(t_p\) zugeordnet erhalten. An Stelle der \(t\) führen wir die Variabeln \(u\), \(x_1\), \(\cdots\) \(x_r\) durch die Gleichungen
\[t_p=ue^{\sum\limits_{i=1}^{r}x_i\log|\varepsilon_i^{(p)}|^{2}}\quad p=1,2,\cdots r+1\]
ein. Die Funktionaldeterminante der \(t\) nach den neuen Variabeln ist
\NFolio{HE17d}{370}\[\frac{t_1\cdot t_2\cdots t_{r+1}}{u}\Delta,\]
wo
\[\Delta=\begin{vmatrix}1 & \log|\varepsilon_1^{(1)}|^{2} & \cdots & \log|\varepsilon_r^{(1)}|^{2} \\ \hdotsfor{4} \\ 1 & \log|\varepsilon_1^{(r+1)}|^{2} & \cdots & \log|\varepsilon_r^{(r+1)}|^{2}\end{vmatrix}=\pm 2^{r_1-1}nR\]
(\(R\) der Regulator des Körpers). Endlich benutzen wir noch die Abkürzung
\[\EqKey{or-eq-161-6}\tau_p=\frac{t_p}{u}=e^{\sum\limits_{i=1}^{r}x_i\log|\varepsilon_i^{(p)}|^{2}}\quad p=1,\cdots n,\tag{6}\]
sodass die \(\tau\) reelle positive Grössen mit der Eigenschaft
\[\EqKey{or-eq-161-7}\begin{gathered}\tau_p=\tau_{p+r_2}\quad r_1+1\leqq p\leqq r_2+r_1 \\ \tau_1\cdot\tau_2\ldots\cdot\tau_n=1\end{gathered}\tag{7}\]
sind. So erhalten wir
\[\begin{gathered}2^{-r_2s}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}|N(\mu)|^{-s}=\int\limits_{x_i=-\infty}\cdots\int\limits^{+\infty}\quad\int\limits_{u=0}^{\infty}2^{r_1-1}nR \\ \cdot u^{\frac{ns}{2}-1}e^{-u\sum\limits_{p=1}^{n}|\mu^{(p)}|^{2}\tau_p}dx_1\cdots dx_r\,du\end{gathered}\]
Die Vermehrung der \(x_i\) um ganze Zahlen bedeutet Multiplikation der \(\tau_p\) mit \(|\eta^{(p)}|^{2}\), wo \(\eta^{(p)}\) eine Einheit in \(k^{(p)}\) ist. Auf diese Weise lässt sich die Integration über alle \(x\) zerlegen in die Integration über den Würfel \(|x_i|\leqq\frac{1}{2}\) und Summation des Integranden über die zu \(\mu\) assoziierten Zahlen, wenn man noch die in \(k\) liegenden Einheitswurzeln berücksichtigt, deren Anzahl \(w\) sei. Ersetzen wir endlich das Integral über \(u\) durch die \(\Gamma\)-Funktion, so kommt durch Summation über die verschiedenen durch \(\mathfrak{a}\) teilbaren Hauptideale \((\mu)\) folgende Formel: Wenn man
\[\EqKey{or-eq-161-8}w\frac{2^{-r_2s}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}}{2^{r_1-1}nR\Gamma\left(\frac{ns}{2}\right)}\cdot\sum_{(\mu)}|N(\mu)|^{-s}=F(s)\tag{8}\]
setzt, so ist unter Benutzung der Abkürzungen \Go{or-eq-161-6}{(6)}, \Go{or-eq-161-7}{(7)}
\[F(s)=\int\limits_{-\frac{1}{2}}\cdots\int\limits^{+\frac{1}{2}}\left\{\sum'_{\mu}(|\mu^{(1)}|^{2}\tau_1+|\mu^{(2)}|^{2}\tau_2+\cdots+|\mu^{(n)}|^{2}\tau_n)^{-\frac{ns}{2}}\right\}dx_1\cdots dx_r\tag{9}\]
In der Summe ist über alle ganzen Zahlen \(m_1\), \(\cdots\) \(m_n\) in
\[\mu=m_1\alpha_1+\cdots+m_n\alpha_n\] \NFolio{HE17d}{371}mit Ausschluss von \(m_1=\cdots m_n=0\) zu summieren. In dem Summanden steht jetzt eine definite quadratische Form der Summationsbuchstaben. Die Reihe konvergiert, wenn \(s>1\) \emph{und ist nichts anderes als eine von Herrn Epstein „allgemeine Zetafunktion \(n\)-ter Ordnung“ genannte Funktion.} Durch diese Formel erhält die Benennung Zetafunktion eine unerwartete Rechtfertigung von der Theorie der algebraischen Zahlkörper her.

An der zitierten Stelle hat Herr Epstein vermittels der Theorie der Thetafunktionen das Verhalten einer Zetafunktion bei dem Pole \(s=1\) untersucht. Für das konstante Glied in der Entwickelung nach \(s-1\) findet er einen Ausdruck, der, von unwesentlichen Konstanten abgesehen, sich aus zwei Bestandteilen zusammensetzt: erstens dem Werte einer Zetafunktion (\(n-1\))-ter Ordnung bei \(s=1\), welche entsteht, wenn man in der Summe nur die Glieder mit \(m_1=0\) nimmt, und zweitens dem Logarithmus eines (\(n-1\))-fach unendlichen Produktes, das als die genaue Verallgemeinerung der \(\eta\)-Funktion aus der Theorie der elliptischen Funktionen zu bezeichnen ist.

Nach denselben Prinzipien lässt sich die Summe \Go{or-eq-161-8}{(8)}, wenn \(\mu\) noch linearen Kongruenzen genügen muss, auf die Epsteinschen Zetafunktionen zurückführen, und ihre Entwickelungskoeffizienten bei \(s=1\) lassen sich aus derselben Formel angeben.\Fn{Vgl. meine im Februar 1917 der Göttinger Ges. d. Wissenschaften vorgelegte Arbeit: Ueber die L-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper.} Ich gedenke an anderer Stelle eine ausführlichere Darstellung dieser Theorie zu geben, in der ich auch eine direkte Berechnung der fraglichen Koeffizienten durchführen werde, welche die Einführung der Thetafunktionen vermeidet.

\Head{\SecKey{4-s3}\HeadMark{4-h164}{§ 3. Die Klassenzahl relativ Abelscher Zahlkörper}§ 3.\NL Die Klassenzahl relativ Abelscher Zahlkörper.}
Die oben entwickelten Formeln gestatten eine Darstellung der Klassenzahl relativ-Abelscher Zahlkörper in einer ähnlichen Gestalt, wie sie Kummer für die Kreiskörper gegeben hat. Sobald für einen Grundkörper \(k\) die Zerfällung seiner Primideale in einem Oberkörper \(K\) bekannt ist, lässt sich die zu \(K\) gehörige \(\zeta\)-Funktion durch die zu \(k\) gehörige und ähnliche Reihen vom Typus \Go{or-eq-148-2}{(2)} darstellen, deren Wert für \(s=1\) bei dem Klassenproblem in Frage kommt. Auf diese Art ist es möglich, den Quotienten aus der Klassenzahl von \(K\) und von \(k\) vermöge der Grössen darzustellen, die oben allgemein mit \(A_0\) bezeichnet wurden.

Der einfachste Fall nach den Kreiskörpern ist derjenige, wo \(k\) ein imaginärer quadratischer Körper und \(K\) ein relativ-Abelscher \NFolio{HE17d}{372}Körper ist, wie er durch die komplexe Multiplikation der elliptischen Funktionen geliefert wird. Die in der Hauptsache bekannten Zerlegungsgesetze in \(K\) führen dann bei der Bestimmung der Klassenzahl gerade auf die Kroneckersche Grenzformel, vermöge deren, wie Herr Fueter\Fn{Die verallgemeinerte Kroneckersche Grenzformel und ihre Anwendung auf die Berechnung der Klassenzahl. Rendiconti del Circ. Mat. di Palermo 1910 I. Von dem damals noch unbekannten Faktor \(F\) habe ich gezeigt, dass er den Wert 1 hat.} gezeigt hat, sich für die Klassenzahl von \(K\) ein Ausdruck ergibt, der neben einer damals noch unbekannten Grösse die Logarithmen der \(\eta\)-Funktion ebenso enthält wie die Kummersche Formel die Logarithmen der Kreiseinheiten.

Nehmen wir nun für \(k\) einen beliebigen Grundkörper, welcher noch die \(l\)-Einheitswurzel\Sic{40} enthalte (\(l\) eine ungerade Primzahl). Der Relativkörper der durch die \(l\)-te Wurzel aus einer Zahl von \(k\), \(\sqrt[l]{\omega}\) erzeugt wird, sei \(K\). Ist alsdann \(\omega\) eine Primärzahl in \(k\) oder was dasselbe ist, ist die Relativdiskriminante von \(K\) \emph{bezüglich} \(k\) zu dem Grad \(l\) prim, so gibt das Hilbert-Furtwänglersche Reziprozitätsgesetz über die Zerfällung der Primideale aus \(k\) im Oberkörper \(K\) folgenden Satz: Alle Primideale, welche \(\mkern-8mu\mo{\omega}\) in dieselbe Klasse gehören, zerfallen in \(K\) in derselben Art. Dies hat zur Folge, dass man die Funktion \(\zeta_K(s)\) durch \(\zeta_k(s)\) und die gewöhnlich mit \(L(s,\chi)\) bezeichneten Funktionen ausdrücken kann, wobei \(\chi\) ein Charakter \(\mkern-8mu\mo{\omega}\) ist. Der Quotient der Klassenzahlen von \(K\) und \(k\) wird dann durch die Werte von \(L(s,\chi)\) bei \(s=1\) bestimmt und diese sind nach den oben angegebenen Prinzipien durch die Logarithmen gewisser transzendenter Funktionen, wie Gl. \Go{or-eq-157-5}{(5)} zeigt, darstellbar.

Ähnliches gilt, falls in \(k\) nicht die \(l\)-te Einheitswurzel vorkommt, wenn \(K\) ein relativ-cyclischer Körper vom Relativgrade \(l\) ist, dessen Relativdiskriminante zu \(l\) prim ist. Dieser Zusatz ist notwendig, weil man gegenwärtig das Reziprozitätsgesetz für nicht primäre Zahlen noch nicht kennt.

Nimmt man z. B. für \(k\) den absoluten Rationalitätsbereich, und für \(K\) einen auflösbaren, d. h. durch Wurzelzeichen darstellbaren Körper, so erhält man folgenden allgemeinen Satz:

\emph{Die Klassenzahl eines jeden auflösbaren Körpers, dessen Diskriminante und Grad prim zu einander sind, lässt sich durch die Integrale über Logarithmen gewisser transzendenter Funktionen darstellen, in derselben Weise, wie Kummer die Klassenzahl der Kreiskörper durch die Logarithmen der Kreiseinheiten dargestellt hat.}

\Center{Manuskript eingegangen 15. März 1917.}
\selectlanguage{german}\frenchspacing
\UnitStart{5}{No. 5}{5. Neue Art von Zetafunktionen I (1918)}
\Source{\emph{Math.\ Z.} 1 (1918), pp.~357--376}
\PaperTitle{\NFolio{HE18}{357}Eine neue Art von Zetafunktionen und ihre Beziehungen zur Verteilung der Primzahlen.}
\Center{(Erste Mitteilung.)}
\Center{Von}
\Center{E. Hecke in Basel.}
Einige sehr verschiedenartige Fragen aus der Funktionen- und Zahlentheorie haben mich zu der Erkenntnis geführt, daß die bisher eingeführten Zeta- und \(L\)-Funktionen noch nicht ausreichen, um die Theorie in vollem Umfange angreifen zu können. Vielmehr muß noch eine Erweiterung in neuer Richtung eintreten, welche dem Vorhandensein von Einheiten in den algebraischen Körpern gerecht wird. Ich setze den Grundgedanken am reellen quadratischen Körper auseinander.

Sei \(h\) die Klassenzahl, \(\varepsilon\) die Grundeinheit. Alsdann ordnen wir jedem Ideal \(\mathfrak{a}\) eine Größe \(\lambda(\mathfrak{a})\) zu vermöge der Gleichung
\[\lambda(\mathfrak{a})=\exp\left\{\frac{\pi i}{\log|\varepsilon|}\log\left|\frac{\alpha}{\alpha'}\right|\right\},\quad (\exp x=e^{x})\]
worin die Zahl \(\alpha\) (\(\alpha'\) ist die Konjugierte) sich aus
\[\alpha=\mathfrak{a}^{h}\]
bestimmt. Ersichtlich hängt \(\lambda(\mathfrak{a})\) nicht davon ab, welche der assoziierten Zahlen man für \(\alpha\) wählt. \(\lambda\) hat den Betrag 1 und es gilt
\[\lambda(\mathfrak{a}\mathfrak{b})=\lambda(\mathfrak{a})\cdot\lambda(\mathfrak{b}).\]
Daher ist die Reihe
\[f(s)=\sum_{\mathfrak{r}}\frac{\lambda(\mathfrak{r})}{N(\mathfrak{r})^{s}},\]
worin \(\mathfrak{r}\) alle Ideale des Körpers durchläuft, konvergent für \(\mathfrak{R}(s)>1\) und hier gilt auch noch die Produktzerlegung
\[f(s)=\prod_{\mathfrak{p}}\left(1-\frac{\lambda(\mathfrak{p})}{N(\mathfrak{p})^{s}}\right)^{-1}\] \NFolio{HE18}{358}(über die Primideale \(\mathfrak{p}\) zu erstrecken). Daraus geht hervor, daß \(f(s)\) mit der Verteilung der Primideale zusammenhängt. Dieser Ansatz läßt sich in naheliegender Weise verallgemeinern, indem man an Stelle von \(\lambda\) eine Potenz von \(\lambda\) mit ganzen rationalen, oder sogar mit gebrochenen Exponenten einsetzt. Alle diese unendlich vielen verschiedenen Funktionen lassen sich nach meiner von der Zetafunktion her bekannten Methode behandeln. Insbesondere zeigt sich, daß alle \(f(s)\) ganze transzendente Funktionen sind, die einer Funktionalgleichung des bekannten Typus genügen, und im Punkte \(s=1\) (wie auch auf der ganzen Geraden \(\mathfrak{R}(s)=1\)) nicht verschwinden. Letzteres liefert einen Existenzsatz etwa derart, daß eine indefinite quadratische Form auch dann noch unendlich viele Primzahlen darstellt, wenn man die ganzzahligen Variabeln \(x\), \(y\) in der \(x\)-\(y\)-Ebene auf einen beliebigen \emph{Winkelraum} einschränkt, der durch zwei vom Nullpunkt ausgehende Halbstrahlen gebildet wird.

Zur obigen Definition von \(\lambda(\mathfrak{a})\) gelangt man ganz naturgemäß, wenn man sich die Aufgabe stellt, eine Funktion \(\lambda(x)\) des positiven Argumentes \(x\) zu bestimmen, so daß
\[\begin{gathered}\lambda(\varepsilon x)=\lambda(x), \\ \lambda(x\cdot y)=\lambda(x)\cdot\lambda(y).\end{gathered}\]

In der vorliegenden Arbeit bringe ich in \Go{or-5-s1}{§ 1} für einen beliebigen Körper die Definition der \(\lambda\), welche ich Charaktere nach den Einheiten nenne. In \Go{or-5-s2}{§ 2} führe ich die neuen Zetafunktionen ein und beweise unter Vorwegnahme der Tatsache, daß sie in der ganzen Ebene regulär sind, ihr Nichtverschwinden auf der Geraden \(\mathfrak{R}(s)=1\); sodann gebe ich in \Go{or-5-s3}{§ 3} den Existenzbeweis für Primideale, deren Charaktere in einen beliebig vorgeschriebenen Bereich fallen. Die \Sp{Dirichlet}sche Methode ist hier, wo man \emph{unendlich viele} Funktionen mit Charakteren hat, erst nach einer Modifikation anwendbar. In \Go{or-5-s4}{§ 4} endlich, der nur formaler Natur ist und keinen neuen Gedanken bringt, führe ich diese Zetafunktionen auf die Thetafunktionen zurück, woraus sich ergibt, daß sie ganze transzendente Funktionen sind. Schließlich behandle ich in \Go{or-5-s5}{§ 5} einige Modifikationen am Beispiel des reellen quadratischen Körpers, wo ich auch den Zusammenhang dieser Theorie mit dem oben angeführten Satze über Primzahlen in indefiniten quadratischen Formen erörtere. In einer zweiten Mitteilung beabsichtige ich, eine Erweiterung der Definition der \(\lambda\) vorzunehmen, worin dann die konjugierten Größen nicht nur mit ihrem absoluten Betrag auftreten.

\NFolio{HE18}{359}\Head{\SecKey{5-s1}\HeadMark{5-h179}{§ 1. Charaktere eines Ideals nach den Einheiten}§ 1.\NL Charaktere eines Ideals nach den Einheiten.}
Sei \(k\) ein algebraischer Zahlkörper von \(n\)-tem Grade; unter den Konjugierten seien
\[\begin{aligned}&k^{(1)},k^{(2)},\ldots k^{(r_1)}\quad\text{reell,} \\ &k^{(r_1+1)},\ldots k^{(r_1+r_2)}\quad\text{imaginär}\end{aligned}\]
und \(k^{(r_1+p)}\) konjugiert imaginär mit \(k^{(r_1+r_2+p)}\) für \(p=1,\penalty300 2,\penalty300 \ldots,\penalty300 r_2\).

Ich benutze dieselben Bezeichnungen wie in meiner Note über die \(L\)-Funktionen (Göttinger Nachrichten 1917, S. 299--318).

Sind \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_r\) ein System von Grundeinheiten, so hat die Matrix von \((r+1)^{2}\) Elementen
\[\begin{pmatrix}1 & \log|\varepsilon_1^{(1)}| & \ldots & \log|\varepsilon_r^{(1)}| \\ 1 & \log|\varepsilon_1^{(2)}| & \ldots & \log|\varepsilon_r^{(2)}| \\ \hdotsfor{4} \\ 1 & \log|\varepsilon_1^{(r+1)}| & \ldots & \log|\varepsilon_r^{(r+1)}|\end{pmatrix}\]
eine von Null verschiedene Determinante und die reziproke Matrix möge sein:
\[\begin{pmatrix}\frac{1}{n}e_1 & \frac{1}{n}e_2 & \ldots & \frac{1}{n}e_{r+1} \\ e_1^{(1)} & e_2^{(1)} & \ldots & e_{r+1}^{(1)} \\ \hdotsfor{4} \\ e_1^{(r)} & e_2^{(r)} & \ldots & e_{r+1}^{(r)}\end{pmatrix}.\]
Es bestehen also die Gleichungen
\[\EqKey{or-eq-182-1}\frac{e_q}{n}+\sum_{k=1}^{r}e_q^{(k)}\log|\varepsilon_k^{(p)}|=\delta_{pq},\quad (p,q=1,2,\ldots,r+1)\tag{1}\]
\[\EqKey{or-eq-182-2}\left\{\begin{aligned}&\frac{1}{n}\sum_{q=1}^{r+1}e_q=1,\quad \sum_{q=1}^{r+1}e_q^{(p)}=0, \\ &\sum_{q=1}^{r+1}e_q\log|\varepsilon_p^{(q)}|=0,\quad (p=1,2,\ldots,r)\end{aligned}\right.\tag{2}\]
\[\EqKey{or-eq-182-3}\sum_{p=1}^{r+1}e_p^{(q)}\log|\varepsilon_k^{(p)}|=\delta_{kq}.\quad (k,q=1,2,\ldots,r)\tag{3}\]

Hierbei ist \(\delta_{pq}=1\), wenn \(p=q\), sonst gleich Null.

Unter dem log ist hier, wie auch späterhin, der reelle Wert zu verstehen.

\NFolio{HE18}{360}Aus \Go{or-eq-182-2}{(2)} entnimmt man noch die Werte von \(e_q\):
\[\begin{aligned}&e_q=1\quad\text{für}\quad q=1,2,\ldots,r_1, \\ &e_q=2\quad\text{für}\quad q\geqq r_1+1.\end{aligned}\]
Wir ordnen nun jeder von 0 verschiedenen Zahl \(\mu\) des Körpers \(k\) in folgender Weise eine Zahl vom absoluten Betrage 1 zu, die mit \(\lambda(\mu)\) bezeichnet werde:

Seien \(m_1\), \(m_2\), \(\ldots\) \(m_r\) beliebige ganze rationale Zahlen, so setzen wir
\[\EqKey{or-eq-186-4}\lambda(\mu)=\exp\left\{2\pi i\sum_{q=1}^{r}m_q\sum_{p=1}^{r+1}e_p^{(q)}\log|\mu^{(p)}|\right\}.\tag{4}\]
Für jedes feste System \(m\) ist so eine zahlentheoretische Funktion \(\lambda(\mu)\) definiert, welche ein \emph{Charakter der Zahl \(\mu\) nach den Einheiten} heiße und folgende Eigenschaften hat:

1) Für eine beliebige Einheit \(\eta\) des Körpers ist wegen \Go{or-eq-182-3}{(3)}
\[\lambda(\eta\mu)=\lambda(\mu).\]

Also ist \(\lambda(\mu)\) dem \emph{Ideal} \((\mu)\) zugeordnet.

2) \(|\lambda(\mu)|=1\),

3) \(\lambda(\alpha\cdot\beta)=\lambda(\alpha)\cdot\lambda(\beta)\) für beliebige von Null verschiedene Körperzahlen \(\alpha\), \(\beta\).

4) Ist \(\lambda(\mu)\) für alle ganzen Körperzahlen, also für alle Körperzahlen, gleich 1, so ist notwendig \(m_1=m_2=\ldots m_r=0\). Denn setzt man dann \(1+t\mu^{(p)}\) an Stelle von \(\mu^{(p)}\) und läßt \(t\) über rationale Werte gegen Null konvergieren, so folgt \(\sum\limits_{p=1}^{r}\Sic{41}m_qe_p^{(q)}=0\) für \(p=1,\ldots r+1\) und hieraus \(m_1=\ldots=m_r=0\).

Um die Funktion \(\lambda\) auch für Ideale zu erklären, welche nicht Hauptideale sind, verfahren wir folgendermaßen: Das System der Idealklassen des Körpers \(k\) (im gewöhnlichen weiteren Sinne genommen) denken wir uns durch eine Basis dargestellt, deren Elemente Primzahlpotenzgrad haben, aus jeder Basisklasse dann ein für allemal fest ein Ideal \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\ldots\) gewählt; endlich seien \(c_1\), \(c_2\), \(\ldots\) ihre Grade, also
\[\varrho_i=\mathfrak{r}_i^{c_i}\quad (i=1,2,\ldots)\]
Körperzahlen, vermittels deren wir die positiven Zahlen \(\tau_i^{(p)}\) definieren
\[\tau_i^{(p)}=\left|\sqrt[c_i]{\varrho_i^{(p)}}\right|.\quad (p=1,2,\ldots n;\ i=1,2,\ldots)\]

Diese \(\tau\) gehören natürlich nicht mehr dem Körper an. Ist dann \(\mathfrak{a}\) ein beliebiges Ideal, so gibt es ganze rationale Exponenten \(a_i\) (die \(\mkern-8mu\mo{c_i}\) eindeutig bestimmt sind), so daß
\NFolio{HE18}{361}\[\mathfrak{a}\mathfrak{r}_1^{a_1}\mathfrak{r}_2^{a_2}\ldots=\alpha\]
eine Körperzahl ist. Alsdann setzen wir
\[\lambda(\mathfrak{a})=\exp\left\{2\pi i\sum_{q=1}^{r}m_q\sum_{p=1}^{r+1}e_p^{(q)}\log\left|\frac{\alpha^{(p)}}{\tau_1^{(p)a_1}\tau_2^{(p)a_2}\ldots}\right|\right\}.\tag{5}\]
Daß diese Zahl, wenn die \(\tau\) und \(m\) einmal fest angenommen sind, nur von dem Ideal \(\mathfrak{a}\) abhängt, erkennt man daraus, daß der Ausdruck sich nicht ändert, wenn man \(\alpha\) durch eine assoziierte Zahl ersetzt, und daß er sich auch nicht ändert, wenn man die ganzen Zahlen \(a_i\) irgendwie anders wählt, also \(\mkern-8mu\mo{c_i}\) verändert. In dieser Arbeit denken wir uns die \(\tau\) den Bedingungen gemäß auf irgendeine Art fest gewählt; die Zahlen \(m\) lassen wir dagegen noch willkürlich.

Die idealtheoretische Funktion \(\lambda(\mathfrak{a})\) mag ein \emph{Charakter von \(\mathfrak{a}\) nach den Einheiten} heißen. Es gilt wieder:
\[\begin{aligned}&|\lambda(\mathfrak{a})|=1, \\ &\lambda(\mathfrak{a}\cdot\mathfrak{b})=\lambda(\mathfrak{a})\cdot\lambda(\mathfrak{b})\quad\text{für irgend zwei Ideale }\mathfrak{a},\mathfrak{b}\text{ des Körpers.}\end{aligned}\]
Jeder Charakter läßt sich ersichtlich aus \emph{\(r\) Grundcharakteren}
\[\lambda_q(\mathfrak{a})=\exp\left\{2\pi i\sum_{p=1}^{r+1}e_p^{(q)}\log\left|\frac{\alpha^{(p)}}{\tau_1^{(p)a_1}\tau_2^{(p)a_2}\ldots}\right|\right\}\quad (q=1,\ldots,r)\]
zusammensetzen, welche entstehen, wenn man eine der Zahlen \(m=1\), die andern gleich Null nimmt, und zwar ist
\[\EqKey{or-eq-194-6}\lambda(\mathfrak{a})=\lambda_1^{m_1}(\mathfrak{a})\lambda_2^{m_2}(\mathfrak{a})\ldots\lambda_r^{m_r}(\mathfrak{a}).\tag{6}\]

Einem jeden System von Grundeinheiten des Körpers entspricht natürlich eine bestimmte Art von Grundcharakteren.

Die Werte der \(r\) Charaktere \(\lambda_q(\mathfrak{a})\) in Verbindung mit der Zahl \(N(\mathfrak{a})\) bestimmen das Ideal \(\mathfrak{a}\) eindeutig, indem offenbar der Satz gilt:

\emph{Wenn zwei Ideale dieselben Grundcharaktere und die gleiche Norm besitzen, so sind sie identisch.}

Der Satz ist für zwei Hauptideale unmittelbar aus der Formel \Go{or-eq-182-1}{(1)} und Gl. \Go{or-eq-186-4}{(4)} abzulesen, und daraus ergibt sich seine Richtigkeit auch für zwei beliebige Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), indem man die Potenzen \(\mathfrak{a}^{h}\), \(\mathfrak{b}^{h}\) (\(h\) die Klassenzahl) betrachtet.

Die Charaktere allein ohne Hinzunahme der Norm bestimmen dagegen das Ideal nicht völlig. Denn es gibt Zahlen \(\mu\), wofür alle \(\lambda(\mu)=1\) sind, nämlich alle \(\mu\), unter deren Potenzen \((\mu^{k})\) rationale Ideale vorkommen.

\NFolio{HE18}{362}\Head{\SecKey{5-s2}\HeadMark{5-h200}{§ 2. Die Zetafunktionen mit Charakteren}§ 2.\NL Die Zetafunktionen mit Charakteren.}
Mit Hilfe eines Charakters \(\lambda(\mathfrak{a})\) nach den Einheiten bilde man die analytische Funktion der komplexen Variabeln \(s\), welche für \(\mathfrak{R}(s)>1\) durch
\[\zeta(s;\lambda)=\sum_{\mathfrak{r}}\frac{\lambda(\mathfrak{r})}{N(\mathfrak{r})^{s}}\]
(zu summieren über alle ganzen Ideale \(\mathfrak{r}\) des Körpers) dargestellt wird. Entsprechend definieren wir, wenn \(\mathfrak{f}\) ein beliebiges ganzes Ideal und \(\chi(\mathfrak{a})\) ein Charakter \(\mkern-8mu\mo{\mathfrak{f}}\) ist,
\[L(s;\lambda,\chi)=\sum_{\mathfrak{r}}\frac{\lambda(\mathfrak{r})\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}.\]
Beide Funktionen gestatten überdies wegen der Multiplikationsregel für \(\lambda\) und \(\chi\) eine \emph{Produktdarstellung} für \(\mathfrak{R}(s)>1\):
\[\EqKey{or-eq-201-7}\left\{\begin{aligned}\zeta(s;\lambda)&=\prod_{\mathfrak{p}}[1-\lambda(\mathfrak{p})N(\mathfrak{p})^{-s}]^{-1}, \\ L(s;\lambda,\chi)&=\prod_{\mathfrak{p}}[1-\lambda(\mathfrak{p})\chi(\mathfrak{p})N(\mathfrak{p})^{-s}]^{-1}\end{aligned}\right.\tag{7}\]
und stehen daher mit der Verteilung der Primideale in Zusammenhang (\(\mathfrak{p}\) durchläuft in dem Produkte alle Primideale).

Ist \(\lambda\) identisch 1, so haben wir es mit den gewöhnlichen \(\zeta\)- und \(L\)-Funktionen zu tun. Im andern Falle ist so zu jedem Körper, der unendlich viele Einheiten enthält, eine unendliche Serie neuer Funktionen definiert, welche von Bedeutung für das Studium verborgenerer Eigenschaften des Körpers sind. Ich werde hier meine von den \(\zeta\)- und \(L\)-Funktionen bekannten Methoden auf diese Funktionen anwenden, ohne wesentliche Modifikation läßt sich die Rechnung wie bei jenen durchführen. Sie findet sich im vorletzten Paragraphen dieser Arbeit.

Für die Anwendung auf die Verteilung der Primideale ist, wie zu erwarten, das Verhalten der Funktionen im Punkte \(s=1\) ausschlaggebend, sowie weiter auf der vertikalen Geraden durch 1. In dieser Hinsicht will ich in diesem Paragraphen unter Vorwegnahme der Tatsache, daß für \(\lambda\not\equiv 1\) die Funktionen auf der Geraden \(\mathfrak{R}(s)=1\) durchweg regulär sind, folgenden Satz beweisen:

\emph{Die Funktionen \(\zeta(s;\lambda)\) und \(L(s;\lambda,\chi)\) sind für \(\lambda\not\equiv 1\) auf der Geraden \(\mathfrak{R}(s)=1\) durchweg von Null verschieden.}

Zunächst wird, um den Gedanken möglichst klar hervortreten zu lassen, der Punkt \(s=1\) für sich erledigt, und zwar auf Grund einer \NFolio{HE18}{363}Methode, wie sie Herr \Sp{de la Vallée Poussin} zum Beweise des Nichtverschwindens der \Sp{Riemann}schen \(\zeta\)-Funktion auf der Geraden \(\mathfrak{R}(s)=1\) ersonnen hat, in Kombination mit bereits bekannten Sätzen über die gewöhnlichen \(\zeta\)- und \(L\)-Funktionen.

Sei \(s=1+\varepsilon\), \(\varepsilon>0\), so ist
\[\log|\zeta(1+\varepsilon;\lambda)|=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{\mathfrak{p}}\frac{\mathfrak{R}(\lambda(\mathfrak{p})^{m})}{N(\mathfrak{p})^{(1+\varepsilon)m}}.\]
Da nun \(\lambda\) eine Zahl vom absoluten Betrage 1 ist, so ist auf Grund der Kosinus-Ungleichung
\[\EqKey{or-eq-206-8}\left\{\begin{aligned}&3+4\cos\varphi+\cos 2\varphi=2(1+\cos\varphi)^{2}\geqq 0, \\ &3+4\mathfrak{R}(\lambda)+\mathfrak{R}(\lambda^{2})\geqq 0,\end{aligned}\right.\tag{8}\]
also
\[\begin{gathered}3\log|\zeta(1+\varepsilon)|+4\log|\zeta(1+\varepsilon;\lambda)|+\log|\zeta(1+\varepsilon;\lambda^{2})|\geqq 0, \\ |\zeta(1+\varepsilon)|^{3}\cdot|\zeta(1+\varepsilon;\lambda)|^{4}\cdot|\zeta(1+\varepsilon;\lambda^{2})|\geqq 1,\end{gathered}\]
oder
\[\EqKey{or-eq-206-9}|\varepsilon\zeta(1+\varepsilon)|^{3}\cdot\left|\frac{\zeta(1+\varepsilon;\lambda)}{\varepsilon}\right|^{4}\varepsilon\cdot|\zeta(1+\varepsilon;\lambda^{2})|\geqq 1.\tag{9}\]
Wäre nun \(\zeta(1;\lambda)=0\), wo \(\lambda\) nicht identisch 1, so wäre, weil \(\zeta(s;\lambda)\) regulär, der Grenzwert
\[\lim_{\varepsilon=0}\frac{\zeta(1+\varepsilon;\lambda)}{\varepsilon}=\zeta'(1;\lambda)\]
endlich, während \(\lim\limits_{\varepsilon=0}\varepsilon\zeta(1+\varepsilon)\) eine endliche von Null verschiedene Zahl ist, da die \(\zeta\)-Funktion in 1 einen einfachen Pol hat. Lassen wir daher in \Go{or-eq-206-9}{(9)} \(\varepsilon\) gegen Null konvergieren, so müßte, da auch der letzte Faktor regulär ist, die linke Seite gegen Null konvergieren, im Widerspruch mit der Ungleichung.

Also ist
\[\zeta(1;\lambda)\neq 0.\]
Die entsprechende Tatsache für \(L(1;\lambda,\chi)\) wird in ähnlicher Weise bewiesen, indem wir uns auf den früher von mir bewiesenen Satz stützen, daß \(L(1,\chi)\neq 0\).

Bilden wir nämlich
\[\EqKey{or-eq-208-10}F(s;\lambda)=\prod_{\chi}L(s;\lambda,\chi),\tag{10}\]
worin das Produkt über sämtliche Charaktere \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\) zu erstrecken ist, so wird bekanntlich
\[F(s;\lambda)=\prod_{\mathfrak{p}}[1-\lambda^{f}(\mathfrak{p})N(\mathfrak{p})^{-fs}]^{-e},\quad (\mathfrak{p},\mathfrak{f})=1\] \NFolio{HE18}{364}worin \(e\), \(f\) ganze rationale von \(\mathfrak{p}\) abhängige Zahlen sind, deren Produkt gleich der Anzahl \(h(\mathfrak{f})\) der Klassen \(\mkern-8mu\mo{\mathfrak{f}}\) ist.

Ist nun \(\lambda\) identisch 1, so hat, wie schon erwähnt, \(F(s;1)\) bei \(s=1\) einen einfachen Pol. Ist \(\lambda\) nicht identisch 1, so sind alle Faktoren in \Go{or-eq-208-10}{(10)} also auch \(F(s;\lambda)\) regulär bei \(s=1\).

Auf Grund dieser beiden Tatsachen gestattet die wie oben zu beweisende Ungleichung
\[|F(1+\varepsilon;1)|^{3}\cdot|F(1+\varepsilon;\lambda)|^{4}\cdot|F(1+\varepsilon;\lambda^{2})|\geqq 1\]
offenbar den gleichen Schluß zu machen, daß für \(\lambda\not\equiv 1\)
\[F(1;\lambda)\neq 0.\]
ist. Derselbe Gedanke ergibt auch den Nachweis des Nichtverschwindens dieser Funktionen auf der ganzen Geraden \(\sigma=1\). Denn offenbar gelten für beliebiges reelles \(t\) auf Grund der Produktdarstellung und der Ungleichung \Go{or-eq-206-8}{(8)} wieder für \(\varepsilon>0\) die Ungleichungen
\[\begin{gathered}|\zeta(1+\varepsilon)|^{3}\cdot|\zeta(1+\varepsilon+ti;\lambda)|^{4}\cdot|\zeta(1+\varepsilon+2ti;\lambda^{2})|\geqq 1, \\ |F(1+\varepsilon\Sic{42})|^{3}\cdot|F(1+\varepsilon+ti;\lambda)|^{4}\cdot|F(1+\varepsilon+2ti;\lambda^{2})|\geqq 1,\end{gathered}\]
und wegen des regulären Verhaltens der zweiten und dritten Faktoren bei \(\varepsilon=0\) kann daher der zweite Faktor nicht Null werden.

\Head{\SecKey{5-s3}\HeadMark{5-h211}{§ 3. Die Verteilung der Charaktere für Primideale}§ 3.\NL Die Verteilung der Charaktere für Primideale.}
Es soll jetzt gezeigt werden, wie das Nichtverschwinden unserer \(\zeta\)- und \(L\)-Funktionen wieder zu einem Satz über die Existenz unendlich vieler Primideale von bestimmten Eigenschaften führt.

Die Werte der \(r\) Grundcharaktere
\[\lambda_1(\mathfrak{a}),\lambda_2(\mathfrak{a}),\ldots\lambda_r(\mathfrak{a})\]
sind komplexe Zahlen vom Betrage 1. Natürlich gibt es nicht zu einem beliebigen System komplexer Zahlen \(\varkappa_1\), \(\ldots\), \(\varkappa_r\) vom Betrage 1 ein Ideal \(\mathfrak{a}\), dessen Charaktere \(\lambda_1\), \(\ldots\), \(\lambda_r\) diese Werte haben. Wohl aber gibt es Ideale \(\mathfrak{a}\), deren Charaktere mit beliebiger Genauigkeit mit \(\varkappa_1\), \(\ldots\), \(\varkappa_r\) übereinstimmen, und zwar kann man sogar für \(\mathfrak{a}\) Primideale einer beliebig vorgeschriebenen Klasse \(\mkern-8mu\mo{\mathfrak{f}}\) wählen. Das ist der in Aussicht genommene Satz, der also genauer so formuliert werden mag:

I. \emph{Sind \(\varkappa_1\), \(\ldots\), \(\varkappa_r\) beliebige Zahlen vom Betrage \(1\), \(\delta\) eine beliebige positive Größe, so gibt es in jeder Idealklasse \(\mkern-8mu\mo{\mathfrak{f}}\) unendlich viele Primideale 1. Grades \(\mathfrak{p}\), wofür die \(r\) Ungleichungen}
\[|\lambda_q(\mathfrak{p})-\varkappa_q|<\delta\quad (q=1,2,\ldots,r)\]
\emph{bestehen.}

\NFolio{HE18}{365}Da
\[\lambda_q(\mathfrak{a})=\exp\left\{2\pi i\sum_{p=1}^{r+1}e_p^{(q)}\log\left|\frac{\alpha^{(p)}}{\tau_1^{(p)a_1}\tau_2^{(p)a_2}}\ldots\right|\right\}.\]
so können wir unsern Satz auch so aussprechen:

II. \emph{Ist \(\mathfrak{a}\) ein festes Ideal, prim zu \(\mathfrak{f}\), und lassen wir \(\mathfrak{p}\) alle Primideale, wofür}
\[\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}},\text{ \emph{also} }\mathfrak{a}\mathfrak{p}=\alpha\text{ \emph{eine Zahl ist,}}\]
\emph{durchlaufen, so liegen im \(r\)-dimensionalen Raume die Punkte mit den Koordinaten}
\[\EqKey{or-eq-216-11}c_q(\mathfrak{p}\mathfrak{a})=\sum_{p=1}^{r+1}e_p^{(q)}\log|\alpha^{(p)}|\quad (q=1,\ldots,r)\tag{11}\]
\emph{überall dicht \(\mkern-8mu\mo{1}\).}

Reduktion von \(c_q(\mathfrak{p}\mathfrak{a})\) \(\mkern-8mu\mo{1}\) bedeutet offenbar Übergang von \(\alpha\) zu einer geeigneten assoziierten Zahl. Nimmt man zu \Go{or-eq-216-11}{(11)} noch die Gleichung
\[\Sic{43}\sum_{p=1}^{r+1}e_p\log|\alpha^{(p)}|=\log\sqrt[n]{|N(\alpha)|}\]
und löst das so entstehende Gleichungssystem nach \(\log|\alpha^{(p)}|\) auf, so kommt
\[\log\left|\frac{\alpha^{(p)}}{\sqrt[n]{N(\alpha)}}\right|=\sum_{q=1}^{r}c_q(\mathfrak{a}\mathfrak{p})\log|\varepsilon_q^{(p)}|\quad (p=1,\ldots,r+1).\]
Läßt man daher \(\alpha=\mathfrak{a}\mathfrak{p}\) sämtliche Zahlen (auch die assoziierten) durchlaufen, wo \(\mathfrak{p}\) ein Primideal mit \(\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}}\) ist, so liegen die \(r\) Zahlen
\[x_1=\left|\frac{\alpha^{(p)}}{\sqrt[n]{N(\alpha)}}\Sic{44}\right|,\ldots,x_r=\left|\frac{\alpha^{(r)}}{\sqrt[n]{N(\alpha)}}\right|\]
im Bereich der positiven \(x\) überall dicht.

Dafür endlich läßt sich auch sagen: Sind \(a_p\), \(b_p\) (\(p=1,\ldots,r\)) \(r\) Paare positiver Zahlen und \(a_p<b_p\), so gibt es zu jedem \(\mathfrak{a}\) (prim zu \(\mathfrak{f}\)) unendlich viele Primideale \(\mathfrak{p}\), derart, daß
\[\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}},\quad \mathfrak{a}\mathfrak{p}=\alpha\]
und
\[a_p<\left|\frac{\alpha^{(p)}}{\sqrt[n]{N(\alpha)}}\right|<b_p\quad (p=1,\ldots,r).\]

In der Formulierung II will ich den Satz jetzt beweisen.

Sei also \(\mathfrak{a}\) ein beliebiges zu \(\mathfrak{f}\) primes Ideal, \(\lambda\) ein Charakter nach den Einheiten, welcher nicht identisch 1 ist, dann erkennt man zunächst, daß die Funktion
\NFolio{HE18}{366}\[P(s;\lambda,\mathfrak{a})=\sum_{\substack{\mathfrak{p} \\ \mathfrak{a}\mathfrak{p}\sim 1(\mathfrak{f})}}\frac{\lambda(\mathfrak{p}\mathfrak{a})}{N(\mathfrak{p})^{s}}\]
regulär im Punkte \(s=1\) (sogar auf der Vertikalen \(\mathfrak{R}(s)=1\)) ist.

In der Tat ist nach \Go{or-eq-201-7}{(7)}
\[\log L(s;\lambda,\chi)=\sum_{\mathfrak{p}}\frac{\lambda(\mathfrak{p})\chi(\mathfrak{p})}{N(\mathfrak{p})^{s}}+g(s),\]
wo \(g(s)\) für \(\mathfrak{R}(s)>\frac{1}{2}\) regulär. Aus der bekannten Eigenschaft der Gruppencharaktere \(\mkern-8mu\mo{\mathfrak{f}}\):
\[\sum_{\chi}\chi(\mathfrak{m})=\left\{\begin{aligned}&0,&&\text{wenn }\mathfrak{m}\not\sim 1\Mod{\mathfrak{f}}, \\ &h(\mathfrak{f}),&&\text{wenn }\mathfrak{m}\sim 1\Mod{\mathfrak{f}}\end{aligned}\right.\]
folgt daher durch Summation über alle \(h(\mathfrak{f})\) Charaktere \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\)
\[\lambda(\mathfrak{a})\sum_{\chi}\chi(\mathfrak{a})\log L(s;\lambda,\chi)=h(\mathfrak{f})\sum_{\substack{\mathfrak{p} \\ \mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}}}}\frac{\lambda(\mathfrak{p}\mathfrak{a})}{N(\mathfrak{p})^{s}}+g_1(s),\]
worin die Summe rechts über die Primideale \(\mathfrak{p}\) mit \(\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}}\) zu erstrecken ist, \(g_1(s)\) wieder für \(\mathfrak{R}(s)>\frac{1}{2}\) regulär ist. Da nun nach dem vorigen Paragraphen die \(L(s;\lambda,\chi)\) auf der Geraden \(\mathfrak{R}(s)=1\) regulär und von Null verschieden sind, sobald \(\lambda\not\equiv 1\), so folgt unsere Behauptung über \(P(s;\lambda,\mathfrak{a})\).

Dagegen wird \(P(s;1,\mathfrak{a})\) bei Annäherung an den Punkt 1 unendlich wie \(-\frac{1}{h(\mathfrak{f})}\log(s-1)\).

Um nun zu zeigen, daß in dem Einheitswürfel
\[\EqKey{or-eq-223-12}0\leqq x_q\leqq 1\quad (q=1,\ldots,r)\tag{12}\]
die \(\mkern-8mu\mo{1}\) genommenen Punkte
\[c_q(\alpha)=\sum_{p=1}^{r+1}e_p^{(q)}\log|\alpha^{(p)}|\quad (q=1,\ldots,r)\]
für \(\alpha=\mathfrak{a}\mathfrak{p}\) überall dicht liegen, konstruieren wir uns eine \emph{endliche} \Sp{Fourier}sche Reihe nach \(x_1\), \(\ldots\), \(x_r\)
\[\varphi(x_1,\ldots,x_r)=a_0+\sum_{m_1,\ldots,m_r}a(m_1,\ldots,m_r)e^{2\pi i(m_1x_1+\ldots+m_rx_r)},\]
welche folgende Eigenschaften haben soll:

1. Sei \(J\) ein beliebiges Gebiet im Innern des Würfels \Go{or-eq-223-12}{(12)}, etwa selbst ein kleiner Würfel, \(A\) sei der übrige Teil des Würfels \Go{or-eq-223-12}{(12)}, der nicht zu \(J\) gehört; \(\varphi\) soll nun durchweg reell sein und
\[\EqKey{or-eq-224-13}\varphi(x_1,\ldots,x_r)<0\quad\text{in }A.\tag{13}\]

\NFolio{HE18}{367}2. Das konstante Glied von \(\varphi\) sei
\[a_0>0.\]
Eine derartige Reihe kann man sich leicht verschaffen, wenn man die \Sp{Fourier}entwicklung einer Funktion, die in \(A\) negativ ist, während sie in \(J\) große positive Werte haben soll, an einer geeigneten Stelle abbricht.

Wir bezeichnen weiter mit \(\varphi(\mathfrak{p})\) den Wert der Reihe \(\varphi\), den sie im Punkte \(c_q(\mathfrak{a}\mathfrak{p})\) hat, und ferner mit \(\mathfrak{p}_J\) und \(\mathfrak{p}_A\) die Primideale, deren Zahlen \(c_q(\mathfrak{a}\mathfrak{p})\) entsprechend \(\mkern-8mu\mo{1}\) in \(J\) und \(A\) liegen. Dann gilt offenbar die Identität (für \(\mathfrak{R}(s)>1\))
\[\EqKey{or-eq-226-14}a_0P(s;1,\mathfrak{a})+\sum_{m_1,\ldots,m_r}a(m_1,\ldots,m_r)P(s;\lambda_1^{m_1}\lambda_2^{m_2}\ldots\lambda_r^{m_r},\mathfrak{a})=\sum_{\mathfrak{a}\mathfrak{p}\sim 1(\mathfrak{f})}\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})^{s}}.\tag{14}\]
Auf der linken Seite steht eine endliche Summe, die wegen \(a_0>0\) positiv unendlich groß wird, wenn wir \(s\) über reelle Werte abnehmend gegen 1 konvergieren lassen. Die rechte Seite dagegen ist wegen \Go{or-eq-224-13}{(13)}
\[\sum\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})^{s}}=\sum\frac{\varphi(\mathfrak{p}_J)}{N(\mathfrak{p}_J)^{s}}+\sum\frac{\varphi(\mathfrak{p}_A)}{N(\mathfrak{p}_A)^{s}}<\sum\frac{\varphi(\mathfrak{p}_J)}{N(\mathfrak{p}_J)^{s}}.\]
Also wächst
\[\sum_{\mathfrak{p}_J}\frac{\varphi(\mathfrak{p}_J)}{N(\mathfrak{p}_J)^{s}}\]
über alle Grenzen, wenn \(s\) an 1 heranrückt, die Reihe muß also unendlich viele Elemente enthalten, und insbesondere muß auch
\[\sum_{\mathfrak{p}_J}\frac{1}{N(\mathfrak{p}_J)}\]
divergieren.

Zum Beweise der beiden naheliegenden Vermutungen
\[\begin{gathered}\sum\frac{1}{N(\mathfrak{p}_J)^{s}}=\frac{V_J}{h(\mathfrak{f})}\log\frac{1}{s-1}+g(s), \\ \pi_J(x)\text{ asymptotisch gleich }\frac{V_J}{h(\mathfrak{f})}\frac{x}{\log x},\end{gathered}\]
wo bedeutet: \(V_J\) das Volumen von \(J\), \(g(s)\) eine bei \(s=1\) endlich bleibende Funktion, \(\pi_J(x)\) die Anzahl der Primideale \(\mathfrak{p}_J\), deren Norm \(\leqq x\) ist, reichen die Hilfsmittel allein nicht aus, welche man bei den bisher behandelten Problemen über die Verteilung der Primideale benutzt. Denn zum Beweise der genannten Behauptungen hätte man an Stelle von \(\varphi\) diejenige \emph{unendliche} \Sp{Fourier}reihe zu nehmen, die in \(A\) gleich 0, in \(J\) gleich 1 ist, und in der Identität \Go{or-eq-226-14}{(14)} hätten wir auf der linken Seite dann eine Reihe, deren analytischer Charakter erst durch eine besondere Untersuchung festgestellt werden müßte.

\NFolio{HE18}{368}\Head{\SecKey{5-s4}\HeadMark{5-h228}{§ 4. Das analytische Verhalten der Zetafunktionen mit Charakteren und ihre Funktionalgleichung}§ 4.\NL Das analytische Verhalten der Zetafunktionen mit Charakteren und ihre Funktionalgleichung.}
Es bleibt noch zu zeigen, daß die oben eingeführten Zetafunktionen ganze transzendente Funktionen sind und einer Funktionalgleichung genügen, was nun genau nach der Methode geschehen soll, die ich bei der \Sp{Dedekind}schen Zetafunktion angewandt habe.

Ich benutze dieselben Bezeichnungen wie in meiner früheren Arbeit, nur daß ich die Grundeinheiten jetzt mit \(\varepsilon\) statt mit \(\eta\) bezeichne. Ist \(\mu\) eine Körperzahl, \(\lambda(\mu)\) ein Charakter nach den Einheiten (der als nicht identisch 1 angenommen wird), so setzen wir unter Benutzung der Größen \(e_p\) aus \Go{or-5-s1}{§ 1} (\(e_p=1\), wenn \(k^{(p)}\) reell, sonst \(=2\)) zunächst das einzelne Glied der Zetareihe in die Form
\[\frac{\lambda(\mu)}{|N(\mu)|^{s}}=\prod_{p=1}^{r+1}|\mu^{(p)}|^{-se_p+2\pi i\sum\limits_{q=1}^{r}m_qe_p^{(q)}},\]
sodann führen wir mit Hilfe eines nachher zu definierenden positiven \(c\) für den einzelnen Faktor des Produktes das \(\Gamma\)-Integral ein, und zwar für reelle Körper \(k^{(p)}\):
\[\begin{gathered}|c^{\frac{1}{2}}\mu^{(p)}|^{-se_p+2\pi i\sum\limits_{q=1}^{r}m_qe_p^{(q)}}\Gamma\left(\frac{se_p}{2}-\pi i\sum_{q=1}^{r}m_qe_p^{(q)}\right) \\ =\int\limits_{0}^{\infty}e^{-c|\mu^{(p)}|^{2}t_p}t_p^{\frac{se_p}{2}-\pi i\sum\limits_{q=1}^{r}m_qe_p^{(q)}}\frac{dt_p}{t_p},\end{gathered}\]
für imaginäre Körper den entsprechenden Ausdruck, aber mit \(2c\) an Stelle von \(c\). In dem Produkt über die Indizes \(p\) treten dann die Größen auf:
\[\Gamma(s;\lambda)=\prod_{p=1}^{r+1}\Gamma\left(\frac{se_p}{2}-\pi i\sum_{q=1}^{r}m_qe_p^{(q)}\right),\tag{15}\]
\[\gamma(\lambda)=\exp\left\{\pi i\log 2\sum_{p=r_1+1}^{r+1}\sum_{q=1}^{r}m_qe_p^{(q)}\right\}.\]
Letztere Größe, von dem Faktor 2 bei imaginären \(k^{(p)}\) herrührend, ist von \(s\), \(\mu\) unabhängig und hat den Betrag 1. Wenn \(r_2=0\), ist natürlich \(\gamma=1\) zu setzen.

Sei nun \(\mathfrak{f}\) irgendein ganzes Ideal des Körpers \(\neq 1\), \(\chi(\mathfrak{r})\) ein \emph{eigentlicher} Charakter \(\mkern-8mu\mo{\mathfrak{f}}\), \(\mathfrak{c}\) ein festes Hilfsideal, so daß
\[\mathfrak{c}\mathfrak{f}=\omega\] \NFolio{HE18}{369}eine Zahl ist, so definieren wir für jedes Ideal \(\mathfrak{a}\) die Thetafunktion
\[\EqKey{or-eq-231-16}\vartheta(t;\chi,\mathfrak{a})=\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{c})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\},\tag{16}\]
worin
\[c=c(\mathfrak{a})=\frac{\pi}{\sqrt[n]{dN(\mathfrak{a}^{2}\mathfrak{c})}}\]
und die Summe über sämtliche Zahlen \(\mu\) des Ideals \(\mathfrak{a}\mathfrak{c}\) zu erstrecken ist. Die Definition \Go{or-eq-231-16}{(16)} soll für \(\mathfrak{f}=1\) durch folgende ersetzt werden:
\[\vartheta(t;\chi,\mathfrak{a})=\chi\left(\frac{1}{\mathfrak{a}}\right)\sum_{\mu\equiv 0(\mathfrak{a})}\exp\left\{-c\sum_{p=1}^{n}|\mu^{(p)}|^{2}t_p\right\}\quad (\mathfrak{c}=1,\omega=1),\]
in der Summe tritt hier das Glied mit dem Exponenten 0 auf, und es ist in meiner früheren Bezeichnung für \(\mathfrak{f}=1\)
\[\vartheta(t;\chi,\mathfrak{a})=\chi\left(\frac{1}{\mathfrak{a}}\right)\vartheta(t;\mathfrak{a}).\]
In \emph{jedem} Falle gilt die dort bewiesene Transformationsformel
\[\EqKey{or-eq-231-17}\vartheta(t;\chi,\mathfrak{a})=\frac{W(\chi)}{\sqrt{t_1\ldots,t_n}}\Sic{45}\vartheta\left(\frac{1}{t};\chi\Sic{46},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)\tag{17}\]
mit
\[W(\chi)W(\overline{\chi})=1,\]
speziell ist
\[W(\chi)=\chi(\mathfrak{d})\quad\text{für}\quad\mathfrak{f}=1.\]

Nachdem so der Anschluß an die Formeln meiner früheren Arbeit hergestellt ist, nehme ich \(\mathfrak{c}=\mathfrak{f}^{-1}\), also \(\omega=1\), eine Vereinfachung, die ich damals übersehen habe.

Wir betrachten nun die Teilsumme
\[\zeta(s;\lambda,\chi,\mathfrak{a})=\sum_{\mathfrak{r}\mathfrak{a}\mathfrak{f}^{-1}\sim 1}\frac{\lambda(\mathfrak{r})\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}},\]
welche über alle Ideale \(\mathfrak{r}\) (\(\neq 0\)) der Klasse \(\mathfrak{a}^{-1}\mathfrak{f}\) zu erstrecken ist, und erhalten auf dem alten Wege
\[\begin{gathered}\gamma(\lambda)\lambda\left(\frac{\mathfrak{a}}{\mathfrak{f}}\right)A^{s}\Gamma(s;\lambda)\zeta(s;\lambda,\chi,\mathfrak{a})= \\ =\frac{2^{r_1-1}nR}{w}\int\limits_{u=0}^{\infty}\int\limits_{-\frac{1}{2}}\ldots\int\limits^{+\frac{1}{2}}\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}\exp\left\{2\pi i\sum_{q=1}^{r}m_qx_q\right\}dx_1\ldots dx_r\frac{du}{u}.\end{gathered}\tag{18}\]
Die neuen Veränderlichen \(u\), \(x_1\), \(\ldots\), \(x_r\) hängen dabei mit den alten \(t_1\), \(\ldots\), \(t_{r+1}\) durch
\[\EqKey{or-eq-233-19}t_p=u\exp\left\{2\Sic{47}\sum_{q=1}^{r}x_q\log|\varepsilon_q^{(p)}|\right\}\quad (p=1,\ldots,r+1)\tag{19}\] \NFolio{HE18}{370}zusammen, und \(A\) ist die positive Zahl
\[A=(dN(\mathfrak{f})\pi^{-n}2^{-2r_2})^{\frac{1}{2}}.\]
Die Integration über \(x_1\), \(\ldots\), \(x_r\) bringt, da nicht alle \(m\) Null sind, das Glied der Thetareihe mit dem Exponenten Null zum Wegfall, wenn ein solches in der Reihe auftritt.

Das Integral über \(u\) wird zerlegt in die beiden Integrale über \(u\) von 0 bis 1 und von 1 bis \(\infty\), im ersten \(\frac{1}{u}\) als neue Variable eingeführt, die Transformationsformel \Go{or-eq-231-17}{(17)} angewandt und endlich berücksichtigt, daß der Integrationsbereich der \(x\) symmetrisch zum Nullpunkt liegt. So ergibt sich
\[\EqKey{or-eq-234-20}\left\{\begin{aligned}&\gamma(\lambda)A^{s}\Gamma(s;\lambda)\zeta(s;\lambda,\chi,\mathfrak{a})=\xi(s;\lambda,\chi,\mathfrak{a}), \\ &\lambda(\mathfrak{a}\mathfrak{f}^{-1})\xi(s;\lambda,\chi,\mathfrak{a})=g(s;\lambda,\chi,\mathfrak{a})+W(\chi)g\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right),\end{aligned}\right.\tag{20}\]
worin gesetzt ist
\[g(s;\lambda,\chi,\mathfrak{a})=\frac{2^{r_1-1}nR}{w}\int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\ldots\int\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}\exp\left\{2\pi i\sum_{q=1}^{r}m_qx_q\right\}dx_1\ldots dx_r\frac{du}{u}.\]
Daraus folgt
\[\lambda\Sic{48}\left(\frac{1}{\mathfrak{a}\mathfrak{d}}\right)\xi\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)=g\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)+W(\overline{\chi})g(s;\lambda,\chi,\mathfrak{a}),\]
das heißt

\emph{\(\xi(s;\lambda,\chi,\mathfrak{a})\) ist eine ganze transzendente Funktion von \(s\), wenn \(\lambda\) nicht identisch \(1\) ist, und genügt der Funktionalgleichung}
\[\xi\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)=W(\overline{\chi})\overline{\lambda}(\mathfrak{f}\mathfrak{d})\xi(s;\lambda,\chi,\mathfrak{a}).\]

Nach seiner Definition hängt \(\xi\) nicht von \(\mathfrak{a}\) selbst, sondern nur von der Idealklasse \(\mathfrak{a}\) ab. Durch Summation über die sämtlichen Idealklassen folgt daher:

\emph{Die Funktion}
\[\EqKey{or-eq-237-21}\xi(s;\lambda,\chi)=\gamma(\lambda)A^{s}\Gamma(s;\lambda)L(s;\lambda,\chi)\tag{21}\]
\emph{ist eine ganze transzendente Funktion von \(s\) und genügt der Funktionalgleichung}
\[\xi(1-s;\overline{\lambda},\overline{\chi})=W(\overline{\chi})\overline{\lambda}(\mathfrak{f}\mathfrak{d})\xi(s;\lambda,\chi).\]

Voraussetzung hierbei ist nur, daß \(\lambda\) nicht identisch 1 und daß \(\chi\) ein eigentlicher Charakter \(\mkern-8mu\mo{\mathfrak{f}}\) ist, sobald \(\mathfrak{f}\neq 1\).

Die „trivialen“ Nullstellen von \(L(s;\lambda,\chi)\), den Polen von \(\Gamma(s;\lambda)\) entsprechend, liegen auf (\(r+1\)) Geraden, die parallel zur reellen Achse \NFolio{HE18}{371}der \(s\)-Ebene verlaufen. Es wäre von Interesse, festzustellen, ob diese (\(r+1\)) Geraden alle voneinander verschieden sein müssen, wie es z. B. beim quadratischen Körper der Fall ist.

Die \emph{Bedeutung dieser Funktionen} liegt, abgesehen von den Anwendungen auf die Theorie der Verteilung der Primideale, zunächst auf dem Gebiet der \emph{Funktionentheorie}. Bei festem \(\mathfrak{f}\) bildet nämlich erst die Gesamtheit aller \(L(s;\lambda,\chi)\) für alle Charaktere ein \emph{Äquivalent für die Thetareihe}, mit der sie durch \Go{or-eq-234-20}{(20)} verknüpft sind. Denn ersichtlich sind die \(\xi(s;\lambda,\chi,\mathfrak{a})\) nichts anderes als die \emph{\Sp{Fourier}koeffizienten} von
\[\EqKey{or-eq-240-22}G(s;x_1,\ldots,x_r)=\int\limits_{0}^{\infty}\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}\frac{du}{u},\tag{22}\]
als Funktion von \(x_1\), \(\ldots\), \(x_r\) betrachtet. (Für die \(t\) sind unter dem Integralzeichen die \(u\), \(x\) nach \Go{or-eq-233-19}{(19)} einzutragen.) Übrigens ist \(G\), wie durch gliedweise Integration der Thetareihe folgt, ein spezieller Fall der „Zetafunktionen \(n\)-ter Ordnung“, die bereits aus Untersuchungen der Herren \Sp{Lerch}, \Sp{Epstein} u. a. bekannt sind. Aus \Go{or-eq-237-21}{(21\Sic{49})} folgt aber weiter nach dem \Sp{Fourier}schen Integraltheorem die Umkehrung
\[\vartheta(t;\chi,\mathfrak{a})=\frac{n}{4\pi i}\int\limits_{a-i\infty}^{a+i\infty}G(s;x_1,\ldots,x_r)u^{-\frac{ns}{2}}ds,\]
eine Schlußweise, deren Durchführung im Gebiet der analytischen Funktionen wir den schönen Untersuchungen von Herrn \Sp{Mellin}\Fn{Abriß einer einheitlichen Theorie der Gamma- und hypergeometrischen Funktionen, Math. Ann. 68 (1910), S. 305--337.} verdanken. Setzen wir hier für \(G\) die \Sp{Fourier}entwicklung mit den Koeffizienten \(\xi(s;\lambda,\chi,\mathfrak{a})\) ein, so erhält man eine Darstellung der Funktion \(\vartheta\) von (\(r+1\)) Variabeln durch die Gesamtheit der \(\xi\), aus welchen dann hervorgeht, daß die Funktionalgleichung der \(\xi\) ihrerseits die Transformationsformel der Thetafunktion zur Folge hat --- wie es bekanntlich bei der \Sp{Riemann}schen Zetafunktion der Fall ist.

Eine ähnliche Verwendung der Funktionen \(\xi\) hat mich nun dazu geführt, für jeden algebraischen Zahlkörper eine ihm zugehörige Gattung analytischer Funktionen von \(n\) (oder weniger) Variabeln zu konstruieren, die eine Reihe sehr merkwürdiger Eigenschaften besitzen und als ein Analogon zur Exponentialfunktion und den elliptischen Modulfunktionen im rationalen Körper bezeichnet werden können. Besonders evident ist die Analogie, wenn es sich um einen total reellen Körper handelt, für diesen haben die in Rede stehenden Funktionen eine nahe Beziehung zu den \NFolio{HE18}{372}Modulfunktionen von \(n\) Veränderlichen, die bereits öfter untersucht worden sind. Meine Theorie liefert in dieser Hinsicht als wichtigstes Resultat die \emph{Existenz und die Transformationsgleichung derjenigen Funktion von \(n\) Variabeln, welche der Funktion \(\log\eta(\omega)\) entspricht}, was ich mit den bisher bekannten Hilfsmitteln vergeblich zu beweisen versucht habe.

Eine ganz besondere Bedeutung aber gewinnen die Funktionen mit \(\lambda\)-Charakteren für die Theorie der Reziprozitätsgesetze und der relativ \Sp{Abel}schen Zahlkörper, wenn man in Verallgemeinerung bekannter Gedankengänge den Zusammenhang studiert, der zwischen den Funktionen eines Grundkörpers und denen eines Oberkörpers besteht. Ich komme hierauf bei einer andern Gelegenheit ausführlich zurück.

Es ist nun noch eine --- mit einem engeren Äquivalenzbegriff zusammenhängende --- Ergänzung notwendig, die ich für reelle quadratische Körper im folgenden Paragraphen entwickle.

\Head{\SecKey{5-s5}\HeadMark{5-h244}{§ 5. Reelle quadratische Zahlkörper}§ 5.\NL Reelle quadratische Zahlkörper.}
Für solche Körper, unter deren Konjugierten auch reelle Körper vorkommen, lassen sich unter Umständen noch die Quadratwurzeln aus den Charakteren \(\lambda(\mu)\) derart als Funktionen von \(\mu\) definieren, daß die Produktregel in Gültigkeit bleibt. Im reellen quadratischen Körper mit der Grundeinheit \(\varepsilon\) (\(\varepsilon>1\)) z. B. lautet zunächst das Schema der Größen \(\frac{e_p}{n}\), \(e_p^{(q)}\)
\[\begin{pmatrix}\frac{1}{2}, & \frac{1}{2} \\ \frac{1}{2\log|\varepsilon|}, & \frac{-1}{2\log|\varepsilon|}\end{pmatrix}.\]
Alle Charaktere sind Potenzen von
\[\lambda(\mu)=\exp\left\{\pi i\frac{\log|\mu|-\log|\mu'|}{\log|\varepsilon|}\right\},\]
und die Funktion
\[\Gamma(s;\lambda^{m})=\Gamma\left(\frac{s}{2}-\frac{m\pi i}{2\log|\varepsilon|}\right)\Gamma\left(\frac{s}{2}+\frac{m\pi i}{2\log|\varepsilon|}\right).\]
Nunmehr nehmen wir an, daß die Norm der Grundeinheit gleich \(-1\) sei. Setzen wir dann für jede Körperzahl \(\mu\) (\(\neq 0\))
\[\lambda_0(\mu)=\exp\left\{\pi im\frac{\log|\mu|-\log|\mu'|}{2\log|\varepsilon|}\right\}\operatorname{sgn}(\mu\mu')^{m},\]
wo \(m\) ganz rational, so ändert sich \(\lambda_0(\mu)\) nicht, wenn man \(\mu\) durch eine assoziierte Zahl ersetzt, und es ist wieder
\[\lambda_0(\alpha\beta)=\lambda_0(\alpha)\cdot\lambda_0(\beta).\] \NFolio{HE18}{373}Für gerade \(m\) stimmt \(\lambda_0\) mit den Charakteren \(\lambda^{\frac{m}{2}}\) überein. Wir wollen die Funktionalgleichung für die Funktion\Sic{50} \(L\) ableiten, welche mit ungeradem \(m\) bei \(\lambda_0\) gebildet sind.

Zu diesem Zwecke entnehmen wir aus den Beziehungen, welche ich als Gl. \Go{or-eq-194-6}{(6)}--\Go{or-eq-208-10}{(10)} in meiner Arbeit über die \(L\)-Funktionen bewies, folgende Formel:
\[\EqKey{or-eq-246-23}\begin{gathered}\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\exp\{-c[(\mu+v)^{2}t+(\mu'+v')^{2}t']\}\cdot\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right)= \\ =\frac{W(\chi)}{\sqrt{tt'}}\sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\mathfrak{d}}\right)}\exp\left\{-c'\left(\frac{\nu^{2}}{t}+\frac{\nu'^{2}}{t'}\right)+2\pi i(\nu v+\nu'v')\right\}\chi\Sic{51}(\nu\mathfrak{a}\mathfrak{d}).\end{gathered}\tag{23}\]
Hierbei bedeuten \(v\), \(v'\) irgendwelche Größen, \(\chi\) ist ein eigentlicher Charakter \(\mkern-8mu\mo{\mathfrak{f}}\) (falls \(\mathfrak{f}\neq 1\)), und
\[c=c(\mathfrak{a})=\frac{\pi}{\sqrt{dN(\mathfrak{a}^{2}\mathfrak{f}^{-1})}},\quad c'=c\left(\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right).\]
Differentiiert man die Relation \Go{or-eq-246-23}{(23)} nach \(v\) und dann nach \(v'\), setzt nachher \(v=v'=0\), so ergibt sich eine Transformationsgleichung für die Funktion
\[\vartheta'(t;\chi,\mathfrak{a})=\frac{1}{N(\mathfrak{a})}\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\exp\{-c(\mu^{2}t+\mu'^{2}t')\}\mu\mu'\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right),\tag{24}\]
nämlich
\[\EqKey{or-eq-246-25}\vartheta'(t;\chi,\mathfrak{a})=\frac{-W(\chi)}{(tt')^{\frac{3}{2}}}\vartheta'\left(\frac{1}{t},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right).\tag{25}\]
Nun ist für \emph{ungerades \(m\)}
\[\begin{aligned}\frac{\lambda_0(\mu)}{|N(\mu)|^{s}}&=\exp\left\{\pi im\frac{\log|\mu|-\log|\mu'|}{2\log|\varepsilon|}\right\}\frac{\operatorname{sgn}(\mu\mu')}{|N(\mu)|^{s}}= \\ &=\exp\left\{\pi im\frac{\log|\mu|-\log|\mu'|}{2\log|\varepsilon|}\right\}\frac{\mu\mu'}{|N(\mu)|^{s+1}}= \\ &=\mu\mu'|\mu|^{-(s+1)+\frac{\pi im}{2\log|\varepsilon|}}|\mu'|^{-(s+1)-\frac{\pi im}{2\log|\varepsilon|}}.\end{aligned}\]
Auf den dritten und vierten Faktor dieses Produktes wenden wir die Umformung mit dem \(\Gamma\)-Integral an, führen zur Abkürzung für \(\lambda_0\) mit ungeraden \(m\) ein:
\[\Gamma(s;\lambda_0)=\Gamma\left(\frac{s+1}{2}-\frac{\pi im}{4\log|\varepsilon|}\right)\Gamma\left(\frac{s+1}{2}+\frac{\pi im}{4\log|\varepsilon|}\right).\tag{26}\] \NFolio{HE18}{374}Damit wird für ungerade \(m\)
\[\begin{aligned}&\lambda_0(\mathfrak{a}\mathfrak{f}^{-1})\cdot\xi(s;\lambda_0,\chi,\mathfrak{a})=\frac{1}{\pi}\sqrt{\frac{d}{N(\mathfrak{f})}}\cdot\lambda_0(\mathfrak{a}\mathfrak{f}^{-1})A^{s}\sum_{\mathfrak{r}\mathfrak{a}\mathfrak{f}^{-1}\sim 1}\frac{\lambda_0(\mathfrak{r})\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}\cdot\Gamma(s;\lambda_0) \\ &=\pi^{-(s+1)}\left(dN(\mathfrak{a}^{2}\mathfrak{f}^{-1})\right)^{\frac{1}{2}(s+1)}\frac{1}{N(\mathfrak{a})}\sum_{(\mu)\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\frac{\lambda_0(\mu)\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right)}{|N(\mu)|^{s}}\cdot\Gamma(s;\lambda_0) \\ &=\frac{c^{-(s+1)}}{N(\mathfrak{a})}\sum_{(\mu)\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right)\mu\mu'\cdot|\mu|^{-(s+1)+\frac{\pi im}{2\log|\varepsilon|}}|\mu'|^{-(s+1)-\frac{\pi im}{2\log|\varepsilon|}}\cdot\Gamma(s;\lambda_0) \\ &=\frac{4R}{w}\int\limits_{u=0}^{\infty}\int\limits_{x=-\frac{1}{2}}^{+\frac{1}{2}}\vartheta'(t;\chi,\mathfrak{a})e^{\pi imx}u^{s+1}\frac{du}{u}dx\end{aligned}\]
und folglich wegen \Go{or-eq-246-25}{(25)}
\[\lambda_0(\mathfrak{a}\mathfrak{f}^{-1})\cdot\xi(s;\lambda_0,\chi,\mathfrak{a})=g(s;\lambda_0,\chi,\mathfrak{a})-W(\chi)g\left(1-s;\overline{\lambda}_0,\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right),\]
worin
\[g(s;\lambda_0,\chi,\mathfrak{a})=\frac{4R}{w}\int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\vartheta'(t;\chi,\mathfrak{a})e^{\pi imx}u^{s+1}\frac{du}{u}dx.\]
Für \(\xi\) resultiert daher bei ungeradem \(m\) die Funktionalgleichung
\[\xi\left(1-s;\overline{\lambda}_0,\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)=-W(\overline{\chi})\overline{\lambda}_0(\mathfrak{f}\mathfrak{d})\xi(s;\lambda_0,\chi,\mathfrak{a}).\]
Ganz dieselbe Funktionalgleichung finden wir für quadratische Körper, deren Grundeinheit die Norm \(+1\) hat, sofern wir den engeren Äquivalenzbegriff zugrunde legen: Zwei Ideale heißen äquivalent \(\mkern-8mu\mo{\mathfrak{f}}\), wenn ihr Quotient gleich einer Körperzahl gesetzt werden kann, die \(\equiv 1\mo{\mathfrak{f}}\) ist und positive Norm besitzt. Wir haben in den vorangehenden Formeln nur \(m\) durch eine gerade Zahl zu ersetzen und \(\chi(\mu)\) durch \(\chi_0(\mu)=\chi(\mu)\operatorname{sgn}(\mu\mu')\) (\(\chi_0\) ist dann ein Charakter dieser engeren Klassengruppe).

Das Nichtverschwinden und das reguläre Verhalten auf der Geraden \(\mathfrak{R}(s)=1\) ergibt sich dann wörtlich wie früher nun auch für die mit \(\lambda_0\) bzw. \(\chi_0\) gebildeten \(L\)-Funktionen, woraus dann ebenso der Existenzsatz für Primideale folgt:

Sind \(\alpha_1\), \(\alpha_2\) Basiszahlen von \(\mathfrak{a}\), so liegen die Zahlen
\[\frac{\log\left|\frac{\omega}{\omega'}\right|}{4\log|\varepsilon|}\quad\text{(wenn }N(\varepsilon)=-1\text{),}\]
bzw.
\[\frac{\log\left|\frac{\omega}{\omega'}\right|}{2\log|\varepsilon|}\quad\text{(wenn }N(\varepsilon)=+1\text{)}\] \NFolio{HE18}{375}überall dicht \(\mkern-8mu\mo{1}\), wenn man
\[\omega=\alpha_1x+\alpha_2y\]
nur diejenigen Zahlen positiver Norm in \(\mathfrak{a}\) durchlaufen läßt, wofür
\[\frac{\omega}{\mathfrak{a}}\text{ Primideal}\]
und
\[\omega\equiv\text{Einheit}\Mod{\mathfrak{f}};\]
\(\mathfrak{f}\) und \(\mathfrak{a}\) sind hierbei teilerfremd vorausgesetzt.

Für \(\mathfrak{f}=1\) ergibt sich hieraus eine sehr elegante geometrische Formulierung: Durch Multiplikation von \(\omega\) mit einer geeigneten Potenz von \(\varepsilon^{2}\) im ersten Fall, von \(\varepsilon\) im zweiten Fall lassen sich die obigen Quotienten auf eine einzige Art in das Intervall \(0\ldots 1\) bringen, wenn überdies noch verlangt wird:
\[\omega>0,\quad\omega'>0\]
Für beliebiges positives \(\vartheta_1<\vartheta_2\) gibt es daher unendlich viele \(\omega\) mit
\[\vartheta_1<\frac{\omega}{\omega'}<\vartheta_2,\quad\frac{\omega}{\mathfrak{a}}\text{ Primideal.}\]

Diese Ungleichung stellt aber in der \(x\)-\(y\)-Ebene einen beliebigen Winkelraum \(W\) dar, der durch zwei Halbstrahlen vom Nullpunkt aus begrenzt wird. Somit ergibt sich:

\emph{Ist \(ax^{2}+bxy+cy^{2}\) eine indefinite, ganzzahlige Form, wo \(b^{2}-4ac\) Diskriminante eines quadratischen Körpers ist, so stellt sie unendlich viele Primzahlen dar, auch wenn man die ganzzahligen Variabeln auf einen Winkelraum \(W\) einschränkt.}

Um den Satz in dieser Form auch für allgemeine Diskriminanten zu beweisen, ist es nötig, den engeren Begriff der Äquivalenz \(\mkern-8mu\mo{\mathfrak{f}}\) heranzuziehen:

Zwei zu \(\mathfrak{f}\) teilerfremde Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) heißen äquivalent \(\mkern-8mu\mo{\mathfrak{f}}\), wenn man \(\frac{\mathfrak{a}}{\mathfrak{b}}\) gleich einer Zahl \(\alpha\) setzen kann, wo \(\alpha\) total positiv, \(\alpha\equiv 1\Mod{\mathfrak{f}}\). Dabei ist dann in den Charakteren \(\lambda\) an Stelle von \(\varepsilon\) die „Grundeinheit \(\varepsilon^{n}\mo{\mathfrak{f}}\)“ zu setzen, wo \(\varepsilon^{n}\) die kleinste Potenz, welche \(\equiv 1\Mod{\mathfrak{f}}\) ist. Die so entstehenden \(L\)-Funktionen lassen sich, wie man sofort sieht, prinzipiell nach den gleichen Methoden behandeln wie oben. Auf diese Weise ergibt sich:

\emph{Sei \(f(x,y)=ax^{2}+bxy+cy^{2}\) eine indefinite, ganzzahlige primitive quadratische Form, \(b^{2}-4ac\) kein Quadrat, \(d\) die Diskriminante des Körpers \(K(\sqrt{b^{2}-4ac})\), ferner \(k\), \(m\), \(n\) ganze Zahlen. Alsdann stellt der Ausdruck}
\[f(kx+m,ky+n)\] \NFolio{HE18}{376}\emph{unendlich viele Primzahlen dar, wenn \(x\), \(y\) die ganzen Zahlen eines vorgegebenen Winkelraumes \(W\) durchlaufen. Hierbei gilt für \(k\), \(m\), \(n\) noch die Bedingung:}
\[f(m,n)\text{ prim zu }\frac{k}{d}\cdot(b^{2}-4ac).\]

In diesem Zusammenhange ist noch zu erwähnen, daß derartige Funktionen wie \(\sum\limits_{x,y}f(x,y)^{-s}\), wo \(x\), \(y\) auf \(W\) eingeschränkt ist, bereits in den klassischen Untersuchungen von Herrn \Sp{de la Vallée Poussin} sowie in späteren von Herrn \Sp{Landau} auftreten\Fn{Ch. \Sp{de la Vallée Poussin}, Recherches analytiques sur la théorie des nombres premiers, Ann. de la Soc. scient. de Bruxelles, t. 20/21, 1896/97, insbesondere 4. partie. --- E. \Sp{Landau}, Neuer Beweis eines analytischen Satzes des Herrn \Sp{de la Vallée Poussin}, Jahresber. d. deutsch. Math.-Ver. 24 (1915), S. 250--278.}, wo sie indes mit ganz anderen Mitteln behandelt werden. Unter anderem ist bekannt, daß diese Funktionen bei \(s=1\) einen einfachen Pol besitzen, was ich mit meinen Methoden nicht unmittelbar schließen kann.

\Right{\Sp{Basel}, Februar 1918.}
\Center{(Eingegangen am 14. Februar 1918.)}
\selectlanguage{german}\frenchspacing
\UnitStart{6}{No. 6}{6. Reziprozitätsgesetz und Gauss’sche Summen (1919)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1919), pp.~265--278}
\PaperTitle{\NFolio{HE19}{265}Reziprozitätsgesetz und Gauss'sche Summen in quadratischen Zahlkörpern.}
\Center{Von}
\Center{\textbf{E. Hecke} in Göttingen.}
\Center{Vorgelegt in der Sitzung vom 28. Marz\Sic{52} 1919.}
In dieser Arbeit werde ich zeigen, wie man jedem algebraischen Zahlkörper Ausdrücke von der Art der Gauß'schen Summen zuordnen kann. Bei ihrer Auswertung ist die wesentliche Schwierigkeit wieder die Bestimmung eines Vorzeichens. Ist diese geleistet, so ergibt sich daraus ein \emph{Beweis des quadratischen Reziprozitätsgesetzes} in dem betr. Zahlkörper. In einem Körper, der nebst sämtlichen konjugierten reell ist, gelingt nun die Ermittelung jenes Vorzeichens auf transzendentem Wege durch Heranziehung der \emph{Thetafunktionen von mehreren Variabeln}, wie es bei den gewöhnlichen Gauß'schen Summen bereits durch Cauchy geschehen ist. Diese Thetafunktionen haben natürlich ebenso spezialisierte Moduln wie die, welche bei der Untersuchung der Dedekind'schen Zetafunktion auftreten.

Auf diese Weise ergibt sich für solche Körper ein Beweis des quadratischen Reziprozitätsgesetzes, der wie alle transzendenten Beweise arithmetischer Sätze gegenüber den mehr algebraischen den Vorzug großer Klarheit und Kürze hat.

Im übrigen wird durch diese Untersuchung auch die \emph{Transformationstheorie der Thetafunktionen} vervollständigt. Das bekannte Problem der Bestimmung einen\Sic{53} gewissen dabei auftretenden Konstanten war bisher nur insoweit gelöst, als diese Konstante von H. Weber durch mehrfache Gauß'sche Summen ausgedrückt, und für die Auswertung dieser letzteren ein in jedem einzelnen \NFolio{HE19}{266}Falle erst durchzuführendes rekurrentes Verfahren angegeben wurde\Fn{\emph{Krazer}, Lehrbuch der Thetafunktionen pg. 181.\NPar \emph{H. Weber}, Über mehrfache Gauß'sche Summen. Crelles Journal Bd. 74 (1872) pg. 14.}.

Ich erwähne noch, daß die unten eingeführten Summen auch bei der \emph{Bestimmnng\Sic{54} der Klassenzahl} gewisser höherer Körper auftreten, welche den bisherigen Methoden noch nicht zugänglich waren. Hierauf hoffe ich bald zurückzukommen.

In der vorliegenden Arbeit beschränke ich mich auf den Fall des quadratischen Körpers. Die allgemeinen Betrachtungen des \Go{or-6-s1}{§ 1} über Gauß'sche Summen sind noch für \Sp{jeden} Körper gültig, dagegen gelten die Sätze von \Go{or-6-s2}{§ 2} über Vorzeichenbestimmung und Reziprozitätsgesetz nur für reelle quadratische bezw. allgemeiner für total reelle Körper.

\Head{\SecKey{6-s1}\HeadMark{6-h266}{§ 1. Elementare Eigenschaften der allgemeinen Gauss’schen Summen}§ 1.\NL Elementare Eigenschaften der allgemeinen Gauss'schen Summen.}
Es sei \(K\) ein quadratischer Zahlkörper mit der Grundzahl \(d\), \(\sqrt{d}\) sei irgendwie fest gewählt. Ferner bezeichne \(S(\omega)\) die Spur der Zahl \(\omega\) in \(K\), d. h. die Summe der mit \(\omega\) konjugierten Zahlen. Man sieht sofort, daß
\[S\left(\frac{\omega}{\sqrt{d}}\right)\]
eine ganze rationale Zahl ist, wenn \(\omega\) ganz ist. Ist \(\omega\) in gekürzter Form der Idealquotient
\[\omega=\frac{\mathfrak{m}}{\mathfrak{n}}\]
und ist \(n\) eine ganze rationale Zahl, welche durch das Ideal \(\mathfrak{n}\) teilbar ist, so ist
\[nS\left(\frac{\omega}{\sqrt{d}}\right)\text{ ganz.}\]

Wir wollen \(\mathfrak{n}\) als den Nenner von \(\omega\) bezeichnen.

Bedeutet \(\varkappa\) irgend eine ganze Zahl aus \(K\), so ist
\[e^{2\pi iS\left(\frac{\omega\varkappa}{\sqrt{d}}\right)}\] \NFolio{HE19}{267}eine \(n\)-te Einheitswurzel, die nur von der Restklasse abhängt, welcher die Zahl \(\varkappa\) \(\mkern-8mu\mo{\mathfrak{n}}\) angehört. Hiernach ist
\[G(\omega)=\sum_{\varrho}e^{2\pi iS\left(\frac{\varrho^{2}\omega}{\sqrt{d}}\right)},\]
worin \(\varrho\) ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{n}}\) durchläuft, eine nur von \(\omega\) abhängige Zahl. Es ist die in Aussicht genommene \emph{Verallgemeinerung der Gauß'schen Summe} auf den Körper \(K\).

Wir verabreden zur Abkürzung: Der Zusatz „\(\varrho\) \(\mkern-8mu\mo{\mathfrak{n}}\)“ am Zeichen \(\sum\) soll bedeuten, daß der Summationsbuchstabe \(\varrho\) ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{n}}\) durchlaufen soll.

Der Zusammenhang mit der Theorie der quadratischen Reste in \(K\) wird durch folgenden Satz hergestellt:

\emph{Sei der Nenner \(\mathfrak{n}\) von \(\omega\) ein zu \(2\) primes Ideal und \(\varkappa\) eine ganze zu \(\mathfrak{n}\) teilerfremde Zahl. Dann ist}
\[\EqKey{or-eq-272-1}G(\omega\varkappa)=\left(\frac{\varkappa}{\mathfrak{n}}\right)G(\omega). \tag{1}\]

Hierbei bedeutet \(\left(\frac{\varkappa}{\mathfrak{n}}\right)\) das quadratische Restsymbol in \(K\).

Der Beweis verläuft im Prinzip wie im rationalen Körper. Sei \(\mathfrak{n}\) zunächst ein nicht in \(2\) aufgehendes Primideal \(\mathfrak{p}\). Dann ist
\[\EqKey{or-eq-274-2}G(\omega)=\sum_{\varrho\mo{\mathfrak{p}}}\left(\frac{\varrho}{\mathfrak{p}}\right)e^{2\pi iS\left(\frac{\varrho\omega}{\sqrt{d}}\right)}. \tag{2}\]

Um das einzusehen, ist offenbar nur nötig, zu zeigen, daß
\[\EqKey{or-eq-275-3}\sum_{\varrho\mo{\mathfrak{p}}}e^{2\pi iS\left(\frac{\varrho\omega}{\sqrt{d}}\right)}=0. \tag{3}\]

Ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{p}}\) erhält man in der Form
\[\begin{gathered} n_1\varrho_1,\text{ wenn }\mathfrak{p}\text{ vom ersten Grade;} \\ n_1\varrho_1+n_2\varrho_2,\text{ wenn }\mathfrak{p}\text{ vom zweiten Grade.} \end{gathered}\]

Hierbei durchlaufen \(n_1\), \(n_2\) je ein vollständiges Restsystem rationaler Zahlen \(\mkern-8mu\mo{p}\), wo \(p\) die durch \(\mathfrak{p}\) teilbare rationale Primzahl ist. Im ersten Fall ist
\NFolio{HE19}{268}\[S\left(\frac{\varrho_1\omega}{\sqrt{d}}\right)\text{ nicht ganz;}\]
im zweiten Falle
\[S\left(\frac{\varrho_1\omega}{\sqrt{d}}\right)\text{ und }S\left(\frac{\varrho_2\omega}{\sqrt{d}}\right)\text{ nicht beide ganz,}\]
weil sonst \Sp{jede} Zahl mit dem Nenner \(\mathfrak{p}\sqrt{d}\) eine ganzzahlige Spur hätte, was nicht zutrifft\Fn{Der Grund für die Richtigkeit dieser Behauptung in beliebigen Zahlkörpern ist natürlich der Dedekind-Landsberg'sche Satz. Vgl. \Go{or-6-s1}{§ 1} in meiner Note über die \(L\)-Funktionen, diese Nachrichten 1917 pg. 300.}. Summation über \(n_1\), bezw. \(n_1\), \(n_2\) liefert daher in der Tat die Gleichung \Go{or-eq-275-3}{(3)}. Daraus folgt sofort \Go{or-eq-274-2}{(2)}, wenn
\[\left(\frac{\varkappa}{\mathfrak{p}}\right)=0\text{ gesetzt wird, falls }\mathfrak{p}\text{ in }\varkappa\text{ aufgeht,}\]
und damit
\[\EqKey{or-eq-277-4}G(\varkappa\omega)=\left(\frac{\varkappa}{\mathfrak{p}}\right)G(\omega). \tag{4}\]

Sei jetzt \(\mathfrak{n}\) eine Potenz eines Primideals \(\mathfrak{p}^{a}(a\geqq 2)\) mit ungerader Norm. Wir führen ein Hilfsideal \(\mathfrak{a}\) ein derart, daß
\[\mathfrak{p}\mathfrak{a}=\alpha\text{ eine Zahl,}\]
also
\[\omega=\frac{\beta}{\alpha^{a}},\beta\text{ eine ganze durch }\mathfrak{a}^{a}\text{, aber nicht durch }\mathfrak{p}\text{ teilbare Zahl.}\]

Man erhält ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{p}^{a}}\) in der Form
\[\mu+\varrho\alpha^{a-1}\]
wo \(\mu\) \(\mkern-8mu\mo{\mathfrak{p}^{a-1}}\) und \(\varrho\) \(\mkern-8mu\mo{\mathfrak{p}}\) je ein vollständiges Restsystem durchlaufen. Daher ist
\[\begin{aligned} G\left(\frac{\beta}{\alpha^{a}}\right)&=\sum_{\mu\mo{\mathfrak{p}^{a-1}}}\sum_{\varrho\mo{\mathfrak{p}}}\exp\left\{2\pi iS\left(\frac{(\mu+\varrho\alpha^{a-1})^{2}\beta}{\alpha^{a}\sqrt{d}}\right)\right\} \\ &=\sum_{\mu\mo{\mathfrak{p}^{a-1}}}\exp\left\{2\pi iS\left(\frac{\mu^{2}\beta}{\alpha^{a}\sqrt{d}}\right)\right\}\sum_{\varrho\mo{\mathfrak{p}}}\exp\left\{2\pi iS\left(\frac{2\mu\varrho\beta}{\alpha^{a}\sqrt{d}}\right)\right.\Sic{55}. \end{aligned}\]

Nach \Go{or-eq-275-3}{(3)} ist die innere Summe \(0\) oder \(N(\mathfrak{p})\) je nach dem Werte von \(\mu\). Daraus folgt
\[\EqKey{or-eq-280-5}G\left(\frac{\beta}{\alpha^{a}}\right)=N(\mathfrak{p})G\left(\frac{\beta}{\alpha^{a-2}}\right). \tag{5}\]

Mehrmalige Anwendung dieser Rekursionsformel liefert
\NFolio{HE19}{269}\[G\left(\frac{\beta}{\alpha^{a}}\right)=N(\mathfrak{p})^{\frac{a}{2}}G(\beta),\text{ wenn }a\text{ gerade.}\]
Also ist diese Summe von \(\beta\) ganz unabhängig. Dagegen wird
\[G\left(\frac{\beta}{\alpha^{a}}\right)=N(\mathfrak{p})^{\frac{a-1}{2}}G\left(\frac{\beta}{\alpha}\right),\text{ wenn }a\text{ ungerade.}\]
In jedem Falle ist also nach \Go{or-eq-277-4}{(4)}
\[\EqKey{or-eq-281-6}G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)=\left(\frac{\varkappa}{\mathfrak{p}^{a}}\right)G\left(\frac{\beta}{\alpha^{a}}\right),\text{ wenn }\mathfrak{p}\text{ nicht in }\varkappa\text{ aufgeht.} \tag{6}\]
Endlich sei \(\mathfrak{n}\) in seine verschiedenen Primfaktoren zerlegt
\[\mathfrak{n}=\mathfrak{p}_1^{a_1}\mathfrak{p}_2^{a_2}\ldots\mathfrak{p}_r^{a_r}.\]
Wir führen Hilfsideale ein, \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\) \(\mathfrak{a}_r\), die zu \(\mathfrak{n}\) prim sind und wofür
\[\mathfrak{p}_1\mathfrak{a}_1=\alpha_1,\quad\mathfrak{p}_2\mathfrak{a}_2=\alpha_2,\Sic{56}\quad\mathfrak{p}_r\mathfrak{a}_r=\alpha_r\]
ganze Zahlen werden. Dann ist
\[\omega=\frac{\beta}{\alpha_1^{a_1}\alpha_2^{a_2}\ldots\alpha_r^{a_r}}\]
mit ganzem \(\beta\), das zu \(\mathfrak{n}\) prim ist. Setzen wir dann zur Abkürzung
\[\begin{aligned} \nu&=\alpha_1^{a_1}\ldots\alpha_r^{a_r} \\ \nu_i&=\frac{\nu}{\alpha_i^{a_i}}\quad i=1,2\ldots r, \end{aligned}\]
so erhält man offenbar ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{n}}\) in der Form
\[\varrho=\varrho_1\nu_1+\varrho_2\nu_2\cdots+\varrho_r\nu_r,\]
wo \(\varrho_1\), \(\ldots\) \(\varrho_r\) unabhängig von einander je ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{p}_1^{a_1}}\), \(\mkern-8mu\mo{\mathfrak{p}_2^{a_2}}\) \(\ldots\) durchlaufen. Damit wird
\[\begin{aligned} e^{2\pi iS\left(\frac{\varrho^{2}\beta}{\nu\sqrt{d}}\right)}&=e^{2\pi iS\left(\frac{\varrho_1^{2}\nu_1^{2}\beta}{\nu\sqrt{d}}\right)+\cdots+2\pi iS\left(\frac{\varrho_r^{2}\nu_r^{2}\beta}{\nu\sqrt{d}}\right)} \\ &=e^{2\pi iS\left(\varrho_1^{2}\frac{\nu_1\beta}{\alpha_1^{a_1}\sqrt{d}}\right)+\cdots+2\pi iS\left(\varrho_r^{2}\frac{\nu_r\beta}{\alpha_r^{a_r}\sqrt{d}}\right)} \end{aligned}\]
und die ganze Summe \(G\) wird ein Produkt von \(r\)-Summen ähnlicher Bauart, wo die betr. Nenner aber Primidealpotenzen sind:
\NFolio{HE19}{270}\[G\left(\frac{\beta}{\nu}\right)=G\left(\frac{\nu_1\beta}{\alpha_1^{a_1}}\right).G\left(\frac{\nu_2\beta}{\alpha_2^{a_2}}\right)\ldots G\left(\frac{\nu_r\beta}{\alpha_r^{a_r}}\right) \tag{7}\]

Setzen wir \(\varkappa\beta\) an Stelle von \(\beta\) in dieser Gleichung und wenden auf jeden Faktor die Gleichung \Go{or-eq-281-6}{(6)} an, so ergibt sich die Behauptung \Go{or-eq-272-1}{(1)}.

Der wichtigste Fall ist der, daß
\[\omega=\frac{1}{\mu\nu},\]
wo \(\mu\) und \(\nu\) ganze teilerfremde Zahlen mit ungerader Norm sind. Dann ergibt sich, wenn wir in \(G\left(\frac{1}{\mu\nu}\right)\)
\[\varrho=\varrho_1\mu+\varrho_2\nu\]
setzen und \(\varrho_1\) ein vollständiges Restsystem \(\mkern-8mu\mo{\nu}\), \(\varrho_2\) ein solches \(\mkern-8mu\mo{\mu}\) durchlaufen lassen
\[\EqKey{or-eq-283-8}G\left(\frac{1}{\mu\nu}\right)=G\left(\frac{\mu}{\nu}\right)G\left(\frac{\nu}{\mu}\right). \tag{8}\]

Wenden wir unsern Satz auf die beiden Faktoren rechts an, so folgt
\[\EqKey{or-eq-284-9}G\left(\frac{1}{\mu\nu}\right)=\left(\frac{\mu}{\nu}\right)\left(\frac{\nu}{\mu}\right)G\left(\frac{1}{\mu}\right)G\left(\frac{1}{\nu}\right). \tag{9}\]

Die Formeln \Go{or-eq-283-8}{(8)} und \Go{or-eq-284-9}{(9)} sind ersichtlich auch gültig, wenn \(\mu\), \(\nu\) Einheiten sind.

Für den Fall, daß der Nenner von \(\omega\) zu \(2\) nicht teilerfremd ist, gilt eine ähnliche Rekursionsformel wie \Go{or-eq-280-5}{(5)}.

Sei nämlich
\[2=\mathfrak{l}^{c}\mathfrak{l}_1\quad(c\geqq 1)\]
wo \(\mathfrak{l}\) ein Primideal, das nicht in \(\mathfrak{l}_1\) aufgeht. Ferner seien
\[\alpha=\mathfrak{l}\mathfrak{a},\quad\beta=\mathfrak{b}\mathfrak{a}^{a}\quad(a\geqq 1)\]
zwei ganz\Sic{57} durch \(\mathfrak{a}\) teilbare Zahlen, worin \(\mathfrak{a}\), \(\mathfrak{b}\) zu \(2\) prim sind. Der Nenner von
\[\omega=\frac{\beta}{\alpha^{a}}=\frac{\mathfrak{b}}{\mathfrak{l}^{a}}\]
ist dann \(\mathfrak{l}^{a}\). Es gilt dann für jede ganze zu \(2\) prime Zahl \(\varkappa\)
\[\EqKey{or-eq-287-10}G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)=N(\mathfrak{l})G\left(\frac{\varkappa\beta}{\alpha^{a-2}}\right) \tag{10}\] \NFolio{HE19}{271}solange
\[a-2\geqq 2c.\]

Zum Beweise bedenken wir wieder, daß
\[\mu+\varrho\alpha^{a-c-1}\]
ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{l}^{a}}\) darstellt, wenn
\[\begin{gathered} \mu\mo{\mathfrak{l}^{a-c-1}} \\ \varrho\mo{\mathfrak{l}^{c+1}} \end{gathered}\]
je ein vollständiges Restsystem durchlaufen. Dabei ist
\[S\left(\frac{\mu+\varrho\alpha^{a-c-1})^{2}}{\alpha^{a}\sqrt{d}}\Sic{58}\varkappa\beta\right)=S\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a}\sqrt{d}}\right)+S\left(\frac{2\mu\varrho\varkappa\beta}{\alpha^{c+1}\sqrt{d}}\right)+S\left(\frac{\varrho^{2}}{\sqrt{d}}\alpha^{a-2c-2}\varkappa\beta\right).\]

Wenn \(a-2\geqq 2c\) ist das letzte Glied für jedes \(\varrho\) ganz. Im mittleren Glied hat das Argument für mindestens ein \(\varrho\) den Nenner \(\mathfrak{l}\), wenn \(\mu\) nicht durch \(\mathfrak{l}\) teilbar. Ist aber \(\mu\) durch \(\mathfrak{l}\) teilbar, so ist das mittlere \(S\) für jedes \(\varrho\) ganz. Folglich ist
\[\begin{aligned} G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)&=\sum_{\substack{\mu\equiv 0(\mathfrak{l}) \\ \mu\mo{\mathfrak{l}^{a-c-1}}}}e^{2\pi iS\left(\frac{\mu^{2}}{\alpha^{a}\sqrt{d}}\right)\varkappa\beta}\Sic{59}N(\mathfrak{l})^{c+1} \\ &=N(\mathfrak{l})^{c+1}\sum_{\mu\mo{\mathfrak{l}^{a-c-2}}}e^{2\pi iS\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a-2}\sqrt{d}}\right)}. \end{aligned}\]

Da andrerseits
\[\mu^{2}\equiv\mu_1^{2}(\mathfrak{l}^{a-2}),\]
wenn
\[\mu\equiv\mu_1(\mathfrak{l}^{a-2-c}),\quad a-2\geqq 2c,\]
so ist die obige Summe auch gleich
\[N(\mathfrak{l})\sum_{\mu\mo{\mathfrak{l}^{a-2}}}e^{2\pi iS\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a-2}\sqrt{d}}\right)}\]
da hierin jedes Glied \(N(\mathfrak{l})^{c}\)-mal auftritt.

Hieraus folgt die Behauptung \Go{or-eq-287-10}{(10)}. Durch mehrmalige Anwendung folgt
\[\begin{aligned} G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)&=N(\mathfrak{l})^{\frac{a}{2}-c}G\left(\frac{\varkappa\beta}{\alpha^{2c}}\right),\text{ wenn }a\text{ gerade;} \\ G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)&=N(\mathfrak{l})^{\frac{a-1}{2}-c}G\left(\frac{\varkappa\beta}{\alpha^{2c+1}}\right),\text{ wenn }a\text{ ungerade.} \end{aligned}\]

\NFolio{HE19}{272}Daher
\[G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)=G\left(\frac{\varkappa_1\beta}{\alpha^{a}}\right),\quad(a\geqq 2c)\]
wenn
\[\EqKey{or-eq-292-11}\left\{\begin{aligned} &\varkappa\equiv\varkappa_1\Mod{\mathfrak{l}^{2c}}\quad(a\text{ gerade}) \\ &\varkappa\equiv\varkappa_1\Mod{\mathfrak{l}^{2c+1}}\quad(a\text{ ungerade}). \end{aligned}\right. \tag{11}\]

\Head{\SecKey{6-s2}\HeadMark{6-h293}{§ 2. Reziprozität zwischen Gauss’schen Summen}§ 2.\NL Reziprozität zwischen Gauss'schen Summen.}
Der Körper \(K\) werde jetzt als \Sp{reeller} quadratischer Körper vorausgesetzt. \(\sqrt{d}\) bedeute die positive Wurzel aus der Diskriminante. Um nun eine Beziehung zwischen
\[G\left(\frac{\mu}{\nu}\right)\text{ und }G\left(\frac{\nu}{\mu}\right)\]
zu erhalten, gehen wir von der folgenden Transformationsformel der zugehörigen Thetafunktionen aus: Es werde gesetzt
\[\vartheta(t,t',\varrho;\mathfrak{a})=\sum_{\mu\equiv 0(\mathfrak{a})}\exp\{-\pi(t(\mu+\varrho)^{2}+t'(\mu'+\varrho')^{2})\}.\]

Dabei bedeuten \(t\), \(t'\) Variable mit positiv reellem Teil, \(\mathfrak{a}\) ist ein Ideal, \(\varrho\) irgend eine Zahl aus \(K\), und die Summation ist über alle Zahlen \(\mu\) von \(\mathfrak{a}\) zu erstrecken. Es gilt nun die Gleichung\Fn{Vgl. meine Note über die \(L\)-Funktionen, diese Nachrichten 1917 pg. 312.}
\[\vartheta(t,t';\varrho,\mathfrak{a})=\frac{1}{\sqrt{dN(\mathfrak{a}^{2})}\sqrt{t}\sqrt{t'}}\sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{d}}\right)}\exp\left\{-\pi\left(\frac{\nu^{2}}{t}+\frac{\nu'^{2}}{t'}\right)+2\pi iS(\varrho\nu)\right\}\]

Auf der rechten Seite bedeuten \(\sqrt{t}\), \(\sqrt{t'}\) diejenigen in der rechten Halbebene eindeutigen Funktionen, welche für positive \(t\), \(t'\) selbst positiv sind.

Lassen wir \(t\), \(t'\) gleichzeitig so gegen Null konvergieren, daß die reellen Teile von \(\frac{1}{t}\), \(\frac{1}{t'}\) ins Unendliche wachsen, so folgt daraus
\[\EqKey{or-eq-297-13}\lim_{t,t'=0}\sqrt{t}\sqrt{t'}\vartheta(t,t';\varrho,\mathfrak{a})=\frac{1}{N(\mathfrak{a})\sqrt{d}} \tag{13}\]
also unabhängig von \(\varrho\).

\NFolio{HE19}{273}Wir betrachten nun insbesondere die Formel (12) mit den Werten \(\varrho=0\), \(\mathfrak{a}=1\). In diesem Falle ergibt sich
\[\sum_{\mu}\exp\{-\pi(t\mu^{2}+t'\mu'^{2})\}=\frac{1}{\sqrt{d}\sqrt{t}\sqrt{t'}}\sum_{\mu}\exp\left\{-\frac{\pi}{d}\left(\frac{\mu^{2}}{t}+\frac{\mu'^{2}}{t'}\right)\right\}.\]
Die Summation ist beiderseits über alle ganzen Zahlen \(\mu\) aus \(K\) zu erstrecken.

Wir werden nun das Verhalten der beiden Seiten bei Annäherung von \(t\), \(t'\) an einen Randpunkt \((i\omega,i\omega')\) untersuchen, und dadurch die gesuchte Beziehung zwischen den Gauß'schen Summen erhalten.

Wir setzen
\[t=w^{2}-2i\frac{\beta}{\alpha\sqrt{d}},\quad t'=w'^{2}+\frac{2i\beta'}{\alpha'\sqrt{d}}\]
\(w\), \(w'\) seien dabei positiv, \(\frac{\beta}{\alpha}\) habe den Nenner \(\mathfrak{a}\). Nachher sollen \(w\), \(w'\) gegen Null konvergieren. Es ist dann
\[\vartheta(t,t')=\sum_{\mu}\exp\{-\pi(t\mu^{2}+t'\mu'^{2})\}=\sum_{\mu}\exp\left\{-\pi(w^{2}\mu^{2}+w'^{2}\mu'^{2})+2\pi iS\left(\frac{\mu^{2}\beta}{\alpha\sqrt{d}}\right)\right\}.\]

Hierin ersetzen wir \(\mu\) durch \(\lambda+\varrho\), wo \(\varrho\) ein vollständiges Restsystem \(\mkern-8mu\mo{\mathfrak{a}}\), \(\lambda\) alle Zahlen aus \(\mathfrak{a}\) durchläuft; damit wird
\[\vartheta(t,t')=\sum_{\varrho\mo{\mathfrak{a}}}\exp\left\{+2\pi iS\left(\frac{\varrho^{2}\beta}{\alpha\sqrt{d}}\right)\right\}\sum_{\lambda\equiv 0(\mathfrak{a})}\exp\{-\pi(w^{2}(\lambda+\varrho)^{2}+w'^{2}(\lambda'+\varrho')^{2})\}.\]

Die einzelne innere Summe über \(\lambda\) hat nach Multiplikation mit \(ww'\) nach \Go{or-eq-297-13}{(13)} einen von \(\varrho\) unabhängigen Grenzwert, wenn \(w\), \(w'\) gegen Null konvergiert, und so ergibt sich
\[\lim_{w,w'=0}ww'\vartheta\left(w^{2}-\frac{2i\beta}{\alpha\sqrt{d}},\quad w'^{2}+\frac{2i\beta'}{\alpha'\sqrt{d}}\right)=\frac{1}{\sqrt{d}N(\mathfrak{a})}G\left(\frac{\beta}{\alpha}\right).\]

Analog behandeln wir die rechte Seite. Sei \(\mathfrak{b}_1\) der Nenner von \(\frac{\alpha}{4\beta}\). Es ist
\[\begin{aligned} \frac{1}{dt}&=\frac{1}{d\left(w^{2}-\frac{2i\beta}{\alpha\sqrt{d}}\right)}=\frac{i\alpha}{2\beta\sqrt{d}}+\frac{w^{2}}{\frac{4\beta^{2}}{\alpha^{2}}+\frac{2i\beta\sqrt{d}}{\alpha}w^{2}} \\ \frac{1}{dt'}&=-\frac{i\alpha'}{2\beta'\sqrt{d}}+\frac{w'^{2}}{\frac{4\beta'^{2}}{\alpha'^{2}}-\frac{2i\beta'\sqrt{d}}{\alpha'}w'^{2}}. \end{aligned}\]

\NFolio{HE19}{274}Daher
\[\lim_{w,w'=0}\sqrt{\frac{w^{2}w'^{2}}{\left(\frac{4\beta^{2}}{\alpha^{2}}+\frac{2i\beta\sqrt{d}}{\alpha}w^{2}\right)\left(\frac{4\beta'^{2}}{\alpha'^{2}}-\frac{2i\beta'\sqrt{d}}{\alpha'}w'^{2}\right)}}\vartheta\left(\frac{1}{dt},\frac{1}{dt'}\right)=\frac{1}{\sqrt{d}N(\mathfrak{b})}\Sic{60}G\left(\frac{-\alpha}{4\beta}\right)\]
d. h.
\[\lim ww'\vartheta\left(\frac{1}{dt},\frac{1}{dt'}\right)=4\left|\frac{\beta\beta'}{\alpha\alpha'}\right|\frac{1}{\sqrt{d}N(\mathfrak{b})}\Sic{61}G\left(\frac{-\alpha}{4\beta}\right).\]

Multiplizieren wir daher die Transformationsgleichung (12) mit \(ww'\) und lassen \(w\), \(w'\) gegen Null konvergieren, so ergibt sich die gewünschte Relation
\[\frac{G\left(\frac{\beta}{\alpha}\right)}{N(\mathfrak{a})}=4\left|\frac{\beta\beta'}{\alpha\alpha'}\right|\frac{1}{\sqrt{d}\sqrt{\frac{-2i\beta}{\alpha\sqrt{d}}}\sqrt{\frac{+2i\beta'}{\alpha'\sqrt{d}}}}\frac{G\left(\frac{-\alpha}{4\beta}\right)}{N(\mathfrak{b})}\Sic{62}.\]

Hierin sind die beiden Wurzeln so zu wählen, daß sie als Grenzwerte von Zahlen mit positiv reellem Teil erscheinen, d. h. ihre Amplitude liegt zwischen \(-\frac{\pi}{4}\) und \(+\frac{\pi}{4}\), also
\[\begin{aligned} \sqrt{\frac{-2i\beta}{\alpha\sqrt{d}}}&=e^{-\frac{\pi i}{4}\operatorname{sgn}\beta\alpha}\left|\sqrt{\frac{2\beta}{\alpha\sqrt{d}}}\right| \\ \sqrt{\frac{2i\beta'}{\alpha'\sqrt{d}}}&=e^{\frac{\pi i}{4}\operatorname{sgn}\beta'\alpha'}\left|\sqrt{\frac{2\beta'}{\alpha'\sqrt{d}}}\right|. \end{aligned}\]

Also lautet die Gleichung
\[\EqKey{or-eq-307-14}G\left(\frac{\beta}{\alpha}\right)=e^{\frac{\pi i}{4}(\operatorname{sgn}\beta\alpha-\operatorname{sgn}\beta'\alpha')}2\left|\sqrt{\frac{\beta\beta'}{\alpha\alpha'}}\right|\frac{N(\mathfrak{a})}{N(\mathfrak{b}_1)}G\left(-\frac{\alpha}{4\beta}\right). \tag{14}\]

\Head{\SecKey{6-s3}\HeadMark{6-h308}{§ 3. Das quadratische Reziprozitätsgesetz}§ 3.\NL Das quadratische Reziprozitätsgesetz.}
Nehmen wir in der letzten Formel \(\alpha\) und \(\beta\) beide zu \(2\) prim an. Ist dann \(\mathfrak{b}\) der Nenner von \(\frac{\alpha}{\beta}\), so ist
\NFolio{HE19}{275}\[\begin{gathered} \mathfrak{b}_1=4\mathfrak{b} \\ \frac{N(\mathfrak{a})}{N(\mathfrak{b})}=\left|\frac{N(\alpha)}{N(\beta)}\right| \end{gathered}\]
und es kommt
\[\frac{G\left(\frac{\beta}{\alpha}\right)}{\sqrt{N(\mathfrak{a})}}=\frac{e^{\frac{\pi i}{4}(\operatorname{sgn}\beta\alpha-\operatorname{sgn}\beta'\alpha')}}{8}\frac{G\left(\frac{-\alpha}{4\beta}\right)}{\sqrt{N(\mathfrak{b})}}.\]

Da \(\beta\) und \(4\) teilerfremd, so ist nach \Go{or-6-s1}{§ 1}
\[G\left(\frac{-\alpha}{4\beta}\right)=G\left(\frac{-\alpha 4}{\beta}\right)G\left(\frac{-\alpha\beta}{4}\right)=G\left(\frac{-\alpha}{\beta}\right)G\left(\frac{-\alpha\beta}{4}\right)\]
also
\[\frac{G\left(\frac{\beta}{\alpha}\right)}{\sqrt{N(\mathfrak{a})}}=e^{\frac{\pi i}{4}(\operatorname{sgn}\beta\alpha-\operatorname{sgn}\beta'\alpha')}\frac{G\left(\frac{-\alpha\beta}{4}\right)}{8}\frac{G\left(\frac{-\alpha}{\beta}\right)}{\sqrt{N(\mathfrak{b})}}\]
insbesondere für \(\beta=1\)
\[\EqKey{or-eq-310-15}\frac{G\left(\frac{1}{\alpha}\right)}{|\sqrt{N(\alpha)}|}=e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha-\operatorname{sgn}\alpha')}\frac{G\left(\frac{-\alpha}{4}\right)}{8}. \tag{15}\]

Nehmen wir auch noch \(\alpha=\pm 1\), so folgt
\[G\left(\frac{\mp 1}{4}\right)=8,\]
also allgemein für jede Quadratzahl mit ungerader Norm
\[\EqKey{or-eq-311-16}G\left(\frac{\pm\xi^{2}}{4}\right)=8. \tag{16}\]

Weiter folgt, daß für jedes zu \(2\) prime \(\alpha\)
\[G\left(\frac{-\alpha}{4}\right)\neq 0.\]

Wäre nämlich \(G\left(\frac{-\alpha}{4}\right)=0\), so müßte nach \Go{or-eq-310-15}{(15)} auch \(G\left(\frac{1}{\alpha}\right)=0\) sein. Man bestimme alsdann eine zu \(\alpha\) prime Zahl \(\beta\), sodaß
\[\alpha\beta\equiv 1\Mod{4}.\]

Dann ist nach \Go{or-eq-310-15}{(15)}, \Go{or-eq-311-16}{(16)}
\[G\left(\frac{1}{\alpha\beta}\right)\neq 0,\] \NFolio{HE19}{276}aber nach \Go{or-eq-284-9}{(9)}
\[G\left(\frac{1}{\alpha\beta}\right)=\left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)G\left(\frac{1}{\alpha}\right)G\left(\frac{1}{\beta}\right)\]
folglich wäre auch \(G\left(\frac{1}{\alpha}\right)\neq 0\), entgegen der Annahme.

Das Reziprozitätsgesetz für zwei teilerfremde Zahlen \(\alpha\), \(\beta\) mit ungerader Norm ist nun eine einfache Folge von \Go{or-eq-307-14}{(14)}. Wendet man nämlich diese Gleichung auf
\[G\left(\frac{1}{\alpha}\right),\quad G\left(\frac{1}{\beta}\right),\quad G\left(\frac{1}{\alpha\beta}\right)\]
an und berücksichtigt \Go{or-eq-284-9}{(9)} in \Go{or-6-s1}{§ 1}, so folgt
\[e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha\beta-\operatorname{sgn}\alpha'\beta')}\frac{G\left(\frac{-\alpha\beta}{4}\right)}{8}=\left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha+\operatorname{sgn}\beta-\operatorname{sgn}\alpha'-\operatorname{sgn}\beta')}\frac{G\left(\frac{-\alpha}{4}\right)G\left(\frac{-\beta}{4}\right)}{8^{2}}\]

Ist jetzt eine der beiden Zahlen \(\alpha\), \(\beta\) \emph{primär}, d. h. quadratischer Rest \(\mkern-8mu\mo{4}\), so ist nach \Go{or-eq-311-16}{(16)} die eine der beiden \(G\) rechts gleich \(8\), während die andere mit dem \(G\) links übereinstimmt und, da sie \(\neq 0\) ist, sich heraushebt. Somit wird
\[\begin{aligned} \left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)&=e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha\beta-\operatorname{sgn}\alpha-\operatorname{sgn}\beta-\operatorname{sgn}\alpha'\beta'+\operatorname{sgn}\alpha'+\operatorname{sgn}\beta')} \\ &=e^{\frac{\pi i}{4}((\operatorname{sgn}\alpha-1)(\operatorname{sgn}\beta-1)-(\operatorname{sgn}\alpha'-1)(\operatorname{sgn}\beta'-1))}. \end{aligned}\]

Da jede der Klammern im Exponenten durch \(2\) teilbar ist, können wir diese Gleichung auch schreiben
\[\EqKey{or-eq-317-17}\left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)=(-1)^{\frac{\operatorname{sgn}\alpha-1}{2}\frac{\operatorname{sgn}\beta-1}{2}+\frac{\operatorname{sgn}\alpha'-1}{2}\frac{\operatorname{sgn}\beta'-1}{2}} \tag{17}\]
und das ist das \emph{Reziprozitätsgesetz} für zwei teilerfremde Zahlen ungerader Norm, von denen mindestens eine primär ist.

Hierin ist auch der eine \emph{Ergänzungssatz} enthalten. Es bedeute \(\mathfrak{a}\) ein solches zu \(2\) primes Ideal, zu dem es ein Ideal \(\mathfrak{c}\) gibt, sodaß
\[\alpha=\mathfrak{a}\mathfrak{c}^{2}\]
eine primäre Zahl ist. Bedeutet alsdann \(\beta\) irgend eine total positive Zahl, die ein Idealquadrat oder eine Einheit ist, so ist
\NFolio{HE19}{277}\[\left(\frac{\alpha}{\beta}\right)=1\]
und daher wegen
\[\left(\frac{\beta}{\alpha}\right)=\left(\frac{\beta}{\mathfrak{a}}\right)\]
folgt aus \Go{or-eq-317-17}{(17)}
\[\left(\frac{\beta}{\mathfrak{a}}\right)=+1\]
gültig für jedes total positive Idealquadrat \(\beta\).

Die Umkehrung dieses ersten Ergänzungssatzes erfordert noch einige algebraische Betrachtungen.

Der \emph{zweite Ergänzungssatz} folgt aus den Formeln am Schluß von \Go{or-6-s1}{§ 1} und der Gleichung \Go{or-eq-307-14}{(14)}. Es bedeute \(\lambda\) eine ganze Zahl, in der nur die Primfaktoren von \(2\) aufgehen:
\[\lambda=\mathfrak{l}_1^{a_1}\mathfrak{l}_2^{a_2}.\]

Dann ist für jede zu \(2\) prime Zahl \(\alpha\)
\[G\left(\frac{\lambda}{\alpha}\right)=\left(\frac{\lambda}{\alpha}\right)G\left(\frac{1}{\alpha}\right).\]

Auf jede der beiden Summen \(G\) werde die Reziprozitätsformel \Go{or-eq-307-14}{(14)} angewandt:
\[\EqKey{or-eq-322-18}\begin{aligned} \frac{G\left(\frac{\lambda}{\alpha}\right)}{|\sqrt{N(\alpha)}|}&=\frac{e^{\frac{\pi i}{4}(\operatorname{sgn}\lambda\alpha-\operatorname{sgn}\lambda'\alpha')}}{8}\frac{G\left(\frac{-\alpha}{4\lambda}\right)}{|\sqrt{N(\lambda)}|} \\ \frac{G\left(\frac{1}{\alpha}\right)}{|\sqrt{N(\alpha)}|}&=e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha-\operatorname{sgn}\alpha')}\frac{G\left(\frac{-\alpha}{4}\right)}{8}. \end{aligned} \tag{18}\]

Mit Rücksicht auf \Go{or-eq-311-16}{(16)} folgt aus den letzten \(3\) Gleichungen
\[\EqKey{or-eq-323-19}\left(\frac{\lambda}{\alpha}\right)=e^{+\frac{\pi i}{4}(\operatorname{sgn}\lambda\alpha-\operatorname{sgn}\lambda'\alpha'-\operatorname{sgn}\alpha+\operatorname{sgn}\alpha')}\frac{G\left(-\frac{\alpha}{4\lambda}\right)}{8|\sqrt{N(\lambda)}|}, \tag{19}\]
wenn \(\alpha\) eine primäre Zahl ist.

Aus \Go{or-eq-322-18}{(18)} folgt weiter, wenn man \(\alpha=\xi^{2}\) wählt,
\[\frac{G\left(\frac{-\xi^{2}}{4\lambda}\right)}{8|\sqrt{N(\lambda)}|}=e^{\frac{\pi i}{4}(\operatorname{sgn}\lambda'-\operatorname{sgn}\lambda)}\]

\NFolio{HE19}{278}Andrerseits hängt die Gauß'sche Summe in \Go{or-eq-323-19}{(19)} nach \Go{or-eq-292-11}{(11)} nur davon ab, welcher Restklasse \(\alpha\) \(\mkern-8mu\mo{4\mathfrak{l}_1}\), \(\mkern-8mu\mo{4\mathfrak{l}_2}\), bezw. \(\mkern-8mu\mo{4\mathfrak{l}_1\mathfrak{l}_2}\), \(\mkern-8mu\mo{4}\) angehört, je nachdem, ob die Exponenten \(a_1\), \(a_2\) in \(\lambda\) gerade oder ungerade sind.

Somit folgt aus \Go{or-eq-292-11}{(11)}, \Go{or-eq-323-19}{(19)} das zweite Ergänzungsgesetz
\[\left(\frac{\lambda}{\alpha}\right)=(-1)^{\frac{\operatorname{sgn}\alpha-1}{2}\frac{\operatorname{sgn}\lambda-1}{2}+\frac{\operatorname{sgn}\alpha'-1}{2}\frac{\operatorname{sgn}\lambda'-1}{2}}\]
wenn
\[\alpha\equiv\xi^{2}\left\{\begin{aligned} &\mo{4}, & &a_1,a_2\text{ gerade} \\ &\mo{4\mathfrak{l}_1}, & &a_1\text{ ungerade, }a_2\text{ gerade} \\ &\mo{4\mathfrak{l}_2}, & &a_1\text{ gerade, }a_2\text{ ungerade} \\ &\mo{4\mathfrak{l}_1\mathfrak{l}_2}, & &a_1,a_2\text{ ungerade.} \end{aligned}\right.\]

Zum Schluß bemerke ich noch, daß jede unserer Summen \(G\) eine einfache oder doppelte Gauß'sche Summe im Sinne von \Sp{Weber} ist. Sein Verfahren zur Bestimmung ihres Wertes liefert nun in Verbindung mit unserer Gleichung \Go{or-eq-272-1}{(1)} eine Beziehung zwischen quadratischen Restsymbolen in \(K\) und im rationalen Grundkörper. Hieraus fließt ein elementarer, aber etwas umständlicher neuer Beweis des Reziprozitätsgesetzes in \(K\), der von der Theorie der Gauß'schen Summen unabhängig ist. Der Gedanke, welcher ihm zu Grunde liegt, findet sich bereits bei \Sp{Dirichlet}\Fn{\emph{Dirichlet}, Recherches sur les formes quadratiques à coefficients et à indéterminées complexes. Crelles Journal Bd. 24 = Werke Bd. I. pg. 535. (§ 6).}, der ähnlich das Reziprozitätsgesetz in \(K(\sqrt{-1})\) aus dem in \(K(1)\) folgert\Fn{Der hiermit angedeutete Beweis ist inzwischen --- unabhängig von mir --- ausgeführt worden in einer eben erscheinenden Arbeit von \emph{Welmin}, Crelles Journal Bd. 149 (1919) pg. 147. (Zusatz bei der Korrektur).}.

\Right{\Sp{Göttingen}, 21. März 1919.}
\selectlanguage{german}\frenchspacing
\UnitStart{7}{No. 7}{7. Neue Art von Zetafunktionen II (1920)}
\Source{\emph{Math.\ Z.} 6 (1920), pp.~11--51}
\PaperTitle{\NFolio{HE20}{11}Eine neue Art von Zetafunktionen und ihre Beziehungen zur Verteilung der Primzahlen.}
\Center{(Zweite Mitteilung.)}
\Center{Von}
\Center{E. Hecke in Hamburg.}
In einer ersten Mitteilung gleichen Titels in Bd. 1 dieser Zeitschrift habe ich gezeigt, wie in jedem algebraischen Zahlkörper, der unendlich viele Einheiten enthält, sich außer den bekannten Zetafunktionen noch unendlich viele andere definieren lassen, welche alle auch eine Produktdarstellung zulassen. Sie liefern neue Sätze über die Verteilung der Primzahlen in Körpern bzw. den Formen \(n\)-ten Grades.

Wenn der betrachtete Körper nebst allen Konjugierten reell ist, erschöpfen die dort definierten Zetafunktionen im wesentlichen alle dieser Art. Für andere Körper dagegen, z. B. für imaginäre quadratische Körper, bedarf das dort zugrunde liegende Bildungsprinzip noch einer Verallgemeinerung, wie ich in der Einleitung schon andeutete. Auf diese Art entsteht dann für jeden Körper \(n\)-ten Grades eine Schar von Zetafunktionen
\[\zeta(s;\lambda)=\sum_{\mathfrak{a}}\frac{\lambda(\mathfrak{a})}{N(\mathfrak{a})^{s}},\]
worin die Koeffizienten \(\lambda(\mathfrak{a})\) Funktionen des Ideals \(\mathfrak{a}\) sind, welche von \(n-1\) ganzzahligen Parametern abhängen, nicht nur von \(r=r_1+r_2-1\) Parametern, wie in der früheren Arbeit.

Die bisher bekannten Sätze über Verteilung der Primideale oder überhaupt der Ideale oder Zahlen in algebraischen Körpern faßten nur eine Anordnung nach wachsender Norm ins Auge, also eine eindimensionale, während die Menge der Zahlen eines Körpers \(n\)-ten Grades ihrer Herkunft nach richtiger auf einer \(n\)-dimensionalen Mannigfaltigkeit verteilt werden müßte. Diese „analytische Zahlentheorie in \(n\) Dimensionen“ wird nun in der Tat durch die \(\zeta(s;\lambda)\) möglich. Man kann sie, wenn man an die \Sp{Klein}sche Definition der Geometrien denkt, geradezu als die Invariantentheorie \NFolio{HE20}{12}einer \(n\)-dimensionalen Mannigfaltigkeit gegenüber einer unendlichen diskontinuierlichen (\Sp{Abel}schen) Gruppe kennzeichnen, welche durch die Einheiten des Körpers bestimmt wird. Von dieser Mannigfaltigkeit interessiert sodann die diskrete Teilmannigfaltigkeit, welche den algebraischen Zahlen des Körpers entspricht.

Um den Charakter der Sätze anzudeuten, welche sich so für die Verteilung der Primzahlen ergeben, führe ich als Beispiel an: Jede der Formen \(x^{2}+y^{2}\) oder \(x^{2}-2y^{2}\) stellt unendlich viele Primzahlen dar, wenn man die ganzzahligen Variablen \(x\), \(y\) auf einen beliebigen Winkelraum einschränkt, der durch zwei vom Nullpunkt ausgehende Halbstrahlen begrenzt wird. Überdies ist die Anzahl dieser Primzahlen unterhalb \(t\) asymptotisch proportional der Größe dieses Winkels, gemessen in einer auf die betreffende Form gegründeten \Sp{Klein-Cayley}schen Maßbestimmung. Dieses asymptotische Gesetz zu beweisen, war mir früher auch nicht für die indefinite Form \(x^{2}-2y^{2}\) gelungen; ich habe erst jetzt einen überraschend einfachen Beweis gefunden (\Go{or-7-s7}{§ 7}), indem ich der Frage eine andere Wendung gab.

Die Funktionen \(\lambda\) setzen sich im allgemeinen aus zwei Bestandteilen zusammen, welche einzeln bei den quadratischen Körpern vorkommen. Für Hauptideale \((\alpha)\), d. h. für Körperzahlen \(\alpha\), haben sie folgenden Bau:

1. Im reellen quadratischen Körper mit der Grundeinheit \(\varepsilon\):
\[\lambda(\alpha)=\exp\left\{\frac{\pi i}{\log|\varepsilon|}\log\left|\frac{\alpha}{\alpha'}\right|\right\}\quad (\exp x=e^{x}).\]

2. Im imaginären quadratischen Körper mit der Diskriminante \(-d\) (\(d>4\)):
\[\lambda(\alpha)=\left(\frac{\alpha}{|\alpha|}\right)^{2}.\]

Beide Funktionen hängen nur von dem Ideale \((\alpha)\) ab, d. h. sie haben für assoziierte Zahlen den gleichen Wert; und es gilt die Produktregel
\[\lambda(\alpha\cdot\beta)=\lambda(\alpha)\cdot\lambda(\beta).\]

Im \Go{or-7-s1}{§ 1} dieser Arbeit gebe ich nun die allgemeinste Bestimmung der Funktionen \(\lambda\), welche gewissen zwei Bedingungen genügen. Hat man einmal diesen Ansatz, so ist die weitere Entwicklung (Aufstellung der \(\zeta(s;\lambda)\), Zusammenhang mit den Thetafunktionen, Funktionalgleichung) fast von selbst gegeben. Die wirkliche Durchführung verlangt allerdings ziemlich erhebliche Rechnungen. Ich habe nun versucht, hier durch eine methodische Neuerung etwas mehr Durchsichtigkeit zu schaffen. \emph{Der Zahlkörper \(k\)} wird in \Go{or-7-s2}{§ 2} nämlich \emph{erweitert zu dem Bereich idealer Zahlen,} der sich durch Multiplikation und Division reproduziert, und worin jedes Ideal ein Hauptideal ist. Die Möglichkeit, eine solche Erweiterung vornehmen zu können, dürfte jedem Zahlentheoretiker bekannt sein; trotzdem \NFolio{HE20}{13}hat sich bisher kein Anlaß ergeben, davon Gebrauch zu machen. Hier ist ein solcher vorhanden; die Formeln und die Ausdrucksweise vereinfachen sich wesentlich, wenn man in der Lage ist, jedes Ideal durch eine wirkliche algebraische Zahl repräsentieren zu können. Charakteristisch für diese Untersuchung ist gerade, daß die Ideale nicht als Systeme von Zahlen, wie bei \Sp{Dedekind}, auftreten, sondern als wirkliche Zahlindividuen, die allerdings höheren Körpern angehören, denen aber jedenfalls eine Größe zukommt. Mit Rücksicht darauf habe ich die Funktionen \(\lambda(\mathfrak{a})\) als „Größencharaktere“ von \(\mathfrak{a}\) bezeichnet und den weniger passenden Namen „Charaktere nach den Einheiten“ aus der ersten Arbeit fallen gelassen; \Go{or-7-s3}{§ 3} enthält die Bestimmung aller Größencharaktere für Ideale. Im \Go{or-7-s4}{§ 4} bringe ich die schon mehrfach behandelte Theorie der Restklassencharaktere und gewisser, den \Sp{Gauß}schen analogen Summen, welche damit zusammenhängen. Diese Sätze vereinfachen sich bei Benutzung der idealen Zahlen, ebenso wie \Go{or-7-s5}{§ 5}, worin die fundamentale Transformationsformel der Thetafunktionen, die in den früheren Untersuchungen die Hauptsache war, erheblich verallgemeinert wird; \Go{or-7-s6}{§ 6} endlich enthält die Darstellung der Zeta- durch die Thetafunktionen und ihre Funktionalgleichung. Ich erwähne noch, daß die analogen Sätze für alle früheren Zeta- und L-Funktionen, auch die für den engsten Äquivalenzbegriff, wo Herr \Sp{Landau} die Rechnung durchgeführt hat, in diesem \Go{or-7-s6}{§ 6} miterledigt werden.

Etwas Neues enthält \Go{or-7-s7}{§ 7}, wo ich durch Kombination der bekannten Methoden mit einem Satze von H. \Sp{Weyl} über Gleichverteilung von Zahlen \(\mkern-8mu\mon{1}\) den oben erwähnten Satz über die asymptotische Verteilung von Primzahlen für einen beliebigen Körper beweise. In den folgenden Paragraphen ist dann nur von quadratischen Körpern die Rede. Im \Go{or-7-s8}{§ 8} handelt es sich um die Zahlen, welche durch eine binäre Linearform des Körpers oder des Bereiches idealer Zahlen dargestellt werden, sowie um den Zusammenhang zwischen diesen und den quadratischen Formen; \Go{or-7-s9}{§ 9} spezialisiert alle Resultate für den imaginären quadratischen Körper bzw. definite Formen, \Go{or-7-s10}{§ 10} für den reellen quadratischen Körper und die indefiniten Formen.

\Head{\SecKey{7-s1}\HeadMark{7-h342}{§ 1. Größencharaktere einer Zahl mod f}§ 1.\NL Größencharaktere einer Zahl \(\mkern-8mu\mon{\mathfrak{f}}\).}
Es bedeute \(\mathfrak{f}\) ein ganzes von Null verschiedenes Ideal des Körpers \(k\). Die Gesamtheit derjenigen Einheiten von \(k\), welche
\[\text{total positiv und kongruent }1\mon{\mathfrak{f}}\]
sind, lassen sich auf Grund der allgemeinen Theorie der Einheiten durch \(r=r_1+r_2-1\) „Grundeinheiten \(\mkern-8mu\mon{\mathfrak{f}}\)“ \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_r\) und erforderlichenfalls noch einer Einheitswurzel \(\xi\) in der Form
\NFolio{HE20}{14}\[\EqKey{or-eq-343-1}\eta=\xi^{a}\eta_1^{n_1}\eta_2^{n_2}\ldots\eta_r^{n_r}\tag{1}\]
darstellen, wo \(n_1\), \(\ldots\), \(n_r\) sämtliche ganzen rationalen Zahlen, \(a\) dagegen die Zahlen \(0\), \(1\), \(\ldots\), \(g-1\) (\(\xi^{g}=1\)) durchlaufen. Ein solches System \(\eta_1\), \(\ldots\), \(\eta_r\) heiße ein System von \emph{Grundeinheiten \(\mkern-8mu\mon{\mathfrak{f}}\)}, die Zahlen \Go{or-eq-343-1}{(1)} kurz \emph{Einheiten \(\mkern-8mu\mon{\mathfrak{f}}\)}. Beliebige Einheiten von \(k\) sollen immer mit \(\varepsilon\) bezeichnet werden. Einheiten \(\mkern-8mu\mon{1}\) heißen demzufolge die total positiven Einheiten.

Wir ordnen jetzt jedem der konjugierten Körper \(k^{(p)}\) eine Variable \(x_p\) zu, mit der Einschränkung
\[\begin{aligned}x_p>0,&\quad (p=1,2,\ldots,r_1) \\ 0\neq x_{p+r_2}\text{ konjugiert imaginär mit }x_p.&\quad (p=r_1+1,\ldots,r_1+r_2)\end{aligned}\]
(Die konjugiert imaginäre Zahl zu einer Zahl \(x\) soll mit \(\overline{x}\) bezeichnet werden.) Nunmehr fragen wir nach der allgemeinsten für diese Argumente \emph{stetigen} Funktion \(F\), welche folgende beide Eigenschaften hat:
\[\begin{aligned}&\text{1.}\quad F(x_1,x_2,\ldots)F(y_1,y_2,\ldots)=F(x_1y_1,x_2y_2,\ldots), \\ &\text{2.}\quad F(\eta^{(1)}x_1,\eta^{(2)}x_2,\ldots)=F(x_1,x_2,\ldots)\quad\text{für jede Einheit }\eta\mon{\mathfrak{f}}.\end{aligned}\]
Gibt es außer 1 keine Einheit \(\mkern-8mu\mon{\mathfrak{f}}\), was nur in imaginär quadratischen Körpern zutreffen kann, so wird die zweite Forderung inhaltlos.

Als allgemeinste stetige Lösung von 1. ergibt sich bekanntlich
\[F=\prod_{p=1}^{r+1}|x_p|^{s_p}\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}\right)^{a_p},\]
wo \(s_1\), \(s_2\), \(\ldots\), \(s_{r+1}\) willkürlich reell oder komplex, die \(a\) dagegen ganze rationale Zahlen. Vermehren wir zwei Exponenten \(a_p\), deren Indizes konjugiert imaginären Körpern entsprechen, gleichzeitig um dieselbe Zahl \(c\), so bleibt \(F\) unverändert. Wir verabreden nun folgende eindeutige Wahl der \(a_p\):
\[\begin{gathered}a_p\geqq 0, \\ a_pa_{p+r_2}=0.\quad (p=r_1+1,\ldots,r_1+r_2)\end{gathered}\]
D. h. von zwei konjugiert imaginären Faktoren \(\frac{x_p}{|x_p|}\) tritt in \(F\) stets nur einer auf, und zwar mit positivem ganzem Exponenten.

Um die Forderung 2. zu erfüllen, gehen wir von den \(x\) zu den Logarithmen über und führen das mit Hilfe der Einheiten \(\eta_1\), \(\ldots\), \(\eta_r\) gebildete Schema \(e_p\), \(e_p^{(q)}\) ein (wie in \Go{or-7-s1}{§ 1} der ersten Mitteilung), definiert durch die Gleichungen
\[\frac{e_q}{n}+\sum_{k=1}^{r}e_q^{(k)}\log|\eta_k^{(p)}|=\delta_{pq},\quad (p,q=1,2,\ldots,r+1)\] \NFolio{HE20}{15}oder auch durch
\[\begin{gathered}\frac{1}{n}\sum_{q=1}^{r+1}e_q=1,\quad\sum_{q=1}^{r+1}e_q^{(p)}=0, \\ \sum_{q=1}^{r+1}e_q\log|\eta_p^{(q)}|=0,\quad (p=1,2,\ldots,r) \\ \sum_{p=1}^{r+1}e_p^{(q)}\log|\eta_k^{(p)}|=\delta_{kq}.\quad (k,q=1,2,\ldots,r)\end{gathered}\]
Falls \(r_2>0\), brauchen wir aber jetzt auch noch die Amplituden der \(\eta\). Wir setzen
\[\eta_k^{(p)}=|\eta_k^{(p)}|e^{i\vartheta_k^{(p)}}\quad (k=1,\ldots,r,\quad p=1,2,\ldots,n)\]
mit den Bestimmungen
\[\begin{aligned}&\vartheta_k^{(p)}=0\quad\text{für}\quad p=1,2,\ldots,r_1, \\ &\vartheta_k^{(p)}=-\vartheta_k^{(p+r_2)}\quad\text{für}\quad p=r_1+1,\ldots,r_1+r_2.\end{aligned}\]
Die Vielfachen von \(2\pi\), welche alsdann noch in den \(\vartheta\) unbestimmt bleiben, wählen wir beliebig, aber fest. Durch Einführung von
\[\begin{gathered}N(x)=x_1x_2\ldots x_n,\quad (N(x)>0) \\ c_q(x)=\sum_{p=1}^{r+1}e_p^{(q)}\log|x_p|\quad (q=1,\ldots,r)\end{gathered}\]
verwandelt sich \(F\) unter Abänderung der Bedeutung der \(s\) in
\[F=N(x)^{s}\prod_{q=1}^{r}e^{s_qc_q(x)}\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}\right)^{a_p}.\]
Damit dann
\[F(\eta_kx)=F(x),\]
ist notwendig und hinreichend, daß
\[s_k+i\sum_{p=r_1+1}^{n}a_p\vartheta_k^{(p)}=2\pi im_k,\]
wo \(m_k\) eine ganze rationale Zahl. Falls noch eine Einheitswurzel \(\xi\mon{\mathfrak{f}}\) existiert, müssen überdies, wenn
\[F(\xi x)=F(x),\]
die \(a\) nach einer gewissen Kongruenz
\[\EqKey{or-eq-346-2}\sum_{p=r_1+1}^{n}A_pa_p\equiv 0\ModB{\mon{g}}\tag{2}\] \NFolio{HE20}{16}genügen, deren Koeffizienten \(A\) ganze rationale, nur vom Körper abhängige Zahlen (übrigens zu \(g\) prim) sind.

Somit folgt als allgemeinste Lösung von 1. und 2.:
\[F(x)=N(x)^{s}\prod_{q=1}^{r}e^{2\pi im_qc_q(x)}\cdot\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}e^{i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)}\Sic{63}\right)^{a_p},\]
wo
\[\EqKey{or-eq-347-2a}\left\{\begin{aligned}&s\text{ beliebig komplex,} \\ &m_1,\ldots,m_r\text{ beliebig ganz rational,} \\ &a_{r_1+1},\ldots,a_n\text{ ganz rational, }a_p\geqq 0,\quad a_pa_{p+r_2}=0, \\ &\text{und für die }a\text{ (falls }g>1\text{) noch die Kongruenz (2) besteht.}\end{aligned}\right.\tag{2a}\]

Wir betrachten insbesondere diejenigen dieser Funktionen, welche von \(N(x)\) unabhängig sind, d. h. \(s=0\) haben. Sie sind dadurch ausgezeichnet, daß sie sich nicht ändern, wenn \(x_1\), \(x_2\), \(\ldots\), \(x_n\) mit demselben positiven Faktor multipliziert werden. Eine jede dieser Funktionen
\[\lambda(x)=\prod_{q=1}^{r}e^{2\pi im_qc_q(x)}\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}e^{i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)}\Sic{64}\right)^{a_p}\tag{3}\]
mit den Bedingungen \Go{or-eq-346-2}{(2)} und \Go{or-eq-347-2a}{(2a)} heiße ein \emph{Größencharakter von \(x\mon{\mathfrak{f}}\).}

Die Größencharaktere \(\mkern-8mu\mon{\mathfrak{f}}\) bilden offenbar bei Komposition durch Multiplikation eine unendliche \Sp{Abel}sche Gruppe von \(n-1\) Basiselementen
\[\lambda_1(x),\lambda_2(x),\ldots,\lambda_{n-1}(x),\]
welche \emph{Grundcharaktere} \(\mkern-8mu\mon{\mathfrak{f}}\) heißen mögen. Durch die Werte dieser \(n-1\) Funktionen und die Angabe von \(N(x)\) werden die Argumente \(x_1\), \(\ldots\), \(x_n\) bis auf eine Einheit \(\mkern-8mu\mon{\mathfrak{f}}\) als Faktor eindeutig festgelegt. Der in \Go{or-7-s1}{§ 1} der ersten Mitteilung am Schluß angegebene Satz ist in der dortigen Formulierung nur für \(r_2=0\) richtig.

Wir erweitern jetzt die Definition der \(\lambda(x)\) auf solche Argumente, wo die ersten \(x_1\), \(\ldots\), \(x_{r_1}\) beliebig komplex (aber \(\neq 0\)), die übrigen aber immer noch paarweise konjugiert imaginär sind, indem wir setzen
\[\lambda(x_1,\ldots,x_n)=\lambda(|x_1|,\ldots,|x_{r_1}|,x_{r_1+1},\ldots,x_n).\]
Insbesondere treten im folgenden solche Argumente auf, welche die \(n\) Konjugierten einer Zahl \(\mu\) aus \(k\) sind. Die entsprechende Funktion werde kurz \(\lambda(\mu)\) geschrieben. Es ist also
\[\begin{aligned}&\text{1.}\quad\lambda(\alpha)\cdot\lambda(\beta)=\lambda(\alpha\beta), \\ &\text{2.}\quad\lambda(\eta\alpha)=\lambda(\alpha), \\ &\text{3.}\quad|\lambda(\alpha)|=1\end{aligned}\]
für irgendzwei von Null verschiedene Zahlen \(\alpha\), \(\beta\) aus \(k\).

\NFolio{HE20}{17}\Head{\SecKey{7-s2}\HeadMark{7-h351}{§ 2. Einführung idealer Zahlen}§ 2.\NL Einführung idealer Zahlen.}
Um die eben eingeführten Größencharaktere auch für \emph{Ideale} zu erklären, ist es zweckmäßig, den Bereich \(k\) zu einem solchen Zahlbereich zu erweitern, in welchem alle Ideale durch Zahlen repräsentiert werden. Die Möglichkeit einer solchen Erweiterung ist wohlbekannt und beruht im wesentlichen auf der Endlichkeit der Klassenzahl \(h\). Man hat bisher, soviel mir bekannt, nur selten davon Gebrauch gemacht\Fn{Siehe etwa F. \Sp{Klein}, Zahlentheorie (autogr. Vorlesung), Göttingen 1896/97, gelegentlich der Kompositionstheorie quadratischer Formen.}; für den vorliegenden Zweck bedeutet aber die Einführung idealer Zahlen an Stelle der Ideale eine erhebliche Vereinfachung des Formelapparates.

Einen \emph{Bereich idealer Zahlen zu \(k\)} --- er werde durch \(\mathfrak{Z}\) bezeichnet --- definieren wir durch folgende Postulate:

1. Wenn \(\alpha\) und \(\beta\) zu \(\mathfrak{Z}\) gehören, dann auch \(\alpha\cdot\beta\),

2. Zu jedem Ideal \(\mathfrak{a}\) aus \(k\) gibt es eine Zahl \(\alpha\) aus \(\mathfrak{Z}\) derart, daß
\[\mathfrak{a}=(\alpha)\]
und umgekehrt,

3. Wenn \(\alpha\), \(\beta\) zu \(\mathfrak{Z}\) gehören und \((\alpha)=(\beta)\), dann ist
\[\alpha=\varepsilon\beta,\]
wo \(\varepsilon\) eine \emph{Einheit aus \(k\)} bedeutet.

Wir zeigen, daß sich stets ein solcher Bereich \(\mathfrak{Z}\) konstruieren läßt, und zwar nur auf endlich viele Arten. Wir betrachten zu diesem Zwecke die Gruppe der Idealklassen in \(k\) (Klasse im üblichen weitesten Sinne genommen), denken sie uns durch eine Basis dargestellt, und aus jeder Basisklasse ein Ideal \(\mathfrak{b}_1\), \(\mathfrak{b}_2\), \(\ldots\), \(\mathfrak{b}_e\) ausgewählt. Es läßt sich daher jedes (ganze oder gebrochene) Ideal aus \(k\) in der Form
\[\mathfrak{a}=\varrho\mathfrak{b}_1^{a_1}\mathfrak{b}_2^{a_2}\ldots\mathfrak{b}_e^{a_e}\tag{4}\]
darstellen, wo \(\varrho\) eine Zahl aus \(k\) ist, jeder der ganzen rationalen Exponenten \(a_i\mon{h_i}\) eindeutig bestimmt ist und \(h_i\) die kleinste positive ganze Zahl, wofür
\[\mathfrak{b}_i^{h_i}=(\beta_i)\]
ein Hauptideal in \(k\), d. h. \(\beta_i\) eine Zahl in \(k\) ist. Offenbar ist der Bereich \(\mathfrak{Z}\) eindeutig bestimmt, wenn man weiß, durch welche Zahlen aus \(\mathfrak{Z}\) die \(e\) Ideale \(\mathfrak{b}_1\), \(\ldots\), \(\mathfrak{b}_e\) repräsentiert werden. Soll etwa \(\mathfrak{b}_i\) durch \(\hat{\beta}_i\) repräsentiert werden, so muß sein
\[\hat{\beta}_i^{h_i}=\varepsilon_i\beta_i,\] \NFolio{HE20}{18}wo \(\varepsilon_i\) eine Einheit in \(k\). \(\hat{\beta}_i\) und die zugehörige Reihe assoziierter Zahlen ist daher endlich-vieldeutig bestimmt. Umgekehrt, setzen wir
\[\EqKey{or-eq-357-5}\hat{\beta}_i=\sqrt[h_i]{\beta_i},\quad (i=1,2,\ldots,e)\tag{5}\]
wo die Wurzel irgendwie gewählt wird, so erhalten wir offenbar ein System idealer Zahlen \(\mathfrak{Z}\) zu \(k\) in der Form
\[\varrho\hat{\beta}_1^{a_1}\hat{\beta}_2^{a_2}\cdots\hat{\beta}_e^{a_e},\]
worin \(\varrho\) alle ganzen und gebrochenen Zahlen aus \(k\), die \(a_1\), \(\ldots\), \(a_e\) alle ganzen rationalen Zahlen bzw. \(\mkern-8mu\mon{h_1}\), \(h_2\), \(\ldots\), \(h_e\) durchlaufen.

Der Bereich \(\mathfrak{Z}\) ist eine Zahlgruppe im Sinne von H. \Sp{Weber} (Zahlstrahl nach Herrn \Sp{Fueter}), unterscheidet sich aber von den sonst betrachteten Zahlgruppen dadurch, daß er den Körper \(k\) enthält.

Offenbar kann \(\mathfrak{Z}\) auch definiert werden als ein kleinster Bereich, der \(k\) enthält, in dem außer Multiplikation und Division die Operation des größten-gemeinsamen-Teiler-Bildens unbeschränkt ausführbar ist, mit der Nebenbedingung, daß alle in ihm enthaltenen Einheiten zu \(k\) gehören.

Wir verabreden nach Definition der \(\hat{\beta}_i\) aus \Go{or-eq-357-5}{(5)} gleichzeitig die Definition von \(n\) Konjugierten
\[\hat{\beta}_i^{(p)}=\sqrt[h_i]{\beta_i^{(p)}},\quad (p=1,2,\ldots,n)\]
indem wir die Wurzeln aus den konjugierten Zahlen \(\beta_i^{(p)}\) beliebig, aber fest so wählen, daß
\[\hat{\beta}_i^{(p)}\text{ konjugiert imaginär zu }\hat{\beta}_i^{(q)},\]
wenn
\[k^{(p)}\text{ konjugiert imaginär zu }k^{(q)}.\]
Ein so definierter Bereich \(\mathfrak{Z}\) und die Reihe seiner Konjugierten \(\mathfrak{Z}^{(1)}\), \(\ldots\), \(\mathfrak{Z}^{(n)}\) werden nun als fest der weiteren Untersuchung zugrunde gelegt. Die in ihm enthaltenen Zahlen sollen durch ein darübergesetztes \(\hat{}\) markiert werden.

Auf den Bereich \(\mathfrak{Z}\) überträgt sich nun sogleich die Klasseneinteilung der Ideale. \(\mathfrak{Z}\) zerfällt in \(h\) Klassen von Zahlen. Die Zahlen ein und derselben Klasse reproduzieren sich durch Addition und Subtraktion. Die Hauptklasse besteht aus allen Zahlen von \(k\). Die Zahlen einer Klasse besitzen eine Basis, d. h. es gibt ein System von \(n\) ganzen Zahlen der Klasse \(\hat{\omega}_1\), \(\ldots\), \(\hat{\omega}_n\) derart, daß jede ganze Zahl dieser Klasse in der Gestalt
\[x_1\hat{\omega}_1+\ldots+x_n\hat{\omega}_n\]
mit ganzen rationalen \(x_1\), \(\ldots\), \(x_n\) darstellbar ist. Die Determinante der \(\hat{\alpha}\Sic{65}\) \NFolio{HE20}{19}und ihrer Konjugierten ist (als Ideal) gleich der Quadratwurzel aus der Körperdiskriminante. Zu jeder Zahl \(\hat{\mu}\) definieren wir
\[N(\hat{\mu})=\hat{\mu}^{(1)}\hat{\mu}^{(2)}\ldots,\Sic{66}\hat{\mu}^{(n)}.\]
Der Betrag von \(N(\hat{\mu})\) ist eine rationale Zahl, für ganze \(\hat{\mu}\) eine ganze rationale Zahl.

Die Kongruenz
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\hat{\varphi}}}\]
soll bedeuten: \(\hat{\alpha}\), \(\hat{\beta}\) gehören derselben Klasse an und \(\hat{\alpha}-\hat{\beta}\) ist durch \(\hat{\varphi}\) teilbar. Die Anzahl aller inkongruenten ganzen Zahlen \(\mkern-8mu\mon{\varphi}\Sic{67}\), welche ein und derselben Klasse angehören, ist \(|N(\hat{\varphi})|\). Auch übertragen sich die Sätze über Lösbarkeit einer oder mehrerer linearer Kongruenzen ohne Schwierigkeit auf den Bereich \(\mathfrak{Z}\).

Nach dem ganzen Modul \(\mathfrak{f}=(\hat{\varphi})\) teilen wir die ganzen zu \(\mathfrak{f}\) primen Zahlen aus \(\mathfrak{Z}\) in Klassen ein:

a) \emph{Weiterer Klassenbegriff:} \(\hat{\alpha}\) und \(\hat{\beta}\) kommen in dieselbe Klasse \(\mkern-8mu\mon{\hat{\varphi}}\), wenn
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}}.\]
Diese Klassen bilden eine \Sp{Abel}sche Gruppe vom Grade \(h\varphi(\mathfrak{f})\), die mit \(\mathfrak{Z}(\mathfrak{f})\) bezeichnet sei.

b) \emph{Engerer Klassenbegriff:} \(\hat{\alpha}\), \(\hat{\beta}\) kommen in dieselbe Klasse, wenn
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\alpha}}{\hat{\beta}}\text{ total positiv.}\]
Diese Klassen bilden eine \Sp{Abel}sche Gruppe vom Grade \(2^{r_1}h\varphi(\mathfrak{f})\), die mit \(\mathfrak{Z}_0(\mathfrak{f})\) bezeichnet sei.

Jeder Klasse kommen dann im Sinne der Gruppentheorie innerhalb ihrer Gruppe gewisse Gruppencharaktere zu. Ist \(\hat{\alpha}\) eine ganze zu \(\mathfrak{f}\) prime Zahl, so werde der Gruppencharakter der Klasse von \(\hat{\alpha}\)
\[\text{im Falle a) mit }\chi(\hat{\alpha})\text{, im Falle b) mit }\chi_0(\hat{\alpha})\]
bezeichnet. Es ist also, wenn \(\hat{\alpha}\), \(\hat{\beta}\) zu \(\mathfrak{f}\) prim,
\[\begin{gathered}\chi(\hat{\alpha})=\chi(\hat{\beta}),\text{ wenn }\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}}, \\ \chi_0(\hat{\alpha})=\chi_0(\hat{\beta}),\text{ wenn }\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\alpha}}{\hat{\beta}}\text{ total positiv,} \\ \chi(\hat{\alpha})\chi(\hat{\beta})=\chi(\hat{\alpha}\hat{\beta});\quad\chi_0(\hat{\alpha})\chi_0(\hat{\beta})=\chi_0(\hat{\alpha}\hat{\beta}).\end{gathered}\]
Diese Gleichungen enthalten bekanntlich die vollständige Definition aller möglichen Gruppencharaktere. Jedes \(\chi\) ist ein \(\chi_0\), aber nicht umgekehrt. Wir setzen weiter
\[\chi_0\left(\frac{\hat{\alpha}}{\hat{\beta}}\right)=\frac{\chi_0(\hat{\alpha})}{\chi_0(\hat{\beta})}.\] \NFolio{HE20}{20}Zwischen den \(\chi\) und \(\chi_0\) besteht folgender Zusammenhang: Für die Zahlen
\[\alpha\equiv 1\ModB{\mon{\mathfrak{f}}}\]
ist \(\chi_0(\alpha)^{2}=\chi_0(\alpha^{2})=1\), daher \(\chi_0(\alpha)=\pm 1\). Daraus folgt, daß (immer nur für \(\alpha\equiv 1\ModB{\mon{\mathfrak{f}}}\))
\[\chi_0(\alpha)=(\operatorname{sgn}\alpha^{(1)})^{a_1}(\operatorname{sgn}\alpha^{(2)})^{a_2}\ldots(\operatorname{sgn}\alpha^{(r_1)})^{a_{r_1}}\]
ist, wo \(a_1\), \(\ldots\), \(a_{r1}\Sic{68}\) die Werte 0 oder 1 haben. Für reelle \(\alpha\) ist dabei
\[\operatorname{sgn}\alpha=\frac{\alpha}{|\alpha|}.\]
Folglich ist
\[g(\hat{\alpha})=\chi_0(\hat{\alpha})\left(\frac{\hat{\alpha}^{(1)}}{|\hat{\alpha}^{(1)}|}\right)^{-a_1}\ldots\left(\frac{\hat{\alpha}^{(r_1)}}{|\hat{\alpha}^{(r_1)}|}\right)^{-a_{r_1}}\]
ein Charakter der Gruppe \(\mathfrak{Z}(\mathfrak{f})\), also mit einem \(\chi(\hat{\alpha})\) identisch, denn er erfüllt die Definitionsgleichungen. Es gibt daher zu jedem \(\chi_0(\hat{\alpha})\) ein \(\chi(\alpha\Sic{69})\), derart, daß
\[\EqKey{or-eq-366-6}\chi_0(\hat{\alpha})=v(\hat{\alpha})\chi(\hat{\alpha}),\tag{6}\]
wobei
\[\EqKey{or-eq-366-7}v(\hat{\alpha})=\left(\frac{\hat{\alpha}^{(1)}}{|\hat{\alpha}^{(1)}|}\right)^{a_1}\ldots\left(\frac{\hat{\alpha}^{(r_1)}}{|\hat{\alpha}^{(r_1)}|}\right)^{a_{r_1}}\quad (a_i=0\text{ oder }1)\tag{7}\]
eine Funktion von \(\hat{\alpha}\) ist, die zweckmäßig als \emph{Vorzeichencharakter} von \(\hat{\alpha}\) bezeichnet wird. \(v^{2}(\hat{\alpha})\) ist offenbar ein Charakter von \(\mathfrak{Z}(1)\), unabhängig von \(\mathfrak{f}\). Die Zerlegung von \(\overline{\chi}_0\) liefert daher dasselbe \(v\), aber \(\frac{\overline{\chi}}{v^{2}}\) an Stelle von \(\chi\).

\Head{\SecKey{7-s3}\HeadMark{7-h367}{§ 3. Gruppen- und Größencharaktere für Ideale}§ 3.\NL Gruppen- und Größencharaktere für Ideale.}
Analog wie die Einteilung der \emph{Zahlen} von \(\mathfrak{Z}\) nach dem Modul \(\mathfrak{f}\) läßt sich auch eine Einteilung der \emph{Ideale} \((\hat{\alpha})\) von \(\mathfrak{Z}\mon{\mathfrak{f}}\) definieren:

a) \emph{Weiterer Klassenbegriff} für Ideale \(\mkern-8mu\mon{\mathfrak{f}}\). Zwei ganze zu \(\mathfrak{f}\) prime Ideale \((\hat{\alpha})\) und \((\hat{\beta})\) heißen äquivalent \(\mkern-8mu\mon{\mathfrak{f}}\), wenn es eine Einheit \(\varepsilon\) in \(k\) gibt, so daß
\[\hat{\alpha}\equiv\varepsilon\hat{\beta}\ModB{\mon{\mathfrak{f}}}.\]
Äquivalente Ideale bilden eine Klasse \(\mkern-8mu\mon{\mathfrak{f}}\), das System dieser endlich vielen Klassen bildet eine \Sp{Abel}sche Gruppe \(\mathfrak{J}(\mathfrak{f})\) vom Grade \(h(\mathfrak{f})\).

b) \emph{Engerer Klassenbegriff:} \((\hat{\alpha})\) und \((\hat{\beta})\) heißen äquivalent \(\mkern-8mu\mon{\mathfrak{f}}\), wenn für irgend eine Einheit \(\varepsilon\) in \(k\)
\[\hat{\alpha}\equiv\hat{\beta}\varepsilon\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\alpha}}{\varepsilon\hat{\beta}}\text{ total positiv.}\] \NFolio{HE20}{21}Die so bestimmte Gruppe von Idealklassen werde \(\mathfrak{J}_0(\mathfrak{f})\) genannt, ihr Grad \(h_0(\mathfrak{f})\). Die entsprechenden Gruppencharaktere bezeichnen wir mit
\[\chi((\hat{\alpha}))\text{ bzw. }\chi_0((\hat{\alpha}))\]
und nennen sie \emph{Klassen- oder Gruppencharaktere von} \((\hat{\alpha})\). Jeder dieser Charaktere kommt natürlich bereits unter den in \Go{or-7-s2}{§ 2} genannten Charakteren \(\chi(\hat{\alpha})\) bzw. \(\chi_0(\hat{\alpha})\) vor.

Neben diese bekannten Klassencharaktere von Idealen treten nun aber als etwas Neues die \emph{Größencharaktere} von Idealen, welche aus den Funktionen \(\lambda(\hat{\alpha})\) entspringen. Aus einem Größencharakter der Zahl \(\hat{\alpha}\mon{\mathfrak{f}}\), \(\lambda(\hat{\alpha})\), soll ein Größencharakter \(\lambda((\hat{\alpha}))\) des Ideals \((\hat{\alpha})\mon{\mathfrak{f}}\) hergeleitet werden durch die Forderungen:
\[\begin{aligned}&\text{1)}\quad\lambda((\varepsilon\hat{\alpha}))=\lambda((\hat{\alpha}))\text{ für jede Einheit }\varepsilon\text{ in }k, \\ &\text{2)}\quad\lambda((\hat{\alpha}))=\lambda(\hat{\alpha}),\text{ wenn }\hat{\alpha}\equiv 1\ModB{\mon{\mathfrak{f}}}\text{ und total positiv,} \\ &\text{3)}\quad\lambda((\hat{\alpha}))\lambda((\hat{\beta}))=\lambda((\hat{\alpha}\hat{\beta}))\end{aligned}\]
für irgendwelche ganze Zahlen \(\hat{\alpha}\), \(\hat{\beta}\), die zu \(\mathfrak{f}\) prim sind.

Daß überhaupt ein solches \(\lambda((\hat{\alpha}))\) existiert, läßt sich sofort beweisen, indem man die Gruppe \(\mathfrak{J}_0(\mathfrak{f})\) durch eine Basis darstellt und ähnlich wie im \Go{or-7-s2}{§ 2} schließt. Mit \(\lambda((\hat{\alpha}))\) hat gleichzeitig auch
\[\lambda((\hat{\alpha}))\chi_0((\hat{\alpha}))\]
die Eigenschaften 1. bis 3., unter \(\chi\cdot((\hat{\alpha}\Sic{70}))\) einem\Sic{71} beliebigen Klassencharakter von \(\mathfrak{J}_0(\mathfrak{f})\) verstanden. Zu jedem \(\lambda((\hat{\alpha}))\) gibt es im übrigen ein \(\chi_0(\hat{\alpha})\), derart daß
\[\lambda((\hat{\alpha}))=\lambda(\hat{\alpha})\chi_0(\hat{\alpha}).\]
Denn der Quotient
\[\frac{\lambda((\hat{\alpha}))}{\lambda(\hat{\alpha})}=g(\hat{\alpha})\]
erfüllt ja die Definitionsgleichungen eines \(\chi_0\). Das \(\chi_0\) bestimmt nun nach \Go{or-eq-366-6}{(6)} einen Vorzeichencharakter \(v(\hat{\alpha})\) von der Form \Go{or-eq-366-7}{(7)} und damit gewisse \(r_1\) Exponenten \(a_1\), \(\ldots\), \(a_{r_1}\) (\(=0\) oder 1).

Jeder Größencharakter des Ideals \((\hat{\alpha})\mon{\mathfrak{f}}\) hat daher die Gestalt
\[\EqKey{or-eq-373-8}\lambda((\hat{\alpha}))=\lambda(\hat{\alpha})\chi(\hat{\alpha})v(\hat{\alpha})\tag{8}\]
und bestimmt dadurch eindeutig gewisse \(n\) nicht negative ganze Zahlen \(a_1\), \(\ldots\), \(a_n\), nämlich
\[a_1,a_2,\ldots,a_{r_1},\]
die Exponenten in \(v(\hat{\alpha})\), (0 oder 1) und
\[a_{r_1+1},\ldots,a_n,\]
die so bezeichneten in \(\lambda(\hat{\alpha})\) vorkommenden Exponenten, von denen die \NFolio{HE20}{22}Hälfte stets den Wert Null hat. Das System dieser \(n\) Zahlen heiße das \emph{Exponentensystem von} \(\lambda((\hat{\alpha}))\). Die reziproke Funktion
\[\EqKey{or-eq-373-9}\overline{\lambda}((\hat{\alpha}))=\frac{1}{\lambda((\hat{\alpha}))}=\overline{\lambda}(\hat{\alpha})\frac{\overline{\chi}((\hat{\alpha}))}{v^{2}(\hat{\alpha})}\Sic{72}\cdot v(\hat{\alpha}) \tag{9}\]
ist offenbar auch ein Größencharakter des Ideals \((\hat{\alpha})\) \(\mkern-8mu\mon{\mathfrak{f}}\). Ihr Exponentensystem sei \(a_1'\), \(\ldots\), \(a_n'\). Dann ist offenbar
\[\begin{aligned} a_p'&=a_p, & &(1\leqq p\leqq r_1) \\ a_{p+r_2}'&=a_p,\quad a_p'=a_{p+r_2}, & &(r_1+1\leqq p\leqq r_2\Sic{73}). \end{aligned}\]
Um den Ausnahmefall, daß \(\lambda(\hat{\alpha})\) identisch \(1\) ist, kurz bezeichnen zu können, reden wir von einem \emph{echten Größencharakter} \(\lambda((\hat{\alpha}))\), falls das zugehörige \(\lambda(\hat{\alpha})\) nicht identisch \(1\) ist.

\Head{\SecKey{7-s4}\HeadMark{7-h374}{§ 4. Eigentliche und uneigentliche Charaktere}§ 4.\NL Eigentliche und uneigentliche Charaktere.}
Ein Charakter \(\chi(\hat{\alpha})\) der Gruppe \(\mathfrak{Z}(\mathfrak{f})\) heiße ein \emph{eigentlicher} Charakter \(\mkern-8mu\mon{\mathfrak{f}}\), wenn er nicht übereinstimmt mit einem Charakter von \(\mathfrak{Z}(\mathfrak{f}_1)\), wo \(\mathfrak{f}_1\) ein Teiler von \(\mathfrak{f}\) ist. D. h. es soll keinen echten Teiler \(\mathfrak{f}_1\) von \(\mathfrak{f}\) geben, so daß aus
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_1}}\]
schon folgt
\[\chi(\hat{\alpha})=\chi(\hat{\beta}).\]

Existiert andrerseits ein echter, d. h. von \(\mathfrak{f}\) verschiedener Teiler \(\mathfrak{f}_1\) von \(\mathfrak{f}\) derart, daß aus
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_1}}\]
folgt
\[\chi(\hat{\alpha})=\chi(\hat{\beta}),\]
so heiße \(\chi\) ein \emph{uneigentlicher} Charakter \(\mkern-8mu\mon{\mathfrak{f}}\). Ein solcher definiert auf folgende Art einen Charakter \(\chi'\) von \(\mathfrak{Z}(\mathfrak{f}_1)\): Sei \(\hat{\alpha}\) zu \(\mathfrak{f}_1\) prim, so wähle man ein \(\hat{\beta}\) mit
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_1}},\]
wo aber
\[(\hat{\beta},\mathfrak{f})=1.\]
Alsdann setzen wir
\[\chi'(\hat{\alpha})=\chi(\hat{\beta}).\]
Diese Funktion \(\chi'(\hat{\alpha})\) ist ersichtlich ein Charakter von \(\mathfrak{Z}(\mathfrak{f}_1)\). Er ist durch \(\chi\) eindeutig bestimmt. Wir nennen \(\chi'\) den durch \(\chi\) erzeugten Charakter nach \(\mathfrak{f}_1\).

Wenn \(\chi\) einen Charakter nach \(\mathfrak{f}_1\) und einen nach \(\mathfrak{f}_2\) erzeugt, so erzeugt es auch einen nach \(\mathfrak{f}_3\), wo \(\mathfrak{f}_3=(\mathfrak{f}_1,\mathfrak{f}_2)\).

\NFolio{HE20}{23}Ist nämlich
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_3}}\]
und \(\hat{\alpha}\), \(\beta\Sic{74}\) zu \(\mathfrak{f}\) prim, so läßt sich eine Zahl \(\hat{\mu}\) bestimmen, wofür
\[\begin{aligned} \hat{\mu}&\equiv\hat{\alpha}\ModB{\mon{\mathfrak{f}_1}}, \\ \hat{\mu}&\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_2}}. \end{aligned}\]
Nach Voraussetzung ist also \(\chi(\hat{\mu})=\chi(\hat{\alpha})\) und \(\chi(\hat{\mu})=\chi(\hat{\beta})\), daher auch
\[\chi(\hat{\alpha})=\chi(\hat{\beta})\]
d. h. \(\chi\) erzeugt einen Charakter \(\mkern-8mu\mon{\mathfrak{f}_3}\).

Hieraus folgt: Wenn \(\chi\) ein uneigentlicher Charakter nach \(\mathfrak{f}\) ist, und alle von ihm erzeugten Charaktere solche nach \(\mathfrak{f}_1\), \(\mathfrak{f}_2\), \(\ldots\) sind, so erzeugt \(\chi\) nach einem ganz bestimmten \(\mathfrak{f}'\) einen eigentlichen Charakter \(\chi'\) und zwar ist
\[\mathfrak{f}'=(\mathfrak{f}_1,\mathfrak{f}_2,\ldots).\]

Nach dem vorhergehenden Satz erzeugt nämlich \(\chi\) sicher einen Charakter \(\chi'\) nach \(\mathfrak{f}'\). Wäre dieser uneigentlich nach \(\mathfrak{f}'\) so würde er wiederum einen Charakter nach einem echten Teiler \(\mathfrak{f}_0'\) von \(\mathfrak{f}'\) erzeugen, und dieser müßte dann auch bereits durch \(\chi\) erzeugt werden. Nach Voraussetzung ginge dann \(\mathfrak{f}'\) in \(\mathfrak{f}_0'\) auf, was nicht der Fall ist.

Wir ergänzen jetzt die Definition der \(\chi(\hat{\alpha})\), indem wir
\[\chi(\hat{\alpha})=0\]
setzen, falls \(\hat{\alpha}\) und \(\mathfrak{f}\) nicht teilerfremd sind.

Mit Hilfe der eigentlichen Charaktere bilden wir jetzt gewisse Summen über vollständige Restsysteme einer Klasse idealer Zahlen, die eine Verallgemeinerung der \Sp{Lagrange}schen Wurzelzahlen vorstellen.

Sei
\[\mathfrak{f}=(\hat{\varphi})\]
und
\[\mathfrak{d}=(\hat{\delta})\]
die Differente des Körpers \(k\). Die Zahlen \(\hat{\varphi}\), \(\hat{\delta}\) sind bis auf Einheiten bestimmt und sollen irgendwie fest gewählt werden. Unter \(S(\alpha)\) verstehen wir die Spur der Körperzahl \(\alpha\)
\[S(\alpha)=\sum_{p=1}^{n}\alpha^{(p)}.\]
Diese ist nach dem \Sp{Dedekind}schen Satze eine ganze rationale Zahl, wenn
\[\alpha\cdot\hat{\delta}\]
ganz. Ist \(\hat{\varrho}\) eine ideale ganze Zahl aus der Klasse \(\hat{\varphi}\hat{\delta}\), so ist daher
\NFolio{HE20}{24}\[e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}\]
eine Zahl, welche nur von der Restklasse abhängt, der \(\hat{\varrho}\) \(\mkern-8mu\mon{\mathfrak{f}}\) angehört.

Es bedeute \(\hat{\nu}\) eine beliebige ideale ganze Zahl, \(\hat{\varrho}\) durchlaufe ein vollständiges System \(\mkern-8mu\mon{\mathfrak{f}}\) inkongruenter Zahlen aus einer solchen Klasse \(\mathfrak{K}\), daß
\[\frac{\hat{\nu}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\]
eine Körperzahl ist; \(\mathfrak{K}\) hängt also von \(\hat{\nu}\) ab. Die Summe von \(N(\mathfrak{f})\) Gliedern
\[G(\hat{\nu},\chi)=\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\nu}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)} \tag{10}\]
hängt daher, da \(\hat{\varphi}\), \(\hat{\delta}\) als fest gelten, nur von \(\hat{\nu}\), \(\chi\) ab. Sie hat folgende Eigenschaften:
\[\EqKey{or-eq-384-11}G(\hat{\nu}_1,\chi)=G(\hat{\nu}_2,\chi), \tag{11}\]
wenn
\[\hat{\nu}_1\equiv\hat{\nu}_2\ModB{\mon{\mathfrak{f}}}.\]
Wenn
\[(\hat{\alpha},\mathfrak{f})=1,\]
so ist
\[\EqKey{or-eq-384-12}G(\hat{\alpha}\hat{\nu},\chi)=\overline{\chi}(\hat{\alpha})G(\hat{\nu},\chi). \tag{12}\]
Hier ist \(\overline{\chi}\) der konjugiert imaginäre d. h. reziproke Wert von \(\chi\), der auch ein Charakter von \(\mathfrak{Z}(\mathfrak{f})\) ist.

Es ist nämlich
\[\EqKey{or-eq-385-13}\chi(\hat{\alpha})G(\hat{\alpha}\hat{\nu},\chi)=\sum_{\hat{\varrho}}\chi(\hat{\alpha}\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\nu}\hat{\alpha}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}; \tag{13}\]
\(\hat{\varrho}\) durchläuft hier die inkongruenten Zahlen derart, daß
\[\frac{\hat{\nu}\hat{\alpha}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}=\text{Körperzahl}.\]
Also durchläuft
\[\hat{\sigma}=\hat{\alpha}\hat{\varrho}\]
ein System inkongruenter Zahlen, wo
\[\frac{\hat{\nu}\hat{\sigma}}{\hat{\varphi}\hat{\delta}}=\text{Körperzahl}.\]
Die Summe rechts in \Go{or-eq-385-13}{(13)} ist daher wirklich \(G(\hat{\nu},\chi)\).

Ist jetzt \((\hat{\nu},\mathfrak{f})=1\), so bestimme man \(\hat{\alpha}\) aus
\[\hat{\alpha}\hat{\nu}\equiv 1\ModB{\mon{\mathfrak{f}}}.\]
Daher
\[\chi(\hat{\alpha})\cdot\chi(\hat{\nu})=1,\]
\NFolio{HE20}{25}\[G(\hat{\nu},\chi)=\chi(\hat{\alpha})G(\hat{\alpha}\hat{\nu},\chi)=\overline{\chi}(\hat{\nu})G(1,\chi)=\overline{\chi}(\hat{\nu})C(\chi\Sic{75}\hat{\varphi}\hat{\delta})\]
worin
\[C(\chi,\hat{\varphi}\hat{\delta})=\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}\quad\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}=\text{Körperzahl}\right)\]
nur noch von \(\chi\), \(\hat{\varphi}\hat{\delta}\), aber nicht von \(\hat{\nu}\) abhängt.

Ist aber \((\hat{\nu},\mathfrak{f})\neq 1\), und \(\chi\) ein eigentlicher Charakter \(\mkern-8mu\mon{\mathfrak{f}}\), so ist, wie gezeigt werden soll,
\[G(\hat{\nu},\chi)=0.\]
Sei nämlich
\[\EqKey{or-eq-387-14}(\hat{\nu},\mathfrak{f})=\mathfrak{f}_1\neq 1;\quad \hat{\alpha}\equiv 1\left(\mon{\frac{\mathfrak{f}}{\mathfrak{f}_1}}\right),\quad (\hat{\alpha},\mathfrak{f})=1, \tag{14}\]
dann ist
\[\hat{\alpha}\hat{\nu}\equiv\hat{\nu}\ModB{\mon{\mathfrak{f}}} \tag{15}\]
und wegen \Go{or-eq-384-12}{(12)}
\[G(\hat{\alpha}\hat{\nu},\chi)=\overline{\chi}(\hat{\alpha})G(\hat{\nu},\chi),\]
wegen \Go{or-eq-384-11}{(11)}
\[G(\hat{\alpha}\hat{\nu},\chi)=G(\hat{\nu},\chi),\]
folglich
\[\EqKey{or-eq-387-16}G(\hat{\nu},\chi)(1-\chi(\hat{\alpha}))=0, \tag{16}\]
Durchläuft \(\hat{\alpha}\) alle Zahlen mit der Bedingung \Go{or-eq-387-14}{(14)}, so muß mindestens einmal \(\chi(\hat{\alpha})\neq 1\) sein, weil sonst \(\chi\) einen Charakter \(\mkern-8mu\mon{\frac{\mathfrak{f}}{\mathfrak{f}_1}}\) erzeugen würde, im Widerspruch mit der Voraussetzung, \(\chi\) sei ein eigentlicher Charakter \(\mkern-8mu\mon{\mathfrak{f}}\). Also ist in \Go{or-eq-387-16}{(16)} \(G(\hat{\nu},\chi)=0\).

\emph{Für einen eigentlichen Charakter \(\chi\)} \(\mkern-8mu\mon{\mathfrak{f}}\) \emph{ist daher für alle ganzzahligen \(\hat{\nu}\)}
\[\EqKey{or-eq-388-17}G(\hat{\nu},\chi)=\overline{\chi}(\hat{\nu})C(\chi,\hat{\varphi}\hat{\delta}). \tag{17}\]
Ist ferner
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu})\]
ein Charakter des Ideals \((\hat{\mu})\), also für jede Einheit \(\varepsilon\)
\[\lambda(\varepsilon)\chi(\varepsilon)v(\varepsilon)=1,\]
so folgt sogleich, daß
\[\EqKey{or-eq-388-18}\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})C(\chi,\hat{\varphi}\hat{\delta}) \tag{18}\]
nur von \(\chi\) und dem Ideal \((\hat{\varphi})=\mathfrak{f}\), dagegen nicht von \(\hat{\varphi}\) selbst abhängt.

Die Unterscheidung zwischen eigentlichen und uneigentlichen Charakteren \(\chi\) überträgt sich auf die Größencharaktere \(\lambda\). Sei
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu})\]
ein Größencharakter \(\mkern-8mu\mon{\mathfrak{f}}\). Das hierin auftretende \(\chi\) ist ein Charakter \NFolio{HE20}{26}\(\mkern-8mu\mon{\mathfrak{f}}\). Wenn \(\chi\) ein eigentlicher (bzw. uneigentlicher) Charakter \(\mkern-8mu\mon{\mathfrak{f}}\) ist, heiße auch \(\lambda\) ein ebensolcher Charakter \(\mkern-8mu\mon{\mathfrak{f}}\).

Sei nun \(\chi\) ein uneigentlicher Charakter \(\mkern-8mu\mon{\mathfrak{f}}\), aber ein eigentlicher \(\mkern-8mu\mon{\mathfrak{f}_1}\), wo dann \(\mathfrak{f}_1\) in \(\mathfrak{f}\) aufgeht. Dann ist \(\lambda\) bereits ein Größencharakter \(\mkern-8mu\mon{\mathfrak{f}_1}\). Denn ist \(\eta\) irgend eine Einheit \(\mkern-8mu\mon{\mathfrak{f}_1}\) (\Go{or-7-s1}{§ 1}), so ist
\[\begin{aligned} v(\eta)&=1, \\ \chi(\eta)&=1, \end{aligned}\]
also
\[1=\lambda((1))=\lambda(\eta),\]
daher hat \(\lambda(x)\) die Eigenschaft
\[\lambda(\eta x)=\lambda(x)\]
für jede Einheit \(\eta\) \(\mkern-8mu\mon{\mathfrak{f}_1}\) und ist nach \Go{or-7-s1}{§ 1} also ein Größencharakter \(\mkern-8mu\mon{\mathfrak{f}_1}\). Es gibt also einen eigentlichen Größencharakter \(\lambda_1((\hat{\mu}))\) \(\mkern-8mu\mon{\mathfrak{f}_1}\), derart, daß
\[\lambda_1((\hat{\mu}))=\lambda((\hat{\mu}))\]
für alle zu \(\mathfrak{f}\) primen \(\hat{\mu}\).

\Head{\SecKey{7-s5}\HeadMark{7-h391}{§ 5. Eine Thetaformel}§ 5.\NL Eine Thetaformel.}
Eine früher von mir bewiesene Thetaformel soll jetzt erheblich verallgemeinert und unter Benutzung der idealen Zahlen vereinfacht dargestellt werden. An der zitierten Stelle bewies ich folgende Formel:
\[\EqKey{or-eq-392-19}\left\{\begin{aligned} &\sum_{\mu}\exp\left\{-\pi\sum_{p=1}^{n}|\mu^{(p)}+u^{(p)}|^{2}t_p\right\} \\ &=\frac{1}{\sqrt{dN^{2}(\mathfrak{a})t_1t_2\ldots t_n}}\sum_{\nu}\exp\left\{-\pi\sum_{p=1}^{n}|\nu^{(p)}|^{2}\frac{1}{t_p}+2\pi i\sum_{p=1}^{n}\nu^{(p)}u^{(p)}\right\}. \end{aligned}\right. \tag{19}\]
Hierin haben die Zeichen folgende Bedeutung:
\[\begin{aligned} &t_1,t_2,\ldots,t_n>0,\quad t_{p+r_2}=t_p,\quad (p=r_1+1,\ldots,r_1+r_2) \\ &d\text{ ist der Betrag der Körperdiskriminante,} \\ &\mu\text{ durchläuft alle Zahlen des Ideals }\mathfrak{a}, \\ &\nu\text{ diejenigen des Ideals }\frac{1}{\mathfrak{a}\mathfrak{d}}, \\ &u^{(p)}=\sum_{q=1}^{p}\Sic{76}\alpha_q^{(p)}x_q, \\ &x_1,\ldots,x_n\text{ reelle Veränderliche,} \\ &\alpha_1,\alpha_2,\ldots,\alpha_n\text{ eine Basis von }\mathfrak{a}. \end{aligned}\] \NFolio{HE20}{27}Schreiben wir
\[\EqKey{or-eq-392-20}\sum_{p=1}^{r_1}(\mu^{(p)}+u^{(p)})^{2}t_p+2\sum_{p=r_1+1}^{r_1+r_2}(\mu^{(p)}+u^{(p)})(u^{(p+r_2)}+\mu^{(p+r_2)})t_p \tag{20}\]
an Stelle von
\[\sum_{p+1}^{n}\Sic{77}|\mu^{(p)}+u^{(p)}|^{2}t_p,\]
so gilt die entsprechende Formel als analytische Formel natürlich für beliebige komplexe Werte der unabhängigen Veränderlichen \(u^{(1)}\), \(u^{(2)}\), \(\ldots\), \(u^{(n)}\).

Wir setzen jetzt, unter \(\varrho\) eine beliebige Körperzahl verstanden, in \Go{or-eq-392-19}{(19)}
\[u^{(p)}=v_p+\varrho^{(p)},\quad (p=1,2,\ldots,n)\]
wo die \(v\) wieder neue Variable sind, und erhalten für \Go{or-eq-392-20}{(20)}
\[\EqKey{or-eq-393-21}\sum_{p=1}^{n}|\mu^{(p)}+\varrho^{(p)}|^{2}t_p+2\sum_{p=1}^{n}v_pt_p(\overline{\mu}^{(p)}+\overline{\varrho}^{(p)})+\sum_{p=1}^{r_1}v_p^{2}t_p+2\sum_{p=r_1+1}^{r_1+r_2}v_pv_{p+r_2}t_p. \tag{21}\]
Sodann verstehen wir wie früher unter
\[a_1,a_2,\ldots,a_n\]
das Exponentensystem eines Größencharakters \(\lambda((\hat{\mu}))\) \(\mkern-8mu\mon{\mathfrak{f}}\), und unter
\[a_1',a_2',\ldots,a_n'\]
das des reziproken \(\overline{\lambda}((\hat{\mu}))\). Die \(a\), \(a'\) sind nicht negative ganze Zahlen. Wir spezialisieren jetzt in \Go{or-eq-393-21}{(21)} die \(v\), indem wir setzen
\[v_p=0,\quad\text{wenn}\quad a_p'=0.\]
Dadurch fällt der letzte Term im Exponenten jedenfalls weg. Die sich so aus \Go{or-eq-392-19}{(19)} ergebende Formel differentiieren wir alsdann
\[a_1'\text{-},a_2'\text{-},\ldots,a_n'\text{-mal}\]
resp. nach den Variablen \(v_1\), \(v_2\), \(\ldots\), \(v_n\) und setzen hernach alle \(v_p=0\).

So kommt
\[\EqKey{or-eq-394-22}\left\{\begin{aligned} &\prod_{p=1}^{n}(-2\pi t_p)^{a_p'}\sum_{\mu}\prod_{p=1}^{n}(\overline{\mu}^{(p)}+\overline{\varrho}^{(p)})^{a_p'}\exp\{-\pi\sum_{p=1}^{n}|\mu^{(p)}+\varrho^{(p)}|^{2}t_p\} \\ &=\frac{\prod\limits_{p=1}^{n}(2\pi i)^{a_p'}}{\sqrt{dN^{2}(\mathfrak{a})t_1\ldots t_n}}\sum_{\nu}\prod_{p=1}^{n}(\nu^{(p)})^{a_p'}\exp\{-\pi\sum_{p=1}^{n}|\nu^{(p)}|^{2}\frac{1}{t_p}+2\pi iS(\nu\varrho)\}. \end{aligned}\right. \tag{22}\]
Auf der linken Seite können wir hier noch ersetzen
\[\begin{aligned} \prod_{p=1}^{n}(-2\pi t_p)^{a_p'}&=\prod_{p=1}^{n}(-2\pi t_p)^{a_p}, \\ \prod_{p=1}^{n}(\overline{\mu}^{(p)}+\overline{\varrho}^{(p)})^{a_p'}&=\prod_{p=1}^{n}(\mu^{(p)}+\varrho^{(p)})^{a_p}. \end{aligned}\] \NFolio{HE20}{28}Unter Heranziehung der idealen Zahlen aus \(\mathfrak{Z}\) werde endlich diese Gleichung umgeformt. Sei wie im \Go{or-7-s4}{§ 4}
\[\mathfrak{f}=(\hat{\varphi}),\quad\mathfrak{d}=(\hat{\delta}),\quad\mathfrak{a}=(\hat{\alpha}),\]
also
\[|N(\hat{\varphi})|=N(\mathfrak{f}),\quad|N(\hat{\delta})|=N(\mathfrak{d})=d,\quad|N(\hat{\alpha})|=N(\mathfrak{a}).\]
Ferner nehmen wir
\[\varrho=\frac{\hat{\varrho}\hat{\alpha}}{\hat{\varphi}},\]
wo die ganze Zahl \(\hat{\varrho}\) der Klasse \(\frac{\hat{\varphi}}{\hat{\alpha}}\) angehört, und setzen
\[\mu+\varrho=\frac{\hat{\mu}\hat{\alpha}}{\hat{\varphi}},\quad\nu=\frac{\hat{\nu}}{\hat{\alpha}\hat{\delta}}.\]
Es durchläuft dann \(\hat{\mu}\) alle ganzen Zahlen der Klasse \(\frac{\hat{\varphi}}{\hat{\alpha}}\), welche \(\equiv\hat{\varrho}\ModB{\mon{\mathfrak{f}}}\), \(\hat{\nu}\) alle ganzen Zahlen der Klasse \(\hat{\alpha}\hat{\delta}\).

Endlich nehmen wir
\[\frac{t_p}{|\hat{\alpha}^{(p)}|^{2}}\left|\frac{\hat{\varphi}^{(p)}}{\hat{\delta}^{(p)}}\right|\text{ an Stelle von }t_p\quad(p=1,2,\ldots,n).\]
Aus der Gleichung \Go{or-eq-394-22}{(22)} wird so die folgende:
\[\EqKey{or-eq-395-23}\left\{\begin{aligned} &v^{2}(\hat{\alpha}\hat{\delta})\prod_{p=1}^{n}\left(\frac{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}\right)^{-a_p}\sum_{\hat{\mu}\equiv\hat{\varrho}(\mathfrak{f})}\prod_{p=1}^{n}(\hat{\mu}^{(p)})^{a_p}\exp\{-\pi\sum_{p=1}^{n}\frac{|\hat{\mu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}t_p\} \\ &=\frac{(-i)^{\Sigma a_p}}{\sqrt{N(\mathfrak{f})}}\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p}\sum_{\hat{\nu}}\prod_{p=1}^{n}(\hat{\nu}^{(p)})^{a_p'}\exp\left\{-\pi\sum_{p=1}^{n}\frac{|\hat{\nu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}\frac{1}{t_p}+2\pi iS\left(\frac{\hat{\nu}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)\right\}. \end{aligned}\right. \tag{23}\]
Hieraus endlich folgt die in Aussicht genommene Thetaformel. Es sei \(\lambda((\hat{\mu}))\) ein \emph{eigentlicher} Größencharakter \(\mkern-8mu\mon{\hat{\varphi}}\), wozu nach \Go{or-7-s3}{§ 3} eindeutig ein \(\chi\), \(v\) gehört:
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu}),\]
und \(a_1\), \(a_2\), \(\ldots\), \(a_n\) die nach \Go{or-7-s3}{§ 3} dazugehörigen Exponenten. Die Zerlegung des reziproken Charakters ist nach \Go{or-eq-373-9}{(9)}
\[\overline{\lambda}((\hat{\mu}))=\overline{\lambda}(\hat{\mu})\frac{\overline{\chi}(\hat{\mu})}{v^{2}(\hat{\mu})}\cdot v(\hat{\mu}).\]
Es werde gesetzt
\[\EqKey{or-eq-395-24}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})=\sum_{\hat{\mu}\text{ in }\mathfrak{K}}\chi(\hat{\mu})\prod_{p=1}^{n}\left(\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\right)^{a_p}\exp\{-\pi\sum_{p=1}^{n}\frac{|\hat{\mu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}t_p\}. \tag{24}\]
Darin soll \(\hat{\mu}\) alle ganzen Zahlen der Klasse \(\mathfrak{K}\) von \(\mathfrak{Z}(1)\) durchlaufen. Multiplizieren wir \Go{or-eq-395-23}{(23)} mit \(\chi(\hat{\varrho})=\chi(\hat{\mu})\) und summieren über alle inkongruenten Zahlen \(\hat{\varrho}\) von \(\mathfrak{K}\), wenden auf der rechten Seite die Gleichung \Go{or-eq-388-17}{(17)} an und bedenken, daß für jede Körperzahl \(\nu\)
\NFolio{HE20}{29}\[\begin{aligned} &v^{2}(\nu)=1, \\ &\text{also }v^{2}(\hat{\nu})=v^{2}(\hat{\alpha}\hat{\delta})\text{ für jedes }\hat{\nu}\text{ der rechten Seite,} \end{aligned}\]
so ergibt sich
\[\EqKey{or-eq-395-25}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})=H(\lambda,\hat{\varphi}\hat{\delta})\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p}\vartheta\left(\frac{1}{t};\mathfrak{K}',\overline{\lambda},\hat{\varphi}\hat{\delta}\right). \tag{25}\]
Dabei ist
\[\mathfrak{K}\mathfrak{K}'\text{ die Klasse von }\hat{\varphi}\hat{\delta},\]
\[H(\lambda,\hat{\varphi}\hat{\delta})=(-i)^{\Sigma a_p}\frac{C(\chi,\hat{\varphi}\hat{\delta})}{\sqrt{N(\mathfrak{f})}}\prod_{p=1}^{n}\left(\frac{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}\right)^{a_p}.\]
Berücksichtigen wir, daß nach \Go{or-7-s1}{§ 1} und \Go{or-7-s3}{3}
\[\prod_{p=1}^{n}\left(\frac{\hat{\alpha}^{(p)}}{|\hat{\alpha}^{(p)}|}\right)^{a_p}=\frac{\lambda(\hat{\alpha})}{\lambda(|\hat{\alpha}|)}\frac{v(\hat{\alpha})}{v(|\hat{\alpha}|)},\]
so ist
\[H(\lambda,\hat{\varphi}\hat{\delta})=(-i)^{\Sigma a_p}\frac{\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})C(\chi,\hat{\varphi}\hat{\delta})}{\lambda(|\hat{\varphi}\hat{\delta}|)\sqrt{N(\mathfrak{f})}},\]
und das Produkt
\[W(\lambda)=(-i)^{\Sigma a_p}\frac{\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})}{\sqrt{N(\mathfrak{f})}}\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}\]
ist dann nach \Go{or-eq-388-18}{(18)} nur von \(\lambda\), nicht von \(\lambda\) und \(\hat{\varphi}\hat{\delta}\) abhängig. Die Formel \Go{or-eq-395-25}{(25)} geht daher in folgende über:
\[\EqKey{or-eq-395-26}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})=\frac{W(\lambda)}{\lambda(|\hat{\varphi}\hat{\delta}|)}\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p}\vartheta\left(\frac{1}{t};\mathfrak{K}',\overline{\lambda},\hat{\varphi}\hat{\delta}\right). \tag{26}\]
Es läßt sich zeigen, daß von diesen Funktionen \(\vartheta\) keine identisch in \(t\) verschwindet. Also ist auch \(W(\lambda)\neq 0\) und
\[\EqKey{or-eq-395-27}W(\lambda)W(\overline{\lambda})=1. \tag{27}\]
Andrerseits ist die konjugiert imaginäre Größe zu \(W(\lambda)\)
\[\begin{aligned} \overline{W(\lambda)}&=(-i)^{-\Sigma a_p}\frac{\overline{\lambda}(\hat{\varphi}\hat{\delta})\overline{v}(\hat{\varphi}\hat{\delta})}{\sqrt{N(\mathfrak{f})}}\sum_{\hat{\varrho}}\overline{\chi}(\hat{\varrho})e^{-2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)} \\ &=\chi(-1)(-1)^{\Sigma a_p}W(\overline{\lambda})=\lambda(-1)\chi(-1)v(-1)W(\overline{\lambda})=W(\overline{\lambda}). \end{aligned}\]
Aus \Go{or-eq-395-27}{(27)} folgt daher
\[\EqKey{or-eq-395-28}|W(\lambda)|=1. \tag{28}\]
Die Gleichung \Go{or-eq-395-27}{(27)} und damit \Go{or-eq-395-28}{(28)} werden wir später aus dem Nichtverschwinden der Funktionen \(\zeta(s;\lambda)\) folgern, ohne zu benutzen, daß die \(\vartheta\)-Reihen nicht identisch verschwinden.

\NFolio{HE20}{30}Aus \Go{or-eq-395-26}{(26)} und der konjugiert imaginären Formel ergibt sich noch, daß die Reihe der absoluten Beträge, wenn die \(t\) gegen Null konvergieren,
\[<M\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p},\]
wo \(M\) von den \(t\) unabhängig ist.

\Head{\SecKey{7-s6}\HeadMark{7-h397}{§ 6. Zetafunktionen mit Größencharakteren und ihre Funktionalgleichung}§ 6.\NL Zetafunktionen mit Größencharakteren und ihre Funktionalgleichung.}
Sei \(\lambda((\hat{\alpha}))\) ein Größencharakter des Ideals \((\hat{\alpha})\) \(\mkern-8mu\mon{\mathfrak{f}}\). Durch
\[\zeta(s,\lambda)=\sum_{\hat{\alpha}}\frac{\lambda((\hat{\alpha}))}{|N(\hat{\alpha})|^{s}}, \tag{29}\]
summiert über alle ganzen nicht assoziierten idealen Zahlen \(\hat{\alpha}\), ist, wenn der reelle Teil der komplexen Variablen \(s>1\) ist, eine analytische Funktion von \(s\) definiert, welche wegen der Produktregel für \(\lambda\) auch die Produktdarstellung
\[\zeta(s,\lambda)=\prod_{\hat{\pi}}\frac{1}{1-\lambda((\hat{\pi}))|N(\hat{\pi})|^{-s}} \tag{30}\]
gestattet, wobei \((\hat{\pi})\) sämtliche verschiedenen Primideale in \(\mathfrak{Z}\) durchläuft.

Ist \(\lambda\) ein uneigentlicher Charakter nach \(\mathfrak{f}\), so erzeugt nach \Go{or-7-s5}{§ 5}\Sic{78} \(\lambda\) einen eigentlichen Charakter \(\lambda'\) nach einem Teiler \(\mathfrak{f}_1\) von \(\mathfrak{f}\). \(\lambda\) und \(\lambda'\) unterscheiden sich nur für solche Ideale, die zu \(\mathfrak{f}_1\), aber nicht zu \(\mathfrak{f}\) prim sind. Offenbar ist
\[\zeta(s,\lambda)=\zeta(s,\lambda')\prod_{(\hat{\pi})/\mathfrak{f}}(1-\lambda'((\hat{\pi}))|N(\hat{\pi})|^{-s}), \tag{31}\]
wo das Produkt über die endlich vielen Primfaktoren \((\hat{\pi})\) von \(\mathfrak{f}\) zu erstrecken ist.

Wir beschränken uns daher im folgenden auf \emph{eigentliche} Charaktere \(\lambda\) und wollen jetzt die entsprechenden \(\zeta(s,\lambda)\) in die ganze komplexe \(s\)-Ebene fortsetzen und ihre Funktionalgleichung aufstellen.

Zunächst ist nach \Go{or-eq-373-8}{(8)}
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu})\]
und nach \Go{or-7-s1}{§ 1}
\[\EqKey{or-eq-401-32}\left\{\begin{aligned} \lambda(y)v(y)&=\prod_{p=1}^{r+1}|y_p|^{\sum\limits_{q=1}^{r}e_p^{(q)}(2\pi im_q-i\sum\limits_{k=r_1+1}^{n}a_k\vartheta_q^{(k)})}\prod_{p=1}^{n}\left(\frac{y_p}{|y_p|}\right)^{a_p}, \\ \frac{\lambda(y)v(y)}{|N(y)|^{s}}&=\prod_{p=1}^{n}(y_p)^{a_p}\prod_{p=1}^{r+1}|y_p|^{-z_p}, \end{aligned}\right. \tag{32}\] \NFolio{HE20}{31}wo
\[z_p=e_p\left(s+\frac{a_p+a_p'}{2}\right)-\sum_{q=1}^{r}e_p^{(q)}(2\pi im_q-i\sum_{k=1}^{n}a_k\vartheta_q^{(k)}).\]
Zur Umformung des zweiten Produktes in \Go{or-eq-401-32}{(32)} benutzen wir die Formel
\[\Gamma\left(\frac{z_p}{2}\right)|y_p|^{-z_p}=\int\limits_{0}^{\infty}e^{-t_p|y_p|^{2}}t_p^{\frac{z_p}{2}-1}dt_p.\]
So ergibt sich
\[\EqKey{or-eq-401-33}\prod_{p=1}^{r+1}\Gamma\left(\frac{z_p}{2}\right)|y_p|^{-z_p}=\underset{0}{\overset{\infty}{\int\ldots\int}}e^{-\sum\limits_{p=1}^{r+1}|y_p|^{2}t_p}\prod_{p=1}^{r+1}t_p^{\frac{z_p}{2}}\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \tag{33}\]
In diesem \((r+1)\)-fachen Integral führen wir neue Veränderliche \(u\), \(x_1\), \(\ldots\), \(x_r\) durch die Gleichungen ein
\[t_p=ue^{2\sum\limits_{q=1}^{r}x_q\log|\eta_q^{(p)}|},\quad(p=1,\ldots,r+1) \tag{34}\]
worin die \(\eta\) wie bisher ein System von Grundeinheiten \(\mkern-8mu\mon{\mathfrak{f}}\) bedeuten. Die Funktionaldeterminante der \(t\) nach den \(u\), \(x\) ist
\[\frac{t_1\cdot t_2\ldots t_{r+1}}{u}2^{r_1-1}nR(\mathfrak{f}),\]
worin \(R(\mathfrak{f})\) der Regulator der Einheiten \(\eta\) ist. Ferner wird
\[\prod_{p=1}^{r+1}t_p^{\frac{z_p}{2}}=u^{\frac{1}{2}\sum\limits_{p=1}^{r+1}z_p}\exp\left\{\sum_{q=1}^{r}x_q\sum_{p=1}^{r+1}z_p\log|\eta_q^{(p)}|\right\}.\]
Wegen des Zusammenhanges zwischen dem System \(e_p^{(q)}\) und \(\log|\eta_q^{(p)}|\) nach \Go{or-7-s1}{§ 1} ist
\[\begin{aligned} &\exp\left\{\sum_{q=1}^{r}x_q\sum_{p=1}^{r+1}z_p\log|\eta_q^{(p)}|\right\} \\ &=\exp\left\{\sum_{q=1}^{r}x_q[-2\pi im_q+\sum_{p=1}^{n}a_p(\log|\eta_q^{(p)}|+i\vartheta_q^{(p)})]\right\} \end{aligned}\]
und
\[u^{\frac{1}{2}\sum\limits_{p=1}^{r+1}z_p}=u^{\frac{ns}{2}+\frac{1}{2}\sum\limits_{p=1}^{n}a_p}.\]
In dieser Weise ergibt sich für das einzelne Glied unserer \(\zeta\)-Reihe, indem wir in \Go{or-eq-401-33}{(33)}
\[y_p=\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\sqrt{e_p\pi}\quad(p=1,\ldots,n) \tag{35}\]
einsetzen,
\NFolio{HE20}{32}\[\EqKey{or-eq-401-36}\left\{\begin{aligned} \prod_{p=1}^{n}y_p^{a_p}\prod_{p=1}^{r+1}|y_p|^{-z_p}&=\prod_{p=1}^{n}|\sqrt{e_p\pi}|^{a_p}\prod_{p=1}^{r+1}|\sqrt{e_p\pi}|^{-z_p}\cdot\frac{\lambda\left(\frac{\hat{\mu}}{|\sqrt{\hat{\varphi}\hat{\delta}}|}\right)v\left(\frac{\hat{\mu}}{|\sqrt{\hat{\varphi}\hat{\delta}}|}\right)}{\left|N\left(\frac{\hat{\mu}}{|\sqrt{\hat{\varphi}\hat{\delta}}|}\right)\right|^{s}} \\ &=\gamma(\lambda)A^{s}\frac{\lambda(\hat{\mu})v(\hat{\mu})}{|N(\hat{\mu})|^{s}}\cdot\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|) \end{aligned}\right. \tag{36}\]
mit
\[\begin{aligned} \gamma(\lambda)&=\prod_{p=1}^{r+1}|\sqrt{e_p}|^{\sum\limits_{q=1}^{r}e_p^{(q)}(2\pi im_q-i\sum\limits_{k=1}^{n}a_k\vartheta_q^{(k)})}, \\ A&=\left|\sqrt{\frac{dN(\mathfrak{f})}{\pi^{n}}}\right|2^{-r_2}. \end{aligned}\]
Endlich sei
\[\Gamma(s,\lambda)=\prod_{p=1}^{r+1}\Gamma\left(\frac{z_p}{2}\right)=\prod_{p=1}^{r+1}\Gamma\left[\frac{e_p}{2}\left(s+\frac{a_p+a_p'}{2}\right)-\sum_{q=1}^{r}e_p^{(q)}(\pi im_q-\frac{i}{2}\sum_{k=1}^{n}a_k\vartheta_q^{(k)})\right].\]
Aus \Go{or-eq-401-32}{(32)}, \Go{or-eq-401-33}{(33)}, \Go{or-eq-401-36}{(36)} folgt
\[\begin{aligned} &\Gamma(s,\lambda)\gamma(\lambda)A^{s}\frac{\lambda(\hat{\mu})v(\hat{\mu})}{|N(\hat{\mu})|^{s}}\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|)=\prod_{p=1}^{n}\left(\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\right)^{a_p}\prod_{p=1}^{r+1}|y_p|^{-z_p}\cdot\Gamma(s,\lambda)= \\ &=2^{r_1-1}nR(\mathfrak{f})\int\limits_{u=0}^{\infty}\underset{x_q=-\infty}{\overset{+\infty}{\int\ldots\int}}F(u,\hat{\mu},x_1,\ldots,x_r)u^{\frac{ns}{2}+\frac{1}{2}\sum\limits_{p=1}^{n}a_p}\frac{du}{u}dX \end{aligned}\]
mit
\[dX=dx_1dx_2\ldots dx_r,\]
\[\begin{aligned} &F(u,\hat{\mu},x_1,\ldots,x_r) \\ &=\prod_{p=1}^{n}\left(\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\right)^{a_p}\cdot\exp\{-\pi\sum_{p=1}^{n}t_p|\hat{\mu}^{(p)}|^{2}\Sic{79}-\sum_{q=1}^{r}x_q[2\pi im_q-\sum_{p=1}^{n}a_p(\log|\eta_q^{(p)}|+i\vartheta_q^{(p)})]\} \end{aligned}\]
Diese Funktion hat die Eigenschaft:
\[F(u,\hat{\mu},x_1,\ldots,x_l+1,x_{l+1},\ldots,x_r)=F(u,\eta_l\hat{\mu},x_1,\ldots,x_r),\quad(l=1,\ldots,r) \tag{37}\]
und, wenn \(\xi\) eine beliebige der \(w(\mathfrak{f})\) Einheitswurzeln \(\mkern-8mu\mon{\mathfrak{f}}\) ist, überdies nach \Go{or-eq-346-2}{(2)}
\[F(u,\xi\hat{\mu},x_1,\ldots,x_r)=F(u,\hat{\mu},x_1,\ldots,x_r). \tag{38}\]
Daher ist, wenn \(\eta\) die sämtlichen Einheiten \(\mkern-8mu\mon{\mathfrak{f}}\) durchläuft,
\[\begin{aligned} \underset{x_q=-\infty}{\overset{+\infty}{\int\ldots\int}}FdX&=\frac{1}{w(\mathfrak{f})}\sum_{\eta}\underset{-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}F(\eta\hat{\mu},x_1,\ldots,x_r)dX \\ &=\frac{1}{w(\mathfrak{f})}\underset{-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\sum_{\eta}F(\eta\hat{\mu},x_1,\ldots,x_r)dX, \end{aligned}\] \NFolio{HE20}{33}da die Reihe (als Bestandteil der Thetareihe) für \(u>0\) im Bereiche \(|x_q|\leqq\frac{1}{2}\) gleichmäßig in \(x\) konvergiert. Ist schließlich
\[\varepsilon_i\quad(i=1,2,\ldots,e(\mathfrak{f}))\]
ein solches System von Einheiten des Körpers, daß
\[\varepsilon_i\eta,\quad(i=1,2,\ldots,e(\mathfrak{f}))\]
wo \(\eta\) alle Einheiten \(\mkern-8mu\mon{\mathfrak{f}}\) durchläuft, jede Einheit des Körpers genau einmal darstellt, so ist
\[\frac{\lambda(\hat{\mu})v(\hat{\mu})\chi(\hat{\mu})}{|N(\hat{\mu})|^{s}}=\frac{1}{e(\mathfrak{f})}\sum_{i=1}^{e(\mathfrak{f})}\frac{\lambda(\varepsilon_i\hat{\mu})v(\varepsilon_i\hat{\mu})\chi(\varepsilon_i\hat{\mu})}{|N(\varepsilon_i\hat{\mu}|^{s}}\Sic{80}\]
und folglich
\[\begin{aligned} &\gamma(\lambda)\Gamma(s,\lambda)A^{s}\frac{\lambda((\hat{\mu}))}{|N(\hat{\mu})|^{s}}\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|) \\ &=\frac{2^{r_1-1}nR(\mathfrak{f})}{w(\mathfrak{f})e(\mathfrak{f})}\int\limits_{u=0}^{\infty}\underset{x_q=-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\sum_{\varepsilon}F(\varepsilon\hat{\mu},x_1,\ldots,x_r)u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\chi(\varepsilon\mu\Sic{81})\frac{du}{u}dX, \end{aligned} \tag{39}\]
worin \(\varepsilon\) sämtliche Einheiten des Körpers durchläuft. Den Faktor vor den Integralzeichen nennen wir
\[M(\mathfrak{f})=\frac{2^{r_1-1}nR(\mathfrak{f})}{w(\mathfrak{f})e(\mathfrak{f})}.\]

Summieren wir endlich über alle verschiedenen Ideale \((\hat{\mu})\) einer Klasse \(\mathfrak{K}\), vertauschen rechts diese Summation mit den Integrationen, so erhalten wir rechts unsere Thetareihe \Go{or-eq-395-24}{(24)} ohne das Glied mit \(\hat{\mu}=0\). Die Vertauschung rechtfertigt sich leicht, da auf Grund der Bemerkung am Schlusse von \Go{or-7-s5}{§ 5} die Reihe
\[\sum_{(\hat{\mu})}\sum_{\varepsilon}Fu^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\]
eine für alle \(u\geqq 0\) gleichmäßig konvergente Majorante hat, wenn \(\mathfrak{R}(s)>1\), die im Unendlichen auch noch hinreichend stark verschwindet.

Wir haben nun angenommen, daß \(\lambda((\hat{\mu}))\) ein \emph{eigentlicher} Charakter \(\mkern-8mu\mon{\mathfrak{f}}\) ist. Ist \(\mathfrak{f}\neq 1\), so fällt in der Thetareihe das Glied mit \(\hat{\mu}=0\) wegen des Faktors \(\chi(\hat{\mu})\) von selbst heraus. Ist \(\mathfrak{f}=1\), so bleibt das Glied dann und nur dann stehen, wenn alle Exponenten \(m_q\) und \(a_p\) gleich Null sind; in diesem Falle ist \(\lambda\) kein echter Größencharakter, sondern ein Klassencharakter von \(\mathfrak{Z}(1)\) und diese \(\zeta(s,\lambda)\) sind von mir bereits früher\Fn{Vgl. meine Noten in den Göttinger Nachrichten 1917, ebenso die folgende Anmerkung.} vollständig erledigt.

\NFolio{HE20}{34}Wir nehmen also an, daß dieser besondere Fall nicht vorliegt, d. h. \(\mathfrak{f}\neq 1\), oder, wenn \(\mathfrak{f}=1\), mindestens ein \(m_q\) oder \(a_p\) von Null verschieden ist. Setzen wir
\[\zeta(s;\lambda,\mathfrak{K})=\sum_{\hat{\mu}\text{ in }\mathfrak{K}}\frac{\lambda((\hat{\mu}))}{|N(\hat{\mu})|^{s}},\quad\xi(s;\lambda,\mathfrak{K})=\gamma(\lambda)\Gamma(s;\lambda)A^{s}\zeta(s;\lambda,\mathfrak{K}), \tag{40}\]
so erhalten wir folgende Darstellung von \(\xi\) durch die Thetareihe:
\[\begin{aligned} &\xi(s;\lambda,\mathfrak{K})\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|)= \\ &M(\mathfrak{f})\int\limits_{u=0}^{\infty}\underset{x_q=-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\vartheta(t,\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\exp\left\{-\sum_{q=1}^{r}x_q\left[2\pi im_q-\sum_{p=1}^{n}a_p(\log|\eta_q^{(p)}|+i\vartheta_q^{(p)})\right]\right\}\frac{du}{u}dX \end{aligned} \tag{41}\]
Wir teilen das Integral über \(u\) in ein solches von \(u=0\) bis \(1\) und eines von \(u=1\) bis \(\infty\), führen im ersteren \(\frac{1}{u}\), \(-x_1\), \(\ldots\), \(-x_r\) als neue Variable ein, wenden die Transformationsformel für \(\vartheta\) \Go{or-eq-395-26}{(26)} an und erhalten nach einer kleinen Rechnung
\[\EqKey{or-eq-404-42}\xi(s;\lambda,\mathfrak{K})=\lambda(|\sqrt{\hat{\varphi}\hat{\delta}}|)g(s;\lambda,\mathfrak{K})+W(\lambda)\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|)g(1-s;\overline{\lambda},\mathfrak{K}'), \tag{42}\]
worin gesetzt ist
\[\EqKey{or-eq-404-43}\begin{aligned} &\frac{g(s;\lambda,\mathfrak{K})}{M(\mathfrak{f})}= \\ &\int\limits_{u=1}^{\infty}\underset{x_q=-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\exp\left\{-\sum_{q=1}^{r}x_q\left[2\pi im_q-\sum_{p=1}^{n}a_p(\log|\eta_p^{(p)}\Sic{82}|+i\vartheta_q^{(p)})\right]\right\}\frac{du}{u}dX \end{aligned} \tag{43}\]
Dieses \(g\) ist offenbar eine ganze Funktion von \(s\); daher ist \(\xi\) und also \(\zeta\) ebenfalls eine ganze Funktion von \(s\). Sodann aber ergibt sich aus \Go{or-eq-404-42}{(42)} die \emph{Funktionalgleichung}
\[\EqKey{or-eq-404-44}\xi(1-s;\overline{\lambda},\mathfrak{K}')=W(\overline{\lambda})\xi(s;\lambda,\mathfrak{K}),\quad\mathfrak{K}\cdot\mathfrak{K}'\text{ die Klasse von }(\hat{\varphi}\hat{\delta})=\mathfrak{f}\mathfrak{d}. \tag{44}\]
Ist nämlich die Thetareihe in \Go{or-eq-404-43}{(43)} nicht identisch Null, so ist nach \Go{or-7-s4}{§ 4}\Sic{83} \(W(\lambda)W(\overline{\lambda})=1\). Ist sie aber Null, so ist auch die transformierte Thetareihe, also auch \(g\) identisch Null, also beide Seiten in \Go{or-eq-404-44}{(44)} identisch in \(s\) gleich Null.

Summieren wir endlich die Gleichungen \Go{or-eq-404-44}{(44)} über alle Klassen \(\mathfrak{K}\), wobei dann auch \(\mathfrak{K}'\) alle Klassen durchläuft, so ergibt sich, wenn wir das schon bekannte Resultat (bei \(\lambda(\hat{\mu})=1\)) hinzunehmen, der folgende Hauptsatz\Fn{Für den Fall, daß \(\lambda\) ein Charakter \(\chi_0\) von \(\mathfrak{Z}_0(\mathfrak{f})\) ist, findet sich die Rechnung schon durchgeführt bei \Sp{Landau}, Über Ideale und Primideale in Idealklassen. (Diese Zeitschrift Bd. II (1918), S. 52--154.)}:

\emph{Die Funktion}
\[\xi(s;\lambda)=\gamma(\lambda)\Gamma(s;\lambda)A^{s}\zeta(s;\lambda)\] \NFolio{HE20}{35}\emph{ist eine ganze Funktion von \(s\) für jeden Charakter}
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu}),\]
\emph{wo nicht gleichzeitig}
\[\lambda(\hat{\mu})v(\hat{\mu})\equiv 1,\chi\text{ der Hauptcharakter }\mon{\mathfrak{f}}.\]

\emph{Ist \(\chi\) überdies ein eigentlicher Restklassencharakter} \(\mkern-8mu\mo{\mathfrak{f}}\), \emph{so genügt \(\xi\) der Funktionalgleichung}
\[\EqKey{or-eq-407-45}\left\{\begin{aligned} \xi(1-s;\overline{\lambda})&=W(\overline{\lambda})\xi(s;\lambda), \\ W(\lambda)&=\frac{(-i)^{\Sigma a_p}}{\sqrt{N(\mathfrak{f})}}\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}. \end{aligned}\right. \tag{45}\]
Da die Funktion \(\xi\), wie aus der Produktdarstellung folgt, nicht identisch verschwindet, so ist \(W(\lambda)\neq 0\), und da nach \Go{or-7-s4}{§ 4}\Sic{84}
\[W(\lambda)\text{ konjugiert imaginär zu }W(\overline{\lambda}),\]
so folgt aus \Go{or-eq-407-45}{(45)}
\[|W(\lambda)|=1.\]

\Head{\SecKey{7-s7}\HeadMark{7-h408}{§ 7. Die asymptotische Verteilung der Charaktere für Primideale}§ 7.\NL Die asymptotische Verteilung der Charaktere für Primideale.}
Auf Grund der Ergebnisse des vorigen Paragraphen läßt sich nun auf die Funktionen \(\zeta(s;\lambda)\) die ganze Theorie fast wörtlich übertragen, welche von Herrn \Sp{Landau} für die \Sp{Dedekind}sche Funktion \(\zeta_K(s)\) sowie für die mit \emph{Klassencharakteren} gebildeten \(\zeta(s;\chi)=L(s,\chi)\) entwickelt worden ist. Eine ausführliche Darstellung findet sich in seiner Schrift \emph{Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale} (bei Teubner, 1918) sowie in der Anm.\(^{3}\)) genannten Abhandlung.

Ich beschränke mich hier darauf, das Schlußresultat anzuführen, welches die Anwendung seiner Methoden auf meine \(\zeta(s;\lambda)\) in der uns interessierenden Richtung liefert:

\(\lambda((\hat{\mu}))\) sei ein beliebiger Klassen- oder Größencharakter der Ideale \(\hat{\mu}\Sic{85}\), nur nicht der Hauptcharakter. Dann gilt
\[\EqKey{or-eq-411-46}\sum_{N(\mathfrak{p})<x}\lambda((\mathfrak{p}))=O(xe^{-c\sqrt{\log x}}). \tag{46}\]
Hierin ist die Summe über die verschiedenen Primideale \(\mathfrak{p}\) zu erstrecken, deren Norm kleiner als \(x\) ist; \(c\) bedeutet eine positive nur vom Charakter \(\lambda\) abhängige Konstante. Für den Hauptcharakter ist, wie schon bekannt,
\[\pi(x)=\sum_{N(\mathfrak{p})<x}1=\int\limits_{2}^{x}\frac{du}{\log u}+O(xe^{-c\sqrt{\log x}}). \tag{47}\]

\NFolio{HE20}{36}Es ist nun meine Absicht, in diesem Paragraphen zu zeigen, daß die Werte der Grundcharaktere \(\lambda((\mathfrak{p}))\) \(\mkern-8mu\mon{\mathfrak{f}}\) auf den \((n-1)\)-dimensionalen Mannigfaltigkeiten \(|\lambda|=1\) überall \emph{gleichmäßig dicht} liegen. Daß sie überall dicht liegen, läßt sich ziemlich einfach mit der in meiner 1. Mitteilung angewandten Methode durch die Divergenz gewisser \Sp{Dirichlet}scher Reihen zeigen, wenn man nur weiß, daß die \(\zeta(s;\lambda)\) im Punkte \(s=1\) stetig und von Null verschieden sind. (Hierzu ist weder die Funktionalgleichung, noch die Fortsetzbarkeit der \(\zeta(s;\lambda)\), soweit sie mit echten Größencharakteren gebildet sind, erforderlich.) Der Nachweis der \emph{gleichmäßig} dichten Verteilung, zu dem mir die üblichen Methoden der analytischen Zahlentheorie allein nicht ausreichten, ist mir inzwischen durch eine andere Wendung auf folgendem Wege gelungen: Es sei jetzt \(\lambda\) ein echter Größencharakter der Ideale \(\mkern-8mu\mon{\mathfrak{f}}\), \(\hat{\varrho}\) eine ganze zu \(\mathfrak{f}\) teilerfremde Zahl. Für jeden echten Idealcharakter
\[\lambda((\hat{\mu}))\chi_0((\hat{\mu}))\]
gilt dann Gl. \Go{or-eq-411-46}{(46)}. Wird nun diese Gleichung mit \(\overline{\chi}_0((\hat{\varrho}))\) multipliziert und über sämtliche Charaktere \(\chi_0\) \(\mkern-8mu\mon{\mathfrak{f}}\) summiert, so ergibt sich auf der linken Seite
\[\sum_{\chi_0}\overline{\chi}_0((\hat{\varrho}))\sum_{N(\mathfrak{p})\leqq x}\lambda((\mathfrak{p}))\chi_0((\mathfrak{p}))=\sum_{N(\mathfrak{p})\leqq x}\lambda((\mathfrak{p}))\sum_{\chi_0}\overline{\chi}_0((\hat{\varrho}))\chi_0((\mathfrak{p})).\]
Die innere Summe über \(\chi_0\) ist aber nur dann von Null verschieden und hat dann den Wert \(h_0(\mathfrak{f})\), wenn \(\mathfrak{p}\) und \((\hat{\varrho})\) zur selben Klasse von \(\mathfrak{J}_0(\mathfrak{f})\) gehören. Ist dies der Fall, so kann man
\[(\mathfrak{p})=(\hat{\pi})\]
setzen, und \(\hat{\pi}\) so wählen, daß
\[\EqKey{or-eq-412-48}\hat{\varrho}\equiv\hat{\pi}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\pi}}{\hat{\varrho}}\text{ total positiv.} \tag{48}\]
Und hierfür ist dann
\[\lambda((\mathfrak{p}))=\lambda((\hat{\pi}))=\lambda(\hat{\pi})\chi_0(\hat{\pi})=\lambda(\hat{\pi})\overline{\chi}_0\Sic{86}(\hat{\varrho}).\]
So ergibt sich:

\emph{Ist \(\lambda(\hat{\alpha})\) ein echter Größencharakter der Zahl \(\hat{\alpha}\) \(\mkern-8mu\mon{\mathfrak{f}}\), und durchläuft \((\hat{\pi})\) alle verschiedenen Primideale mit den Bedingungen} \Go{or-eq-412-48}{(48)} \emph{und \(|N(\hat{\pi})|\leqq x\), so ist}
\[\EqKey{or-eq-413-49}\sum_{\hat{\pi}}\lambda(\hat{\pi})=O(xe^{-c\sqrt{\log x}}). \tag{49}\]

Die Anzahl dieser \(\hat{\pi}\) ist
\[\EqKey{or-eq-414-50}\frac{1}{h_0(\mathfrak{f})}\int\limits_{2}^{x}\frac{du}{\log u}+O(xe^{-c\sqrt{\log x}}). \tag{50}\] \NFolio{HE20}{37}Wir denken uns jetzt diese \(\hat{\pi}\) irgendwie nach wachsender Größe der Normen geordnet und dann entsprechend numeriert
\[\hat{\pi}_1,\hat{\pi}_2,\ldots\]
Aus \Go{or-eq-413-49}{(49)}, \Go{or-eq-414-50}{(50)} folgt dann:

\emph{Für jeden echten Größencharakter} \(\mkern-8mu\mon{\mathfrak{f}}\) \emph{ist}
\[\EqKey{or-eq-415-51}\lim_{N=\infty}\frac{1}{N}\sum_{h=1}^{N}\lambda(\hat{\pi}_h)=0. \tag{51}\]
Wir bedenken nun, daß sich jeder echte Größencharakter \(\mkern-8mu\mon{\mathfrak{f}}\) in der Form
\[\lambda(\hat{\alpha})=e^{2\pi iw(\hat{\alpha})}\]
darstellen läßt, worin \(w(\hat{\alpha})\) eine \(\mkern-8mu\mon{1}\) vollkommen bestimmte reelle (stetige) Funktion der \(n\) konjugierten Größen \(\hat{\alpha}^{(p)}\) ist. Ebenso gestattet \(\lambda(\hat{\alpha})\) eine Darstellung durch \(n-1\) Grundcharaktere
\[\begin{aligned} \lambda_k(\hat{\alpha})&=e^{2\pi iw_k(\hat{\alpha})},\quad(k=1,2,\ldots,n-1) \\ \lambda(\hat{\alpha})&=\lambda_1^{m_1}\cdot\lambda_2^{m_2}\ldots\lambda_{n-1}^{m_{n-1}} \end{aligned}\]
mit ganzen rationalen \(m_1\), \(\ldots\), \(m_{n-1}\).

Die Limes-Gleichung \Go{or-eq-415-51}{(51)} geht daher in folgende über:
\[\lim_{N=\infty}\frac{1}{N}\sum_{h=1}^{N}e^{2\pi i[m_1w_1(\hat{\pi}_h)+m_2w_2(\hat{\pi}_h)+\ldots+m_{n-1}w_{n-1}(\hat{\pi}_h)]}=0\]
gültig für jedes ganze rationale Exponentensystem \(m_1\), \(\ldots\), das nicht aus lauter Nullen besteht.

Nun hat Herr \Sp{Weyl}\Fn{H. \Sp{Weyl}, Über die Gleichverteilung von Zahlen mod Eins. Math. Ann. Bd. 77 (1916), S. 319.} gezeigt, daß das Bestehen dieser Gleichungen die notwendige und hinreichende Bedingung dafür ist, daß im \((n-1)\)-dimensionalen Raume die unendlich vielen Punkte \(P_h\) mit den Koordinaten
\[P_h:(w_1(\hat{\pi}_h),\ldots,w_{n-1}(\hat{\pi}_h))\quad(h=1,2,\ldots)\]
\(\mkern-8mu\mon{1}\) gleichmäßig dicht verteilt liegen.

Daher gilt der Satz: Im Raume von \((n-1)\) Dimensionen sei \(\mathfrak{J}\) ein Gebiet vom Volumen \(\mathfrak{J}\), das dem Einheitswürfel
\[0\leqq x_q\leqq 1\quad(q=1,2,\ldots,n-1)\]
angehört. Sei ferner \(z(N)\) die Anzahl derjenigen \(\hat{\pi}_h\) für \(h=1,\penalty300 2,\penalty300 \ldots,\penalty300 N\), deren zugehörige Punkte \(P_h\) mit den Koordinaten
\[x_q=w_q(\hat{\pi}_h)\quad(q=1,2,\ldots,n-1)\] \NFolio{HE20}{38}dem Bereich \(\mathfrak{J}\) angehören. Dann ist
\[\lim_{N=\infty}\frac{z(N)}{N}=\mathfrak{J}.\]

Berücksichtigt man für \(N\) Formel \Go{or-eq-414-50}{(50)}, so folgt endlich:

\emph{Sei \(\pi_{\mathfrak{J}}(x;\hat{\varrho},\mathfrak{f})\) die Anzahl derjenigen verschiedenen Primideale \((\hat{\pi})\), wofür}
\[\hat{\pi}\equiv\hat{\varrho}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\pi}}{\hat{\varrho}}\text{ total positiv, }\quad|N(\hat{\pi})|\leqq x,\]
\emph{während die Punkte mit den Koordinaten}
\[x_q=w_q(\hat{\pi})\quad(q=1,2,\ldots,n-1)\]
\(\mkern-8mu\mon{1}\) \emph{zu \(\mathfrak{J}\) gehören, so ist}
\[\EqKey{or-eq-420-52}\lim_{x=\infty}\frac{\pi_{\mathfrak{J}}(x,\varrho,\mathfrak{f})}{\frac{x}{\log x}}\Sic{87}=\frac{\mathfrak{J}}{h_0(\mathfrak{f})}. \tag{52}\]

Die Grundcharaktere bestimmen, wie in \Go{or-7-s1}{§ 1} ausgeführt, die \(n\) Zahlen
\[\frac{\hat{\alpha}^{(p)}}{|\sqrt[n]{N(\hat{\alpha})}|}\quad(p=1,2,\ldots,n)\]
eindeutig bis auf Einheiten \(\mkern-8mu\mon{\mathfrak{f}}\) als Faktoren, wenn man noch weiß, daß \(\hat{\alpha}_1\), \(\hat{\alpha}_2\), \(\ldots\), \(\hat{\alpha}_r\)\Sic{88} positiv sind. Verstehen wir unter \(\hat{\alpha}\) eine solche ganze Zahl, daß \((\hat{\alpha})=\mathfrak{a}\)
\[\hat{\alpha}\hat{\varrho}\equiv 1\ModB{\mon{\mathfrak{f}}}\text{ und total positiv,}\]
so sind in der obigen Bezeichnung \(\hat{\alpha}\hat{\pi}\) total positive durch \(\mathfrak{a}\) teilbare Körperzahlen, welche die Zerlegung \(\mathfrak{a}\mathfrak{p}\) (\(\mathfrak{p}\) Primideal) haben. Durch eine Basis \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) des Ideals \(\mathfrak{a}\) lassen sie sich also in der Form
\[\mu=z_1\alpha_1+z_2\alpha_2+\ldots+\alpha_nz_n\]
darstellen und die Zahlen
\[\frac{\mu^{(p)}}{|\sqrt[n]{N(\mu)}|}\quad(p=1,2,\ldots,n)\]
legen die Verhältnisse der rationalen ganzen Zahlen \(z_1\), \(\ldots\), \(z_n\) eindeutig fest. Die primitive ganzzahlige Form in \(n\) Variabeln
\[\frac{1}{N(\mathfrak{a})}\prod_{p=1}^{n}(\alpha_1^{(p)}z_1+\alpha_2^{(p)}z_2+\ldots+\alpha_n^{(p)}z_n)=F(z_1,\ldots,z_n)\]
stellt daher unendlich viele positive Primzahlen dar, auch wenn man für die Verhältnisse der ganzen rationalen Variabeln \(z\) einen beliebig kleinen Spielraum vorschreibt.

Wie sich die genaueren Sätze aus der Sprache der Idealtheorie in die der rationalen Formentheorie übersetzen lassen, soll im nächsten Paragraphen \NFolio{HE20}{39}am Beispiel der quadratischen Körper erörtert werden. Das Ergebnis wird sich sehr einfach durch die Begriffe der \Sp{Klein-Cayley}schen Winkelmaßbestimmung ausdrücken.

\Head{\SecKey{7-s8}\HeadMark{7-h423}{§ 8. Lineare Formen in quadratischen Körpern}§ 8.\NL Lineare Formen in quadratischen Körpern.}
Wir betrachten in diesem Paragraphen binäre lineare Formen
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2.\]
Die Koeffizienten \(\hat{\alpha}\) sollen ganze ideale Zahlen aus einer bestimmten Klasse \(\mathfrak{K}\) eines \emph{quadratischen Körpers \(k\)} sein, die Variabeln \(x\) durchlaufen unabhängig alle \emph{rationalen ganzen} Zahlen. \(L\) stellt --- die Beschränkung auf diese \(x\)-Werte soll als selbstverständlich nicht mehr hervorgehoben werden --- nur Zahlen der Klasse \(\mathfrak{K}\) dar. Wir setzen weiter voraus, daß \(L=0\) nur für \(x_1=x_2=0\) und die Koeffizienten ohne gemeinschaftlichen Teiler. Eine Form mit diesen Eigenschaften heiße \emph{primitive Form aus \(\mathfrak{K}\)}.

Wir wollen zeigen:

Zu jeder primitiven Form \(L(x)\) aus \(\mathfrak{K}\) gibt es eine ganze rationale Zahl \(Q\) und eine ganze ideale Zahl \(\hat{\varrho}\) aus \(\mathfrak{K}\), derart, daß alle und nur die ganzen Zahlen \(\hat{\omega}\) durch \(L\) dargestellt werden, wofür mit irgendeinem ganzen rationalen \(r\)
\[\hat{\omega}\equiv r\hat{\varrho}\ModB{\mon{Q}}\]
gilt.

\(\hat{\varrho}\) ist im übrigen prim zu \(Q\), und \(Q\) bestimmt sich aus der Idealgleichung
\[\EqKey{or-eq-427-53}(Q\sqrt{d})=(\hat{\alpha}_1\hat{\alpha}_2'-\hat{\alpha}_2\hat{\alpha}_1'). \tag{53}\]

Sei \(\hat{\omega}_1\), \(\hat{\omega}_2\) eine Basis für die Zahlen aus \(\mathfrak{K}\). Es gibt dann ganze rationale \(a_{ik}\), wofür
\[\hat{\alpha}_i=a_{i1}\hat{\omega}_1+a_{i2}\hat{\omega}_2\quad(i=1,2)\]
und hierbei ist, weil nach Voraussetzung der Quotient von \(\hat{\alpha}_1\), \(\hat{\alpha}_2\) nicht rational, die Determinante
\[Q=\begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix}\neq 0. \tag{54}\]
Da die Determinante der \(\omega\Sic{89}\) als Ideal \(=(\sqrt{d})\) ist, so besteht für dieses \(Q\) die Gl. \Go{or-eq-427-53}{(53)}.

Ist \(\hat{\mu}\) eine beliebige ganze Zahl aus \(\mathfrak{K}\), so ist \(Q\hat{\mu}\) durch \(L\) darstellbar.

Denn \(\hat{\mu}=\frac{x_1\hat{\alpha}_1+x_2\hat{\alpha}_2}{Q}\) mit ganzen rationalen \(x\), wie sich durch Ausrechnung ergibt.

\NFolio{HE20}{40}Daraus folgt: Ist \(\hat{\mu}\) durch \(L\) darstellbar und \(r\) beliebig ganz rational, so sind auch alle Zahlen \(\hat{\omega}\) darstellbar, wofür
\[\hat{\omega}\equiv r\hat{\mu}\ModB{\mon{Q}}.\]
Denn ist \(\hat{\mu}=L(x)\), so ist \(r\hat{\mu}=L(rx)\); nach dem Vorangehenden ist \(\hat{\omega}-L(rx)\) als Multiplum von \(Q\) durch \(L\) darstellbar, etwa gleich \(L(y)\), daher \(\hat{\omega}=L(rx+y)\).

\(L\) ist fähig, auch solche Zahlen \(\hat{\varrho}\) darzustellen, welche mit \(Q\) keinen rationalen Teiler gemein haben. Wir haben dazu nur die ganzen rationalen Zahlen \(u_1\), \(u_2\) so zu bestimmen, daß
\[\hat{\varrho}=u_1\hat{\alpha}_1+u_2\hat{\alpha}_2=(u_1a_{11}+u_2a_{21})\hat{\omega}_1+(u_1a_{12}+u_2a_{22})\hat{\omega}_2\]
und hierin die drei Zahlen
\[\EqKey{or-eq-432-55}Q\text{ und }U_i=u_1a_{1i}+u_2a_{2i}\quad(i=1,2) \tag{55}\]
ohne gemeinschaftlichen Teiler sind. Diese Bestimmung ist möglich. Denn ist \(p\) irgendeine in \(Q\) genau zur \(m\)-ten Potenz (\(m>0\)) aufgehende Primzahl, so muß mindestens eine der vier Größen \(a_{ik}\) zu \(p\) prim sein, weil sonst \(p\) in \(\hat{\alpha}_1\) und \(\hat{\alpha}_2\) aufginge. Ist etwa \(a_{11}\) zu \(p\) prim, so wähle man
\[u_1\equiv 1\ModB{\mon{p^{m}}},\quad u_2\equiv 0(p^{m}).\]
Die so resultierenden Größen \(U\) haben dann mit \(p\) keinen gemeinschaftlichen Teiler. Verfährt man analog in bezug auf die übrigen Primfaktoren von \(Q\), so erhält man eine Reihe von Kongruenzen für \(u_1\), \(u_2\) nach den übrigen \(p\), deren simultane Befriedigung Gewähr leistet, daß die damit gebildeten \(U_1\), \(U_2\) einen gemeinschaftlichen Teiler haben, der durch keines der \(p\) teilbar, also zu \(Q\) prim ist.

Es sei nun \(\hat{\varrho}\) eine so durch \(L\) dargestellte Zahl. Dann gibt es ein ganzes rationales \(r_1\) mit
\[\hat{\alpha}_1\equiv r_1\hat{\varrho}\ModB{\mon{Q}}.\]
Diese Kongruenz ist identisch mit folgenden beiden:
\[\EqKey{or-eq-433-56}\begin{aligned} a_{11}&\equiv r_1U_1 \\ a_{12}&\equiv r_1U_2 \end{aligned}\ModB{\mon{Q}}. \tag{56}\]
Um \(r_1\) zu finden, nehme man \(N_1\), \(N_2\), \(N\) so als ganze rationale Zahlen, daß
\[\EqKey{or-eq-433-57}N_1U_1+N_2U_2+NQ=1, \tag{57}\]
was wegen \((U_1,U_2,Q)=1\) möglich ist. Aus \Go{or-eq-433-56}{(56)} folgt dann
\[r_1\equiv N_1a_{11}+N_2a_{12}\ModB{\mon{Q}}.\]
Wählt man dann \(r_1\) irgendwie gemäß dieser Kongruenz, so folgt wegen \Go{or-eq-432-55}{(55)}, \Go{or-eq-433-57}{(57)}
\NFolio{HE20}{41}\[\begin{aligned} r_1U_1&\equiv N_1U_1a_{11}+N_2U_1a_{12}\equiv(1-N_2U_2)a_{11}+N_2U_1a_{12} \\ &\equiv a_{11}+N_2(U_1a_{11}\Sic{90}-U_2a_{11})\equiv a_{11}\ModB{\mon{Q}}, \end{aligned}\]
und analog die zweite Kongruenz \Go{or-eq-433-56}{(56)}.

Ebenso gibt es ein ganzes rationales \(r_2\) mit
\[\hat{\alpha}_2\equiv r_2\hat{\varrho}\ModB{\mon{Q}}. \tag{58}\]

Daher ist jede Zahl \(L(x)\) kongruent dem Produkt von \(\hat{\varrho}\) und einer ganzen rationalen Zahl \(\mkern-8mu\ModB{\mon{Q}}\) und da \(\hat{\varrho}\) selbst durch \(L\) darstellbar, ist jede derartige Zahl auch umgekehrt wirklich durch \(L\) darstellbar. Der ausgesprochene Satz ist damit vollständig bewiesen; \(\hat{\varrho}\) ist offenbar auch prim zu \(Q\), da \(L\) primitiv ist.

Die Umkehrung ist leicht zu beweisen:

Wenn \(Q\) ganz rational, \(\hat{\varrho}\) eine ganze zu \(Q\) teilerfremde Zahl einer Klasse \(\mathfrak{K}\), so ist die Gesamtheit der ganzen \(\hat{\omega}\) aus \(\mathfrak{K}\), welche für irgendein ganzes rationales \(r\) eine Kongruenz
\[\hat{\omega}\equiv r\hat{\varrho}\ModB{\mon{Q}}\]
erfüllen, identisch mit denjenigen Zahlen, welche durch eine gewisse primitive lineare Form aus \(\mathfrak{K}\) dargestellt werden.

Die Zahlen \(\hat{\omega}\) bilden nämlich offenbar einen Modul. Er besitzt daher nach bekannten Sätzen eine Basis \(\hat{\alpha}_1\), \(\hat{\alpha}_2\), d. h. seine sämtlichen Zahlen und nur diese erhält man mit ganzen rationalen \(x_1\), \(x_2\) durch
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2.\]

Hierbei sind \(\hat{\alpha}_1\), \(\hat{\alpha}_2\) prim zueinander, weil die dargestellten Zahlen \(\hat{\omega}\) nach ihrer Definition keinen gemeinschaftlichen Teiler haben.

Jede Form \(L(x)\) gibt nun Anlaß zu einer \emph{quadratischen Form} mit ganzen rationalen Koeffizienten und der Determinante \(\pm Q^{2}d\). Es sei nämlich \(\hat{\omega}\) irgendeine mit rationalem \(x\) durch \(L\) darstellbare Zahl. Der Ausdruck
\[\EqKey{or-eq-440-59}F(x)=\left(\frac{\hat{\omega}}{|\hat{\omega}|}\frac{\hat{\omega}'}{|\hat{\omega}'|}\right)^{-1}(\hat{\alpha}_1x_1+\hat{\alpha}_2x_2)(\hat{\alpha}_1'x_1+\hat{\alpha}_2'x_2)=ax_1^{2}+bx_1x_2+cx_2^{2} \tag{59}\]
ist dann eine primitive quadratische Form mit ganzen rationalen Koeffizienten. Um das einzusehen, müssen wir den Fall reeller und imaginärer Körper trennen.

a) Ist der Körper \(k\) imaginär, so ist die Einführung der \(\omega\Sic{91}\) überflüssig, da der erste Faktor in \(F\) offenbar stets den Wert \(+1\) hat.

Die Koeffizienten von \(F\) sind
\[\EqKey{or-eq-442-60}a=\hat{\alpha}_1\overline{\hat{\alpha}}_1,\quad b=\hat{\alpha}_1\overline{\hat{\alpha}}_2+\hat{\alpha}_2\overline{\hat{\alpha}}_1,\quad c=\hat{\alpha}_2\overline{\hat{\alpha}}_2. \tag{60}\]
Sie sind ganz, weil die \(\hat{\alpha}\) ganz sind, und rational, weil
\[\hat{\alpha}\overline{\hat{\alpha}}=|N(\hat{\alpha})|.\] \NFolio{HE20}{42}Endlich sind \(a\), \(b\), \(c\) ohne gemeinsamen Teiler, weil \(L\) primitiv ist. Die Diskriminante von \(F\) ist
\[b^{2}-4ac=(\hat{\alpha}_1\overline{\hat{\alpha}}_2-\hat{\alpha}_2\overline{\hat{\alpha}}_1)^{2}<0\]
und \(a\), \(c>0\).

b) Ist \(k\) reell, so ist nach Definition der idealen Zahlen
\[\frac{\hat{\omega}}{|\hat{\omega}|}\quad\text{und}\quad\frac{\hat{\omega}'}{|\hat{\omega}'|}\]
eine Einheitswurzel. Die Koeffizienten von \(F\) sind
\[\begin{aligned} a&=\frac{\hat{\alpha}_1}{\hat{\omega}}\frac{\hat{\alpha}_1'}{\hat{\omega}'}\cdot|\hat{\omega}\hat{\omega}'|, \\ b&=\left(\frac{\hat{\alpha}_1}{\hat{\omega}}\frac{\hat{\alpha}_2'}{\hat{\omega}'}+\frac{\hat{\alpha}_2}{\hat{\omega}}\frac{\hat{\alpha}_1'}{\hat{\omega}'}\right)|\hat{\omega}\hat{\omega}'|, \\ c&=\frac{\hat{\alpha}_2}{\hat{\omega}}\cdot\frac{\hat{\alpha}_2'}{\hat{\omega}'}|\hat{\omega}\hat{\omega}'|. \end{aligned}\]
Da
\[|\hat{\omega}\hat{\omega}'|=|N(\hat{\omega})|\]
rational und die \(\frac{\hat{\alpha}_i}{\hat{\omega}}\) Körperzahlen, so sind die \(a\), \(b\), \(c\) rational und, wie oben, ganz und ohne gemeinsamen Teiler. Die Diskriminante \(b^{2}-4ac\) ist positiv und als Ideal
\[(b^{2}-4ac)=(\hat{\alpha}_1\hat{\alpha}_2'-\hat{\alpha}_2\hat{\alpha}_1')^{2}=(Q^{2}d).\]
Umgekehrt gibt es zu jeder primitiven ganzzahligen Form \(F\) mit der Diskriminante \(b^{2}-4ac=\pm Q^{2}d\) eine Form \(L\) und ein \(\hat{\omega}\), so daß \Go{or-eq-440-59}{(59)} besteht, wenn noch \(a>0\), falls \(b^{2}-4ac<0\).

a) Sei \(b^{2}-4ac=-Q^{2}d<0\), \(a>0\). Zur Bestimmung der \(\hat{\alpha}\) dient \Go{or-eq-442-60}{(60)}, woraus sich ergibt
\[\hat{\alpha}_1\hat{\alpha}_2\Sic{92}=\frac{b+Q\sqrt{-d}}{2},\quad\overline{\hat{\alpha}}_1\hat{\alpha}_2=\frac{b-Q\sqrt{-d}}{2}\]
(\(\sqrt{-d}\) hat beide Male dieselbe Bedeutung). Es sei nun \(\hat{\tau}\) eine solche ideale Zahl, daß
\[(\hat{\tau})=\left(\frac{b+Q\sqrt{-d}}{2},c\right).\]
Es ist dann
\[\begin{aligned} (\hat{\tau}\overline{\hat{\tau}})&=\left(\frac{b+Q\sqrt{-d}}{2},c\right)\left(\frac{b-Q\sqrt{-d}}{2},c\right)=\left(\frac{b^{2}+Q^{2}d}{4},c\frac{b+Q\sqrt{-d}}{2},c\frac{b-Q\sqrt{-d}}{2},c^{2}\right) \\ &=(c)\left(a,\frac{b+Q\sqrt{-d}}{2},\frac{b-Q\sqrt{-d}}{2},c\right). \end{aligned}\]
Der letzte Idealfaktor ist aber \(1\), da er die teilerfremden Zahlen \(a\), \(b\), \(c\) enthält. Also
\[(\hat{\tau}\overline{\hat{\tau}})=(c)\] \NFolio{HE20}{43}und daher
\[\hat{\tau}\overline{\hat{\tau}}=c,\]
weil \(c>0\). Die so bestimmten Zahlen
\[\hat{\alpha}_1=\frac{b+Q\sqrt{-d}}{2\hat{\tau}},\quad\hat{\alpha}_2=\frac{c}{\hat{\tau}}=\overline{\hat{\tau}}\]
sind daher ganze teilerfremde Zahlen und erzeugen eine Form \(L\) mit den behaupteten Eigenschaften.

b) \(k\) sei reell. Wir setzen wieder
\[(\hat{\tau})=\left(\frac{b+Q\sqrt{d}}{2},c\right),\]
also
\[(\hat{\tau}\hat{\tau}')=(c).\]
Hier können wir aber nur schließen
\[|\hat{\tau}\hat{\tau}'|=|N(\hat{\tau})|=|c|.\]
Also
\[\hat{\tau}\hat{\tau}'=\zeta^{-1}c,\]
wo \(\zeta\) eine Einheitswurzel. Setzen wir wieder
\[\hat{\alpha}_1=\frac{b+Q\sqrt{d}}{2\hat{\tau}},\quad\hat{\alpha}_2=\frac{c}{\hat{\tau}},\]
so ist
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\]
eine primitive ganzzahlige Form und das Produkt von \(L\) und der Konjugierten ist eine quadratische Form mit den Koeffizienten
\[\zeta a,\quad\zeta b,\quad\zeta c.\]
Ist \(c>0\), so setzen wir
\[\hat{\omega}=\hat{\alpha}_2;\]
ist \(c<0\), so setzen wir
\[\hat{\omega}=\hat{\alpha}_2\sqrt{d}.\]
In beiden Fällen ist
\[\frac{\hat{\omega}\hat{\omega}'}{|\hat{\omega}\hat{\omega}'|}=\operatorname{sgn}c\cdot\frac{\hat{\alpha}_2\hat{\alpha}_2'}{|\hat{\alpha}_2\hat{\alpha}_2'|}=\zeta,\]
also besteht mit diesem \(\hat{\omega}\), \(\hat{\alpha}\) die Gleichung \Go{or-eq-440-59}{(59)}.

Durch verschiedene Wahl der \(\hat{\omega}\) enthält\Sic{93} man bei demselben \(L\) offenbar nur zwei verschiedene Formen \(F\), diese unterscheiden sich im Vorzeichen.

\Head{\SecKey{7-s9}\HeadMark{7-h447}{§ 9. Imaginäre quadratische Körper}§ 9.\NL Imaginäre quadratische Körper.}
Im imaginären quadratischen Körper der Diskriminante \(-d\) gibt es nur endlich viele Einheiten \(\mkern-8mu\mon{\mathfrak{f}}\), ihre Anzahl \(g\) ist im allgemeinen \(=1\).

\NFolio{HE20}{44}Jeder Zahlcharakter \(\mkern-8mu\mon{\mathfrak{f}}\) hat die Form
\[\lambda^{a}(\hat{\mu})=\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{ga}\quad(a=\pm 1,\pm 2,\ldots).\]
Die Zetafunktionen sind
\[\zeta(s;\lambda^{a}\chi)=\frac{1}{g'}\sum_{\hat{\mu}}\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{ga}\frac{\chi((\hat{\mu}))}{|N(\hat{\mu})|^{s}},\]
worin jetzt \(\hat{\mu}\) sämtliche ganzen, dem Körper zugeordneten idealen Zahlen außer Null durchläuft. (Jedes Ideal \((\hat{\mu})\) kommt in der Summe dann ja \(g'\)-mal vor, wenn \(g'\) die Anzahl aller Einheiten in \(k\) ist.) Der \(\Gamma\)-Faktor in der Funktionalgleichung ist
\[\Gamma(s;\lambda^{a}\chi)=\Gamma\left(s+\frac{|ga|}{2}\right);\quad\gamma(\lambda)=1,\quad A=\frac{1}{2\pi}|\sqrt{dN(\mathfrak{f})}|.\]

Die Summen über die einzelnen Klassen \(\zeta(s;\lambda,\mathfrak{K})\) sind in einem andern Zusammenhang zuerst bei Herrn \Sp{Herglotz}\Fn{\Sp{Herglotz}, Über die analytische Fortsetzung gewisser \Sp{Dirichlet}scher Reihen, Math. Ann. 61 (1905), S. 551--560.} aufgetreten, sodann besonders mit Rücksicht auf ihre Funktionalgleichung erst von Herrn \Sp{Epstein}\Fn{P. \Sp{Epstein}, Zur Theorie allgemeiner Zetafunktionen II, Math. Ann. 63 (1906), S. 205--216.} behandelt worden, der auch eine Verallgemeinerung auf mehrere Variable gibt. An beiden Stellen bleibt übrigens die im vorhergehenden entwickelte zahlentheoretische Bedeutung dieser Funktionen unbemerkt. Nun sei \(F\) eine positiv definite ganzzahlige primitive quadratische Form mit der Diskriminante \(-Q^{2}d\). Nach \Go{or-7-s7}{§ 7}\Sic{94} gibt es im Körper \(k(\sqrt{-d})\) eine Klasse \(\mathfrak{K}\) und eine primitive lineare Form aus \(\mathfrak{K}\),
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2,\]
derart, daß
\[L(x)\cdot\overline{L}(x)=(\hat{\alpha}_1x_1+\hat{\alpha}_2x_2)(\overline{\hat{\alpha}}_1x_1+\overline{\hat{\alpha}}_2x_2)=ax_1^{2}+bx_1x_2+cx_2^{2}=F(x_1,x_2).\]

Wie weit die \(\hat{\alpha}\) durch \(F\) bestimmt sind, kommt weiter nicht in Betracht. Ferner existiert ein ganzes (zu \(Q\) teilerfremdes) \(\hat{\varrho}\) aus \(\mathfrak{K}\), derart daß \emph{durch die quadratische Form \(F\) alle und nur die ganzen rationalen \(n\) dargestellt werden, wofür}
\[\begin{aligned} n&=N(\hat{\mu}) \\ \hat{\mu}&\equiv r\hat{\varrho}\ModB{\mon{Q}} \end{aligned}\]
\emph{mit irgendeinem ganzen rationalen \(r\). Jedes Wertepaar \(x_1\), \(x_2\) mit \(F(x_1,x_2)=n\) führt eindeutig zu einem \(\hat{\mu}\) dieser Art und umgekehrt.}

Ist \(\hat{\mu}=L(x)\), \(\hat{\nu}=L(y)\), und sind \(\hat{\mu}\) und \(\hat{\nu}\) assoziiert, so nennen wir auch die beiden rationalen Zahlenpaare \(x_1\), \(x_2\) und \(y_1\), \(y_2\) assoziiert.

Wir denken uns jetzt in der Ebene \(x_1\), \(x_2\) als rechtwinkelige \Sp{Cartesi}sche Koordinaten und konstruieren sodann das Gitter aller Punkte mit \NFolio{HE20}{45}ganzzahligen \(x_1\), \(x_2\). Jedem Gitterpunkt entspricht genau ein \(\hat{\mu}=L(x)\) und umgekehrt. Wir sprechen vom „Punkte \(\hat{\mu}\)“ und übertragen die auf die Zahlen \(\hat{\mu}\) bezüglichen Termini einfach auf die Punkte \(\hat{\mu}\).

Sei jetzt
\[\lambda(\hat{\mu})=\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{g}=e^{2\pi iw(\hat{\mu})}\]
der Grundcharakter \(\mkern-8mu\mon{Q}\). Diese Funktionen \(\lambda(\hat{\mu})\) und \(w(\hat{\mu})\) sind Funktionen des Ortes in der \(x_1\)- \(x_2\)-Ebene; sie haben den gleichen Wert für alle Punkte, welche derselben vom Nullpunkt aus gezogenen Halbgeraden angehören, denn für jedes positive \(A\Sic{95}\) ist
\[\lambda(t\hat{\mu})=\lambda(\hat{\mu}).\]
Unter diesen Halbgeraden gibt es \(g\) verschiedene (und nicht mehr), denen der Wert \(\lambda=1\) zukommt, d. h. \(w=0\) oder einer ganzen rationalen Zahl. Wir verabreden, den Punkten derjenigen Halbgeraden, welche\Sic{96} reelle posisitive\Sic{97} \(\hat{\mu}\)-Werte entsprechen, den Wert \(w=0\) zuzuordnen, diese Halbgerade heiße die Null-Linie. Den \(g-1\) zur Null-Linie \(\mkern-8mu\mon{Q}\) assoziierten Halbgeraden, welche auch \(\lambda=1\) haben, ordnen sich dann in bestimmter Weise die Werte \(w=1,\penalty300 2,\penalty300 \ldots,\penalty300 g-1\) zu, derart, daß \(w(\hat{\mu})\) eine eindeutige und stetige Funktion des Ortes in der längs der Null-Linie aufgeschnittenen \(x_1\)- \(x_2\)-Ebene ist, deren Werte an den beiden Ufern des Schnittes um \(g\) differieren.

Zwei vom Nullpunkt durch \(\hat{\mu}\) und \(\hat{\nu}\) gezogenen Halbgeraden kommt dann eine bestimmte Zahl \(w(\hat{\mu})-w(\hat{\nu})\) zu, und diese Differenz ist nichts anderes als der (im allgemeinen) \emph{Nicht-Euklidische Winkel}, welchen diese Halbgeraden in einer auf die Form \(F(x_1,x_2)\) gegründeten \Sp{Cayley-Klein}schen Maßbestimmung miteinander bilden. Im Sinne der projektiven Geometrie definiert nämlich \(F=0\) ein Paar konjugiert imaginärer Punkte auf der unendlich fernen Geraden \(x_3=0\), also einen ausgearteten Kegelschnitt. Der Winkel zweier vom Nullpunkt durch die beiden Punkte \(x_1\), \(x_2\) und \(y_1\), \(y_2\) gezogenen Halbgeraden in der entsprechenden auf \(F\) gegründeten (parabolischen) Maßbestimmung ist bekanntlich
\[\begin{aligned} &\frac{c}{i}\log\left(\frac{\hat{\alpha}_1x_1+\hat{\alpha}_2x_2}{\overline{\hat{\alpha}}_1x_1+\overline{\hat{\alpha}}_2x_2}\cdot\frac{\overline{\hat{\alpha}}_1y_1+\overline{\hat{\alpha}}_2y_2}{\hat{\alpha}_1y_1+\hat{\alpha}_2y_2}\right)=\frac{c}{i}\log\left(\frac{\hat{\mu}}{\overline{\hat{\mu}}}:\frac{\hat{\nu}}{\overline{\hat{\nu}}}\right)=\frac{2c}{gi}\log\left\{\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{g}:\left(\frac{\hat{\nu}}{|\hat{\nu}|}\right)^{g}\right\} \\ &=\frac{2c}{gi}(w(\hat{\mu})-w(\hat{\nu}))\cdot 2\pi i=\frac{4\pi c}{g}(w(\hat{\mu})-w(\hat{\nu})). \end{aligned}\]
Wird der reelle Proportionalitätsfaktor \(c=\frac{g}{4\pi}\) gesetzt, so haben wir als Winkelmaß gerade \(w(\hat{\mu})-w(\hat{\nu})\), es bedeutet, daß der Vollwinkel die Maßzahl \(g\) erhält.

Wir nehmen jetzt zwei beliebige vom Nullpunkt ausgehende Halbgeraden, welche einen N.-E.-Winkel \(\vartheta<1\) miteinander bilden. Der \NFolio{HE20}{46}Winkelraum werde \(J\) genannt. Er enthält keine zwei \(\mkern-8mu\mon{Q}\) assoziierten Punkte. Die Aussage: \(\hat{\mu}\) liegt in \(J\), ist also gleichbedeutend damit, daß \(w(\hat{\mu})\) einem gewissen Intervall von der Größe \(\vartheta\) angehört. Der Satz von \Go{or-7-s6}{§ 6}\Sic{98} Gleichung (52) lautet daher in diesem Fall:

\emph{Durchläuft}
\[\hat{\pi}=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\]
\emph{sämtliche Primzahlen, wofür \(\hat{\pi}\) dem Bereich \(J\) von der Größe \(\vartheta<1\) angehört und}
\[\hat{\pi}\equiv\hat{\varrho}\ModB{\mon{Q}},\quad N(\hat{\pi})\leqq t,\]
\emph{so ist für die Anzahl \(z(t;\hat{\varrho},Q)\) dieser \(\hat{\pi}\)}
\[\lim_{t=\infty}\frac{z(t;\hat{\varrho},Q)}{\frac{t}{\log t}}=\frac{\vartheta}{hQ}\Sic{99}.\]

Ist weiter \(r_1\), \(r_2\), \(\ldots\), \(r_m\) ein vollständiges reduziertes Restsystem rationaler Zahlen \(\mkern-8mu\mon{Q}\) \((m=\varphi(Q))\), so ist daher die Anzahl aller \(\hat{\pi}\), wofür bei irgendeinem \(k\)
\[\hat{\pi}\equiv\hat{\varrho}r_k\ModB{\mon{Q}},\quad N(\hat{\pi})\leqq t\]
und \(\hat{\pi}\) in \(J\) gelegen, asymptotisch \(=\frac{\vartheta\cdot\varphi(Q)}{h(Q)}\frac{t}{\log t}\). Alle und nur diese Primzahlen werden durch die lineare Form \(L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\) dargestellt (abgesehen von den endlich vielen in \(Q\) aufgehenden Primzahlen). Ihre Normen und nur diese liefern die Primzahlen \(p\), welche durch \(F(x_1,x_2)\) dargestellt werden und dabei kommt jede dieser Primzahlen \(p\) möglicherweise bei mehreren \(x_1\), \(x_2\) in Frage. Somit ergibt sich schließlich:

\emph{Die Anzahl der \((x_1,x_2)\), welche dem Winkelraum \(J\) von der Größe \(\vartheta\) angehören und wofür die quadratische Form}
\[F(x_1,x_2)=\text{\emph{Primzahl}}\leqq t,\]
\emph{ist asymptotisch gleich}
\[\vartheta\frac{\varphi(Q)}{h(Q)}\frac{t}{\log t}.\]
Der Winkel \(\vartheta\) ist dabei in der oben angegebenen allein durch die Form \(F\) bestimmten Nicht-Euklidischen Art zu messen. In der obigen Formulierung ist der Satz ersichtlich auch für beliebige Winkelräume kleiner als der Vollwinkel richtig.

Folglich ist die Anzahl der Primzahlpunkte \(\hat{\pi}\), wofür bei festem \(k_1\), \(k_2\), \(\vartheta_1\), \(\vartheta_2\)
\[\begin{aligned} \vartheta_1&\leqq w(\hat{\pi})\leqq\vartheta_2, \\ k_1t&\leqq N(\hat{\pi})\leqq k_2t \end{aligned}\] \NFolio{HE20}{47}asymptotisch gleich
\[\EqKey{or-eq-460-61}(\vartheta_2-\vartheta_1)(k_2-k_1)\frac{\varphi(Q)}{h(Q)}\frac{t}{\log t}. \tag{61}\]
Dabei ist \((\vartheta_2-\vartheta_1)(k_2-k_1)\) der Nicht-Euklidische (mit Bezug auf \(F\)) gemessene Flächeninhalt des Gebietes
\[\EqKey{or-eq-460-62}\left\{\begin{aligned} \vartheta_1&\leqq w(\hat{\alpha}_1x_1+\hat{\alpha}_2x_2)\leqq\vartheta_2, \\ k_1&\leqq F(x_1,x_2)\leqq k_2, \end{aligned}\right. \tag{62}\]
der wiederum gleich
\[\frac{|g\sqrt{D}|}{2\pi}\int\int dx_1dx_2,\]
erstreckt über das Gebiet \Go{or-eq-460-62}{(62)}, ist.

Nach bekannten Prinzipien gilt daher eine zu \Go{or-eq-460-61}{(61)} analoge Formel für ein \emph{beliebig gestaltetes} Gebiet. Wir sprechen sie so aus:

Sei \(V\) ein endliches zweidimensionales Gebiet der \(x_1\)- \(x_2\)-Ebene, dessen Euklidischer Flächeninhalt auch mit \(V\) bezeichnet werde. \(V_t\) bedeute das entsprechende, durch Streckung vom Nullpunkt im Verhältnis \(1:t\) entstehende Gebiet. \emph{Die Anzahl \(\pi(t)\) der Punkte \(x_1\), \(x_2\) aus \(V_t\), wofür \(F(x_1,x_2)\) eine Primzahl, ist dann asymptotisch}
\[\pi(t)\sim V\cdot\frac{t^{2}}{\log t^{2}}\cdot\frac{g|\sqrt{D}|}{2\pi}\frac{\varphi(Q)}{h(Q)}.\]
Die Anzahl \emph{aller} Gitterpunkte in \(V_t\) sei \(z(t)\). Hierfür ist
\[z(t)\sim V\cdot t^{2}.\]
Schließlich also
\[\lim_{t=\infty}\frac{\pi(t)}{\frac{z(t)}{\log z(t)}}=\frac{g|\sqrt{D}|}{2\pi}\frac{\varphi(Q)}{h(Q)}. \tag{63}\]
Die Konstante rechts läßt sich unter Einsetzen von \(h(Q)\) in die Form setzen:
\[\frac{1}{\varkappa h}\cdot\frac{1}{\prod\limits_{q/Q}\left\{1-\left(\frac{-d}{q}\right)\frac{1}{q}\right\}}.\]
Hier ist \(\varkappa\cdot h\) der Koeffizient von \(\frac{1}{s-1}\) in der Entwicklung der Zetafunktion des Körpers, also unabhängig von \(Q\). Das Produkt ist über die verschiedenen rationalen Primzahlen \(q\) zu erstrecken, welche in \(Q\) aufgehen.

Wir wollen noch die Anzahl der Primzahlen untersuchen, welche durch die quadratische Form dargestellt werden, wenn \(x_1\), \(x_2\) nur die Zahlen gewisser arithmetischer Reihen durchlaufen.

Sei \(k\) eine ganze rationale Zahl,
\[\hat{\sigma}=m_1\hat{\alpha}_1+m_2\hat{\alpha}_2=L(m_1,m_2)\] \NFolio{HE20}{48}eine durch \(L\) darstellbare Zahl; wir betrachten die Zahlen, die für ganzes \(x_1\), \(x_2\) durch
\[\hat{\mu}=L(kx_1+m_1,kx_2+m_2)\]
dargestellt werden. Nach dem Vorhergehenden sind es diejenigen Zahlen, wofür
\[\frac{\hat{\mu}-\hat{\sigma}}{k}\text{ durch }L\text{ darstellbar,} \tag{64}\]
d. h.
\[\EqKey{or-eq-464-65}\hat{\mu}\equiv\hat{\sigma}+kr\hat{\varrho}\ModB{\mon{kQ}} \tag{65}\]
mit irgendeinem ganzen rationalen \(r\). Bei festem \(r\), \(\hat{\sigma}\) haben die durch \Go{or-eq-464-65}{(65)} definierten \(\hat{\mu}\) entweder einen gemeinschaftlichen Teiler --- dieser geht alsdann in \(kQ\) auf --- oder das ist nicht der Fall, und dann kommen nach \Go{or-7-s6}{§ 6}\Sic{100} unter den \(\hat{\mu}\) auch unendlich viele Primzahlen vor. Damit dies der Fall, ist notwendig und hinreichend, daß
\[\left\{\begin{gathered} \hat{\sigma}\text{ prim zu }k,\quad s+kr\text{ prim zu }Q, \\ \text{wobei }\sigma\Sic{101}\equiv s\hat{\varrho}\ModB{\mon{Q}}. \end{gathered}\right. \tag{66}\]
Wir nehmen an, diese Bedingungen seien für ein \(r\) erfüllt. Durch elementare Betrachtungen findet man, daß dann die Anzahl \emph{aller} \(\mkern-8mu\mon{Q}\) inkongruenten \(r\), wofür \(s+kr\) prim zu \(Q\), gleich
\[\EqKey{or-eq-464-67}Q\prod_{\substack{p/Q \\ p,k=1}}\Sic{102}\left(1-\frac{1}{p}\right). \tag{67}\]
\(p\) durchläuft alle Primteiler von \(Q\), die nicht in \(k\) aufgehen. Gibt es unter den Zahlen \(\hat{\mu}\) solche, die zu \(kQ\) prim sind, was wir ja voraussetzen, so können wir von vornherein \(\hat{\sigma}\) gleich einer solchen Zahl nehmen; die Gesamtheit der alsdann durch \(L(kx_1+m_1,kx_2+m_2)\) dargestellten Zahlen bleibt dabei unverändert.

Die Anzahl der Primzahlen \(\hat{\pi}\equiv\hat{\sigma}+kr\hat{\varrho}\ModB{\mon{kQ}}\), wobei die Punkte \((kx_1+m_1,kx_2+m_2)\) einem Winkelraum von der Größe \(\vartheta\) (wie früher gemessen) angehören, während ihre Norm \(\leqq t\) ist, ist daher asymptotisch
\[\frac{\vartheta}{g}\frac{w}{h}\cdot\frac{1}{k^{2}Q^{2}\prod\limits_{p/Qk}\left(1-\frac{1}{p}\right)\left(1-\left(\frac{-d}{p}\right)\frac{1}{p}\right)}\cdot\frac{t}{\log t}.\]
\(w\) ist die Anzahl aller Einheiten des Körpers.

Da die lineare Funktion \(L(kx_1+m_1,kx_2+m_2)\) soviel verschiedene Kongruenzen erzeugt, als \Go{or-eq-464-67}{(67)} angibt, so ist endlich wie auf S. 47:

Die Anzahl der Punkte \(kx_1+m_1\), \(kx_2+m_2\), welche in einem Bereich \(V_t\) liegen, der aus \(V\) durch Dehnung im Verhältnis \(1:t\) entsteht, und wofür
\[F(kx_1+m_1,kx_2+m_2)=\text{Primzahl},\] \NFolio{HE20}{49}ist asymptotisch gleich
\[\frac{1}{\varkappa h}\cdot\frac{1}{k^{2}\prod\limits_{\substack{p/k \\ p+Q}}\left(1-\frac{1}{p}\right)\prod\limits_{q/Qk}\left(1-\left(\frac{-d}{q}\right)\frac{1}{q}\right)}\Sic{103}\frac{V\cdot t^{2}}{\log t^{2}}.\]
Voraussetzung ist nur, daß es überhaupt ein ganzes \(x_1\), \(x_2\) gibt, wobei \(F(kx_1+m_1,kx_2+m_2)\) zu \(kQ\) teilerfremd ist.

Im Zusammenhang mit diesen Untersuchungen erhebt sich gleich die Frage, \emph{welchen Wert die Funktionen \(\xi(s;\lambda)\) im Punkte \(s=1\) haben.} Es ist nun sehr bemerkenswert, daß es dabei \emph{zwei ganz verschiedene Arten} numerischer Werte gibt. Die eine Art entspricht denjenigen \(\lambda\), wo der Exponent \(ga\) eine gerade Zahl ist. Diese lassen sich alle durch elliptische Modulfunktionen, deren Argument eine Zahl aus \(k\) ist, ausdrücken. Die andere Art, wo \(ga\) eine ungerade Zahl ist, führt dagegen auf \emph{neue Transzendenten}, und zwar auf solche, welche mir inzwischen bei einer ganz anderen Gelegenheit, bei der Klassenzahlbestimmung gewisser höherer Zahlkörper, entgegengetreten sind. Diese Untersuchungen habe ich jedoch noch nicht zum Abschluß bringen können.

\Head{\SecKey{7-s10}\HeadMark{7-h469}{§ 10. Reelle quadratische Körper}§ 10.\NL Reelle quadratische Körper.}
Im reellen quadratischen Körper der Diskrimininante\Sic{104} \(d\) sind die Größencharaktere \(\mkern-8mu\mon{\mathfrak{f}}\)
\[\EqKey{or-eq-470-68}\begin{aligned} \lambda^{m}(\hat{\mu})&=e^{2\pi iw(\hat{\mu})m}\quad(m=\pm 1,\pm 2,\ldots) \\ w(\hat{\mu})&=\frac{1}{2\log|\eta|}\log\left|\frac{\hat{\mu}}{\hat{\mu}'}\right|, \end{aligned} \tag{68}\]
worin \(\eta\) (\(\eta>1\)) die Grundeinheit \(\mkern-8mu\mon{\mathfrak{f}}\) ist. Die Anzahl \(g\) der Einheitswurzeln \(\mkern-8mu\mon{\mathfrak{f}}\) ist \(1\). Hier gibt es aber noch Vorzeichencharaktere
\[v(\hat{\mu})=\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{a_1}\left(\frac{\hat{\mu}'}{|\hat{\mu}'|}\right)^{a_2}\quad(a_1,a_2=0,1).\]

Jeder Idealcharakter von \(\mathfrak{J}_0(\mathfrak{f})\) hat die Form
\[\lambda^{m}\cdot v\cdot\chi=\lambda((\hat{\mu})),\]
wo \(\chi\) ein Klassencharakter von \(\mathfrak{J}(\mathfrak{f})\) ist. Der \(\Gamma\)-Faktor, der in der Funktionalgleichung von \(\zeta(s;\lambda)\) auftritt, ist
\[\begin{aligned} \Gamma(s;\lambda)&=\Gamma\left(\frac{s+a_1}{2}+\frac{\pi im}{2\log|\eta|}\Sic{105}\right)\Gamma\left(\frac{s+a_2}{2}-\frac{\pi im}{2\log|\eta|}\Sic{106}\right), \\ \gamma(\lambda)&=1, \\ A&=\frac{1}{\pi}|\sqrt{dN(\mathfrak{f})}|. \end{aligned}\]

\NFolio{HE20}{50}Sei jetzt \(F\) eine ganzzahlige primitive quadratische Form mit der Diskriminante \(Q^{2}d>0\). Nach \Go{or-7-s7}{§ 7}\Sic{107} gibt es zu \(F\) im Körper \(k(\sqrt{d})\) eine primitive Linearform \(L\) und eine ganze Zahl \(\hat{\omega}\) aus \(L\) derart, daß
\[\begin{aligned} L&=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2, \\ F&=LL'\left(\frac{N(\hat{\omega})}{|N(\hat{\omega})|}\right)^{-1}. \end{aligned}\]

Die durch \(L\) darstellbaren Zahlen \(\hat{\mu}\) sind genau diejenigen, welche für irgendein ganzes rationales \(r\) die Kongruenz
\[\hat{\mu}\equiv r\hat{\varrho}\ModB{\mon{Q}}\]
befriedigen, wobei \(\hat{\varrho}\) eine beliebige durch \(L\) darstellbare, zu \(Q\) teilerfremde Zahl bedeutet. Es ist offenbar keine Einschränkung, die Zahlen \(\hat{\omega}\) und \(\hat{\varrho}\) als identisch anzunehmen.

Die Größe \(w(\hat{\mu})\), welche nach \Go{or-eq-470-68}{(68)} in den Charakteren \(\mkern-8mu\mon{Q}\) auftritt, hat nun die Bedeutung eines \emph{Nicht-Euklidischen Winkelmaßes} in einer auf \(F=0\) gegründeten Maßbestimmung. Durch die Form \(F\) werden nämlich in der \((x_1,x_2)\)-Ebene zwei verschiedene Geraden \(F=0\) bestimmt, die Asymptoten der Hyperbelschar \(F=\text{const}\). Wir wollen die Variabeln \(x_1\), \(x_2\) auf einen ganz bestimmten der durch das Asymptotenpaar gegebenen Quadranten beschränken, nämlich auf denjenigen, wo
\[\frac{\hat{\mu}}{\hat{\omega}}>0,\quad\frac{\hat{\mu}'}{\hat{\omega}'}>0.\]
Er heiße der Quadrant \((\hat{\omega})\). Berechnen wir jetzt für zwei von Null ausgehende, nach den Punkten \(\hat{\mu}\), \(\hat{\nu}\) dieses Quadranten gezogene Halbgeraden den Winkel! Dabei legen wir als absolutes Gebilde den ausgearteten Kegelschnitt \(F=0\), \(x_3=0\), d. h. ein Paar reelle Punkte der unendlich fernen Geraden zugrunde. (Diese parabolische Maßbestimmung ist übrigens die gleiche, welche der alten \Sp{Einstein-Minkowski}schen Relativitätstheorie zugrunde liegt, definiert durch die \Sp{Lorentz}gruppe in zwei Variabeln.)

Als Maß für den Winkel findet sich dann
\[k\log\left(\frac{\hat{\mu}}{\hat{\nu}}:\frac{\hat{\mu}'}{\hat{\nu}'}\right).\]
Wählen wir den Faktor \(k\) so, daß der Winkel \(=1\) wird für die Strahlen nach \(\hat{\mu}\) und \(\eta\hat{\mu}\), so erhalten wir als Winkelmaß gerade
\[w(\hat{\mu})-w(\hat{\nu}).\]

Das asymptotische Gesetz, welches in \Go{or-7-s6}{§ 6}\Sic{108} bewiesen wurde, lautet also hier:

\NFolio{HE20}{51}Die Anzahl der Punkte \((x_1,x_2)\), welche im Quadranten \((\hat{\varrho})\) liegen, und dem Winkelraum \(J\) von der Größe \(\vartheta\) angehören, und wofür
\[\hat{\mu}=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\equiv\hat{\varrho}\ModB{\mon{Q}},\quad|N(\hat{\mu})|=F(x_1,x_2)=\text{Primzahl}\leqq t\]
ist asymptotisch gleich
\[\frac{\vartheta}{h_0(Q)}\frac{t}{\log t};\]
\(\vartheta t\) ist der Nicht-Euklidische Flächeninhalt des Stückes von \(J\), das dem Bereich \(F\leqq t\) angehört, dieser ist aber wieder
\[\frac{Q\sqrt{d}}{\log|\eta|}\times\text{Euklidischer Flächeninhalt.}\]
Hieraus folgt endlich wie in \Go{or-7-s8}{§ 8}\Sic{109}:

Sei \(V\) ein endliches zweidimensionales Gebiet der \(x_1\)- \(x_2\)-Ebene, vom Euklidischen Inhalt \(V\). \(V_t\) bedeute das aus \(V\) durch Streckung vom Nullpunkt aus im Verhältnis \(1:t\) entstehende Gebiet. Überdies gehöre \(V\) dem Quadranten \((\hat{\varrho})\) an. Die Anzahl der Punkte \(x_1\), \(x_2\) in \(V_t\), wofür
\[\hat{\mu}=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\equiv\hat{\varrho}\ModB{\mon{Q}}\text{ und }\hat{\mu}\text{ Primzahl,}\]
ist asymptotisch
\[\frac{Q\sqrt{d}}{h_0(Q)\log|\eta|}\frac{V_t}{\log V_t}.\]
Die Anzahl der \(x_1\), \(x_2\) in \(V_t\), wofür
\[N(\hat{\mu})\Sic{110}=F(x_1,x_2)=\text{Primzahl}\]
(\(F\) ist dann \(>0\), weil wir im Quadranten \((\hat{\varrho})\) sind), ist asymptotisch
\[\frac{Q\sqrt{d}}{h_0(Q)\log|\eta|}\cdot\varphi(Q)\frac{V_t}{\log V_t}.\]
An Stelle von \(V_t\) können wir auch \(z(t)\) schreiben, wenn \(z(t)\) die Anzahl \emph{aller} Gitterpunkte in \(V_t\) bedeutet.

\Right{\Sp{Göttingen}, April 1919.}
\Center{(Eingegangen am 29. April 1919.)}
\selectlanguage{german}\frenchspacing
\UnitStart{8}{No. 8}{8. Modulfunktionen und indefinite Formen (1925)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1925), pp.~35--44}
\PaperTitle{\NFolio{HE25}{35}Über einen neuen Zusammenhang zwischen elliptischen Modulfunktionen und indefiniten quadratischen Formen.}
\Center{Von}
\Center{\textbf{E. Hecke} (Hamburg).}
\Center{Vorgelegt durch E. \Sp{Landau} in der Sitzung vom 24. Juli 1925.}
Zwischen den elliptischen Modulfunktionen und den binären definiten quadratischen Formen (d. h. imaginär-quadratischen Zahlkörpern) besteht bekanntlich ein Zusammenhang, welcher in zwei, zunächst getrennten Gedankenkreisen zu Tage tritt. Einmal der durch die Überschrift „komplexe Multiplikation“ gekennzeichnete. Sodann aber dienen definite quadratische Formen zur Erzeugung der wichtigsten individuellen Modulfunktionen, d. h. die Konstruktion von elliptischen Modulfunktionen von bestimmter Art, deren Existenz vielleicht schon durch allgemeine Überlegungen feststeht, erfolgt durch Angabe von Reihenentwickelungen, in deren Bildungsgesetz als wesentliche Bestandteile ganzzahlige definite quadratische Formen der Summationsbuchstaben auftreten, wie etwa bei den Thetareihen\Fn{Es ist eine tiefer liegende Tatsache, daß diese Funktionen \Sp{einer} Variabeln sich auch durch die Fragestellung der komplexen Multiplikation bei den zweifachen Thetareihen ergeben, welche ursprünglich \Sp{drei} unabhängig veränderliche Moduln haben.}. In der klassischen Systematik der elliptischen Modulfunktionen, wie sie von \Sp{Klein}, \Sp{Fricke} und \Sp{Hurwitz} geschaffen wurde, spielen diese Reihenentwickelungen eine entscheidende Rolle, vor allem bei der Aufstellung der Modulfunktionen höherer Stufe und der damit zusammenhängenden Funktionen, z. B. der Integrale 1. Gattung \(n\)-ter Stufe. Die berühmte Theorie der Klassenzahlrelationen von \Sp{Hurwitz}, welche die Bedeutung der Entwickelungskoeffizienten dieser Integrale erkennen lehrt, gewinnt einen konkreten Inhalt erst, wenn wir diese Integrale direkt angeben können; das ist bisher nur für einzelne niedere Stufenzahlen gelungen, und zwar grade durch Reihen von dem oben genannten Typus.

\NFolio{HE25}{36}Ganz anders verhält es sich mit \Sp{indefiniten quadratischen Formen}. Hier sind bisher nur ganz vereinzelt Beziehungen zur Modulgruppe und den Modulfunktionen konstatiert worden. Sie wurzeln in dem Umstand, daß die reellen quadratischen Irrationalitäten als Fixpunkte der hyperbolischen Substitutionen der Modulgruppe auftreten. Meine Untersuchungen haben mich nun auf die überraschende Tatsache geführt, \Sp{daß die indefiniten binären quadratischen Formen} (d. h. \Sp{also reelle quadratische Körper}) \Sp{genau ebenso, wie die definiten Formen, zur Bildung von elliptischen Modulfunktionen verwandt werden können}; insbesondere liefert jeder einzelne reelle quadratische Körper unendlich viele Potenzreihen, welche funktionentheoretisch als elliptische Modulformen \((-1)\)ter Dimension zu bezeichnen sind. Die Untergruppe der Modulgruppe, zu welcher sie gehören, ist eine Kongruenzuntergruppe mod. \(n\) („Untergruppe \(n\)-ter Stufe“) und die Stufenzahl \(n\) ist dabei durch die Diskriminante des quadratischen Körpers teilbar. Es liegen also ganz ähnliche Verhältnisse wie bei den definiten Formen vor. Übrigens ist es bemerkenswert, daß in dieser Theorie die reelle quadratische Irrationalität nirgends in ihrer Eigenschaft als Fixpunkt von hyperbolischen Substitutionen der Modulgruppe auftritt.

Hieraus ergeben sich nun sehr weitgehende Konsequenzen sowohl für die Arithmetik wie für die Funktionentheorie. Für die letztere ist nämlich auf diese Art ein zweites Erzeugungsprinzip von Modulformen \((-1)\)-ter Dimension (und damit auch höherer Dimensionen) gesetzt, welches gleichberechtigt neben das erste Erzeugungsprinzip tritt, das sich der definiten Formen bedient. Zur Herstellung von Modulformen negativer zweiter (und höherer) Dimension --- das sind grade die Integranden 1. oder 3. Gattung --- lassen sich ferner diese beiden Erzeugungsprinzipien auch kombinieren. Andrerseits hat man aber aus allgemeinen funktionentheoretischen Prinzipien einen Überblick über die Anzahl linear unabhängiger Formen gegebener Dimension und Stufe. Und so kann man in gewissen Fällen die Identität von zwei auf verschiedene Arten gewonnenen Funktionen erschließen, was dann umgekehrt arithmetische Beziehungen zwischen den bei der Aufstellung benutzten quadratischen Körpern zur Folge hat. Hierbei treten entweder nur reelle oder nur imaginäre quadratische Körper auf, oder aber --- und das ist das Neuartige --- Beziehungen zwischen reellen und imaginären Körpern, von einer gegenwärtig noch nicht verständlichen Art. Von besonderem Interesse sind die Modulformen \NFolio{HE25}{37}von der Dimension \(-2\), welche man auf dem neuen Wege gewinnt. Sie liefern unmittelbar die Integrale 1. Gattung; und ihre, mit indefiniten quadratischen Formen gebildeten Entwickelungskoeffizienten müssen also nach \Sp{Hurwitz} in die Klassenzahlrelationen eingehen.

Im Folgenden möchte ich die Grundlinien dieser Theorie kurz auseinandersetzen, und zwei Beispiele für die eben genannten Identitäten geben; das eine, eine neue Darstellung für die 12. Wurzel aus der Diskriminante, läßt sich nachträglich auch rein arithmetisch, aber nur sehr kompliziert, gewinnen; das andere kann ich dagegen mit den bisherigen Mitteln der Arithmetik allein nicht aufklären. Eine ausführlichere Darstellung der Theorie soll an anderer Stelle erscheinen.

Es wird das Verständnis vielleicht erleichtern, wenn ich die Bemerkung voraufschicke, daß hinter den Transformationsformeln für die neuen Reihen die Funktionalgleichung der Zetafunktionen des quadratischen Körpers steckt, ohne daß diese übrigens explizite vorkommt.

Es sei ein reeller quadratischer Körper \(K(\sqrt{D})\) mit der Diskriminante \(D\) gegeben, und \(Q\) sei eine positive ganze rationale Zahl. „Einheit mod. \(\lambda\)“ (wo \(\lambda\) eine ganze Zahl in \(K \neq 0\)) heißt jede Einheit aus \(K\), welche total positiv und \(\equiv 1 \Mod{\lambda}\) ist, zwei Zahlen in \(K\) heißen assoziiert mod. \(\lambda\), wenn ihr Quotient eine Einheit mod. \(\lambda\) ist. Es sei endlich \(\alpha\) eine beliebige ganze Zahl in \(K\). Wir betrachten dann folgende Funktion der komplexen Variabeln \(\tau\):
\[\EqKey{or-eq-489-1}\vartheta(\tau; \alpha, Q\sqrt{D}) = \sum_{\substack{\mu\equiv\alpha\,(Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} e^{\frac{2\pi i\tau}{QD}|\mu\mu'|} \operatorname{sgn}\mu. \tag{1}\]
Der Summationsbuchstabe \(\mu\) durchläuft hierbei die ganzen Zahlen von \(K\) (\(\mu'\) ist die Konjugierte), welche \(\equiv\alpha \Mod{Q\sqrt{D}}\) sind, und zwar nur die mod. \(Q\sqrt{D}\) nicht-assoziierten Zahlen dieser Art; \(\operatorname{sgn}\mu\) ist das Vorzeichen \(\pm 1\) von \(\mu\), \(\operatorname{sgn} 0 = 0\); (wenn \(\mu_1\) und \(\mu_2\) mod. \(Q\sqrt{D}\) assoziiert sind, so hat \(\operatorname{sgn}\mu_1\) und \(\operatorname{sgn}\mu_2\) offenbar denselben Wert). Daher hat jene Reihe einen wohlbestimmten Wert, wenn der Imaginärteil von \(\tau\) positiv ist, und stellt hier eine analytische Funktion von \(\tau\) dar, die übrigens möglicherweise identisch verschwindet. In dieser einen Reihe isolieren wir die beiden Bestandteile, welche entstehen, wenn man die Zahlen \(\mu\) überdies durch die Zusatzbedingung „\(\mu\mu' > 0\)“ oder durch die andere „\(\mu\mu' < 0\)“ einschränkt, und gelangen so zu den beiden Funktionen
\NFolio{HE25}{38}\[\begin{aligned} \vartheta_{+}(\tau; \alpha, Q\sqrt{D}\Sic{111} &= \frac{\vartheta(\tau; \alpha, Q\sqrt{D}) + \vartheta(\tau; \alpha', Q\sqrt{D})}{2} \\ &= \sum_{\substack{\mu\equiv\alpha\,(Q\sqrt{D}),\ \mu\mu' > 0 \\ (\mu)_{Q\sqrt{D}}}} e^{\frac{2\pi i\tau}{QD}|\mu\mu'|} \operatorname{sgn}\mu \end{aligned}\]
und
\[\begin{aligned} \vartheta_{-}(\tau; \alpha, Q\sqrt{D}) &= \frac{\vartheta(\tau; \alpha, Q\sqrt{D}) - \vartheta(\tau; \alpha', Q\sqrt{D})}{2} \\ &= \sum_{\substack{\mu\equiv\alpha\,(Q\sqrt{D}),\ \mu\mu' < 0 \\ (\mu)_{Q\sqrt{D}}}} e^{\frac{2\pi i\tau}{QD}|\mu\mu'|} \operatorname{sgn}\mu. \end{aligned}\]
Der Einfachheit halber werden wir diese beiden Funktionen gleichzeitig weiter behandeln, und dann Formeln von der Art
\[\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \frac{\vartheta(\tau; \alpha, Q\sqrt{D}) \pm \vartheta(\tau; \alpha', Q\sqrt{D})}{2} \tag{2}\]
so lesen, daß überall nur die oberen oder überall nur die unteren Zeichen zu gelten haben.

Wir interessieren uns jetzt für das Verhalten dieser Funktionen von \(\tau\) bei den Substitutionen der Modulgruppe und stellen zunächst fest, daß für jede ganze rationale Zahl \(n\)
\[\EqKey{or-eq-490-3}\vartheta_{\pm}(\tau + n; \alpha, Q\sqrt{D}) = e^{\pm\frac{2\pi i n\alpha\alpha'}{QD}} \vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}). \tag{3}\]
Das Verhalten dieser Funktionen bei der Substitution \(-\frac{1}{\tau}\) wird nun durch folgenden Fundamentalsatz beschrieben:

\emph{Hauptsatz 1: Es gilt die Transformationsformel}
\[\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \frac{-1}{\tau Q\sqrt{D}} \sum_{\varrho \text{ mod. } Q\sqrt{D}} e^{-2\pi i S\left(\frac{\alpha\varrho}{QD}\right)} \vartheta_{\pm}\left(\frac{-1}{\tau}; \varrho, Q\sqrt{D}\right).\]
\emph{In dieser Summe durchläuft \(\varrho\) ein beliebiges volles Restsystem} mod. \emph{\(Q\sqrt{D}\) in \(K\); \(S(\lambda)\) bedeutet die Spur \(\lambda + \lambda'\); und nach bekannten Sätzen hängt}
\[e^{2\pi i S\left(\frac{\alpha\varrho}{QD}\right)}\]
\emph{nur von der Restklasse} mod. \emph{\(Q\sqrt{D}\) ab, der die Zahl \(\alpha\varrho\) angehört. \(\sqrt{D}\) ist immer der positive Wert.}

\NFolio{HE25}{39}Der Beweis dieses Satzes ist natürlich der Kern der ganzen Theorie. Er wird dadurch geführt, daß man zu den Funktionen \(\vartheta\) ohne Index (Gl. \Go{or-eq-489-1}{(1)}) zurückgeht und für diese eine ähnliche Transformationsformel beweist; diese Funktionen ergeben sich nämlich aus Thetafunktionen von 2 Variabeln
\[\EqKey{or-eq-492-4}\sqrt{t} \sum_{\mu\equiv\alpha\,(Q\sqrt{D})} e^{-(t\mu^2 + t'\mu'^2)} \mu, \tag{4}\]
wenn man für diese die Fourierentwickelung um den Punkt \(t = t' = 0\) aufstellt, nach dem so oft von mir benutzten Prinzip: Die Funktion \Go{or-eq-492-4}{(4)} ändert sich nicht. wenn man \(t\), \(t'\) durch \(\eta^2 t\), \(\eta'^2 t'\) ersetzt, wo \(\eta\) die Grundeinheit mod. \(Q\sqrt{D}\) ist. Es muß also eine Fourierentwickelung existieren und das konstante Glied ist grade unsere Funktion \(\vartheta\) aus Gl. \Go{or-eq-489-1}{(1)}. Ist so die Zurückführung auf Thetafunktionen von 2 Variabeln gelungen, so ergibt sich der Hauptsatz sofort aus der bekannten Transformationsformel dieser Thetas.

Jene Zurückführung ergibt sich am einfachsten vermöge der leicht beweisbaren Integralformel
\[e^{-2\pi u} = \sqrt{u} \int_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi u(e^{v} + e^{-v})} dv,\]
aus welcher weiter für \(\mu\mu' \neq 0\) folgt
\[e^{-2\pi u|\mu\mu'|} = |\mu|\sqrt{u} \int_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi u(\mu^2 e^{v} + \mu'^2 e^{-v})} dv.\]
Durch Multiplikation mit \(\operatorname{sgn}\mu\) wird rechts aus \(|\mu|\) der Faktor \(\mu\) und dann, wenn man diesen Wert in das einzelne Glied unsrer Reihe \(\vartheta\) einsetzt und das von der Zetafunktion her bekannte Verfahren anwendet, tritt grade im Integranden die zweifache Thetareihe \Go{or-eq-492-4}{(4)} auf; die Benutzung der Transformationsformel für diese liefert sofort den oben ausgesprochenen Hauptsatz.

Aus diesem und der Gl. \Go{or-eq-490-3}{(3)} folgt weiter für das Verhalten bei beliebigen Modulsubstitutionen eine Gleichung
\[\EqKey{or-eq-494-5}\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \frac{1}{c\tau + d} \sum_{\varrho \text{ mod. } Q\sqrt{D}} c_{\varrho}\left(\alpha; \begin{matrix} a & b \\ c & d \end{matrix}\right) \vartheta_{\pm}\left(\frac{a\tau + b}{c\tau + d}; \varrho, Q\sqrt{D}\right), \tag{5}\]
wo \(a\), \(b\), \(c\), \(d\) ganze rationale Zahlen mit der Determinante 1 und die Koeffizienten \(c_{\varrho}(\ldots)\) von \(\tau\) unabhängig sind.

Führt man homogene Variable \(\omega_1\), \(\omega_2\) statt \(\tau\) ein, so bedeutet \NFolio{HE25}{40}das: die Funktionen
\[\omega_2^{-1}\vartheta_{\pm}\left(\frac{\omega_1}{\omega_2}; \alpha, Q\sqrt{D}\right)\]
sind homogene Funktionen von \(\omega_1\), \(\omega_2\) von der Dimension \(-1\), welche bei homogenen Modulsubstitutionen der \(\omega_1\), \(\omega_2\) selbst eine lineare homogene Substitution erfahren, derart, daß bei festem \(Q\), \(D\) die \(|N(Q\sqrt{D})| = Q^2 D\) Funktionen \(\vartheta_{+}(\tau; \alpha, Q\sqrt{D})\) für die verschiedenen \(\alpha\) sich untereinander homogen substituieren und ebenso die Funktionen \(\vartheta_{-}(\tau; \alpha, Q\sqrt{D})\) untereinander. Eine nähere Untersuchung zeigt dann:

\emph{Bei der Untergruppe \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) der Modulgruppe, wo}
\[c \equiv 0 \Mod{QD}\]
\emph{gilt}
\[\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \left(\frac{D}{|d|}\right) \frac{e^{\mp 2\pi i\frac{bd\alpha\alpha'}{QD}}}{c\tau + d} \vartheta_{\pm}\left(\frac{a\tau + b}{c\tau + d}; d\alpha, Q\sqrt{D}\right).\]
Hierbei ist \(\left(\frac{D}{n}\right)\) das verallgemeinerte Legendresche Restsymbol.

Setzt man über die Koeffizienten der Substitution noch mehr voraus, so ergibt sich aus der letzten Formel:

\emph{Hauptsatz 2: Ist \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) eine Substitution der Hauptkongruenzuntergruppe \(\Gamma(QD)\)} mod. \emph{\(QD\), d. h.}
\[a \equiv d \equiv 1, \quad b \equiv c \equiv 0 \Mod{QD},\]
so ist
\[\vartheta_{\pm}\left(\frac{a\tau + b}{c\tau + d}; \alpha, Q\sqrt{D}\right) = (c\tau + d)\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}).\]
\emph{Die Funktionen \(\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D})\) sind also bei homogener Schreibweise Modulformen von der Dimension \(-1\) und der Stufe \(QD\).}

Für eine Primzahlstufe \(n\) kann man also auf diese Art Modulformen nur so erhalten, daß man \(n = QD\) setzt, wo \(Q = 1\), \(D = n\) ist. Eine einfache arithmetische Überlegung zeigt nun, \Sp{daß alle diese Funktionen identisch verschwinden}. Das ist ein Grund, warum solche Modulformen für niedere Stufen überhaupt nicht auftreten. Die arithmetischen Kriterien, welche ein Körper erfüllen muß, damit man nach der obigen Methode nicht-verschwindende Modulformen erhält, lassen sich leicht formulieren, und man erkennt so, daß jedenfalls zu jedem Körper \(K\) \NFolio{HE25}{41}durch geeignete Wahl von \(Q\) unendlich viele nicht-verschwindende Modulformen konstruiert werden können.

Alle diese Formen von der Dimension \(-1\) haben noch eine gemeinsame Eigenschaft: In allen \(\vartheta_{\pm}(\tau)\) fehlt das konstante Glied, und daher folgt aus \Go{or-eq-494-5}{(5)}, daß diese Funktionen in allen rationalen Randpunkten verschwinden. Daraus aber ergibt sich der

\emph{Satz. Jedes Produkt \(\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D})\) mit einer beliebigen ganzen Modulform von der Dimension \(-1\) und der Stufe \(QD\), welche in allen rationalen Punkten endlich bleibt, ist eine Modulform von der Dimension \(-2\) und der Stufe \(QD\), die in allen rationalen Punkten verschwindet, und welche daher durch Integration nach \(\tau\) ein Integral 1. Gattung der Stufe \(QD\) ergibt.}

„Integrale erster Gattung der Stufe \(n\)“ sind dabei so gemeint, daß die Gruppe \(\Gamma(n)\) einen Fundamentalbereich besitzt, dieser als in abstracto geschlossene Riemannsche Fläche ein endliches Geschlecht hat und also ein algebraisches Gebilde definiert, zu dem Integrale 1. Gattung gehören, und diese werden schließlich als Funktionen von \(\tau\) betrachtet. Sie sind als solche regulär im Innern der oberen Halbebene und auch in allen rationalen Randpunkten, gemessen in den wie bekannt festgesetzten Ortsuniformisierenden, und ändern sich bei den Substitutionen von \(\Gamma(n)\) um additive Konstanten.

Bei der Auffindung von Integralen 1. Gattung kann man dann noch auf folgende Art die Stufe erniedrigen. Geht in der Diskriminante \(D\) die Zahl 3 oder 4, aber nicht 8 auf, so kann man wegen der Struktur der Gruppe der Normenreste mod. 3 und mod. 4 solche Linearkombinationen von den \(\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D})\) bilden, welche bereits den Stufen \(\frac{QD}{3}\) oder \(\frac{QD}{4}\) oder \(\frac{QD}{12}\) „adjungiert“ sind im Sinne der Terminologie von Klein-Fricke, d. h. welche sich bei den Gruppen dieser Stufen nur um Einheitswurzeln verändern. Geeignete Produkte von solchen Funktionen sind dann bei diesen Gruppen absolut invariant.

Eine genauere Diskussion dieser Funktionen wird nun zweckmäßig so vorgenommen, daß man gleich die schon bekannten, aus den \Sp{imaginär-quadratischen} Körpern entspringenden Reihen mitbehandelt. Man führe hierzu für eine \Sp{negative} Diskriminante \(D\) etwa die Funktion ein
\[\EqKey{or-eq-504-6}\vartheta(\tau; \alpha, Q\sqrt{D}) = \sum_{\mu\equiv\alpha\,(Q\sqrt{D})} e^{\frac{2\pi i\tau}{|QD|}|\mu\mu'|} \quad (D < 0). \tag{6}\] \NFolio{HE25}{42}Hierin durchläuft \(\mu\) alle ganzen Zahlen des imaginären Körpers \(K(\sqrt{D})\), welche \(\equiv\alpha \Mod{Q\sqrt{D}}\) sind. Diese Reihen haben ganz ähnliche Transformationseigenschaften wie die obigen Reihen aus der Theorie der reellen Körper, nur verschwinden sie nicht in allen rationalen Randpunkten. Zur Aufstellung von Integralen 1. Gattung der Stufe \(|QD|\) sind sie aber in Verbindung mit den andern Reihen brauchbar.

Ich bringe zum Schluß noch zwei Beispiele.

1. \Sp{Beispiel}: Die Funktion
\[\vartheta_{+}(\tau; 1, \sqrt{12}) = \sum_{\substack{\mu\equiv 1\,(\sqrt{12}),\ \mu\mu' > 0 \\ (\mu)_{\sqrt{12}}}} e^{\frac{2\pi i\tau}{12}|\mu\mu'|} \operatorname{sgn}\mu\]
ist nicht identisch 0, und die übrigen Reihen für den Modul \(\sqrt{12}\) unterscheiden sich von dieser nur um einen konstanten Faktor. Aus dem oben Bewiesenen folgen die beiden Gleichungen
\[\begin{aligned} \vartheta_{+}(\tau + 1; 1, \sqrt{12}) &= e^{\frac{2\pi i}{12}} \vartheta_{+}(\tau; 1, \sqrt{12}) \\ \vartheta_{+}\left(-\frac{1}{\tau}; 1, \sqrt{12}\right) &= -i\tau\,\vartheta_{+}(\tau; 1, \sqrt{12}). \end{aligned}\]
Genau dieselben Gleichungen gelten aber auch für die 12. Wurzel aus der Diskriminante \(\sqrt[12]{\Delta(\tau)}\), wo
\[\sqrt[12]{\Delta(\tau)} = e^{\frac{2\pi i\tau}{12}} \prod_{n=1}^{\infty} \left(1 - e^{2\pi in\tau}\right)^2.\]

Durch eine einfache funktionentheoretische Schlußweise folgt daher die \Sp{Identität beider Funktionen}:
\[\sqrt[12]{\Delta(\tau)} = \vartheta_{+}(\tau; 1, \sqrt{12}). \tag{7}\]
Nun kennt man aber bereits\Fn{Vgl. etwa H. Weber, Ellipt. Funktionen und algebraische Zahlen, 2. Aufl. 1908, § 34.} seit langem eine andere Reihenentwickelung von \(\sqrt[12]{\Delta}\):
\[\EqKey{or-eq-507-8}\sqrt[12]{\Delta(\tau)} = \sum_{m,n=-\infty}^{+\infty} (-1)^{m+n} e^{\frac{\pi i\tau}{12}((6m+1)^2 + (6n+1)^2)}. \tag{8}\]
Die Vergleichung beider Reihen ergibt also eine Beziehung zwischen den Darstellungen einer ganzen rationalen Zahl \(k\) in der Form
\NFolio{HE25}{43}\[k = x^2 - 3y^2, \text{ wo } x + \sqrt{3}\,y \equiv 1 \Mod{2\sqrt{3}}\]
und in der Form
\[k = \frac{(6m+1)^2 + (6n+1)^2}{2} = \frac{1}{2} N((6m+1) + i(6n+1)).\]
Diese Beziehung, und damit die Identität der beiden Reihen, kann man nun auch arithmetisch herleiten. Aus dem quadratischen Reziprozitätsgesetz in \(K(\sqrt{3})\) kann man nämlich zeigen, daß die Reihe \(\vartheta_{+}\) sich auch mit Hilfe des quadratischen Restsymbols \(\{-\}\) in \(K(\sqrt{3})\) so schreiben läßt:
\[\EqKey{or-eq-507-9}\vartheta_{+}(\tau; 1, \sqrt{12}) = \sum_{(\mu)} \left\{\frac{\sqrt{12}}{\mu}\right\} e^{\frac{2\pi i\tau}{12}|\mu\mu'|}, \tag{9}\]
wo \(\mu\) die verschiedenen Hauptideale in \(K(\sqrt{3})\) durchläuft. Betrachtet man nun statt der Potenzreihen \(\sum a_n x^n\) die Dirichletschen Reihen \(\sum \frac{a_n}{n^s}\), was ja für die Frage nach dem Bestehen der fraglichen Identität gleichbedeutend ist, so erkennt man, daß die zu \Go{or-eq-507-9}{(9)} gehörige Dirichletreihe die \(L\)-Reihe ist, welche bei der Darstellung der Zetafunktion des Körpers 4. Grades \(K(\sqrt[4]{12})\) durch die \(L\)-Reihen des Körpers \(K(\sqrt{3})\) auftritt. Der Körper \(K(\sqrt[4]{12})\) ist aber auch zu gewinnen als der reelle Unterkörper seines Galoisschen Körpers \(K(i, \sqrt[4]{12})\), der seinerseits wieder ein relativ-Abelscher Körper in Bezug auf den Körper \(K(i)\) ist. Da man die Zerlegungsgesetze für diesen Körper ja auch kennt, erhält man so eine zweite Darstellung der Zetafunktion von \(K(\sqrt[4]{12})\) und diese führt grade auf die Reihe \Go{or-eq-507-8}{(8)}.

Der funktionentheoretische Beweis ist offenbar erheblich einfacher.

2. \Sp{Beispiel}: Von anderer Art ist das zweite Beispiel. Wir betrachten die Gruppe \(\Gamma_0(21)\) der Modulsubstitutionen \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) mit \(c \equiv 0\,(21)\). Sie hat das Geschlecht 1, und das zu ihr gehörige Integral 1. Gattung ergibt sich mit den oben entwickelten Hilfsmitteln durch Integration nach \(\tau\) von
\[f(\tau) = \vartheta(\tau; -7 + \sqrt{-7}, 3\sqrt{-7}).\vartheta_{+}(\tau; 7, \sqrt{21}).\]
Das ist ein Produkt von einer Reihe aus dem reellen Körper \(K(\sqrt{21})\) mit einer aus dem imaginären Körper \(K(\sqrt{-7})\) (Gl. \Go{or-eq-504-6}{(6)}). Andrerseits hat \Sp{Fricke}\Fn{R. Fricke, Die ellipt. Funktionen u. ihre Anwendungen, Leipzig 1922 Bd. II. S. 441.} diesen Integranden 1. Gattung als Produkt \NFolio{HE25}{44}von zwei Reihen aus dem imaginären Körper \(K(\sqrt{-21.4})\) dargestellt. Durch die Gleichsetzung der entsprechenden Koeffizienten ergibt sich eine neue Beziehung zwischen den drei Körpern
\[K(\sqrt{-7}), \quad K(\sqrt{21}), \quad K(\sqrt{-21}),\]
die, wie es scheint, nicht in dem Bereich der bisher bekannten multiplikativen Zahlentheorie dieser Körper liegt.

Über Verallgemeinerungen und Anwendungen der hier skizzierten Gedanken werde ich Ausführliches in einer umfangreicheren Veröffentlichung bringen.

\selectlanguage{german}\frenchspacing
\UnitStart{9}{No. 9}{9. Theorie der Modulfunktionen (1926)}
\Source{\emph{Math.\ Ann.} 97 (1926), pp.~210--242}
\PaperTitle{\NFolio{HE26a}{210}Zur Theorie der elliptischen Modulfunktionen.}
\Center{Von}
\Center{E. Hecke in Hamburg.}
In der Theorie der elliptischen Modulfunktionen ist es nach Einführung des Begriffes „ganze Modulform \(n\)-ter Stufe und der Dimension \(-k\)“ ein Hauptproblem, ein volles System linear unabhängiger Modulformen gegebener Dimension und Stufe zu konstruieren. Dabei versteht man bekanntlich unter einer ganzen Modulform der Stufe \(n\) und der Dimension \(-k\) eine analytische Funktion \(F\) von \(\omega_1\), \(\omega_2\) mit den Eigenschaften:

1. \(F(\omega_1, \omega_2)\) ist regulär und eindeutig für alle Werte \(\omega_1\), \(\omega_2\), wo \(\tau = \frac{\omega_1}{\omega_2}\) positiv imaginären Teil hat.

2. \(F(\lambda\omega_1, \lambda\omega_2) = \lambda^{-k} F(\omega_1, \omega_2)\) für alle \(\lambda \neq 0\).

3. \(F(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2) = F(\omega_1, \omega_2)\), wenn \(a\), \(b\), \(c\), \(d\) ganze rationale Zahlen mit
\[\begin{gathered} ad - bc = 1, \\ a \equiv d \equiv 1, \quad b \equiv c \equiv 0\ \ModB{\mon{n}}. \end{gathered}\]
Diese linearen Substitutionen bilden die „Hauptkongruenzgruppe \(n\)-ter Stufe“, welche fortan als \(\Gamma(n)\) bezeichnet sei; die gesamte Modulgruppe, also \(\Gamma(1)\), werde \(\Gamma\) genannt.

4. Das Verhalten am Rande der oberen Halbebene der Variablen \(\tau\) muß überdies folgendermaßen beschaffen sein: Die Funktion
\[F(\tau) = \omega_2^k F(\omega_1, \omega_2)\]
besitzt in der Umgebung von \(\tau = \infty\) eine Potenzentwicklung
\[F(\tau) = \sum_{m=0}^{\infty} c_m e^{2\pi i\frac{m\tau}{n}},\]
wo keine negativen Exponenten \(m\) auftreten; und das Entsprechende soll für alle rationalen Randpunkte \(\tau\) gelten: Sind \(a\), \(b\), \(c\), \(d\) die Koeffizienten \NFolio{HE26a}{211}einer beliebigen Substitution aus \(\Gamma\), so soll in der Umgebung des rationalen Punktes \(\tau = -\frac{d}{c}\) eine Potenzentwicklung bestehen
\[(c\omega_1 + d\omega_2)^k F(\omega_1, \omega_2) = (c\tau + d)^k F(\tau) = \sum_{m=0}^{\infty} c_m' e^{2\pi i\frac{m}{n}\frac{a\tau + b}{c\tau + d}},\]
wo wieder keine negativen Exponenten \(m\) auftreten. D. h. kurz gesagt: Es soll in jedem rationalen Punkte \(\tau = r\) die Funktion \((\tau - r)^k F(\tau)\) regulär in der zu \(r\) gehörigen „Ortsuniformisierenden“ sein.

Die Benennung „Modulform“ werden wir, wenn kein Mißverständnis zu befürchten ist, auch auf die inhomogen geschriebene Funktion \(F(\tau)\) anwenden.

Eine obere Schranke für die Anzahl linear-unabhängiger ganzer Modulformen der Stufe \(n\) und Dimension \(-k\) ergibt sich leicht zu
\[1 + \frac{\mu k}{12},\]
wo \(\mu\) der Index von \(\Gamma(n)\) innerhalb \(\Gamma\) ist. Der genaue Wert der Anzahl wird aber erst durch den Riemann-Rochschen Satz, in Anwendung auf das algebraische durch \(\Gamma(n)\) definierte Gebilde, gegeben und erfordert also die Kenntnis der Integrale erster Gattung dieses Gebildes. Es sind aber die Integrale erster Gattung andererseits identisch mit denjenigen Funktionen von \(\tau\), welche durch Integration gewisser ganzer Modulformen von der Dimension \(-2\) nach \(\tau\) entstehen, nämlich genau derjenigen dieser Formen von der Stufe \(n\), welche in allen rationalen Punkten verschwinden. Somit ist also die Anzahl linear-unabhängiger ganzer Modulformen von der Dimension \(-2\) und der Stufe \(n\), welche in allen rationalen Punkten verschwinden, gleich dem Geschlecht \(p\) des Gebildes \(\Gamma(n)\), das übrigens den Wert\Fn{Wegen der Einzelheiten dieser Theorie sei auf die ausführliche Darstellung von Klein-Fricke, Vorlesungen über die Theorie der elliptischen Modulfunktionen, 2 Bde., Leipzig 1890, verwiesen.}
\[p = 1 + \frac{\mu(n-6)}{12n}\]
hat, wo der Index \(\mu\) der Gruppe \(\Gamma(n)\) für \(n > 2\)
\[\mu = \frac{n^3}{2} \prod_{q|n} \left(1 - \frac{1}{q^2}\right)\]
ist. Hierbei durchläuft \(q\) die verschiedenen Primteiler von \(n\).

Die Aufstellung der vollen Systeme von Modulformen in transzendenter Gestalt, durch Angabe ihrer Potenzentwicklung, ist bisher nur für einige niedere Werte von Dimensions- und Stufenzahl gelungen. Die \NFolio{HE26a}{212}Schwierigkeit und Bedeutung dieses Problems zeigt sich schon darin, daß die Entwicklungskoeffizienten der Integrale erster Gattung, also der Formen \((-2)\)-ter Dimension, in den Hurwitzschen Klassenzahlrelationen auftreten, deren explizite Aufstellung erst durch die Kenntnis der Integrale erster Gattung möglich wird. Dieser Umstand, wie auch die bisher gefundenen Beispiele deuten darauf hin, daß das Bildungsgesetz solcher Reihen wesentlich durch arithmetische Begriffe bestimmt ist, und daß man also versuchen muß, aus der höheren Arithmetik allgemeine Prinzipien zur Aufstellung von Modulformen zu gewinnen. Bisher hat man Funktionen dieser Art entweder aus den Thetareihen einer Variablen zusammengesetzt (sie sind in diesem Zusammenhang als nicht-eindeutige Formen von der Dimension \(-\frac{1}{2}\) zu bezeichnen) oder man hat die Teilwerte der Weierstraßschen Funktionen \(\wp\) und \(\wp'\) herangezogen. Von Klein, Fricke und Hurwitz ist dann ein mehr systematischer Weg durch die Untersuchung der Funktionen \(X_{\lambda}(u, \omega_1, \omega_2)\) eingeschlagen worden, einer Verallgemeinerung der \(\sigma\)-Funktion, der in seinem Resultat auf Thetareihen von zwei Variablen führt, deren drei Moduln in rationalem Verhältnis stehen. Die einfachsten so definierten Modulformen sind solche von der Dimension \(-1\). Durch die zweifachen Thetareihen treten definite ganzzahlige binäre quadratische Formen in die Theorie ein, und es erscheint notwendig, nun von dieser Seite her, d. h. von der Theorie der imaginär-quadratischen Zahlkörper aus, den allgemeinsten hier möglichen Ansatz zu formulieren. Das ist bisher noch nicht geschehen, vielmehr zeigt sich, daß die Reihen von Klein-Hurwitz nur ein Bruchteil eines Systems von ähnlich gebildeten Reihen sind, zu deren Beherrschung aber durchaus die Ausdrucksweise und die Methoden der algebraischen Zahlentheorie gebraucht werden müssen.

Neben den Teilwerten der Funktionen \(\wp\) und \(\wp'\) sind weiter aber gleichberechtigt und in gewisser Hinsicht noch fundamentaler die Teilwerte der Weierstraßschen \(\zeta\)-Funktion, Modulformen von der Dimension \(-1\), welche merkwürdigerweise auch in der systematischen Darstellung bei Klein-Fricke ganz außer Betracht bleiben und sonst nur gelegentlich herangezogen werden. Das Bildungsgesetz der Potenzreihen dieser Teilwerte gehört dem rationalen Zahlkörper an, und es ist nun höchst bemerkenswert, daß das funktionentheoretische Problem der Angabe aller linearen Relationen zwischen diesen Funktionen und den zweifachen Thetareihen ein genaues arithmetisches Äquivalent besitzt in der Theorie der Klassen und Geschlechter in imaginären quadratischen Zahlkörpern. Die wichtigsten Glieder dieser Schlußkette finden sich bereits --- wenn auch in anderem Gewande --- in den klassischen Arbeiten Dirichlets; erst ein halbes Jahrhundert später sind diese Gedanken wieder aufgenommen worden von \NFolio{HE26a}{213}H. Weber\Fn{Zahlentheoretische Untersuchungen aus dem Gebiet der elliptischen Funktionen, Göttinger Nachr. 1893, I. II. III.}, der eine systematische, aber keineswegs abschließende Darstellung der Elemente dieses Zusammenhanges gibt.

Die neueren Untersuchungen und Erkenntnisse der analytischen Zahlentheorie legen es nun nahe, von vornherein die Arithmetik zum Ausgangspunkt der Konstruktion von elliptischen Modulformen zu machen. So wie aus der Riemannschen Zetafunktion und ihrer Funktionalgleichung durch das Mellinsche Integral der Übergang zur Thetafunktion (also einer Modulform von der Dimension \(-\frac{1}{2}\)) und deren Transformationsformel vollzogen wird, so kann man auch von den Zetafunktionen \(\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\) der höheren Zahlkörper durch das Mellinsche Integral
\[e^{-t} = \frac{1}{2\pi i} \int\limits_{2-i\infty}^{2+i\infty} \frac{\Gamma(s)}{t^s} ds\]
zu Potenzreihen \(\sum\limits_{n=1}^{\infty} a_n e^{-tn}\) gelangen, welche eine Funktionaleigenschaft besitzen, die der Funktionalgleichung der Zetafunktionen entspricht. Sobald nun der \(\Gamma\)-Faktor in dieser Funktionalgleichung, welcher allgemein den Typus
\[\Gamma\left(\frac{s}{2}\right)^a \Gamma\left(\frac{s+1}{2}\right)^b \Gamma(s)^c\]
besitzt, im wesentlichen mit \(\Gamma(s)\) identisch ist, wird die Potenzreihe \(\sum a_n e^{-nt}\) die Eigenschaft besitzen, beim Übergang von \(t\) zu \(\frac{1}{t}\) sich in sehr einfacher Weise zu verändern. Dies kommt aber nur bei folgenden Körpern vor:

1. In dem nächstliegenden Fall der imaginär-quadratischen Körper, wo der \(\Gamma\)-Faktor bereits die Gestalt \(\Gamma(s)\) hat; die zugehörigen Potenzreihen sind die Reihen
\[\sum_{\mu} e^{2\pi i\tau\mu\mu'},\]
wo \(\mu\) alle ganzen Zahlen (bzw. nur gewisse Restklassen) eines imaginären quadratischen Körpers durchläuft (\(\mu'\) ist die Konjugierte). Die Reihe stellt sich als elliptische Modulform von der Dimension \(-1\) heraus, deren Stufenzahl mit der Diskriminante des Körpers zusammenhängt. Es sind dies die \emph{zweifachen Thetareihen}, von denen oben die Rede war.

2. Die Funktionalgleichung der \(L\)-Reihen im rationalen Zahlkörper enthält als \(\Gamma\)-Faktor entweder nur \(\Gamma\left(\frac{s}{2}\right)\) oder nur \(\Gamma\left(\frac{s+1}{2}\right)\); da
\[\Gamma\left(\frac{s}{2}\right) \cdot \Gamma\left(\frac{s+1}{2}\right) = 2^{1-s}\sqrt{\pi}\,\Gamma(s),\] \NFolio{HE26a}{214}so liefern Produkte von \(L\)-Reihen von verschiedenem Typus eine Potenzreihe, die sich beim Übergang von \(t\) zu \(\frac{1}{t}\) nur um den Faktor konst. \(\times \frac{1}{t}\) ändert und die sich in der Tat als elliptische Modulformen \((-1)\)-ter Dimension herausstellt. Ihre Stufenzahl ist durch die Moduln der beiden \(L\)-Reihen bestimmt. Die so entstehenden Reihen sind gerade die \emph{Teilwerte der Weierstraßschen \(\zeta\)-Funktion}.

3. Im reellen quadratischen Körper endlich gibt es für die \(\Gamma\)-Faktoren in der Funktionalgleichung der Zetafunktionen nur folgende drei Möglichkeiten:
\[\Gamma\left(\frac{s}{2}\right)^2; \quad \Gamma\left(\frac{s+1}{2}\right)^2; \quad \Gamma\left(\frac{s}{2}\right) \cdot \Gamma\left(\frac{s+1}{2}\right).\]
Während die beiden ersten für unsere Fragestellung nicht in Betracht kommen, liefert aber die dritte in der Tat eine Potenzreihe, deren Bildungsgesetz dem betreffenden reellen quadratischen Körper entstammt und die sich als eine \emph{neue elliptische Modulform der Dimension \(-1\)} herausstellt

Damit sind alle für unser Problem in Frage kommenden Möglichkeiten erschöpft. Und es stellt sich also heraus, daß die beiden bisher bekannten Typen von Modulformen bei diesem Ansatz systematisch entstehen, daß aber darüber hinaus auf diese Weise noch eine neue Klasse von Funktionen definiert ist.

In der vorliegenden Arbeit\Fn{Eine Skizze der hier ausführlich dargestellten Untersuchungen habe ich in einer Note in den Gött. Nachr. 1925: „Über einen neuen Zusammenhang zwischen elliptischen Modulfunktionen und indefiniten quadratischen Formen“ gegeben.} gebe ich nun --- unabhängig von der Theorie der Zetafunktionen --- die Definition und die Grundeigenschaften dieser Funktionen; auch die bereits bekannten Funktionen aus dem rationalen und imaginär-quadratischen Körper behandele ich hier mit, um für später den notwendigen Formelapparat beisammen zu haben, und weil auch der bisher benutzte Ansatz noch nicht die erforderliche Allgemeinheit besitzt. Ich führe die Untersuchung bis zu der Einsicht, daß die drei Typen von Funktionen wirklich unabhängig voneinander sind: Es ist nicht möglich, jede Reihe des ersten Typus als lineare Kombination von Reihen des zweiten Typus darzustellen oder umgekehrt. Aber auch die neu definierten Reihen aus dem reellen quadratischen Körper bilden einen notwendigen nicht-vermeidbaren Bestandteil der Theorie der elliptischen Modulformen, \emph{da sie sich nicht als lineare Kombinationen von Reihen des ersten und zweiten Typus darstellen lassen},

Ob damit das volle System von elliptischen Modulformen \((-1)\)-ter Dimension gewonnen ist, ist für beliebige Stufenzahl noch immer eine offene Frage, die erst durch die Aufstellung der Integrale erster Gattung, also der \NFolio{HE26a}{215}Formen \((-2)\)-ter Dimension allgemein entschieden werden kann. Nun sind aber quadratische Verbindungen der Formen von der Dimension \(-1\) ja Formen \((-2)\)-ter Dimension, und man erhält daher jedenfalls mit den hier entwickelten Hilfsmitteln neue, bisher nicht bekannte Integrale erster Gattung. Sie scheinen mir aber nicht erschöpfend zu sein, da ich durch einen ganz andern Ansatz, der mir für die Theorie der automorphen Funktionen allgemeine Bedeutung zu haben scheint und der ebenfalls der Arithmetik entstammt, elliptische Modulformen erhalten habe, welche sich nicht alle auf die schon bekannten zurückführen lassen.

Die Bedeutung der neuen Reihen vom Typus 3 liegt einerseits in dem mit ihrer Hilfe geführten Nachweis, daß die bisher benutzten Hilfsmittel sicher nicht ausreichen zur Konstruktion aller elliptischen Modulformen von der Dimension \(-1\), andererseits kommt diesen Funktionen aber noch eine spezifische Bedeutung zu, da sich zeigt, daß die Perioden gewisser Integrale erster Gattung in einem sehr engen Zusammenhang mit den numerischen Werten dieser Funktionen für solche Argumente stehen, die in der Theorie der komplexen Multiplikation auftreten.

Die Untersuchung der Modulformen von einer Dimension \(-k\) mit \(k \geqq 2\) soll in einer weiteren Arbeit vorgenommen werden.

\Head{\SecKey{9-s1}\HeadMark{9-h531}{§ 1. Die Definition der Reihen aus den reellen quadratischen Körpern und die Frage nach dem identischen Verschwinden derselben}§ 1.\NL Die Definition der Reihen aus den reellen quadratischen Körpern und die Frage nach dem identischen Verschwinden derselben.}
Es sei \(K(\sqrt{D})\) ein reeller quadratischer Körper mit der Diskriminante \(D\), \(\mathfrak{a}\) sei ein ganzes Ideal in \(K\), \(N(\mathfrak{a})\) sei die Norm von \(\mathfrak{a}\) in \(K\),
\[|N(\mathfrak{a})| = A, \quad \mathfrak{a} \neq 0,\]
und \(\varrho\) eine ganze Zahl in \(K\) mit
\[\varrho \equiv 0\ \ModB{\mon{\mathfrak{a}}}.\]
Endlich sei \(Q\) eine positive ganze rationale Zahl. Der Akzent an einer Zahl oder einem Ideal bedeute den Übergang zum Konjugierten. Unter „Einheit mod \(Q\sqrt{D}\)“ verstehen wir jede Einheit in \(K\), welche total positiv und \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\) ist. Entsprechend heißen zwei Zahlen aus \(K\) „assoziiert mod \(Q\sqrt{D}\)“, wenn sie sich nur um eine Einheit mod \(Q\sqrt{D}\) als Faktor unterscheiden. Der Zusatz an einem Summenzeichen
\[(\mu)_{Q\sqrt{D}}\]
soll bedeuten, daß der Summationsbuchstabe \(\mu\) nur ein System mod \(Q\sqrt{D}\) nicht-assoziierter Zahlen durchlaufen soll (evtl. noch mit weiteren aufgeführten Eigenschaften). Schließlich sei für reelle \(x\)
\NFolio{HE26a}{216}\[\begin{aligned} \operatorname{sgn} x &= \frac{x}{|x|} = \pm 1 \quad (x \neq 0), \\ \operatorname{sgn} 0 &= 0. \end{aligned}\]
Berücksichtigen wir nun, daß
\[\mu \equiv \lambda\ \ModB{\mon{Q\sqrt{D}}}, \quad \operatorname{sgn}\mu = \operatorname{sgn}\lambda \text{ und } \mu\mu' = \lambda\lambda',\]
wenn \(\mu\) und \(\lambda\) assoziiert mod \(Q\sqrt{D}\) sind, so hat für jedes \(\tau\) mit positiv imaginärem Teil die Reihe
\[\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} \operatorname{sgn}\mu \cdot e^{\frac{2\pi i\tau|\mu\mu'|}{AQD}}\]
einen wohlbestimmten Sinn und definiert hier eine analytische Funktion von \(\tau\), die mit \(\Phi\) bezeichnet sei. In der Summe soll also \(\mu\) ein vollständiges System mod \(Q\sqrt{D}\) nicht-assoziierter ganzer Zahlen in \(K\) durchlaufen, welche \(\equiv \varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}\) sind. Unser Ziel ist die Beherrschung derjenigen Funktion, welche aus der Reihe \(\Phi\) entsteht, wenn man noch die Bedingung \(\mu\mu' > 0\) für die Summation hinzufügt; so entsteht die Funktion
\[\EqKey{or-eq-532-1}\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}},\ \mu\mu' > 0}} \operatorname{sgn}\mu \cdot e^{2\pi i\frac{\tau|\mu\mu'|}{AQD}}. \tag{1}\]
Die analog gebildete Reihe mit der Summationsbedingung \(\mu\mu' < 0\) liefert nichts Neues, da man diese aus \Go{or-eq-532-1}{(1)} offenbar in der Gestalt
\[\vartheta(\tau; \varrho\lambda, \mathfrak{a}\lambda, Q\sqrt{D})\]
erhält, wo \(\lambda\) eine ganze Zahl mit negativer Norm ist.

Die Abhängigkeit der Funktionen \(\Phi\), \(\vartheta\) von den Argumenten \(\varrho\), \(\mathfrak{a}\) (welche nach Verabredung immer an die Bedingung \(\varrho \equiv 0\ \ModB{\mon{\mathfrak{a}}}\) geknüpft sind) ist offenbar derart, daß \(\varrho\) nur mod \(\mathfrak{a}Q\sqrt{D}\) in Betracht kommt und \(\mathfrak{a}\) nur hinsichtlich seiner engeren oder weiteren Idealklasse. Offenbar gilt nämlich
\[\Phi(\tau; \varrho\lambda, \mathfrak{a}\lambda, Q\sqrt{D}) = \Phi\Sic{112}(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}),\]
wenn \(\lambda\) eine ganze oder gebrochene Körperzahl \(\neq 0\), so daß \(\mathfrak{a}\lambda\) ein ganzes Ideal ist und
\[\vartheta(\tau; \varrho\lambda, \mathfrak{a}\lambda, Q\sqrt{D}) = \operatorname{sgn}\lambda \cdot \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \tag{2}\]
wenn
\[\lambda\lambda' > 0, \quad \mathfrak{a}\lambda \text{ ganz.}\] \NFolio{HE26a}{217}Ist ferner \(\eta\) eine beliebige Einheit in \(K\), so gilt
\[\Phi(\tau; \varrho\eta, \mathfrak{a}, Q\sqrt{D}) = \operatorname{sgn}\eta \cdot \Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}). \tag{3}\]
Dagegen gilt für eine Einheit \(\eta\)
\[\EqKey{or-eq-533-4}\vartheta(\tau; \varrho\eta, \mathfrak{a}, Q\sqrt{D}) = \operatorname{sgn}\eta \cdot \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \text{ falls } \eta\eta' = +1. \tag{4}\]

Der Zusammenhang zwischen \(\Phi\) und \(\vartheta\) ergibt sich leicht, indem man in der \(\Phi\)-Reihe den Summationsbuchstaben \(\mu\) durch \(\lambda'\) ersetzt und dann zu \(\varrho'\), \(\mathfrak{a}'\) übergeht. So findet man
\[\EqKey{or-eq-534-5}\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) + \Phi(\tau; \varrho', \mathfrak{a}', Q\sqrt{D})}{2} \tag{5}\]
und umgekehrt
\[\EqKey{or-eq-534-5a}\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) + \vartheta(\tau; \varrho\sqrt{D}, \mathfrak{a}\sqrt{D}, Q\sqrt{D}). \tag{5a}\]
Für den Übergang zur konjugierten Klasse gilt noch
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \vartheta(\tau; \varrho', \mathfrak{a}', Q\sqrt{D}).\]

Die wichtigste Frage ist zunächst, wann die Reihen \(\vartheta\) identisch verschwinden.

\textbf{Satz 1.} Wenn es eine Einheit \(\varepsilon\) gibt, welche negativ ist und \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\), dann verschwinden alle Reihen \(\vartheta\) und \(\Phi\) für dieses \(Q\), \(D\) identisch. Umgekehrt, wenn es keine solche Einheit zu \(Q\), \(D\) gibt, dann ist mindestens eine Reihe \(\vartheta\) nicht 0, nämlich \(\vartheta(\tau; 1, 1, Q\sqrt{D}) \not\equiv 0\).

Ist nämlich \(\varepsilon\) eine negative Einheit und \(\equiv 1\,(Q\sqrt{D})\), so ist
\[\begin{aligned} &\varrho\varepsilon \equiv \varrho\ (\mon{Q\sqrt{D}}\Sic{113}), \\ &\Phi(\tau; \varrho, \ldots) = \Phi(\tau, \varrho\varepsilon, \ldots) = \operatorname{sgn}\varepsilon \cdot \Phi(\tau, \varrho, \ldots), \end{aligned}\]
daher \(\Phi(\tau; \varrho \ldots)\) und also auch alle \(\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D})\) für dieses \(Q\), \(D\) identisch 0. Ist umgekehrt jede Einheit, welche \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\), positiv, so ist in
\[\vartheta(\tau; 1, 1, Q\sqrt{D}) = \sum_{\substack{\mu\equiv 1\,(Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}},\ \mu\mu' > 0}} \operatorname{sgn}\mu\, e^{2\pi i\frac{\tau|\mu\mu'|}{QD}}\]
das Glied mit dem Wert \(N(\mu) = 1\) nur einmal, und zwar mit positivem Faktor vertreten, also \(\vartheta(\tau; 1, 1, Q\sqrt{D}) \not\equiv 0\).

Wenn also z. B. die Norm der Grundeinheit \(\varepsilon\) in \(K(\sqrt{D})\) gleich \(-1\) ist, so ist \(-\varepsilon^2 \equiv 1\,(\sqrt{D})\), also verschwinden sämtliche Reihen mit \(Q = 1\) für diese Körper. Wir werden zeigen, daß die Funktionen \(\vartheta\) Modulformen von der Stufe \(QD\) sind, und hieraus folgt, daß \emph{für Primzahlstufen \(QD\) die \(\vartheta\) identisch verschwinden.}

\NFolio{HE26a}{218}Die in Satz 1 genannte Bedingung des Nichtverschwindens aller \(\vartheta\) ist gleichbedeutend mit dieser: Es soll „\(\operatorname{sgn}\lambda\)“ ein Idealklassencharakter mod \(Q\sqrt{D}\) sein. Das ist notwendig und hinreichend, damit mindestens ein \(\vartheta\) für dieses \(Q\), \(D\) nicht identisch verschwindet.

Daß nun in jedem reellen Körper \(K(\sqrt{D})\) unendlich viele nicht identisch verschwindende Reihen \(\vartheta(\tau; 1, 1, Q\sqrt{D})\) existieren, erkennt man so:

Man wähle ein Primideal 1. Grades \(\mathfrak{p}\) in \(K(\sqrt{D})\) so, daß die quadratischen Restcharaktere in \(K(\sqrt{D})\)
\[\left\{\frac{-1}{\mathfrak{p}}\right\} = -1, \quad \left\{\frac{\varepsilon}{\mathfrak{p}}\right\} = +1 \quad (\varepsilon \text{ die positive Grundeinheit}),\]
was bekanntlich möglich ist. Ist dann \(Q\) irgendeine ganze rationale positive Zahl, welche durch \(\mathfrak{p}\) teilbar ist, so ist stets \(\vartheta(\tau; 1, 1, Q\sqrt{D})\) nicht identisch 0. Denn es kann keine Potenz von \(\varepsilon \equiv -1\,(\mathfrak{p})\) sein (a fortiori also nicht mod \(Q\sqrt{D}\)), weil daraus folgen würde, daß \(\left\{\frac{-1}{\mathfrak{p}}\right\} = +1\) ist, gegen die Konstruktion. Also ist jede Einheit, welche \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\), positiv, also nach Satz 1 die Reihe \(\vartheta \not\equiv 0\).

Die Entscheidung der Frage, ob ein bestimmtes vorgelegtes \(\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D})\) identisch verschwindet, hängt von noch tieferen arithmetischen Eigenschaften von \(\varrho\), \(\mathfrak{a}\), \(Q\sqrt{D}\) ab und ist nicht durch ein einfach formulierbares Kriterium zu erledigen.

Jedoch ist die Reihe mit \(\varrho = 0\) immer identisch 0:
\[\vartheta(\tau; 0, \mathfrak{a}, Q\sqrt{D}) \equiv 0.\]
Eine notwendige --- aber nicht hinreichende --- Bedingung für das Nichtverschwinden eines \(\vartheta\) ähnlich wie Satz 1 lautet:

\textbf{Satz 2.} Damit \(\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D})\) nicht identisch verschwindet, ist notwendig, daß jede Einheit \(\varepsilon\) mit \(\varepsilon\varepsilon' = +1\) und der Eigenschaft
\[\EqKey{or-eq-544-6}\varrho\varepsilon \equiv \varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}} \tag{6}\]
positiv ist.

Andernfalls würde sich aus \Go{or-eq-533-4}{(4)} \(\vartheta \equiv 0\) ergeben. Die Bedingung \Go{or-eq-544-6}{(6)} bedeutet:
\[\varepsilon \equiv 1 \left(\mon{\frac{\mathfrak{a}Q\sqrt{D}}{\mathfrak{r}}}\right),\]
wo
\[\mathfrak{r} = (\varrho, \mathfrak{a}, Q\Sic{114}\sqrt{D}),\]
d. h. es muß „\(\operatorname{sgn}\lambda\)“ für die Zahlen \(\lambda\) positiver Norm ein Idealcharakter mod \(\frac{\mathfrak{a}Q\sqrt{D}}{\mathfrak{r}}\) sein.

\NFolio{HE26a}{219}\Head{\SecKey{9-s2}\HeadMark{9-h546}{§ 2. Das Verhalten der Reihen aus den reellquadratischen Körpern bei den Substitutionen τ + 1 und −1/τ}§ 2.\NL Das Verhalten der Reihen aus den reellquadratischen Körpern bei den Substitutionen \(\tau + 1\) und \(-\frac{1}{\tau}\).}
Um jetzt das Verhalten von \(\vartheta(\tau)\) bei Modulsubstitutionen von \(\tau\) zu untersuchen, stellen wir zunächst fest:

\textbf{Satz 3.} Für jede ganze rationale Zahl \(n\) gilt
\[\EqKey{or-eq-548-7}\vartheta(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) = e^{2\pi i\frac{n\varrho\varrho'}{AQD}} \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}). \tag{7}\]

In der Tat folgt ja aus
\[\mu \equiv \varrho\,(\mathfrak{a}Q\sqrt{D}), \quad \mu' \equiv \varrho'\,(\mathfrak{a}'Q\sqrt{D}), \quad \varrho \equiv 0\,(\mathfrak{a})\]
die Kongruenz
\[\mu\mu' \equiv \varrho\varrho'\ \ModB{\mon{\mathfrak{a}\mathfrak{a}'QD}}\]
und damit die Behauptung \Go{or-eq-548-7}{(7)}.

Das Verhalten der Reihen \(\Phi\) ist wegen des absoluten Betrages \(|\mu\mu'|\) im Exponenten komplizierter als das von \(\vartheta\) und ergibt sich übrigens aus \Go{or-eq-534-5a}{(5a)}.

Um nun festzustellen, welche Änderung \(\vartheta\) bei der Substitution \(-\frac{1}{\tau}\) erfährt, wird man, wegen des arithmetischen Bildungsgesetzes der Reihe, durch die Mellinsche Formel \(\vartheta(\tau)\) durch eine Zetareihe des reellen Körpers \(K(\sqrt{D})\) ausdrücken:
\[\EqKey{or-eq-551-8}\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{1}{2\pi i} \int\limits_{3-i\infty}^{3+i\infty} \frac{\Gamma(s)(AQD)^s}{(2\pi i\tau)^s}\Sic{115} \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} \frac{\operatorname{sgn}\mu}{|N(\mu)|^s} ds. \tag{8}\]
Für Reihen mit solchen Vorzeichencharakteren besteht aber, wie ich gezeigt habe, eine Funktionalgleichung des bekannten Typus, in welcher das \(\Gamma\)-Produkt die Gestalt
\[\Gamma\left(\frac{s+1}{2}\right) \Gamma\left(\frac{s}{2}\right)\]
hat, also im wesentlichen mit \(\Gamma(s)\) identisch ist. Deshalb zeigt der Integrand in \Go{or-eq-551-8}{(8)} beim Übergang von \(s\) zu \(1 - s\) ein besonders einfaches Verhalten, das zu einer einfachen Aussage über \(\Phi\left(-\frac{1}{\tau}\right)\) führt. Macht man nun von der bekannten Darstellung der obigen Zetareihe durch zweifache Thetareihen Gebrauch, so ergibt sich aus \Go{or-eq-551-8}{(8)} eine Darstellung von \(\Phi\) durch diese Thetareihen. Man erhält diesen Zusammenhang direkt, indem man von der elementaren Formel
\[e^{-2\pi t} = \sqrt{t} \int\limits_{-\infty}^{+\infty} e^{+\frac{v}{2}} e^{-\pi t(e^{v} + e^{-v})} dv\] \NFolio{HE26a}{220}ausgeht, welche für \(t\) mit positivem Realteil gilt, hierin \(t\) durch \(t|\mu\mu'|\) und \(v\) durch \(v + \log\left|\frac{\mu}{\mu'}\right|\) ersetzt:
\[e^{-2\pi t|\mu\mu'|} = \sqrt{t}\,|\mu| \int\limits_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{-v})} dv.\]
Nach Multiplikation mit \(\operatorname{sgn}\mu\) und Summation über \(\mu\) erhält man dann links die Reihe \(\Phi\):
\[\Phi(itAQD; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sqrt{t} \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} \mu \int\limits_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{-v})} dv.\]
Jetzt wende man das von der Zetafunktion in \(K(\sqrt{D})\) her bekannte Verfahren an; indem man mit \(\varepsilon\) die Grundeinheit mod \(Q\sqrt{D}\) bezeichnet, die \(> 1\) ist, und nach dem Schema
\[\int\limits_{-\infty}^{+\infty} F(e^{v}) dv = \sum_{n=-\infty}^{+\infty} \int\limits_{-\log\varepsilon}^{+\log\varepsilon} F(e^{v}\varepsilon^{2n}) dv\]
verfährt, findet sich
\[\EqKey{or-eq-551-9}\Phi(itAQD; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sqrt{t} \int\limits_{-\log\varepsilon}^{+\log\varepsilon} e^{\frac{v}{2}} \sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} \mu\, e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{-v})} dv, \tag{9}\]
wo jetzt der Zusatz \((\mu)_{Q\sqrt{D}}\) fortgefallen ist, also in der Tat eine zweifache Thetareihe auftritt. Man sieht, der Integrand ist eine periodische Funktion von \(v\) mit der Periode \(2\log\varepsilon\) und das Integral ist das konstante Glied in der Fourierentwicklung dieser Funktion nach Potenzen von \(e^{\frac{\pi iv}{\log\varepsilon}}\).

Wir haben jetzt nur die Transformationsformel für diese Thetareihe anzuwenden, um die Transformationsformel für \(\Phi\) zu erhalten. Aus der oft benutzten Formel
\[\begin{aligned} &\sum_{\lambda\equiv 0\,(\mathfrak{a})} e^{-\pi t((\lambda + u)^2 e^{v} + (\lambda' + u')^2 e^{-v})} \\ &= \frac{1}{t\sqrt{D} \cdot N(\mathfrak{a})} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{D}}\right)} e^{-\pi\frac{\nu^2 e^{-v} + \nu'^2 e^{v}}{t} + 2\pi i(\nu u + \nu' u')} \end{aligned}\]
folgt durch Differentiation noch\Sic{116} \(u\), indem man darnach \(\mathfrak{a}\) durch \(\mathfrak{a}Q\sqrt{D}\), und \(u\), \(u'\) durch \(\varrho\), \(\varrho'\) ersetzt:
\NFolio{HE26a}{221}\[\EqKey{or-eq-552-10}\begin{aligned} &\sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} \mu\, e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{v})}\Sic{117} \\ &= \frac{-ie^{-v}}{t^2 Q^2 N(\mathfrak{a}) D\sqrt{D}} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}QD}\right)} \nu\, e^{-\frac{\pi}{t}(\nu^2 e^{-v} + \nu'^2 e^{v}) + 2\pi iS(\nu\varrho)} \\ &= \frac{-ie^{-v}}{t^2 Q^3 A^2 D^2\sqrt{D}} \sum_{\nu\equiv 0\,(\mathfrak{a}')} \nu\, e^{-\frac{\pi(\nu^2 e^{-v} + \nu'^2 e^{v})}{tA^2 Q^2 D^2} + 2\pi iS\left(\frac{\nu\varrho}{AQD}\right)}. \end{aligned} \tag{10}\]
Bedenken wir nun, daß \(e^{2\pi iS\left(\frac{\nu\varrho}{AQD}\right)}\) nur von der Restklasse von \(\nu\) mod \(\mathfrak{a}'Q\sqrt{D}\) abhängt, da \(\varrho\) durch \(\mathfrak{a}\) teilbar ist, so wird der Ausdruck \Go{or-eq-551-9}{(9)}\Sic{118} gleich
\[\frac{-2ie^{-v}}{t^2 Q^3 A^2 D^2\sqrt{D}}\Sic{119} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}'Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a}')}} e^{2\pi iS\left(\frac{\alpha\varrho}{AQD}\right)} \sum_{\mu\equiv\alpha\,(\mathfrak{a}'Q\sqrt{D})} \mu\, e^{-\pi\frac{\mu^2 e^{-v} + \mu'^2 e^{-v}}{tA^2 Q^2 D^2}}\Sic{120}.\]
Wendet man diese Transformationsformel auf \Go{or-eq-551-9}{(9)} an und vertauscht darnach \(v\) mit \(-v\), so erhält man
\[\begin{aligned} &\Phi(itAQD; \varrho, \mathfrak{a}, Q\sqrt{D}) \\ &= \frac{-i}{tQ^2 AD\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}'Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a}')}} e^{2\pi iS\left(\frac{\alpha\varrho}{AQD}\right)} \Phi\left(\frac{i}{tAQD}; \alpha, \mathfrak{a}', Q\sqrt{D}\right) \end{aligned}\]
oder
\[\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{1}{\tau Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}'Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a}')}} e^{2\pi iS\left(\frac{\alpha\varrho}{AQD}\right)} \Phi\left(\frac{-1}{\tau}; \alpha, \mathfrak{a}', Q\sqrt{D}\right).\]
Der Übergang von \(\Phi\) zu \(\vartheta\) nach \Go{or-eq-534-5}{(5)} ergibt dann endlich die Hauptformel:

\textbf{Satz 4.}
\[\vartheta\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) = \frac{-\tau}{Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}'Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}}\Sic{121} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}).\]
In der Summe durchläuft \(\alpha\) ein volles System mod \(\mathfrak{a}Q\sqrt{D}\) inkongruenter Zahlen, die \(\equiv 0\,(\mathfrak{a})\) sind. Falls \(\mathfrak{a}\) zu \(Q\sqrt{D}\) prim angenommen wird, können wir auch sagen: \(\alpha\) durchläuft ein volles Restsystem mod \(Q\sqrt{D}\), das durch \(\mathfrak{a}\) teilbar ist.

Da \(\tau + 1\) und \(-\frac{1}{\tau}\) die Erzeugenden der Modulgruppe sind, so ergibt sich aus Satz 3 und 4 für eine beliebige Modulsubstitution \(\frac{a\tau + b}{c\tau + d}\):
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{c\tau + d}\] \NFolio{HE26a}{222}ist eine lineare homogene Kombination der \(\vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D})\) mit demselben \(\mathfrak{a}\), \(Q\sqrt{D}\) mit konstanten Koeffizienten.

Die Berechnung dieser Koeffizienten werden wir nach einer Methode vornehmen, welche nicht davon Gebrauch macht, wie viele dieser \(\vartheta(\tau)\) linear unabhängig sind. Da diese Methode ohne Änderung auch auf die aus imaginären quadratischen Körpern entspringenden Reihen übertragen werden kann, sollen zuerst diese Reihen hinsichtlich ihres Verhaltens bei den Transformationen \(\tau + 1\) und \(-\frac{1}{\tau}\) untersucht werden.

\Head{\SecKey{9-s3}\HeadMark{9-h556}{§ 3. Die Reihen aus den imaginär-quadratischen Zahlkörpern und ihr Verhalten bei den Substitutionen τ + 1 und −1/τ}§ 3.\NL Die Reihen aus den imaginär-quadratischen Zahlkörpern und ihr Verhalten bei den Substitutionen \(\tau + 1\) und \(-\frac{1}{\tau}\).}
Es sei in diesem Paragraphen \(K(\sqrt{D})\) ein imaginärer quadratischer Körper mit der Diskriminante \(D\). Hier mögen \(Q\), \(\varrho\), \(\mathfrak{a}\), \(A\) die entsprechende Bedeutung haben wie früher im reellen Körper. Wir setzen jetzt
\[\EqKey{or-eq-557-11}\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} e^{2\pi i\tau\frac{\mu\mu'}{AQ|D|}}. \tag{11}\]
Die große Vereinfachung ist, daß hier keine mit den Einheiten zusammenhängende Summationsbedingung auftritt. In \Go{or-eq-557-11}{(11)} haben wir eine zweifache Thetareihe vor uns. Ihr Verhalten bei Modulsubstitutionen von \(\tau\) ist --- vor allem für den Fall \(\varrho = 0\) --- bereits mehrfach untersucht worden, aber noch nicht in der für unsere Zwecke erforderlichen Allgemeinheit; da auch die Methoden der Untersuchung z. B. in der zitierten Arbeit von H. Weber komplizierter sind, so hat es vielleicht auch Interesse, auf einfacherem, direktem Wege den ganzen erforderlichen Formelapparat kurz abzuleiten.

Zunächst ist wieder für jede ganze rationale Zahl \(n\)
\[\vartheta(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) = e^{2\pi i\frac{n\varrho\varrho'}{AQ|D|}} \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}). \tag{12}\]

Ferner gilt für beliebige komplexe \(u\), \(u'\) die bekannte Transformationsformel:
\[\EqKey{or-eq-559-13}\sum_{\mu\equiv 0\,(\mathfrak{a})} e^{-2\pi t(\mu + u)(\mu' + u')} = \frac{1}{|\sqrt{DN(\mathfrak{a}^2)}|t} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{D}}\right)} e^{-\frac{2\pi}{t}\nu\nu' + 2\pi i(\nu u + \nu' u')}. \tag{13}\]
Ersetzt man hier \(\mathfrak{a}\) durch \(\mathfrak{a}Q\sqrt{D}\), nimmt dann \(u = \varrho\), \(u' = \varrho'\), so ergibt eine kleine Umformung sofort
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{i}{\tau Q|\sqrt{D}|} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta\left(-\frac{1}{\tau}; \alpha, \mathfrak{a}, Q\sqrt{D}\right)\] \NFolio{HE26a}{223}oder

\textbf{Satz 5.}
\[\vartheta\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) = \frac{-i\tau}{Q|\sqrt{D}|} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\tau, \alpha; \mathfrak{a}\Sic{122}, Q\sqrt{D}). \tag{14}\]
Im übrigen verschwindet von diesen \(\vartheta\) keines identisch; es gelten für sie noch folgende Beziehungen:
\[\begin{aligned} \vartheta(\tau; \varepsilon\varrho, \mathfrak{a}, Q\sqrt{D}) &= \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) \quad \text{für jede Einheit } \varepsilon \text{ von } K(\sqrt{D}). \\ \vartheta(\tau; \varrho_1, \mathfrak{a}, Q\sqrt{D}) &= \vartheta(\tau; \varrho_2, \mathfrak{a}, Q\sqrt{D}), \quad \text{wenn } \varrho_1 \equiv \varrho_2\,(\mathfrak{a}Q\sqrt{D}), \\ \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) &= \vartheta(\tau; \varrho', \mathfrak{a}', Q\sqrt{D}). \end{aligned}\]

Der Vollständigkeit halber definieren wir noch für imaginäre Körper eine \emph{zweite Gattung von Funktionen}. Wir differentiieren \Go{or-eq-559-13}{(13)} nach \(u'\) und erhalten:
\[\begin{aligned} &\sum_{\mu\equiv 0\,(\mathfrak{a})} (\mu + u) e^{-2\pi t(\mu + u)(\mu' + u')} \\ &= \frac{-i}{|\sqrt{DN(\mathfrak{a}^2)}|t^2} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{D}}\right)} \nu' e^{-\frac{2\pi\nu\nu'}{t} + 2\pi i(\nu u + \nu' u')}. \end{aligned}\]
Führen wir jetzt ein neues Funktionszeichen ein:
\[\vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} \mu\, e^{2\pi i\tau\frac{\mu\mu'}{|AQD|}}, \tag{15}\]
so ergibt sich für diese Funktion:

\textbf{Satz 6.}
\[\vartheta_2\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) = \frac{-i\tau^2}{Q|\sqrt{D}|} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta_2(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}) \tag{16}\]
und überdies unmittelbar
\[\begin{aligned} \vartheta_2(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) &= e^{2\pi i\frac{n\varrho\varrho'}{|AQD|}} \vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \\ \vartheta_2(\tau; \varepsilon\varrho, \mathfrak{a}, Q\sqrt{D}) &= \varepsilon\vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) \quad \text{für jede Einheit } \varepsilon, \\ \vartheta_2(\tau; \varrho_1, \mathfrak{a}, Q\sqrt{D}) &= \vartheta_2(\tau; \varrho_2, \mathfrak{a}, Q\sqrt{D}), \quad \text{wenn } \varrho_1 \equiv \varrho_2\,(\mathfrak{a}Q\sqrt{D}), \\ \vartheta_2(\tau; \lambda\varrho, \lambda\mathfrak{a}, Q\sqrt{D}) &= \lambda\vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \quad \text{wenn } \lambda\mathfrak{a} \text{ ganz.} \end{aligned}\]

Im folgenden wird nun gezeigt, wie sich alle so definierten Funktionen bei beliebigen Modulinstitutionen\Sic{123} verhalten.

\NFolio{HE26a}{224}\Head{\SecKey{9-s4}\HeadMark{9-h564}{§ 4. Das Verhalten der beiden Funktionsklassen bei beliebigen Modulsubstitutionen}§ 4.\NL Das Verhalten der beiden Funktionsklassen bei beliebigen Modulsubstitutionen.}
Es sei also nun \(K(\sqrt{D})\) ein reeller oder imaginärer quadratischer Körper mit der Diskriminante \(D\). Wir schreiben die oben gefundenen Formeln nun so, daß \(D > 0\) und \(D < 0\) in einer Formel zusammengefaßt werden. Es bedeute
\[s = \operatorname{sgn} D, \quad \sqrt{D} \text{ sei positiv oder positiv imaginär.}\]
Dann gilt
\[\begin{aligned} \vartheta(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) &= e^{s2\pi i\frac{n\varrho\varrho'}{AQD}} \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \\ \vartheta_2(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) &= e^{s2\pi i\frac{n\varrho\varrho'}{AQD}} \vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \end{aligned} \tag*{I.}\]
\[\EqKey{or-eq-565-II}\begin{aligned} \vartheta\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) &= \frac{-s\tau}{Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}), \\ \vartheta_2\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) &= \frac{\tau^2}{Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta_2(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}). \end{aligned} \tag*{II.}\]
Endlich folgt noch unmittelbar aus der Reihe für \(\vartheta\):

Für jedes ganze rationale positive \(n\) ist
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = C(n, Q\sqrt{D}) \sum_{\substack{\alpha\equiv\varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}} \\ \alpha \text{ mod } n\mathfrak{a}Q\sqrt{D}}} \vartheta(n\tau; \alpha, \mathfrak{a}, nQ\sqrt{D}). \tag*{III.}\]
Dabei ist \(C(n, Q\sqrt{D}) = 1\), wenn \(D < 0\). Im Falle \(D > 0\) ist \(C(n, Q\sqrt{D})\) die Anzahl der Einheiten mod \(Q\sqrt{D}\), welche mod \(nQ\sqrt{D}\) nicht assoziiert sind. Die Formel drückt nur die Tatsache aus, daß die Restklasse \(\varrho\) mod \(\mathfrak{a}Q\sqrt{D}\) aus allen Restklassen \(\alpha\) mod \(n\mathfrak{a}Q\sqrt{D}\) besteht, wo \(\alpha \equiv \varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}\). Genau dieselbe Formel gilt auch für \(\vartheta_2\).

Nun sei endlich \(\frac{a\tau + b}{c\tau + d}\) eine beliebige Modulsubstitution. Für \(c = 0\) ist das Verhalten der \(\vartheta\) bei dieser Substitution unmittelbar durch I. gegeben.

Sei also \(c \neq 0\), und, ohne Einschränkung der Allgemeinheit, \(c > 0\). Wir setzen ferner das Hilfsideal \(\mathfrak{a}\), das ja nur hinsichtlich seiner Klasse in Frage kommt, als teilerfremd zu \(cQD\) voraus Wegen der Identität
\[\frac{a\tau + b}{c\tau + d} = \frac{a}{c} - \frac{1}{c(c\tau + d)}\] \NFolio{HE26a}{225}ist nun nach III., indem \(n = c\) gesetzt wird:
\[\begin{aligned} \vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) &= C(c, Q\sqrt{D}) \sum_{\substack{\alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \alpha \text{ mod } c\mathfrak{a}Q\sqrt{D}}} \vartheta\left(a - \frac{1}{c\tau + d}; \alpha, \mathfrak{a}, cQ\sqrt{D}\right) \\ &= C(c, Q\sqrt{D}) \sum_{\substack{\alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \alpha \text{ mod } c\mathfrak{a}Q\sqrt{D}}} e^{s\frac{2\pi i\alpha\alpha'a}{cAQD}} \vartheta\left(-\frac{1}{c\tau + d}; \alpha, \mathfrak{a}, cQ\sqrt{D}\right). \end{aligned}\]

Nach II. ist dies, abgesehen von dem Faktor \(C(c, Q\sqrt{D})\),
\[\begin{aligned} &= \frac{-s(c\tau + d)}{cQ\sqrt{D}} \sum_{\substack{\alpha, \beta \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \beta\equiv 0\,(\mathfrak{a})}} e^{s2\pi i\frac{a\alpha\alpha'}{cAQD} + 2\pi iS\left(\frac{\alpha\beta'}{cAQD}\right)} \vartheta(c\tau + d; \beta, \mathfrak{a}, cQ\sqrt{D}) \\ &= \frac{-s(c\tau + d)}{cQ\sqrt{D}} \sum_{\substack{\alpha, \beta \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \beta\equiv 0\,(\mathfrak{a})}} e^{s2\pi i\frac{a\alpha\alpha'}{cAQD} + 2\pi iS\left(\frac{\alpha\beta'}{cAQD}\right) + s2\pi i\frac{d\beta\beta'}{cAQD}} \vartheta(c\tau; \beta, \mathfrak{a}, cQ\sqrt{D}). \end{aligned}\]

Wir finden nun, daß der Koeffizient
\[\varphi(\varrho, \beta) = \sum_{\substack{\alpha \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}}} e^{s2\pi i\frac{a\alpha\alpha'}{cAQD} + 2\pi iS\left(\frac{\alpha'\beta}{cAQD}\right) + s2\pi i\frac{d\beta\beta'}{cAQD}}\]
nur von dem Werte von \(\beta\) mod \(\mathfrak{a}Q\sqrt{D}\), nicht mod \(c\mathfrak{a}Q\sqrt{D}\) abhängt. Denn eine einfache Umformung ergibt wegen \(ad - bc = 1\)
\[\varphi(\varrho - sd\beta, \beta) = \sum_{\substack{\alpha \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})}} \exp\left\{2\pi i\frac{sa\alpha\alpha'}{cAQD} - 2\pi i\frac{bS(\alpha'\beta) - sbd\beta\beta'}{AQD}\right\}.\]
Wegen \(\alpha \equiv \varrho\,(\mathfrak{a}Q\sqrt{D})\) ist dies aber
\[= e^{+2\pi i\frac{sbd\beta\beta' - bS(\varrho'\beta)}{AQD}} \sum_{\substack{\alpha \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})}} e^{2\pi i\frac{sa\alpha\alpha'}{cAQD}}\]
und hierin kommt es offenbar nur auf den Wert von \(\beta\) mod \(\mathfrak{a}Q\sqrt{D}\) an. Die letzte Summe ist wieder \(\varphi(\varrho, 0)\); also gilt
\[\varphi(\varrho - sd\beta, \beta) = e^{2\pi i\frac{sbd\beta\beta' - bS(\varrho'\beta)}{AQD}} \varphi(\varrho, 0), \tag{17}\]
\[\EqKey{or-eq-570-18}\varphi(\varrho, \beta) = e^{-2\pi i\frac{sbd\beta\beta' + bS(\varrho'\beta)}{AQD}} \varphi(\varrho + sd\beta, 0). \tag{18}\] \NFolio{HE26a}{226}So haben wir also erhalten:
\[\begin{aligned} \frac{\vartheta\left(\frac{a\tau + b}{ct + d}; \varrho, a, Q\sqrt{D}\right)}{-s(c\tau + d)\,C(c, Q\sqrt{D})}\Sic{124}\Sic{125} Q\sqrt{D} \cdot c &= \sum_{\substack{\beta\equiv 0\,(\mathfrak{a}) \\ \beta \text{ mod } c\mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \beta)\,\vartheta(c\tau; \beta, \mathfrak{a}, cQ\sqrt{D}) \\ &= \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma) \sum_{\substack{\beta\equiv\gamma\,(\mathfrak{a}Q\sqrt{D}) \\ \beta \text{ mod } c\mathfrak{a}Q\sqrt{D}}} \vartheta(c\tau; \beta, \mathfrak{a}, cQ\sqrt{D}). \\ &= \frac{1}{C(c, Q\sqrt{D})} \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma)\,\vartheta(\tau; \gamma, \mathfrak{a}, Q\sqrt{D}). \end{aligned}\]
Also schließlich
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{-s(c\tau + d)} cQ\sqrt{D} = \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma)\vartheta(\tau; \gamma, \mathfrak{a}, Q\sqrt{D}); \tag{19}\]
und ganz ebenso kommt für \(\vartheta_2\)
\[\frac{\vartheta_2\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{(c\tau + d)^2} cQ\sqrt{D} = \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma)\vartheta_2(\tau; \gamma, \mathfrak{a}, Q\sqrt{D}).\]

Diese allgemeingültigen Formeln nehmen nun eine sehr einfache Gestalt an, wenn wir über die Substitution \(a\), \(b\), \(c\), \(d\) geeignete Voraussetzungen machen. Es stellt sich nämlich heraus, daß für \(c \equiv 0\ \ModB{\mon{QD}}\) von den \(\varphi(\varrho, \gamma)\) nur \(\varphi(\varrho, -sa\varrho)\) von Null verschieden ist, und nach \Go{or-eq-570-18}{(18)} dann nur noch die Bestimmung von \(\varphi(0, 0)\) erforderlich ist. Die etwas mühsamen Rechnungen lassen sich durch den Kunstgriff nochmaliger Benutzung der Fundamentalformeln \Go{or-eq-565-II}{(II)} vereinfachen, indem wir zuerst für
\[d \equiv 0\ \ModB{\mon{QD}}\]
nach \Go{or-eq-570-18}{(18)} schließen:
\[\varphi(\varrho, \beta) = e^{-2\pi i\frac{bS(\varrho\beta')}{AQD}} \varphi(\varrho, 0)\]
und damit erhalten
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{-s(c\tau + d)} cQ\sqrt{D} = \varphi(\varrho, 0) \sum_{\substack{\beta\equiv 0\,(\mathfrak{a}) \\ \beta \text{ mod } \mathfrak{a}Q\sqrt{D}}} e^{-2\pi i\frac{bS(\varrho\beta')}{AQD}} \vartheta(\tau; \beta, \mathfrak{a}, Q\sqrt{D}).\]

Hierauf wenden wir nun noch einmal \Go{or-eq-565-II}{(II)} an, indem wir \(-\frac{1}{\tau}\) statt \(\tau\) schreiben:
\NFolio{HE26a}{227}\[\begin{aligned} \frac{\vartheta\left(\frac{b\tau - a}{d\tau - c}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{-s(d\tau - c)} c\tau Q\sqrt{D} &= \varphi(\varrho, 0) \sum_{\beta} e^{-2\pi i\frac{bS(\varrho\beta')}{AQD}} \vartheta\left(-\frac{1}{\tau}; \beta, \mathfrak{a}, Q\sqrt{D}\right) \\ &= \frac{-s\tau\varphi(\varrho, 0)}{Q\sqrt{D}} \sum_{\substack{\beta, \alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \beta\equiv\alpha\equiv 0\,(\mathfrak{a})}} e^{-2\pi i\frac{bS(\varrho\beta')}{AQD} + 2\pi i\frac{S(\alpha'\beta)}{AQD}} \vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}). \end{aligned}\]

Nun ist aber
\[\sum_{\substack{\beta \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \beta\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\beta(\alpha' - b\varrho')}{AQD}\right)} = \left\{\begin{aligned} &0, \text{ wenn } \alpha' - b\varrho' \not\equiv 0\,(\mathfrak{a}'Q\sqrt{D}), \\ &|N(Q\sqrt{D})|, \text{ wenn } \alpha' - b\varrho' \equiv 0\,(\mathfrak{a}'Q\sqrt{D}). \end{aligned}\right.\]
Somit ergibt sich für \(d \equiv 0\,(QD)\), \(c > 0\)
\[\EqKey{or-eq-573-20}\frac{\vartheta\left(\frac{b\tau - a}{d\tau - c}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{d\tau - c} = s\frac{\varphi(\varrho, 0)}{c} \vartheta(\tau; b\varrho, \mathfrak{a}, Q\sqrt{D}). \tag{20}\]
Dabei ist
\[\varphi(\varrho, 0) = \sum_{\substack{\alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \alpha \text{ mod } c\mathfrak{a}Q\sqrt{D}}} e^{s\frac{2\pi ia\alpha\alpha'}{cAQD}}.\]
Wegen
\[bc \equiv -1\ \ModB{\mon{QD}} \text{ und } (c, A) = 1\]
können wir hier
\[\alpha \equiv -\varrho bc + \lambda AQ\sqrt{D}\ \ModB{\mon{c\mathfrak{a}Q\sqrt{D}}}\]
ansetzen, worin dann \(\lambda\) ein volles Restsystem mod \(c\) durchläuft. Dadurch wird
\[\varphi(\varrho, 0) = e^{-s2\pi i\frac{ab\varrho\varrho'}{AQD}} \sum_{\lambda \text{ mod } c} e^{-s2\pi i\frac{aAQ\lambda\lambda'}{c}}.\]

Die hier auftretende Summe erweist sich nun zunächst als unabhängig von \(aAQ\); denn da \(c\) zur Diskriminante prim ist, gibt es nach den bekannten Sätzen über Normenreste eine zu \(c\) teilerfremde ganze Zahl \(\gamma\) des Körpers, so daß
\[\gamma\gamma' \equiv -saAQ\ \ModB{\mon{c}}.\]

Da mit \(\lambda\) auch \(\gamma\lambda\) ein volles Restsystem mod \(c\) durchläuft, ist die Summe in der Tat von \(a\), \(A\), \(Q\) unabhängig und ist offenbar das Produkt der Summen
\[F(p^m) = \sum_{\lambda \text{ mod } p^m} e^{2\pi i\frac{\lambda\lambda'}{p^m}},\]
wo \(p^m\) die höchste in \(c\) aufgehende Potenz der Primzahl \(p\) ist. Die Reduktion von \(m\) auf \(m - 1\) ergibt nun (\(m \geqq 2\))
\NFolio{HE26a}{228}\[\begin{aligned} F(p^m) &= \sum_{\lambda \text{ mod } p^{m-1}} \sum_{\omega \text{ mod } p} e^{2\pi i\frac{(\lambda + \omega p^{m-1})(\lambda' + \omega' p^{m-1})}{p^m}} \\ &= \sum_{\lambda \text{ mod } p^{m-1}} e^{2\pi i\frac{\lambda\lambda'}{p^m}} \sum_{\omega \text{ mod } p} e^{2\pi iS\left(\frac{\omega'\lambda}{p}\right)} \\ &= p^2 \sum_{\substack{\lambda \text{ mod } p^{m-1} \\ \lambda\equiv 0\,(p)}} e^{2\pi i\frac{\lambda\lambda'}{p^m}} = p^2 F(p^{m-2}). \end{aligned}\]
Für gerade \(m\) ist also
\[F(p^m) = p^m.\]
Für ungerade \(m\)
\[F(p^m) = p^m \cdot \frac{F(p)}{p}.\]

Zerfällt nun erstens \(p\) in \(K(\sqrt{D})\) in zwei Faktoren \(\mathfrak{p}\), \(\mathfrak{p}'\), so wähle man eine ganze durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}'\) teilbare Zahl \(\varkappa\) in \(K\), dann erhält man ein volles Restsystem mod \(p\) in der Gestalt
\[\varkappa n_1 + \varkappa' n_2,\]
wo \(n_1\), \(n_2\) je ein volles Restsystem mod \(\mathfrak{p}'\) bzw. mod \(\mathfrak{p}\) d. h. ein volles rationales Restsystem mod \(p\) durchlaufen. Da
\[N(\varkappa n_1 + \varkappa' n_2) \equiv (\varkappa'^2 + \varkappa^2) n_1 n_2\ \ModB{\mon{p}} \text{ und } \varkappa^2 + \varkappa'^2\]
zu \(p\) prim ist, so ist
\[F(p) = \sum_{n_1 n_2 \text{ mod } p} e^{2\pi i\frac{n_1 n_2}{p}} = p, \text{ wenn } p \text{ zerfällt.}\]
Ist zweitens \(p\) auch in \(K(\sqrt{D})\) Primideal, so wähle man eine Primitivzahl \(\gamma\) mod \(p\) in \(K(\sqrt{D})\).

Wegen
\[\gamma^p \equiv \gamma'\ \ModB{\mon{p}}\]
ist
\[N(\gamma) \equiv \gamma^{p+1}\ \ModB{\mon{p}},\]
und wenn \(u\) die Zahlen \(1\), \(2\), \(3\), \(\ldots\), \(p^2 - 1\) durchläuft, erhält man in
\[N(\gamma^u) \equiv \gamma^{u(p+1)}\ \ModB{\mon{p}}\]
jede rationale zu \(p\) prime Restklasse mod \(p\) genau \((p + 1)\) mal, weil
\[\gamma^{u(p+1)} \equiv \gamma^{v(p+1)}\ \ModB{\mon{p}},\]
wenn
\[u(p + 1) \equiv v(p + 1), \text{ d. h. } u \equiv v \left(\mon{\frac{p^2 - 1}{p + 1}}\right).\]
Also ist
\[F(p) = 1 + (p + 1) \sum_{n=1}^{p-1} e^{2\pi i\frac{n}{p}} = -p, \text{ wenn } p \text{ in } K \text{ nicht zerfällt.}\] \NFolio{HE26a}{229}In jedem Falle ist also unter Einführung des allgemeinen quadratischen Restsymbols von Jacobi
\[\begin{aligned} F(p) &= \left(\frac{D}{p}\right) p, \\ F(p^m) &= \left(\frac{D}{p^m}\right) p^m, \\ \varphi(\varrho, 0) &= e^{-s\frac{2\pi iab\varrho\varrho'}{AQD}} \left(\frac{D}{c}\right) c \quad (c > 0, d \equiv 0\,(QD)) \end{aligned}\]
und wegen \Go{or-eq-573-20}{(20)} endlich
\[\frac{\vartheta\left(\frac{b\tau - a}{d\tau - c}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{d\tau - c} = s\left(\frac{D}{c}\right) e^{-s\frac{2\pi iab\varrho\varrho'}{AQD}} \vartheta(\tau; b\varrho, \mathfrak{a}, Q\sqrt{D}).\]

Indem wir die entsprechenden Überlegungen auch für \(\vartheta_2\) anstellen und dann die Substitutionskoeffizienten anders bezeichnen, erhalten wir schließlich

\textbf{Satz 7.} Sei \(\frac{a\tau + b}{c\tau + d}\) eine Substitution der Kongruenzuntergruppe \(\Gamma_0(QD)\), welch letztere durch
\[c \equiv 0\ \ModB{\mon{QD}}\]
definiert ist, dann gilt
\[\begin{aligned} \frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{c\tau + d} &= \left(\frac{D}{d}\right) e^{s\frac{2\pi iab\varrho\varrho'}{AQD}} \vartheta(\tau; a\varrho, \mathfrak{a}, Q\sqrt{D}), \\ \frac{\vartheta_2\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{(c\tau + d)^2} &= \left(\frac{D}{d}\right) e^{s\frac{2\pi iab\varrho\varrho'}{AQD}} \vartheta_2(\tau; a\varrho, \mathfrak{a}, Q\sqrt{D}). \end{aligned}\]
In dieser Formulierung gelten die Sätze für beliebige Vorzeichen von \(d\), wenn das Symbol
\[\left(\frac{D}{n}\right) = \chi(n)\]
in der bekannten Weise für negative \(n\) so definiert wird, daß
\[\chi(-n) = \operatorname{sgn} D \cdot \chi(n).\]
Alsdann ist \(\chi(n_1) = \chi(n_2)\), wenn \(n_1 \equiv n_2\ \ModB{\mon{D}}\), ohne Rücksicht auf das Vorzeichen.

Hieraus folgt

\textbf{Satz 8.} \(\omega_2^{-1}\vartheta\left(\frac{\omega_1}{\omega_2}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)\) sind Modulformen in \(\omega_1\), \(\omega_2\) von der Dimension \(-1\), welche bei allen homogenen Substitutionen der Hauptkongruenzuntergruppe der Stufe \(|QD|\) invariant bleiben.

Die \(\omega_2^{-2}\vartheta_2\left(\frac{\omega_1}{\omega_2}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)\) sind Modulformen derselben Stufe, aber von der Dimension \(-2\).

\NFolio{HE26a}{230}\Head{\SecKey{9-s5}\HeadMark{9-h583}{§ 5. Numerische Beispiele}§ 5.\NL Numerische Beispiele.}
Die niedersten Werte von \(QD\), wofür es nicht-identisch-verschwindende Reihen aus reellen Körpern gibt, sind die Werte
\[\begin{array}{rrrrrrr} & QD = & 12, & 15, & 16, & 20, & 21\phantom{.} \\ \text{mit} & D = & 12, & 5, & 8, & 5, & 21. \end{array}\]

Die Untersuchung dieser Reihen ergibt das Resultat:

1) \textbf{\(D = 12\). \(Q = 1\).} Unter den Reihen \(\vartheta(\tau; \varrho, 1, \sqrt{12})\) sind nur diejenigen nicht \(\equiv 0\), wo \(\varrho\) zu 12 teilerfremd ist, und diese vier für \(\varrho = \pm 1\), \(\pm(2 + \sqrt{3})\) stimmen bis aufs Vorzeichen überein. Aus Satz 4 folgt dann
\[\begin{aligned} \vartheta\left(-\frac{1}{\tau}; 1, 1, \sqrt{12}\right) &= -i\tau\,\vartheta(\tau; 1, 1, \sqrt{12}), \\ \vartheta(\tau + 1; 1, 1, \sqrt{12}) &= e^{\frac{2\pi i\tau}{12}}\Sic{126} \vartheta(\tau; 1, 1, \sqrt{12}). \end{aligned}\]

Mithin stimmt diese Funktion bis auf einen konstanten Faktor (der sich als \(= 1\) erweist) mit der 12. Wurzel aus der Diskriminante
\[\Delta(\tau) = e^{2\pi i\tau} \prod_{n=1}^{\infty} (1 - e^{2\pi in\tau})^{24}\]
überein, und wir erhalten so eine --- formal neue --- Reihenentwicklung für \(\sqrt[12]{\Delta}\), für welche bisher nur die dem Körper \(K(\sqrt{-1})\) angehörige Darstellung
\[\begin{aligned} \sqrt[12]{\Delta(\tau)} &= \vartheta(\tau; 1, 1, 3\sqrt{-4}) - \vartheta(\tau; 1 + 3(1 + i), 1, 3\sqrt{-4}) \\ &= \sum_{m,n=-\infty}^{+\infty} (-1)^{m+n} e^{\frac{\pi i\tau}{12}((6m+1)^2 + (6n+1)^2)} \end{aligned}\]
bekannt war. Die Identität beider Darstellungen läßt sich auch rein arithmetisch beweisen.

2) \textbf{\(D = 5\). \(Q = 3\).} Unter den Reihen \(\vartheta(\tau; \varrho, 1, 3\sqrt{5})\) verschwinden wieder diejenigen identisch, wo \(\varrho\) mit 15 einen von 1 verschiedenen gemeinsamen Teiler besitzt. Von den übrigen 32 Reihen verschwinden noch weitere 16, während die letzten 16 Reihen zu je 8 bis aufs Vorzeichen übereinstimmen. Es bleiben so nur \emph{zwei linear unabhängige} Reihen, welche wir abkürzend als
\[\begin{aligned} \vartheta_1(\tau) &= \vartheta(\tau; 1, 1, 3\sqrt{5}) \\ \vartheta_2(\tau) &= \vartheta(\tau; 2, 1, 3\sqrt{5}) \end{aligned}\] \NFolio{HE26a}{231}bezeichnen. Aus Satz 4 ergibt sich dann
\[\begin{aligned} \vartheta_1(\tau + 1) &= e^{\frac{2\pi i}{15}} \vartheta_1(\tau) \\ \vartheta_2(\tau + 1) &= e^{\frac{2\pi i \cdot 4}{15}} \vartheta_2(\tau) \end{aligned} \tag*{a)}\]
\[\begin{gathered} \begin{aligned} \frac{\vartheta_1\left(\frac{-1}{\tau}\right)}{\tau} \sqrt{5} &= (\zeta^{-1} - \zeta)\vartheta_1(\tau) + (\zeta^{-2} - \zeta^2)\vartheta_2(\tau) \\ \frac{\vartheta_2\left(\frac{-1}{\tau}\right)}{\tau} \sqrt{5} &= (\zeta^{-2} - \zeta^2)\vartheta_1(\tau) + (\zeta - \zeta^{-1})\vartheta_2(\tau) \end{aligned} \\ (\zeta = e^{\frac{2\pi i}{5}}). \end{gathered} \tag*{b)}\]

Hieraus folgt, daß \(\vartheta_1(\tau) \cdot \sqrt[3]{\Delta}\) und \(\vartheta_2(\tau) \cdot \sqrt[3]{\Delta}\) die Substitutionen der homogenen Ikosaedergruppe in zwei Variablen erfahren, und der Stufe 5 angehören. Der Quotient \(\frac{\vartheta_1}{\vartheta_2}\) erfährt bei den Substitutionen der Modulgruppe die 60 Substitutionen der inhomogenen Ikosaedergruppe und erweist sich weiterhin als identisch mit dem Kleinschen Hauptmodul der Stufe 5, derjenigen Modulfunktion, welche im Fundamentalbereich der Gruppe \(\Gamma(5)\) jeden Wert genau einmal annimmt.

3) Ich betrachte schließlich noch den Fall \textbf{\(Q = 1\), \(D = 21\).} Die Klassenzahl in \(K(\sqrt{21})\) im weiteren Sinne ist 1. Wegen
\[\vartheta(\tau; \varrho, \mathfrak{a}, \sqrt{21}) = \vartheta(\tau; \varrho', \mathfrak{a}', \sqrt{21})\]
und
\[\varrho \equiv -\varrho'\ \ModB{\mon{\mathfrak{a}\sqrt{21}}} \text{ für } \mathfrak{a} = (\sqrt{21})\]
verschwinden die Reihen \(\vartheta\), deren Ideal \(\mathfrak{a}\) nicht der engeren Hauptklasse angehört. Es bleiben also nur die \(\vartheta\) mit \(\mathfrak{a} = 1\) zu untersuchen; der Kürze halber mag weiterhin in der Bezeichnung \(\vartheta(\tau; \varrho, 1, \sqrt{21})\) das dritte Argument 1 fortgelassen werden. Für die Grundeinheit \(\varepsilon\) gilt
\[\varepsilon = \frac{5 + \sqrt{21}}{2} \equiv 13\ \ModB{\mon{\sqrt{21}}}; \quad \varepsilon^2 \equiv 1\ \ModB{\mon{\sqrt{21}}}.\]
Wegen
\[\varepsilon \equiv 13 \equiv -1\ \ModB{\mon{\sqrt{7}}}\]
verschwinden alle \(\vartheta(\tau; \varrho, \sqrt{21})\), wo \((\varrho, 3) \neq 1\). Die 12 primitiven Restklassen mod \(\sqrt{21}\) erzeugen zu je vieren, die sich um die Faktoren \(\pm 1\), \(\pm\varepsilon\) unterscheiden, im wesentlichen dieselben Funktionen \(\vartheta(\tau; \varrho, \sqrt{21})\); es bleiben unter diesen in der Tat drei linear unabhängige, etwa für
\[\varrho = 1, 2, 4.\]
Dazu kommen noch die zu 7 nicht teilerfremden Reste \(\pm 7\), so daß \NFolio{HE26a}{232}insgesamt genau \emph{vier linear unabhängige} \(\vartheta(\tau; \varrho, \sqrt{21})\) existieren, nämlich \(\varrho = 1,\penalty300  2,\penalty300  4,\penalty300  7\).

Insbesondere gilt nach Satz 7 für \(c \equiv 0\ \ModB{\mon{21}}\)
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; 7, \sqrt{21}\right)}{c\tau + d} = \left(\frac{21}{|d|}\right) e^{2\pi i\frac{ab}{3}} \vartheta(\tau; 7a, \sqrt{21}).\]
Wegen
\[a \equiv \pm 1\ \ModB{\mon{3}} \text{ ist } d \equiv a \equiv \left(\frac{d}{3}\right)\ \ModB{\mon{3}}\]
und daher
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; 7, \sqrt{21}\right)}{c\tau + d} = \left(\frac{d}{7}\right) e^{2\pi i\frac{ab}{3}} \vartheta(\tau; 7, \sqrt{21}).\]

Betrachtet man daneben die aus dem imaginären Körper \(K(\sqrt{-7})\) stammende Reihe
\[\varphi(\tau) = \vartheta(\tau; 7 + \sqrt{-7}, 1, 3\sqrt{-7}),\]
so gilt für sie nach Satz 7 bei \(c \equiv 0\,(21)\) die Gleichung
\[\frac{\varphi\left(\frac{a\tau + b}{c\tau + d}\right)}{c\tau + d} = \left(\frac{-7}{d}\right) e^{2\pi i\frac{8ab}{3}} \varphi(\tau),\]
weil
\[a(7 + \sqrt{-7}) \equiv \pm(7 + \sqrt{-7})\ \ModB{\mon{3\sqrt{-7}}}.\]

Das Produkt
\[\varphi(\tau) \cdot \vartheta(\tau; 7, 1, \sqrt{21})\]
bleibt also bei \(\Gamma_0(21)\) invariant und ist ein Integrand 1. Gattung für diese Gruppe. Durch diese Eigenschaft ist diese Funktion bis auf einen konstanten Faktor völlig bestimmt, da \(\Gamma_0(21)\) das Geschlecht 1 hat.

\Head{\SecKey{9-s6}\HeadMark{9-h594}{§ 6. Die Teilwerte der Weierstraßschen Funktion ζ(u)}§ 6.\NL Die Teilwerte der Weierstraßschen Funktion \(\zeta(u)\).}
Eine dritte und am meisten an der Oberfläche liegende Methode zur Konstruktion von Modulformen \((-1)\)-ter Dimension, von der bisher kaum Gebrauch gemacht wurde, besteht in der Benutzung der Teilwerte der Weierstraßschen Zetafunktion. Diese Funktion ist bekanntlich durch die Reihe
\[\zeta(u) = \zeta(u; \omega_1, \omega_2) = \frac{1}{u} + \sum_{w}{}' \left\{\frac{1}{u - w} + \frac{1}{w} + \frac{u}{w^2}\right\}\]
definiert, wobei
\[w = m_1\omega_1 + m_2\omega_2;\]
\(m_1\), \(m_2\) durchlaufen alle Paare ganzer rationaler Zahlen exkl. 0, 0; \(u\) ist unbeschränkt veränderlich, \(\omega_1\), \(\omega_2\) sind so beschaffen, daß \NFolio{HE26a}{233}\(\tau = \frac{\omega_1}{\omega_2}\) positiv imaginären Teil hat. Setzt man
\[\eta_1(\omega_1, \omega_2) = \zeta\Sic{127}\left(\frac{\omega_1}{2}\right), \quad \eta_2 = \zeta\Sic{128}\left(\frac{\omega_2}{2}\right),\]
so ist für alle \(u\)
\[\EqKey{or-eq-595-21}\zeta(u + \omega_i) = \zeta(u) + \eta_i \quad (i = 1, 2), \tag{21}\]
und daraus folgt für beliebige Modulsubstitutionen
\[\EqKey{or-eq-595-22}\begin{aligned} \eta_1(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2) &= a\eta_1(\omega_1, \omega_2) + b\eta_2(\omega_1, \omega_2), \\ \eta_2(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2) &= c\eta_1(\omega_1, \omega_2) + d\eta_2(\omega_1, \omega_2), \end{aligned} \tag{22}\]
\(\eta_1\), \(\eta_2\) transformieren sich also kogredient mit \(\omega_1\), \(\omega_2\). Wir führen nun die Teilwerte von \(\zeta(u)\) ein, indem wir für eine positive ganze rationale Zahl \(N\) und zwei beliebige ganze rationale \(k_1\), \(k_2\) (wobei nur \(\frac{k_1}{N}\), \(\frac{k_2}{N}\) nicht beides ganze Zahlen sein sollen) setzen:
\[Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right) = \zeta\left(\frac{k_1\omega_1 + k_2\omega_2}{N}; \omega_1, \omega_2\right) - \frac{k_1}{N}\eta_1 - \frac{k_2}{N}\eta_2.\]
Aus \Go{or-eq-595-21}{(21)} folgt zunächst
\[Z\left(\omega_1, \omega_2; \frac{k_1 + N}{N}, \frac{k_2}{N}\right) = Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right),\]
also hängt allgemein \(Z\) nur ab von den Restklassen \(k_1\), \(k_2\) mod \(N\). Da ferner für jede Modulsubstitution
\[\zeta(u, a\omega_1 + b\omega_2, c\omega_1,\Sic{129} d\omega_2) = \zeta(u, \omega_1, \omega_2),\]
so ist nach \Go{or-eq-595-21}{(21)}, \Go{or-eq-595-22}{(22)}
\[\begin{aligned} &Z\left(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right) \\ &= \zeta\left(\frac{(ak_1 + ck_2)\omega_1 + (bk_1 + dk_2)\omega_2}{N}; \omega_1, \omega_2\right) - \frac{ak_1 + ck_2}{N}\eta_1 - \frac{bk_1 + dk_2}{N}\eta_2 \\ &= Z\left(\omega_1, \omega_2; \frac{ak_1 + ck_2}{N}, \frac{bk_1 + dk_2}{N}\right). \end{aligned}\]

\textbf{Satz 9.} Die \(N^2 - 1\) Funktionen
\[Z\left(\omega_1, \omega_2; \frac{k_2}{N}, \frac{k_1}{N}\right) \quad (k_1, k_2 = 0, 1, \ldots, N - 1, k_1 + k_2 > 0)\]
erleiden bei beliebigen Modulsubstitutionen nur eine Permutation und bleiben insbesondere invariant bei den Substitutionen der Hauptkongruenzuntergruppe \(N\)-ter Stufe \(\Gamma(N)\).

Für \(N = 2\) verschwinden diese \(Z\) identisch; für \(N > 2\) ist dagegen mindestens eines von 0 verschieden.

\NFolio{HE26a}{234}Um die Entwickelung nach Potenzen von \(e^{\frac{2\pi i\tau}{N}}\) einfach herzuleiten, gehen wir von der Tatsache aus, daß
\[\zeta(u) = \frac{\sigma'(u)}{\sigma(u)}\]
die logarithmische Ableitung der \(\sigma\)-Funktion ist, die ihrerseits mit der Weierstraßschen Funktion \(\vartheta_1(v, \tau)\) so zusammenhängt:
\[\sigma(u, \omega_1, \omega_2) = \omega_2 e^{\frac{\eta_2 u^2}{2\omega_2}} \vartheta_1\left(\frac{u}{\omega_2}, \frac{\omega_1}{\omega_2}\right),\]
wobei
\[\vartheta_1(v, \tau) = A(e^{\pi iv} - e^{-\pi iv}) \prod_{n=1}^{\infty} (1 - e^{2\pi in\tau} e^{2\pi iv})(1 - e^{2\pi in\tau} e^{-2\pi iv}).\]
\(A\) ist von \(u\), \(v\) unabhängig. Hieraus folgt, wenn
\[v = \frac{u}{\omega_2}\]
gesetzt wird,
\[\begin{aligned} \zeta(u, \omega_1, \omega_2)\omega_2 &= \eta_2\Sic{130} \cdot v + \pi i\frac{e^{\pi iv} + e^{-\pi iv}}{e^{\pi iv} - e^{-\pi iv}} \\ &\quad - 2\pi i \sum_{n=1}^{\infty} \left\{\frac{e^{2\pi in\tau + 2\pi iv}}{1 - e^{2\pi in\tau + 2\pi iv}} - \frac{e^{2\pi in\tau - 2\pi iv}}{1 - e^{2\pi in\tau - 2\pi iv}}\right\}. \end{aligned}\]
Wegen der Legendreschen Relation
\[\eta_2\omega_1 - \eta_1\omega_2 = 2\pi i\]
ergibt sich also, wenn man setzt
\[\begin{gathered} \omega_2 Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right) = Z\left(\tau; \frac{k_1}{N}; \frac{k_2}{N}\right), \\ \frac{Z\left(\tau_1, \frac{k_1}{N}, \frac{k_2}{N}\right)}{2\pi i}\Sic{131} = \frac{k_1}{N} - \frac{1}{2}\Sic{132} \\ - \frac{1}{1 - e^{2\pi i\frac{k_1\tau + k_2}{N}}} - \sum_{n=1}^{\infty} (\psi_n(k_1, k_2) - \psi_n(-k_1, -k_2)), \end{gathered}\]
wobei
\[\psi_n(k_1, k_2) = \frac{e^{2\pi i\frac{nN + k_1}{N}\tau + 2\pi i\frac{k_2}{N}}}{1 - e^{2\pi i\frac{nN + k_1}{N}\tau + 2\pi i\frac{k_2}{N}}}.\]
Ist nun erstens
\[0 < k_1 \leqq N - 1,\]
so findet man
\[\frac{Z\left(\tau; \frac{k_1}{N}, \frac{k_2}{N}\right)}{2\pi i} = \frac{k_1}{N} - \frac{1}{2} - \sum_{\substack{m_1\equiv k_1\,(N) \\ m_1 m_2 > 0}} e^{2\pi i\tau\frac{m_1 m_2}{N} + 2\pi i\frac{m_2 k_2}{N}} \operatorname{sgn} m_1.\] \NFolio{HE26a}{235}Dagegen für
\[\begin{gathered} k_1 = 0 \text{ (wobei dann } k_2 \not\equiv 0\ \ModB{\mon{N}}), \\ \frac{Z\left(\tau; 0, \frac{k_2}{N}\right)}{2\pi i} = \frac{1}{2i} \operatorname{cotg}\frac{k_2\pi}{N} - \sum_{m_1 \cdot m_2 > 0} e^{2\pi i\tau m_1 m_2 + 2\pi i\frac{m_2 k_2}{N}} \operatorname{sgn} m_1. \end{gathered}\]

Für manche Zwecke ist es bequemer, mit einem linear äquivalenten System \(Z^*\) zu operieren, definiert durch
\[\EqKey{or-eq-599-23}\begin{aligned} \frac{Z^*(\tau; k_1, b)}{2\pi i} &= \frac{1}{N}\Sic{133} \sum_{k_2=0}^{N-1} e^{-2\pi i\frac{bk_2}{N}} Z\left(\tau; \frac{k_1}{N}, \frac{k_2}{N}\right) \\ &= c(k_1, b) - \sum_{\substack{\left.\begin{subarray}{l} m_1\equiv k_1 \\ m_2\equiv b \end{subarray}\right.\,\ModB{\mon{N}} \\ m_1 m_2 > 0}} e^{2\pi i\tau\frac{m_1 m_2}{N}} \operatorname{sgn} m_1 \\ &\quad \left(\begin{aligned} &b, k_1 = 0, 1, 2, \ldots, N - 1 \\ &k_1 + b > 0 \end{aligned}\right), \\ c(k_1, b) &= 0, \text{ wenn } 0 < k_1 \leqq N - 1, \quad 0 < b \leqq N - 1, \\ c(k_1, 0) &= \frac{k_1}{N} - \frac{1}{2}, \\ c(0, b) &= \frac{b}{N} - \frac{1}{2}. \end{aligned} \tag{23}\]

Ich bemerke endlich noch, daß man diese Funktionen ohne Benutzung der \(\zeta\)- oder \(\vartheta\)-Funktion unmittelbar aus den verallgemeinerten Poincaréschen Reihen von der Dimension \(-1\) erhält, welche definiert sind als Wert der analytischen Funktion von \(s\)
\[\sum_{\substack{m_1\equiv k_1\ \ModB{\mon{N}} \\ m_2\equiv k_2\ \ModB{\mon{N}}}} \frac{1}{(m_1\tau + m_2)|m_1\tau + m_2|^s} \text{ für } s = 0.\]

\Head{\SecKey{9-s7}\HeadMark{9-h601}{§ 7. Lineare Relationen zwischen den drei Funktionsklassen}§ 7.\NL Lineare Relationen zwischen den drei Funktionsklassen.}
Die erste Grundfrage ist die nach den linearen Relationen mit konstanten Koeffizienten, welche zwischen den drei Arten von elliptischen Modulformen \((-1)\)-ter Dimension und gegebener Stufe bestehen. Diese Frage führt nun sehr tief in die Arithmetik der Zahlkörper hinein.

Was zunächst die linearen Abhängigkeiten allein zwischen den \(Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right)\) betrifft, so lassen sich unmittelbar einige davon angeben. Man findet für die formal einfacheren Reihen \(Z^*\) aus \Go{or-eq-599-23}{(23)} die Gleichungen
\[\begin{aligned} Z^*\left(\frac{k_1}{N}, \frac{k_2}{N}\right) &= -Z^*\left(\frac{-k_1}{N}, \frac{-k_2}{N}\right), \\ Z^*\left(\frac{k_1}{N}, \frac{k_2}{N}\right) &= Z^*\left(\frac{k_2}{N}, \frac{k_1}{N}\right). \end{aligned}\] \NFolio{HE26a}{236}Die genauere Untersuchung von außerdem noch bestehenden Relationen wird diejenigen Exponenten \(m_1\),\Sic{134} \(m_2\) in der Potenzreihe nach \(e^{\frac{2\pi i\tau}{N}}\) heranziehen, welche möglichst wenig Faktoren besitzen, d. h. entweder Primzahlen sind oder außerdem nur noch die trivialen, durch die Bedingungen \(m_1 \equiv k_1\ \ModB{\mon{N}}\) und \(m_2 \equiv k_2\ \ModB{\mon{N}}\) geforderten Faktoren besitzen. In dieser Hinsicht ist eine charakteristische Eigenschaft der Koeffizienten zu formulieren:

\textbf{Satz 10.} Sei \(\sum\limits_{n=0}^{\infty} c\left(\frac{n}{N}\right) e^{2\pi i\tau\frac{n}{N}}\) die Entwicklung einer beliebigen Linearkombination der \(Z^*\) von der Stufe \(N\). Für zwei beliebige positive Primzahlen \(p\), \(q\), welche nicht in \(N\) aufgehen, und für jeden positiven Teiler \(N_0\) von \(N\) ist dann
\[c\left(\frac{p}{N_0}\right) = c\left(\frac{q}{N_0}\right), \text{ wenn } p \equiv q\ \ModB{\mon{N}}.\]

Der Satz trifft offenbar zu für jedes \(Z^*\), also auch für jede Funktion der linearen Schar. In diesem Satze findet sich die Herkunft der Reihen aus dem rationalen Zahlkörper und den ihm zugehörigen \(L\)-Reihen am deutlichsten ausgedrückt.

Es existieren ferner lineare Relationen zwischen den Reihen aus den imaginär-quadratischen Körpern einerseits und den aus dem rationalen Zahlkörper andererseits. Daß es überhaupt solche Relationen gibt, ist ja der Sinn der Dirichletschen Klassenzahlbestimmung definiter ganzzahliger quadratischer Formen von zwei Variablen. In moderner Ausdrucksweise entspringt hieraus ja die Gleichung (\(D < -4\))
\[\EqKey{or-eq-606-24}\sum_{\mathfrak{a}} \vartheta(\tau; 0, \mathfrak{a}, \sqrt{D}) = h + 2 \sum_{n,m\geqq 1} \chi(m) e^{2\pi i\tau nm}. \tag{24}\]
Die Summation ist über die Repräsentanten \(\mathfrak{a}\) der verschiedenen Idealklassen von \(K(\sqrt{D})\) zu erstrecken, \(h\) ist die Klassenzahl von \(K(\sqrt{D})\) und
\[\chi(m) = \left(\frac{D}{m}\right)\]
das quadratische Restsymbol von Jacobi-Kronecker mit der Eigenschaft
\[\chi(m) = \pm\chi(n), \text{ wenn } m \equiv \pm n\ \ModB{\mon{D}}, \quad m, n > 0.\]
Erweitern wir dann die Definition von \(\chi(m)\) auf negative Argumente, indem wir setzen
\[\chi(-m) = -\chi(m),\] \NFolio{HE26a}{237}so läßt sich die rechte Seite von \Go{or-eq-606-24}{(24)} schreiben
\[\begin{aligned} &h + \sum_{n \cdot m > 0} \chi(m) \operatorname{sgn} m\, e^{2\pi i\tau nm} \\ &= h + \frac{1}{\sqrt{D}} \sum_{a=1}^{|D|-1} \chi(a) \sum_{\substack{m_1\equiv a\,(D) \\ m_1 \cdot m_2 > 0}}\Sic{135} \operatorname{sgn} m_1\, e^{2\pi i\tau m_1 m_2 + 2\pi i\frac{am_2}{|D|}} \\ &= h + \sum_{a=1}^{|D|-1} \chi(a) \left\{\frac{a}{|D|} - \frac{1}{2} - \frac{Z\left(\tau; 0, \frac{a}{D}\right)}{2\pi i\sqrt{D}}\Sic{136}\right\}. \end{aligned}\]
Somit besteht also die Gleichung
\[\sum_{\mathfrak{a}} \vartheta(\tau; 0, \mathfrak{a}, \sqrt{D}) = -\sum_{a=1}^{|D|-1} \chi(a) \frac{Z\left(\tau; 0, \frac{a}{|D|}\right)}{2\pi i\sqrt{D}} + h + \sum_{a=1}^{|D|-1} \chi(a) \frac{a}{|D|}.\]
Da nun die \(\vartheta\) und \(Z\) Modulformen der Stufe \(|D|\) sind, so muß die Konstante auf der rechten Seite den Wert 0 haben, das gibt die Dirichletsche Klassenzahlformel und gleichzeitig eine lineare Relation zwischen den \(Z\) und \(\vartheta\).

Die Untersuchung weiterer etwa noch bestehender Relationen dieser Art führt auf die Theorie der Geschlechter quadratischer Formen, und zwar gerade in der Gestalt der analytischen Zahlentheorie, welche ebenfalls das Werk von Dirichlet ist. Eine ausführlichere Darstellung der so entstehenden Relationen, indes ohne den Nachweis der Vollständigkeit des Systems, findet sich in den Arbeiten von H. Weber\FnAgain{} aus dem Jahre 1893. Analog zu Satz 10 gilt für diese Reihen, wie auch für die Reihen aus den reellen quadratischen Körpern:

\textbf{Satz 11.} In der Reihe
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{n=0}^{\infty} c\left(\frac{n}{|QD|}\right) e^{2\pi i\tau\frac{n}{|DQ|}}\]
ist der Koeffizient
\[c\left(\frac{n}{|QD|}\right) = 0,\]
falls \(n\) eine (nicht in \(QD\) aufgehende) Primzahl in genau erster Potenz enthält, welche in \(K(\sqrt{D})\) nicht zerfällt.

In diesem Zusammenhang ist nun die Tatsache wichtig, daß die Gesamtheit der Reihen aus imaginär-quadratischen Zahlkörpern und die Gesamtheit der \(Z\)-Reihen sicher nicht linear äquivalent sind. Wir beweisen nämlich folgende beiden Sätze:

\textbf{Satz 12.} Es gibt \(Z\)-Reihen, welche sich nicht als lineare Kombinationen von Reihen aus imaginär-quadratischen Zahlkörpern darstellen lassen, z. B. die Reihe \(Z^*(\tau; \frac{1}{5}, \frac{1}{5})\).

\NFolio{HE26a}{238}Es seien nämlich \(D_1\), \(D_2\), \(\ldots\), \(D_r\) die Diskriminanten von \(r\) beliebigen imaginären quadratischen Zahlkörpern, und \(Q_1\), \(\ldots\), \(Q_r\) seien beliebige positive ganze rationale Zahlen. Wenn dann \(p\) eine positive, in keinem der \(Q_i\), \(D_i\) aufgehende Primzahl ist, so ist nach Satz 11 notwendig (aber nicht hinreichend), damit in der Potenzentwicklung für eine Reihe \(\vartheta\) mit dem Modul \(Q_i\sqrt{D_i}\) die Potenz
\[e^{2\pi i\tau\frac{p}{5}}\]
einen von Null verschiedenen Koeffizienten besitzt, das Zerfallen der Primzahl \(p\) in \(K(\sqrt{D_i})\), also die Bedingung
\[\left(\frac{D_i}{p}\right) = +1.\]

Wir wählen nun die Primzahl \(p\) folgendermaßen: Es bedeute \(D_i^*\) denjenigen Bestandteil von \(D_i\), der aus \(D_i\) durch Fortlassen eines eventuell vorhandenen Faktors 5 entsteht:
\[\begin{aligned} D_i^* &= \frac{D_i}{5}, \text{ wenn } D_i \text{ durch 5 teilbar,} \\ D_i^* &= D_i \text{ in den andern Fällen.} \end{aligned}\]
Dann ist jedes \(D_i^*\) eine negative ganze Zahl, und es gibt daher unendlich viele rationale Primzahlen \(q\), wofür die \(r\) Bedingungen
\[\left(\frac{D_i^*}{q}\right) = -1 \quad (i = 1, 2, \ldots, r)\]
bestehen. Dies gilt, auch wenn die \(D_i^*\) nicht quadratisch unabhängig sind, weil \(D_i^* < 0\). Es gibt daher, wegen des quadratischen Reziprozitätsgesetzes, jedenfalls eine ganze Restklasse mod \(4D_1^* D_2^* \ldots D_r^*\), etwa \(a\), so daß alle Zahlen \(m\), welche die Eigenschaft haben
\[m \equiv a\ \ModB{\mon{4D_1^* \ldots D_r^*}} \quad (m > 0),\]
auch die \(r\) Bedingungen
\[\left(\frac{D_i^*}{m}\right) = -1\]
erfüllen. Hier ist nun die Zahl 5 kein Faktor von \(4D_1^* \ldots D_r^*\). Also gibt es unendlich viele Primzahlen \(p\) mit der Eigenschaft
\[\begin{aligned} p &\equiv a\ \ModB{\mon{4D_1^* \ldots D_r^*}}, \\ p &\equiv 1\ \ModB{\mon{5}}, \quad p > 0. \end{aligned}\]

Wegen
\[\left(\frac{5}{p}\right) = \left(\frac{p}{5}\right) = +1\]
gilt aber auch
\[\left(\frac{D_i}{p}\right) = \left(\frac{D_i^*}{p}\right) = -1.\] \NFolio{HE26a}{239}Nimmt man unter diesen \(p\) eine solche, die nicht in \(Q_1\), \(Q_2\), \(\ldots\), \(Q_r\) aufgeht, so hat in \(Z^*\left(\tau; \frac{1}{5}, \frac{1}{5}\right)\) die Potenz
\[c^{2\pi i\tau\frac{p}{5}}\Sic{137}\]
einen von Null verschiedenen Koeffizienten, während in jeder Reihe \(\vartheta(\tau,\penalty300  \varrho,\penalty300  \mathfrak{a},\penalty300  Q_i\sqrt{D_i})\) dieses Glied fehlt. Also kann in der Tat dieses \(Z^*\) nicht als lineare Kombination dieser \(\vartheta\) mit konstanten Koeffizienten dargestellt werden.

Umgekehrt gilt aber auch

\textbf{Satz 13.} Es gibt Reihen aus imaginär-quadratischen Körpern, welche sich nicht als lineare Kombination von \(Z\)-Reihen darstellen lassen, z. B. \(\vartheta(\tau; 1, 1, \sqrt{-23})\).

Im Körper \(K(\sqrt{-23})\) ist nämlich die Klassenzahl ungerade und von 1 verschieden, nämlich \(= 3\). Sei \(N\) eine beliebige ganze rationale positive Zahl. Es gibt dann zunächst ein Ideal \(\mathfrak{a}\), welches zu \(N\) prim ist, kein Hauptideal in \(K(\sqrt{-23})\) ist und die Eigenschaft
\[a = N(\mathfrak{a}) \equiv 1\ \ModB{\mon{23}}\]
hat, etwa die 22. Potenz eines zu \(23N\) primen Ideals jener Klasse. Auf Grund der Hilbertschen Normenrest-Theorie gibt es dann auch eine ganze Zahl \(\omega\) in \(K(\sqrt{-23})\), so daß
\[a \cdot N(\omega) \equiv 1\ \ModB{\mon{23N}},\]
d. h. also, es gibt in jener Klasse ein Ideal
\[\mathfrak{r} = \mathfrak{a}\omega,\]
welches die Eigenschaft hat:
\[N(\mathfrak{r}) \equiv 1\ \ModB{\mon{23N}}.\]
Nunmehr wählen wir zwei Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) ersten Grades folgendermaßen aus: \(\mathfrak{p}_1\) sei ein Primideal der Hauptklasse in \(K(\sqrt{-23})\), \(\mathfrak{p}_1 = (\pi_1)\), wo die Zahl \(\pi_1\)
\[\pi_1 \equiv 1\ \ModB{\mon{\sqrt{-23}N}}.\]
Andrerseits sei \(\mathfrak{p}_2\) ein Primideal derart, daß
\[\mathfrak{p}_2\mathfrak{r}\]
gleich einer Zahl \(\alpha\), wo
\[\alpha \equiv 1\ \ModB{\mon{\sqrt{-23}N}}.\]
Alsdann sind
\[p_1 = N(\mathfrak{p}_1), \quad p_2 = N(\mathfrak{p}_2)\]
rationale positive Primzahlen, wo
\[p_1 \equiv p_2 \equiv 1\ \ModB{\mon{23N}}.\] \NFolio{HE26a}{240}Da nach Konstruktion \(p_2\) nicht Norm eines Hauptideals in \(K(\sqrt{-23})\) ist, so ist der Koeffizient \(c(n)\) der Potenz
\[e^{2\pi i\tau\frac{n}{23}}\]
in \(\vartheta(\tau;1,1,\sqrt{-23})\)
\[\begin{aligned} c(p_2)&=0, \\ c(p_1)&=2, \end{aligned}\]
weil \(\pi_1\equiv\pi_1'\equiv 1 \ModB{\mon{N\sqrt{-23}}}\).

In jeder Reihe \(Z^{*}\left(\tau;\frac{k_1}{N},\frac{k_2}{N}\right)\) sind aber die Koeffizienten dieser beiden Potenzen einander gleich, weil \(p_1\equiv p_2 \ModB{\mon{N}}\). Also ist eine lineare Darstellung von \(\vartheta(\tau;1,1,\sqrt{-23})\) durch die \(Z^{*}\) unmöglich.

Endlich gilt nun ein analoger Satz auch für die Reihen aus den reellen quadratischen Körpern, wodurch deren Unabhängigkeit von den beiden anderen Reihentypen sichergestellt ist:

\textbf{Satz 14.} Es gibt Reihen aus reellen quadratischen Körpern, z. B. \(\vartheta(\tau;1,1,29\sqrt{5})\), welche sich nicht als lineare Kombinationen von Reihen aus imaginären Körpern und aus dem rationalen Zahlkörper darstellen lassen.

Zunächst verschwindet nämlich die Reihe \(\vartheta(\tau;1,1,29\sqrt{5})\) nicht identisch, da für \(\varepsilon=\frac{1+\sqrt{5}}{2}\) folgende Kongruenzen \(\mkern-8mu\mon{29}\) gelten:
\[\begin{array}{lll} \varepsilon^{2}\equiv 1+\varepsilon, & \varepsilon^{3}\equiv 1+2\varepsilon, & \varepsilon^{4}\equiv 2+3\varepsilon, \\ \varepsilon^{5}\equiv 3+5\varepsilon, & \varepsilon^{6}\equiv 5+8\varepsilon, & \varepsilon^{7}\equiv 8+13\varepsilon, \\ \varepsilon^{8}\equiv 13-8s\Sic{138}, & \varepsilon^{9}\equiv -8+5\varepsilon, & \varepsilon^{10}\equiv 5-3\varepsilon, \\ \varepsilon^{11}\equiv -3+2\varepsilon, & \varepsilon^{12}\equiv 2-\varepsilon, & \varepsilon^{13}\equiv -1+\varepsilon, \\ & \varepsilon^{14}\equiv 1. & \end{array}\]
Wegen
\[\begin{aligned} \varepsilon&\equiv -2 \ModB{\mon{\sqrt{5}}}, \\ \varepsilon^{2}&\equiv -1 \ModB{\mon{\sqrt{5}}} \end{aligned}\]
gibt es daher keine positive Einheit, welche \(\equiv -1 \mon{29\sqrt{5}}\) wäre. Also ist nach Satz 1 die Reihe \(\vartheta\) nicht identisch Null.

Wir zeigen nun, daß keine Relation
\[\EqKey{or-eq-621-25}\vartheta(\tau;1,1,29\sqrt{5})=\sum_{i=1}^{r}C_i\vartheta(\tau;\varrho_i,\mathfrak{a}_i,Q_i\sqrt{D_i})+\sum_{a,b}C(a,b)Z\left(\tau;\frac{a}{N},\frac{b}{N}\right) \tag{25}\]
möglich ist, wo die \(Q_i\), \(D_i\), \(N\) willkürlich, aber mit negativen \(D_i\) gewählt sind, und die \(C_i\), \(C(a,b)\) konstant. Setzen wir wieder
\[D_i^{*}=\frac{D_i}{(D_i,5\cdot 29)},\] \NFolio{HE26a}{241}wo
\[\begin{gathered} (D_i^{*},5\cdot 29)=1, \\ N=N^{*}\cdot 5^{u}\cdot 29^{v},\quad \text{ wo }\quad (N^{*},5\cdot 29)=1, \end{gathered}\]
so gibt es zunächst eine ungerade ganze rationale positive Zahl \(a\), so daß
\[\left(\frac{D_i^{*}}{a}\right)=-1\quad (i=1,2,\ldots,r)\]
und folglich auch für alle \(m\) mit
\[\begin{gathered} m\equiv a (\mon{4D_1^{*},D_2^{*},\ldots,D_r^{*}}\Sic{139}),\quad m>0, \\ \left(\frac{D_i^{*}}{m}\right)=-1,\quad i=1,\ldots,r. \end{gathered}\]

In \(K(\sqrt{5})\) ist ferner jede ganze rationale Zahl ein Normenrest \(\mkern-8mu\mon{4D_1^{*}\cdot D_2^{*}\ldots D_r^{*}}\). Es gibt also eine ganze Zahl \(\omega\) in \(K(\sqrt{5})\), so daß
\[\omega\omega'\equiv a \ModB{\mon{4D_1^{*}\ldots D_r^{*}}},\]
wobei wir nun noch
\[\omega \text{ prim zu } Q_1\cdot Q_2\ldots Q_r\cdot N^{*}\]
voraussetzen.

Jetzt wählen wir endlich zwei nicht in \(Q_1\ldots Q_r\) aufgehende Primzahlen ersten Grades \(\pi_1\), \(\pi_2\) in \(K(\sqrt{5})\) derart, daß
\[\begin{aligned} \pi_1&\equiv\pi_2\equiv\omega \ModB{\mon{4D_1^{*}\ldots D_r^{*}N^{*}}}, \\ \pi_1&\equiv\pi_2\equiv 1 \ModB{\mon{29^{1+v}\cdot 5^{1+u}}}, \end{aligned}\]
aber
\[\begin{aligned} &\pi_1 \text{ total positiv,} \\ &\pi_2 \text{ total negativ.} \end{aligned} \tag{26}\]
Dann sind die Normen
\[p_1=N(\pi_1),\quad p_2=N(\pi_2)\]
positive rationale Primzahlen mit den Eigenschaften
\[\begin{aligned} p_1&\equiv p_2\equiv\omega\omega'\equiv a \ModB{\mon{4D_1^{*}\cdots D_r^{*}N^{*}}}, \\ p_1&\equiv p_2\equiv 1 \ModB{\mon{29^{1+v}\cdot 5^{1+u}}}. \end{aligned}\]
Hieraus folgt
\[p_1\equiv p_2 \ModB{\mon{5^{u}\cdot 29^{v}\cdot N^{*}}},\quad \text{ also }\quad \ModB{\mon{N}}.\]
Ferner
\[\begin{gathered} \left(\frac{D_i^{*}}{p_1}\right)=\left(\frac{D_i^{*}}{p_2}\right)=-1\quad (i=1,2\ldots r), \\ \left(\frac{5}{p_1}\right)=\left(\frac{p_1}{5}\right)=+1,\quad \left(\frac{5}{p_2}\right)=+1, \\ \left(\frac{29}{p_1}\right)=\left(\frac{29}{p_2}\right)=+1, \end{gathered}\] \NFolio{HE26a}{242}also auch
\[\EqKey{or-eq-623-27}\left(\frac{D_i}{p_1}\right)=\left(\frac{D_i}{p_2}\right)=-1. \tag{27}\]
Untersuchen wir jetzt die Koeffizienten \(c(n)\) von
\[e^{2\pi i\tau\frac{n}{5\cdot 29}}\]
auf der linken Seite von \Go{or-eq-621-25}{(25)}. Wir finden
\[\EqKey{or-eq-623-28}\begin{aligned} c(p_1)&=2, \\ c(p_2)&=-2\neq c(p_1). \end{aligned} \tag{28}\]
Auf der rechten Seite treten in den \(\vartheta\)-Reihen diese Potenzen wegen \Go{or-eq-623-27}{(27)} überhaupt nicht auf. In den Zetareihen aber haben beide Potenzen jedenfalls die gleichen Koeffizienten und folglich ergibt sich aus \Go{or-eq-623-28}{(28)} die Unmöglichkeit der angenommenen linearen Relation.

\Right{(Eingegangen am 20. 4. 1926.)}
\selectlanguage{german}\frenchspacing
\UnitStart{10}{No. 10}{10. Klassenzahlrelationen (1926)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1926), pp.~244--249}
\PaperTitle{\NFolio{HE26c}{244}Neue Herleitung der Klassenzahlrelationen von Hurwitz und Kronecker.}
\Center{Von}
\Center{E. Hecke (Hamburg).}
\Center{Vorgelegt in der Sitzung vom 25. Februar 1927.}
\Sp{Hurwitz}\Fn{Über die Klassenzahlrelationen und Modularkorrespondenzen primzahliger Stufe, Ber. d. Sächs. Ges. d. Wiss. zu Leipzig (1885) und: Über Relationen zwischen Klassenzahlen \(\ldots\), Math. Ann. Bd. 25 (1885).} hat als eine besonders bemerkenswerte Anwendung seiner schönen Theorie der Modularkorrespondenzen die Klassenzahlrelationen für beliebige Primzahlstufen aufgestellt, indem er zeigte, daß Summen von Klassenzahlen binärer quadratischer Formen mit gewissen Diskriminanten bis auf elementare Terme die Entwickelungskoeffizienten von Integralen 1. Gattung einer Kongruenzuntergruppe der Modulgruppe sind. Es ist auf diese Art ein unerwarteter und noch sehr undurchsichtiger Zusammenhang zwischen den erwähnten Klassenzahlen und Integralen 1. Gattung hergestellt. Als Beispiel für die Beschaffenheit dieser Relationen diene folgendes:

Es bezeichne \(H(m)\) die Anzahl der Klassen quadratischer ganzzahliger Formen \(ax^{2}+bxy+x\Sic{140}y^{2}\), welche positiv sind und die Diskriminante
\[-m=b^{2}-4ac\]
besitzen. Dabei werden primitive und imprimitive Formen mitgezählt, und Formen der Primitivdiskriminanten \(-4\) bezw. \(-3\) sind mit \(\frac{1}{2}\) bezw. \(\frac{1}{3}\) zu zählen, und \(H(0)=-\frac{1}{12}\). Ferner sei \(q\) eine rationale Primzahl \(>2\) und \(r_1\) eine rationale ganze Zahl mit der Resteigenschaft
\[\begin{gathered} \left(\frac{r_1}{q}\right)=+1 \text{ oder } 0,\quad \left(\frac{r_1-4}{q}\right)=-1. \\ \begin{aligned} \varepsilon_n&=1, \text{ wenn } (n,q)=1 \\ \varepsilon_n&=2, \text{ wenn } n\equiv 0 (q). \end{aligned} \end{gathered}\] \NFolio{HE26c}{245}Für jeden positiven quadratischen Rest \(n \mo{q}\)
\[\varepsilon_{r_1}(q+1)\sum_{\substack{0<k\leqq 2\sqrt{n} \\ k^{2}\equiv r_1n \Mod{q}}}H(4n-k^{2})=2\sum_{\substack{d/n \\ d>0}}d+c_n,\]
wo die Folge der \(c_n\) die Eigenschaft hat:
\[\sum_{n=1}^{\infty}\frac{c_n}{n}e^{2\pi i\frac{n\tau}{q}}=\varphi(\tau)\]
ist ein Integral 1. Gattung der \(q\)-ten Stufe in der Variabeln \(\tau\), d. h.
\[\sum_{n=1}^{\infty}c_ne^{2\pi i\frac{n\tau}{q}}\]
ist eine ganze Modulform der Dimension \(-2\) und der Stufe \(q\), welche in allen rationalen Punkten verschwindet.

Ich will im Folgenden zeigen, daß diese Relationen sich aus einem bekannten Satz über ternäre quadratische Formen außerordentlich einfach herleiten lassen, da die \(c_n\) in einem sehr an der Oberfläche liegenden Zusammenhang mit quaternären quadratischen Formen stehen. Von den quaternären Formen kommt man dann zu den Integralen 1. Gattung bezw. Modulformen der Dimension \(-2\) vermöge der bekannten Tatsache, daß vierfache Thetareihen solche Modulformen darstellen.

Es bedeute \(a_3(n)\) die Anzahl der Auflösungen von
\[n=x^{2}+y^{2}+z^{2}\]
in ganzen rationalen Zahlen \(x\), \(y\), \(z\); ebenso \(a_4(n)\) die Anzahl ebensolcher Lösungen von
\[n=x^{2}+y^{2}+z^{2}+u^{2}.\]
Dann ist offenbar
\[\EqKey{or-eq-631-1}a_4(n)=\sum_{u^{2}\leqq n}a_3(n-u^{2}). \tag{1}\]
Nun besteht einerseits nach \Sp{Gauß} ein Zusammenhang zwischen der Anzahl \(a_3(n)\) und der Klassenzahl binärer quadratischer Formen der negativen Diskriminante \(-n\) oder \(-4n\), während andrerseits \(a_4(n)\) durch Teilersummen von \(n\) ausdrückbar ist:
\[a_4(n)=8\sum_{\substack{d/n \\ d\not\equiv 0(4),\ d>0}}d.\]

\NFolio{HE26c}{246}Die Verknüpfung beider Aussagen ergibt sofort eine Klassenzahlrelation. Um sie aufstellen zu können, ist nur noch die genaue Formel für \(a_3(n)\) nötig; diese lautet bekanntlich\Fn{Siehe etwa P. \Sp{Bachmann}, Die Arithmetik der quadratischen Formen I. Leipzig 1898, pag. 137 ff. und \Sp{Kronecker}, Über die Anzahl der verschiedenen Klassen quadratischer Formen von negativer Diskriminante, Crelles Journal Bd. 57 (1860), pag. 253.}:
\[\begin{aligned} a_3(n)&=0, \text{ wenn } n\equiv 7 \Mod{8}. \\ a_3(n)&=12H(4n), \text{ wenn } n\equiv 1 \text{ oder } 2 \Mod{4} \\ a_3(n)&=6H(4n), \text{ wenn } n\equiv 3 \Mod{8} \\ a_3(4n)&=a_3(n) \text{ für alle ganzen } n. \end{aligned}\]
Die ganz elementare Rekursionsformel \Go{or-eq-631-1}{(1)} verliert ihre formale Einfachheit, wenn man den Ausdruck von \(a_3(n)\) durch Klassenzahlen einträgt, sodaß es mir zweckmäßiger erscheint, weiterhin überhaupt nur mit \(a_3(n)\) zu rechnen.

Nun kann man das Bildungsgesetz dieser Formel durch Hinzunahme von Kongruenzbedingungen und Koeffizienten in mannigfacher Weise variieren und erhält so die Relationen höherer Stufe: Seien \(A\), \(B\) positive ganze rationale teilerfremde Zahlen. Geht man dann von der Form
\[Q_4=A(x^{2}+y^{2}+z^{2})+Bu^{2}\]
aus, so ist offenbar
\[\EqKey{or-eq-633-2}\sum_{u}a_3\left(\frac{n-Bu^{2}}{A}\right)=a(n,Q_4) \tag{2}\]
wo \(a(n,Q_4)\) die Anzahl der ganzzahligen Lösungen \(x\), \(y\), \(z\), \(u\) von \(Q_4=n\) bedeutet und \(a_3(m)=0\), wenn \(m\) nicht ganz ist. \(u\) durchläuft, was nicht noch besonders angeführt sein soll, alle ganzen Zahlen, wofür \(n-Bu^{2}\geqq 0\). Eine entsprechende Formel besteht, wenn man für die vierte Variable \(u\) noch eine Kongruenzbedingung nach einem beliebigen Modul vorschreibt. Endlich kann man, ohne den Zusammenhang mit den Klassenzahlen aufzuheben, auch für \(x\), \(y\), \(z\) noch Kongruenzbedingungen gewisser Art hinzufügen, indem man an Stelle von \(a_3(n)\) die Anzahl der Lösungen von
\[n=x^{2}+y^{2}+z^{2}\]
wählt, wobei für \(x\), \(y\), \(z\) alle diejenigen Kombinationen von Restklassen nach einem Modul \(N\) zugelassen werden, welche zur Folge \NFolio{HE26c}{247}haben, daß ihre Quadratsumme eine beliebig vorgeschriebene Restklasse \(\mkern-8mu\mo{N}\) ist.

Alle so erhaltenen Relationen sind nach Inhalt und Beweis von rein arithmetischem Charakter. Will man nun die Bedeutung der rechten Seite von \Go{or-eq-633-2}{(2)}, welche von der quaternären Form abhängt, und deren Zusammenhang mit den elliptischen Modulfunktionen erkennen, so hat man die analytische Funktion von \(\tau\)
\[\begin{aligned} \varphi(\tau)&=\sum_{n=0}^{\infty}a(n,Q_4)e^{2\pi i\frac{n\tau}{M}} \\ &=\sum_{x,y,z,u}e^{2\pi i\frac{A(x^{2}+y^{2}+z^{2})+Bu^{2}}{M}\tau} \end{aligned}\]
heranzuziehen, wo \(M\) eine geeignet zu wählende, nur von \(A\), \(B\) und den Kongruenzbedingungen abhängende positive ganze rationale Zahl ist. Diese vierfache Thetareihe ist dann eine ganze Modulform von der Dimension \(-2\) und der Stufe \(M\). Zu jeder solchen Thetareihe gibt es aber, wie ich an anderer Stelle\Fn{Theorie der Eisensteinschen Reihen höherer Stufe \(\ldots\) Abhdlg. a. d. Math. Seminar d. Hamburg. Univ. (1927).} gezeigt habe, eine lineare Kombination von \(p\)-Teilwerten der Stufe \(M\), etwa \(P(\tau)\), derart, daß \(\varphi(\tau)-P(\tau)\) eine in allen rationalen Punkten verschwindende ganze Modulform, also ein Integral\Sic{141} 1. Gattung ist. Trägt man das bekannte Koeffizientengesetz der \(P(\tau)\) ein, so ergibt sich
\[a(n,Q_4)=\sum_{\substack{d/n \\ d>0}}x\left(d,\frac{n}{d}\right)d+c_n,\]
wo \(\frac{c_n}{n}\) die Entwicklungskoeffizienten eines Integrals 1. Gattung der Stufe \(M\) sind, und die \(x(a_1,a_2)\) geeignete nur von den Werten \(a_1\), \(a_2 \mo{M}\) abhängende Zahlen sind.

Die einfachsten Fälle ergeben sich für \(A=B=1\), wenn man etwa noch für \(u\) eine Restklasse nach einem Primzahlmodul \(q\), \(q>2\), vorschreibt. Dann wird \(M=4q\) und es entsteht in \(\varphi(\tau)\) eine Form der Stufe \(4q\),
\[\varphi(\tau)=\sum_{\substack{u\equiv r \Mod{q} \\ x,y,z,u}}e^{2\pi i\tau\frac{x^{2}+y^{2}+z^{2}+u^{2}}{4q}}=\vartheta_1(\tau).\vartheta_2(\tau).\] \NFolio{HE26c}{248}Hierin sind, wie ich in einer Arbeit in dem Riemann-Band\Fn{Zur Theorie der elliptischen Modulfunktionen. Math. Ann. 97 (1926).} der Mathematischen Annalen zeigte,
\[\begin{aligned} \vartheta_1(\tau)&=\sum_{x,y}e^{2\pi i\tau\frac{x^{2}+y^{2}}{4q}}=\vartheta\left(\frac{\tau}{2q}\Sic{142},0,1,\sqrt{-4}\right) \\ \vartheta_2(\tau)&=\sum_{u\equiv r \Mod{q},u,z}e^{2\pi i\tau\frac{u^{2}+z^{2}}{4q}}=\sum_{\substack{\lambda \mo{2q} \\ \lambda\equiv r \Mod{q}}}\vartheta(\tau,\lambda,1,q\sqrt{-4}) \end{aligned}\]
Formen der Stufe \(4q\) und der Dimension \(-1\). Dasselbe gilt auch, wenn wir wählen
\[Q_4=q(x^{2}+y^{2}+z^{2})+u^{2},\]
wo für \(u\) noch Kongruenzbedingungen \(\mkern-8mu\mo{q}\) zugefügt werden können.

Die Herstellung der Relationen genau in der Form von \Sp{Hurwitz} dürfte ziemlich mühsame Rechnungen erfordern, scheint mir aber auch nicht mehr so bedeutungsvoll zu sein, nachdem sich oben gezeigt hat, daß alles nur auf die elementare Rekursionsbeziehung zwischen ternären und quaternären Formen herauskommt; vielmehr scheint mir jetzt die arithmetische Bestimmung von \(a(n,Q_4)\) mittels der Theorie der Quaternionenkörper wünschenswert.

Ich möchte noch eine \emph{Verallgemeinerung der Klassenzahlrelationen} mit dem obigen Ansatz erwähnen: Fügt man zu der Form \(x^{2}+y^{2}+z^{2}\) eine positiv definite Form \(Q_k(u_1,\ldots u_k)\) hinzu, so entsteht die Form
\[Q_{k+3}=x^{2}+y^{2}+z^{2}+Q_k(u_1,\ldots u_k)\]
von \(k+3\) Variabeln und in leichtverständlicher Abkürzung folgt daraus
\[a(n,Q_{k+3})=\sum_{m=0}^{n}a_3(n-m)a(m,Q_k).\]
Wählt man insbesondere auch \(Q_k\) als Summe dreier Quadrate, so folgt
\[\sum_{m=0}^{n}a_3(m)a_3(n-m)=a_6(n), \tag{3}\]
wo \(a_6(n)\) die Anzahl der Darstellungen von \(n\) als Summe von 6 \NFolio{HE26c}{249}Quadraten ist, welche den Wert hat
\[a_6(n)=16\sum_{d/n;\ \frac{n}{d}\equiv 1(4)}d^{2}\operatorname{sgn}d-4\sum_{\substack{d/n \\ d>0}}\left(\frac{-4}{d}\right)d^{2}.\]
Damit haben wir eine \emph{quadratische Klassenzahlrelation}.

Endlich kann man das Rekursionsprinzip auch für die Form \(Q_3\) selbst anwenden und erhält
\[a_3(n)=\sum_{u}a_2(n-u^{2}),\]
wo \(a_2(n)\) die Anzahl der Lösungen von \(n=x^{2}+y^{2}\) bedeutet, und wenn man dafür den bekannten Wert einträgt, ergibt sich
\[a_3(n)=\sum_{\substack{d_1,d_2>0 \\ n-d_1.d_2=\text{Quadratzahl.}}}\left(\frac{-4}{d_1}\right).\]
Diese Formel ist deshalb vielleicht bemerkenswert, weil sie einen rein arithmetisch gewonnenen Ausdruck für die in \(a_3(n)\) steckende Klassenzahl gibt, ohne wie bisher nach \Sp{Dirichlet} einen Grenzprozeß zu benutzen.

Hamburg, 12. Februar 1927.

\selectlanguage{german}\frenchspacing
\UnitStart{11}{No. 11}{11. Verhalten bei Modulsubstitutionen (1927)}
\Source{\emph{J.\ reine angew.\ Math.} 157 (1927), pp.~159--170}
\PaperTitle{\NFolio{HE27b}{159}Über das Verhalten von \(\sum\limits_{m,n}e^{2\pi i\tau\frac{|m^{2}-2n^{2}|}{8}}\) und ähnlichen Funktionen bei Modulsubstitutionen.}
\Center{Von E. Hecke in Hamburg.}
Für die \emph{Dirichlet}schen Reihen \(\sum\limits_{n=1}^{\infty}\frac{a_n}{n^{s}}\) kennt man bisher keine allgemeine Eigenschaft, welche zum Ausdruck bringt, daß es sich um Reihen des speziellen Typus handelt, wo die auftretenden Potenzen \(n^{s}\) die natürlichen Zahlen \(n\) als Basis haben. Bei den eng damit verknüpften Reihen \(\sum\limits_{n=1}^{\infty}a_ne^{-nt}\) ist die Ganzzahligkeit der \(n\) aber restlos durch die Aussage zum Ausdruck gebracht, daß diese Funktion von \(t\) rein periodisch mit der Periode \(2\pi i\) ist. Es scheint daher für die Theorie der \emph{Dirichlet}schen Reihen von Bedeutung, wenn es gelingt, von der einer Reihe \(\sum\frac{a_n}{n^{s}}\) zugeordneten Reihe \(\Sigma a_ne^{-nt}\) neue Eigenschaften zu finden, welche die Periodizität mitbenutzen. Für die \emph{Riemann}sche \(\zeta(s)\) und die \emph{Dedekind}schen Zetafunktionen der imaginären quadratischen Zahlkörper führt diese Fragestellung auf wohlbekannte wichtige Funktionaleigenschaften, welche ungefähr aussagen, daß die betreffenden Potenzreihen elliptische Modulformen einer genau angebbaren Stufe sind, also etwa für alle Substitutionen einer gewissen Kongruenzuntergruppe der Modulgruppe eine Gleichung von dem Typus
\[f\left(\frac{a\tau+b}{c\tau+d}\right)=(c\tau+d)f(\tau)\]
erfüllen.

Ich möchte im folgenden zeigen, daß auch die aus dem reellen quadratischen Körper stammenden Potenzreihen, wie z. B.
\[D(\tau)=\sum_{0<m+n\sqrt{2}<1+\sqrt{2}}\Sic{143}e^{2\pi i\tau\frac{|m^{2}-2n^{2}|}{8}}\]
ähnliche Eigenschaften haben. Es gilt z. B. für dieses \(D(\tau)\) bei der Kongruenzgruppe 8-ter Stufe die Gleichung
\[D\left(\frac{a\tau+b}{c\tau+d}\right)=(c\tau+d)D(\tau)+\Psi\left(\tau,\begin{matrix} ab \\ cd \end{matrix}\right)\quad (c>0),\] \NFolio{HE27b}{160}wo das Zusatzglied \(\Psi(\tau)\) gegenüber dem \(D(\tau)\) die Eigenschaft besitzt, in der ganzen, längs der Halbgraden \(-\infty\cdots-\frac{d}{c}\) aufgeschnittenen \(\tau\)-Ebene regulär zu sein, und übrigens, bei \(\tau=\infty\) eine einfache asymptotische Entwickelung zu besitzen.

Man darf dieser Klasse von Funktionen wohl eine gewisse ehrwürdige historische Bedeutung zuerkennen, da bereits \emph{Dirichlet} in seiner klassischen Arbeit vom Jahre 1840\Fn{Crelles Journal, Bd. 21; Werke, Bd. I, pg. 467.} auf diese Reihen hinweist, ohne irgend eine einfache Eigenschaft für sie angeben zu können. Auch später ist man wiederholt in ähnlichem Zusammenhang auf sie aufmerksam geworden, hat aber auch nichts über sie aussagen können\Fn{\emph{H. Weber}, Zahlentheoretische Untersuchungen aus dem Gebiet der elliptischen Funktionen II. Göttinger Nachrichten 1893, pg. 150. --- Das asymptotische Verhalten dieser Funktionen ist kürzlich in einer Arbeit von \emph{H. Petersson} untersucht worden: Über die Darstellung natürlicher Zahlen durch definite und indefinite quadratische Formen von \(2r\) Variabeln, Abhandlungen a. d. Math. Seminar der Hambg. Univers. Bd. IV (1926).}. Mit den heutigen Hilfsmitteln der Analysis ist ihre Behandlung beinahe selbstverständlich: Übergang zur \emph{Dirichlet}-Reihe durch das \emph{Mellin}sche Integral und Anwendung der Funktionalgleichung der Zetafunktionen des reellen quadratischen Körpers. Daraus folgt das Verhalten bei der Substitution \(-\frac{1}{\tau}\). Für beliebige Modulsubstitutionen schließt man dann nach einer Methode, wie ich es für binäre Thetareihen an anderer Stelle ausgeführt habe\Fn{Im Riemann-Gedächtnisband der Mathematischen Annalen (1927).}.

\Head{\SecKey{11-s1}\HeadMark{11-h644}{§ 1. Umformung der Funktionalgleichung der Zetafunktionen}§ 1. Umformung der Funktionalgleichung der Zetafunktionen.}
In diesem Paragraphen soll eine für viele Zwecke durchsichtigere Form der Funktionalgleichung der Zetafunktionen des reellen quadratischen Körpers hergeleitet werden, die sich dadurch ergibt, daß statt der Funktionen
\[\sum_{\mathfrak{n}}\frac{\chi(\mathfrak{n})}{|N(\mathfrak{n})|^{s}},\]
wo über alle ganzen Ideale \(\mathfrak{n}\) des Körpers summiert wird, nur die Summen über die Ideale \(\mathfrak{n}\) einer bestimmten Restklasse betrachtet werden.

Es sei in dem reellen quadratischen Körper \(K(\sqrt{D})\) mit der Diskriminante \(D\) ein beliebiges ganzes von 0 verschiedenes Ideal \(\mathfrak{a}\) gegeben, seine (positive) Norm sei \(A\), ferner \(Q\) eine ganze rationale positive Zahl, \(\varrho\) eine ganze, durch \(\mathfrak{a}\) teilbare Zahl in \(K\). Wir betrachten die Funktionen
\[\zeta_0(s;\varrho,\mathfrak{a},Q\sqrt{D})=A^{s}\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}}|N(\mu)|^{-1}\Sic{144} \tag{1}\]
\[\zeta_1(s;\varrho,\mathfrak{a},Q\sqrt{D})=A^{s}\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D} \\ (\mu)_{Q\sqrt{D}}}}\Sic{145}\mathit{sgn}N(\mu)\cdot|N(\mu)|^{-s}, \tag{2}\]
worin die Summation über ein volles System \(\mkern-8mu\mo{Q\sqrt{D}}\) nicht-assoziierter ganzer Zahlen \(\mu\) zu erstrecken ist, welche \(\equiv\varrho \Mod{\mathfrak{a}Q\sqrt{D}}\) sind, exkl. \(\mu=0\).

\NFolio{HE27b}{161}Im Hinblick auf die Funktionalgleichungen der \emph{Dedekind}schen Zetafunktionen definieren wir weiter folgende \(\xi\)-Funktionen:
\[\begin{aligned} \xi_0(s;\varrho,\mathfrak{a},Q\sqrt{D})&=\Gamma\left(\frac{s}{2}\right)^{2}\left(\frac{QD}{\pi}\right)^{s}\zeta_0(s;\varrho,\mathfrak{a},Q\sqrt{D}) \\ \xi_1(s;\varrho,\mathfrak{a},Q\sqrt{D})&=\Gamma\left(\frac{s+1}{2}\right)^{2}\left(\frac{QD}{\pi}\right)^{s}\zeta_1(s;\varrho,\mathfrak{a},Q\sqrt{D}). \end{aligned} \tag{3}\]

Diese Funktionen sind regulär für \(\mathfrak{R}(s)>1\). Ihre analytische Fortsetzung wollen wir durch das bekannte Verfahren mit dem \(\Gamma\)-Integral noch kurz direkt herleiten, da die Reduktion auf die Funktionen mit Klassencharakteren wegen der Unterscheidung zwischen eigentlichen und uneigentlichen Charakteren auch nicht einfacher ist.

Zu diesem Zweck ziehen wir folgende bekannte zwei Thetaformeln heran, die wir für positive \(t\), \(t'\) brauchen:
\[\begin{aligned} \sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{-\pi\frac{t\mu^{2}+t'\mu'^{2}}{AQD}}&=\frac{1}{Q\sqrt{D}}\frac{1}{\sqrt{tt'}}\sum_{\lambda\equiv 0(\mathfrak{a})}e^{-\frac{\pi}{AQD}\left(\frac{\lambda^{2}}{t'}+\frac{\lambda'^{2}}{t}\right)+2\pi iS\left(\frac{\lambda'\varrho}{AQD}\right)} \\ &=\frac{1}{Q\sqrt{D}\sqrt{tt'}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}e^{-\frac{\pi}{AQD}\left(\frac{\mu^{2}}{t'}+\frac{\mu'^{2}}{t}\right)} \end{aligned} \tag{1}\]
\[\begin{aligned} &\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi\frac{t\mu^{2}+t'\mu'^{2}}{AQD}} \\ &\quad =\frac{-1}{Q\sqrt{D}(\sqrt{tt'})^{3}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\frac{\pi}{AQD}\left(\frac{\mu^{2}}{t'}+\frac{\mu'^{2}}{t}\right)}. \end{aligned} \tag{2}\]

Durch das \(\Gamma\)-Integral lassen sich dann \(\xi_0\) und \(\xi_1\) durch diese Thetareihen so ausdrücken:
\[\begin{aligned} \xi_0(s,\varrho,\mathfrak{a},Q\sqrt{D})&=2\int\limits_{v=-l}^{+l}\int\limits_{u=0}^{\infty}u^{s}\sum'_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \\ \xi_1(s,\varrho,\mathfrak{a},Q\sqrt{D})&=\frac{2\pi}{AQD}\int\limits_{v=-l}^{+l}\int\limits_{u=0}^{\infty}u^{s+1}\sum'_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u}. \end{aligned}\]

Dabei ist \(\mathfrak{R}(s)>1\) vorausgesetzt, und \(l=l(Q\sqrt{D})\) ist der Logarithmus der Grundeinheit \(\mkern-8mu\mo{Q\sqrt{D}}\). Um hieraus eine für alle \(s\) gültige Darstellung zu erhalten, teilen wir das Integrations-Intervall für \(u\) in die zwei Teilintervalle \(u=0\ldots 1\) und \(u=1\ldots\infty\) und führen im ersten Teil die Transformationsformeln ein. Dabei ist noch das in den Thetas eventuell auftretende konstante Glied zu berücksichtigen. Setzen wir
\[\delta(\varrho)=\delta(\varrho,\mathfrak{a},Q\sqrt{D})=\left\{\begin{aligned} &1, \text{ wenn } \varrho\equiv 0(\mathfrak{a}Q\sqrt{D}) \\ &0 \text{ sonst} \end{aligned}\right\}, \tag{4}\]
so ergibt die geschilderte Umformung:
\NFolio{HE27b}{162}\[\begin{aligned} \xi_0(s;\varrho,\mathfrak{a},Q\sqrt{D})&=\frac{4l}{Q\sqrt{D}(s-1)}-\delta(\varrho)\frac{4l}{s} \\ &\quad +\frac{2}{Q\sqrt{D}}\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{1-s}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum'_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \\ &\quad +2\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{s}\sum'_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \end{aligned}\]
\[\begin{aligned} &\xi_1(s;\varrho,\mathfrak{a},Q\sqrt{D})= \\ &\quad -\frac{2}{Q\sqrt{D}}\frac{\pi}{AQD}\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{2-s}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \\ &\quad +\frac{2\pi}{AQD}\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{s+1}\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u}. \end{aligned}\]

Diese Ausdrücke definieren \(\xi_0\), \(\xi_1\) für alle endlichen komplexen \(s\) als analytische Funktionen, von denen \(\xi_0\) bei \(s=0\), 1 Pole erster Ordnung besitzt, während im übrigen \(\xi_0\), \(\xi_1\) regulär sind. Die gesuchte Funktionaleigenschaft ergibt sich dann unter Benutzung der Gleichung
\[\sum_{\substack{\varrho \mo{\mathfrak{a}Q\sqrt{D}} \\ \varrho\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho\beta'}{AQD}\right)}=\delta(\beta)\cdot Q^{2}D, \text{ wenn } \beta\equiv 0(\mathfrak{a}),\]
in der Gestalt
\[\xi_k(1-s;\beta;\mathfrak{a},Q\sqrt{D})=\frac{(-1)^{k}}{Q\sqrt{D}}\sum_{\substack{\varrho \mon{\mathfrak{a}Q\sqrt{D}} \\ \varrho\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho\beta'}{AQD}\right)}\xi_k(s;\varrho,\mathfrak{a},Q\sqrt{D})(k=0,1). \tag{5}\]

\Head{\SecKey{11-s2}\HeadMark{11-h653}{§ 2. Das Verhalten der Potenzreihen bei der Substitution −1/τ}§ 2. Das Verhalten der Potenzreihen bei der Substitution \(-\frac{1}{\tau}\).}
Die Funktionaleigenschaften von \(\xi_0\), \(\xi_1\) finden sich nun in einer sehr bemerkenswerten Gestalt bei den Potenzreihen wieder, welche den \(\xi_0\), \(\xi_1\) zugeordnet sind. Setzt man für \(t\) mit positivem Realteil
\[\Phi_k(t;\varrho,\mathfrak{a},Q\sqrt{D})=\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}}(\operatorname{sgn}\mu\mu')^{k}e^{-2\pi t\frac{|\mu\mu'|}{AQD}}\quad (k=0,1) \tag{6}\]
(wobei also das Glied mit \(\mu=0\) immer fehlen soll), so folgt bekanntlich aus der \emph{Mellin}schen Formel
\[\begin{aligned} &2\pi i\Phi_k(t;\varrho,\mathfrak{a},Q\sqrt{D}) \\ &\quad =\int\limits_{\frac{3}{2}-i\infty}^{\frac{3}{2}+i\infty}\frac{\Gamma(s)}{(2\pi t)^{s}}(QD)^{s}\zeta_k(s;\varrho,\mathfrak{a},Q\sqrt{D})ds \end{aligned}\]
\NFolio{HE27b}{163}\[=\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)}{\Gamma\left(\frac{s+k}{2}\right)^{2}}\frac{1}{(2t)^{s}}\xi_k(s;\varrho,\mathfrak{a},Q\sqrt{D})ds.\]
Dabei ist \(t^{s}=e^{s\log t}\), wo \(\log t\) den in der rechten Halbebene eindeutigen Zweig bedeutet, welcher für positive \(t\) reell ist.

Für \(k=0\) folgt dann weiter unter Anwendung der Funktionalgleichung von \(\xi_0\) und Berücksichtigung des einzigen Poles \(s=1\) des Integranden
\[\begin{aligned} &2\pi i\Phi_0(t;\varrho,\mathfrak{a},Q\sqrt{D}) \\ &=\frac{1}{Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(-\frac{1}{2})}\frac{\Gamma(1-s)}{\Gamma\left(\frac{1-s}{2}\right)^{2}}\frac{1}{(2t)^{1-s}}\xi_0(s;\beta,\mathfrak{a},Q\sqrt{D})ds \\ &=2\pi i\cdot\frac{2l}{\pi Q\sqrt{D}}\frac{1}{t} \\ &+\frac{1}{Q\sqrt{D}}\sum_{\beta}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(1-s)\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma\left(\frac{1-s}{2}\right)^{2}(2t)^{1-s}}\left(\frac{QD}{\pi}\right)^{s}\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})ds. \end{aligned}\]
Wegen
\[\Gamma\left(\frac{s}{2}\right)\Gamma\left(\frac{s+1}{2}\right)=2^{1-s}\sqrt{\pi}\Gamma(s)\]
ist aber
\[\frac{\Gamma(1-s)\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma\left(\frac{1-s}{2}\right)^{2}}=2^{1-2s}\frac{\Gamma(s)\cos\frac{s\pi}{2}}{\sin\frac{s\pi}{2}},\]
\[\begin{aligned} &\Phi_0(t;\varrho,\mathfrak{a},Q\sqrt{D})=\frac{2l}{\pi Q\sqrt{D}}\frac{1}{t} \\ &+\frac{1}{2\pi i}\frac{1}{t}\frac{1}{Q\sqrt{D}}\sum_{\beta}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)(tQD)^{s}}{(2\pi)^{s}}\cot\frac{s\pi}{2}\cdot\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})ds. \end{aligned}\]

Ebenso folgt
\[\begin{aligned} &\Phi_1(t;\varrho_1\Sic{146},\mathfrak{a},Q\sqrt{D})= \\ &=\frac{-1}{2\pi iQ\sqrt{D}}\frac{1}{t}\sum_{\beta}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)(tQD)^{s}}{(2\pi)^{s}}\operatorname{tg}\frac{s\pi}{2}\cdot\zeta_1(s;\beta,\mathfrak{a},Q\sqrt{D})ds. \end{aligned}\]

Jetzt endlich gehen wir zu derjenigen Funktion \(D(\tau;\varrho,\mathfrak{a},Q\sqrt{D})\) über, deren Untersuchung unser eigentliches Ziel ist:
\[\EqKey{or-eq-657-7}D(\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}},\ \mu\mu'>0}}e^{2\pi i\tau\frac{\mu\mu'}{AQD}}, \tag{7}\]
wobei \(\tau\) eine Variable mit positiv-imaginärem Teil ist. Wesentlich ist die Zusatzbedingung „\(\mu\mu'>0\)“ bei der Summation. Offenbar gilt
\NFolio{HE27b}{164}\[D(it;\varrho,\mathfrak{a},Q\sqrt{D})=\frac{\Phi_0(t,\varrho,\mathfrak{a},Q\sqrt{D})+\Phi_1(t,\varrho,\mathfrak{a},Q\sqrt{D})}{2},\]
und die oben bewiesenen Gleichungen für \(\Phi_0\), \(\Phi_1\) ergeben, wenn wir sie für \(\frac{1}{t}\) an Stelle von \(t\) ansetzen:
\[\begin{aligned} &\left[D\left(\frac{i}{t};\varrho,\mathfrak{a},Q\sqrt{D}\right)-\frac{l}{\pi Q\sqrt{D}}t\right]\cdot\frac{2\pi iQ\sqrt{D}}{t} \\ &=\frac{1}{2}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)(QD)^{s}}{(2\pi t)^{s}}\left[\cot\frac{s\pi}{2}\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})-\operatorname{tg}\frac{s\pi}{2}\cdot\zeta_1(s;\ldots)\right]ds. \end{aligned}\]

Hierin ist\Fn{Als Summationsbedingungen in \(\sum\limits_{(\mu)}\) sind immer noch hinzuzufügen: \(\mu\equiv\beta \Mod{\mathfrak{a}Q\sqrt{D}}\), \((\mu)_{Q\sqrt{D}}\).}
\[\begin{aligned} &\frac{1}{2}\cot\frac{s\pi}{2}\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})-\frac{1}{2}\operatorname{tg}\frac{s\pi}{2}\zeta_1(s;\ldots) \\ &\quad =A^{s}\sum_{\substack{(\mu) \\ \mu\mu'>0}}N^{-s}\cot s\pi+A^{s}\sum_{\substack{(\mu) \\ \mu\mu'<0}}N^{-s}\frac{1}{\sin s\pi}, \end{aligned}\]
und wegen
\[\EqKey{or-eq-658-8}\cot s\pi=i+\frac{1}{e^{is\pi}\sin s\pi} \tag{8}\]
ist dies gleich
\[iA^{s}\sum_{\mu\mu'>0}N^{-s}+\frac{A^{s}e^{-is\pi}}{\sin s\pi}\sum_{\mu\mu'>0}N^{-s}+\frac{A^{s}}{\sin s\pi}\sum_{\mu\mu'<0}N^{-s}.\]
Dabei ist \(N=|\mu\mu'|\) gesetzt.

Wir werden damit auf folgende Funktionen geführt:
\[\EqKey{or-eq-659-9}\frac{1}{2\pi i}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)}{w^{s}\sin s\pi}F(s;\beta,\mathfrak{a},Q\sqrt{D})ds=M(w), \tag{9}\]
wo \(F(s;\beta,\mathfrak{a},Q\sqrt{D})=\sum\limits_{\mu\mu'>0}N^{-s}\)\FnAgain{}.

\noindent Für die komplexe Variable \(w\) sei \(w^{s}=e^{s\log|w|+is\arg w}\), wo zunächst
\[-\frac{3}{2}\pi<\arg w<\frac{\pi}{2};\]
wegen
\[\frac{\Gamma(\frac{3}{2}+iv)}{\sin(\frac{3}{2}+iv)\pi}=O(e^{-\frac{3}{2}(\pi-\varepsilon)|v|})\]
für alle \(\varepsilon>0\) und \(|v|\rightarrow\infty\) ist \(M(w)\) in der so aufgeschnittenen Vollebene regulär, aber sodann noch über den Schnitt nach einer Richtung fortsetzbar, so daß es mehrdeutig ist, nämlich im Gebiet
\[-\frac{3}{2}\pi<\arg w<\frac{3}{2}\pi.\]

\NFolio{HE27b}{165}Die verschiedenen Zweige \(M^{*}(w)\) und \(M(w)\) hängen so zusammen, daß für \(-\frac{3}{2}\pi<\arg w<-\frac{\pi}{2}\) wegen
\[\frac{1}{e^{2is\pi}\sin s\pi}=\frac{1}{\sin s\pi}-2ie^{-is\pi}\]
der zweite Zweig gleich ist
\[\begin{aligned} M^{*}(w)&=M(w)-\frac{2i}{2\pi i}\int\limits_{\frac{3}{2}}\frac{\Gamma(s)F(s)}{e^{is\pi}w^{s}}ds \\ &=M(w)-2i\sum_{\mu\mu'>0}e^{+wN}=M(w)-2iD\left(-iw\frac{AQD}{2\pi};\beta,\mathfrak{a},Q\sqrt{D}\right). \end{aligned}\]
Die Funktion \(D\) ist aber, wie sich u. a. aus den späteren Formeln ergibt, über das Gebiet \(-\frac{3}{2}\pi<\arg w<-\frac{\pi}{2}\) nicht fortsetzbar, also ist \(M(w)\) über die Begrenzung des zweiblättrigen Bereiches
\[-\frac{3}{2}\pi<\arg w<\frac{3}{2}\pi\]
nicht fortsetzbar. --- Das Aggregat
\[H(w)=M(e^{i\pi}w;\beta,\mathfrak{a})+M(w\Sic{147};\beta\sqrt{D},\mathfrak{a}\sqrt{D})\]
ist also im Gebiet
\[-\frac{3}{2}\pi<\arg w<\frac{\pi}{2}\]
regulär und über die Rand-Halbgerade nach keiner Seite fortsetzbar. Bei Einführung der Variabeln \(\tau=iw\) ist also \(H(w)\) in der \(\tau\)-Vollebene, die längs der negativ-reellen Achse aufgeschnitten ist, regulär und nicht fortsetzbar.

Für \(M(w)\) ergibt sich aus \Go{or-eq-659-9}{(9)} durch Verschieben des Integrationsweges leicht eine asymptotische Darstellung für \(|w|\rightarrow\infty\), nämlich
\[\EqKey{or-eq-662-10}M(-i\tau)=\sum_{n=2}^{p}\Sic{148}\frac{(n-1)!}{i^{n}\tau^{n}}F(n;\beta,\mathfrak{a},Q\sqrt{D})+R_p(\tau), \tag{10}\]
wo bei beliebigem festem \(p\), \(\varepsilon(\varepsilon>0)\)
\[|R_p(\tau)|<\frac{K}{|\tau|^{p+1}}\quad \text{ für }\quad -(\pi-\varepsilon)<\arg\tau<\pi-\varepsilon\]
mit einer geeigneten Konstanten \(K\).

Endlich ergibt sich noch eine andere für manche Zwecke brauchbarere Darstellung von \(M(w)\) auf folgende Art: Wegen
\[\int\limits_{0}^{\infty}\frac{xdx}{(x+w)x^{s}}=\frac{-\pi w}{w^{s}\sin s\pi}\quad (1\leqq\mathfrak{R}(s)\leqq 2\Sic{149},-\pi<\arg w<\pi)\]
ist
\NFolio{HE27b}{166}\[\begin{gathered} \frac{1}{2\pi i}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)ds}{w_{s}\sin s\pi}\Sic{150}=\frac{-1}{\pi w}\int\limits_{0}^{\infty}\frac{xe^{-x}dx}{x+w} \end{gathered} \tag{11}\]
\[M(w)=\frac{-1}{\pi w}\int\limits_{0}^{\infty}\frac{x}{x+w}\sum_{\mu\mu'>0}e^{-Nx}dx\]
\[H(w)=\frac{1}{\pi w}\int\limits_{0}^{\infty}\frac{x}{x-w}\sum_{\mu\mu'>0}e^{-Nx}dx-\frac{1}{\pi w}\int\limits_{0}^{\infty}\frac{x}{x+w}\sum_{\mu\mu'<0}e^{-Nx}dx\]
für
\[-\pi<\arg w<0,\]
wenn als Integrationsweg die positive reelle Achse genommen wird. Statt dessen können wir auch im ersten Integral die Halbgerade \(\arg x=\frac{\pi}{2}-\varepsilon\), im zweiten Integral die Halbgerade \(\arg x=-\left(\frac{\pi}{2}-\varepsilon\right)\) nehmen; die Formel gilt dann für
\[-\frac{3}{2}\pi+\varepsilon<\arg w<\frac{\pi}{2}-\varepsilon,\]
und so kommt schließlich
\[\begin{aligned} &\frac{1}{2\pi i}\int\limits_{(\frac{3}{2})}\frac{1}{2}\frac{\Gamma(s)(QD)^{s}}{(2\pi t)^{s}}\left[\cot\frac{s\pi}{2}\cdot\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})-\operatorname{tg}\frac{s\pi}{2}\cdot\zeta_1(s;\ldots)\right]ds \\ &\quad =iD(it;\beta,\mathfrak{a},Q\sqrt{D}) \\ &\quad +\frac{1}{\pi t}\int\limits_{0}^{\infty}\frac{x}{x-t}D(ix;\beta,\mathfrak{a},Q\sqrt{D})dx \\ &\quad -\frac{1}{\pi t}\int\limits_{0}^{\infty}\frac{x}{x+t}D(ix;\beta\omega,\mathfrak{a}\omega,Q\sqrt{D})dx, \end{aligned}\]
wo \(\omega\) irgendeine ganze Zahl mit negativer Norm ist.

Damit ist dann endlich die Grundformel bewiesen:
\[\EqKey{or-eq-664-12}\begin{aligned} &D\left(-\frac{1}{\tau};\varrho,\mathfrak{a},Q\sqrt{D}\right)+\frac{l(Q\sqrt{D})}{\pi Q\sqrt{D}}i\tau \\ &\quad =\frac{\tau}{Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}D(\tau;\beta,\mathfrak{a},Q\sqrt{D}) \\ &\quad +\frac{1}{\pi Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{0}^{\infty}\frac{x}{x+i\tau}D(ix;\beta,\mathfrak{a},Q\sqrt{D})dx \\ &\quad -\frac{1}{\pi Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{0}^{\infty}\frac{x}{x-i\tau}D(ix;\beta\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx, \end{aligned}\Sic{151}\]
gültig für \(\tau=|\tau|e^{i\varphi}\) mit \(\frac{\pi}{2}<\varphi<\pi\), \(|\tau|>0\).

\NFolio{HE27b}{167}Neben diese Gleichung tritt dann die unmittelbar aus der Definition \Go{or-eq-657-7}{(7)} folgende
\[D(\tau+k;\varrho,\mathfrak{a},Q\sqrt{D})=e^{2\pi ik\frac{\varrho\varrho'}{AQD}}D(\tau;\varrho,\mathfrak{a},Q\sqrt{D}) \tag{13}\]
für alle ganzen rationalen \(k\), und durch die Kombination beider Aussagen ergibt sich also das Verhalten von \(D(\tau)\) bei beliebigen Modulsubstitutionen. Um die Rechnung nach genau demselben Schema wie in der zitierten Arbeit durchführen zu können, ist nur noch zu bedenken, daß auch für \(D(\tau)\) für alle natürlichen Zahlen \(n\) die Beziehung gilt
\[\EqKey{or-eq-665-14}D(\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\frac{l(Q\sqrt{D})}{l(nQ\sqrt{D})}\sum_{\substack{\alpha \mo{n\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}}D(n\tau;\alpha,\mathfrak{a},nQ\sqrt{D}). \tag{14}\]
Der Zahlfaktor von \(\Sigma\) ist die Anzahl der verschiedenen Einheiten \(\mkern-8mu\mo{Q\sqrt{D}}\), welche \(\mkern-8mu\mo{nQ\sqrt{D}}\) nicht assoziiert sind.

\Head{\SecKey{11-s3}\HeadMark{11-h666}{§ 3. Verhalten bei beliebigen Modulsubstitutionen}§ 3. Verhalten bei beliebigen Modulsubstitutionen.}
Es sei nun \(\frac{a\tau+b}{c\tau+d}\) eine Modulsubstitution,
\[c>0,\quad \frac{a\tau+b}{c\tau+d}=\frac{a}{c}-\frac{1}{c(c\tau+d)}.\]
Zu dieser Substitution treten in der folgenden Rechnung wieder gewisse Kombinationen von Einheitswurzeln auf --- die gleichen, wie in der S. 160, Anm. 3 genannten Arbeit --- deren elementare Eigenschaften gleich vorweg genommen seien:

Wenn \(\beta\equiv 0(\mathfrak{a})\), so setzen wir bei festem \(a\), \(b\), \(c\), \(d\)
\[\varphi(\varrho,\beta)=\sum_{\substack{\alpha \mo{c\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}}e^{2\pi i\frac{a\alpha\alpha'}{cAQD}+2\pi iS\left(\frac{\alpha'\beta}{cAQD}\right)+2\pi i\frac{d\beta\beta'}{cAQD}}.\]
Hierfür gilt
\[\varphi(\varrho+\lambda,\beta)=e^{-2\pi i\frac{ab\lambda\lambda'+bS(\lambda\beta')}{AQD}}\varphi(\varrho,\beta+a\lambda),\quad \text{ wenn } \lambda\equiv 0(\mathfrak{a}). \tag{15}\]
\[\EqKey{or-eq-668-16}\varphi(\varrho,\beta c)=e^{2\pi i\frac{cd\beta\beta'+S(\varrho'\beta)}{AQD}}\varphi(\varrho,0). \tag{16}\]
Daraus folgt für \(\lambda=-d\beta\) und \(\varrho+d\beta\) an Stelle von \(\varrho\)
\[\EqKey{or-eq-668-17}\varphi(\varrho,\beta)=e^{-2\pi i\frac{bd\beta\beta'+bS(\varrho'\beta)}{AQD}}\varphi(\varrho+d\beta,0); \tag{17}\]
also
\[\EqKey{or-eq-668-18}\varphi(\varrho,\beta_1)=\varphi(\varrho,\beta_2),\quad \text{ wenn } \beta_1\equiv\beta_2 \Mod{\mathfrak{a}Q\sqrt{D}}. \tag{18}\]
Ist weiter \(c\equiv 0 \Mod{QD}\), so folgt aus \Go{or-eq-668-17}{(17)}, \Go{or-eq-668-18}{(18)}
\[\varphi(\varrho,\beta c)=\varphi(\varrho+d\beta c,0)=\varphi(\varrho,0)\]
und nach \Go{or-eq-668-16}{(16)}
\[\varphi(\varrho,\beta c)=e^{2\pi i\frac{S(\varrho'\beta)}{AQD}}\varphi(\varrho,0).\] \NFolio{HE27b}{168}Also ist
\[\varphi(\varrho,0)=0, \text{ wenn } \varrho\not\equiv 0 \Mod{\mathfrak{a}Q\sqrt{D}},\ c\equiv 0 \Mod{QD}\]
und nach \Go{or-eq-668-18}{(18)}
\[\begin{gathered} \varphi(\varrho,\beta)=0, \text{ wenn } \varrho+d\beta\not\equiv 0(\mathfrak{a}Q\sqrt{D}),\ c\equiv 0(QD), \\ \varphi(\varrho,-a\varrho)=e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}\varphi(0,0),\quad \text{ wenn } c\equiv 0(QD). \end{gathered}\]

Für \(\varphi(0,0)\) findet sich, wenn \(c\equiv 0(QD)\), durch eine elementare, aber etwas umständliche Rechnung, die die Formel für die \emph{Gauß}schen Summen benutzt,
\[\EqKey{or-eq-669-19}\varphi(0,0)=\left(\frac{D}{a}\right)|c|Q\sqrt{D},\quad \text{ wenn } c\equiv 0(QD). \tag{19}\]

Unter Benutzung dieser Beziehungen folgt dann für eine beliebige Modulsubstitution mit \(c>0\) nach \Go{or-eq-664-12}{(12)}
\[\begin{aligned} &D\left(\frac{a\tau+b}{c\tau+d};\varrho,\mathfrak{a},Q\sqrt{D}\right) \\ &=\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\substack{\alpha \mo{c\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}}D\left(a-\frac{1}{c\tau+d};\alpha,\mathfrak{a},cQ\sqrt{D}\right) \\ &=\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{2\pi i\frac{a\alpha\alpha'}{cAQD}}D\left(\frac{-1}{c\tau+d};\alpha,\mathfrak{a},cQ\sqrt{D}\right) \\ &=\frac{-l(Q\sqrt{D})}{\pi cQ\sqrt{D}}i(c\tau+d)\varphi(\varrho,0)+\frac{c\tau+d}{cQ\sqrt{D}}\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\substack{\beta \mo{c\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}\varphi(\varrho,\beta)D(c\tau;\beta,\mathfrak{a},cQ\sqrt{D}) \\ &+\frac{1}{\pi cQ\sqrt{D}}\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\beta \mo{c\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\beta)e^{-2\pi i\frac{d\beta\beta'}{cAQD}}L(c\tau+d;\beta,\mathfrak{a},cQ\sqrt{D}) \\ &-\frac{1}{\pi cQ\sqrt{D}}\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\beta \mo{c\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\beta)e^{-2\pi i\frac{d\beta\beta'}{cAQD}}L(-(c\tau+d);\beta\sqrt{D},\mathfrak{a}\sqrt{D},cQ\sqrt{D}), \end{aligned}\]
wo gesetzt ist
\[L(\tau;\alpha,\mathfrak{a},Q\sqrt{D})=\int\limits_{0}^{\infty}\frac{x}{x+i\tau}D(ix;\alpha,\mathfrak{a},Q\sqrt{D})dx.\]

Unter Benutzung von \Go{or-eq-665-14}{(14)}, \Go{or-eq-668-18}{(18)} kann man dafür noch schreiben
\[\EqKey{or-eq-671-20}\left\{\begin{aligned} &D\left(\frac{a\tau+b}{c\tau+d};\varrho,\mathfrak{a},Q\sqrt{D}\right)=-\frac{l(Q\sqrt{D})}{\pi cQ\sqrt{D}}i(c\tau+d)\varphi(\varrho,0) \\ &+\frac{c\tau+d}{cQ\sqrt{D}}\sum_{\gamma \mo{\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\gamma)D(\tau;\gamma,\mathfrak{a},Q\sqrt{D}) \\ &+\frac{1}{\pi cQ\sqrt{D}}\sum_{\gamma}\varphi(\varrho,\gamma)\int\limits_{i\frac{d}{c}}^{\infty}\frac{cx-id}{x+i\tau}D(ix;\gamma,\mathfrak{a},Q\sqrt{D})dx \\ &-\frac{1}{\pi cQ\sqrt{D}}\sum_{\gamma}\varphi(\varrho,\gamma)\int\limits_{-i\frac{d}{c}}^{\infty}\frac{cx+id}{x-i\tau}D(ix;\gamma\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx. \end{aligned}\right. \tag{20}\] \NFolio{HE27b}{169}Falls nun noch
\[c\equiv 0 \Mod{QD},\quad c>0,\]
ergibt sich nach \Go{or-eq-669-19}{(19)} folgendes Schlußresultat:
\[\begin{aligned} &D\left(\frac{a\tau+b}{c\tau+d};\varrho,\mathfrak{a},Q\sqrt{D}\right)=\frac{-l(Q\sqrt{D})}{\pi}i\left(\tau+\frac{d}{c}\right)\Sic{152}\delta(\varrho)\left(\frac{D}{a}\right) \\ &\quad +\left(\frac{D}{a}\right)e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}(c\tau+d)D(\tau;a\varrho,\mathfrak{a},Q\sqrt{D}) \\ &\quad +\left(\frac{D}{a}\right)\frac{e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}}{\pi}\int\limits_{i\frac{d}{c}}^{\infty}\frac{cx-id}{x+i\tau}D(ix;a\varrho,\mathfrak{a},Q\sqrt{D})dx \\ &\quad -\left(\frac{D}{a}\right)\frac{e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}}{\pi}\int\limits_{-i\frac{d}{c}}^{\infty}\frac{cx+id}{x-i\tau}D(ix;a\varrho\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx. \end{aligned} \tag{21}\]

Die Formel besitzt eine große Ähnlichkeit mit den Formeln für das Verhalten der elliptischen Modulformen, welche dem imaginären oder reellen quadratischen Zahlkörper entstammen, nur fehlen dort die Glieder mit den Integralbestandteilen. Immerhin gilt für diese nach den Ausführungen von \Go{or-11-s2}{§ 2}, daß sie in der Vollebene der Variabeln \(\tau\) regulär sind, ausgenommen die reelle Achse von \(-\infty\) bis \(-\frac{d}{c}\).

Die Formel \Go{or-eq-671-20}{(20)} kann, indem man \(\tau\) ins Unendliche rücken läßt, dazu dienen, das Verhalten von \(D(\tau)\) in der Nähe eines beliebigen rationalen Randpunktes \(\frac{a}{c}\) zu untersuchen. Hierzu wird man für die Integrale wieder die asymptotischen Entwickelungen aus \Go{or-11-s2}{§ 2} eintragen. Bedenkt man, daß die Zahlen \(\varphi(\varrho,\gamma)c^{-1}\) nur endlich viele verschiedene Werte haben (bei festem \(Q\sqrt{D}\)), da für Modulsubstitutionen, welche \(\mkern-8mu\mo{QD}\) kongruent sind, die \(\frac{\varphi(\varrho,\gamma)}{c}\) übereinstimmen, so kann man aus \Go{or-eq-662-10}{(10)}, \Go{or-eq-671-20}{(20)} folgendes schließen:
\[\tau_1=\frac{-1}{c\tau+d}\quad (c>0)\]
gesetzt, ist
\[\begin{aligned} &D\left(\frac{a}{c}+\frac{\tau_1}{c};\varrho,\mathfrak{a},Q\sqrt{D}\right)=\frac{l(Q\sqrt{D})i\varphi(\varrho,0)}{\pi cQ\sqrt{D}\tau_1} \\ &\quad -\frac{1}{c\tau_1Q\sqrt{D}}\sum_{\gamma \mo{\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\gamma)D\left(-\frac{d}{c}-\frac{1}{c\tau_1};\gamma,\mathfrak{a},Q\sqrt{D}\right)+\Psi(\tau_1)\frac{1}{\tau_1}, \end{aligned}\]
wo
\[\Psi(\tau_1)=\sum_{n=2}^{p}u_n\cdot(n-1)!(c\tau_1)^{n}+K_pc^{p-1}\Sic{153}\tau_1^{p+1}.\]

Hierin sind \(u_2\), \(u_3\), \(\ldots\), \(u_p\) von \(\tau_1\) unabhängig, während \(K_p\) und die \(u_n\) gleichmäßig \NFolio{HE27b}{170}beschränkt in \(a\), \(b\), \(c\), \(d\), \(n\), \(p\) sind, falls \(\tau_1\) dem Gebiet \(|\arg\tau_1|<\pi-\varepsilon\) mit festem positivem \(\varepsilon\) angehört. Insbesondere darf also \(\tau_1\) auch beliebig nahe an der positiven reellen Achse liegen\Fn{Wenn man in der Formel \Go{or-eq-658-8}{(8)} \(i\) durch \(-i\) ersetzt und diese Formel weiterhin statt \Go{or-eq-658-8}{(8)} benutzt, würde sich natürlich als singuläre Linie für das Zusatzglied \(\Psi(\tau_1)\) der andere Teil der reellen Achse ergeben.}.

Schließlich sei noch bemerkt, daß ganz analoge Formeln für alle Potenzreihen \(\Sigma a_ne^{-nt}\) gelten müssen, wo die zugehörige \emph{Dirichlet}sche \(\Sigma a_nn^{-s}\) einer Funktionalgleichung von demselben Typus wie \(\zeta_0(s)\) oder \(\zeta_1(s)\) genügt, d. h. wo der \(L\Sic{154}\)-Faktor auch die Gestalt \(\Gamma\left(\frac{s}{2}\right)^{2}\) oder \(\Gamma\left(\frac{s+1}{2}\right)^{2}\) hat. Das trifft insbesondere noch zu für die \emph{Lambert}sche Reihe \(\sum\limits_{n=1}^{\infty}\frac{e^{-nt}}{1-e^{-nt}}\), wo die \emph{Dirichlet}sche-Reihe gleich \(\zeta^{2}(s)\) ist (und deren Verallgemeinerung, wobei \(n\) noch Kongruenzbedingungen genügen soll). Für diese \emph{Lambert}sche Reihe hat Herr \emph{Wigert}\Fn{Acta mathematica Bd. 41 (1917), pg. 197--218.} eine asymptotische Funktionalgleichung aufgestellt, welche mit dem speziellen Fall unserer letzten Formel für \(c=1\), \(a=d=0\) identisch ist, und Herr \emph{Landau}\Fn{Archiv d. Math. und Physik, 3. Reihe, Bd. 27 (1918), pg. 144.} hat später einen einfacheren Beweis für diese Gleichung gegeben, der ebenfalls auf der Heranziehung der \emph{Mellin}schen Formel beruht.

\selectlanguage{german}\frenchspacing
\UnitStart{12}{No. 12}{12. Perioden gewisser Integrale (1928)}
\Source{\emph{Math.\ Z.} 28 (1928), pp.~708--727}
\PaperTitle{\NFolio{HE28b}{708}Bestimmung der Perioden gewisser Integrale durch die Theorie der Klassenkörper.}
\Center{Von}
\Center{E. Hecke in Hamburg.}
Unter einem Integral erster Gattung der Stufe \(N\) versteht man in der Theorie der elliptischen Modulfunktionen eine analytische Funktion \(f(\tau)\) der komplexen Variablen \(\tau\), welche im Innern der oberen Halbebene regulär ist, ferner bei allen Substitutionen der Hauptkongruenzgruppe \(\Gamma(N)\) der Stufe \(N\) sich nur um additive Konstanten ändert, d. h.
\[f\left(\frac{a\tau+b}{c\tau+d}\right)=f(\tau)+\text{konst.},\]
wenn
\[\begin{pmatrix} a & b \\ c & d \end{pmatrix}\equiv\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix} \ModB{\mon{N}},\]
und welche schließlich auch in den rationalen Punkten der reellen Achse sich regulär in den betreffenden Ortsuniformisierenden verhält. Die Anzahl der linear unabhängigen Integrale der Stufe \(N\) ist gleich dem Geschlecht des algebraischen, durch die Gruppe \(\Gamma(N)\) definierten Gebildes, welches bekanntlich den Wert hat:
\[p(N)=1+\frac{\sigma(N)\cdot(N-6)}{12},\quad \sigma(N)=\frac{N^{2}}{2}\prod_{p/N}\left(1-\frac{1}{p^{2}}\right)\quad (N\geqq 3).\]
Hier ist \(\sigma(N)\) die Anzahl der nach \(\Gamma(N)\) nicht-äquivalenten rationalen Punkte; \(p\) durchläuft die verschiedenen Primteiler von \(N\).

Eine allgemeine Theorie dieser Integrale und ihrer Perioden, etwa mit dem Ziel, von diesen Perioden her das algebraische Gebilde durch seine transzendenten Moduln zu bestimmen, liegt bisher noch nicht vor. Die einzigen Aussagen über beliebige (Primzahl-) Stufen sind in der Hurwitzschen Theorie der Modularkorrespondenzen enthalten, aus der sich ergibt, daß das betreffende algebraische Gebilde unter denen desselben Geschlechtes in hohem Maße „singulär“ sein muß. Außerdem liegen noch Resultate über einige Stufenzahlen \(N\leqq 10\) vor, deren Herleitung aber \NFolio{HE28b}{709}keine Vermutung darüber gestattet, ob ähnliche Verhältnisse bei beliebigen Stufenzahlen herrschen werden.

In dieser Arbeit werde ich nun für eine gewisse Kategorie von Integralen, die ein besonders einfaches Bildungsgesetz haben, die Perioden diskutieren. Es stellt sich für diese ein unerwarteter Zusammenhang mit der Theorie der komplexen Multiplikation heraus\Fn{Die komplexe Multiplikation kommt durch den analytischen Ausdruck für die Größen \(P(\varrho)\) und seine Berechnung durch die Gleichungen \Go{or-eq-695-7}{(7)}, \Go{or-eq-695-8}{(8)} hinein.}. Die Heranziehung der tieferen algebraischen Eigenschaften der Körper der komplexen Multiplikation gestattet einen genauen Einblick in die Periodensysteme dieser Integrale. Als Hauptresultat ergibt sich insbesondere für alle Primzahlstufen \(q\), wo \(q\equiv 3 \ModB{\mon{4}}\), \(q>3\):

Für jede solche Stufe existieren \(\frac{q-1}{2}\) Systeme von je \(h\) Integralen erster Gattung, wobei \(h\) die Klassenzahl des Zahlkörpers \(K(\sqrt{-q})\) ist, mit folgenden Eigenschaften: Sämtliche Perioden dieser --- übrigens linear unabhängigen --- Integrale sind algebraische Zahlen und gehören dem absoluten Klassenkörper von \(K(\sqrt{-q})\) an. Die simultanen Perioden jedes dieser \(h\)-gliedrigen Systeme sind stets konjugierte Zahlen dieses Körpers in bezug auf \(K(\sqrt{-q})\). In jedem System ist ferner mindestens eine Linearkombination enthalten, deren sämtliche Perioden bereits Zahlen des quadratischen Körpers \(K(\sqrt{-q})\) sind.

Überdies enthält eines der Systeme lediglich Integrale, welche bereits der Gruppe \(\Gamma_0^{0}(q)\) zugehörig sind\Fn{Mit \(\Gamma_0^{0}(q)\) bezeichne ich die Gruppe der Modulsubstitutionen \(\tau'=\frac{a\tau+b}{t\tau+d}\Sic{155}\), wo \(b\equiv c\equiv 0 \ModB{\mon{q}}\) ist.}, und die Schar aller erwähnten \(h\cdot\frac{q-1}{2}\) Integrale besteht aus den (in bezug auf die volle Modulgruppe) konjugierten Integralen dieses speziellen Systems.

\emph{Als Folgerung ist hervorzuheben, daß also stets mindestens \(\frac{q-1}{2}\) elliptische Integrale für die Stufe \(q\) existieren.}

Der Beweis verläuft so, daß gezeigt wird: gewisse \(\frac{q-1}{2}\) Integrale erster Gattung, welche sich bei beliebigen Modulsubstitutionen linear transformieren gemäß einer bekannten, von F. Klein entdeckten Gruppe von \(\frac{q(q^{2}-1)}{2}\) Substitutionen in \(\frac{q-1}{2}\) Variablen, besitzen Perioden, die sich als Werte elliptischer Modulfunktionen für „singuläre“ Argumente herausstellen. Sie sind Zahlen des Teilungskörpers für den Führer \(\sqrt{-q}\) in bezug auf \(K(\sqrt{-q})\). Dieser Körper kann aber aus dem absoluten Klassenkörper von \(K(\sqrt{-q})\) auch durch Adjunktion der \(q\)-ten Einheitswurzeln erzeugt \NFolio{HE28b}{710}werden. Die genauere Analyse dieses Zusammenhanges, wobei die neuen Resultate von Herrn Hasse\Fn{H. Hasse, Neue Begründung der komplexen Multiplikation, Crelles Journal \textbf{157} (1927), S. 116 ff.} aus der Theorie der komplexen Multiplikation entscheidend benutzt werden, führt dann dazu, daß gewisse lineare Verbindungen der \(\frac{q-1}{2}\) Integrale Perioden aus dem absoluten Klassenkörper besitzen müssen. Als Nebenresultat ergibt sich weiter eine bisher nicht bekannte Darstellung der Kleinschen Gruppe mit Koeffizienten allein aus \(K(\sqrt{-q})\).

In \Go{or-12-s1}{§ 1}, Gl. \Go{or-eq-691-3}{(3)} werden die zu untersuchenden Integrale durch ihre Potenzreihenentwicklung auch für zusammengesetzte Stufe definiert. Es sind binäre Thetareihen, wo der Exponent des allgemeinen Gliedes eine ganzzahlige definite binäre quadratische Form der Summationsbuchstaben ist. Ihre Funktionaleigenschaften sind bekannt. Es wird dann gezeigt, daß die hieraus entstehenden Integrale Perioden besitzen, welche einem algebraisch genau definierten Teilungskörper aus der Theorie der komplexen Multiplikation angehören. In \Go{or-12-s2}{§ 2} werden dann diese Resultate für den speziellen Fall der Primzahlstufe verschärft und gleichzeitig auf einfacherem Wege noch einmal bewiesen. In \Go{or-12-s3}{§ 3} wird dann gezeigt, daß durch eine geeignete lineare Transformation der vorliegenden Integrale der Rationalitätsbereich der Perioden in den des absoluten Klassenkörpers an Stelle der Teilungskörper verwandelt werden kann.

Es sei noch bemerkt, daß die Bestimmung der Perioden eines gegebenen Integrals zwei verschiedenartige Teilprobleme involviert: a) die Bestimmung des gesamten Periodengitters --- davon allein ist in der vorliegenden Arbeit die Rede --- und b) die Bestimmung der Periode, die zu einer vorgegebenen Substitution der Gruppe \(\Gamma(N)\) gehört. Die Fragestellung b) ist die für die Anwendungen auf Arithmetik in Betracht kommende; die Art der hier vorliegenden Beziehungen läßt sich aus der entsprechenden Frage bei den Integralen dritter Gattung erkennen, wo sich die Perioden als Faktoren von Klassenzahlen bisher unzugänglicher Zahlkörper herausstellen\Fn{Vgl. meine Arbeit: Darstellung von Klassenzahlen als Perioden von Integralen dritter Gattung \(\ldots\), Abh. aus d. Math. Seminar Hamburg \textbf{4} (1925), S. 211.}.

Eine Theorie der allgemeinsten Integrale erster Gattung erfordert das Studium derjenigen endlichen Gruppe linearer Substitutionen, welche die \(p\) Integrale bei beliebigen Modulsubstitutionen erfahren. Mit den Methoden der algebraischen Gruppentheorie läßt sich in der Tat, wie ich an anderer Stelle zeigen werde, diese Gruppe für eine beliebige Primzahlstufe völlig bestimmen.

\NFolio{HE28b}{711}\Head{\SecKey{12-s1}\HeadMark{12-h688}{§ 1. Definition und Haupteigenschaften der Integrale für beliebige zusammengesetzte Stufenzahlen}§ 1.\NL Definition und Haupteigenschaften der Integrale für beliebige zusammengesetzte Stufenzahlen.}
Die Ableitung eines Integrals erster Gattung nach \(\tau\) ist eine ganze Modulform der Dimension \(-2\) und der Stufe \(N\), welche in allen rationalen Punkten verschwindet. Umgekehrt entsteht durch Integration einer derartigen Form \((-2)\)-ter Dimension stets ein Integral erster Gattung. Die Formen \((-2)\)-ter Dimension, welche der folgenden Untersuchung zugrunde liegen, sind durch folgende\Fn{Die genauere Untersuchung dieser Reihen habe ich in den Math. Ann. \textbf{97} (1926), S. 210 durchgeführt.} binäre Thetareihen definiert:

In einem imaginär-quadratischen Körper mit der Diskriminante \(D\) sei \(\mathfrak{a}\) ein beliebiges ganzes, von Null verschiedenes Ideal mit der Norm \(A\), ferner \(\varrho\) eine ganze, durch \(\mathfrak{a}\) teilbare Zahl des Körpers, endlich \(Q\) eine natürliche Zahl. Man bilde nun die unendliche Reihe
\[\vartheta_2(\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu e^{2\pi i\tau\frac{\mu\mu'}{AQ|D|}}, \tag{1}\]
worin der Summationsbuchstabe \(\mu\) alle ganzen Zahlen des Körpers\Fn{Der Akzent an Zahlen aus \(K(\sqrt{D})\) bedeutet stets den Übergang zur konjugierten Zahl.} durchlaufen soll, welche die Kongruenz erfüllen. Diese Reihe konvergiert für alle \(\tau\) der oberen Halbebene und stellt eine ganze Modulform der Dimension \(-2\) und der Stufe \(|QD|\) vor, welche überdies in allen rationalen Punkten verschwindet, also durch Integration nach \(\tau\) ein Integral erster Gattung der Stufe \(|QD|\) definiert (soweit es nicht identisch verschwindet). Ihr Verhalten bei den erzeugenden Substitutionen der Modulgruppe \(\tau'=\tau+1\) und \(\tau'=-\frac{1}{\tau}\) wird durch folgende Gleichungen beschrieben:
\[\EqKey{or-eq-690-2}\begin{gathered} \vartheta_2(\tau+1;\varrho,\mathfrak{a},Q\sqrt{D})=\varepsilon^{\frac{\varrho\varrho'}{A}}\vartheta_2(\tau;\varrho,\mathfrak{a},Q\sqrt{D}), \\ \frac{\vartheta_2\left(\frac{-1}{\tau};\varrho,\mathfrak{a},Q\sqrt{D}\right)}{\tau^{2}}=\frac{1}{Q\sqrt{D}}\sum_{\substack{\alpha \mon{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}\varepsilon^{-S\left(\frac{\alpha'\varrho}{A}\right)}\vartheta_2(\tau;\alpha,\mathfrak{a},Q\sqrt{D}). \end{gathered} \tag{2}\]

In der Summe durchläuft \(\alpha\) ein volles System inkongruenter Zahlen \(\mkern-8mu\mon{\mathfrak{a}Q\sqrt{D}}\), die \(\equiv 0 \ModB{\mon{\mathfrak{a}}}\) sind. Das Zeichen \(S(\omega)\) bedeutet die Spur \(\omega+\omega'\) im Körper und
\[\varepsilon=e^{\frac{2\pi i}{Q|D|}};\quad \sqrt{D} \text{ ist positiv imaginär.}\] \NFolio{HE28b}{712}Gehen wir nun zu den Integralen über und setzen
\[\EqKey{or-eq-691-3}\begin{aligned} j(\tau;\varrho,\mathfrak{a},Q\sqrt{D})&=\frac{2\pi i}{AQ|D|}\int\limits_{\infty}^{\tau}\vartheta_2(\tau;\varrho,\mathfrak{a},Q\sqrt{D})d\tau \\ &=\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{1}{\mu'}e^{2\pi i\tau\frac{\mu\mu'}{AQ|D|}}\quad (\varrho\not\equiv 0 \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}), \end{aligned} \tag{3}\]
so folgt aus \Go{or-eq-690-2}{(2)}
\[\EqKey{or-eq-691-4}\begin{gathered} j(\tau+1;\varrho,\mathfrak{a},Q\sqrt{D})=\varepsilon^{\frac{\varrho\varrho'}{A}}j(\tau;\varrho,\mathfrak{a},Q\sqrt{D}), \\ j\left(-\frac{1}{\tau};\varrho,\mathfrak{a},Q\sqrt{D}\right)=\frac{1}{Q\sqrt{D}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}\varepsilon^{-\varphi\left(\frac{\alpha'\varrho}{A}\right)}\Sic{156}j(\tau;\alpha,\mathfrak{a},Q\sqrt{D})+P(\varrho), \end{gathered} \tag{4}\]
wo die für das Folgende ausschlaggebenden Zahlen \(P(\varrho)\) konstante, von \(\tau\) unabhängige Größen sind, die nur von \(\varrho\), \(\mathfrak{a}\), \(Q\sqrt{D}\) abhängen. Ihre Bestimmung soll nun vorgenommen werden.

Zunächst ist zu bemerken, daß \(j(\tau;\varrho\ldots)\) und \(P(\varrho)\) nach Definition sich nicht ändern, wenn \(\varrho\) durch eine \(\mkern-8mu\mon{\mathfrak{a}Q\sqrt{D}}\) kongruente Zahl ersetzt wird. Ferner ist
\[\begin{gathered} j(\tau;-\varrho,\ldots)=-j(\tau;\varrho\ldots), \\ P(-\varrho)=-P(\varrho). \end{gathered}\]
Wenn also
\[2\varrho\equiv 0 \ModB{\mon{\mathfrak{a}Q\sqrt{D}}},\]
so verschwindet \(j(\tau;\varrho\ldots)\) identisch und auch \(P(\varrho)=0\).

Für eine beliebige Modulsubstitution \(S=\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) folgt dann aus \Go{or-eq-691-4}{(4)}
\[\EqKey{or-eq-693-5}j(S\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\sum_{\substack{\alpha \mon{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}A_S(\varrho,\alpha)j(\tau;\alpha,\mathfrak{a},Q\sqrt{D})+C_S(\varrho), \tag{5}\]
wo
\[\EqKey{or-eq-693-6}C_S(\varrho)=\sum_{\substack{\alpha \mon{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}G_S(\varrho,\alpha)P(\alpha). \tag{6}\]
Hier sind \(A_S(\varrho,\alpha)\) und \(G_S(\varrho,\alpha)\) ganze rationale Ausdrücke in \(\varepsilon\) und \(\frac{1}{Q\sqrt{D}}\) mit ganzen rationalen Koeffizienten, die nur von \(S\), \(\varrho\), \(\alpha\) abhängen. Ist insbesondere \(S\) eine Substitution der Gruppe \(\Gamma(Q|D|)\), so ist der homogene Bestandteil in \Go{or-eq-693-5}{(5)} gleich \(j(\tau;\varrho,\mathfrak{a},Q\sqrt{D})\), da es sich nach dem früher\FnAgain{} bewiesenen um Integrale der Stufe \(Q|D|\) handelt, und es wird dann
\[j(S\tau;\varrho,\mathfrak{a},Q\sqrt{D})=j(\tau;\varrho,\mathfrak{a},Q\sqrt{D}\Sic{158}+C_S(\varrho),\] \NFolio{HE28b}{713}worin also die zu \(S\) gehörige „Periode“ \(C_S(\varrho)\) die Gestalt \Go{or-eq-693-6}{(6)} besitzt. Mithin gilt

\Sp{Satz} 1. \emph{Für festes \(\mathfrak{a}\), \(Q\sqrt{D}\) haben die durch} \Go{or-eq-691-3}{(3)} \emph{definierten Integrale erster Gattung der Stufe \(Q|D|\), unter denen es höchstens \(Q^{2}|D|\) linear unabhängige gibt, nur solche Perioden, welche sich linear homogen durch die \(Q^{2}|D|\)-Größen \(P(\varrho)\) mit Koeffizienten aus dem Körper der \(|QD|\)-ten Einheitswurzeln ausdrücken lassen.}

Der Wert von \(P(\varrho)\) ergibt sich nun aus \Go{or-eq-691-4}{(4)}, wenn wir den Imaginärteil von \(\tau\) über alle Grenzen wachsen lassen und berücksichtigen, daß nach Definition alle \(j(\tau)\) im Punkte \(i\infty\) verschwinden:
\[\EqKey{or-eq-695-7}P(\varrho)=j(0;\varrho,\mathfrak{a},Q\sqrt{D}\Sic{159}=\lim_{x=1}\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{x^{\mu\mu'}}{\mu'}, \tag{7}\]
wobei \(x\) über reelle Werte wachsend gegen 1 konvergieren soll. Die Summe der divergenten Reihe
\[\sum\frac{1}{\mu'},\]
welche durch den obigen Grenzprozeß definiert ist (d. h. Summation durch Potenzreihen) läßt sich aber ebenso vermöge Summation durch Dirichletsche Reihen gewinnen:
\[\EqKey{or-eq-695-8}\lim_{x=1}\sum\frac{x^{\mu\mu'}}{\mu'}=\left(\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{1}{\mu'|\mu|^{s}}\right)_{s=0}, \tag{8}\]
wobei das Zeichen \((\ldots)_{s=0}\) den Wert der in der Klammer stehenden analytischen Funktion von \(s\) für \(s=0\) bedeuten soll. Die Richtigkeit dieser Gl. \Go{or-eq-695-8}{(8)} ergibt sich sofort, wenn man die dort auftretende Dirichletsche Reihe, welche für \(R(s)>1\) absolut konvergent ist, mittels des \(\Gamma\)-Integrals auf die Potenzreihe zurückführt, und dadurch unter Benutzung der Funktionaleigenschaft \Go{or-eq-691-4}{(4)} als in die ganze \(s\)-Ebene fortsetzbar erkennt. Man kann auf einen bekannten Sachverhalt am einfachsten kommen, wenn man bedenkt, daß
\[\sum\frac{1}{\mu'|\mu|^{s}}=\sum\frac{\mu}{|\mu|}\frac{1}{|\mu|^{s+1}}\]
ja die Funktion \(\zeta\left(\frac{s+1}{2};\lambda\right)\) aus dem Körper \(K(\sqrt{D})\) ist, gebildet mit dem Größencharakter \(\lambda(\mu)=\frac{\mu}{|\mu|}\). Für das Folgende ist aber eine Zurückführung auf eine Reihe aus der Theorie der elliptischen Modulfunktionen notwendig, woraus die Gl. \Go{or-eq-695-8}{(8)} dann auch folgt: Ist \(\omega_1\), \(\omega_2\) eine Basis des Ideals \(\mathfrak{a}\) in \(K(\sqrt{D})\), deren Determinante negativ imaginär ist, so ist, zunächst für \(\mathfrak{R}(s)>1\),
\NFolio{HE28b}{714}\[\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{1}{\mu'|\mu|^{s}}=\sum_{\substack{m_2\equiv r_2 \\ m_1\equiv r_1}\ModB{\mon{QD}}}\frac{-\sqrt{D}\cdot|D|^{\frac{s}{2}}}{(m_1\omega_1'+m_2\omega_2')|m_1\omega_1'+m_2\omega_2'|^{s}},\]
wo gesetzt ist
\[\varrho\sqrt{D}=r_1\omega_1+r_2\omega_2\quad \text{ mit ganzen rationalen } r_1,r_2.\]
Die hier auftretende Reihe ist aber nichts anderes als eine verallgemeinerte Eisenstein-Reihe, wie ich sie systematisch für frei veränderliches \(\frac{\omega_1'}{\omega_2'}\) mit positivem Imaginärteil\Fn{Theorie der Eisensteinschen Reihen höherer Stufe \(\ldots\) Abh. a. d. Math. Seminar Hamburg \textbf{5} (1927), S. 213.} bereits untersucht habe. Ihr Wert bei \(s=0\) ist die Eisensteinsche Reihe der Dimension \(-1\), welche mit den Teilwerten der Weierstraßschen \(\zeta\)-Funktion zusammenhängt, für das homogene Argumentpaar \((\omega_1',\omega_2')\). So ergibt sich endlich
\[\EqKey{or-eq-695-10}P(\varrho)=P\left(\frac{r_1\omega_1+r_2\omega_2}{\sqrt{D}}\right)=-\sqrt{D}G_1(\omega_1',\omega_2';r_1,r_2,Q|D|), \tag{10}\]
wo
\[G_1(\tau,1;r_1,r_2,N)=\left.\sum_{m_i\equiv r_i(N)}\frac{1}{(m_1\tau+m_2)|m_1\tau+m_2|^{s}}\right|_{s=0}\]
eine ganze elliptische Modulform der Dimension \(-1\) und der Stufe \(N\) ist.

Von dieser Modulform habe ich folgende Eigenschaften bewiesen\FnAgain{}:

Die Funktion
\[\frac{1}{2\pi i}G_1(\tau,1;r_1,r_2,N)\]
hat eine Entwickelung nach nicht-negativen Potenzen von \(e^{\frac{2\pi i\tau}{N}}\), deren Koeffizienten Zahlen aus dem Körper der \(N\)-ten Einheitswurzeln sind.

Für jede beliebige Modulsubstitution ist
\[\frac{G_1\left(\frac{a\tau+b}{c\tau+d},1;r_1,r_2,N\right)}{c\tau+d}=G_1(\tau,1;ar_1+cr_2,br_1+dr_2,N).\]
So erscheinen die Perioden \(P(\varrho)\) als Werte von elliptischen Modulformen für Argumente, welche dem imaginär-quadratischen Zahlkörper \(K(\sqrt{D})\) angehören, und auf diese Weise ist der Zusammenhang mit der komplexen Multiplikation gegeben.

Wir werden jetzt folgenden Satz beweisen:

\Sp{Satz} 2. \emph{Durch Multiplikation mit einem passenden von Null verschiedenen gemeinsamen Faktor \(\lambda\) läßt sich erreichen, daß die Zahlen \(\lambda P(\varrho)\) für alle \(\varrho\) (bei festem \(\mathfrak{a}Q\sqrt{D}\)) dem Teilungskörper der elliptischen Funktionen für den Modul \(Q\sqrt{D}\) in bezug auf den Körper \(K(\sqrt{D})\) angehören, also algebraische Zahlen werden.}

\NFolio{HE28b}{715}Hierzu genügt es, zu zeigen, daß der Quotient von zwei der Zahlen \(P(\varrho)\), die von Null verschieden sind, stets dem erwähnten Teilungskörper angehört.

Um dies nachzuweisen, verwandeln wir die Modulform \(G_1(\tau,\ldots)\) zunächst durch Multiplikation mit einem noch von anderer Seite her zugänglichen Faktor in eine Modulfunktion, indem wir \(\tau=\tau_1:\tau_2\) setzen und
\[\EqKey{or-eq-702-11}f(\tau;r_1,r_2)=G_1(\tau_1,\tau_2;r_1,r_2,N)\cdot\wp'\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right)\cdot\frac{g_2^{2}}{\Delta}(\tau_1,\tau_2). \tag{11}\]
Hierin ist \(\wp'(u;\tau_1,\tau_2)\) die Ableitung der Weierstraßschen \(\wp\)-Funktion nach \(u\), und \(g_2\), \(\Delta\), wie später \(g_3\) sind die bekannten Größen der Weierstraßschen Theorie, homogene Funktionen allein von \(\tau_1\), \(\tau_2\). Daher wird \(f\) eine im Innern der oberen Halbebene reguläre Modulfunktion, die in naher Beziehung zu den Teilwerten der Weberschen\Fn{H. Weber, Elliptische Funktionen und algebraische Zahlen. 2. Aufl. (1908) § 153 und § 154.} \(\tau\)-Funktion steht, welche ich im folgenden mit \(T\) bezeichne:
\[\EqKey{or-eq-702-12}T(u;\tau_1,\tau_2)=\frac{g_2g_3}{\Delta}(\tau_1,\tau_2)\cdot\wp(u;\tau_1,\tau_2) \tag{12}\]
Die Teilwerte \(T\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right)\) der \(N\)-ten Stufe erfahren bei beliebigen Modulsubstitutionen dieselbe Permutation wie die Größen \(f\), und durch die bekannte Schlußweise folgt, daß
\[\EqKey{or-eq-702-13}f(\tau;r_1,r_2)=R\left(T\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right),J(\tau_1,\tau_2)\right) \tag{13}\]
wo \(R\) eine rationale, nur von \(N\) abhängige Funktion von \(T\), \(J\) ist und \(J(\tau_1,\tau_2)\) die absolute Invariante \(\frac{g_2^{3}}{\Delta}\) bedeutet. \(R\) hat rationale Zahlkoeffizienten und der Nenner von \(R\) verschwindet nur da, wo zwei Teilwerte \(T\) auf eine nicht-triviale Art gleich werden, d. h. für \(g_2=0\) oder \(g_3=0\), d. h. wenn \(\tau_1\), \(\tau_2\) Zahlen aus \(K(\sqrt{-3})\) oder \(K(\sqrt{-4})\) resp. mit den Determinanten \(\sqrt{-3}\) oder \(\sqrt{-4}\) sind.

Daher nehmen wir erst an, daß die Diskriminante \(D\) unseres Zahlkörpers von \(-3\) und \(-4\) verschieden ist, und schließen aus \Go{or-eq-702-13}{(13)}, daß für
\[N=Q|D|,\tau_1=\omega_1'.\tau_2=\omega_2';r_1\tau_1+r_2\tau_2=-\varrho'\sqrt{D}\]
die Zahlwerte \(f(\tau;r_1,r_2)\) dem Teilungskörper angehören, welcher durch den Teilwert \(T\left(\frac{\varrho'}{\sqrt{D}}\Sic{160};\omega_1',\omega_2'\right)\) definiert ist. Dieser ist bekanntlich der Strahlklassenkörper bezüglich \(K(\sqrt{D})\), der zum Modul (\(=\) Führer) \(Q\sqrt{D}\) gehört, möglicherweise schon zu einem Teiler dieses Führers. Nach der \NFolio{HE28b}{716}Theorie des Teilungskörpers sind die Teilwerte
\[T\left(\frac{\varrho'}{Q\sqrt{D}};\omega_1',\omega_2'\right) \text{ mit festem } \mathfrak{a} \text{ und } (\varrho',\mathfrak{a}\Sic{161}Q\sqrt{D})\]
konjugierte algebraische Zahlen in bezug auf den absoluten Klassenkörper \(K(J(\omega_1',\omega_2'),\sqrt{D})\). Hieraus folgt insbesondere:

\Sp{Hilfssatz}. \emph{Ist \(P(\varrho)=0\) und \((\varrho,\mathfrak{a}Q\sqrt{D})=(\varrho_1,\mathfrak{a}Q\sqrt{D})\), so ist auch \(P(\varrho_1)=0\).}

Das ergibt sich entweder aus \Go{or-eq-702-13}{(13)} und den bekannten Nullstellen der Zusatzfaktoren in \Go{or-eq-702-11}{(11)}, oder direkt durch Betrachtung der Funktionen
\[\frac{G_1^{12}(\tau_1,\tau_2;r_1,r_2)}{\Delta(\tau_1,\tau_2)},\]
die ja ebenfalls durch die Teilwerte ausdrückbar sind. Das Verschwinden eines \(P(\varrho)\) hängt also nur von dem größten gemeinsamen Teiler von \(\frac{\varrho}{\mathfrak{a}}\) mit dem Modul \(Q\sqrt{D}\) ab.

Der Quotient von zwei nicht-verschwindenden Zahlen \(f\) gehört also ebenfalls dem Teilungskörper für den Modul \(Q\sqrt{D}\) an, und daher wird Satz 2 bewiesen sein, wenn wir noch zeigen: Auch die Quotienten
\[\EqKey{or-eq-706-14}\wp'\left(\frac{\varrho'}{Q\sqrt{D}};\omega_1',\omega_2'\right):\wp'\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\Sic{162}\]
gehören dem Teilungskörper für den Modul \(Q\sqrt{D}\) an, wenn man für \(\alpha\) irgendeine Zahl aus \(\mathfrak{a}\) wählt, wofür \(\frac{\alpha'}{Q\sqrt{D}}\) keine halbe Periode ist. Das folgt aber aus der Theorie der komplexen Multiplikation der \(\wp\)-Funktion. Nach Weber\FnAgain{} ist nämlich für eine beliebige ganze Zahl \(\mu\) aus \(K(\sqrt{D})\), \((\mu\neq 0)\),
\[\EqKey{or-eq-706-15}T(\mu u;\omega_1',\omega_2')=r_{\mu}(T(u;\omega_1',\omega_2')), \tag{15}\]
wo \(r_{\mu}\) eine rationale Funktion von \(T\) ist, deren Koeffizienten dem absoluten Klassenkörper \(K(\sqrt{D};J(\omega_1',\omega_2'))\) angehören. Dabei verschwindet der Nenner von \(r_{\mu}\) nur für solche \(u\), welche die Gestalt \(\frac{\omega}{\mu}\) haben, wo \(\omega\) eine ganze Zahl aus \(\mathfrak{a}'=(\omega_1',\omega_2')\) ist. Differentiiert man die in \(u\) identisch geltende Gl. \Go{or-eq-706-15}{(15)} nach \(u\), so folgt mit Rücksicht auf \Go{or-eq-702-12}{(12)}
\[\frac{\wp'(\mu u;\omega_1',\omega_2')}{\wp'(u;\omega_1',\omega_2')}\mu=r_{\mu}'(T(u;\omega_1',\omega_2')).\]
Hierin setze man \(u=\frac{\alpha'}{Q\sqrt{D}}\), wo \((\alpha,\mathfrak{a}Q\sqrt{D})=\mathfrak{a}\). Dann hat die Funktion \(r_{\mu}'\) einen Sinn, wenn nicht \(\mu\) durch \(Q\sqrt{D}\) teilbar ist. Wählen wir insbesondere \(\mu\) so, daß
\[\mu\alpha'\equiv\varrho'(\mathfrak{a}'Q\sqrt{D}),\quad \text{ wobei }\quad \varrho'\not\equiv 0(\mathfrak{a}'Q\sqrt{D}),\] \NFolio{HE28b}{717}so ergibt sich die Zahl \Go{or-eq-706-14}{(14)} gleich
\[\Sic{163}r_{\mu}'\left(T\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\right),\]
also gleich eine\Sic{164} Zahl des Teilungskörpers, w. z. b. w.

Damit ist Satz 2 für den Fall \(D\neq -3\), \(-4\) bewiesen. Für \(D=-3\), \(-4\) muß die bekannte Modifikation der Definition von \(T(u)\) eintreten, und für \(D=-3\), wo \(g_2(\omega_1',\omega_2')\) verschwindet, hat man dann noch \(f\) zu ersetzen durch
\[f^{*}(\tau;r_1,r_2)=G_1(\tau_1,\tau_2;r_1,r_2)\frac{\wp'\cdot\wp\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right)}{g_3(\tau_1,\tau_2)}.\]
Im übrigen bleiben alle Schlüsse gültig.

Aus Satz 1 und 2 ergibt sich nun noch eine elegante Folgerung, wenn wir bedenken, daß nach der Theorie der Klassenkörper die \(Q|D|\)-ten Einheitswurzeln, also auch \(\sqrt{D}\), stets dem Teilungskörper für den Modul \(Q\sqrt{D}\) angehören müssen; dann gilt dasselbe also auch von den Zahlen \(G_S(\varrho,\alpha)\) in \Go{or-eq-693-6}{(6)}, und daraus folgt dann

\Sp{Satz} 3. \emph{Zu \(\mathfrak{a}\), \(Q\sqrt{D}\) gibt es eine von Null verschiedene Zahl \(\lambda\), so daß die Perioden sämtlicher Integrale \(\lambda\cdot j(\tau;\varrho,\mathfrak{a},Q\sqrt{D})\) dem Teilungskörper für den Modul \(Q\sqrt{D}\) in bezug auf den Körper \(K(\sqrt{D})\) angehören.}

Die einfachsten Verhältnisse finden sich natürlich in dem Falle, wo die Stufe \(Q|D|\) der Integrale eine Primzahl ist; d. h. \(Q=1\), \(D=-q\), \(q\) eine positive Primzahl der Form \(4n+3\), \(q>3\). Hier läßt sich eine besonders einfache Wahl des Normierungsfaktors \(\lambda\) treffen, und hier ist der Teilungskörper für den Modul \(\sqrt{-q}\) mit dem Körper identisch, der aus dem absoluten Klassenkörper durch Adjunktion der \(q\)-ten Einheitswurzeln entsteht. Für diesen Fall sollen in dem nächsten Paragraphen die Perioden genauer diskutiert werden, wobei die Sätze 1 bis 3 gleichzeitig mitbewiesen werden.

\Head{\SecKey{12-s2}\HeadMark{12-h711}{§ 2. Die Normierung der Integrale erster Gattung für die Primzahlstufe q = 4n + 3}§ 2.\NL Die Normierung der Integrale erster Gattung für die Primzahlstufe \(q=4n+3\).}
Wir spezialisieren jetzt die Resultate des vorigen Paragraphen auf den Fall, daß \(-D=q\) eine positive Primzahl der Form \(4n+3\) ist, während \(Q=1\) angenommen wird. Die Differentiale \(dj\) oder auch die homogen geschriebenen Integranden
\[\omega_2^{-2}\vartheta_2\left(\frac{\omega_1}{\omega_2};\varrho,\mathfrak{a},\sqrt{-q}\right)\] \NFolio{HE28b}{718}erfahren dann bei beliebigen homogenen Modulsubstitutionen in \(\omega_1\), \(\omega_2\) lineare homogene Substitutionen unter sich (bei festem \(\mathfrak{a}\), \(q\)), welche eine endliche, mit der Modulargruppe \(\mkern-8mu\mon{q}\) \(\left(\text{vom Grade } q\frac{(q^{2}-1)}{2}\right)\) isomorphe Gruppe bilden, da ja jene Funktionen bei \(\Gamma(q)\) absolut invariant bleiben. Diese Gruppe in \(\frac{q-1}{2}\) Variablen ist von F. Klein\Fn{Math. Ann. \textbf{15} (1879), S. 275.} zuerst aufgestellt worden. Ihre, den beiden Substitutionen \(\tau+1\) und \(\frac{-1}{\tau}\) entsprechenden Erzeugenden sind
\[\text{1.}\quad x_n'=\varepsilon^{n^{2}}x_n;\quad \text{2.}\quad x_n'=\frac{1}{\sqrt{-q}}\sum_{k=1}^{\frac{q-1}{2}}(\varepsilon^{-2nk}-\varepsilon^{2nk})x_k\]
für \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\). Nach Frobenius\Fn{Siehe die Tabelle bei Frobenius, Über Gruppencharaktere, Sitzungsber. Berliner Akad. 1896, S. 1021.} ist diese Gruppe irreduzibel.

Wir wollen die bisher mit \(\varrho\) bezeichneten Restklassen nun in bestimmter Art auswählen. Zunächst ist die Klassenzahl \(h\) des Körpers \(K(\sqrt{-q})\) ungerade. Es mögen \(\mathfrak{a}_1=(1)\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_h\) je ein ganzes Ideal aus jeder der \(h\) Idealklassen sein, überdies noch teilerfremd zu \(q\), ihre Normen seien \(A_1=1\), \(A_2\), \(\ldots\), \(A_h\). Alle Restklassen \(\mkern-8mu\mon{\sqrt{-q}}\) können durch rationale Zahlen repräsentiert werden, die Restklassen \(\varrho\) also in der Form \(A\cdot x\), wo \(x\) ganz rational, gewählt werden. Nun sind alle Integranden \(\vartheta_2(\tau,\penalty300 \varrho,\penalty300 \mathfrak{a},\penalty300 \sqrt{-q})\), die der Restklasse \(\varrho=0\) entsprechen, Null, und \(\varrho\) und \(-\varrho\) geben bis auf das Vorzeichen dieselbe Reihe. Bedeutet jetzt \(r\) eine rationale Primitivzahl \(\mkern-8mu\mon{q}\), so werden, weil \(-1\) quadratischer Nichtrest \(\mkern-8mu\mon{q}\) ist, durch die Zahlen
\[\pm r^{2n},\quad n \mo{\frac{q-1}{2}}\]
alle zu \(q\) teilerfremden Restklassen \(\mkern-8mu\mon{q}\) dargestellt. Wir setzen nun in etwas gegen \Go{or-12-s1}{§ 1} abweichender Bezeichnung
\[j_n(\tau;\mathfrak{a})=\frac{2\pi i}{Aq}\int\limits_{\infty}^{\tau}\vartheta_2(\tau;r^{2n}A,\mathfrak{a},\sqrt{-q})d\tau,\quad n \mo{\frac{q-1}{2}};\]
und erhalten damit
\[\EqKey{or-eq-713-16}\begin{gathered} j_n(\tau+1,\mathfrak{a})=\beta_nj_n(\tau,\mathfrak{a}), \\ j_n\left(-\frac{1}{\tau},\mathfrak{a}\right)=\sum_{k=1}^{\frac{q-1}{2}}\alpha_{nk}j_k(\tau,\mathfrak{a})+P(r^{2n}A,\mathfrak{a}), \end{gathered} \tag{16}\] \NFolio{HE28b}{719}wobei
\[\alpha_{nk}=\frac{\varepsilon^{-2r^{2(n+k)}A}-\varepsilon^{+2r^{2(n+k)}A}}{\sqrt{-q}},\quad \beta_n=\varepsilon^{r^{4n}A},\quad n,k=1,2,\ldots,\frac{q-1}{2}.\]
Die Koeffizienten \(\alpha_{nk}\) sind Zahlen aus dem reellen Körper \(K(\varepsilon+\varepsilon^{-1})\). Die im Körper \(K(\varepsilon)\) enthaltene Zahl \(\sqrt{-q}\) bleibt übrigens ungeändert, wenn \(\varepsilon\) durch \(\varepsilon^{r^{2}}\) ersetzt wird\Fn{Auch der Übergang von \(\varepsilon\) zu \(\varepsilon^{A}\) ändert \(\sqrt{-q}\) nicht, weil jede Idealnorm \(A\) quadratischer Rest \(\mkern-8mu\mon{q}\) ist.}, ändert sich dagegen im Vorzeichen bei Ersetzung von \(\varepsilon\) durch \(\varepsilon^{-1}\).

Bestehen nun mit irgendwelchen Konstanten \(\alpha_{nk}\), \(\beta_n\), \(P\) für ein System von \(\frac{q-1}{2}\) Funktionen \(j_n(\tau)\) die Relationen \Go{or-eq-713-16}{(16)}, so folgt für eine beliebige Modulsubstitution \(S\), indem man \(S\) aus den beiden Erzeugenden \(\tau+1\) und \(\frac{-1}{\tau}\) zusammensetzt,
\[\EqKey{or-eq-714-17}\begin{aligned} j_n(S\tau)&=\sum_{k=1}^{\frac{q-1}{2}}H_{n,k}^{(S)}\left(\alpha_{11},\alpha_{12},\ldots,\alpha_{\frac{q-1}{2},\frac{q-1}{2}},\beta_1,\ldots\right)j_k(\tau) \\ &\quad +\sum_{k=1}^{\frac{q-1}{2}}G_{n,k}^{(S)}(\alpha_{11},\ldots,\beta_1,\ldots)P(r^{2k}A,\mathfrak{a}). \end{aligned} \tag{17}\]
Hier ist \(H^{(S)}\) und \(G^{(S)}\) ein allein durch die Zusammensetzung von \(S\) aus den Erzeugenden bestimmtes System von zweimal \(\left(\frac{q-1}{2}\right)^{2}\) ganzen rationalen Funktionen der \(\alpha\), \(\beta\) mit ganzen rationalen Koeffizienten. Nun genügt das durch eine zyklische Permutation der Indizes aus \(j_n(\tau,\mathfrak{a})\) entstehende System
\[j_n^{*}(\tau,\mathfrak{a})=j_{n+1}(\tau,\mathfrak{a})\]
(wobei der Index natürlich nur \(\mkern-8mu\mon{\frac{q-1}{2}}\) zu rechnen ist) ebenfalls einem System von Gleichungen wie \Go{or-eq-713-16}{(16)}, und die neuen Koeffizienten \(\alpha_{nk}^{*}\), \(\beta_n^{*}\), \(P^{*}(r^{2n}A,\mathfrak{a})\) ergeben sich aus den früheren einfach dadurch, daß man in \(\alpha\) und \(\beta\) die Einheitswurzel \(\varepsilon\) durch \(\varepsilon^{r^{4}}\) ersetzt und
\[P^{*}(r^{2n}A,\mathfrak{a})=P(r^{2(n+1)}A,\mathfrak{a})\]
setzt. Wählen wir insbesondere in \Go{or-eq-714-17}{(17)} für \(S\) eine Substitution der Gruppe \(\Gamma(q)\), so wissen wir, daß die Matrix der \(H_{nk}\) die Einheitsmatrix ist, während das konstante Glied die zu \(S\) gehörige Periode von \(j_n(\tau)\) ist. Und man kann nach dem Vorangehenden die Perioden aller \(j_n(\tau)\) aus der Periode eines einzigen \(j_1(\tau)\) folgendermaßen erhalten:

\NFolio{HE28b}{720}\Sp{Satz} 4. \emph{Die zu \(S\) gehörige Periode von \(j_0(\tau,\mathfrak{a}_1)\) hat die Gestalt}
\[j_0(S\tau,\mathfrak{a}_1)=j_0(\tau,\mathfrak{a}_1)+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon)P(r^{2k},\mathfrak{a}_1),\]
\emph{wo \(g_k(\varepsilon)\) eine ganze rationale rationalzahlige Funktion von \(\varepsilon\) bedeutet. Für die Gesamtheit der \(h\cdot\frac{q-1}{2}\) Integrale \(j\) mit demselben \(q\) gilt dann}
\[j_n(S\tau,\mathfrak{a})=j_n(\tau,\mathfrak{a})+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{4n}A})P(r^{2(k+n)}A,\mathfrak{a}).\]

Es sollen nunmehr die Normierungsfaktoren \(\lambda(\mathfrak{a})\) in einer besonders übersichtlichen Art gewählt werden, damit die Gesamtheit der \(\lambda P\) als konjugierte algebraische Zahlen auftreten. Wir bedenken, daß \(\frac{q+1}{4}\) eine ganze Zahl ist und daß daher die Funktionen
\[\EqKey{or-eq-716-18}\begin{gathered} G_1(\tau_1,\tau_2;a_1,a_2)\cdot\left(\frac{g_2g_3}{\Delta}\right)^{\frac{q+1}{4}}\cdot\prod_{k=1}^{\frac{q-1}{2}}G_1(\tau_1,\tau_2;r^{2k}a_1,r^{2k}a_2) \\ =f(\tau_1,\tau_2;a_1,a_2) \end{gathered} \tag{18}\]
homogene ganze Modulformen in \(\tau_1\), \(\tau_2\) von der Dimension 0, und zwar Modulfunktionen von \(\frac{\tau_1}{\tau_2}\) der Stufe \(q\) sind. Dabei ist wie bisher
\[G_1(\tau_1\ \tau_2;a_1,a_2)=\left.\sum_{m_i\equiv a_i(q)}\frac{1}{(m_1\tau_1+m_2\tau_2)|\ldots|^{s}}\right|_{s=0},\]
wobei \(a_1\), \(a_2\) nur \(\mkern-8mu\mon{q}\) in Frage kommen und die Reste \(a_1=0\), \(a_2=0\) ausgeschlossen sind. Diese Funktionen \(q\)-ter Stufe erfahren bei beliebigen Modulsubstitutionen dieselbe Umsetzung wie das System der Teilwerte \(T\left(\frac{a_1\tau_1+a_2\tau_2}{q};\tau_1,\tau_2\right)\), und es ist daher
\[\EqKey{or-eq-716-19}f(\tau_1,\tau_2;a_1,a_2)=\Phi\left(T\left(\frac{a_1\tau_1+a_2\tau_2}{q};\tau_1,\tau_2\right),J(\tau_1,\tau_2)\right), \tag{19}\]
wo \(\Phi\) eine rationale Funktion von \(T\), \(J\) ist, deren Gestalt nur von \(q\), aber nicht von \(a_1\), \(a_2\) abhängt und deren Nenner \(\neq 0\), wenn für \(\tau_1\), \(\tau_2\) Basiszahlen eines Ideals aus \(K(\sqrt{-q})\) eingesetzt werden. Die Zahlkoeffizienten in \(\Phi\) sind rational, auf Grund der bekannten Reihenentwicklungen.

Wir setzen nun, wie in \Go{or-12-s1}{§ 1}, \(\tau_1\), \(\tau_2\) gleich einer Basis \(\omega_1'\), \(\omega_2'\) eines der Ideale \(\mathfrak{a}'\) aus \(K(\sqrt{-q})\) und definieren \(a_1\), \(a_2\) zu jedem \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\) durch
\[a_1\omega_1'+a_2\omega_2'=-r^{2n}A\sqrt{-q}.\] \NFolio{HE28b}{721}Dann ist zunächst nach \Go{or-eq-695-10}{(10)} des vorigen Paragraphen
\[\begin{gathered} P(r^{2(n+k)}A,\mathfrak{a})=-\sqrt{-q}G_1(\omega_1',\omega_2';r^{2k}a_1,r^{2k}a_2), \\ \prod_{k=1}^{\frac{q-1}{2}}P(r^{2(n+k)}A,\mathfrak{a})=-(\sqrt{-q})^{\frac{q-1}{2}}\prod_{k=1}^{\frac{q-1}{2}}G_1(\omega_1',\omega_2';r^{2k}a_1,r^{2k}a_2). \end{gathered}\]
Dieses Produkt hängt aber von \(n\) überhaupt nicht ab, weil auf der linken Seite der Exponent \(n+k\) nur \(\mkern-8mu\mon{\frac{q-1}{2}}\) in Betracht kommt. Setzt man also
\[\EqKey{or-eq-717-20}\lambda=\lambda(\mathfrak{a})=\left(\frac{g_2g_3}{-q\cdot\Delta}(\omega_1',\omega_2')\right)^{\frac{q-1}{4}}\Sic{165}\cdot\prod_{k=1}^{\frac{q-1}{2}}P(r^{2k}A,\mathfrak{a}), \tag{20}\]
so folgt aus \Go{or-eq-716-18}{(18)}, \Go{or-eq-716-19}{(19)}
\[\lambda(\mathfrak{a})\cdot P(r^{2n}A,\mathfrak{a})=\Phi\left(T\left(\frac{r^{2n}A}{\sqrt{-q}};\omega_1',\omega_2'\right),J(\omega_1',\omega_2')\right). \tag{21}\]
In Verbindung mit Satz 4 ergibt sich also

\Sp{Satz} 5. \emph{Die normierten Integrale}
\[j_n^{*}(\tau,\mathfrak{a})=\lambda(\mathfrak{a})\cdot j_n(\tau,\mathfrak{a})\]
\emph{verhalten sich folgendermaßen: Zu jeder Substitution \(S\) von \(\Gamma(q)\) gibt es \(\frac{q-1}{2}\) Polynome \(g_k^{(S)}(x)\) mit rationalen Koeffizienten, derart, daß}
\[\EqKey{or-eq-718-22}j_n^{*}(S\tau,\mathfrak{a})=j_n^{*}(\tau,\mathfrak{a})+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{4n}A})\Phi\left(T\left(\frac{r^{2(n+k)}A}{\sqrt{-q}};\omega_1',\omega_2'\right),J(\omega_1',\omega_2')\right). \tag{22}\]
\emph{Dabei ist \(\Phi\) die allein durch \(q\) bestimmte rationalzahlige rationale Funktion aus} \Go{or-eq-716-19}{(19)}.

Wir stellen noch fest, daß die Normierungsfaktoren \(\lambda(\mathfrak{a})\) nicht etwa Null sind. Nach \Go{or-eq-717-20}{(20)} müßte andernfalls nämlich ein \(P(r^{2n}A,\mathfrak{a})\) Null sein, und nach dem Hilfssatz des vorigen Paragraphen wären dann alle \(P\) mit demselben \(\mathfrak{a}\) gleich Null; also hätten die \(\frac{q-1}{2}\) Integrale \(j_n(\tau,\mathfrak{a})\) lauter Perioden Null, wären also überall reguläre Modulfunktionen der Stufe \(q\); diese müßten aber bekanntlich identisch verschwinden. Dies trifft jedoch nicht zu. Denn allgemeiner gilt sogar

\Sp{Satz} 6. \emph{Die \(h\cdot\frac{q-1}{2}\) Integranden}
\[\vartheta_2(\tau;r^{2n}A_i,\mathfrak{a}_i,\sqrt{-q})\]
\emph{für \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 h\) und \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\) sind linear unabhängig.}

\NFolio{HE28b}{722}Gesetzt nämlich, es gebe eine lineare Relation
\[\sum_{\substack{k=1,\ldots,h \\ n=1,\ldots,\frac{q-1}{2}}}c_{nk}\vartheta_2(\tau;r^{2n}A_k\Sic{166}\mathfrak{a}_k,\sqrt{-q})=0\]
mit konstantem, d. h. von \(\tau\) unabhängigem \(c_{nk}\). Tragen wir die Potenzreihen für \(\vartheta_2\) ein und fassen die Potenzen von \(e^{\frac{2\pi i\tau}{q}}\) mit einem festen Primzahlexponenten \(p\) zusammen. Zerfällt \(p\) in \(K(\sqrt{-q})\) in zwei verschiedene Faktoren \(\mathfrak{p}\), \(\mathfrak{p}'\), so tritt ein solches Glied überhaupt nur in den Reihen \(\vartheta_2\) der Klassen von \(\mathfrak{p}^{-1}\) und \(\mathfrak{p}'^{-1}\) auf, etwa für \(\mathfrak{a}_k\) und \(\mathfrak{a}_l\) (wo auch \(k=l\) sein darf). Ist \(\mu=\mathfrak{p}\mathfrak{a}_k\equiv r^{2n_1}A_k \ModB{\mon{\mathfrak{a}_k\sqrt{-q}}}\) und \(\nu=\mathfrak{p}'\mathfrak{a}_l\equiv r^{2n_2}A_l \ModB{\mon{\mathfrak{a}_l\sqrt{-q}}}\), so folgt
\[c_{n_1k}\mu+c_{n_2l}\nu=0.\]
Verschwinden diese \(c\) nicht beide, so müßte \(\frac{\mu}{\nu}=\frac{\mathfrak{p}}{\mathfrak{p}'}\frac{\mathfrak{a}_k}{\mathfrak{a}_l}\) einen von der Anzahl\Sic{167} von \(\mathfrak{p}\) innerhalb seiner Klasse \(\mkern-8mu\mon{\sqrt{-q}}\) unabhängigen Wert besitzen, was offenbar nicht der Fall ist, da es unendlich viele Primideale ersten Grades in jeder Klasse \(\mkern-8mu\mon{\sqrt{-q}}\) gibt. Also sind alle \(c_{nk}=0\).

Die \(h\cdot\frac{q-1}{2}\)-Zahlen \(\Phi\) in \Go{or-eq-718-22}{(22)} sind nach der Weberschen Theorie des Teilungskörpers konjugierte algebraische Zahlen in bezug auf \(K(\sqrt{-q})\). Dieser Körper enthält auch die in den Koeffizienten \(g_k^{(S)}\) steckenden Einheitswurzeln \(\varepsilon\). Um nun nachzuweisen, daß auch die \(h\cdot\frac{q-1}{2}\) Perioden, welche die \(h\cdot\frac{q-1}{2}\) Integrale \(j^{*}\) bei einer Substitution \(S\) aus \(\Gamma(q)\) vermöge \Go{or-eq-718-22}{(22)} besitzen, konjugiert sind, ist ein genaueres Eingehen auf die algebraische Struktur des Teilungskörpers notwendig, und zwar ist der entscheidende Schluß erst durch die Anwendung der tieferen arithmetischen Sätze von Herrn Hasse über die komplexe Multiplikation der \(\wp\)-Funktion möglich. Dies wird im folgenden Paragraphen gezeigt.

\Head{\SecKey{12-s3}\HeadMark{12-h723}{§ 3. Die algebraische Natur der normierten Periodensysteme für eine Primzahlstufe q = 4n + 3}§ 3.\NL Die algebraische Natur der normierten Periodensysteme für eine Primzahlstufe \(q=4n+3\).}
Über den Teilungskörper gelten zunächst folgende Sätze:

\Sp{Satz} 6\Sic{168}. \emph{Der Teilungskörper für den Modul \(\sqrt{-q}\) bezüglich des Körpers \(K(\sqrt{-q})\) (d. h. der Strahlklassenkörper für den Führer \(\sqrt{-q}\) in \(K(\sqrt{-q})\)) entsteht aus dem absoluten Klassenkörper von \(K(\sqrt{-q})\) durch Adjunktion des absolut-Abelschen Körpers \(K(\varepsilon+\varepsilon^{-1})\).}

\NFolio{HE28b}{723}Ist nämlich \(K_T\) dieser Teilungskörper, so gelten in ihm folgende Zerlegungssätze\FnAgain{}: Ein Primideal \(\mathfrak{p}\) des Grundkörpers \(K(\sqrt{-q})\) zerfällt dann und nur dann in lauter Faktoren ersten Grades in \(K_T\), wenn \(\mathfrak{p}\) in \(K(\sqrt{-q})\) ein Hauptideal ist und \(\mathfrak{p}\equiv 1 \ModB{\mon{\sqrt{-q}}}\). Sein Relativgrad bezüglich \(K(\sqrt{-q})\) ist übrigens \(h\cdot\frac{q-1}{2}\). Genau dasselbe Gesetz gilt aber in dem Körper, der aus dem absoluten Klassenkörper \(K_k\) durch Adjunktion von \(\varepsilon\) (oder, was dasselbe ist, von \(\varepsilon+\varepsilon^{-1}\), weil \(K(\varepsilon)=K(\varepsilon+\varepsilon^{-1},\sqrt{-q})\)) entsteht, wie sich aus dem bekannten Zerlegungsgesetz in \(K(\varepsilon)\) und im Klassenkörper \(K_k\) sofort ergibt. Also sind die Körper \(K_T\) und \(K(\varepsilon,K_k)\) identisch, und auch \(K_T\) ist also ein relativ-Abelscher Körper bezüglich \(K(\sqrt{-q})\).

Wir bezeichnen weiterhin die Werte der \(T\)-Funktion
\[T\left(\frac{\alpha}{\sqrt{-q}};\omega_1,\omega_2\right)\quad \text{ mit }\quad T\left(\frac{\alpha}{\sqrt{-q}};\mathfrak{a}\right); \tag{23}\]
wenn \(\omega_1\), \(\omega_2\) eine Basis des ganzen Ideals \(\mathfrak{a}\) aus \(K(\sqrt{=q}\Sic{169})\) mit positiv-imaginärer Determinante und \(\alpha\) eine ganze Zahl aus \(\mathfrak{a}\). Wegen der Homogenität von der Dimension 0 ist
\[T\left(\frac{\lambda\alpha}{\sqrt{-q}};\lambda\mathfrak{a}\right)=T\left(\frac{\alpha}{\sqrt{-q}};\mathfrak{a}\right), \tag{24}\]
wenn \(\lambda\) eine Körperzahl. Ebenso setzen wir die absolute Invariante --- welche den absoluten Klassenkörper definiert ---
\[J(\mathfrak{a})=J(\omega_1,\omega_2).\]
Sie hat für äquivalente Ideale denselben Wert. Wir ordnen ferner nach Herrn Hasse\Fn{loc. cit. \(^{3})\), S. 130 u. 134.} jedem --- zunächst jedem ganzen --- zu \(q\) teilerfremden Ideal \(\mathfrak{a}\) aus \(K(\sqrt{-q})\) eindeutig einen Wert von \(T\) zu, durch die Festsetzung
\[T(\mathfrak{a})=T\left(\frac{\alpha}{\sqrt{-q}};\mathfrak{a}\right), \text{ wo } \alpha\equiv 1(\sqrt{-q}) \text{ und } \alpha\equiv 0(\mathfrak{a}).\]
Hiernach ist \(T(\lambda\mathfrak{a})=T(\mathfrak{a})\), wenn \(\lambda\) eine ganze Zahl aus \(K\) mit \(\lambda\equiv 1(\sqrt{-q})\); es hat also \(T(\mathfrak{a})\) für alle ganzen Ideale derselben Strahlklasse \(\mkern-8mu\mon{\sqrt{-q}}\) den gleichen Wert, und deshalb setzen wir auch für Idealquotienten \(\frac{\mathfrak{a}}{\mathfrak{b}}\), wo \((\mathfrak{b},q)=1\)
\[T\left(\frac{\mathfrak{a}}{\mathfrak{b}}\right)=T\left(\lambda\frac{\mathfrak{a}}{\mathfrak{b}}\right),\]
wenn \(\lambda\) durch \(\mathfrak{b}\) teilbar und \(\lambda\equiv 1(\sqrt{-q})\).

\NFolio{HE28b}{724}Für eine nicht durch \(q\) teilbare ganze rationale Zahl \(n\) ist also
\[T(n\mathfrak{a})=T\left(\frac{nx}{\sqrt{-q}};n\mathfrak{a}\right)=T\left(\frac{x}{\sqrt{-q}};\mathfrak{a}\right),\]
wo
\[nx\equiv 1 \ModB{\mon{q}},\quad x\equiv 0(A).\]
Insbesondere wenn \(r\) die frühere Primitivzahl \(\mkern-8mu\mon{q}\) bedeutet,
\[T(r^{-2n}\mathfrak{a})=T\left(\frac{r^{2n}tA}{\sqrt{-q}};\mathfrak{a}\right)\quad \left(n=1,2,\ldots,\frac{q-1}{2}\right)\]
wo \(t\) eine ganze rationale Zahl mit \(tA\equiv 1 \ModB{\mon{q}}\).

Die Zahlen \(T(r^{2n}\mathfrak{a})\), wenn \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\) und \(\mathfrak{a}\) die \(h\) Ideale aus den verschiedenen Idealklassen durchläuft, sind ein System konjugierter Zahlen des Teilungskörpers in bezug auf \(K(\sqrt{-q})\).

Nach Herrn Hasse\FnAgain{} gelten nun die Kongruenzen:

\Sp{Satz} 7. \emph{Für jedes Primideal \(\mathfrak{p}\) ersten Grades aus \(K(\sqrt{-q})\) mit der Norm \(\mathfrak{p}\Sic{170}\) ist}
\[\begin{aligned} J^{p}(\mathfrak{a})&\equiv J(\mathfrak{p}^{-1}\mathfrak{a}) \ModB{\mon{\mathfrak{p}}} \\ T^{p}(\mathfrak{a})&\equiv T(\mathfrak{p}^{-1}\mathfrak{a}) \ModB{\mon{\mathfrak{p}}} \end{aligned}\]
Es lassen sich nun nach Satz 6 die \(T(\mathfrak{a})\) rational durch \(\varepsilon^{t}\) und \(J(\mathfrak{a})\) ausdrücken:
\[\EqKey{or-eq-731-25}T(\mathfrak{a})=\varphi(\varepsilon^{t},J(\mathfrak{a})), \text{ wo } tA\equiv 1 \ModB{\mon{q}}, \tag{25}\]
wo \(\varphi\) ein Polynom mit rationalen Koeffizienten. Ersetzen wir hier \(\varepsilon\), \(J(\mathfrak{a})\) durch die algebraischen Konjugierten, so muß also sich als Wert von \(\varphi\) wieder eine der Zahlen \(T(\mathfrak{r})\) ergeben. Welche dies ist, läßt sich aber erst durch den zitierten Satz von Hasse entscheiden:

\Sp{Satz} 8. \emph{Gilt für ein bestimmtes \(\mathfrak{a}\) die Gleichung} \Go{or-eq-731-25}{(25)}, \emph{so ist die Gleichung mit demselben \(\varphi\) für alle \(\mathfrak{a}\) richtig.}

Zum Beweise sei \(\mathfrak{p}\) ein Primideal wie oben in Satz 7. Dann folgt aus der für ein bestimmtes \(\mathfrak{a}\) gültigen Gleichung \Go{or-eq-731-25}{(25)} die Kongruenz
\[T^{p}(\mathfrak{a})\equiv\varphi^{p}(\varepsilon^{A}\Sic{171},J(\mathfrak{a}))\equiv\varphi(\varepsilon^{pA}\Sic{172},J^{p}(\mathfrak{a})) \ModB{\mon{p}}\]
und nach Anwendung von Satz 7
\[T(\mathfrak{p}^{-1}\mathfrak{a})\equiv\varphi(\varepsilon^{pt},J(\mathfrak{p}^{-1}\mathfrak{a})) \ModB{\mon{\mathfrak{p}}}.\]
Diese \Sp{Kongruenz} zwischen den beiden, nach dem Vorangehenden nur von der Strahlklasse von \(\mathfrak{p}\) abhängigen Zahlen gilt für alle unendlich vielen Primideale \(\mathfrak{p}\) dieser Klasse. Also sind die beiden Zahlen einander \Sp{gleich}; das bedeutet aber die Richtigkeit von \Go{or-eq-731-25}{(25)} auch für \(\mathfrak{p}^{-1}\mathfrak{a}\) statt \(\mathfrak{a}\), d. h. die Gültigkeit von \Go{or-eq-731-25}{(25)} für jedes \(\mathfrak{a}\).

\NFolio{HE28b}{725}Mit Hilfe dieses Satzes 8 lassen sich nun die Periodensysteme der \(j^{*}\) nach \Go{or-eq-718-22}{(22)} allein durch \(\varepsilon\) und Zahlen des Klassenkörpers ausdrücken. Zunächst sind für ganze rationale \(n\), \(x\)
\[T\left(\frac{r^{2n}A}{\sqrt{-q}};\mathfrak{a}'\right)=T\left(\frac{x\cdot r^{2n}A}{\sqrt{-q}};x\cdot\mathfrak{a}'\right)=T(x\mathfrak{a}'),\]
wenn \(x\) so gewählt wird, daß
\[x\cdot r^{2n}A\equiv 1 \ModB{\mon{\sqrt{-q}}}.\]
Nach \Go{or-eq-731-25}{(25)} ist aber
\[T(x\mathfrak{a}')=\varphi(\varepsilon^{t},J(x\mathfrak{a}')), \text{ wo } tN(x\mathfrak{a}')\equiv x^{2}At\equiv 1 \ModB{\mon{q}}.\]
Also endlich
\[T\left(\frac{r^{2n}A}{\sqrt{-q}};\mathfrak{a}'\right)=\varphi(\varepsilon^{r^{4n}A},J(\mathfrak{a}')), \tag{26}\]
wo \(\varphi\) das von \(n\), \(A\) unabhängige Polynom aus \Go{or-eq-731-25}{(25)} ist. Trägt man dies in das Polynom \(\Phi\) in \Go{or-eq-718-22}{(22)} ein, so ergibt sich aus Satz 5 die schärfere Aussage:

\Sp{Satz} 9. \emph{Zu jeder Substitution \(S\) aus \(\Gamma(q)\) gibt es \(\frac{q-1}{2}\) rationalzahlige Polynome \(g_k^{(S)}(x)\), so daß}
\[\EqKey{or-eq-735-27}j_n^{*}(S\tau;\mathfrak{a})=j_n^{*}(\tau;\mathfrak{a})+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{2n}A}\Sic{173})\psi(\varepsilon^{r^{4(n+k)}A},J(\mathfrak{a}')), \tag{27}\]
wo \(\psi\) ein allein durch den Körper \(K\Sic{174}\sqrt{-q})\) bestimmtes rationalzahliges Polynom ist, das nicht von \(S\) abhängt.

Wählen wir nun die repräsentierenden Ideale \(\mathfrak{a}\) der \(h\) Idealklassen von \(K\Sic{175}\sqrt{-q})\) so aus, daß immer
\[A=N(\mathfrak{a})\equiv 1 \ModB{\mon{q}}, \tag{28}\]
was immer möglich ist, so erkennt man aus \Go{or-eq-735-27}{(27)}, daß das einer Substitution \(S\) entsprechende Periodensystem der \(h\cdot\frac{q-1}{2}\) Integrale \(j^{*}\) stets ein System konjugierter algebraischer Zahlen aus \(K(\varepsilon+\varepsilon^{-1},K_k)\) ist, und zwar sind die \(h\) Perioden, welche die \(h\) Integrale mit derselben Nummer \(n\) haben, konjugiert in bezug auf \(K(\varepsilon+\varepsilon^{-1})\), dagegen die \(\frac{q-1}{2}\) Perioden der \(\frac{q-1}{2}\) Integrale mit demselben \(\mathfrak{a}\) sind konjugiert in bezug auf \(K_k\).

Bildet man daher die symmetrische Verbindung
\[H(\tau,\mathfrak{a})=\sum_{n=1}^{\frac{q-1}{2}}j_n^{*}(\tau,\mathfrak{a}), \tag{29}\] \NFolio{HE28b}{726}so sind die Perioden dieses \(H(\tau,\mathfrak{a})\) symmetrisch in den \(\varepsilon^{r^{2n}}\), gehören also dem Körper \(K(\sqrt{-q},J(\mathfrak{a}))\), d. h. dem absoluten Klassenkörper an; genauer gilt

\Sp{Satz} 10. \emph{Das Periodensystem der \(h\) Integrale \(H(\tau,\mathfrak{a})\) besteht für jede Substitution \(S\) von \(\Gamma(q)\) aus konjugierten Zahlen des Klassenkörpers \(K_k\) in bezug auf \(K(\sqrt{-q})\). Insbesondere sind die Perioden von}
\[j(\tau)=\sum_{i=1}^{h}H(\tau,\mathfrak{a}_i)=\sum_{n,\mathfrak{a}}j_n^{*}(\tau,\mathfrak{a})\]
\emph{symmetrisch in den \(J(\mathfrak{a})\), also Zahlen des quadratischen Körpers \(K(\sqrt{-q})\).}

Genau das Entsprechende gilt aber dann auch für die Perioden der konjugierten Integrale \(H(L\tau;\mathfrak{a})\) und \(j(L\tau)\), wo \(L\) eine beliebige Modulsubstitution ist.

Es sei noch hervorgehoben, daß auf Grund der expliziten Formeln für die Kleinsche Gruppe das einzelne \(H(\tau,\mathfrak{a})\) bereits zur Gruppe \(\Gamma_0^{0}(q)\) gehört --- deren Koeffizienten \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) der Bedingung \(b\equiv c\equiv 0 \ModB{\mon{q}}\) genügen --- und daß durch diese Eigenschaft \(H(\tau,\mathfrak{a})\) innerhalb der linearen Schar der \(j_n(\tau;\mathfrak{a})\) mit demselben \(\mathfrak{a}\) bis auf einen konstanten Faktor eindeutig bestimmt ist.

Jedes einzelne \(H(\tau,\mathfrak{a})\) erzeugt durch seine konjugierten in bezug auf die volle Modulgruppe ein System von \(\frac{q(q^{2}-1)}{2}\) Funktionen, unter deren Differentialen sich genau je \(\frac{q-1}{2}\) linear unabhängige befinden, weil die Kleinsche Gruppe in \(\frac{q-1}{2}\) Variablen irreduzibel ist. Da nach dem obigen die Perioden aller konjugierten \(H\) demselben Körper über \(K(\sqrt{-q})\) angehören, der zu \(K(\varepsilon+\varepsilon^{-1})\) fremd ist, liegt die Vermutung nahe, daß die Kleinsche Gruppe bei geeigneter Wahl der Variablen nur Koeffizienten aus \(K(\sqrt{-q})\) enthält, im Gegensatz zu ihrer traditionellen Gestalt, welche die Adjunktion von \(\varepsilon\) erfordert. In der Tat läßt sich eine Transformation der Gruppe in die gewünschte Form angeben:

Man schreibe nämlich die Erzeugenden der Gruppe --- wegen besserer Übersichtlichkeit der folgenden Rechnungen --- in folgender Form, wobei die Indizes nur \(\mkern-8mu\mon{q}\) in Betracht kommen und die Variablen \(x_n\) den Festsetzungen genügen:
\[\EqKey{or-eq-742-30}x_n=-x_{-n}, \text{ also } x_0=0. \tag{30}\]
\[\EqKey{or-eq-742-31}\text{1.}\quad x_n\Sic{176}=\varepsilon^{n^{2}}x_n;\quad \text{2.}\quad x_n'=\frac{1}{\sqrt{-q}}\sum_{k}\varepsilon^{-2nk}x_k. \tag{31}\] \NFolio{HE28b}{727}Man führe nun neue Variablen \(y_a\) ein durch
\[\EqKey{or-eq-742-32}y_a=\sum_{n}(\varepsilon^{an^{2}}-\varepsilon^{-an^{2}})\chi(n)x_n, \tag{32}\]
wobei \(\chi(n)=\left(\frac{n}{q}\right)\) das quadratische Restsymbol \(\mkern-8mu\mon{q}\) bedeutet; auch die \(y_n\) genügen den Bedingungen \Go{or-eq-742-30}{(30)}; alle Summationen sind immer über ein volles Restsystem \(\mkern-8mu\mon{q}\) zu erstrecken. Die Umkehrung von \Go{or-eq-742-32}{(32)} erhält man so:
\[\begin{aligned} \sum_{a}y_a\varepsilon^{-ak^{2}}&=\sum_{a,n}(\varepsilon^{a(n^{2}-k^{2})}-\varepsilon^{-a(n^{2}+k^{2})})\chi(n)x_n \\ &=q(\chi(k)x_k+\chi(-k)x_{-k})=2q\cdot\chi(k)x_k. \\ x_k&=\frac{\chi(k)}{2q}\sum_{a}y_a\varepsilon^{-ak^{2}}. \end{aligned}\]
Daher lauten die den 1., 2. entsprechenden Substitutionen der \(y\) folgendermaßen:
\[y_a'=\sum_{n}(\varepsilon^{an^{2}}-\varepsilon^{-an^{2}})\chi(n)x_n'=\frac{1}{2q}\sum_{b}y_b\sum_{n}\chi^{2}(n)(\varepsilon^{(a-b+1)n^{2}}-\varepsilon^{(1-a-b)n^{2}})\]
Nun ist aber bekanntlich nach der Theorie der Gaußschen Summen
\[\sum_{n}\varepsilon^{k\cdot n^{2}}=\chi(k)\sqrt{-q}, \text{ wenn } k\not\equiv 0.\]
Die erste Substitution lautet also in den \(y\):
\[\EqKey{or-eq-742-33}\text{1.}\quad y_a'=\frac{1}{2\sqrt{-q}}\sum_{b}y_b(\chi(a+b+1)-\chi(a+b-1))+\frac{y_{a+1}+y_{a-1}}{2}. \tag{33}\]
Analog kommt für die Substitution 2:
\[\EqKey{or-eq-742-34}\text{2.}\quad y_a'=\frac{1}{q}\sum_{b,k}y_b\chi(k)\cdot\chi(a-2k-bk^{2}). \tag{34}\]
Damit ist in der Tat gezeigt, daß die beiden erzeugenden Substitutionen \Go{or-eq-742-31}{(31)} vermöge der Variablentransformation \Go{or-eq-742-32}{(32)} in die Substitutionen \Go{or-eq-742-33}{(33)}, \Go{or-eq-742-34}{(34)} übergehen, deren Koeffizienten bereits zu \(K(\sqrt{-q})\) gehören. Daß eine solche Transformation existieren muß, folgt, worauf mich Herr J. Schur aufmerksam machte, bereits aus allgemeinen Sätzen von Herrn Schur\Fn{J. Schur, Arithmetische Untersuchungen über endliche Gruppen linearer Substitutionen. Berliner Akad. Ber. 1906, S. 177, wo der Satz IXa auf die aus den Potenzen der Substitution 2 bestehenden\Sic{177} Untergruppe angewandt werden muß.}, aus denen jedoch nichts über die Aufstellung dieser Transformation zu entnehmen ist. Auf allgemeinere Folgerungen für die Theorie der Integrale der \(q\)-ten Stufe werde ich an anderer Stelle eingehen.

\Right{(Eingegangen am 4. Mai 1928.)}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Hecke-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Zeta function of any number field (1917)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~77--89}
\PaperTitle{\NFolio{HE17a}{77}On the Zeta Function of Arbitrary Algebraic Number Fields.}
\Center{By}
\Center{E. Hecke of Basel.}
\Center{Presented by D. Hilbert at the meeting of December 23, 1916.}
In this paper I prove the following theorem:

\emph{If \(k\) is an arbitrary algebraic number field and \(\zeta_k(s)\) is its Dirichlet--Dedekind zeta function, then \((s-1)\zeta_k(s)\) is an entire transcendental function of \(s\) and satisfies a functional equation like the familiar one for Riemann's function \(\zeta(s)\).}

The exact statement of this equation is on p. 88.

Apart from \(\zeta(s)\), which corresponds to \(k=k(1)\), this theorem has so far been proved only in the following special cases:

1) For all cyclotomic fields, that is, for all fields Abelian over \(k(1)\). Since the decomposition of the rational primes in these fields is known---at least in principle---one can write the corresponding \(\zeta_k(s)\) as a product of Dirichlet \(L\)-functions
\[L(s,\chi)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^{s}},\]
whose analytic nature is sufficiently well understood\Fn{The first detailed study of these \(L\)-functions is due to \emph{Kinkelin} (Programm der Gewerbeschule Basel 1861/62). The results were then rediscovered by \emph{R. Lipschitz}, Crelle's Journal vol. 105/106, 1889/90. (Citations from \emph{Landau's} Handbuch).}. As far as I know, no one has yet actually worked out the functional equation\Fn{Cf. a paper by \emph{L. Fuchs}, Crelle's Journal vol. 65 (1866).} for \NFolio{HE17a}{78}\(\zeta_k(s)\), but this presents no difficulty in principle.

2) For the class fields of complex multiplication. If, for an imaginary quadratic field \(k(\sqrt{-D})\), we consider the sums\Fn{\emph{Ch. de la Vallée Poussin}, Recherches analytiques sur la théorie des nombres premiers. Ann. de la Soc. scient. de Bruxelles, vol. 20/21. 1896/97.}
\[\EqKey{en-eq-8-1}\sum_{\mathfrak{a}}\frac{1}{N(\mathfrak{a})^{s}}, \tag{1}\]
summed only over the ideals of a single ideal class, then the decomposition theorems for the class field allow us to express its \(\zeta\)-function in terms of these sums; the same holds for the ring ideals of a number ring in \(k(\sqrt{-D})\).

3) For the class fields of real quadratic fields---insofar as their existence has already been established by the theory of numbers. The sums analogous to \Go{en-eq-8-1}{(1)}, taken over the ideals of a class (or ring class) of a real quadratic field, are regular throughout the plane apart from the pole at \(s=1\), as Mr. de la Vallée Poussin\Fn{See the citation above. The proof was then simplified by \emph{E. Landau}, Neuer Beweis eines Satzes des Herrn de la Vallée Poussin (Jahresber. d. deutsch. Math. Ver. 24 (1915)). It still runs to 20 pages, but it applies to other classes of functions that my methods cannot reach.} showed by a very difficult and laborious argument. Once the existence of the class fields has been established by other means, their \(\zeta\)-function can then be put together from these sums in a simple way.

4) For the cubic number field generated by the cube root of a rational number. Dedekind's\Fn{Crelle's Journal vol. 121 (1900).} profound investigations of the decomposition of the rational primes in these fields make it possible to show that the \(\zeta\)-function can be reduced to the sums \Go{en-eq-8-1}{(1)} for imaginary quadratic fields.

In all these proofs it takes deep theorems in the theory of numbers to pass from the functions studied directly to the \(\zeta_k(s)\): the decomposition of the primes in the fields in question has to be known. Only for quadratic fields, already covered by 1), can we use 2) and 3) to prove directly that \NFolio{HE17a}{79}\(\zeta_k(s)\) can be continued, without using the decomposition laws for the primes\Fn{For the known theorems concerning the general \(\zeta_k(s)\), cf., for example, \emph{E. Landau}, Über die zu einem algebraischen Zahlkörper gehörige Zetafunktion \ldots Crelle's Journal vol. 125 (1903).}.

At present we know so little about the decomposition of primes in general algebraic fields that there is little prospect of mastering \(\zeta_k(s)\) by this route. The proof I give here of the theorem stated above accordingly rests on considerations from the theory of functions; the only properties of the number field it uses are the existence of the fundamental units and the finiteness of the class number. Extending Riemann's second proof for his \(\zeta(s)\) in the same spirit, we find that the real heart of the proof here is a special class of theta series in several variables and a transformation formula for them. \emph{It is possible to associate with every algebraic number field of degree \(n\) a definite class of \(n\)-fold theta series.} These series are intimately connected with the field, and I think they will be decisive in answering a great many questions about \(k\). For totally real fields they are theta series of the kind Hilbert first introduced systematically and that I have already used successfully on other number-theoretical questions\Fn{Cf. my papers on modular functions of two variables (Math. Ann. vol. 71 and 74), where more details on the literature can be found.}, in particular in constructing class fields. For imaginary fields, on the other hand, they are theta series specialized in a different way that have not been considered before, and I think it would be very fruitful to study their place among theta series in general. I intend soon to show, on a variety of questions, how much these and similar functions can tell us and how widely they can be used.

I make no use of the general theory of theta functions in what follows. In the \emph{first section} I collect a few number-theoretical lemmas on ideals---none of them new---and in the \emph{second} I introduce the special theta functions and prove the transformation formula. The case of a cubic field in which \(k\) is real and its conjugates are imaginary is already general enough to show how the proof goes for any field, so I restrict the exposition to that case. In the \emph{third section} I then follow Riemann's method exactly to prove the theorem on \NFolio{HE17a}{80}\(\zeta_k(s)\). A very simple idea removes the difficulties arising from the presence of units, which until now have probably been the chief obstacle to the study of \(\zeta_k(s)\). Finally, in the \emph{fourth section} I give the functional equation for the general algebraic field.

\Head{\SecKey{1-s1}1.}
Let \(k=k^{(1)}\) be an arbitrary algebraic number field of degree \(n\), whose conjugate fields we denote by the superscripts \((2)\), \(\ldots\) \((n)\). We likewise denote conjugate numbers by superscripts. If, further, \(\mathfrak{a}\) and \(\mathfrak{b}\) are two ideals of \(k\), then by the ideal \(\frac{\mathfrak{a}}{\mathfrak{b}}\) we mean the totality of the numbers \(\omega\) of \(k\) with the following property:
\[\frac{\mathfrak{b}}{\mathfrak{a}}\cdot(\omega)\text{ is an integral ideal.}\]
The characteristic property of this totality of numbers is that if \(\omega\) belongs to it, then so does \(\lambda\omega\) whenever \(\lambda\) is an arbitrary \emph{integer} of the field.

Like an ordinary integral ideal, every fractional ideal \(\frac{\mathfrak{a}}{\mathfrak{b}}\) has a basis; that is, one can find a system of \(n\) numbers \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) in \(k\) such that
\[m_1\omega_1+m_2\omega_2+\cdots+m_n\omega_n,\]
with \emph{rational integers} \(m_i\), represents precisely all the numbers in \(\frac{\mathfrak{a}}{\mathfrak{b}}\).

Indeed, take \(\mathfrak{c}\) to be an ideal such that \(\mathfrak{c}\mathfrak{b}=\beta\) is a principal ideal. The numbers in \(\frac{\mathfrak{a}}{\mathfrak{b}}\) are then obviously just the numbers of the ideal \(\mathfrak{c}\mathfrak{a}\), each divided by \(\beta\). If \(\alpha_1\) \(\ldots\) \(\alpha_n\) is a basis of \(\mathfrak{c}\mathfrak{a}\), then
\[\EqKey{en-eq-17-2}\omega_1=\frac{\alpha_1}{\beta},\quad \omega_2=\frac{\alpha_2}{\beta},\quad \ldots\quad \omega_n=\frac{\alpha_n}{\beta} \tag{2}\]
is a basis of \(\frac{\mathfrak{a}}{\mathfrak{b}}\). Every other system of basis numbers comes from this one by a homogeneous linear transformation with rational integer coefficients and determinant \(\pm 1\). If we form the determinant from \Go{en-eq-17-2}{(2)} and the \(n\) conjugate systems of numbers, \NFolio{HE17a}{81}we get an absolute value \(=\frac{1}{|N(\beta)|}\) times the determinant of the \(\alpha\), which is \(|\sqrt{d}|.N(\mathfrak{a}\mathfrak{c})\).

Here \(d\) is the fundamental number of the field and \(N\) the norm. Thus for the determinant of the \(\omega_i\) we get, as for integral ideals, the value
\[|\sqrt{d}|\cdot\frac{N(\mathfrak{a})}{N(\mathfrak{b})}.\]
Finally, equality of two fractional ideals,
\[\frac{\mathfrak{a}}{\mathfrak{b}}=\frac{\mathfrak{a}_1}{\mathfrak{b}_1},\]
obviously amounts to the equation between integral ideals
\[\mathfrak{a}\mathfrak{b}_1=\mathfrak{a}_1\mathfrak{b},\]
that is, we may cancel common ideal factors in \(\mathfrak{a}\) and \(\mathfrak{b}\) as we please. So in what follows we need not distinguish between integral and fractional ideals in our notation. The congruence
\[\omega\equiv 0\Mod{\frac{\mathfrak{a}}{\mathfrak{b}}}\]
will therefore again mean that the number \(\omega\) belongs to the ideal \(\frac{\mathfrak{a}}{\mathfrak{b}}\), that is, that \(\omega\cdot\frac{\mathfrak{b}}{\mathfrak{a}}\) is an integral ideal, or that \(\omega\) is divisible by \(\frac{\mathfrak{a}}{\mathfrak{b}}\).

Now let \(\mathfrak{a}\) be an arbitrary ideal of \(k\), and let \(\alpha_1\) \(\ldots\) \(\alpha_n\) be a basis of it. Alongside the matrix
\[\begin{pmatrix} \alpha_1^{(1)} & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)} & \alpha_2^{(2)} & \ldots & \alpha_n^{(2)} \\ \hdotsfor{4} \\ & & & \alpha_n^{(n)} \end{pmatrix}\]
we now consider the inverse matrix
\[\begin{pmatrix} A_1^{(1)} & A_1^{(2)} & \ldots & A_1^{(n)} \\ A_2^{(1)} & A_2^{(2)} & \ldots & A_2^{(n)} \\ \hdotsfor{4} \\ A_n^{(1)} & & \ldots & A_n^{(n)} \end{pmatrix}.\]
The entries of the \(r\)th column then obviously lie in the field \(k^{(r)}\), the columns are conjugate to one another, and the following theorem holds\Fn{\emph{G. Landsberg}, Über das Analogon des Riemann-Rochschen Satzes in der Theorie der algebraischen Zahlen. Math. Ann. vol. 50 (1898).}:

\NFolio{HE17a}{82}\emph{The numbers}
\[A_1^{(1)},\quad A_2^{(1)},\quad \ldots\quad A_n^{(1)}\]
\emph{form the basis of a new ideal \(\mathfrak{A}\), namely}
\[\mathfrak{A}=\frac{1}{\mathfrak{d}\mathfrak{a}}.\]
\emph{Here \(\mathfrak{d}\) is the different of the field \(k\).}

G. Landsberg first proved this theorem in the case where \(\mathfrak{a}\) is an integral ideal, but his proof also holds for a fractional ideal \(\mathfrak{a}\).

Taking into account that
\[N(\mathfrak{d})=|d|,\]
we find that the determinant of the \(A_i^{(k)}\) can again be written in the form
\[\frac{1}{\sqrt{|d|}N(\mathfrak{a})}=|\sqrt{d}|.N(\mathfrak{A}).\]

\Head{\SecKey{1-s2}2.}
Now let \(k=k^{(1)}\) be a real cubic field whose conjugates \(k^{(2)}\) and \(k^{(3)}\) are imaginary. Let \(\mu^{(1)}\) run through all the numbers in an ideal \(\mathfrak{a}\) of \(k\), and let \(\mu^{(2)}\), \(\mu^{(3)}\) again denote the conjugates. If \(\tau_1\), \(\tau\) are positive real variables, then the series
\[\sum_{\mu^{(1)}}e^{-\pi(\tau_1\mu^{(1)2}+2\tau\mu^{(2)}\mu^{(3)})}\]
converges. For if \(\alpha_1^{(1)}\), \(\alpha_2^{(1)}\), \(\alpha_3^{(1)}\) is a basis of \(\mathfrak{a}\), then
\[\mu^{(i)}=m_1\alpha_1^{(i)}+m_2\alpha_2^{(i)}+m_3\alpha_3^{(i)}\quad i=1,2,3,\]
and the quadratic form in the summation variables \(m_1\), \(m_2\), \(m_3\) in the exponent is positive definite, since \(\mu^{(2)}\) and \(\mu^{(3)}\) are complex conjugate. The series is obviously a theta series in three variables whose moduli have been specialized in a number-theoretical way. We want to transform this series into a similar one in which \(\tau_1\), \(\tau\) are replaced by their reciprocals. This could be done by using the general theory of transformations. I prefer to derive the formula directly in the familiar way.

From now on we write
\[e^{x}=\exp(x),\]
\NFolio{HE17a}{83}and, with \(x_1\), \(x_2\), \(x_3\) real variables, we put, for short,
\[y_i=x_1\alpha_1^{(i)}+x_2\alpha_2^{(i)}+x_3\alpha_3^{(i)}\quad i=1,2,3.\]
The function
\[f(x_1,x_2,x_3)=\sum_{\mu}\exp\{-\pi(\mu^{(1)}+y_1)^{2}\tau_1-2\pi\tau(\mu^{(2)}+y_2)(\mu^{(3)}+y_3)\}\]
is obviously periodic in \(x_1\), \(x_2\), \(x_3\), with periods 1, 0, 0; 0, 1, 0; and 0, 0, 1, respectively. We expand it in a Fourier series and then set all its arguments equal to zero, which gives
\[\begin{gathered} f(0,0,0) \\ =\sum_{m_1,m_2,m_3}\iiint\limits_{000}^{111}f(x_1,x_2,x_3)\exp\{2\pi i(m_1x_1+m_2x_2+m_3x_3)\}dx_1dx_2dx_3. \end{gathered}\]
For an individual term of this sum we first find
\[J=\iiint\limits_{-\infty}^{+\infty}\exp\{-\pi\tau_1y_1^{2}-2\pi\tau y_2y_3+2\pi i(m_1x_1+m_2x_2+m_3x_3)\}dx_1dx_2dx_3.\]
If we first change the variables of integration to \(y_1\), \(u\), \(v\) by putting
\[y_3=\frac{u+iv}{\sqrt{2}},\quad y_2=\frac{u-iv}{\sqrt{2}},\]
and then to \(y_1+\text{const.}\), \(u+\text{const.}\), \(v+\text{const.}\), a short calculation gives
\[J=\frac{1}{\sqrt{|d|}N(\mathfrak{a})}\frac{1}{\sqrt{\tau_1\tau^{2}}}\exp\left\{-\frac{\pi}{\tau_1}\lambda^{(1)2}-\frac{2\pi}{\tau}\lambda^{(2)}\lambda^{(3)}\right\}.\]
Here
\[\lambda^{(1)}=\sum_{p=1}^{3}A_p^{(1)}m_p\]
is a number of the ideal \((A_1^{(1)},A_2^{(1)},A_3^{(1)})\), which, as explained in 1., is equal to \(\frac{1}{\mathfrak{a}\mathfrak{d}}\). Thus we get the formula
\[\sum\exp\{-\pi\tau_1\mu^{(1)2}-2\pi\tau\mu^{(2)}\mu^{(3)}\}=\frac{\sum\exp\left\{-\frac{\pi}{\tau_1}\lambda^{(1)2}-\frac{2\pi}{\tau}\lambda^{(2)}\lambda^{(3)}\right\}}{\sqrt{|d|}N(\mathfrak{a})\sqrt{\tau_1\tau^{2}}}.\]
On the left \(\mu^{(1)}\) runs through all the numbers of \(\mathfrak{a}\), and on the right \(\lambda^{(1)}\) through all the numbers of \(\frac{1}{\mathfrak{a}\mathfrak{d}}\), including 0.

\NFolio{HE17a}{84}We now replace \(\tau_1\), \(\tau\) by \(\frac{\tau_1}{\sqrt[3]{|d|N(\mathfrak{a})^{2}}}\), \(\frac{\tau}{\sqrt[3]{|d|N(\mathfrak{a})^{2}}}\), which removes the numerical factor on the right. This gives the following theorem:

To every ideal \(\mathfrak{a}\) of \(k\) associate the following function:
\[\vartheta(\tau_1,\tau;\mathfrak{a})=\sum_{\mu^{(1)}\equiv 0(\mathfrak{a})}\exp\left\{-\pi\frac{\tau_1\mu^{(1)2}+2\tau\mu^{(2)}\mu^{(3)}}{\sqrt[3]{|d|N(\mathfrak{a})^{2}}}\right\}.\]
Then the transformation formula
\[\EqKey{en-eq-27-3}\vartheta(\tau_1,\tau;\mathfrak{a})=\frac{1}{\sqrt{\tau_1\tau^{2}}}\vartheta\left(\frac{1}{\tau_1},\frac{1}{\tau};\frac{1}{\mathfrak{a}\mathfrak{d}}\right) \tag{3}\]
holds.

The generalization to an arbitrary field of degree \(n\) is obvious. If \(r_1\) of its conjugate fields are real, say \(k^{(1)}\), \(k^{(2)}\) \(\ldots\) \(k^{(r_1)}\), while the other \(2r_2\) occur in complex conjugate pairs, we have to set up a theta series in \(n=r_1+2r_2\) variables. Its exponent is
\[-\frac{\pi}{\sqrt[n]{|d|N(\mathfrak{a})^{2}}}\sum_{p=1}^{n}\tau_p|\mu^{(p)}|^{2},\]
where the \(\tau\) assigned to the fields in each complex conjugate pair are equal.

\Head{\SecKey{1-s3}3.}
To express the \(\zeta\)-function of the field \(k\) in terms of the theta series above, we first consider, for \(s>1\), the partial sum
\[\zeta(s;\mathfrak{a})=\sum_{\mathfrak{a}\mathfrak{j}\sim 1}\frac{1}{N(\mathfrak{j})^{s}},\]
which is taken over the distinct ideals \(\mathfrak{j}\) of the class \(\mathfrak{a}^{-1}\). Obviously
\[\zeta(s;\mathfrak{a})=N(\mathfrak{a})^{s}\sum_{\substack{\mu\equiv 0(\mathfrak{a}) \\ (\mu)}}{}^{'}\frac{1}{N(\mu)^{s}},\]
where \(\mu\) now runs through all the nonzero numbers of the ideal \(\mathfrak{a}\) that do not differ merely by unit factors, or, more simply, the principal ideal \((\mu)\) runs exactly once through all ideals divisible by \(\mathfrak{a}\), excluding 0.

\NFolio{HE17a}{85}I now write, for \(\mu=\mu^{(1)}\) corresponding to the real field \(k^{(1)}\),
\[\frac{c^{-\frac{s}{2}}}{|\mu|^{s}}=\frac{1}{\Gamma\left(\frac{s}{2}\right)}\int\limits_{0}^{\infty}e^{-c\mu^{(1)2}x}x^{\frac{s}{2}-1}dx,\]
and for the conjugate numbers from \(k^{(2)}\) and \(k^{(3)}\) I write instead
\[\frac{2^{-s}c^{-s}}{(\mu^{(2)}\mu^{(3)})^{s}}=\frac{1}{\Gamma(s)}\int\limits_{0}^{\infty}e^{-2c\mu^{(2)}\mu^{(3)}y}y^{s-1}dy.\]
By \(c\) I mean the positive number
\[c=\frac{\pi}{\sqrt[3]{|d|N^{2}(\mathfrak{a})}}.\]
So we have
\[\begin{gathered} \frac{2^{-s}c^{-\frac{3}{2}s}}{|N(\mu)|^{s}}=\frac{(2\pi^{\frac{3}{2}})^{-s}|d|^{\frac{1}{2}s}N(\mathfrak{a})^{s}}{|N(\mu)|^{s}} \\ =\frac{1}{\Gamma(s)\Gamma\left(\frac{s}{2}\right)}\int\limits_{0}^{\infty}\int\limits_{0}^{\infty}(xy^{2})^{\frac{s}{2}}\exp\{-c(\mu^{(1)2}x+2\mu^{(2)}\mu^{(3)}y)\}\frac{dxdy}{xy} \end{gathered}\]
and
\[\EqKey{en-eq-31-4}\begin{gathered} \mathrm{Z}(s;\mathfrak{a})=\Gamma(s)\Gamma\left(\frac{s}{2}\right)(2^{-1}\pi^{-\frac{3}{2}}\sqrt{|d|})^{s}\zeta(s;\mathfrak{a}) \\ =\sum_{(\mu^{(1)})}{}^{'}\iint\limits_{0}^{\infty}(xy^{2})^{\frac{s}{2}}\exp\{-c(\mu^{(1)2}x+2\mu^{(2)}\mu^{(3)}y)\}\frac{dxdy}{xy}. \end{gathered} \tag{4}\]
The one difficulty on which the study of this \(\mathrm{Z}(s;\mathfrak{a})\) seems to have foundered until now is the restriction on summation over the \(\mu\), which are, after all, to run only through the \emph{distinct principal ideals} divisible by \(\mathfrak{a}\). This difficulty can be overcome in the simplest way: we shift the restriction from the summation to the integration, so that the sum can be carried out and leads straight to the theta series.

To see this, take, say, the positive fundamental unit \(\eta=\eta^{(1)}(>1)\) of \(k\), with conjugates \(\eta^{(2)}\), \(\eta^{(3)}\), so that
\[|\eta^{(2)}|^{2}=\eta^{(2)}\eta^{(3)}=\eta^{-1}.\]
\NFolio{HE17a}{86}For an individual term in \Go{en-eq-31-4}{(4)}, introducing \(\eta^{-2}x\) and \(\eta y\) as the new variables has the same effect as replacing \(\mu^{(1)}\), \(\mu^{(2)}\), \(\mu^{(3)}\) by their associates \(\eta^{(1)}\mu^{(1)}\), \(\eta^{(2)}\mu^{(2)}\), \(\eta^{(3)}\mu^{(3)}\).

We now make the following substitution in the integral:
\[x=e^{2v}u,\quad y=e^{-v}u.\]
We have
\[\frac{\partial(x,y)}{\partial(u,v)}=3ue^{v},\quad xy^{2}=u^{3},\quad xy=e^{v}u^{2}.\]
Thus
\[\EqKey{en-eq-33-5}\begin{gathered} \iint\limits_{0}^{\infty}(xy^{2})^{\frac{s}{2}}\exp[-c(\mu^{(1)2}x+2\mu^{(2)}\mu^{(3)}y)]\frac{dxdy}{xy} \\ =3\int\limits_{v=-\infty}^{+\infty}\int\limits_{u=0}^{\infty}u^{\frac{3}{2}s-1}\exp[-c(\mu^{(1)2}e^{2v}+2\mu^{(2)}\mu^{(3)}e^{-v})u]dudv. \end{gathered} \tag{5}\]
Now for any function \(f\) we have
\[\begin{gathered} \int\limits_{v=-\infty}^{+\infty}f(e^{v})dv=\sum_{n=-\infty}^{+\infty}\int\limits_{(-\frac{1}{2}+n)\log\eta}^{(+\frac{1}{2}+n)\log\eta}f(e^{v})dv \\ =\sum_{n=-\infty}^{+\infty}\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}f(\eta^{n}e^{v})dv=\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\sum_{n=-\infty}^{+\infty}f(\eta^{n}e^{v})dv. \end{gathered}\]
So if we put the exponential expression in place of \(f\), it follows that
\[\begin{gathered} \int\limits_{v=-\infty}^{+\infty}\exp[-c(\mu^{(1)2}e^{2v}+2\mu^{(2)}\mu^{(3)}e^{-v})u]dv \\ =\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\sum_{n=-\infty}^{+\infty}\exp[-c(\eta^{2n}\mu^{(1)2}e^{2v}+2\eta^{-n}\mu^{(2)}\mu^{(3)}e^{-v})u]dv. \end{gathered}\]
In this sum \(\eta^{n}\mu^{(1)}\) now runs through all the associates of \(\mu^{(1)}\) with the same sign. But changing the sign of \(\mu^{(1)}\) leaves the expression unchanged, so for the integral over \(v\) from \(-\infty\) to \(+\infty\) we have
\[=\frac{1}{2}\int\limits_{-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\sum\exp(\ldots)dv,\]
with the sum taken over \emph{all} the associates of \(\mu^{(1)}\). If we now also sum in \Go{en-eq-33-5}{(5)} over all the distinct ideals \(\mu^{(1)}\) \NFolio{HE17a}{87}(except 0), we finally get exactly our theta series, with only the term whose exponent is zero missing. So we have
\[\mathrm{Z}(s;\mathfrak{a})=\frac{3}{2}\int\limits_{v=-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\int\limits_{u=0}^{\infty}u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}dudv.\]
Moreover, as its derivation shows, this expression depends not on \(\mathfrak{a}\) itself but only on the class of \(\mathfrak{a}\). From here the argument proceeds exactly as in Riemann, using the transformation formula \Go{en-eq-27-3}{(3)}. In the integral over \(u\) from 0 to 1 we introduce \(\frac{1}{u}\) as the new variable and apply \Go{en-eq-27-3}{(3)} to get
\[\begin{gathered} \int\limits_{u=0}^{\infty}\ldots du \\ =\int\limits_{u=1}^{\infty}\left[u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}+u^{-\frac{3}{2}s-1}\left\{\vartheta\left(\frac{e^{2v}}{u},\frac{e^{-v}}{u};\mathfrak{a}\right)-1\right\}\right]du \\ =\int\limits_{u=1}^{\infty}\left[u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}+u^{\frac{3}{2}(1-s)-1}\left\{\vartheta\left(e^{-2v}u,e^{v}u;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)-1\right\}\right]du \\ +\int\limits_{1}^{\infty}(u^{\frac{3}{2}(1-s)-1}-u^{-\frac{3}{2}s-1})du. \end{gathered}\]
Once we also integrate over \(v\), we can replace \(v\) by \(-v\) in the second \(\vartheta\)-function, and we get the following \emph{final formula}:
\[\EqKey{en-eq-33-6}\begin{gathered} \mathrm{Z}(s;\mathfrak{a})=\frac{\log\eta}{s(s-1)} \\ +\frac{3}{2}\int\limits_{v=-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}\int\limits_{1}^{\infty}\left[u^{\frac{3}{2}s-1}\{\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})-1\}+u^{\frac{3}{2}(1-s)-1}\left\{\vartheta\left(e^{2v}u,e^{-v}u;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)-1\right\}\right]dudv. \end{gathered} \tag{6}\]
It follows at once:

\emph{\(\mathrm{Z}(s,\mathfrak{a})\) is regular throughout the finite plane apart from the poles at \(s=0\), 1, and}
\[\mathrm{Z}(s;\mathfrak{a})+\mathrm{Z}\left(s;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)\]
\emph{is unchanged when \(s\) is interchanged with \(1-s\).}

\NFolio{HE17a}{88}In particular, if we now let \(\mathfrak{a}\) run through a system of representatives of all the ideal classes in \(k\), then \(\frac{1}{\mathfrak{a}\mathfrak{d}}\) does the same, and
\[2\sum_{\mathfrak{a}}\mathrm{Z}(s;\mathfrak{a})=\sum_{\mathfrak{a}}\left[\mathrm{Z}(s,\mathfrak{a})+\mathrm{Z}\left(s;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)\right].\]
If \(\zeta_k(s)\) denotes the \(\zeta\)-function of the field \(k\), we have thus proved that
\[s(1-s)(2^{-1}\pi^{-\frac{3}{2}}\sqrt{|d|})^{s}\Gamma(s)\Gamma\left(\frac{s}{2}\right)\zeta_k(s)=\mathrm{Z}(s)\]
\emph{is an entire function and is unchanged when \(s\) is replaced by \(1-s\).}

\Head{\SecKey{1-s4}4.}
Generalizing the theorem to arbitrary fields presents not the slightest difficulty. The result is as follows:

Let \(\zeta_k(s)\) be the \(\zeta\)-function of the field \(k\) of degree \(n\) and fundamental number \(d\). Suppose that among the conjugate fields there are \(r_1\) real fields and \(r_2\) pairs of imaginary fields (\(n=r_1+2r_2\)). We put
\[A=2^{-r_2}\pi^{-\frac{n}{2}}\sqrt{|d|}.\]
\emph{Then the function}
\[\mathrm{Z}(s)=s(1-s)A^{s}\Gamma(s)^{r_2}\Gamma\left(\frac{s}{2}\right)^{r_1}\zeta_k(s)\]
\emph{is an entire function that does not vanish at \(s=0\), 1 and, moreover, is unchanged when \(s\) is interchanged with \((1-s)\).}

As for the zeros of \(\zeta_k(s)\), it is obvious that the negative even and odd integers are zeros of \(\zeta_k(s)\) with multiplicities that depend on the values of \(r_1\) and \(r_2\). The point \(s=0\) is a zero of multiplicity \((r_1+r_2-1)\), so its multiplicity is the number of independent units of the field.

Formula \Go{en-eq-33-6}{(6)} also gives at once the statement about the genus of \(\mathrm{Z}(s)\). Quite elementary estimates show that there is a constant \(a\) such that for all sufficiently large \(|s|\)
\[|\mathrm{Z}(s)|<e^{a|s|\log|s|}.\]
\NFolio{HE17a}{89}Finally, \(\mathrm{Z}(s)\) really is transcendental, for formula \Go{en-eq-33-6}{(6)} shows that for no fixed \(m\) do we have
\[\lim_{s=\infty}\frac{\mathrm{Z}(s)}{s^{m}}=0.\]
If we put \(s=\frac{1}{2}+z\), then \(\mathrm{Z}(s)\) becomes an even function of \(z\), and hence an entire transcendental function of \(u=z^{2}\) for which the inequality
\[|\mathrm{Z}(\frac{1}{2}+\sqrt{u})|<e^{|u|^{\frac{1}{2}+\varepsilon}}\]
holds for all sufficiently large \(|u|\) and every \(\varepsilon>0\). It therefore has infinitely many zeros \(u_1\), \(u_2\), \(\ldots\), and we have the convergent representation as a product
\[\mathrm{Z}(\frac{1}{2}+\sqrt{u})=Cu^{m}\prod_{n=1}^{\infty}\left(1-\frac{u}{u_n}\right).\]

The whole method of proof can obviously be carried over directly to ring ideals and to modules in general, and also to number rays in the following sense: Let \(\alpha\) be a fixed integer of the field. Now consider the numbers \(\mu\) that satisfy the congruence
\[\mu\equiv\alpha.\text{unit }\Mod{\mathfrak{a}}\]
for some unit. If in
\[\sum\frac{1}{N(\mu)^{s}}\]
we let \(\mu\) run only through these numbers, taking just one of each set of associates, then rewriting the sum in the appropriate way using the \(\Gamma\)-integral leads us back to theta series. But they now occur not just at the zero values of the arguments, and their transformation formula is then a little more complicated. These series will have to be used in studying primes in linear forms of the algebraic field\Fn{See my paper to appear in these Nachr.: Über die \(L\)-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper, where I also give the detailed proof for the general algebraic field.}.

Finally, I mention that for totally real fields and some other kinds of fields the continuation of \(\zeta_k(s)\) can be proved without using theta functions. I will give that proof in another context.

\Right{Basel, December 1916.}
\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. A new application of zeta functions (1917)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~90--95}
\PaperTitle{\NFolio{HE17b}{90}On a New Application of Zeta Functions to the Arithmetic of Number Fields.}
\Center{By}
\Center{E. Hecke of Basel.}
\Center{Presented by D. Hilbert at the meeting of January 13, 1917.}
The applications made so far of the Dedekind function \(\zeta_k(s)\) of the algebraic field \(k\) to the theory of that field fall essentially into two kinds:

In the first, only the behavior of \(\zeta_k(s)\) near \(s=1\) matters. This includes determining the class number of \(k\) and showing that there are infinitely many prime ideals of a certain kind. In the other kind of application, which Riemann originated in his 1859 paper on the number of primes, what matters is the exact behavior of the analytic function \(\zeta_k(s)\) throughout the plane. This gives a sharp estimate for the number of prime ideals of a prescribed kind; as is well known, the zeros of certain functions closely related to \(\zeta_k(s)\) play a decisive role in this estimate. Thus the finer behavior of \(\zeta_k(s)\) as an analytic function of \(s\) can tell us about purely arithmetical properties of the field \(k\). Until now, to be sure, \(\zeta_k(s)\) has been understood in only a few cases, and then only through knowledge of the decomposition laws for the primes in the field \(k\). Now that I have shown, in a note printed just above in these Nachrichten, that \((s-1)\zeta_k(s)\) is always an entire transcendental function and satisfies a simple functional equation, it becomes possible to draw conclusions about arithmetical properties of \(k\) from the behavior \NFolio{HE17b}{91}of \(\zeta_k(s)\) to a much greater extent than before.

For when the decomposition of the primes is known, we now have two essentially different representations of \(\zeta_k(s)\) at our disposal: one from the general theory and the other from the decomposition laws. By comparing the two representations we can then draw conclusions about the field \(k\).

This is how I have succeeded in making this new application of the \(\zeta\)-function to the arithmetical theory of the number field. The functional equation proves to be a rich source of arithmetical truths whose full variety we cannot yet take in. The first fields to which the method can be applied without difficulty are the class fields furnished by the theory of complex multiplication of elliptic functions. For these fields the decomposition laws for the primes are known, with the exception of finitely many primes. The discriminant of these fields was determined only through the profound and very extensive developments of Mr. \emph{Fueter}\Fn{\emph{R. Fueter}, Abelsche Gleichungen in quadratisch imaginären Zahlkörpern. Math. Ann. vol. 75 (1914), p. 177.}; but from his theorems, as far as I can see, nothing yet follows directly about those exceptional primes. This is where the method I sketched above shows its strength, \emph{for the functional equation of the \(\zeta\)-function of these fields is precisely equivalent to the fact that certain primes occur in their discriminant to exactly specified exponents and that these are the only exceptional primes, with a decomposition that can likewise be specified exactly.}

This will probably turn out to be the simplest proof of the stated theorems about class fields. To carry it out, we need only complete the theory of ring ideals in quadratic fields and of the associated zeta functions. If we use ray ideals\Fn{Cf. my forthcoming paper in these Nachrichten on the general \(L\)-functions.} instead of ring ideals, the analogous argument gives the theorems for the division fields of elliptic functions, once the preliminary work in the theory of functions has been done.

In what follows I will give the proof for the simplest case, in which the ring coincides \NFolio{HE17b}{92}with the ground field, so that we are dealing with the ordinary notion of an ideal.

Let \(k\) be an imaginary quadratic number field with discriminant \(d\) and class number \(h\). As the theory of complex multiplication teaches, for certain arguments \(\tau\) the elliptic modular function \(J(\tau)\) gives an algebraic number field \(K\) with the following properties:

1) \(K\) is relatively Abelian over \(k\), of relative degree \(h\).

2) The decomposition of the prime ideals \(\mathfrak{p}\) of \(k\) in \(K\) follows this rule: If \(f\) is the smallest positive exponent such that
\[\mathfrak{p}^{f}\sim 1\text{ in }k,\]
then \(\mathfrak{p}\) splits in \(K\) into \(\frac{h}{f}\) distinct factors of the same degree. The only exceptions are finitely many prime ideals about whose behavior nothing is known.

I will now use my method to show that this implies the following: \emph{The relative discriminant of \(K\) over \(k\) is 1, and decomposition law 2) holds for all \(\mathfrak{p}\) without exception.}

Mr. \emph{Furtwängler} gives proofs of both assertions: from the general proof of existence of the class field it is easy to see that \(K\) is the class field. To deal with the exceptional primes, however, one also needs the law of reciprocity for \(l\)th power residues\Fn{\emph{P. Furtwängler}, Allgemeiner Existenzbeweis f. d. Klassenkörper \ldots Math. Ann. vol. 63 (1906) p. 1, and Allgemeiner Beweis des Zerlegungssatzes in these Nachr. 1911, p. 293.}. According to Mr. \emph{Fueter}, it takes the whole theory of number rays to prove that \(K\) is unramified.

For the proof we first construct the function \(\zeta_K(s)\) for \(K\) on familiar principles. We have (\(\mathfrak{R}(s)>1\))
\[\EqKey{en-eq-58-1}\zeta_K(s)=\prod_{\mathfrak{P}}(1-N(\mathfrak{P})^{-s})^{-1}, \tag{1}\]
where \(\mathfrak{P}\) runs through all the distinct prime ideals of \(K\) and \(N\) denotes the norm in \(K\). If in this product we look at the factors coming from the divisors \(\mathfrak{P}\) of a particular prime ideal \(\mathfrak{p}\) of \(k\) (\(\mathfrak{p}\) not exceptional), then, as is well known, these factors can also be written as
\[\EqKey{en-eq-58-2}\prod_{\chi}(1-\chi(\mathfrak{p})n(\mathfrak{p})^{-s})^{-1}. \tag{2}\]
\NFolio{HE17b}{93}Here \(n(\mathfrak{p})\) is the norm of \(\mathfrak{p}\) in \(k\), and \(\chi(\mathfrak{p})\) is a class character assigned to the ideal class of \(\mathfrak{p}\) in the Abelian group of ideal classes in \(k\). The product is taken over all \(h\) characters \(\chi\) (the \(\chi\) are \(h\)th roots of unity). The product \Go{en-eq-58-2}{(2)}, taken over all prime ideals \(\mathfrak{p}\) that follow decomposition law 2), is thus contained in product \Go{en-eq-58-1}{(1)}, but the latter also contains finitely many factors belonging to the exceptional ideals.

Now put
\[L(s,\chi)=\prod_{\mathfrak{p}}(1-\chi(\mathfrak{p})n(\mathfrak{p})^{-s})^{-1}=\sum_{\mathfrak{a}}\frac{\chi(\mathfrak{a})}{n(\mathfrak{a})^{s}}.\]
Here the product is to run over \emph{all} prime ideals \(\mathfrak{p}\) in \(k\), and the sum over all ideals \(\mathfrak{a}\) of \(k\). If \(\chi\) is the principal character (equal to 1 for every class), then the corresponding function is \(L=\zeta_k(s)\). Now let \(\mathfrak{q}\) be an exceptional prime ideal in \(k\). Suppose it splits in \(K\) into \(e_1\) distinct factors of relative degree \(f_1\). The parts of \Go{en-eq-58-1}{(1)} coming from these factors then have the form
\[(1-n(\mathfrak{q})^{-f_1s})^{-e_1},\]
and the corresponding factors in the \(L(s,\chi)\) are
\[(1-n(\mathfrak{q})^{-fs})^{-e}.\]
Here \(ef=e_1f_1\), provided \(\mathfrak{q}\) does not divide the relative discriminant. Thus we get
\[\EqKey{en-eq-59-3}\zeta_K(s)=\varphi(s)\prod_{\chi}L(s,\chi), \tag{3}\]
where
\[\EqKey{en-eq-59-4}\varphi(s)=\prod_{\mathfrak{q}}\frac{(1-n(\mathfrak{q})^{-fs})^{e}}{(1-n(\mathfrak{q})^{-f_1s})^{e_1}}. \tag{4}\]
Here the product is to run over the finitely many exceptional ideals \(\mathfrak{q}\). Now, as is well known\Fn{Cf., for example, Epstein, Zur Theorie allgemeiner Zetafunktionen. Math. Ann. vol. 63 (1907). Of course, this also follows from my more general theorems.}, we have the following theorem for each \(L(s,\chi)\):
\[(2^{-1}\pi^{-1}\sqrt{|d|})^{s}\Gamma(s)L(s,\chi)\]
is unchanged when \(s\) is replaced by \(1-s\) and \(\chi\) by \(\chi^{-1}\). On the other hand, I have shown\Fn{Cf. my preceding paper.} that the function \NFolio{HE17b}{94}\[(2^{-h}\pi^{-h}\sqrt{|D|})^{s}\Gamma(s)^{h}\zeta_K(s)\]
is likewise unchanged when \(s\) is interchanged with \(1-s\). (\(D\) is the discriminant of \(K\).) For \(K\) is totally imaginary and has degree \(2h\). Together with \Go{en-eq-59-3}{(3)} this gives the following:
\[\varphi(s)\left(\frac{\sqrt{|d|}^{h}}{\sqrt{|D|}}\right)^{-s}\]
is likewise unchanged when \(s\) is replaced by \(1-s\). Looking at the zeros and poles of \(\varphi(s)\) shows at once that this is possible only if \(\varphi\) and the quantity in parentheses are independent of \(s\), so
\[\begin{gathered} \varphi(s)=1, \\ |D|=|d|^{h}. \end{gathered}\]
But the second equation says---using the familiar theorems on discriminants---that \(K\) has relative discriminant 1 over \(k\).

It follows further from \(\varphi(s)=1\) that the factors in \Go{en-eq-59-4}{(4)} with the same value of \(n(\mathfrak{q})\) must have product 1 on their own. Thus
\[\EqKey{en-eq-60-5}(1-n(\mathfrak{q})^{-fs})^{e}=(1-n(\mathfrak{q})^{-f_1s})^{e_1} \tag{5}\]
if there is only \emph{one} exceptional prime ideal \(\mathfrak{q}\) with norm \(=n(\mathfrak{q})\), or
\[\EqKey{en-eq-60-6}(1-n(\mathfrak{q})^{-fs})^{2e}=(1-n(\mathfrak{q})^{-f_1s})^{e_1}(1-n(\mathfrak{q})^{-f_1's})^{e_1'} \tag{6}\]
if there are two distinct exceptional prime ideals \(\mathfrak{q}\) and \(\mathfrak{q}'\) with the same norm. In the latter case the exponents \(e_1\) and \(e_1'\) obviously have the same value for the two ideals, since \(K\) is an absolute Galois field. Equation \Go{en-eq-60-5}{(5)}, as we see again by looking at the zeros, can hold only if
\[f=f_1,\quad e=e_1,\]
that is, \(\mathfrak{q}\) must follow decomposition law 2) after all. Likewise, \Go{en-eq-60-6}{(6)} can hold only if
\[f_1=f_1'=f,\quad 2e=e_1+e_1'.\]
But since
\[h=e_1f_1=e_1'f_1'=ef,\]
we have \(e_1=e_1'=e\), and \(\mathfrak{q}\) is again no exceptional ideal.

This proves the assertion. Naturally, in general one cannot infer the decomposition laws \NFolio{HE17b}{95}for prime ideals \emph{uniquely} from the \(\zeta\)-function of a field; this is possible only for an absolute Galois field. The method therefore still applies unchanged to ring class fields, but no longer to division fields, since these need not be Galois fields. Some further number-theoretical arguments are needed here.

As we see, the proof is extraordinarily simple. One might say that the decomposition laws and the theorems about the factors of the relative discriminant of the higher class fields find perhaps their shortest and most complete expression in the theorem that for all these relatively Abelian number fields the relation
\[\zeta_K(s)=\prod_{\chi}L(s,\chi)\]
always holds, where the system of characters consists of the complete system of primitive characters modulo all divisors of the associated conductor.

\Right{Basel, January 1917.}
\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. L-functions and Dirichlet’s Theorem on Primes (1917)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1917), pp.~299--318}
\PaperTitle{\NFolio{HE17c}{299}On the \(L\)-Functions and Dirichlet's Theorem on Primes for an Arbitrary Number Field.}
\Center{By}
\Center{E. Hecke of Basel.}
\Center{Presented by E. Landau at the meeting of June 9, 1917.}
In a paper that appeared recently\Fn{Über die Zetafunktion beliebiger algebraischer Zahlkörper. These Nachrichten 1917 (meeting of December 23, 1916).} I showed that the Dirichlet--Dedekind function \(\zeta_k(s)\) of an arbitrary algebraic number field has the following property: \((s-1)\zeta_k(s)\) is an entire transcendental function and satisfies a certain functional equation. In what follows I carry over the method used there to the functions that correspond, in an arbitrary number field, to the familiar \(L\)-functions, for which, when \(\mathfrak{R}(s)>1\), we have
\[L(s)=\sum_{n=1}^{\infty}\chi(n)n^{-s}\]
and \(\chi\) is a character for an integral modulus.

The continuation of the general \(L\)-functions, like that of \(\zeta_k(s)\), can be proved very simply by a transformation formula for certain theta functions. Using the familiar methods, I get from this a proof of the most general formulation of Dirichlet's theorem on primes in an arithmetic progression, namely:

\emph{Let \(\mathfrak{f}\) be an ideal of an algebraic number field, and \(\mathfrak{r}\) an arbitrary ideal prime to \(\mathfrak{f}\). Then in the ideal class determined by \(\mathfrak{r}^{-1}\)\Fn{I give the proof only for the wider notion of equivalence.} there are infinitely many prime ideals \(\mathfrak{p}\) such that the number}
\[\xi=\mathfrak{p}\mathfrak{r}\]
\emph{is congruent to a unit modulo \(\mathfrak{f}\).}

\NFolio{HE17c}{300}Thus if we take \(\mathfrak{r}\) to be a principal ideal prime to \(\mathfrak{f}\), there are infinitely many primes \(\pi\) in the field that satisfy the congruence
\[\pi\equiv\varrho\Mod{\mathfrak{f}}.\]

For this theorem one needs only the continuation of the \(L\), not the functional equation. But in another paper I apply this functional equation to the division fields of elliptic functions, so I give its derivation here as well. The proof, though very simple in principle, requires a number of formal steps.

\Head{\SecKey{3-s1}\HeadMark{3-h72}{§ 1. Lemmas on Algebraic Fields}§ 1.\NL Lemmas on Algebraic Fields\Fn{For this section cf. the paper cited above, which gives further details.}.}
Let \(k\) be an algebraic number field of degree \(n\). We distinguish conjugate fields and numbers by superscripts. We use the ordinary (wider) notion of equivalence, according to which two ideals are equivalent if their quotient is a number of the field. We consider congruences modulo integral and fractional ideals. If \(\mathfrak{a}\) and \(\mathfrak{b}\) are two ideals, then by the ideal \(\mathfrak{j}=\frac{\mathfrak{a}}{\mathfrak{b}}\) we mean the totality of the numbers \(\mu\) for which \(\frac{\mathfrak{b}}{\mathfrak{a}}(\mu)\) is an integral ideal, and we set
\[\frac{N(\mathfrak{a})}{N(\mathfrak{b})}=N(\mathfrak{j}),\]
a rational number.

Every ideal \(\mathfrak{j}\) has a basis. The square of the determinant formed from the basis numbers and their conjugates has absolute value \(d\cdot N^{2}(\mathfrak{j})\), where \(d\) is the absolute value of the discriminant of the field. The congruence
\[\mu_1\equiv\mu_2\Mod{\mathfrak{j}}\]
is to mean that \(\mu_1-\mu_2\) is a number of \(\mathfrak{j}\). The following theorem is of fundamental importance\Fn{Mr. \Sp{Landau} has pointed out to me that this theorem, first stated by \emph{Landsberg} (Math. Ann. vol. 50), but given a rather complicated proof there, follows almost at once from \emph{Dedekind}'s theory and should therefore properly be called Dedekind's theorem. (Über die Diskriminanten endlicher Körper, Abh. d. Ges. d. Wiss. zu Göttingen, vol. 29 [1882]).}:

\NFolio{HE17c}{301}Let \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) be the basis of an arbitrary ideal \(\mathfrak{a}\). Consider the matrix
\[A=\begin{pmatrix} \alpha_1^{(1)} & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)} & \alpha_2^{(2)} & \ldots & \alpha_n^{(2)} \\ \hdotsfor{4} \\ \alpha_1^{(n)} & & \ldots & \alpha_n^{(n)} \end{pmatrix}\]
and its inverse
\[A^{-1}=\begin{pmatrix} \mathrm{A}_1^{(1)} & \mathrm{A}_1^{(2)} & \ldots & \mathrm{A}_1^{(n)} \\ \mathrm{A}_2^{(1)} & \mathrm{A}_2^{(2)} & \ldots & \mathrm{A}_2^{(n)} \\ \hdotsfor{4} \\ \mathrm{A}_n^{(1)} & \mathrm{A}_n^{(2)} & \ldots & \mathrm{A}_n^{(n)} \end{pmatrix}.\]
The numbers
\[\mathrm{A}_1^{(1)},\quad \mathrm{A}_2^{(1)},\quad \ldots\quad \mathrm{A}_n^{(1)}\]
in the first column then form the basis of the ideal \(\frac{1}{\mathfrak{a}\mathfrak{d}}\), where \(\mathfrak{d}\) denotes the different of the field \(k=k^{(1)}\).

It follows that if \(\eta\) is an integer or a fraction in \(k\) whose denominator divides the different \(\mathfrak{d}\), then the trace of \(\eta\) is an integer.

For if we put
\[\xi^{(p)}=\sum_{r=1}^{n}m_r\alpha_r^{(p)},\quad p=1,\ldots n,\]
the first of the following equations gives the second:
\[\begin{gathered} \sum_{p=1}^{n}\mathrm{A}_q^{(p)}\alpha_r^{(p)}=\delta_{qr} \\ \sum_{p=1}^{n}\mathrm{A}_q^{(p)}\xi^{(p)}=m_q,\quad q=1,\ldots n. \end{gathered}\]

Now take the ideal \(\mathfrak{a}=1\). Then \(\xi=\xi^{(1)}\) runs through all the integers of \(k\) as the \(m_r\) run through all rational integers. The last equation thus says, in this case, that the trace of every number in the ideal \(\frac{1}{\mathfrak{d}}\) is an integer.

We denote the trace of a number \(\omega\) by
\[S(\omega)=\omega^{(1)}+\omega^{(2)}+\cdots\omega^{(n)}.\]

We now introduce the familiar division of all ideals into classes for a modulus \(\mathfrak{f}\), which is to be an \Sp{integral} ideal. Two \NFolio{HE17c}{302}integral ideals \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) prime to \(\mathfrak{f}\) are said to be equivalent \(\mkern-8mu\mo{\mathfrak{f}}\) if there is an integral ideal \(\mathfrak{a}\) prime to \(\mathfrak{f}\) such that
\[\mathfrak{a}\mathfrak{m}_1=(\alpha_1),\quad \mathfrak{a}\mathfrak{m}_2=(\alpha_2)\]
are principal ideals and
\[\alpha_1\equiv\alpha_2\Mod{\mathfrak{f}}.\]

The totality of all ideals equivalent \(\mkern-8mu\mo{\mathfrak{f}}\) to a given ideal forms a ``class \(\mkern-8mu\mo{\mathfrak{f}}\).'' (By ``class'' without qualification we will still mean only an ideal class in the old sense.) Every integral ideal prime to \(\mathfrak{f}\) belongs to exactly one class \(\mkern-8mu\mo{\mathfrak{f}}\).

With ordinary multiplication as the operation, the totality of the classes \(\mkern-8mu\mo{\mathfrak{f}}\) can obviously be viewed as an Abelian group. The principal class, or identity class, \(\mkern-8mu\mo{\mathfrak{f}}\) consists of the principal ideals \((\alpha)\) for which
\[\alpha\equiv\text{ unit }\Mod{\mathfrak{f}}.\]
The order of the group is
\[h(\mathfrak{f})=\frac{1}{w(\mathfrak{f})}h\cdot \varphi(\mathfrak{f}).\]
Here \(h\) is the class number of \(k\), \(w(\mathfrak{f})\) is the number of units in \(k\) that are incongruent \(\mkern-8mu\mo{\mathfrak{f}}\), and \(\varphi(\mathfrak{f})\) is the number of incongruent residue classes \(\mkern-8mu\mo{\mathfrak{f}}\) that are prime to \(\mathfrak{f}\).

We denote equivalence \(\mkern-8mu\mo{\mathfrak{f}}\) by \(\sim\Mod{\mathfrak{f}}\).

For fractional ideals whose numerators and denominators are prime to \(\mathfrak{f}\), we extend the notion of equivalence as follows:
\[\frac{\mathfrak{a}_1}{\mathfrak{b}_1}\sim\frac{\mathfrak{a}_2}{\mathfrak{b}_2}\Mod{\mathfrak{f}}\]
if
\[\mathfrak{b}_2\mathfrak{a}_1\sim\mathfrak{a}_2\mathfrak{b}_1\Mod{\mathfrak{f}}.\]

Now let \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) be \(w(\mathfrak{f})\) incongruent units \(\mkern-8mu\mo{\mathfrak{f}}\). Let \(\mathfrak{m}_1\), \(\mathfrak{m}_2\), \(\ldots\) also be a complete system of integral ideals in a fixed class, no two of which are equivalent \(\mkern-8mu\mo{\mathfrak{f}}\). There is then an ideal \(\mathfrak{a}\) such that
\[\mathfrak{a}\mathfrak{m}_1=\mu_1,\quad \mathfrak{a}\mathfrak{m}_2=\mu_2\ldots\]
are numbers in \(k\). There are \(\frac{\varphi(\mathfrak{f})}{w(\mathfrak{f})}\) of them. We now form the \(\varphi(\mathfrak{f})\) numbers that arise when we multiply the \(\mu\) by the \(w(\mathfrak{f})\) units \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\). We call \(\varphi(\mathfrak{f})\) numbers of this kind \NFolio{HE17c}{303}\emph{a complete residue system \(\mkern-8mu\mo{\mathfrak{f}}\) consisting of numbers divisible by \(\mathfrak{a}\)} and denote it for short by
\[R(\mathfrak{a};\mo{\mathfrak{f}}).\]
Here \(\mathfrak{a}\) may be integral or fractional and may also have divisors in common with \(\mathfrak{f}\). Thus \(R\) has the following properties:

It consists of \(\varphi(\mathfrak{f})\) numbers divisible by \(\mathfrak{a}\), which can be arranged as follows:
\[\begin{array}{ll} \varepsilon_1\mu_1, & \varepsilon_1\mu_2\ldots \\ \varepsilon_2\mu_1, & \varepsilon_2\mu_2\ldots \\ \varepsilon_3\mu_1, & \varepsilon_3\mu_2\ldots \\ \hdotsfor{2} \\ \varepsilon_{w(\mathfrak{f})}\mu_1 & \ldots \end{array}.\]
And every ideal prime to \(\mathfrak{f}\) in the ideal class \(\mathfrak{a}^{-1}\) is equivalent \(\mkern-8mu\mo{\mathfrak{f}}\) to an ideal \(\mu\mathfrak{a}^{-1}\).

\Head{\SecKey{3-s2}\HeadMark{3-h87}{§ 2. Characters mod f}§ 2.\NL Characters \(\mkern-8mu\mo{\mathfrak{f}}\).}
Now let \(\chi\) be a character of the Abelian group determined by \(\mathfrak{f}\). To each ideal \(\mathfrak{j}\) prime to \(\mathfrak{f}\) there corresponds a root of unity \(\chi(\mathfrak{j})\), which has the same value for all ideals equivalent to \(\mathfrak{j}\) \(\mkern-8mu\mo{\mathfrak{f}}\). If \(\mathfrak{j}\) is not prime to \(\mathfrak{f}\), we further define \(\chi(\mathfrak{j})=0\), and we always put \(\chi(0)=0\).

Let \(\mathfrak{f}\neq 1\) from now on. By \(\mathfrak{c}\) we mean a fixed integral ideal such that
\[\mathfrak{c}\mathfrak{f}=\omega\]
is a number; let \(\mathfrak{a}\) be an arbitrary ideal and
\[\lambda=\frac{\mathfrak{l}}{\mathfrak{a}\mathfrak{d}}\]
a number, with \(\mathfrak{l}\) an integral ideal. We then consider the following sum:
\[F(\lambda)=\sum_{\mu}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)e^{2\pi iS\left(\frac{\mu\lambda}{\omega}\right)}\quad (\mu\sim R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})).\]

As indicated in parentheses, \(\mu\) is to run through an \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\). This number \(F(\lambda)\) corresponds to the root numbers of the theory of cyclotomic fields.

\NFolio{HE17c}{304}First, \(F(\lambda)\) does not depend on the individual representatives \(\mu\), but is the same for all systems \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\). Indeed, first replace \(\mu\) in the exponent by \(\eta\mu\), where \(\eta\) is an arbitrary unit. Then for each of the \(w(\mathfrak{f})\) units \(\varepsilon_i\) we have
\[\eta\varepsilon_i\equiv\varepsilon_{i'}\Mod{\mathfrak{f}}\]
and
\[S\left(\frac{\eta\varepsilon_i\mu\lambda}{\omega}\right)=S\left(\frac{\varepsilon_{i'}\mu\lambda}{\omega}\right)+S\left((\eta\varepsilon_i-\varepsilon_{i'})\frac{\mu\lambda}{\omega}\right).\]
But the second number on the right is obviously a number of the ideal \(\frac{1}{\mathfrak{d}}\). By Dedekind's theorem its trace is a rational integer, and this makes no difference to the exponential function. When we sum over the units \(\varepsilon_i\), the \(\varepsilon_{i'}\) run through exactly the same units, so \(\Sigma\) again has exactly the same terms.

Second, if in \(\mu=\mathfrak{m}\mathfrak{a}\mathfrak{c}\) we replace \(\mathfrak{m}\) by an integral ideal \(\mathfrak{n}\) equivalent to it \(\mkern-8mu\mo{\mathfrak{f}}\), we may put
\[\nu=\mathfrak{n}\mathfrak{a}\mathfrak{c}\]
with
\[\mu\equiv\nu\Mod{\mathfrak{f}\mathfrak{a}\mathfrak{c}},\]
and nothing changes, for the same reason as before.

Further, \(F(\lambda)\) obviously depends not on \(\lambda\) itself but only on the \emph{ideal} \(\mathfrak{l}\): replacing \(\mu\) by \(\mu\eta\), which changes nothing, amounts to replacing \(\lambda\) by \(\eta\lambda\). Finally, \(F(\lambda)\) depends only on the class to which \(\mathfrak{l}\) belongs \(\mkern-8mu\mo{\mathfrak{f}}\), in the following sense: If there is an ideal \(\mathfrak{q}\) prime to \(\mathfrak{f}\) such that
\[\mathfrak{q}\mathfrak{l}_1=\gamma_1\quad \mathfrak{q}\mathfrak{l}_2=\gamma_2\]
and
\[\gamma_1\equiv\gamma_2\Mod{\mathfrak{f}}\]
(so that, if the ideals are prime to \(\mathfrak{f}\), \(\mathfrak{l}_1\sim\mathfrak{l}_2\Mod{\mathfrak{f}}\)), then obviously
\[F(\lambda_1)=F(\lambda_2),\]
again by Dedekind's theorem.

To reflect these properties in the notation, we can introduce the ideals \(\mathfrak{l}\), \(\mathfrak{m}\) themselves and assign the following quantity to each integral ideal \(\mathfrak{l}\):
\[F(\lambda)=G(\mathfrak{l})=\sum_{\mathfrak{m},\varepsilon_i}\chi(\mathfrak{m})e^{2\pi iS\left(\frac{\mathfrak{m}\mathfrak{l}}{\mathfrak{f}\mathfrak{d}}\right)}.\]
\NFolio{HE17c}{305}The sum is thus to run over any \(\frac{\varphi(\mathfrak{f})}{w(\mathfrak{f})}\) distinct integral ideals \(\mathfrak{m}\) in the ideal class \(\frac{\mathfrak{f}\mathfrak{d}}{\mathfrak{l}}\) that are inequivalent \(\mkern-8mu\mo{\mathfrak{f}}\), and then also over the units \(\varepsilon_i\).

We now distinguish two cases:

1) Let \(\mathfrak{l}\) be prime to \(\mathfrak{f}\).

Then let \(\mathfrak{l}_1\) be an integral ideal for which \(\mathfrak{l}_1\mathfrak{l}\sim 1\Mod{\mathfrak{f}}\). If we now put \(\mathfrak{n}\mathfrak{l}_1\) in place of \(\mathfrak{m}\), we have to let \(\mathfrak{n}\) run through ideals inequivalent \(\mkern-8mu\mo{\mathfrak{f}}\) in the class \(\mathfrak{f}\mathfrak{d}\), and we get
\[G(\mathfrak{l})=\chi(\mathfrak{l}_1)\sum_{\mathfrak{n},\varepsilon_i}\chi(\mathfrak{n})e^{2\pi iS\left(\frac{\mathfrak{n}}{\mathfrak{f}\mathfrak{d}}\mathfrak{l}\mathfrak{l}_1\right)}.\]
But since \(\mathfrak{l}_1\mathfrak{l}\sim 1\Mod{\mathfrak{f}}\), the sum is again quite independent of \(\mathfrak{l}\), and we have
\[\sum_{\mathfrak{n},\varepsilon_i}\chi(\mathfrak{n})e^{2\pi iS\left(\frac{\mathfrak{n}}{\mathfrak{f}\mathfrak{d}}\right)}=\sum_{\nu}\chi(\nu\cdot\mathfrak{f}\mathfrak{d})e^{2\pi iS(\nu)}=C(\chi),\]
where \(\nu\) now runs through an \(R\left(\frac{1}{\mathfrak{f}\mathfrak{d}};\mo{\mathfrak{f}}\right)\). Apart from its dependence on \(\mathfrak{f}\), this number depends only on the character \(\chi\), not on \(\mathfrak{l}\). If by \(\overline{\chi}\) we mean the value reciprocal to \(\chi\), that is, its complex conjugate, then obviously
\[\EqKey{en-eq-97-1}C(\chi)\text{ is complex conjugate to }C(\overline{\chi}). \tag{1}\]

We thus have the theorem:

If \(\mathfrak{l}\) is prime to \(\mathfrak{f}\), then
\[\EqKey{en-eq-99-2}F\left(\frac{\mathfrak{l}}{\mathfrak{a}\mathfrak{d}}\right)=G(\mathfrak{l})=\overline{\chi}(\mathfrak{l})\cdot C(\chi). \tag{2}\]

2) But if \(\mathfrak{l}\) is not prime to \(\mathfrak{f}\), we will make an assumption about the character \(\chi\). In the familiar way, we distinguish between primitive and imprimitive characters \(\mkern-8mu\mo{\mathfrak{f}}\). Namely, if \(\mathfrak{f}_1\) is a proper divisor of \(\mathfrak{f}\) and the character \(\chi(\mathfrak{j})\) has the same value for all ideals (prime to \(\mathfrak{f}\)) that are equivalent \(\mkern-8mu\mo{\mathfrak{f}_1}\), we can treat \(\chi\) as a character \(\mkern-8mu\mo{\mathfrak{f}_1}\). In this case we call \(\chi\) an imprimitive character \(\mkern-8mu\mo{\mathfrak{f}}\).

In the other case, where \(\chi\) is thus not a character modulo any proper \NFolio{HE17c}{306}divisor of \(\mathfrak{f}\), we call \(\chi\) a primitive character \(\mkern-8mu\mo{\mathfrak{f}}\). In making this distinction we always assume \(\mathfrak{f}\) is different from 1. We now show:

\emph{If \(\chi\) is a primitive character \(\mkern-8mu\mo{\mathfrak{f}}\), then \(G(\mathfrak{l})=0\) whenever \(\mathfrak{l}\) is not prime to \(\mathfrak{f}\).} That is, formula \Go{en-eq-99-2}{(2)} still holds when \(\mathfrak{l}\) has a divisor in common with \(\mathfrak{f}\), for in that case \(\overline{\chi}(\mathfrak{l})=0\).

The proof goes as in the rational field. Let \(\mathfrak{f}_1=(\mathfrak{f},\mathfrak{l})\). By hypothesis there is at least one integer \(\varrho\) such that
\[\varrho\equiv\text{ unit }\Mod{\frac{\mathfrak{f}}{\mathfrak{f}_1}},\quad \varrho\not\equiv\text{ unit }\Mod{\mathfrak{f}},\quad \chi(\varrho)\neq 1.\]
Then
\[\begin{aligned} G(\mathfrak{l})&=\sum_{\mu}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)e^{2\pi iS\left(\frac{\mu\lambda}{\omega}\right)}=\sum_{\mu}\chi\left(\frac{\mu\varrho}{\mathfrak{a}\mathfrak{c}}\right)e^{2\pi iS\left(\frac{\mu\varrho\lambda}{\omega}\right)} \\ &=\chi(\varrho)G(\varrho\mathfrak{l}). \end{aligned}\]
On the other hand, \(G(\varrho\mathfrak{l})=G(\mathfrak{l})\), because multiplying \(\varrho\mathfrak{l}\) and \(\mathfrak{l}\) by an ideal prime to \(\mathfrak{f}\) turns them into two numbers that are congruent \(\mkern-8mu\mo{\mathfrak{f}}\). Hence, since \(\chi(\varrho)\neq 1\), we must have \(G(\mathfrak{l})=0\).

\emph{Formula} \Go{en-eq-99-2}{(2)} \emph{thus holds for every primitive character and every integral ideal \(\mathfrak{l}\).}

We could have put things a little more simply here if we could have assumed \(\mathfrak{a}\) to be an integral ideal prime to \(\mathfrak{f}\). But for the applications that follow, where \(\mathfrak{f}\) and \(\mathfrak{d}\) can also have common factors, these assumptions would have been too restrictive.

\Head{\SecKey{3-s3}\HeadMark{3-h106}{§ 3. A Theta Formula}§ 3.\NL A Theta Formula.}
To derive the theta formula on which the continuation of the \(L\)-functions rests, we arrange the conjugate fields \(k^{(1)}\), \(\ldots\) in a definite order. Among the \(n\) conjugates of \(k\) let there be \(r_1\) real and \(2r_2\) imaginary ones; let the real ones be
\[k^{(1)},\quad k^{(2)},\quad \ldots\quad k^{(r_1)}.\]
Next let
\[k^{(r_1+1)},\quad k^{(r_1+2)},\quad \ldots\quad k^{(r_1+r_2)}\]
\NFolio{HE17c}{307}be imaginary, with no two of the conjugate numbers that generate them complex conjugate; instead, we always have
\[k^{(r_1+m)}\text{ is complex conjugate to }k^{(r_1+r_2+m)}\text{ for }m=1,2,\ldots r_2.\]
The given field \(k\) is thus one of the \(k^{(p)}\), and from now on the quantities belonging to it will be written both with and without a superscript. Further, we assign to each field \(k^{(p)}\) a positive real variable \(t_p\), subject to the condition that
\[\EqKey{en-eq-107-3}t_{r_1+m}=t_{r_1+r_2+m}\quad (m=1,2,\ldots r_2), \tag{3}\]
so that complex conjugate fields get the same values for the variables \(t\). Thus there are \(r+1=r_1+r_2\) independent variables among them.

Let \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) be the basis of an ideal \(\mathfrak{a}\) in the field \(k\). From the numbers
\[\mu=m_1\alpha_1+m_2\alpha_2+\ldots m_n\alpha_n\]
of \(\mathfrak{a}\) we form the positive definite quadratic form
\[\sum_{p=1}^{n}|\mu^{(p)}|^{2}t_p\]
in the quantities \(m_1\), \(m_2\), \(\ldots\) \(m_n\). With this quadratic form in the exponent we can form an \(n\)-fold infinite theta series; our aim is to derive a transformation formula that can also be obtained by specializing the general theory of transformations.

For completeness I also set out the proof here. The real function of the real variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\),
\[\EqKey{en-eq-109-4}f(x)=\sum_{\mu\equiv0(\mathfrak{a})}\exp\{-\pi\sum_{p=1}^{n}|\mu^{(p)}+u^{(p)}|^{2}t_p\}, \tag{4}\]
where for short we write
\[\exp x=e^{x}\text{ and }u^{(p)}=\sum_{q=1}^{n}\alpha_q^{(p)}x_q,\]
is obviously periodic together with all its derivatives and can therefore be expanded in a Fourier series
\[f=\sum_{m_1,\ldots m_n}g(m_1,m_2,\ldots m_n)e^{2\pi i\sum\limits_{q=1}^{n}m_qx_q}. \tag{4a}\]
Here \NFolio{HE17c}{308}\[\begin{gathered} g(m_1,\ldots m_n)=g((m))= \\ =\int\limits_{-\infty}^{+\infty}\cdots\int\exp\left\{-\pi\sum_{p=1}^{n}|u^{(p)}|^{2}t_p-2\pi i\sum_{q=1}^{n}m_qx_q\right\}dx_1\ldots dx_n. \end{gathered}\]
Now let \(\sum\limits_{p,q=1}^{n}b_{pq}x_px_q\) be a positive definite quadratic form and \(B\) its matrix. To compute
\[\int\limits_{-\infty}^{+\infty}\cdots\int\exp\left\{-\pi\sum_{p,q}b_{pq}x_px_q-2\pi i\sum_{q}m_qx_q\right\}dx_1\ldots dx_n=J,\]
transform the form into a sum of squares by putting
\[x_q=\sum_{r=1}^{n}l_{qr}y_r\quad q=1,\ldots n.\]
If \(L\) is the matrix of this transformation, then
\[L'BL=1,\]
and, with \(|L|\) denoting the absolute value of the determinant of \(L\), the integrand is
\[\begin{aligned} &|L|\exp\{-\pi\sum_{p}y_p^{2}-2\pi i\sum_{q,r}m_qy_rl_{qr}\}= \\ &|L|\exp\{-\pi\sum_{p}(y_p+i\sum_{q}m_ql_{qp})^{2}-\pi\sum_{p}(\sum_{q}m_ql_{qp})^{2}\}. \end{aligned}\]
This gives
\[\begin{aligned} J&=|L|\exp\{-\pi\sum_{p}(\sum_{q}m_ql_{qp})^{2}\}\int\limits_{-\infty}^{+\infty}\cdots\int\exp\{-\pi\sum_{p}(y_p+i\sum_{q}m_ql_{qp})^{2}\}dy_1\ldots dy_n \\ &=|L|\exp\{-\pi\sum_{p}(\sum_{q}m_ql_{qp})^{2}\}. \end{aligned}\]
Now \(|L|=(\sqrt{|B|})^{-1}\); the quadratic form in the \(m_q\) that occurs here has matrix \(LL'\). From
\[L'BL=1\text{ it follows that }B=L'^{-1}L^{-1},\quad LL'=B^{-1}.\]
The quadratic form in the exponent of \(J\) is thus the inverse form of the original form \(B\).

In the integral \(g((m))\) that we want, the quadratic form is
\[\sum_{p}|u^{(p)}|^{2}t_p=\sum_{p,q,r}x_rx_q\alpha_r^{(p)}\overline{\alpha}_q^{(p)}t_p.\]
\NFolio{HE17c}{309}(The bar denotes the complex conjugate.) Let \(T\) denote the matrix with entries \(t_1\), \(t_2\), \(\ldots\) \(t_n\) on its main diagonal and zeros everywhere else. The coefficient \(b_{rq}\) of our form has the value
\[b_{rq}=\frac{1}{2}(\sum_{p}t_p\alpha_r^{(p)}\overline{\alpha}_q^{(p)}+t_p\overline{\alpha}_r^{(p)}\alpha_q^{(p)})=\sum_{p}t_p\alpha_r^{(p)}\overline{\alpha}_q^{(p)}.\]
Thus, using
\[A=\begin{pmatrix} \alpha_1^{(1)} & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)} & \ldots & \ldots & \ldots \\ \hdotsfor{4} \\ \alpha_1^{(n)} & \ldots & \ldots & \alpha_n^{(n)} \end{pmatrix},\]
we can write the matrix \(B\) as
\[B=A'T\overline{A}=\overline{A}'TA.\]
It follows that
\[B^{-1}=A^{-1}T^{-1}\overline{A'}^{-1}.\]
That is, we get the form \(B^{-1}\) from \(B\) by putting the reciprocals in place of the \(t_p\) and replacing the ideal \(\mathfrak{a}\) by the ideal belonging to the matrix \(A'^{-1}\), which by the theorems cited above is \(\frac{1}{\mathfrak{a}\mathfrak{d}}\).

Finally, \(|B|=dN^{2}(\mathfrak{a})\cdot t_1t_2\ldots t_n\). This gives
\[\EqKey{en-eq-111-5}g((m))=\frac{1}{\sqrt{dN^{2}(\mathfrak{a})t_1\ldots t_n}}\exp\left\{-\pi\sum_{p=1}^{n}\left|\sum_{q=1}^{n}\mathrm{A}_q^{(p)}m_q\right|^{2}\frac{1}{t_p}\right\}, \tag{5}\]
and since \(x_q=\sum\limits_{p=1}^{n}\mathrm{A}_q^{(p)}u^{(p)}\), we have
\[\EqKey{en-eq-111-5a}\sum_{q=1}^{n}m_qx_q=\sum_{p=1}^{n}u^{(p)}\left(\sum_{q=1}^{n}m_q\mathrm{A}_q^{(p)}\right). \tag{5a}\]

We will give the formula that follows from \Go{en-eq-109-4}{(4)}, \Go{en-eq-111-5}{(5)}, and \Go{en-eq-111-5a}{(5a)} straightaway in slightly different notation, returning to the notation of the preceding sections.

Let \(\mathfrak{f}\) be an integral ideal and \(\mathfrak{c}\) a fixed ideal of the class \(\mathfrak{f}^{-1}\), so that
\[\mathfrak{c}\mathfrak{f}=\omega\]
is a number. In the formulas we have just found, we first put
\[\mathfrak{a}\mathfrak{c}\mathfrak{f}\text{ in place of }\mathfrak{a}\]
and then \NFolio{HE17c}{310}\[\frac{t_p}{|\omega^{(p)}|}\frac{1}{\sqrt[n]{dN(\mathfrak{a}^{2}\mathfrak{c})}}\text{ in place of }t_p.\]
Condition \Go{en-eq-107-3}{(3)} still holds. Finally, let
\[\varrho\text{ be a number of }\mathfrak{a}\mathfrak{c}\text{ , }=\mathfrak{r}\mathfrak{a}\mathfrak{c},\]
so that \(\mathfrak{r}\) is an integral ideal, and let
\[u^{(p)}=\varrho^{(p)}.\]
For short we put
\[c=c(\mathfrak{a})=\frac{\pi}{\sqrt[n]{dN(\mathfrak{a}^{2}\mathfrak{c})}}.\]
Then our expression \Go{en-eq-109-4}{(4)} becomes
\[\EqKey{en-eq-113-6}\Theta=\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{c}\mathfrak{f})}\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}+\varrho^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}, \tag{6}\]
and we get the following transformation formula:
\[\EqKey{en-eq-113-7}\Theta=\frac{1}{\sqrt{N(\mathfrak{f})t_1\ldots t_n}}\sum_{\lambda\equiv 0\left(\frac{1}{\mathfrak{a}\mathfrak{d}}\right)}\exp\left\{-c'\sum_{p=1}^{n}\frac{|\lambda^{(p)}|^{2}}{|\omega^{(p)}|}\frac{1}{t_p}+2\pi iS\left(\frac{\lambda\varrho}{\omega}\right)\right\}, \tag{7}\]
with
\[c'=c\left(\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{c}}\right)=\frac{\pi}{\sqrt[n]{dN(\mathfrak{a}^{-2}\mathfrak{d}^{-2}\mathfrak{c}^{-1})}}.\]
The sum in each case is to run over all the numbers of the corresponding ideals, including 0.

If we let \(\varrho\) run through an \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\) in \Go{en-eq-113-7}{(7)}, then \(\mu+\varrho\) obviously runs through all the numbers of the ideal \(\mathfrak{a}\mathfrak{c}\) that, after division by \(\mathfrak{a}\mathfrak{c}\), are prime to \(\mathfrak{f}\).

Now let \(\mathfrak{f}\neq 1\) and let \(\chi\) be a primitive character \(\mkern-8mu\mo{\mathfrak{f}}\). We multiply \Go{en-eq-113-7}{(7)} by \(\chi(\mathfrak{r})=\chi\left(\frac{\varrho}{\mathfrak{a}\mathfrak{c}}\right)\) and sum over a system \(R(\mathfrak{a}\mathfrak{c};\mo{\mathfrak{f}})\) for \(\varrho\). We call this sum
\[\EqKey{en-eq-115-8}\vartheta(t;\chi,\mathfrak{a})=\sum_{\varrho}\chi\left(\frac{\varrho}{\mathfrak{a}\mathfrak{c}}\right)\Theta=\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{c})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}. \tag{8}\]
We do not show in the notation its dependence on \(\mathfrak{c}\) and \(\mathfrak{f}\), which remain fixed in what follows. Here \(c\) is the quantity given above, which depends only on \(\mathfrak{a}\) and is independent of \(t\), \(\chi\). With this notation, \Go{en-eq-113-7}{(7)} gives the fundamental transformation formula: \NFolio{HE17c}{311}\[\vartheta(t;\chi,\mathfrak{a})=\frac{C(\chi)}{\sqrt{N(\mathfrak{f})t_1t_2\ldots t_n}}\vartheta\left(\frac{1}{t};\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right). \tag{9}\]
We have used here the sums studied in the preceding section and formula \Go{en-eq-99-2}{(2)}, which holds for all primitive characters \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\). If we also introduce the quantity independent of \(\mathfrak{a}\),
\[W(\chi)=\frac{C(\chi)}{\sqrt{N(\mathfrak{f})}},\]
then
\[\EqKey{en-eq-115-10}\vartheta(t;\chi,\mathfrak{a})=W(\chi)\frac{1}{\sqrt{t_1\ldots t_n}}\vartheta\left(\frac{1}{t};\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right), \tag{10}\]
and from this, using \Go{en-eq-97-1}{(1)}, it follows further that
\[|W(\chi)|=|W(\overline{\chi})|=1. \tag{11}\]
To say it once more, equation \Go{en-eq-115-10}{(10)} holds for every primitive character \(\mkern-8mu\mo{\mathfrak{f}}\) and every integral or fractional ideal \(\mathfrak{a}\).

If, on the other hand, \(\mathfrak{f}=1\), we define
\[\vartheta(t;\mathfrak{a})=\sum_{\mu\equiv 0(\mathfrak{a})}\exp\left\{-c\sum_{p=1}^{n}|\mu^{(p)}|^{2}t_p\right\}, \tag{8a}\]
and from \Go{en-eq-113-6}{(6)} and \Go{en-eq-113-7}{(7)} with \(\omega=1\), \(\varrho=0\) we get the transformation formula
\[\vartheta(t;\mathfrak{a})=\frac{1}{\sqrt{t_1t_2\ldots t_n}}\vartheta\left(\frac{1}{t};\frac{1}{\mathfrak{a}\mathfrak{d}}\right). \tag{10a}\]

\Head{\SecKey{3-s4}\HeadMark{3-h117}{§ 4. The L-Functions and Their Functional Equation}§ 4.\NL The L-Functions and Their Functional Equation.}
Let \(s\) now be a complex variable with real part \(\sigma>1\). Then for a character \(\mkern-8mu\mo{\mathfrak{f}}\) (primitive or imprimitive),
\[L(s,\chi)=\sum_{\mathfrak{r}}\frac{\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}, \tag{12}\]
summed over all integral ideals \(\mathfrak{r}\) of the field \(k\), is an analytic function of \(s\) and also has the Euler product
\[\EqKey{en-eq-118-13}L(s,\chi)=\prod_{\mathfrak{p}}\frac{1}{1-\chi(\mathfrak{p})N(\mathfrak{p})^{-s}}, \tag{13}\]
where \(\mathfrak{p}\) runs over all prime ideals of the field. If \(\chi\) is not a primitive character \(\mkern-8mu\mo{\mathfrak{f}}\), then it is one \(\mkern-8mu\mo{\mathfrak{f}_1}\), \NFolio{HE17c}{312}where \(\mathfrak{f}_1\) is a divisor of \(\mathfrak{f}\). That is, there is a primitive character \(\chi_1\) \(\mkern-8mu\mo{\mathfrak{f}_1}\) such that for all ideals \(\mathfrak{a}\) prime to \(\mathfrak{f}\) we have
\[\chi_1(\mathfrak{a})=\chi(\mathfrak{a}),\]
and this equation also holds if \(\mathfrak{a}\) is an ideal \(\neq 1\) that is a common divisor of \(\mathfrak{f}\) and \(\mathfrak{f}_1\), since \(\chi_1\) and \(\chi\) are then zero. The Euler products for \(L(s,\chi)\) and \(L(s,\chi_1)\) differ only in the factors coming from the prime ideals \(\mathfrak{q}\) that divide \(\mathfrak{f}\) but not \(\mathfrak{f}_1\). Specifically,
\[L(s,\chi)=\prod_{\mathfrak{q}|\mathfrak{f}}(1-\chi_1(\mathfrak{q})N(\mathfrak{q})^{-s})L(s,\chi_1). \tag{14}\]

The product is taken over the finitely many prime ideals \(\mathfrak{q}\) that divide \(\mathfrak{f}\).

So it is enough to investigate the analytic nature of the functions \(L\) only for primitive characters \(\chi\) with modulus \(\mathfrak{f}\).

From now on in this section, then, let
\[\chi\text{ a primitive character }\mo{\mathfrak{f}},\text{ if }\mathfrak{f}\neq 1.\]
The sum \(L(s,\chi)\) now splits into partial sums over the ideals \(\mathfrak{r}\) in the individual ideal classes. For \(\mathfrak{f}\neq 1\), with \(\mathfrak{c}\mathfrak{f}=\omega\) again, we put
\[\zeta(s;\chi,\mathfrak{a})=\sum_{\mathfrak{r}\mathfrak{a}\mathfrak{c}\sim 1}\frac{\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}=N(\mathfrak{a}\mathfrak{c})^{s}\sum_{\substack{\mu\equiv 0(\mathfrak{a}\mathfrak{c}) \\ (\mu)}}\frac{\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)}{N(\mu)^{s}}. \tag{15}\]
This is the sum corresponding to the ideal class
\[\mathfrak{a}^{-1}\mathfrak{c}^{-1};\]
\(\mathfrak{a}\) is an auxiliary ideal, integral or fractional, and the last sum is taken over the distinct nonassociate numbers of the ideal \(\mathfrak{a}\mathfrak{c}\), excluding 0. The function \(\zeta\) depends not on \(\mathfrak{a}\) itself but only on the class of \(\mathfrak{a}\). Correspondingly, for \(\mathfrak{f}=1\), we have
\[\zeta(s;\mathfrak{a})=\sum_{\mathfrak{r}\mathfrak{a}\sim 1}\frac{1}{N(\mathfrak{r})^{s}}. \tag{15a}\]

Now for real fields \(k^{(p)}\) we put
\[\frac{c^{-\frac{s}{2}}|\omega^{(p)}|^{\frac{s}{2}}}{|\mu^{(p)}|^{s}}=\frac{1}{\Gamma\left(\frac{s}{2}\right)}\int\limits_{0}^{\infty}\exp\left\{-c\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}t_p^{\frac{s}{2}-1}dt_p\quad p=1,2\ldots r_1;\]
for imaginary fields \(k^{(p)}\): \NFolio{HE17c}{313}\[\begin{gathered} \frac{2^{-s}c^{-s}|\omega^{(p)}|^{s}}{(\mu^{(p)}\overline{\mu}^{(p)})^{s}}= \\ =\frac{1}{\Gamma(s)}\int\limits_{0}^{\infty}\exp\left\{-2c\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}t_p^{s-1}dt_p\quad p=r_1+1,\ldots r_1+r_2=r+1 \end{gathered};\]
and on taking the product of these \(r+1\) quantities we get
\[\begin{gathered} \frac{N(\omega)^{\frac{s}{2}}c^{-\frac{ns}{2}}2^{-r_2s}}{|N(\mu)|^{s}}= \\ \frac{1}{\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}}\int\limits_{0}^{\infty}\cdots\int\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}(t_1t_2\ldots t_n)^{\frac{s}{2}}\frac{dt_1dt_2\ldots dt_{r+1}}{t_1t_2\ldots t_{r+1}}. \end{gathered} \tag{16}\]
The quantities \(c\) and \(\omega\) have their earlier meanings, which make the left-hand side equal to
\[\frac{N(\mathfrak{a}\mathfrak{c})^{s}}{N(\mu)^{s}}[d\cdot N(\mathfrak{f})\pi^{-n}2^{-2r_2}]^{\frac{s}{2}}.\]
Thus if we introduce the function
\[\mathrm{Z}(s;\chi,\mathfrak{a})=\zeta(s;\chi,\mathfrak{a})[dN(\mathfrak{f})\pi^{-n}2^{-2r_2}]^{\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2} \tag{17}\]
and, correspondingly for \(\mathfrak{f}=1\),
\[\mathrm{Z}(s,\mathfrak{a})=\zeta(s;\mathfrak{a})[d\pi^{-n}2^{-2r_2}]^{\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}, \tag{17a}\]
we get
\[\EqKey{en-eq-122-18}\begin{gathered} \mathrm{Z}(s;\chi,\mathfrak{a})= \\ \int\limits_{0}^{\infty}\cdots\int\sum_{(\mu)\equiv 0(\mathfrak{a}\mathfrak{c})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\}(t_1\ldots t_n)^{\frac{s}{2}}\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \end{gathered} \tag{18}\]
To pass from here to the theta series \Go{en-eq-115-8}{(8)}, which is summed over \emph{all} the numbers \(\mu\) of the ideal \(\mathfrak{a}\mathfrak{c}\), we introduce a system of fundamental units of the field \(k\), say \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_r\). If
\[\EqKey{en-eq-122-19}\eta=\eta_1^{a_1}\eta_2^{a_2}\ldots\eta_r^{a_r}\quad a_1,a_2,\ldots=0,\pm 1,\pm 2,\ldots \tag{19}\]
is a unit of this group and we make the substitution
\[\EqKey{en-eq-122-20}t_p=|\eta^{(p)}|^{2}t_p'\quad p=1,\ldots n, \tag{20}\]
which leaves the relations \Go{en-eq-107-3}{(3)} satisfied for the \(t'\) as well, the effect is the same as if, under the integral sign, \NFolio{HE17c}{314}we replaced \(\mu\) by its associate \(\eta\mu\). Now the group of linear transformations defined by \Go{en-eq-122-19}{(19)}, \Go{en-eq-122-20}{(20)} is known to have a fundamental domain in the space of the positive variables \(t_1\), \(t_2\), \(\ldots\) \(t_{r+1}\). If we call one particular choice of this domain \(B\), then obviously integrating over \(B\) and summing over the numbers \(\mu\) and the numbers \(\eta\mu\) equivalent to them under the group gives the same result as the integration and summation in \Go{en-eq-122-18}{(18)}. Finally, if we also take into account the \(w\) roots of unity in \(k\), which of course have absolute value 1, as do their conjugates, then \Go{en-eq-115-8}{(8)} gives
\[w\mathrm{Z}(s;\chi,\mathfrak{a})=\int\limits_{(B)}\cdots\int\vartheta(t;\chi,\mathfrak{a})(t_1\ldots t_n)^{\frac{s}{2}}\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \tag{21}\]

We now divide the domain of integration \(B\) into two parts:
\[B_1,\text{ where }t_1t_2\ldots t_n>1\]
and
\[B_2,\text{ where }t_1t_2\ldots t_n<1.\]
In the integral over \(B_2\) we substitute \(\frac{1}{t_p}\) for \(t_p\); with our choice of \(B\), this takes \(B_2\) to \(B_1\), as we will show in a moment, and applying formula \Go{en-eq-115-10}{(10)} finally gives the result:
\[\begin{gathered} w\mathrm{Z}(s;\chi,\mathfrak{a})= \\ =\int\limits_{(B_1)}\cdots\int\left[\vartheta(t;\chi,\mathfrak{a})(t_1\ldots t_n)^{\frac{s}{2}}+W(\chi)\vartheta\left(t;\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)(t_1\ldots t_n)^{\frac{1-s}{2}}\right]\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \end{gathered}\]
We can describe the domain \(B\) very simply by introducing new coordinates: we replace \(t_1\) \(\ldots\) \(t_{r+1}\) by \(u\), \(x_1\), \(x_2\) \(\ldots\) \(x_r\) through the equations
\[t_p=ue^{\sum\limits_{q=1}^{r}x_q\log|\eta_q^{(p)}|^{2}}\quad p=1,2\ldots r+1. \tag{22}\]

The Jacobian determinant is
\[\frac{\partial(t_1,\ldots t_{r+1})}{\partial(u,x_1,\ldots x_r)}=\frac{t_1t_2\ldots t_{r+1}}{u}P,\]
where
\[P=\begin{vmatrix} 1, & \log|\eta_1^{(1)}|, & \log|\eta_2^{(1)}|, & \log|\eta_r^{(1)}| \\ 1, & \log|\eta_1^{(2)}|, & \log|\eta_2^{(2)}|, & \log|\eta_r^{(2)}| \\ \hdotsfor{4} \\ 1 & & & \log|\eta_r^{(r+1)}| \end{vmatrix}.2^{r}=\pm n2^{r_1-1}R\]
\NFolio{HE17c}{315}and \(R\) is the regulator of the field. Further,
\[t_1t_2\ldots t_n=u^{n},\]
and the domains \(B\), \(B_1\), \(B_2\) are characterized by the inequalities
\[\begin{array}{lrll} B: & u>0, & |x_q|<\frac{1}{2} & \\ B_1: & u>1, & |x_q|<\frac{1}{2} & \quad (q=1,2\ldots r) \\ B_2: & 0<u<1, & |x_q|<\frac{1}{2} & \end{array}.\]
In these variables, then, we have
\[\begin{gathered} w\cdot \mathrm{Z}(s;\chi,\mathfrak{a})=2^{r_1-1}nR\times \\ \int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\cdots\int\left[\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}+W(\chi)\vartheta\left(t;\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)u^{\frac{n(1-s)}{2}}\right]\frac{du}{u}dx_1\ldots dx_r. \end{gathered}\tag{23}\]
In the same way, for \(\mathfrak{f}=1\), where we must also take account of the term with exponent zero in the theta series, we get
\[\begin{gathered} w\mathrm{Z}(s;\mathfrak{a})=\frac{2^{r_1}R}{s(s-1)}+2^{r_1-1}nR\times \\ \int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\cdots\int\left[(\vartheta(t;\mathfrak{a})-1)u^{\frac{ns}{2}}+(\vartheta\left(t;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)-1)u^{\frac{n(1-s)}{2}}\right]\frac{du}{u}dx_1\ldots dx_r. \end{gathered} \tag{23a}\]
This, together with \(W(\chi)W(\overline{\chi})=1\), gives:

1) For \(\mathfrak{f}\neq 1\), \(\mathrm{Z}(s;\chi,\mathfrak{a})\) is a transcendental entire function of \(s\).

2) The following functional equation holds:
\[\mathrm{Z}\left(1-s;\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)=W(\overline{\chi})\mathrm{Z}(s;\chi,\mathfrak{a}).\]

1a) \(\mathrm{Z}(s;\mathfrak{a})\) is regular at every finite point except 0 and 1.

2a) The following functional equation holds:
\[\mathrm{Z}\left(1-s;\frac{1}{\mathfrak{a}\mathfrak{d}}\right)=\mathrm{Z}(s;\mathfrak{a}).\]
We recover the functions \(L\) from this by summing over \(\mathfrak{a}\), letting \(\mathfrak{a}\) run through one ideal from each ideal class; \(\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\) then does the same. This gives the following theorems:

I. \emph{For every character \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\) other than the principal character, whether \(\mathfrak{f}=1\) or \(\neq 1\), \(L(s,\chi)\) is a transcendental entire function.}

\NFolio{HE17c}{316}II. \emph{Set \(A\) equal to the number depending only on \(\mathfrak{f}\)}
\[A=[d\cdot N(\mathfrak{f})\pi^{-n}2^{-2r_2}]^{\frac{1}{2}}.\]
\emph{Then for every primitive character \(\mkern-8mu\mo{\mathfrak{f}}(\neq 1)\), and for every character when \(\mathfrak{f}=1\), the following holds: the function}
\[A^{s}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}L(s,\chi)=\xi(s,\chi)\]
\emph{changes only by a factor of absolute value 1 independent of \(s\) when we replace \(s\) by \(1-s\) and \(\chi\) by \(\overline{\chi}\). In particular, for \(\mathfrak{f}=1\) we have}
\[\xi(1-s,\overline{\chi})=\overline{\chi}(\mathfrak{d})\xi(s,\chi).\]

III. \emph{For every character \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\) (\(\neq 1\) or \(=1\)) other than the principal character, \(L(s,\chi)\) has zeros in the half-plane \(\mathfrak{R}(s)<0\) only at the poles of the function \(\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}\). The product \(\xi(s,\chi)\cdot \xi(s,\overline{\chi})\), as a function of \(\left(s-\frac{1}{2}\right)^{2}\), is a transcendental entire function of genus zero, all of whose zeros lie in the strip \(0\leqq\mathfrak{R}(s)\leqq 1\).}

The product of all the \(L\)-functions (cf. the next section) is a Dirichlet series with positive coefficients, so a well-known theorem of Messrs. Hadamard and de la Vallée Poussin implies that no zero of \(L\) lies on the line \(\sigma=1\); by the functional equation, then, every \(L\) corresponding to a primitive character also has no zeros on the imaginary axis.

\Head{\SecKey{3-s5}\HeadMark{3-h133}{§ 5. The Prime Ideals in the Classes mod f}§ 5.\NL The Prime Ideals in the Classes \(\mkern-8mu\mo{\mathfrak{f}}\).}
The preceding theorems on the analytic nature of the functions \(L\) let us show that there are infinitely many prime ideals in every ideal class \(\mkern-8mu\mo{\mathfrak{f}}\), without our needing to know that the corresponding ``class fields'' exist. By now the course of the proof may surely be taken as familiar enough. I give here only the main point of the proof\Fn{This proof follows the one Mr. \Sp{Landau} gave for \(L\)-series in the rational field (Über das Nichtverschwinden einer Dirichletschen Reihe, Sitzungsber. d. königl. Akad. d. Wiss. zu Berlin 1906, p. 319), but so far it has been applied only to the product \(L_0(s)\cdot L(s,\chi)\) for a real character \(\chi\). As is well known, it is easy to show the nonvanishing of the \(L\)-series for complex characters by elementary means.}:

For \(\chi\neq 1\) we have \(L(1,\chi)\neq 0\).

\NFolio{HE17c}{317}For the proof, we put \(L(s,\chi)=L_0(s)\) when \(\chi\) is the principal character (that is, \(\chi=1\)). The function \(L_0(s)\) differs from \(\zeta_k(s)\) only by inessential factors and is regular for all finite \(s\) except for the simple pole at \(s=1\).

Now consider the product taken over all characters \(\chi\neq 1\):
\[\mathrm{Z}(s)=L_0(s)\prod_{\chi}L(s,\chi).\]
Given the meaning of the characters \(\chi\), \Go{en-eq-118-13}{(13)} gives the product the representation
\[\EqKey{en-eq-137-24}\mathrm{Z}(s)=\prod\frac{1}{(1-N(\mathfrak{p})^{-fs})^{e}}\quad (\mathfrak{p},\mathfrak{f})=1, \tag{24}\]
where \(e\), \(f\) are integer exponents depending on \(\mathfrak{p}\) (with \(e\cdot f=h(\mathfrak{f})\)). It follows that
\[\EqKey{en-eq-137-25}\mathrm{Z}(s)=\sum_{n}\frac{c_n}{n^{s}} \tag{25}\]
is, for \(\mathfrak{R}(s)>1\), a Dirichlet series with rational integer coefficients \(c_n\geqq 0\).

Now if \(L(1,\chi)=0\) for some \(\chi\neq 1\), then \(\mathrm{Z}(s)\) would be a transcendental entire function. By Mr. Landau's theorem on Dirichlet series with positive coefficients, the series \Go{en-eq-137-25}{(25)} would then have to converge for all \(s\). Since the \(c_n\) are integers, it could therefore contain only finitely many terms \(\neq 0\). But that is impossible: the product \Go{en-eq-137-24}{(24)} includes all the infinitely many prime ideals \(\mathfrak{p}\) that do not divide \(\mathfrak{f}\). This proves the assertion.

In closing I mention that, of course, the methods of proof above are not confined to the case of ``equivalence in the wider sense.'' Just as for the rational ground field, the corresponding formulas for the narrower notion of equivalence can also be derived for an arbitrary field \(k\). In passing to the theta series, one then need only use the derivatives of the theta functions with respect to their arguments in place of the theta functions themselves. I have not carried out the calculation, however.

\NFolio{HE17c}{318}The asymptotic law of distribution for the number \(\varrho(x)\) of prime ideals in a class \(\mkern-8mu\mo{\mathfrak{f}}\) whose norm is \(\leqq x\) is now given at once by a formula already worked out by Mr. Landau\Fn{\emph{Landau}, Über die Verteilung der Primideale in den Idealklassen eines algebraischen Zahlkörpers. Math. Ann. 63 (1907) p. 197.}:
\[\varrho(x)=\frac{1}{h(\mathfrak{f})}\int\limits_{2}^{x}\frac{du}{\log u}+O(xe^{-\sqrt[a]{\log x}})\]
(\(a\) is a positive constant).

In the place cited this formula is proved on the assumption that for the principal class
\[\sum_{\mathfrak{p}\sim 1(\mathfrak{f})}\frac{1}{N(\mathfrak{p})}\]
diverges. Until now this was known only in individual cases, but by the theorems above it now holds in full generality.

For the sum over the prime ideals \(\mathfrak{p}\) in an arbitrary class \(\mkern-8mu\mo{\mathfrak{f}}\), when \(\mathfrak{R}(s)>1\) we have
\[\sum_{\mathfrak{p}}N(\mathfrak{p})^{-s}=\frac{1}{h(\mathfrak{f})}\log\frac{1}{s-1}+G(s),\]
where
\[G(s)\text{ at }s=1\text{ is regular.}\]

\Right{\Sp{Basel}, January 1917.}
\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. Kronecker’s limit formula (1917)}
\Source{\emph{Verh.\ Naturf.\ Ges.\ Basel} 28 (2) (1917), pp.~363--372}
\PaperTitle{\NFolio{HE17d}{363}On Kronecker's Limit Formula for Real Quadratic Fields and the Class Number of Relatively Abelian Fields.}
\Center{By}
\Center{E. Hecke.}
As is well known, the Dirichlet series
\[\EqKey{en-eq-146-1}f(s)=\sum_{m,n}{}^{'}\varphi(m,n)^{-s}, \tag{1}\]
where \(\varphi(m,n)=am^{2}+bmn+cn^{2}\) is a positive definite quadratic form with integer coefficients, play a large part in the theory of the imaginary number field \(k(\sqrt{b^{2}-4ac})\). In \Go{en-eq-146-1}{(1)} the sum is taken over all integers \(m\), \(n\) except for the system 0, 0, as indicated by the prime on the summation sign. Now these series, considered as functions of \(s\), are known to be single-valued analytic functions with a pole at \(s=1\), so they have an expansion
\[f(s)=\frac{A_{-1}}{s-1}+A_0+A_1(s-1)+\cdots.\]
The coefficient \(A_{-1}\), the residue, was already determined by \Sp{Dirichlet} by his classical method for finding the class number of the number field. One of \Sp{Kronecker}'s finest discoveries was to determine \(A_0\). He managed---even in the general case in which the form \((a,b,c)\) has arbitrary real coefficients with \(b^{2}-4ac<0\)---to give a representation of \(A_0\) in which the logarithm of the modular function \(\eta(\omega)\) occurs as an essential term, the argument \(\omega\) (or \(-\omega\)) being a zero of the function \(\varphi(\omega,1)\). The significance of this result lies first in the fact that here the theory of numbers provides a principle for constructing interesting analytic functions. The whole theory of linear transformations of the \(\eta\)-function can be developed from this so-called Kronecker limit formula. But for integral \(a\), \(b\), \(c\) this formula also contains the core of the relations between elliptic functions and imaginary quadratic number fields. This theory was founded by \Sp{Abel} as the ``theory of complex \NFolio{HE17d}{364}multiplication,'' carried through in full generality chiefly by \Sp{Kronecker} and then by \Sp{Weber}, and recently brought to a first conclusion by Mr. \Sp{Fueter} with his proof of completeness. This theory has had a decidedly formative influence on the more recent theory of numbers, for it holds the germ of the concept of a class field, created by Mr. \Sp{Hilbert}, which governs the modern theory of numbers.

From the standpoint of the general theory of class fields, quite analogous questions can now be asked for an arbitrary ground field in place of the imaginary quadratic field just considered. For the field of rational numbers, which shares with the imaginary quadratic field the property of having only finitely many units, this question leads to the familiar \(L\)-series built up from pieces
\[\sum_{n=1}^{\infty}\frac{1}{(an+b)^{s}}\]
(\(a\), \(b\) integers). \Sp{Kummer}\Fn{Kummer's result came before Kronecker's. The view that all such series belong to certain ``class fields'' grew out of Kronecker's series \((1)\) in particular, which is why I put them first.} determined the constant term corresponding to the earlier \(A_0\) when he found the class number of the field of the \emph{\(a\)th} roots of unity. From purely number-theoretical questions these series lead to the exponential function \(e^{2\pi iz}\), which for \(z=\frac{b}{a}\) gives precisely the number field in question.

It therefore seemed of the utmost importance to solve the corresponding problem for arbitrary number fields; this leads to the study of sums of the following kind:
\[\EqKey{en-eq-148-2}\sum_{(\mu)}N(\mu)^{-s},\tag{2}\]
where \(N(\mu)\) denotes the norm of \(\mu\) (taken in absolute value) and \(\mu\) runs over all integers of an algebraic number field \(k\) divisible by a particular ideal \(\mathfrak{a}\), but with just one representative from each system of associate numbers (numbers differing only by unit factors). So the ideal \((\mu)\) runs through the system of all principal ideals divisible by \(\mathfrak{a}\). In addition, \(\mu\) must in general satisfy certain linear congruence conditions. \Sp{Dedekind} found the residue of this function at \(s=1\) in determining the class number of \(k\). But finding the \NFolio{HE17d}{365}constant term poses difficulties owing to the restriction on the sum that comes from the units, and these difficulties disappear only in the cases mentioned above. Mr. \Sp{Hilbert}, in his Paris lecture on mathematical problems, and \Sp{Dedekind}, in one of his last papers, are among those who have pointed out the importance of this question.

I have now succeeded in solving this problem, that is, in expressing the coefficient \(A_0\) for the sum \Go{en-eq-148-2}{(2)} by analytic functions of several variables that have the character of automorphic functions. The idea that works here is the same simple one that recently let me prove that all \(\zeta_k(s)\) and related functions can be continued.\Fn{Ueber die Zetafunktion beliebiger algebraischer Zahlkörper. Nachr. d. Kgl. Ges. d. Wissensch. zu Göttingen (math.-physikal. Klasse) 1917. (Session of 23. XII. 16).}

\emph{For the real quadratic field in particular, the surprising result is that once again only the logarithm of the \(\eta\)-function occurs, though this time under the integral sign: the formula for the real quadratic field turns out to follow directly from Kronecker's formula for definite forms} (see equation \Go{en-eq-157-5}{(5)}). In the first section I will develop this connection; in the second I uncover the connection between the sums \Go{en-eq-148-2}{(2)} and certain zeta functions studied in particular by Mr. \Sp{Epstein}, from which the general limit formula follows at once. Finally, in the last section I discuss how to determine the class number of relatively Abelian number fields, which these formulas also make possible.

Throughout I will confine myself to the simplest cases; I intend to treat these questions in more detail in several directions elsewhere.

\Head{\SecKey{4-s1}\HeadMark{4-h152}{§ 1. Real Quadratic Fields}§ 1.\NL Real Quadratic Fields.}
Let an ideal \(\mathfrak{a}\) be given in the real quadratic number field \(k\), and let \(\alpha_1\), \(\alpha_2\) be a basis of \(\mathfrak{a}\). We also denote by \(\varepsilon\) the positive fundamental unit of \(k\) that is greater than 1. Finally, we put
\[\mu=m_1\alpha_1+m_2\alpha_2\]
and now have to examine the sum
\[f(s)=\sum_{(\mu)}|\mu\mu'|^{-s}.\tag{3}\]
\NFolio{HE17d}{366}Here \(\mu\) runs over all numbers (\(\neq 0\)) of the ideal \(\mathfrak{a}\), but only one from each system of associate numbers \(\pm\varepsilon^{n}\mu\). Here and from now on, a prime on a number from \(k\) denotes its conjugate. The series is known to converge when \(s>1\).

I now put
\[\begin{gathered}\Gamma\left(\frac{s}{2}\right)|\mu|^{-s}=\int\limits_{0}^{\infty}e^{-\mu^{2}t}t^{\frac{s}{2}-1}dt \\ \Gamma\left(\frac{s}{2}\right)|\mu'|^{-s}=\int\limits_{0}^{\infty}e^{-\mu'^{2}t'}t'^{\frac{s}{2}-1}dt'\end{gathered}\]
and introduce new variables \(u\), \(v\) in the double integral
\[\Gamma\left(\frac{s}{2}\right)^{2}|\mu\mu'|^{-s}=\int\limits_{0}\int\limits^{\infty}e^{-(\mu^{2}t+\mu'^{2}t')}(tt')^{\frac{s}{2}-1}dt\,dt'\]
by the equations
\[t=ue^{v},\quad t'=ue^{-v},\]
which gives
\[\Gamma\left(\frac{s}{2}\right)^{2}|\mu\mu'|^{-s}=2\int\limits_{v=-\infty}^{+\infty}\int\limits_{u=0}^{\infty}e^{-u(\mu^{2}e^{v}+\mu'^{2}e^{-v})}u^{s-1}du\,dv.\]
For the integral with respect to \(u\) we introduce the \(\Gamma\)-function again and so get
\[\Gamma\left(\frac{s}{2}\right)^{2}|\mu\mu'|^{-s}=2\Gamma(s)\int\limits_{v=-\infty}^{+\infty}\frac{dv}{(\mu^{2}e^{v}+\mu'^{2}e^{-v})^{s}}.\]
Instead of integrating over all \(v\), we reduce the interval, as I did in the note cited, to the segment from \(-\log\varepsilon\) to \(+\log\varepsilon\), taking in exchange a sum over all associates of \(\mu\). This finally gives the following representation of our function \(f(s)\):
\[\frac{\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma(s)}f(s)=\int\limits_{-\log\varepsilon}^{+\log\varepsilon}\left\{\sum'_{m_1,m_2}(\mu^{2}e^{v}+\mu'^{2}e^{-v})^{-s}\right\}dv.\]
Here the sum is now taken over all integers \(m_1\), \(m_2\) except for 0,0. Each summand now obviously contains a \emph{positive definite quadratic form} in the summation variables.

\NFolio{HE17d}{367}This integrand is an analytic function of \(s\) with a simple pole at \(s=1\) and is otherwise regular at all finite points. Kronecker's limit formula\Fn{Cf., for example, H. Weber, Ellipt. Funkt. u. algebr. Zahlen. 2nd ed. (1908) p. 531.} gives the following expansion in powers of \(s-1\):
\[\sum'_{m_1,m_2}(Am_1^{2}+2Bm_1m_2+Cm_2^{2})^{-s}=\frac{A_{-1}}{s-1}+A_0+A_1(s-1)+\cdots,\]
with the values
\[\begin{gathered}A_{-1}=\frac{\pi}{\sqrt{m}} \\ A_0=-\frac{2\pi\Gamma'(1)}{\sqrt{m}}-\frac{2\pi}{\sqrt{m}}\log\frac{2\eta(\omega)\eta(-\overline{\omega})\sqrt{m}}{\sqrt{A}}\end{gathered}.\]
Here we have used the abbreviations
\[\begin{gathered}m=AC-B^{2},\quad \sqrt{m}>0 \\ \omega=\frac{B+i\sqrt{m}}{A},\quad -\overline{\omega}=\frac{-B+i\sqrt{m}}{A},\quad Am_1^{2}+2Bm_1m_2+Cm_2^{2}= \\ A(m_1+\omega m_2)(m_1+\overline{\omega}m_2).\end{gathered}\]
The real value of the logarithm is to be taken. The symbol \(\eta(\omega)\) denotes the ``discriminant'':
\[\eta(\omega)=e^{\frac{\pi i\omega}{12}}\prod_{n=1}^{\infty}(1-e^{2\pi in\omega}).\]

In our case the quadratic form is
\[\mu^{2}e^{v}+\mu'^{2}e^{-v}=(\mu e^{\frac{v}{2}}+i\mu'e^{-\frac{v}{2}})(\mu e^{\frac{v}{2}}-i\mu'e^{-\frac{v}{2}}).\]

If we take \(\alpha_1\), \(\alpha_2\) so that the determinant satisfies
\[\Delta=\alpha_1\alpha_2'-\alpha_2\alpha_1'>0,\]
then
\[\begin{gathered}\omega=\frac{\alpha_2e^{\frac{v}{2}}+i\alpha_2'e^{\frac{-v}{2}}}{\alpha_1e^{\frac{v}{2}}+i\alpha_1'e^{\frac{-v}{2}}}=\frac{\alpha_2e^{v}+i\alpha_2'}{\alpha_1e^{v}+i\alpha_1'} \\ -\overline{\omega}=\frac{-\alpha_2e^{v}+i\alpha_2'}{\alpha_1e^{v}-i\alpha_1'} \\ A=\alpha_1^{2}e^{v}+\alpha_1'^{2}e^{-v} \\ m=-A^{2}(\omega-\overline{\omega})^{2}=4(\alpha_1\alpha_2'-\alpha_2\alpha_1')^{2}=(2\Delta)^{2}\end{gathered}.\tag{4}\]
Thus, by integrating with respect to \(v\), we finally find the following for the expansion of our function \(\frac{\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma(s)}f(s)\) about the point \(s=1\): \NFolio{HE17d}{368}The residue has the value
\[\int\limits_{-\log\varepsilon}^{+\log\varepsilon}\frac{\pi}{2\Delta}dv=\frac{\pi}{(\alpha_1\alpha_2'-\alpha_2\alpha_1')}\log\varepsilon.\]
The constant term has the value
\[\EqKey{en-eq-157-5}\frac{-2\pi(\Gamma'(1)+\log 4)}{(\alpha_1\alpha_2'-\alpha_2\alpha_1')}\log\varepsilon-\frac{\pi}{(\alpha_1\alpha_2'-\alpha_2\alpha_1')}\int\limits_{-\log\varepsilon}^{+\log\varepsilon}\log\frac{\Delta\eta(\omega)\eta(-\overline{\omega})}{\sqrt{\alpha_1^{2}e^{v}+\alpha_1'^{2}e^{-v}}}dv.\tag{5}\]
This integral is a function of \(\alpha_1\), \(\alpha_2\) alone, and the way it arose shows that it does not change when we subject \(\alpha_1\), \(\alpha_2\) to an integral linear transformation with determinant \(+1\); it is an ``\emph{arithmetical invariant}'' in Poincaré's sense. The invariance can also be derived directly from the properties of the \(\eta\)-function.

If, for example, we introduce \(\omega\) in place of \(v\) as the variable in the integral, the path of integration in the plane of the complex variable \(\omega\) is an arc of the semicircle joining the two points \(\frac{\alpha_2}{\alpha_1}\) and \(\frac{\alpha_2'}{\alpha_1'}\) of the real axis. The endpoints of this arc are equivalent under a transformation of the modular group that has the two real points as fixed points. This brings us into H. J. S. \Sp{Smith}'s circle of ideas about the connection between modular functions and indefinite quadratic forms. So far little work has been done on this theory;\Fn{Cf. in particular the discussion in \emph{Klein-Fricke,} Ellipt. Modulfunktionen, vol. II. p. 165 ff., on Smith's curve.} its appearance in our problem suggests that it has much greater importance for the study of real quadratic fields than has been noticed up to now.

\Head{\SecKey{4-s2}\HeadMark{4-h159}{§ 2. General Number Fields}§ 2.\NL General Number Fields.}
Suppose that in place of the real quadratic number field we start with an arbitrary number field \(k=k^{(1)}\) of degree \(n\), whose conjugates \(k^{(1)}\), \(k^{(2)}\), \(\cdots\) \(k^{(r_1)}\) are real (\(r_1\geqq 0\)), while the remaining ones \(k^{(r_1+1)}\), \(\cdots\) \(k^{(n)}\) are imaginary (there are \(2r_2\geqq 0\) of them). Then we can solve the corresponding problem, that of finding \(A_0\), by the method I used in the place cited above in studying the functions \(\zeta_k(s)\). \NFolio{HE17d}{369}We get there faster, however, if, as in the previous section, we reduce the Dirichlet series in question to a class of functions already studied by several authors, in particular Mr. Epstein\Fn{\emph{P. Epstein,} Zur Theorie allgemeiner Zetafunktionen. Math. Ann. 56. (1903). p. 615 ff. (For what follows, especially p. 644).}, who called them ``general zeta functions.''

Let \(\alpha_1\), \(\alpha_2\), \(\cdots\) \(\alpha_n\) be a system of basis elements of an ideal \(\mathfrak{a}\) in the field \(k=k^{(1)}\), and \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\) \(\varepsilon_r\) (\(r=r_1+r_2-1\)) a system of fundamental units; finally, by
\[\mu=m_1\alpha_1+m_2\alpha_2+\cdots+m_n\alpha_n\]
we mean a number from \(\mathfrak{a}\) (\(\neq 0\)). Let the conjugate fields be numbered so that for an imaginary field \(k^{(p)}\) (\(p\leqq r_1+r_2\)), \(k^{(p+r_2)}\) always denotes the complex conjugate field. If \(p\) is the index of a real field, we put
\[\Gamma\left(\frac{s}{2}\right)|\mu^{(p)}|^{-s}=\int\limits_{0}^{\infty}e^{-\mu^{(p)2}t_p}t_p^{\frac{s}{2}-1}dt_p;\]
if instead \(p\) is the index of an imaginary field (\(p\leqq r_1+r_2\)),
\[2^{-s}\Gamma(s)|\mu^{(p)}\mu^{(p+r_2)}|^{-s}=2^{-s}\Gamma(s)|\mu^{(p)}|^{-2s}=\int\limits_{0}^{\infty}e^{-2|\mu^{(p)}|^{2}t_p}t_p^{s-1}dt_p.\]
For the product of all \(\mu^{(p)}\) we then find an (\(r+1\))-fold integral:
\[\begin{gathered}2^{-r_2s}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}|N(\mu)|^{-s}=\int\limits_{0}\cdots\int\limits^{\infty}e^{-\sum\limits_{p=1}^{n}|\mu^{(p)}|^{2}t_p}(t_1\cdots t_{r_1}t_{r_1+1}\cdots t_n)^{\frac{s}{2}} \\ \frac{dt_1\cdots dt_{r+1}}{t_1\cdot t_2\cdots t_{r+1}}\end{gathered}.\]
Here the convention is that for \(r_1+1\leqq p\leqq r_2+r_1\) we always set
\[t_p=t_{p+r_2},\]
so that complex conjugate fields are assigned the same \(t_p\). In place of the \(t\) we introduce the variables \(u\), \(x_1\), \(\cdots\) \(x_r\) by the equations
\[t_p=ue^{\sum\limits_{i=1}^{r}x_i\log|\varepsilon_i^{(p)}|^{2}}\quad p=1,2,\cdots r+1.\]
The Jacobian determinant of the \(t\) with respect to the new variables is \NFolio{HE17d}{370}\[\frac{t_1\cdot t_2\cdots t_{r+1}}{u}\Delta,\]
where
\[\Delta=\begin{vmatrix}1 & \log|\varepsilon_1^{(1)}|^{2} & \cdots & \log|\varepsilon_r^{(1)}|^{2} \\ \hdotsfor{4} \\ 1 & \log|\varepsilon_1^{(r+1)}|^{2} & \cdots & \log|\varepsilon_r^{(r+1)}|^{2}\end{vmatrix}=\pm 2^{r_1-1}nR\]
(\(R\) is the regulator of the field). Finally, we also use the abbreviation
\[\EqKey{en-eq-161-6}\tau_p=\frac{t_p}{u}=e^{\sum\limits_{i=1}^{r}x_i\log|\varepsilon_i^{(p)}|^{2}}\quad p=1,\cdots n,\tag{6}\]
so that the \(\tau\) are positive real quantities with the property
\[\EqKey{en-eq-161-7}\begin{gathered}\tau_p=\tau_{p+r_2}\quad r_1+1\leqq p\leqq r_2+r_1 \\ \tau_1\cdot\tau_2\ldots\cdot\tau_n=1\end{gathered}.\tag{7}\]
This gives us
\[\begin{gathered}2^{-r_2s}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}|N(\mu)|^{-s}=\int\limits_{x_i=-\infty}\cdots\int\limits^{+\infty}\quad\int\limits_{u=0}^{\infty}2^{r_1-1}nR \\ \cdot u^{\frac{ns}{2}-1}e^{-u\sum\limits_{p=1}^{n}|\mu^{(p)}|^{2}\tau_p}dx_1\cdots dx_r\,du\end{gathered}.\]
Increasing the \(x_i\) by integers means multiplying the \(\tau_p\) by \(|\eta^{(p)}|^{2}\), where \(\eta^{(p)}\) is a unit in \(k^{(p)}\). In this way we can split the integration over all \(x\) into integration over the cube \(|x_i|\leqq\frac{1}{2}\) and summation of the integrand over the associates of \(\mu\), once we also take into account the roots of unity in \(k\), whose number we denote by \(w\). Finally, if we replace the integral over \(u\) by the \(\Gamma\)-function, summing over the distinct principal ideals \((\mu)\) divisible by \(\mathfrak{a}\) gives the following formula. If we put
\[\EqKey{en-eq-161-8}w\frac{2^{-r_2s}\Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{r_2}}{2^{r_1-1}nR\Gamma\left(\frac{ns}{2}\right)}\cdot\sum_{(\mu)}|N(\mu)|^{-s}=F(s),\tag{8}\]
then, using the abbreviations \Go{en-eq-161-6}{(6)}, \Go{en-eq-161-7}{(7)}, we have
\[F(s)=\int\limits_{-\frac{1}{2}}\cdots\int\limits^{+\frac{1}{2}}\left\{\sum'_{\mu}(|\mu^{(1)}|^{2}\tau_1+|\mu^{(2)}|^{2}\tau_2+\cdots+|\mu^{(n)}|^{2}\tau_n)^{-\frac{ns}{2}}\right\}dx_1\cdots dx_r.\tag{9}\]
The sum is taken over all integers \(m_1\), \(\cdots\) \(m_n\) in
\[\mu=m_1\alpha_1+\cdots+m_n\alpha_n\]
\NFolio{HE17d}{371}except for \(m_1=\cdots m_n=0\). The summand now contains a definite quadratic form in the summation variables. The series converges when \(s>1\) \emph{and is nothing other than one of the functions Mr. Epstein calls a ``general zeta function of order \(n\).''} This formula gives the name zeta function an unexpected justification from the theory of algebraic number fields.

In the place cited, Mr. Epstein used the theory of theta functions to investigate the behavior of a zeta function at its pole \(s=1\). For the constant term of the expansion in powers of \(s-1\) he finds an expression that, apart from inessential constants, consists of two parts: first, the value at \(s=1\) of a zeta function of order (\(n-1\)), obtained by taking only the terms with \(m_1=0\) in the sum, and second, the logarithm of an (\(n-1\))-fold infinite product, which can be described as the exact generalization of the \(\eta\)-function of the theory of elliptic functions.

On the same principles, when \(\mu\) must also satisfy linear congruences, the sum \Go{en-eq-161-8}{(8)} can be reduced to Epstein's zeta functions, and the same formula gives the coefficients of its expansion at \(s=1\).\Fn{Cf. my paper submitted in February 1917 to the Göttingen Society of Sciences: Ueber die L-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper.} I plan to give a fuller account of this theory elsewhere, in which I will also calculate the coefficients in question directly, without introducing theta functions.

\Head{\SecKey{4-s3}\HeadMark{4-h164}{§ 3. The Class Number of Relatively Abelian Number Fields}§ 3.\NL The Class Number of Relatively Abelian Number Fields.}
The formulas developed above let us express the class number of relatively Abelian number fields in a form similar to the one Kummer gave for cyclotomic fields. As soon as we know how the prime ideals of a ground field \(k\) decompose in an extension field \(K\), we can express the zeta function of \(K\) in terms of the one for \(k\) and similar series of type \Go{en-eq-148-2}{(2)}, whose value at \(s=1\) is what matters for the class number problem. In this way the quotient of the class number of \(K\) by that of \(k\) can be expressed in terms of the quantities denoted generally by \(A_0\) above.

After cyclotomic fields, the simplest case is when \(k\) is an imaginary quadratic field and \(K\) is a relatively Abelian \NFolio{HE17d}{372}field of the kind given by complex multiplication of elliptic functions. The decomposition laws in \(K\), which are known in their essentials, then lead straight to Kronecker's limit formula when we determine the class number. As Mr. Fueter\Fn{Die verallgemeinerte Kroneckersche Grenzformel und ihre Anwendung auf die Berechnung der Klassenzahl. Rendiconti del Circ. Mat. di Palermo 1910 I. I have shown that the factor \(F\), which was unknown at the time, has the value 1.} showed, that formula gives an expression for the class number of \(K\) that, besides a quantity unknown at the time, contains the logarithms of the \(\eta\)-function just as Kummer's formula contains the logarithms of the cyclotomic units.

Now let us take for \(k\) an arbitrary ground field that also contains the \(l\)th root of unity (\(l\) an odd prime). Let \(K\) be the relative field generated by the \(l\)th root of a number in \(k\), \(\sqrt[l]{\omega}\). If \(\omega\) is then a primary number in \(k\), or, what is the same thing, if the relative discriminant of \(K\) \emph{over} \(k\) is prime to the degree \(l\), then the Hilbert--Furtwängler law of reciprocity gives the following theorem on the decomposition of prime ideals of \(k\) in the extension field \(K\): All prime ideals that belong to the same class \(\mkern-8mu\mo{\omega}\) decompose in the same way in \(K\). It follows that we can express the function \(\zeta_K(s)\) in terms of \(\zeta_k(s)\) and the functions usually denoted by \(L(s,\chi)\), where \(\chi\) is a character \(\mkern-8mu\mo{\omega}\). The quotient of the class numbers of \(K\) and \(k\) is then determined by the values of \(L(s,\chi)\) at \(s=1\), and on the principles given above these can be expressed, as equation \Go{en-eq-157-5}{(5)} shows, in terms of the logarithms of certain transcendental functions.

Something similar holds if \(k\) does not contain the \(l\)th root of unity, when \(K\) is a relatively cyclic field of relative degree \(l\) whose relative discriminant is prime to \(l\). This proviso is necessary because at present the law of reciprocity for numbers that are not primary is still unknown.

If, for example, we take \(k\) to be the absolute domain of rationality and \(K\) to be a solvable field, that is, one that can be expressed by radicals, we get the following general theorem:

\emph{The class number of every solvable field whose discriminant and degree are prime to one another can be expressed by integrals of logarithms of certain transcendental functions, in the same way that Kummer expressed the class number of cyclotomic fields by the logarithms of cyclotomic units.}

\Center{Manuscript received March 15, 1917.}
\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. A new kind of zeta function I (1918)}
\Source{\emph{Math.\ Z.} 1 (1918), pp.~357--376}
\PaperTitle{\NFolio{HE18}{357}A New Kind of Zeta Function and Its Relations to the Distribution of the Prime Numbers.}
\Center{(First Communication.)}
\Center{By}
\Center{E. Hecke in Basel.}
Several very different questions in the theory of functions and the theory of numbers have led me to see that the zeta and \(L\)-functions introduced so far are not yet enough to tackle the theory in its full extent. What we need, rather, is an extension in a new direction, one that does justice to the presence of units in algebraic fields. I will explain the basic idea using the real quadratic field.

Let \(h\) be the class number and \(\varepsilon\) the fundamental unit. We then assign to each ideal \(\mathfrak{a}\) a quantity \(\lambda(\mathfrak{a})\) by the equation
\[\lambda(\mathfrak{a})=\exp\left\{\frac{\pi i}{\log|\varepsilon|}\log\left|\frac{\alpha}{\alpha'}\right|\right\},\quad (\exp x=e^{x}),\]
in which the number \(\alpha\) (\(\alpha'\) is its conjugate) is determined by
\[\alpha=\mathfrak{a}^{h}.\]
Clearly \(\lambda(\mathfrak{a})\) does not depend on which of the associate numbers we choose for \(\alpha\). The absolute value of \(\lambda\) is 1, and we have
\[\lambda(\mathfrak{a}\mathfrak{b})=\lambda(\mathfrak{a})\cdot\lambda(\mathfrak{b}).\]
Thus the series
\[f(s)=\sum_{\mathfrak{r}}\frac{\lambda(\mathfrak{r})}{N(\mathfrak{r})^{s}},\]
with \(\mathfrak{r}\) running through all ideals of the field, converges for \(\mathfrak{R}(s)>1\), and here we also have the product decomposition
\[f(s)=\prod_{\mathfrak{p}}\left(1-\frac{\lambda(\mathfrak{p})}{N(\mathfrak{p})^{s}}\right)^{-1}\]
\NFolio{HE18}{358}(taken over the prime ideals \(\mathfrak{p}\)). It follows that \(f(s)\) is connected with the distribution of prime ideals. This construction can be generalized in a natural way by replacing \(\lambda\) by a power of \(\lambda\) with a rational integer exponent, or even a fractional one. All these infinitely many different functions can be treated by my method already familiar from the zeta function. In particular, it turns out that all \(f(s)\) are transcendental entire functions that satisfy a functional equation of the familiar type and do not vanish at the point \(s=1\) (or anywhere on the line \(\mathfrak{R}(s)=1\)). The latter gives an existence theorem, for example, to the effect that an indefinite quadratic form still represents infinitely many primes when we restrict the integer variables \(x\), \(y\) in the \(x\)-\(y\) plane to an arbitrary \emph{angular region} formed by two rays issuing from the origin.

We arrive at the above definition of \(\lambda(\mathfrak{a})\) quite naturally if we set ourselves the task of finding a function \(\lambda(x)\) of the positive argument \(x\) such that
\[\begin{gathered}\lambda(\varepsilon x)=\lambda(x), \\ \lambda(x\cdot y)=\lambda(x)\cdot\lambda(y).\end{gathered}\]

In \Go{en-5-s1}{§ 1} of this paper I give the definition, for an arbitrary field, of the \(\lambda\), which I call characters with respect to the units. In \Go{en-5-s2}{§ 2} I introduce the new zeta functions and, anticipating the fact that they are regular throughout the plane, prove their nonvanishing on the line \(\mathfrak{R}(s)=1\); then in \Go{en-5-s3}{§ 3} I prove the existence of prime ideals whose characters fall in an arbitrarily prescribed region. Here, where we have \emph{infinitely many} functions with characters, \Sp{Dirichlet}'s method can be applied only after a modification. In \Go{en-5-s4}{§ 4}, which is purely formal and contains no new idea, I finally reduce these zeta functions to theta functions, from which it follows that they are transcendental entire functions. I close in \Go{en-5-s5}{§ 5} by treating some modifications using the example of the real quadratic field, where I also discuss the connection between this theory and the theorem mentioned above about primes in indefinite quadratic forms. In a second communication I intend to extend the definition of the \(\lambda\) so that the conjugate quantities enter not only through their absolute value.

\NFolio{HE18}{359}\Head{\SecKey{5-s1}\HeadMark{5-h179}{§ 1. Characters of an Ideal with Respect to the Units}§ 1.\NL Characters of an Ideal with Respect to the Units.}
Let \(k\) be an algebraic number field of degree \(n\); among its conjugates, take
\[\begin{aligned}&k^{(1)},k^{(2)},\ldots k^{(r_1)}\quad\text{real,} \\ &k^{(r_1+1)},\ldots k^{(r_1+r_2)}\quad\text{imaginary}\end{aligned},\]
with \(k^{(r_1+p)}\) complex conjugate to \(k^{(r_1+r_2+p)}\) for \(p=1,\penalty300 2,\penalty300 \ldots,\penalty300 r_2\).

I use the same notation as in my note on the \(L\)-functions (Göttinger Nachrichten 1917, p. 299--318).

If \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_r\) are a system of fundamental units, then the matrix with \((r+1)^{2}\) entries
\[\begin{pmatrix}1 & \log|\varepsilon_1^{(1)}| & \ldots & \log|\varepsilon_r^{(1)}| \\ 1 & \log|\varepsilon_1^{(2)}| & \ldots & \log|\varepsilon_r^{(2)}| \\ \hdotsfor{4} \\ 1 & \log|\varepsilon_1^{(r+1)}| & \ldots & \log|\varepsilon_r^{(r+1)}|\end{pmatrix}\]
has a nonzero determinant; let its inverse matrix be
\[\begin{pmatrix}\frac{1}{n}e_1 & \frac{1}{n}e_2 & \ldots & \frac{1}{n}e_{r+1} \\ e_1^{(1)} & e_2^{(1)} & \ldots & e_{r+1}^{(1)} \\ \hdotsfor{4} \\ e_1^{(r)} & e_2^{(r)} & \ldots & e_{r+1}^{(r)}\end{pmatrix}.\]
We then have the equations
\[\EqKey{en-eq-182-1}\frac{e_q}{n}+\sum_{k=1}^{r}e_q^{(k)}\log|\varepsilon_k^{(p)}|=\delta_{pq},\quad (p,q=1,2,\ldots,r+1),\tag{1}\]
\[\EqKey{en-eq-182-2}\left\{\begin{aligned}&\frac{1}{n}\sum_{q=1}^{r+1}e_q=1,\quad \sum_{q=1}^{r+1}e_q^{(p)}=0, \\ &\sum_{q=1}^{r+1}e_q\log|\varepsilon_p^{(q)}|=0,\quad (p=1,2,\ldots,r)\end{aligned}\right.,\tag{2}\]
\[\EqKey{en-eq-182-3}\sum_{p=1}^{r+1}e_p^{(q)}\log|\varepsilon_k^{(p)}|=\delta_{kq}.\quad (k,q=1,2,\ldots,r).\tag{3}\]

Here \(\delta_{pq}=1\) if \(p=q\), and is zero otherwise.

Here and later, log denotes the real value of the logarithm.

\NFolio{HE18}{360}From \Go{en-eq-182-2}{(2)} we also read off the values of \(e_q\):
\[\begin{aligned}&e_q=1\quad\text{for}\quad q=1,2,\ldots,r_1, \\ &e_q=2\quad\text{for}\quad q\geqq r_1+1.\end{aligned}\]
Now to every nonzero number \(\mu\) of the field \(k\) we assign, in the following way, a number of absolute value 1, which we denote by \(\lambda(\mu)\):

Let \(m_1\), \(m_2\), \(\ldots\) \(m_r\) be arbitrary rational integers, and put
\[\EqKey{en-eq-186-4}\lambda(\mu)=\exp\left\{2\pi i\sum_{q=1}^{r}m_q\sum_{p=1}^{r+1}e_p^{(q)}\log|\mu^{(p)}|\right\}.\tag{4}\]
For each fixed system \(m\) this defines a number-theoretical function \(\lambda(\mu)\), which we will call a \emph{character of the number \(\mu\) with respect to the units} and which has the following properties:

1) For an arbitrary unit \(\eta\) of the field, \Go{en-eq-182-3}{(3)} gives
\[\lambda(\eta\mu)=\lambda(\mu).\]

Thus \(\lambda(\mu)\) is assigned to the \emph{ideal} \((\mu)\).

2) \(|\lambda(\mu)|=1\),

3) \(\lambda(\alpha\cdot\beta)=\lambda(\alpha)\cdot\lambda(\beta)\) for arbitrary nonzero numbers \(\alpha\), \(\beta\) of the field.

4) If \(\lambda(\mu)\) is 1 for all integers of the field, hence for all numbers of the field, then necessarily \(m_1=m_2=\ldots m_r=0\). For if we replace \(\mu^{(p)}\) by \(1+t\mu^{(p)}\) and let \(t\) tend to zero through rational values, it follows that \(\sum\limits_{q=1}^{r}m_qe_p^{(q)}=0\) for \(p=1,\ldots r+1\), and from this that \(m_1=\ldots=m_r=0\).

To define the function \(\lambda\) also for ideals that are not principal, we proceed as follows. We think of the system of ideal classes of the field \(k\) (taken in the usual wider sense) as given by a basis whose elements have prime power order. From each basis class we then choose an ideal once and for all, \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\ldots\); finally let \(c_1\), \(c_2\), \(\ldots\) be their orders, so that
\[\varrho_i=\mathfrak{r}_i^{c_i}\quad (i=1,2,\ldots)\]
are numbers of the field, which we use to define the positive numbers \(\tau_i^{(p)}\) by
\[\tau_i^{(p)}=\left|\sqrt[c_i]{\varrho_i^{(p)}}\right|.\quad (p=1,2,\ldots n;\ i=1,2,\ldots).\]

These \(\tau\) of course no longer belong to the field. If \(\mathfrak{a}\) is an arbitrary ideal, there are rational integer exponents \(a_i\) (uniquely determined \(\mkern-8mu\mo{c_i}\)) such that \NFolio{HE18}{361}\[\mathfrak{a}\mathfrak{r}_1^{a_1}\mathfrak{r}_2^{a_2}\ldots=\alpha\]
is a number of the field. We then put
\[\lambda(\mathfrak{a})=\exp\left\{2\pi i\sum_{q=1}^{r}m_q\sum_{p=1}^{r+1}e_p^{(q)}\log\left|\frac{\alpha^{(p)}}{\tau_1^{(p)a_1}\tau_2^{(p)a_2}\ldots}\right|\right\}.\tag{5}\]
Once the \(\tau\) and \(m\) have been fixed, this number depends only on the ideal \(\mathfrak{a}\). We can see this because the expression does not change if we replace \(\alpha\) by an associate number, nor does it change if we choose the integers \(a_i\) differently in any way, that is, change them \(\mkern-8mu\mo{c_i}\). In this paper we take the \(\tau\) to be fixed in any way that meets the conditions, but leave the numbers \(m\) arbitrary.

We may call the function on ideals \(\lambda(\mathfrak{a})\) a \emph{character of \(\mathfrak{a}\) with respect to the units}. Again we have:
\[\begin{aligned}&|\lambda(\mathfrak{a})|=1, \\ &\lambda(\mathfrak{a}\cdot\mathfrak{b})=\lambda(\mathfrak{a})\cdot\lambda(\mathfrak{b})\quad\text{for any two ideals }\mathfrak{a},\mathfrak{b}\text{ of the field.}\end{aligned}.\]
Clearly every character can be built from \emph{\(r\) basic characters}
\[\lambda_q(\mathfrak{a})=\exp\left\{2\pi i\sum_{p=1}^{r+1}e_p^{(q)}\log\left|\frac{\alpha^{(p)}}{\tau_1^{(p)a_1}\tau_2^{(p)a_2}\ldots}\right|\right\}\quad (q=1,\ldots,r),\]
which arise when we take one of the numbers \(m=1\) and the others equal to zero; specifically,
\[\EqKey{en-eq-194-6}\lambda(\mathfrak{a})=\lambda_1^{m_1}(\mathfrak{a})\lambda_2^{m_2}(\mathfrak{a})\ldots\lambda_r^{m_r}(\mathfrak{a}).\tag{6}\]

Naturally, each system of fundamental units of the field has a particular kind of basic character corresponding to it.

The values of the \(r\) characters \(\lambda_q(\mathfrak{a})\) together with the number \(N(\mathfrak{a})\) uniquely determine the ideal \(\mathfrak{a}\), since the following theorem obviously holds:

\emph{If two ideals have the same basic characters and the same norm, they are identical.}

For two principal ideals the theorem can be read off directly from formula \Go{en-eq-182-1}{(1)} and equation \Go{en-eq-186-4}{(4)}, and from this it follows for any two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) on considering the powers \(\mathfrak{a}^{h}\), \(\mathfrak{b}^{h}\) (\(h\) the class number).

Without the norm, however, the characters alone do not determine the ideal completely. For there are numbers \(\mu\) for which all \(\lambda(\mu)=1\), namely all \(\mu\) for which the powers \((\mu^{k})\) include rational ideals.

\NFolio{HE18}{362}\Head{\SecKey{5-s2}\HeadMark{5-h200}{§ 2. Zeta Functions with Characters}§ 2.\NL Zeta Functions with Characters.}
Using a character \(\lambda(\mathfrak{a})\) with respect to the units, form the analytic function of the complex variable \(s\) represented for \(\mathfrak{R}(s)>1\) by
\[\zeta(s;\lambda)=\sum_{\mathfrak{r}}\frac{\lambda(\mathfrak{r})}{N(\mathfrak{r})^{s}}\]
(summed over all integral ideals \(\mathfrak{r}\) of the field). Correspondingly, if \(\mathfrak{f}\) is an arbitrary integral ideal and \(\chi(\mathfrak{a})\) a character \(\mkern-8mu\mo{\mathfrak{f}}\), we define
\[L(s;\lambda,\chi)=\sum_{\mathfrak{r}}\frac{\lambda(\mathfrak{r})\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}.\]
By the multiplication rule for \(\lambda\) and \(\chi\), both functions also have an \emph{Euler product} for \(\mathfrak{R}(s)>1\):
\[\EqKey{en-eq-201-7}\left\{\begin{aligned}\zeta(s;\lambda)&=\prod_{\mathfrak{p}}[1-\lambda(\mathfrak{p})N(\mathfrak{p})^{-s}]^{-1}, \\ L(s;\lambda,\chi)&=\prod_{\mathfrak{p}}[1-\lambda(\mathfrak{p})\chi(\mathfrak{p})N(\mathfrak{p})^{-s}]^{-1}\end{aligned}\right.,\tag{7}\]
and are therefore connected with the distribution of prime ideals (\(\mathfrak{p}\) runs through all prime ideals in the product).

If \(\lambda\) is identically 1, we are dealing with the ordinary \(\zeta\)- and \(L\)-functions. Otherwise, for every field with infinitely many units, we have thus defined an infinite series of new functions of importance for studying the more hidden properties of the field. I will apply to these functions my methods familiar from the \(\zeta\)- and \(L\)-functions; the calculation goes through as it did for those functions, with no essential modification. It is in the next-to-last section of this paper.

As one would expect, for the application to the distribution of prime ideals it is the behavior of the functions at the point \(s=1\) that matters, and beyond that their behavior on the vertical line through 1. In this section, anticipating the fact that for \(\lambda\not\equiv 1\) the functions are regular everywhere on the line \(\mathfrak{R}(s)=1\), I will prove the following theorem about this:

\emph{For \(\lambda\not\equiv 1\), the functions \(\zeta(s;\lambda)\) and \(L(s;\lambda,\chi)\) are nonzero everywhere on the line \(\mathfrak{R}(s)=1\).}

First, to bring out the idea as clearly as possible, we deal with the point \(s=1\) on its own, using a \NFolio{HE18}{363}method like the one Mr. \Sp{de la Vallée Poussin} devised to prove that the \Sp{Riemann} zeta function does not vanish on the line \(\mathfrak{R}(s)=1\), together with already known theorems about the ordinary \(\zeta\)- and \(L\)-functions.

Let \(s=1+\varepsilon\), \(\varepsilon>0\). Then
\[\log|\zeta(1+\varepsilon;\lambda)|=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{\mathfrak{p}}\frac{\mathfrak{R}(\lambda(\mathfrak{p})^{m})}{N(\mathfrak{p})^{(1+\varepsilon)m}}.\]
Now since \(\lambda\) has absolute value 1, by the cosine inequality
\[\EqKey{en-eq-206-8}\left\{\begin{aligned}&3+4\cos\varphi+\cos 2\varphi=2(1+\cos\varphi)^{2}\geqq 0, \\ &3+4\mathfrak{R}(\lambda)+\mathfrak{R}(\lambda^{2})\geqq 0,\end{aligned}\right.\tag{8}\]
we have
\[\begin{gathered}3\log|\zeta(1+\varepsilon)|+4\log|\zeta(1+\varepsilon;\lambda)|+\log|\zeta(1+\varepsilon;\lambda^{2})|\geqq 0, \\ |\zeta(1+\varepsilon)|^{3}\cdot|\zeta(1+\varepsilon;\lambda)|^{4}\cdot|\zeta(1+\varepsilon;\lambda^{2})|\geqq 1,\end{gathered}\]
or
\[\EqKey{en-eq-206-9}|\varepsilon\zeta(1+\varepsilon)|^{3}\cdot\left|\frac{\zeta(1+\varepsilon;\lambda)}{\varepsilon}\right|^{4}\varepsilon\cdot|\zeta(1+\varepsilon;\lambda^{2})|\geqq 1.\tag{9}\]
If \(\zeta(1;\lambda)=0\), with \(\lambda\) not identically 1, then, since \(\zeta(s;\lambda)\) is regular, the limit
\[\lim_{\varepsilon=0}\frac{\zeta(1+\varepsilon;\lambda)}{\varepsilon}=\zeta'(1;\lambda)\]
would be finite, while \(\lim\limits_{\varepsilon=0}\varepsilon\zeta(1+\varepsilon)\) is a finite nonzero number, since the \(\zeta\)-function has a simple pole at 1. So if we let \(\varepsilon\) tend to zero in \Go{en-eq-206-9}{(9)}, the left-hand side would have to tend to zero, since the last factor is regular as well, in contradiction to the inequality.

Thus
\[\zeta(1;\lambda)\neq 0.\]
The corresponding fact for \(L(1;\lambda,\chi)\) is proved in much the same way, relying on the theorem I proved earlier that \(L(1,\chi)\neq 0\).

Indeed, if we form
\[\EqKey{en-eq-208-10}F(s;\lambda)=\prod_{\chi}L(s;\lambda,\chi),\tag{10}\]
with the product taken over all characters \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\), we have, as is well known,
\[F(s;\lambda)=\prod_{\mathfrak{p}}[1-\lambda^{f}(\mathfrak{p})N(\mathfrak{p})^{-fs}]^{-e},\quad (\mathfrak{p},\mathfrak{f})=1,\]
\NFolio{HE18}{364}where \(e\), \(f\) are rational integers depending on \(\mathfrak{p}\), whose product is equal to the number \(h(\mathfrak{f})\) of classes \(\mkern-8mu\mo{\mathfrak{f}}\).

Now if \(\lambda\) is identically 1, then, as already mentioned, \(F(s;1)\) has a simple pole at \(s=1\). If \(\lambda\) is not identically 1, all the factors in \Go{en-eq-208-10}{(10)}, and thus \(F(s;\lambda)\) as well, are regular at \(s=1\).

Given these two facts, the inequality
\[|F(1+\varepsilon;1)|^{3}\cdot|F(1+\varepsilon;\lambda)|^{4}\cdot|F(1+\varepsilon;\lambda^{2})|\geqq 1,\]
which is proved as above, obviously gives the same conclusion: for \(\lambda\not\equiv 1\),
\[F(1;\lambda)\neq 0.\]
The same idea also proves that these functions do not vanish anywhere on the line \(\sigma=1\). Indeed, the product representation and inequality \Go{en-eq-206-8}{(8)} clearly give, for arbitrary real \(t\) and again for \(\varepsilon>0\), the inequalities
\[\begin{gathered}|\zeta(1+\varepsilon)|^{3}\cdot|\zeta(1+\varepsilon+ti;\lambda)|^{4}\cdot|\zeta(1+\varepsilon+2ti;\lambda^{2})|\geqq 1, \\ |F(1+\varepsilon;1)|^{3}\cdot|F(1+\varepsilon+ti;\lambda)|^{4}\cdot|F(1+\varepsilon+2ti;\lambda^{2})|\geqq 1,\end{gathered}\]
and since the second and third factors are regular at \(\varepsilon=0\), the second factor cannot vanish.

\Head{\SecKey{5-s3}\HeadMark{5-h211}{§ 3. The Distribution of Characters for Prime Ideals}§ 3.\NL The Distribution of Characters for Prime Ideals.}
We will now show how the nonvanishing of our \(\zeta\)- and \(L\)-functions again leads to a theorem on the existence of infinitely many prime ideals with certain properties.

The values of the \(r\) basic characters
\[\lambda_1(\mathfrak{a}),\lambda_2(\mathfrak{a}),\ldots\lambda_r(\mathfrak{a})\]
are complex numbers of absolute value 1. Of course, for an arbitrary system of complex numbers \(\varkappa_1\), \(\ldots\), \(\varkappa_r\) of absolute value 1 there need not be an ideal \(\mathfrak{a}\) whose characters \(\lambda_1\), \(\ldots\), \(\lambda_r\) have these values. But there are ideals \(\mathfrak{a}\) whose characters agree with \(\varkappa_1\), \(\ldots\), \(\varkappa_r\) to arbitrary accuracy; in fact, for \(\mathfrak{a}\) we can even choose prime ideals in an arbitrarily prescribed class \(\mkern-8mu\mo{\mathfrak{f}}\). This is the theorem we have in view, which we may state more precisely as follows:

I. \emph{If \(\varkappa_1\), \(\ldots\), \(\varkappa_r\) are arbitrary numbers of absolute value \(1\) and \(\delta\) is an arbitrary positive quantity, then in every ideal class \(\mkern-8mu\mo{\mathfrak{f}}\) there are infinitely many prime ideals \(\mathfrak{p}\) of degree 1 for which the \(r\) inequalities}
\[|\lambda_q(\mathfrak{p})-\varkappa_q|<\delta\quad (q=1,2,\ldots,r)\]
\emph{hold.}

\NFolio{HE18}{365}Since
\[\lambda_q(\mathfrak{a})=\exp\left\{2\pi i\sum_{p=1}^{r+1}e_p^{(q)}\log\left|\frac{\alpha^{(p)}}{\tau_1^{(p)a_1}\tau_2^{(p)a_2}}\ldots\right|\right\},\]
we can also state our theorem this way:

II. \emph{If \(\mathfrak{a}\) is a fixed ideal prime to \(\mathfrak{f}\) and we let \(\mathfrak{p}\) run through all prime ideals for which}
\[\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}},\text{ \emph{so} }\mathfrak{a}\mathfrak{p}=\alpha\text{ \emph{is a number,}}\]
\emph{then the points with coordinates}
\[\EqKey{en-eq-216-11}c_q(\mathfrak{p}\mathfrak{a})=\sum_{p=1}^{r+1}e_p^{(q)}\log|\alpha^{(p)}|\quad (q=1,\ldots,r)\tag{11}\]
\emph{are everywhere dense \(\mkern-8mu\mo{1}\) in \(r\)-dimensional space.}

Reducing \(c_q(\mathfrak{p}\mathfrak{a})\) \(\mkern-8mu\mo{1}\) obviously means passing from \(\alpha\) to a suitable associate number. If we add to \Go{en-eq-216-11}{(11)} the equation
\[\frac{1}{n}\sum_{p=1}^{r+1}e_p\log|\alpha^{(p)}|=\log\sqrt[n]{|N(\alpha)|}\]
and solve the resulting system of equations for \(\log|\alpha^{(p)}|\), we get
\[\log\left|\frac{\alpha^{(p)}}{\sqrt[n]{N(\alpha)}}\right|=\sum_{q=1}^{r}c_q(\mathfrak{a}\mathfrak{p})\log|\varepsilon_q^{(p)}|\quad (p=1,\ldots,r+1).\]
So if we let \(\alpha=\mathfrak{a}\mathfrak{p}\) run through all the numbers (including the associates), with \(\mathfrak{p}\) a prime ideal satisfying \(\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}}\), then the \(r\) numbers
\[x_1=\left|\frac{\alpha^{(1)}}{\sqrt[n]{N(\alpha)}}\right|,\ldots,x_r=\left|\frac{\alpha^{(r)}}{\sqrt[n]{N(\alpha)}}\right|\]
are everywhere dense in the region of positive \(x\).

Finally, one can also put it this way: If \(a_p\), \(b_p\) (\(p=1,\ldots,r\)) are \(r\) pairs of positive numbers and \(a_p<b_p\), then for each \(\mathfrak{a}\) (prime to \(\mathfrak{f}\)) there are infinitely many prime ideals \(\mathfrak{p}\) such that
\[\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}},\quad \mathfrak{a}\mathfrak{p}=\alpha\]
and
\[a_p<\left|\frac{\alpha^{(p)}}{\sqrt[n]{N(\alpha)}}\right|<b_p\quad (p=1,\ldots,r).\]

I will now prove the theorem in formulation II.

Let \(\mathfrak{a}\), then, be an arbitrary ideal prime to \(\mathfrak{f}\) and \(\lambda\) a character with respect to the units that is not identically 1. We first see that the function \NFolio{HE18}{366}\[P(s;\lambda,\mathfrak{a})=\sum_{\substack{\mathfrak{p} \\ \mathfrak{a}\mathfrak{p}\sim 1(\mathfrak{f})}}\frac{\lambda(\mathfrak{p}\mathfrak{a})}{N(\mathfrak{p})^{s}}\]
is regular at the point \(s=1\) (and even on the vertical line \(\mathfrak{R}(s)=1\)).

Indeed, by \Go{en-eq-201-7}{(7)},
\[\log L(s;\lambda,\chi)=\sum_{\mathfrak{p}}\frac{\lambda(\mathfrak{p})\chi(\mathfrak{p})}{N(\mathfrak{p})^{s}}+g(s),\]
where \(g(s)\) is regular for \(\mathfrak{R}(s)>\frac{1}{2}\). From the familiar property of group characters \(\mkern-8mu\mo{\mathfrak{f}}\) given by
\[\sum_{\chi}\chi(\mathfrak{m})=\left\{\begin{aligned}&0,&&\text{if }\mathfrak{m}\not\sim 1\Mod{\mathfrak{f}}, \\ &h(\mathfrak{f}),&&\text{if }\mathfrak{m}\sim 1\Mod{\mathfrak{f}}\end{aligned}\right.,\]
it follows, on summing over all \(h(\mathfrak{f})\) characters \(\chi\) \(\mkern-8mu\mo{\mathfrak{f}}\), that
\[\lambda(\mathfrak{a})\sum_{\chi}\chi(\mathfrak{a})\log L(s;\lambda,\chi)=h(\mathfrak{f})\sum_{\substack{\mathfrak{p} \\ \mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}}}}\frac{\lambda(\mathfrak{p}\mathfrak{a})}{N(\mathfrak{p})^{s}}+g_1(s),\]
where the sum on the right is taken over the prime ideals \(\mathfrak{p}\) with \(\mathfrak{a}\mathfrak{p}\sim 1\Mod{\mathfrak{f}}\), and \(g_1(s)\) is again regular for \(\mathfrak{R}(s)>\frac{1}{2}\). Now by the previous section the \(L(s;\lambda,\chi)\) are regular and nonzero on the line \(\mathfrak{R}(s)=1\) whenever \(\lambda\not\equiv 1\), so our assertion about \(P(s;\lambda,\mathfrak{a})\) follows.

By contrast, \(P(s;1,\mathfrak{a})\) goes to infinity like \(-\frac{1}{h(\mathfrak{f})}\log(s-1)\) as \(s\) approaches the point 1.

To show now that in the unit cube
\[\EqKey{en-eq-223-12}0\leqq x_q\leqq 1\quad (q=1,\ldots,r)\tag{12}\]
the points
\[c_q(\alpha)=\sum_{p=1}^{r+1}e_p^{(q)}\log|\alpha^{(p)}|\quad (q=1,\ldots,r)\]
for \(\alpha=\mathfrak{a}\mathfrak{p}\), taken \(\mkern-8mu\mo{1}\), are everywhere dense, we construct a \emph{finite} \Sp{Fourier} series in \(x_1\), \(\ldots\), \(x_r\),
\[\varphi(x_1,\ldots,x_r)=a_0+\sum_{m_1,\ldots,m_r}a(m_1,\ldots,m_r)e^{2\pi i(m_1x_1+\ldots+m_rx_r)},\]
that is to have the following properties:

1. Let \(J\) be an arbitrary domain in the interior of the cube \Go{en-eq-223-12}{(12)}, say a small cube itself, and let \(A\) be the part of the cube \Go{en-eq-223-12}{(12)} outside \(J\). Then \(\varphi\) is to be real throughout and satisfy
\[\EqKey{en-eq-224-13}\varphi(x_1,\ldots,x_r)<0\quad\text{in }A.\tag{13}\]

\NFolio{HE18}{367}2. The constant term of \(\varphi\) is to satisfy
\[a_0>0.\]
We can easily get such a series by breaking off at a suitable point the \Sp{Fourier} expansion of a function that is negative in \(A\) but is to take large positive values in \(J\).

We further denote by \(\varphi(\mathfrak{p})\) the value of the series \(\varphi\) at the point \(c_q(\mathfrak{a}\mathfrak{p})\), and by \(\mathfrak{p}_J\) and \(\mathfrak{p}_A\) the prime ideals whose numbers \(c_q(\mathfrak{a}\mathfrak{p})\) lie \(\mkern-8mu\mo{1}\) in \(J\) and \(A\), respectively. Then the following identity obviously holds (for \(\mathfrak{R}(s)>1\)):
\[\EqKey{en-eq-226-14}a_0P(s;1,\mathfrak{a})+\sum_{m_1,\ldots,m_r}a(m_1,\ldots,m_r)P(s;\lambda_1^{m_1}\lambda_2^{m_2}\ldots\lambda_r^{m_r},\mathfrak{a})=\sum_{\mathfrak{a}\mathfrak{p}\sim 1(\mathfrak{f})}\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})^{s}}.\tag{14}\]
On the left is a finite sum, which, since \(a_0>0\), grows to positive infinity as we let \(s\) decrease to 1 through real values. The right-hand side, on the other hand, is, by \Go{en-eq-224-13}{(13)},
\[\sum\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})^{s}}=\sum\frac{\varphi(\mathfrak{p}_J)}{N(\mathfrak{p}_J)^{s}}+\sum\frac{\varphi(\mathfrak{p}_A)}{N(\mathfrak{p}_A)^{s}}<\sum\frac{\varphi(\mathfrak{p}_J)}{N(\mathfrak{p}_J)^{s}}.\]
So
\[\sum_{\mathfrak{p}_J}\frac{\varphi(\mathfrak{p}_J)}{N(\mathfrak{p}_J)^{s}}\]
grows beyond all bounds as \(s\) approaches 1. The series must therefore contain infinitely many terms, and in particular
\[\sum_{\mathfrak{p}_J}\frac{1}{N(\mathfrak{p}_J)}\]
must also diverge.

To prove the two natural conjectures
\[\begin{gathered}\sum\frac{1}{N(\mathfrak{p}_J)^{s}}=\frac{V_J}{h(\mathfrak{f})}\log\frac{1}{s-1}+g(s), \\ \pi_J(x)\text{ is asymptotically equal to }\frac{V_J}{h(\mathfrak{f})}\frac{x}{\log x},\end{gathered}\]
where \(V_J\) denotes the volume of \(J\), \(g(s)\) a function that stays finite at \(s=1\), and \(\pi_J(x)\) the number of prime ideals \(\mathfrak{p}_J\) whose norm is \(\leqq x\), the tools used in the problems on the distribution of prime ideals treated so far do not suffice by themselves. For to prove these assertions we would have to take, in place of \(\varphi\), the \emph{infinite} \Sp{Fourier} series that is 0 in \(A\) and 1 in \(J\). On the left of identity \Go{en-eq-226-14}{(14)} we would then have a series whose analytic character would still have to be established by a separate investigation.

\NFolio{HE18}{368}\Head{\SecKey{5-s4}\HeadMark{5-h228}{§ 4. The Analytic Behavior of the Zeta Functions with Characters and Their Functional Equation}§ 4.\NL The Analytic Behavior of the Zeta Functions with Characters and Their Functional Equation.}
It remains to show that the zeta functions introduced above are transcendental entire functions and satisfy a functional equation. This will now be done by exactly the method I used for \Sp{Dedekind}'s zeta function.

I use the same notation as in my earlier paper, except that I now denote the fundamental units by \(\varepsilon\) instead of \(\eta\). Let \(\mu\) be a number of the field and \(\lambda(\mu)\) a character with respect to the units (assumed not to be identically 1). Using the quantities \(e_p\) from \Go{en-5-s1}{§ 1} (\(e_p=1\) if \(k^{(p)}\) is real, otherwise \(=2\)), we first put an individual term of the zeta series in the form
\[\frac{\lambda(\mu)}{|N(\mu)|^{s}}=\prod_{p=1}^{r+1}|\mu^{(p)}|^{-se_p+2\pi i\sum\limits_{q=1}^{r}m_qe_p^{(q)}};\]
then, with the help of a positive \(c\) to be defined later, we introduce the \(\Gamma\) integral for each factor of the product: for real fields \(k^{(p)}\),
\[\begin{gathered}|c^{\frac{1}{2}}\mu^{(p)}|^{-se_p+2\pi i\sum\limits_{q=1}^{r}m_qe_p^{(q)}}\Gamma\left(\frac{se_p}{2}-\pi i\sum_{q=1}^{r}m_qe_p^{(q)}\right) \\ =\int\limits_{0}^{\infty}e^{-c|\mu^{(p)}|^{2}t_p}t_p^{\frac{se_p}{2}-\pi i\sum\limits_{q=1}^{r}m_qe_p^{(q)}}\frac{dt_p}{t_p},\end{gathered}\]
and for imaginary fields the corresponding expression, but with \(2c\) instead of \(c\). In the product over the indices \(p\) the following quantities then appear:
\[\Gamma(s;\lambda)=\prod_{p=1}^{r+1}\Gamma\left(\frac{se_p}{2}-\pi i\sum_{q=1}^{r}m_qe_p^{(q)}\right),\tag{15}\]
\[\gamma(\lambda)=\exp\left\{\pi i\log 2\sum_{p=r_1+1}^{r+1}\sum_{q=1}^{r}m_qe_p^{(q)}\right\}.\]
The latter quantity comes from the factor 2 for imaginary \(k^{(p)}\), is independent of \(s\), \(\mu\), and has absolute value 1. When \(r_2=0\), we are of course to put \(\gamma=1\).

Now let \(\mathfrak{f}\) be an arbitrary integral ideal \(\neq 1\) of the field, \(\chi(\mathfrak{r})\) a \emph{primitive} character \(\mkern-8mu\mo{\mathfrak{f}}\), and \(\mathfrak{c}\) a fixed auxiliary ideal such that
\[\mathfrak{c}\mathfrak{f}=\omega\]
\NFolio{HE18}{369}is a number. Then for every ideal \(\mathfrak{a}\) we define the theta function
\[\EqKey{en-eq-231-16}\vartheta(t;\chi,\mathfrak{a})=\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{c})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{c}}\right)\exp\left\{-c\sum_{p=1}^{n}\frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\right\},\tag{16}\]
where
\[c=c(\mathfrak{a})=\frac{\pi}{\sqrt[n]{dN(\mathfrak{a}^{2}\mathfrak{c})}}\]
and the sum is taken over all numbers \(\mu\) of the ideal \(\mathfrak{a}\mathfrak{c}\). For \(\mathfrak{f}=1\) the definition \Go{en-eq-231-16}{(16)} is to be replaced by the following:
\[\vartheta(t;\chi,\mathfrak{a})=\chi\left(\frac{1}{\mathfrak{a}}\right)\sum_{\mu\equiv 0(\mathfrak{a})}\exp\left\{-c\sum_{p=1}^{n}|\mu^{(p)}|^{2}t_p\right\}\quad (\mathfrak{c}=1,\omega=1).\]
Here the sum contains the term with exponent 0; in my earlier notation, for \(\mathfrak{f}=1\) we have
\[\vartheta(t;\chi,\mathfrak{a})=\chi\left(\frac{1}{\mathfrak{a}}\right)\vartheta(t;\mathfrak{a}).\]
In \emph{every} case the transformation formula proved there holds:
\[\EqKey{en-eq-231-17}\vartheta(t;\chi,\mathfrak{a})=\frac{W(\chi)}{\sqrt{t_1\ldots t_n}}\vartheta\left(\frac{1}{t};\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right),\tag{17}\]
with
\[W(\chi)W(\overline{\chi})=1.\]
In particular,
\[W(\chi)=\chi(\mathfrak{d})\quad\text{for}\quad\mathfrak{f}=1.\]

With the connection to the formulas of my earlier paper now established, I take \(\mathfrak{c}=\mathfrak{f}^{-1}\), hence \(\omega=1\), a simplification I overlooked at the time.

We now consider the partial sum
\[\zeta(s;\lambda,\chi,\mathfrak{a})=\sum_{\mathfrak{r}\mathfrak{a}\mathfrak{f}^{-1}\sim 1}\frac{\lambda(\mathfrak{r})\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}},\]
to be taken over all ideals \(\mathfrak{r}\) (\(\neq 0\)) of the class \(\mathfrak{a}^{-1}\mathfrak{f}\), and by the old route we get
\[\begin{gathered}\gamma(\lambda)\lambda\left(\frac{\mathfrak{a}}{\mathfrak{f}}\right)A^{s}\Gamma(s;\lambda)\zeta(s;\lambda,\chi,\mathfrak{a})= \\ =\frac{2^{r_1-1}nR}{w}\int\limits_{u=0}^{\infty}\int\limits_{-\frac{1}{2}}\ldots\int\limits^{+\frac{1}{2}}\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}\exp\left\{2\pi i\sum_{q=1}^{r}m_qx_q\right\}dx_1\ldots dx_r\frac{du}{u}.\end{gathered}\tag{18}\]
Here the new variables \(u\), \(x_1\), \(\ldots\), \(x_r\) are related to the old ones \(t_1\), \(\ldots\), \(t_{r+1}\) by
\[\EqKey{en-eq-233-19}t_p=u\exp\left\{-2\sum_{q=1}^{r}x_q\log|\varepsilon_q^{(p)}|\right\}\quad (p=1,\ldots,r+1),\tag{19}\]
\NFolio{HE18}{370}and \(A\) is the positive number
\[A=(dN(\mathfrak{f})\pi^{-n}2^{-2r_2})^{\frac{1}{2}}.\]
Since not all the \(m\) are zero, integration over \(x_1\), \(\ldots\), \(x_r\) removes the term with exponent zero from the theta series, if there is such a term.

We split the integral over \(u\) into the two integrals over \(u\) from 0 to 1 and from 1 to \(\infty\), introduce \(\frac{1}{u}\) as the new variable in the first, apply transformation formula \Go{en-eq-231-17}{(17)}, and finally use the fact that the domain of integration for the \(x\) is symmetric about the origin. This gives
\[\EqKey{en-eq-234-20}\left\{\begin{aligned}&\gamma(\lambda)A^{s}\Gamma(s;\lambda)\zeta(s;\lambda,\chi,\mathfrak{a})=\xi(s;\lambda,\chi,\mathfrak{a}), \\ &\lambda(\mathfrak{a}\mathfrak{f}^{-1})\xi(s;\lambda,\chi,\mathfrak{a})=g(s;\lambda,\chi,\mathfrak{a})+W(\chi)g\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right),\end{aligned}\right.\tag{20}\]
where we have put
\[g(s;\lambda,\chi,\mathfrak{a})=\frac{2^{r_1-1}nR}{w}\int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\ldots\int\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}\exp\left\{2\pi i\sum_{q=1}^{r}m_qx_q\right\}dx_1\ldots dx_r\frac{du}{u}.\]
It follows that
\[\overline{\lambda}\left(\frac{1}{\mathfrak{a}\mathfrak{d}}\right)\xi\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)=g\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)+W(\overline{\chi})g(s;\lambda,\chi,\mathfrak{a}),\]
that is,

\emph{\(\xi(s;\lambda,\chi,\mathfrak{a})\) is a transcendental entire function of \(s\) if \(\lambda\) is not identically \(1\), and satisfies the functional equation}
\[\xi\left(1-s;\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)=W(\overline{\chi})\overline{\lambda}(\mathfrak{f}\mathfrak{d})\xi(s;\lambda,\chi,\mathfrak{a}).\]

By its definition, \(\xi\) depends not on \(\mathfrak{a}\) itself but only on the ideal class \(\mathfrak{a}\). Summing over all the ideal classes therefore gives:

\emph{The function}
\[\EqKey{en-eq-237-21}\xi(s;\lambda,\chi)=\gamma(\lambda)A^{s}\Gamma(s;\lambda)L(s;\lambda,\chi)\tag{21}\]
\emph{is a transcendental entire function of \(s\) and satisfies the functional equation}
\[\xi(1-s;\overline{\lambda},\overline{\chi})=W(\overline{\chi})\overline{\lambda}(\mathfrak{f}\mathfrak{d})\xi(s;\lambda,\chi).\]

The only assumptions here are that \(\lambda\) is not identically 1 and that \(\chi\) is a primitive character \(\mkern-8mu\mo{\mathfrak{f}}\) whenever \(\mathfrak{f}\neq 1\).

The ``trivial'' zeros of \(L(s;\lambda,\chi)\), corresponding to the poles of \(\Gamma(s;\lambda)\), lie on (\(r+1\)) lines parallel to the real axis \NFolio{HE18}{371}of the \(s\)-plane. It would be interesting to find out whether these (\(r+1\)) lines must all be distinct, as they are, for example, in the quadratic field.

The \emph{significance of these functions}, apart from their applications to the theory of the distribution of prime ideals, lies first in the \emph{theory of functions}. For with \(\mathfrak{f}\) fixed, it is only the totality of the \(L(s;\lambda,\chi)\) for all characters that constitutes an \emph{equivalent of the theta series} to which they are linked by \Go{en-eq-234-20}{(20)}. Clearly the \(\xi(s;\lambda,\chi,\mathfrak{a})\) are nothing other than the \emph{\Sp{Fourier} coefficients} of
\[\EqKey{en-eq-240-22}G(s;x_1,\ldots,x_r)=\int\limits_{0}^{\infty}\vartheta(t;\chi,\mathfrak{a})u^{\frac{ns}{2}}\frac{du}{u},\tag{22}\]
viewed as a function of \(x_1\), \(\ldots\), \(x_r\). (Under the integral sign the \(t\) are to be replaced by the \(u\), \(x\) according to \Go{en-eq-233-19}{(19)}.) Incidentally, as one sees by integrating the theta series term by term, \(G\) is a special case of the ``zeta functions of order \(n\)'' already known from the investigations of Messrs. \Sp{Lerch}, \Sp{Epstein}, and others. From \Go{en-eq-240-22}{(22)}, however, \Sp{Fourier}'s integral theorem also gives the inversion
\[\vartheta(t;\chi,\mathfrak{a})=\frac{n}{4\pi i}\int\limits_{a-i\infty}^{a+i\infty}G(s;x_1,\ldots,x_r)u^{-\frac{ns}{2}}ds,\]
an argument whose development in the domain of analytic functions we owe to the fine investigations of Mr. \Sp{Mellin}\Fn{Abriß einer einheitlichen Theorie der Gamma- und hypergeometrischen Funktionen, Math. Ann. 68 (1910), p. 305--337.}. If we substitute for \(G\) here its \Sp{Fourier} expansion with coefficients \(\xi(s;\lambda,\chi,\mathfrak{a})\), we get a representation of the function \(\vartheta\) of (\(r+1\)) variables by the totality of the \(\xi\). From these it then follows that the functional equation of the \(\xi\) in turn implies the transformation formula for the theta function---as is well known to be the case for the \Sp{Riemann} zeta function.

A similar use of the functions \(\xi\) has now led me to construct, for each algebraic number field, a class of analytic functions of \(n\) (or fewer) variables belonging to that field. They have a number of very remarkable properties and can be described as an analogue of the exponential function and the modular functions in the rational field. The analogy is particularly evident when the field is totally real; for such a field the functions in question are closely related to the \NFolio{HE18}{372}modular functions of \(n\) variables that have already been studied a number of times. In this direction the most important result my theory yields is the \emph{existence and transformation equation of the function of \(n\) variables corresponding to the function \(\log\eta(\omega)\)}, which I had tried in vain to prove with the tools known up to now.

The functions with \(\lambda\)-characters take on a quite special significance, however, for the theory of the laws of reciprocity and of relatively \Sp{Abel}ian number fields when, generalizing familiar lines of thought, we study the connection between the functions of a ground field and those of an extension field. I will return to this in detail on another occasion.

One addition---connected with a narrower notion of equivalence---is still needed; I develop it for real quadratic fields in the following section.

\Head{\SecKey{5-s5}\HeadMark{5-h244}{§ 5. Real Quadratic Number Fields}§ 5.\NL Real Quadratic Number Fields.}
For fields with real fields among their conjugates, it is sometimes possible to define even the square roots of the characters \(\lambda(\mu)\) as functions of \(\mu\) in such a way that the product rule still holds. In a real quadratic field with fundamental unit \(\varepsilon\) (\(\varepsilon>1\)), for example, the array of quantities \(\frac{e_p}{n}\), \(e_p^{(q)}\) is initially
\[\begin{pmatrix}\frac{1}{2}, & \frac{1}{2} \\ \frac{1}{2\log|\varepsilon|}, & \frac{-1}{2\log|\varepsilon|}\end{pmatrix}.\]
All the characters are powers of
\[\lambda(\mu)=\exp\left\{\pi i\frac{\log|\mu|-\log|\mu'|}{\log|\varepsilon|}\right\}\]
and the function is given by
\[\Gamma(s;\lambda^{m})=\Gamma\left(\frac{s}{2}-\frac{m\pi i}{2\log|\varepsilon|}\right)\Gamma\left(\frac{s}{2}+\frac{m\pi i}{2\log|\varepsilon|}\right).\]
Let us now assume that the norm of the fundamental unit is \(-1\). If, for every number \(\mu\) (\(\neq 0\)) in the field, we set
\[\lambda_0(\mu)=\exp\left\{\pi im\frac{\log|\mu|-\log|\mu'|}{2\log|\varepsilon|}\right\}\operatorname{sgn}(\mu\mu')^{m}\]
where \(m\) is a rational integer, then \(\lambda_0(\mu)\) does not change when \(\mu\) is replaced by an associated number, and we again have
\[\lambda_0(\alpha\beta)=\lambda_0(\alpha)\cdot\lambda_0(\beta).\]
\NFolio{HE18}{373}For even \(m\), \(\lambda_0\) agrees with the characters \(\lambda^{\frac{m}{2}}\). We will derive the functional equation for the function \(L\) formed with odd \(m\) in \(\lambda_0\).

For this purpose we take the following formula from the relations I proved as equations \Go{en-eq-194-6}{(6)}--\Go{en-eq-208-10}{(10)} in my paper on the \(L\)-functions:
\[\EqKey{en-eq-246-23}\begin{gathered}\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\exp\{-c[(\mu+v)^{2}t+(\mu'+v')^{2}t']\}\cdot\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right)= \\ =\frac{W(\chi)}{\sqrt{tt'}}\sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\mathfrak{d}}\right)}\exp\left\{-c'\left(\frac{\nu^{2}}{t}+\frac{\nu'^{2}}{t'}\right)+2\pi i(\nu v+\nu'v')\right\}\overline{\chi}(\nu\mathfrak{a}\mathfrak{d}).\end{gathered}\tag{23}\]
Here \(v\), \(v'\) are arbitrary quantities, \(\chi\) is a primitive character \(\mkern-8mu\mo{\mathfrak{f}}\) (if \(\mathfrak{f}\neq 1\)), and
\[c=c(\mathfrak{a})=\frac{\pi}{\sqrt{dN(\mathfrak{a}^{2}\mathfrak{f}^{-1})}},\quad c'=c\left(\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right).\]
Differentiating relation \Go{en-eq-246-23}{(23)} first with respect to \(v\) and then with respect to \(v'\), and afterwards setting \(v=v'=0\), gives a transformation equation for the function
\[\vartheta'(t;\chi,\mathfrak{a})=\frac{1}{N(\mathfrak{a})}\sum_{\mu\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\exp\{-c(\mu^{2}t+\mu'^{2}t')\}\mu\mu'\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right),\tag{24}\]
namely
\[\EqKey{en-eq-246-25}\vartheta'(t;\chi,\mathfrak{a})=\frac{-W(\chi)}{(tt')^{\frac{3}{2}}}\vartheta'\left(\frac{1}{t},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right).\tag{25}\]
Now for \emph{odd \(m\)} we have
\[\begin{aligned}\frac{\lambda_0(\mu)}{|N(\mu)|^{s}}&=\exp\left\{\pi im\frac{\log|\mu|-\log|\mu'|}{2\log|\varepsilon|}\right\}\frac{\operatorname{sgn}(\mu\mu')}{|N(\mu)|^{s}}= \\ &=\exp\left\{\pi im\frac{\log|\mu|-\log|\mu'|}{2\log|\varepsilon|}\right\}\frac{\mu\mu'}{|N(\mu)|^{s+1}}= \\ &=\mu\mu'|\mu|^{-(s+1)+\frac{\pi im}{2\log|\varepsilon|}}|\mu'|^{-(s+1)-\frac{\pi im}{2\log|\varepsilon|}}.\end{aligned}\]
We use the \(\Gamma\)-integral to transform the third and fourth factors of this product and introduce the following abbreviation for \(\lambda_0\) with odd \(m\):
\[\Gamma(s;\lambda_0)=\Gamma\left(\frac{s+1}{2}-\frac{\pi im}{4\log|\varepsilon|}\right)\Gamma\left(\frac{s+1}{2}+\frac{\pi im}{4\log|\varepsilon|}\right).\tag{26}\]
\NFolio{HE18}{374}With this notation, for odd \(m\) we have
\[\begin{aligned}&\lambda_0(\mathfrak{a}\mathfrak{f}^{-1})\cdot\xi(s;\lambda_0,\chi,\mathfrak{a})=\frac{1}{\pi}\sqrt{\frac{d}{N(\mathfrak{f})}}\cdot\lambda_0(\mathfrak{a}\mathfrak{f}^{-1})A^{s}\sum_{\mathfrak{r}\mathfrak{a}\mathfrak{f}^{-1}\sim 1}\frac{\lambda_0(\mathfrak{r})\chi(\mathfrak{r})}{N(\mathfrak{r})^{s}}\cdot\Gamma(s;\lambda_0) \\ &=\pi^{-(s+1)}\left(dN(\mathfrak{a}^{2}\mathfrak{f}^{-1})\right)^{\frac{1}{2}(s+1)}\frac{1}{N(\mathfrak{a})}\sum_{(\mu)\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\frac{\lambda_0(\mu)\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right)}{|N(\mu)|^{s}}\cdot\Gamma(s;\lambda_0) \\ &=\frac{c^{-(s+1)}}{N(\mathfrak{a})}\sum_{(\mu)\equiv 0(\mathfrak{a}\mathfrak{f}^{-1})}\chi\left(\frac{\mu}{\mathfrak{a}\mathfrak{f}^{-1}}\right)\mu\mu'\cdot|\mu|^{-(s+1)+\frac{\pi im}{2\log|\varepsilon|}}|\mu'|^{-(s+1)-\frac{\pi im}{2\log|\varepsilon|}}\cdot\Gamma(s;\lambda_0) \\ &=\frac{4R}{w}\int\limits_{u=0}^{\infty}\int\limits_{x=-\frac{1}{2}}^{+\frac{1}{2}}\vartheta'(t;\chi,\mathfrak{a})e^{\pi imx}u^{s+1}\frac{du}{u}dx\end{aligned}\]
and hence, by \Go{en-eq-246-25}{(25)},
\[\lambda_0(\mathfrak{a}\mathfrak{f}^{-1})\cdot\xi(s;\lambda_0,\chi,\mathfrak{a})=g(s;\lambda_0,\chi,\mathfrak{a})-W(\chi)g\left(1-s;\overline{\lambda}_0,\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right),\]
where
\[g(s;\lambda_0,\chi,\mathfrak{a})=\frac{4R}{w}\int\limits_{u=1}^{\infty}\int\limits_{-\frac{1}{2}}^{+\frac{1}{2}}\vartheta'(t;\chi,\mathfrak{a})e^{\pi imx}u^{s+1}\frac{du}{u}dx.\]
Thus for \(\xi\) with odd \(m\) we get the functional equation
\[\xi\left(1-s;\overline{\lambda}_0,\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\right)=-W(\overline{\chi})\overline{\lambda}_0(\mathfrak{f}\mathfrak{d})\xi(s;\lambda_0,\chi,\mathfrak{a}).\]
We find exactly the same functional equation for quadratic fields whose fundamental unit has norm \(+1\), provided we use the narrower concept of equivalence: Two ideals are called equivalent \(\mkern-8mu\mo{\mathfrak{f}}\) if their quotient can be written as a number in the field that is \(\equiv 1\mo{\mathfrak{f}}\) and has positive norm. In the preceding formulas we need only replace \(m\) by an even number and \(\chi(\mu)\) by \(\chi_0(\mu)=\chi(\mu)\operatorname{sgn}(\mu\mu')\) (\(\chi_0\) is then a character of this narrower class group).

The proof of nonvanishing and regularity on the line \(\mathfrak{R}(s)=1\) then applies word for word to the \(L\)-functions formed with \(\lambda_0\) or \(\chi_0\), and the existence theorem for prime ideals follows just as before:

If \(\alpha_1\), \(\alpha_2\) are basis elements of \(\mathfrak{a}\), then the numbers
\[\frac{\log\left|\frac{\omega}{\omega'}\right|}{4\log|\varepsilon|}\quad\text{(when }N(\varepsilon)=-1\text{),}\]
or
\[\frac{\log\left|\frac{\omega}{\omega'}\right|}{2\log|\varepsilon|}\quad\text{(when }N(\varepsilon)=+1\text{)}\]
\NFolio{HE18}{375}are everywhere dense \(\mkern-8mu\mo{1}\) when we let
\[\omega=\alpha_1x+\alpha_2y\]
run through only those numbers of positive norm in \(\mathfrak{a}\) for which
\[\frac{\omega}{\mathfrak{a}}\text{ is a prime ideal}\]
and
\[\omega\equiv\text{a unit}\Mod{\mathfrak{f}};\]
here \(\mathfrak{f}\) and \(\mathfrak{a}\) are assumed to be coprime.

For \(\mathfrak{f}=1\), this gives a very elegant geometric formulation: By multiplying \(\omega\) by a suitable power of \(\varepsilon^{2}\) in the first case and of \(\varepsilon\) in the second, we can bring the above quotients into the interval \(0\ldots 1\) in just one way if we also require
\[\omega>0,\quad\omega'>0.\]
Thus for arbitrary positive \(\vartheta_1<\vartheta_2\) there are infinitely many \(\omega\) with
\[\vartheta_1<\frac{\omega}{\omega'}<\vartheta_2,\quad\frac{\omega}{\mathfrak{a}}\text{ is a prime ideal}.\]

But in the \(x\)-\(y\)-plane this inequality describes an arbitrary angular region \(W\) bounded by two rays from the origin. Thus we have:

\emph{If \(ax^{2}+bxy+cy^{2}\) is an indefinite form with integer coefficients, with \(b^{2}-4ac\) the discriminant of a quadratic field, then it represents infinitely many primes, even if the integer variables are restricted to an angular region \(W\).}

To prove the theorem in this form for general discriminants as well, we must use the narrower concept of equivalence \(\mkern-8mu\mo{\mathfrak{f}}\):

Two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) coprime to \(\mathfrak{f}\) are called equivalent \(\mkern-8mu\mo{\mathfrak{f}}\) if we can write \(\frac{\mathfrak{a}}{\mathfrak{b}}\) as a number \(\alpha\), where \(\alpha\) is totally positive and \(\alpha\equiv 1\Mod{\mathfrak{f}}\). In the characters \(\lambda\) we must then use the ``fundamental unit \(\varepsilon^{n}\mo{\mathfrak{f}}\)'' in place of \(\varepsilon\), where \(\varepsilon^{n}\) is the smallest power that is \(\equiv 1\Mod{\mathfrak{f}}\). As one sees at once, the resulting \(L\)-functions can in principle be treated by the same methods as above. This gives:

\emph{Let \(f(x,y)=ax^{2}+bxy+cy^{2}\) be an indefinite primitive quadratic form with integer coefficients, let \(b^{2}-4ac\) not be a square, let \(d\) be the discriminant of the field \(K(\sqrt{b^{2}-4ac})\), and let \(k\), \(m\), \(n\) be integers. Then the expression}
\[f(kx+m,ky+n)\]
\NFolio{HE18}{376}\emph{represents infinitely many primes as \(x\), \(y\) run through the integer pairs in a given angular region \(W\). Here \(k\), \(m\), \(n\) must also satisfy the condition:}
\[f(m,n)\text{ prime to }\frac{k}{d}\cdot(b^{2}-4ac).\]

In this connection I should also mention that functions such as \(\sum\limits_{x,y}f(x,y)^{-s}\), with \(x\), \(y\) restricted to \(W\), already appear in the classical investigations of Mr. \Sp{de la Vallée Poussin} and in later work by Mr. \Sp{Landau}\Fn{Ch. \Sp{de la Vallée Poussin}, Recherches analytiques sur la théorie des nombres premiers\Qm{1}, Ann. de la Soc. scient. de Bruxelles, vol. 20/21, 1896/97, especially part 4. --- E. \Sp{Landau}, Neuer Beweis eines analytischen Satzes des Herrn \Sp{de la Vallée Poussin}, Jahresber. d. deutsch. Math.-Ver. 24 (1915), p. 250--278.}\Qt{1}{``Analytic Investigations on the Theory of Prime Numbers''}, though they are treated there by quite different means. Among other things, these functions are known to have a simple pole at \(s=1\), which I cannot deduce directly by my methods.

\Right{\Sp{Basel}, February 1918.}
\Center{(Received on February 14, 1918.)}
\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. Reciprocity and Gauss sums (1919)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1919), pp.~265--278}
\PaperTitle{\NFolio{HE19}{265}The Law of Reciprocity and Gauss Sums in Quadratic Number Fields.}
\Center{By}
\Center{\textbf{E. Hecke} in Göttingen.}
\Center{Presented at the session of March 28, 1919.}
In this paper I will show how to associate expressions of the Gauss-sum type with every algebraic number field. In evaluating them, the main difficulty is again to determine a sign. Once that is done, we have a \emph{proof of the law of quadratic reciprocity} in the number field in question. Now in a field that is real along with all its conjugates, we can find that sign by transcendental means, with the help of \emph{theta functions of several variables}, as Cauchy already did for ordinary Gauss sums. These theta functions naturally have moduli just as specialized as those that appear in the study of the Dedekind zeta function.

This gives, for such fields, a proof of the law of quadratic reciprocity that, like all transcendental proofs of arithmetical theorems, has the advantage over the more algebraic proofs of great clarity and brevity.

This investigation also fills a gap in the \emph{transformation theory of theta functions}. The familiar problem of determining a certain constant that appears in it had so far been solved only to the extent that H. Weber had expressed the constant in terms of multiple Gauss sums and given a recursive procedure for evaluating them that still had to be carried out in each individual \NFolio{HE19}{266}case\Fn{\emph{Krazer}, Lehrbuch der Thetafunktionen p. 181.\NPar \emph{H. Weber}, Über mehrfache Gauß'sche Summen. Crelle's Journal vol. 74 (1872) p. 14.}.

Let me also mention that the sums introduced below appear in \emph{determining the class number} of certain fields of higher degree that previous methods have not yet reached. I hope to come back to this soon.

In this paper I confine myself to the case of quadratic fields. The general discussion of Gauss sums in \Go{en-6-s1}{§ 1} still applies to \Sp{every} field, whereas the theorems in \Go{en-6-s2}{§ 2} on determining the sign and on the law of reciprocity apply only to real quadratic fields or, more generally, to totally real fields.

\Head{\SecKey{6-s1}\HeadMark{6-h266}{§ 1. Elementary Properties of the General Gauss Sums}§ 1.\NL Elementary Properties of the General Gauss Sums.}
Let \(K\) be a quadratic number field with fundamental number \(d\), and choose \(\sqrt{d}\) once and for all. Let \(S(\omega)\) denote the trace of the number \(\omega\) in \(K\), that is, the sum of the conjugates of \(\omega\). It is clear at once that
\[S\left(\frac{\omega}{\sqrt{d}}\right)\]
is a rational integer if \(\omega\) is integral. If \(\omega\) is the quotient of ideals
\[\omega=\frac{\mathfrak{m}}{\mathfrak{n}}\]
in lowest terms, and \(n\) is a rational integer divisible by the ideal \(\mathfrak{n}\), then
\[nS\left(\frac{\omega}{\sqrt{d}}\right)\text{ is integral}.\]

We will call \(\mathfrak{n}\) the denominator of \(\omega\).

If \(\varkappa\) is any integer in \(K\), then
\[e^{2\pi iS\left(\frac{\omega\varkappa}{\sqrt{d}}\right)}\]
\NFolio{HE19}{267}is an \(n\)th root of unity that depends only on the residue class to which \(\varkappa\) belongs \(\mkern-8mu\mo{\mathfrak{n}}\). Thus
\[G(\omega)=\sum_{\varrho}e^{2\pi iS\left(\frac{\varrho^{2}\omega}{\sqrt{d}}\right)},\]
with \(\varrho\) running through a complete residue system \(\mkern-8mu\mo{\mathfrak{n}}\), is a number that depends only on \(\omega\). It is the proposed \emph{generalization of the Gauss sum} to the field \(K\).

For brevity, we agree that the notation ``\(\varrho\) \(\mkern-8mu\mo{\mathfrak{n}}\)'' attached to the sign \(\sum\) means that the summation variable \(\varrho\) is to run through a complete residue system \(\mkern-8mu\mo{\mathfrak{n}}\).

The following theorem connects these sums with the theory of quadratic residues in \(K\):

\emph{Let the denominator \(\mathfrak{n}\) of \(\omega\) be an ideal prime to \(2\), and let \(\varkappa\) be an integer coprime to \(\mathfrak{n}\). Then}
\[\EqKey{en-eq-272-1}G(\omega\varkappa)=\left(\frac{\varkappa}{\mathfrak{n}}\right)G(\omega). \tag{1}\]

Here \(\left(\frac{\varkappa}{\mathfrak{n}}\right)\) denotes the quadratic residue symbol in \(K\).

The proof is essentially the same as in the rational field. First let \(\mathfrak{n}\) be a prime ideal \(\mathfrak{p}\) that does not divide \(2\). Then
\[\EqKey{en-eq-274-2}G(\omega)=\sum_{\varrho\mo{\mathfrak{p}}}\left(\frac{\varrho}{\mathfrak{p}}\right)e^{2\pi iS\left(\frac{\varrho\omega}{\sqrt{d}}\right)}. \tag{2}\]

To see this, we evidently need only show that
\[\EqKey{en-eq-275-3}\sum_{\varrho\mo{\mathfrak{p}}}e^{2\pi iS\left(\frac{\varrho\omega}{\sqrt{d}}\right)}=0. \tag{3}\]

A complete residue system \(\mkern-8mu\mo{\mathfrak{p}}\) is given by
\[\begin{gathered} n_1\varrho_1,\text{ if }\mathfrak{p}\text{ has degree one;} \\ n_1\varrho_1+n_2\varrho_2,\text{ if }\mathfrak{p}\text{ has degree two} \end{gathered}.\]

Here \(n_1\), \(n_2\) each run through a complete residue system of rational numbers \(\mkern-8mu\mo{p}\), where \(p\) is the rational prime divisible by \(\mathfrak{p}\). In the first case, \NFolio{HE19}{268}\[S\left(\frac{\varrho_1\omega}{\sqrt{d}}\right)\text{ is not integral;}\]
in the second,
\[S\left(\frac{\varrho_1\omega}{\sqrt{d}}\right)\text{ and }S\left(\frac{\varrho_2\omega}{\sqrt{d}}\right)\text{ are not both integral},\]
for otherwise \Sp{every} number with denominator \(\mathfrak{p}\sqrt{d}\) would have integral trace, which is not so\Fn{The reason this assertion holds in arbitrary number fields is, of course, the Dedekind--Landsberg theorem. Cf. \Go{en-6-s1}{§ 1} of my note on the \(L\)-functions, these Nachrichten 1917 p. 300.}. Summing over \(n_1\) in the first case and over \(n_1\), \(n_2\) in the second does indeed give equation \Go{en-eq-275-3}{(3)}. Equation \Go{en-eq-274-2}{(2)} follows at once if
\[\left(\frac{\varkappa}{\mathfrak{p}}\right)=0\text{ is stipulated when }\mathfrak{p}\text{ is contained in }\varkappa\text{ as a factor,}\]
and with it
\[\EqKey{en-eq-277-4}G(\varkappa\omega)=\left(\frac{\varkappa}{\mathfrak{p}}\right)G(\omega). \tag{4}\]

Now let \(\mathfrak{n}\) be a prime ideal power \(\mathfrak{p}^{a}(a\geqq 2)\) of odd norm. We introduce an auxiliary ideal \(\mathfrak{a}\) such that
\[\mathfrak{p}\mathfrak{a}=\alpha\text{ is a number},\]
so that
\[\omega=\frac{\beta}{\alpha^{a}},\beta\text{ is an integer that }\mathfrak{a}^{a}\text{ divides but that }\mathfrak{p}\text{ does not divide}.\]

A complete residue system \(\mkern-8mu\mo{\mathfrak{p}^{a}}\) is given by
\[\mu+\varrho\alpha^{a-1},\]
where \(\mu\) and \(\varrho\) run through complete residue systems \(\mkern-8mu\mo{\mathfrak{p}^{a-1}}\) and \(\mkern-8mu\mo{\mathfrak{p}}\), respectively. Hence
\[\begin{aligned} G\left(\frac{\beta}{\alpha^{a}}\right)&=\sum_{\mu\mo{\mathfrak{p}^{a-1}}}\sum_{\varrho\mo{\mathfrak{p}}}\exp\left\{2\pi iS\left(\frac{(\mu+\varrho\alpha^{a-1})^{2}\beta}{\alpha^{a}\sqrt{d}}\right)\right\} \\ &=\sum_{\mu\mo{\mathfrak{p}^{a-1}}}\exp\left\{2\pi iS\left(\frac{\mu^{2}\beta}{\alpha^{a}\sqrt{d}}\right)\right\}\sum_{\varrho\mo{\mathfrak{p}}}\exp\left\{2\pi iS\left(\frac{2\mu\varrho\beta}{\alpha\sqrt{d}}\right)\right\}. \end{aligned}\]

By \Go{en-eq-275-3}{(3)}, the inner sum is \(0\) or \(N(\mathfrak{p})\), depending on the value of \(\mu\). It follows that
\[\EqKey{en-eq-280-5}G\left(\frac{\beta}{\alpha^{a}}\right)=N(\mathfrak{p})G\left(\frac{\beta}{\alpha^{a-2}}\right). \tag{5}\]

Repeated use of this recurrence formula gives \NFolio{HE19}{269}\[G\left(\frac{\beta}{\alpha^{a}}\right)=N(\mathfrak{p})^{\frac{a}{2}}G(\beta),\text{ if }a\text{ is even}.\]
This sum is thus entirely independent of \(\beta\). On the other hand, we have
\[G\left(\frac{\beta}{\alpha^{a}}\right)=N(\mathfrak{p})^{\frac{a-1}{2}}G\left(\frac{\beta}{\alpha}\right),\text{ if }a\text{ is odd}.\]
In either case, then, \Go{en-eq-277-4}{(4)} gives
\[\EqKey{en-eq-281-6}G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)=\left(\frac{\varkappa}{\mathfrak{p}^{a}}\right)G\left(\frac{\beta}{\alpha^{a}}\right),\text{ if }\mathfrak{p}\text{ is not contained in }\varkappa\text{ as a factor}. \tag{6}\]
Finally, decompose \(\mathfrak{n}\) into its distinct prime factors:
\[\mathfrak{n}=\mathfrak{p}_1^{a_1}\mathfrak{p}_2^{a_2}\ldots\mathfrak{p}_r^{a_r}.\]
We introduce auxiliary ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\) \(\mathfrak{a}_r\) that are prime to \(\mathfrak{n}\) and for which
\[\mathfrak{p}_1\mathfrak{a}_1=\alpha_1,\quad\mathfrak{p}_2\mathfrak{a}_2=\alpha_2,\quad\ldots,\quad\mathfrak{p}_r\mathfrak{a}_r=\alpha_r\]
are integers. Then
\[\omega=\frac{\beta}{\alpha_1^{a_1}\alpha_2^{a_2}\ldots\alpha_r^{a_r}}\]
with integral \(\beta\) prime to \(\mathfrak{n}\). If we write, for short,
\[\begin{aligned} \nu&=\alpha_1^{a_1}\ldots\alpha_r^{a_r} \\ \nu_i&=\frac{\nu}{\alpha_i^{a_i}}\quad i=1,2\ldots r, \end{aligned}\]
then clearly a complete residue system \(\mkern-8mu\mo{\mathfrak{n}}\) is given by
\[\varrho=\varrho_1\nu_1+\varrho_2\nu_2\cdots+\varrho_r\nu_r,\]
where \(\varrho_1\), \(\ldots\) \(\varrho_r\) run independently through complete residue systems \(\mkern-8mu\mo{\mathfrak{p}_1^{a_1}}\), \(\mkern-8mu\mo{\mathfrak{p}_2^{a_2}}\) \(\ldots\), respectively. This gives
\[\begin{aligned} e^{2\pi iS\left(\frac{\varrho^{2}\beta}{\nu\sqrt{d}}\right)}&=e^{2\pi iS\left(\frac{\varrho_1^{2}\nu_1^{2}\beta}{\nu\sqrt{d}}\right)+\cdots+2\pi iS\left(\frac{\varrho_r^{2}\nu_r^{2}\beta}{\nu\sqrt{d}}\right)} \\ &=e^{2\pi iS\left(\varrho_1^{2}\frac{\nu_1\beta}{\alpha_1^{a_1}\sqrt{d}}\right)+\cdots+2\pi iS\left(\varrho_r^{2}\frac{\nu_r\beta}{\alpha_r^{a_r}\sqrt{d}}\right)} \end{aligned}\]
and makes the whole sum \(G\) a product of \(r\) sums of the same kind, but with prime ideal powers as their denominators: \NFolio{HE19}{270}\[G\left(\frac{\beta}{\nu}\right)=G\left(\frac{\nu_1\beta}{\alpha_1^{a_1}}\right)\cdot G\left(\frac{\nu_2\beta}{\alpha_2^{a_2}}\right)\ldots G\left(\frac{\nu_r\beta}{\alpha_r^{a_r}}\right). \tag{7}\]

If we replace \(\beta\) by \(\varkappa\beta\) in this equation and apply equation \Go{en-eq-281-6}{(6)} to each factor, we get assertion \Go{en-eq-272-1}{(1)}.

The most important case is
\[\omega=\frac{1}{\mu\nu},\]
where \(\mu\) and \(\nu\) are coprime integers of odd norm. Then, if in \(G\left(\frac{1}{\mu\nu}\right)\) we put
\[\varrho=\varrho_1\mu+\varrho_2\nu\]
and let \(\varrho_1\) run through a complete residue system \(\mkern-8mu\mo{\nu}\) and \(\varrho_2\) through one \(\mkern-8mu\mo{\mu}\), we get
\[\EqKey{en-eq-283-8}G\left(\frac{1}{\mu\nu}\right)=G\left(\frac{\mu}{\nu}\right)G\left(\frac{\nu}{\mu}\right). \tag{8}\]

Applying our theorem to the two factors on the right gives
\[\EqKey{en-eq-284-9}G\left(\frac{1}{\mu\nu}\right)=\left(\frac{\mu}{\nu}\right)\left(\frac{\nu}{\mu}\right)G\left(\frac{1}{\mu}\right)G\left(\frac{1}{\nu}\right). \tag{9}\]

Formulas \Go{en-eq-283-8}{(8)} and \Go{en-eq-284-9}{(9)} clearly hold also when \(\mu\), \(\nu\) are units.

When the denominator of \(\omega\) is not coprime to \(2\), a recurrence formula similar to \Go{en-eq-280-5}{(5)} holds.

Specifically, let
\[2=\mathfrak{l}^{c}\mathfrak{l}_1\quad(c\geqq 1),\]
where \(\mathfrak{l}\) is a prime ideal that does not divide \(\mathfrak{l}_1\). Also let
\[\alpha=\mathfrak{l}\mathfrak{a},\quad\beta=\mathfrak{b}\mathfrak{a}^{a}\quad(a\geqq 1)\]
be two integers divisible by \(\mathfrak{a}\), with \(\mathfrak{a}\), \(\mathfrak{b}\) prime to \(2\). The denominator of
\[\omega=\frac{\beta}{\alpha^{a}}=\frac{\mathfrak{b}}{\mathfrak{l}^{a}}\]
is then \(\mathfrak{l}^{a}\). For every integer \(\varkappa\) prime to \(2\), we then have
\[\EqKey{en-eq-287-10}G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)=N(\mathfrak{l})G\left(\frac{\varkappa\beta}{\alpha^{a-2}}\right) \tag{10}\]
\NFolio{HE19}{271}as long as
\[a-2\geqq 2c.\]

For the proof, recall again that
\[\mu+\varrho\alpha^{a-c-1}\]
gives a complete residue system \(\mkern-8mu\mo{\mathfrak{l}^{a}}\) when
\[\begin{gathered} \mu\mo{\mathfrak{l}^{a-c-1}} \\ \varrho\mo{\mathfrak{l}^{c+1}} \end{gathered}\]
each run through a complete residue system. We have
\[S\left(\frac{(\mu+\varrho\alpha^{a-c-1})^{2}}{\alpha^{a}\sqrt{d}}\varkappa\beta\right)=S\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a}\sqrt{d}}\right)+S\left(\frac{2\mu\varrho\varkappa\beta}{\alpha^{c+1}\sqrt{d}}\right)+S\left(\frac{\varrho^{2}}{\sqrt{d}}\alpha^{a-2c-2}\varkappa\beta\right).\]

If \(a-2\geqq 2c\), the last term is integral for every \(\varrho\). In the middle term, the argument has denominator \(\mathfrak{l}\) for at least one \(\varrho\) if \(\mu\) is not divisible by \(\mathfrak{l}\). But if \(\mu\) is divisible by \(\mathfrak{l}\), the middle \(S\) is integral for every \(\varrho\). Consequently
\[\begin{aligned} G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)&=\sum_{\substack{\mu\equiv 0(\mathfrak{l}) \\ \mu\mo{\mathfrak{l}^{a-c-1}}}}e^{2\pi iS\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a}\sqrt{d}}\right)}N(\mathfrak{l})^{c+1} \\ &=N(\mathfrak{l})^{c+1}\sum_{\mu\mo{\mathfrak{l}^{a-c-2}}}e^{2\pi iS\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a-2}\sqrt{d}}\right)}. \end{aligned}\]

On the other hand, since
\[\mu^{2}\equiv\mu_1^{2}(\mathfrak{l}^{a-2})\]
whenever
\[\mu\equiv\mu_1(\mathfrak{l}^{a-2-c}),\quad a-2\geqq 2c,\]
the sum above also equals
\[N(\mathfrak{l})\sum_{\mu\mo{\mathfrak{l}^{a-2}}}e^{2\pi iS\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a-2}\sqrt{d}}\right)},\]
since each term occurs \(N(\mathfrak{l})^{c}\) times here.

This proves assertion \Go{en-eq-287-10}{(10)}. Applying it repeatedly gives
\[\begin{aligned} G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)&=N(\mathfrak{l})^{\frac{a}{2}-c}G\left(\frac{\varkappa\beta}{\alpha^{2c}}\right),\text{ if }a\text{ is even;} \\ G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)&=N(\mathfrak{l})^{\frac{a-1}{2}-c}G\left(\frac{\varkappa\beta}{\alpha^{2c+1}}\right),\text{ if }a\text{ is odd} \end{aligned}.\]

\NFolio{HE19}{272}Hence
\[G\left(\frac{\varkappa\beta}{\alpha^{a}}\right)=G\left(\frac{\varkappa_1\beta}{\alpha^{a}}\right),\quad(a\geqq 2c)\]
if
\[\EqKey{en-eq-292-11}\left\{\begin{aligned} &\varkappa\equiv\varkappa_1\Mod{\mathfrak{l}^{2c}}\quad(a\text{ even}) \\ &\varkappa\equiv\varkappa_1\Mod{\mathfrak{l}^{2c+1}}\quad(a\text{ odd}). \end{aligned}\right. \tag{11}\]

\Head{\SecKey{6-s2}\HeadMark{6-h293}{§ 2. Reciprocity between Gauss Sums}§ 2.\NL Reciprocity between Gauss Sums.}
Now assume that \(K\) is a \Sp{real} quadratic field. Let \(\sqrt{d}\) denote the positive square root of the discriminant. To find a relation between
\[G\left(\frac{\mu}{\nu}\right)\text{ and }G\left(\frac{\nu}{\mu}\right),\]
we start from the following transformation formula for the associated theta functions. Set
\[\vartheta(t,t',\varrho;\mathfrak{a})=\sum_{\mu\equiv 0(\mathfrak{a})}\exp\{-\pi(t(\mu+\varrho)^{2}+t'(\mu'+\varrho')^{2})\}.\]

Here \(t\), \(t'\) are variables with positive real part, \(\mathfrak{a}\) is an ideal, \(\varrho\) is any number in \(K\), and the sum runs over all numbers \(\mu\) in \(\mathfrak{a}\). Then we have the equation\Fn{Cf. my note on the \(L\)-functions, these Nachrichten 1917 p. 312.}
\[\vartheta(t,t';\varrho,\mathfrak{a})=\frac{1}{\sqrt{dN(\mathfrak{a}^{2})}\sqrt{t}\sqrt{t'}}\sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{d}}\right)}\exp\left\{-\pi\left(\frac{\nu^{2}}{t}+\frac{\nu'^{2}}{t'}\right)+2\pi iS(\varrho\nu)\right\}.\]

On the right, \(\sqrt{t}\) and \(\sqrt{t'}\) are the functions that are single-valued in the right half-plane and positive for positive \(t\), \(t'\), respectively.

If we let \(t\), \(t'\) tend to zero together so that the real parts of \(\frac{1}{t}\), \(\frac{1}{t'}\) grow to infinity, it follows that
\[\EqKey{en-eq-297-13}\lim_{t,t'=0}\sqrt{t}\sqrt{t'}\vartheta(t,t';\varrho,\mathfrak{a})=\frac{1}{N(\mathfrak{a})\sqrt{d}}, \tag{13}\]
independently of \(\varrho\).

\NFolio{HE19}{273}Now consider formula (12) in particular with \(\varrho=0\), \(\mathfrak{a}=1\). In this case we have
\[\sum_{\mu}\exp\{-\pi(t\mu^{2}+t'\mu'^{2})\}=\frac{1}{\sqrt{d}\sqrt{t}\sqrt{t'}}\sum_{\mu}\exp\left\{-\frac{\pi}{d}\left(\frac{\mu^{2}}{t}+\frac{\mu'^{2}}{t'}\right)\right\}.\]
On both sides the sum runs over all integers \(\mu\) in \(K\).

We will now examine the behavior of the two sides as \(t\), \(t'\) approach a boundary point \((i\omega,i\omega')\), and so find the desired relation between the Gauss sums.

We set
\[t=w^{2}-2i\frac{\beta}{\alpha\sqrt{d}},\quad t'=w'^{2}+\frac{2i\beta'}{\alpha'\sqrt{d}},\]
with \(w\), \(w'\) positive and \(\frac{\beta}{\alpha}\) having denominator \(\mathfrak{a}\). We will then let \(w\), \(w'\) tend to zero. We have
\[\vartheta(t,t')=\sum_{\mu}\exp\{-\pi(t\mu^{2}+t'\mu'^{2})\}=\sum_{\mu}\exp\left\{-\pi(w^{2}\mu^{2}+w'^{2}\mu'^{2})+2\pi iS\left(\frac{\mu^{2}\beta}{\alpha\sqrt{d}}\right)\right\}.\]

Here we replace \(\mu\) by \(\lambda+\varrho\), with \(\varrho\) running through a complete residue system \(\mkern-8mu\mo{\mathfrak{a}}\) and \(\lambda\) through all numbers in \(\mathfrak{a}\). This gives
\[\vartheta(t,t')=\sum_{\varrho\mo{\mathfrak{a}}}\exp\left\{+2\pi iS\left(\frac{\varrho^{2}\beta}{\alpha\sqrt{d}}\right)\right\}\sum_{\lambda\equiv 0(\mathfrak{a})}\exp\{-\pi(w^{2}(\lambda+\varrho)^{2}+w'^{2}(\lambda'+\varrho')^{2})\}.\]

By \Go{en-eq-297-13}{(13)}, after multiplication by \(ww'\), each inner sum over \(\lambda\) has a limit independent of \(\varrho\) as \(w\), \(w'\) tend to zero. Thus
\[\lim_{w,w'=0}ww'\vartheta\left(w^{2}-\frac{2i\beta}{\alpha\sqrt{d}},\quad w'^{2}+\frac{2i\beta'}{\alpha'\sqrt{d}}\right)=\frac{1}{\sqrt{d}N(\mathfrak{a})}G\left(\frac{\beta}{\alpha}\right).\]

We treat the right-hand side in the same way. Let \(\mathfrak{b}_1\) be the denominator of \(\frac{\alpha}{4\beta}\). Then
\[\begin{aligned} \frac{1}{dt}&=\frac{1}{d\left(w^{2}-\frac{2i\beta}{\alpha\sqrt{d}}\right)}=\frac{i\alpha}{2\beta\sqrt{d}}+\frac{w^{2}}{\frac{4\beta^{2}}{\alpha^{2}}+\frac{2i\beta\sqrt{d}}{\alpha}w^{2}} \\ \frac{1}{dt'}&=-\frac{i\alpha'}{2\beta'\sqrt{d}}+\frac{w'^{2}}{\frac{4\beta'^{2}}{\alpha'^{2}}-\frac{2i\beta'\sqrt{d}}{\alpha'}w'^{2}}. \end{aligned}\]

\NFolio{HE19}{274}Hence
\[\lim_{w,w'=0}\sqrt{\frac{w^{2}w'^{2}}{\left(\frac{4\beta^{2}}{\alpha^{2}}+\frac{2i\beta\sqrt{d}}{\alpha}w^{2}\right)\left(\frac{4\beta'^{2}}{\alpha'^{2}}-\frac{2i\beta'\sqrt{d}}{\alpha'}w'^{2}\right)}}\vartheta\left(\frac{1}{dt},\frac{1}{dt'}\right)=\frac{1}{\sqrt{d}N(\mathfrak{b}_1)}G\left(\frac{-\alpha}{4\beta}\right),\]
that is,
\[\lim ww'\vartheta\left(\frac{1}{dt},\frac{1}{dt'}\right)=4\left|\frac{\beta\beta'}{\alpha\alpha'}\right|\frac{1}{\sqrt{d}N(\mathfrak{b}_1)}G\left(\frac{-\alpha}{4\beta}\right).\]

So if we multiply the transformation equation (12) by \(ww'\) and let \(w\), \(w'\) tend to zero, we get the desired relation
\[\frac{G\left(\frac{\beta}{\alpha}\right)}{N(\mathfrak{a})}=4\left|\frac{\beta\beta'}{\alpha\alpha'}\right|\frac{1}{\sqrt{d}\sqrt{\frac{-2i\beta}{\alpha\sqrt{d}}}\sqrt{\frac{+2i\beta'}{\alpha'\sqrt{d}}}}\frac{G\left(\frac{-\alpha}{4\beta}\right)}{N(\mathfrak{b}_1)}.\]

The two roots here must be chosen as limits of numbers with positive real part, that is, their arguments lie between \(-\frac{\pi}{4}\) and \(+\frac{\pi}{4}\), so that
\[\begin{aligned} \sqrt{\frac{-2i\beta}{\alpha\sqrt{d}}}&=e^{-\frac{\pi i}{4}\operatorname{sgn}\beta\alpha}\left|\sqrt{\frac{2\beta}{\alpha\sqrt{d}}}\right| \\ \sqrt{\frac{2i\beta'}{\alpha'\sqrt{d}}}&=e^{\frac{\pi i}{4}\operatorname{sgn}\beta'\alpha'}\left|\sqrt{\frac{2\beta'}{\alpha'\sqrt{d}}}\right|. \end{aligned}\]

Thus the equation reads
\[\EqKey{en-eq-307-14}G\left(\frac{\beta}{\alpha}\right)=e^{\frac{\pi i}{4}(\operatorname{sgn}\beta\alpha-\operatorname{sgn}\beta'\alpha')}2\left|\sqrt{\frac{\beta\beta'}{\alpha\alpha'}}\right|\frac{N(\mathfrak{a})}{N(\mathfrak{b}_1)}G\left(-\frac{\alpha}{4\beta}\right). \tag{14}\]

\Head{\SecKey{6-s3}\HeadMark{6-h308}{§ 3. The Law of Quadratic Reciprocity}§ 3.\NL The Law of Quadratic Reciprocity.}
Suppose in the last formula that \(\alpha\) and \(\beta\) are both prime to \(2\). If \(\mathfrak{b}\) is the denominator of \(\frac{\alpha}{\beta}\), then \NFolio{HE19}{275}\[\begin{gathered} \mathfrak{b}_1=4\mathfrak{b} \\ \frac{N(\mathfrak{a})}{N(\mathfrak{b})}=\left|\frac{N(\alpha)}{N(\beta)}\right| \end{gathered}\]
and we get
\[\frac{G\left(\frac{\beta}{\alpha}\right)}{\sqrt{N(\mathfrak{a})}}=\frac{e^{\frac{\pi i}{4}(\operatorname{sgn}\beta\alpha-\operatorname{sgn}\beta'\alpha')}}{8}\frac{G\left(\frac{-\alpha}{4\beta}\right)}{\sqrt{N(\mathfrak{b})}}.\]

Since \(\beta\) and \(4\) are coprime, \Go{en-6-s1}{§ 1} gives
\[G\left(\frac{-\alpha}{4\beta}\right)=G\left(\frac{-\alpha 4}{\beta}\right)G\left(\frac{-\alpha\beta}{4}\right)=G\left(\frac{-\alpha}{\beta}\right)G\left(\frac{-\alpha\beta}{4}\right)\]
and hence
\[\frac{G\left(\frac{\beta}{\alpha}\right)}{\sqrt{N(\mathfrak{a})}}=e^{\frac{\pi i}{4}(\operatorname{sgn}\beta\alpha-\operatorname{sgn}\beta'\alpha')}\frac{G\left(\frac{-\alpha\beta}{4}\right)}{8}\frac{G\left(\frac{-\alpha}{\beta}\right)}{\sqrt{N(\mathfrak{b})}}.\]
In particular, for \(\beta=1\) we have
\[\EqKey{en-eq-310-15}\frac{G\left(\frac{1}{\alpha}\right)}{|\sqrt{N(\alpha)}|}=e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha-\operatorname{sgn}\alpha')}\frac{G\left(\frac{-\alpha}{4}\right)}{8}. \tag{15}\]

If we also take \(\alpha=\pm 1\), we get
\[G\left(\frac{\mp 1}{4}\right)=8,\]
and so, in general, for every square of odd norm,
\[\EqKey{en-eq-311-16}G\left(\frac{\pm\xi^{2}}{4}\right)=8. \tag{16}\]

It follows further that for every \(\alpha\) prime to \(2\),
\[G\left(\frac{-\alpha}{4}\right)\neq 0.\]

For if \(G\left(\frac{-\alpha}{4}\right)=0\), then by \Go{en-eq-310-15}{(15)} we would also have \(G\left(\frac{1}{\alpha}\right)=0\). Now choose a number \(\beta\) prime to \(\alpha\) such that
\[\alpha\beta\equiv 1\Mod{4}.\]

Then \Go{en-eq-310-15}{(15)} and \Go{en-eq-311-16}{(16)} give
\[G\left(\frac{1}{\alpha\beta}\right)\neq 0.\]
\NFolio{HE19}{276}But by \Go{en-eq-284-9}{(9)},
\[G\left(\frac{1}{\alpha\beta}\right)=\left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)G\left(\frac{1}{\alpha}\right)G\left(\frac{1}{\beta}\right),\]
so we would have \(G\left(\frac{1}{\alpha}\right)\neq 0\) after all, contrary to the assumption.

The law of reciprocity for two coprime numbers \(\alpha\), \(\beta\) of odd norm is now a simple consequence of \Go{en-eq-307-14}{(14)}. For if we apply this equation to
\[G\left(\frac{1}{\alpha}\right),\quad G\left(\frac{1}{\beta}\right),\quad G\left(\frac{1}{\alpha\beta}\right)\]
and use \Go{en-eq-284-9}{(9)} in \Go{en-6-s1}{§ 1}, we get
\[e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha\beta-\operatorname{sgn}\alpha'\beta')}\frac{G\left(\frac{-\alpha\beta}{4}\right)}{8}=\left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha+\operatorname{sgn}\beta-\operatorname{sgn}\alpha'-\operatorname{sgn}\beta')}\frac{G\left(\frac{-\alpha}{4}\right)G\left(\frac{-\beta}{4}\right)}{8^{2}}.\]

Now if one of the two numbers \(\alpha\), \(\beta\) is \emph{primary}, that is, a quadratic residue \(\mkern-8mu\mo{4}\), then by \Go{en-eq-311-16}{(16)} one of the two \(G\) terms on the right equals \(8\), while the other agrees with the \(G\) on the left and, since it is \(\neq 0\), cancels. Thus
\[\begin{aligned} \left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)&=e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha\beta-\operatorname{sgn}\alpha-\operatorname{sgn}\beta-\operatorname{sgn}\alpha'\beta'+\operatorname{sgn}\alpha'+\operatorname{sgn}\beta')} \\ &=e^{\frac{\pi i}{4}((\operatorname{sgn}\alpha-1)(\operatorname{sgn}\beta-1)-(\operatorname{sgn}\alpha'-1)(\operatorname{sgn}\beta'-1))}. \end{aligned}\]

Since each factor in parentheses in the exponent is divisible by \(2\), we can also write this equation as
\[\EqKey{en-eq-317-17}\left(\frac{\beta}{\alpha}\right)\left(\frac{\alpha}{\beta}\right)=(-1)^{\frac{\operatorname{sgn}\alpha-1}{2}\frac{\operatorname{sgn}\beta-1}{2}+\frac{\operatorname{sgn}\alpha'-1}{2}\frac{\operatorname{sgn}\beta'-1}{2}}, \tag{17}\]
and that is the \emph{law of reciprocity} for two coprime numbers of odd norm, at least one of which is primary.

This also contains one of the \emph{supplementary theorems}. Let \(\mathfrak{a}\) be an ideal prime to \(2\) for which there is an ideal \(\mathfrak{c}\) such that
\[\alpha=\mathfrak{a}\mathfrak{c}^{2}\]
is a primary number. If \(\beta\) is any totally positive number that is an ideal square or a unit, then \NFolio{HE19}{277}\[\left(\frac{\alpha}{\beta}\right)=1.\]
And since
\[\left(\frac{\beta}{\alpha}\right)=\left(\frac{\beta}{\mathfrak{a}}\right),\]
it follows from \Go{en-eq-317-17}{(17)} that
\[\left(\frac{\beta}{\mathfrak{a}}\right)=+1,\]
for every totally positive ideal square \(\beta\).

The converse of this first supplementary theorem takes a little more algebra.

The \emph{second supplementary theorem} follows from the formulas at the end of \Go{en-6-s1}{§ 1} and equation \Go{en-eq-307-14}{(14)}. Let \(\lambda\) be an integer whose only prime factors divide \(2\):
\[\lambda=\mathfrak{l}_1^{a_1}\mathfrak{l}_2^{a_2}.\]

Then for every number \(\alpha\) prime to \(2\),
\[G\left(\frac{\lambda}{\alpha}\right)=\left(\frac{\lambda}{\alpha}\right)G\left(\frac{1}{\alpha}\right).\]

Apply the reciprocity formula \Go{en-eq-307-14}{(14)} to each of the two sums \(G\):
\[\EqKey{en-eq-322-18}\begin{aligned} \frac{G\left(\frac{\lambda}{\alpha}\right)}{|\sqrt{N(\alpha)}|}&=\frac{e^{\frac{\pi i}{4}(\operatorname{sgn}\lambda\alpha-\operatorname{sgn}\lambda'\alpha')}}{8}\frac{G\left(\frac{-\alpha}{4\lambda}\right)}{|\sqrt{N(\lambda)}|} \\ \frac{G\left(\frac{1}{\alpha}\right)}{|\sqrt{N(\alpha)}|}&=e^{\frac{\pi i}{4}(\operatorname{sgn}\alpha-\operatorname{sgn}\alpha')}\frac{G\left(\frac{-\alpha}{4}\right)}{8}. \end{aligned} \tag{18}\]

Taking \Go{en-eq-311-16}{(16)} into account, we get from the last \(3\) equations
\[\EqKey{en-eq-323-19}\left(\frac{\lambda}{\alpha}\right)=e^{+\frac{\pi i}{4}(\operatorname{sgn}\lambda\alpha-\operatorname{sgn}\lambda'\alpha'-\operatorname{sgn}\alpha+\operatorname{sgn}\alpha')}\frac{G\left(-\frac{\alpha}{4\lambda}\right)}{8|\sqrt{N(\lambda)}|} \tag{19}\]
if \(\alpha\) is primary.

It follows further from \Go{en-eq-322-18}{(18)}, if we choose \(\alpha=\xi^{2}\), that
\[\frac{G\left(\frac{-\xi^{2}}{4\lambda}\right)}{8|\sqrt{N(\lambda)}|}=e^{\frac{\pi i}{4}(\operatorname{sgn}\lambda'-\operatorname{sgn}\lambda)}.\]

\NFolio{HE19}{278}On the other hand, by \Go{en-eq-292-11}{(11)} the Gauss sum in \Go{en-eq-323-19}{(19)} depends only on the residue class to which \(\alpha\) belongs \(\mkern-8mu\mo{4\mathfrak{l}_1}\), \(\mkern-8mu\mo{4\mathfrak{l}_2}\), \(\mkern-8mu\mo{4\mathfrak{l}_1\mathfrak{l}_2}\), or \(\mkern-8mu\mo{4}\), according as the exponents \(a_1\), \(a_2\) in \(\lambda\) are even or odd.

Thus \Go{en-eq-292-11}{(11)} and \Go{en-eq-323-19}{(19)} give the second supplementary law
\[\left(\frac{\lambda}{\alpha}\right)=(-1)^{\frac{\operatorname{sgn}\alpha-1}{2}\frac{\operatorname{sgn}\lambda-1}{2}+\frac{\operatorname{sgn}\alpha'-1}{2}\frac{\operatorname{sgn}\lambda'-1}{2}}\]
if
\[\alpha\equiv\xi^{2}\left\{\begin{aligned} &\mo{4}, & &a_1,a_2\text{ are even} \\ &\mo{4\mathfrak{l}_1}, & &a_1\text{ is odd, }a_2\text{ is even} \\ &\mo{4\mathfrak{l}_2}, & &a_1\text{ is even, }a_2\text{ is odd} \\ &\mo{4\mathfrak{l}_1\mathfrak{l}_2}, & &a_1,a_2\text{ are odd} \end{aligned}\right..\]

In closing, let me point out that each of our sums \(G\) is a single or double Gauss sum in \Sp{Weber}'s sense. His procedure for finding its value, combined with our equation \Go{en-eq-272-1}{(1)}, gives a relation between quadratic residue symbols in \(K\) and in the rational ground field. This yields an elementary, if somewhat laborious, new proof of the law of reciprocity in \(K\) that is independent of the theory of Gauss sums. The idea behind it is already found in \Sp{Dirichlet}\Fn{\emph{Dirichlet}, Recherches sur les formes quadratiques à coefficients et à indéterminées complexes\Qm{2}. Crelle's Journal vol. 24 = Werke vol. I. p. 535. (§ 6).}\Qt{2}{``Investigations on Quadratic Forms with Complex Coefficients and Indeterminates''}, who similarly deduces the law of reciprocity in \(K(\sqrt{-1})\) from that in \(K(1)\)\Fn{The proof indicated here has in the meantime been carried out, independently of me, in a paper by \emph{Welmin} that is just appearing, Crelle's Journal vol. 149 (1919) p. 147. (Added in proof).}.

\Right{\Sp{Göttingen}, March 21, 1919.}
\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. A new kind of zeta function II (1920)}
\Source{\emph{Math.\ Z.} 6 (1920), pp.~11--51}
\PaperTitle{\NFolio{HE20}{11}A New Kind of Zeta Function and Its Relations to the Distribution of the Prime Numbers.}
\Center{(Second Communication.)}
\Center{By}
\Center{E. Hecke in Hamburg.}
In a first communication with the same title in vol. 1 of this journal, I showed how, in any algebraic number field that contains infinitely many units, one can define infinitely many further zeta functions besides the familiar ones, all of which also admit a representation as a product. They yield new theorems on the distribution of the prime numbers in fields and in the corresponding forms of degree \(n\).

If the field under consideration is real along with all its conjugates, the zeta functions defined there essentially exhaust those of this kind. For other fields, however, such as imaginary quadratic fields, the principle on which that construction rests still needs to be generalized, as I already suggested in the introduction. This gives, for every field of degree \(n\), a family of zeta functions
\[\zeta(s;\lambda)=\sum_{\mathfrak{a}}\frac{\lambda(\mathfrak{a})}{N(\mathfrak{a})^{s}},\]
in which the coefficients \(\lambda(\mathfrak{a})\) are functions of the ideal \(\mathfrak{a}\) that depend on \(n-1\) integer parameters, not just on \(r=r_1+r_2-1\) parameters as in the earlier paper.

The theorems known so far on the distribution of prime ideals, or more generally of ideals or numbers in algebraic fields, considered only an ordering by increasing norm, hence a one-dimensional one, whereas the set of numbers in a field of degree \(n\), by its very origin, ought more properly to be distributed on an \(n\)-dimensional manifold. The \(\zeta(s;\lambda)\) now do indeed make this ``analytic theory of numbers in \(n\) dimensions'' possible. If one thinks of \Sp{Klein}'s definition of geometries, one can describe it quite literally as the theory of invariants \NFolio{HE20}{12}of an \(n\)-dimensional manifold with respect to an infinite discontinuous (\Sp{Abel}ian) group determined by the units of the field. Within this manifold, it is the discrete submanifold corresponding to the algebraic numbers of the field that interests us.

To indicate the character of the theorems this gives on the distribution of the prime numbers, let me give an example: Each of the forms \(x^{2}+y^{2}\) and \(x^{2}-2y^{2}\) represents infinitely many primes if the integer variables \(x\), \(y\) are restricted to an arbitrary angular region bounded by two rays from the origin. Moreover, the number of these primes below \(t\) is asymptotically proportional to the size of the angle, measured by a \Sp{Klein-Cayley} measure based on the form in question. Earlier I had not managed to prove this asymptotic law even for the indefinite form \(x^{2}-2y^{2}\); only now have I found a surprisingly simple proof (\Go{en-7-s7}{§ 7}), by giving the question a different turn.

In general the functions \(\lambda\) have two components, which occur separately in the quadratic fields. For principal ideals \((\alpha)\), that is, for numbers \(\alpha\) in the field, they are built as follows:

1. In the real quadratic field with fundamental unit \(\varepsilon\):
\[\lambda(\alpha)=\exp\left\{\frac{\pi i}{\log|\varepsilon|}\log\left|\frac{\alpha}{\alpha'}\right|\right\}\quad (\exp x=e^{x}).\]

2. In the imaginary quadratic field with discriminant \(-d\) (\(d>4\)):
\[\lambda(\alpha)=\left(\frac{\alpha}{|\alpha|}\right)^{2}.\]

Both functions depend only on the ideal \((\alpha)\), that is, they have the same value for associated numbers; and the product rule holds:
\[\lambda(\alpha\cdot\beta)=\lambda(\alpha)\cdot\lambda(\beta).\]

In \Go{en-7-s1}{§ 1} of this paper I give the most general form of the functions \(\lambda\) that satisfy two conditions. Once we have this starting point, the rest of the argument (setting up the \(\zeta(s;\lambda)\), their connection with the theta functions, the functional equation) almost takes care of itself. Actually carrying it out, to be sure, takes a fair amount of calculation. I have tried to make things a little clearer here by introducing a new method. Specifically, in \Go{en-7-s2}{§ 2}, \emph{the number field \(k\)} is \emph{extended to the domain of ideal numbers,} which is closed under multiplication and division and in which every ideal is principal. The possibility of making such an extension is probably familiar to every number theorist; still, \NFolio{HE20}{13}there has been no occasion to use it until now. Here there is one: the formulas and the way of expressing them become much simpler once we can represent every ideal by an actual algebraic number. What is distinctive about this investigation is precisely that ideals appear not as systems of numbers, as in \Sp{Dedekind}, but as actual numbers in their own right, which admittedly belong to fields of higher degree, but which in any case have a magnitude. With this in mind, I have called the functions \(\lambda(\mathfrak{a})\) the ``\emph{Größencharaktere}'' of \(\mathfrak{a}\) and dropped the less apt name ``characters with respect to the units'' from the first paper; \Go{en-7-s3}{§ 3} determines all \emph{Größencharaktere} for ideals. In \Go{en-7-s4}{§ 4} I give the theory, already treated several times, of residue class characters and of certain related sums analogous to \Sp{Gauss} sums. These theorems are simpler when ideal numbers are used, and so is \Go{en-7-s5}{§ 5}, in which I considerably generalize the fundamental transformation formula for theta functions that was the central point of the earlier investigations. Finally, \Go{en-7-s6}{§ 6} expresses the zeta functions in terms of theta functions and gives their functional equation. Let me also mention that \Go{en-7-s6}{§ 6} takes care of the analogous theorems for all the earlier zeta and L-functions, including those for the narrowest concept of equivalence, for which Mr. \Sp{Landau} carried out the calculation.

There is something new in \Go{en-7-s7}{§ 7}, where I combine the familiar methods with a theorem of H. \Sp{Weyl} on the uniform distribution of numbers \(\mkern-8mu\mon{1}\) to prove the theorem mentioned above on the asymptotic distribution of the prime numbers for an arbitrary field. The following sections then deal only with quadratic fields. \Go{en-7-s8}{Section 8} concerns the numbers represented by a binary linear form of the field or of the domain of ideal numbers, and the connection between these and quadratic forms; \Go{en-7-s9}{§ 9} specializes all the results to the imaginary quadratic field and definite forms, and \Go{en-7-s10}{§ 10} to the real quadratic field and indefinite forms.

\Head{\SecKey{7-s1}\HeadMark{7-h342}{§ 1. Größencharaktere of a Number mod f}§ 1.\NL \emph{Größencharaktere} of a Number \(\mkern-8mu\mon{\mathfrak{f}}\).}
Let \(\mathfrak{f}\) be a nonzero integral ideal of the field \(k\). By the general theory of units, the totality of the units of \(k\) that are
\[\text{totally positive and congruent to }1\mon{\mathfrak{f}}\]
can be expressed in terms of \(r=r_1+r_2-1\) ``fundamental units \(\mkern-8mu\mon{\mathfrak{f}}\)'' \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_r\) and, if necessary, a root of unity \(\xi\), in the form \NFolio{HE20}{14}\[\EqKey{en-eq-343-1}\eta=\xi^{a}\eta_1^{n_1}\eta_2^{n_2}\ldots\eta_r^{n_r},\tag{1}\]
where \(n_1\), \(\ldots\), \(n_r\) run through all rational integers and \(a\) through the numbers \(0\), \(1\), \(\ldots\), \(g-1\) (\(\xi^{g}=1\)). We call such a system \(\eta_1\), \(\ldots\), \(\eta_r\) a system of \emph{fundamental units \(\mkern-8mu\mon{\mathfrak{f}}\)}, and the numbers \Go{en-eq-343-1}{(1)} simply \emph{units \(\mkern-8mu\mon{\mathfrak{f}}\)}. Arbitrary units of \(k\) will always be denoted by \(\varepsilon\). Units \(\mkern-8mu\mon{1}\), then, are the totally positive units.

We now assign a variable \(x_p\) to each of the conjugate fields \(k^{(p)}\), subject to the restriction
\[\begin{aligned}x_p>0,&\quad (p=1,2,\ldots,r_1) \\ 0\neq x_{p+r_2}\text{ is the complex conjugate of }x_p.&\quad (p=r_1+1,\ldots,r_1+r_2)\end{aligned}.\]
(We denote the complex conjugate of a number \(x\) by \(\overline{x}\).) We now ask for the most general function \(F\) that is \emph{continuous} in these arguments and has the following two properties:
\[\begin{aligned}&\text{1.}\quad F(x_1,x_2,\ldots)F(y_1,y_2,\ldots)=F(x_1y_1,x_2y_2,\ldots), \\ &\text{2.}\quad F(\eta^{(1)}x_1,\eta^{(2)}x_2,\ldots)=F(x_1,x_2,\ldots)\quad\text{for every unit }\eta\mon{\mathfrak{f}}.\end{aligned}\]
If there is no unit \(\mkern-8mu\mon{\mathfrak{f}}\) other than 1, which can happen only in imaginary quadratic fields, the second requirement is vacuous.

As is well known, the most general continuous solution of 1. is
\[F=\prod_{p=1}^{r+1}|x_p|^{s_p}\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}\right)^{a_p},\]
where \(s_1\), \(s_2\), \(\ldots\), \(s_{r+1}\) are arbitrary real or complex numbers, and the \(a\) are rational integers. If we increase two exponents \(a_p\) whose indices correspond to complex conjugate fields by the same number \(c\), \(F\) stays unchanged. We now make the following unique choice of the \(a_p\):
\[\begin{gathered}a_p\geqq 0, \\ a_pa_{p+r_2}=0.\quad (p=r_1+1,\ldots,r_1+r_2)\end{gathered}.\]
That is, of two complex conjugate factors \(\frac{x_p}{|x_p|}\), only one ever occurs in \(F\), and it occurs with a positive integer exponent.

To satisfy requirement 2., we pass from the \(x\) to their logarithms and introduce the array \(e_p\), \(e_p^{(q)}\) formed using the units \(\eta_1\), \(\ldots\), \(\eta_r\) (as in \Go{en-7-s1}{§ 1} of the first communication), defined by the equations
\[\frac{e_q}{n}+\sum_{k=1}^{r}e_q^{(k)}\log|\eta_k^{(p)}|=\delta_{pq},\quad (p,q=1,2,\ldots,r+1)\]
\NFolio{HE20}{15}or, equivalently, by
\[\begin{gathered}\frac{1}{n}\sum_{q=1}^{r+1}e_q=1,\quad\sum_{q=1}^{r+1}e_q^{(p)}=0, \\ \sum_{q=1}^{r+1}e_q\log|\eta_p^{(q)}|=0,\quad (p=1,2,\ldots,r) \\ \sum_{p=1}^{r+1}e_p^{(q)}\log|\eta_k^{(p)}|=\delta_{kq}.\quad (k,q=1,2,\ldots,r)\end{gathered}.\]
If \(r_2>0\), however, we now also need the arguments of the \(\eta\). We set
\[\eta_k^{(p)}=|\eta_k^{(p)}|e^{i\vartheta_k^{(p)}}\quad (k=1,\ldots,r,\quad p=1,2,\ldots,n)\]
with the stipulations
\[\begin{aligned}&\vartheta_k^{(p)}=0\quad\text{for}\quad p=1,2,\ldots,r_1, \\ &\vartheta_k^{(p)}=-\vartheta_k^{(p+r_2)}\quad\text{for}\quad p=r_1+1,\ldots,r_1+r_2.\end{aligned}\]
We choose the multiples of \(2\pi\) still left undetermined in the \(\vartheta\) arbitrarily, but once and for all. Introducing
\[\begin{gathered}N(x)=x_1x_2\ldots x_n,\quad (N(x)>0) \\ c_q(x)=\sum_{p=1}^{r+1}e_p^{(q)}\log|x_p|\quad (q=1,\ldots,r)\end{gathered}\]
and changing the meaning of the \(s\) turns \(F\) into
\[F=N(x)^{s}\prod_{q=1}^{r}e^{s_qc_q(x)}\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}\right)^{a_p}.\]
Then for
\[F(\eta_kx)=F(x)\]
to hold, it is necessary and sufficient that
\[s_k+i\sum_{p=r_1+1}^{n}a_p\vartheta_k^{(p)}=2\pi im_k,\]
where \(m_k\) is a rational integer. If there is also a root of unity \(\xi\mon{\mathfrak{f}}\), then for
\[F(\xi x)=F(x)\]
to hold, the \(a\) must also satisfy a certain congruence
\[\EqKey{en-eq-346-2}\sum_{p=r_1+1}^{n}A_pa_p\equiv 0\ModB{\mon{g}},\tag{2}\]
\NFolio{HE20}{16}whose coefficients \(A\) are rational integers depending only on the field (and prime to \(g\), incidentally).

Thus the most general solution of 1. and 2. is
\[F(x)=N(x)^{s}\prod_{q=1}^{r}e^{2\pi im_qc_q(x)}\cdot\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}e^{-i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)}\right)^{a_p},\]
where
\[\EqKey{en-eq-347-2a}\left\{\begin{aligned}&s\text{ is an arbitrary complex number,} \\ &m_1,\ldots,m_r\text{ are arbitrary rational integers,} \\ &a_{r_1+1},\ldots,a_n\text{ are rational integers, }a_p\geqq 0,\quad a_pa_{p+r_2}=0, \\ &\text{and the }a\text{ (if }g>1\text{) must also satisfy congruence (2)}\end{aligned}\right..\tag{2a}\]

We consider in particular those of these functions that are independent of \(N(x)\), that is, those with \(s=0\). What distinguishes them is that they do not change when \(x_1\), \(x_2\), \(\ldots\), \(x_n\) are multiplied by the same positive factor. We call each such function
\[\lambda(x)=\prod_{q=1}^{r}e^{2\pi im_qc_q(x)}\prod_{p=r_1+1}^{n}\left(\frac{x_p}{|x_p|}e^{-i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)}\right)^{a_p}\tag{3}\]
satisfying conditions \Go{en-eq-346-2}{(2)} and \Go{en-eq-347-2a}{(2a)} a \emph{Größencharakter of \(x\mon{\mathfrak{f}}\).}

Under multiplication the \emph{Größencharaktere} \(\mkern-8mu\mon{\mathfrak{f}}\) clearly form an infinite \Sp{Abel}ian group with \(n-1\) basis elements
\[\lambda_1(x),\lambda_2(x),\ldots,\lambda_{n-1}(x),\]
which we may call \emph{basic characters} \(\mkern-8mu\mon{\mathfrak{f}}\). The values of these \(n-1\) functions, together with \(N(x)\), uniquely determine the arguments \(x_1\), \(\ldots\), \(x_n\) up to multiplication by a unit \(\mkern-8mu\mon{\mathfrak{f}}\). The theorem stated at the end of \Go{en-7-s1}{§ 1} of the first communication is correct in the form given there only for \(r_2=0\).

We now extend the definition of \(\lambda(x)\) to arguments for which the first \(x_1\), \(\ldots\), \(x_{r_1}\) are arbitrary complex numbers (but \(\neq 0\)), while the others are still complex conjugates in pairs, by setting
\[\lambda(x_1,\ldots,x_n)=\lambda(|x_1|,\ldots,|x_{r_1}|,x_{r_1+1},\ldots,x_n).\]
In what follows, in particular, we will use as arguments the \(n\) conjugates of a number \(\mu\) in \(k\). We write the corresponding function simply as \(\lambda(\mu)\). Thus
\[\begin{aligned}&\text{1.}\quad\lambda(\alpha)\cdot\lambda(\beta)=\lambda(\alpha\beta), \\ &\text{2.}\quad\lambda(\eta\alpha)=\lambda(\alpha), \\ &\text{3.}\quad|\lambda(\alpha)|=1\end{aligned}\]
for any two nonzero numbers \(\alpha\), \(\beta\) in \(k\).

\NFolio{HE20}{17}\Head{\SecKey{7-s2}\HeadMark{7-h351}{§ 2. Introduction of Ideal Numbers}§ 2.\NL Introduction of Ideal Numbers.}
To define the \emph{Größencharaktere} just introduced for \emph{ideals} as well, it is useful to extend the domain \(k\) to a domain of numbers in which all ideals are represented by numbers. That such an extension is possible is well known and rests essentially on the finiteness of the class number \(h\). Up to now, as far as I know, this possibility has rarely been used\Fn{See, for example, F. \Sp{Klein}, Zahlentheorie (lithographed lecture notes), Göttingen 1896/97, in connection with the theory of composition of quadratic forms.}; for our present purpose, however, using ideal numbers instead of ideals considerably simplifies the formulas.

We define a \emph{domain of ideal numbers for \(k\)}, to be denoted by \(\mathfrak{Z}\), by the following postulates:

1. If \(\alpha\) and \(\beta\) belong to \(\mathfrak{Z}\), so does \(\alpha\cdot\beta\),

2. For every ideal \(\mathfrak{a}\) of \(k\) there is a number \(\alpha\) in \(\mathfrak{Z}\) such that
\[\mathfrak{a}=(\alpha),\]
and conversely,

3. If \(\alpha\), \(\beta\) belong to \(\mathfrak{Z}\) and \((\alpha)=(\beta)\), then
\[\alpha=\varepsilon\beta,\]
where \(\varepsilon\) is a \emph{unit of \(k\)}.

We show that such a domain \(\mathfrak{Z}\) can always be constructed, and in only finitely many ways. For this purpose, consider the group of ideal classes in \(k\) (taking class in the usual broadest sense), express it in terms of a basis, and choose an ideal \(\mathfrak{b}_1\), \(\mathfrak{b}_2\), \(\ldots\), \(\mathfrak{b}_e\) from each basis class. Every (integral or fractional) ideal of \(k\) can therefore be written in the form
\[\mathfrak{a}=\varrho\mathfrak{b}_1^{a_1}\mathfrak{b}_2^{a_2}\ldots\mathfrak{b}_e^{a_e},\tag{4}\]
where \(\varrho\) is a number in \(k\), each of the rational integer exponents \(a_i\mon{h_i}\) is uniquely determined, and \(h_i\) is the smallest positive integer for which
\[\mathfrak{b}_i^{h_i}=(\beta_i)\]
is a principal ideal in \(k\), that is, \(\beta_i\) is a number in \(k\). Clearly the domain \(\mathfrak{Z}\) is uniquely determined once we know which numbers in \(\mathfrak{Z}\) represent the \(e\) ideals \(\mathfrak{b}_1\), \(\ldots\), \(\mathfrak{b}_e\). If, for example, \(\mathfrak{b}_i\) is to be represented by \(\hat{\beta}_i\), then we must have
\[\hat{\beta}_i^{h_i}=\varepsilon_i\beta_i,\]
\NFolio{HE20}{18}where \(\varepsilon_i\) is a unit in \(k\). There are therefore only finitely many choices for \(\hat{\beta}_i\) together with its set of associated numbers. Conversely, if we set
\[\EqKey{en-eq-357-5}\hat{\beta}_i=\sqrt[h_i]{\beta_i},\quad (i=1,2,\ldots,e),\tag{5}\]
with any choice of root, we clearly get a system of ideal numbers \(\mathfrak{Z}\) for \(k\) of the form
\[\varrho\hat{\beta}_1^{a_1}\hat{\beta}_2^{a_2}\cdots\hat{\beta}_e^{a_e},\]
where \(\varrho\) runs through all integers and fractions in \(k\), and the \(a_1\), \(\ldots\), \(a_e\) through all rational integers \(\mkern-8mu\mon{h_1}\), \(h_2\), \(\ldots\), \(h_e\), respectively.

The domain \(\mathfrak{Z}\) is a number group in the sense of H. \Sp{Weber} (a number ray in Mr. \Sp{Fueter}'s terminology), but differs from the number groups usually considered in that it contains the field \(k\).

Clearly \(\mathfrak{Z}\) can also be defined as a smallest domain containing \(k\) in which, besides multiplication and division, we can take greatest common divisors without restriction, with the proviso that all its units belong to \(k\).

When defining the \(\hat{\beta}_i\) by \Go{en-eq-357-5}{(5)}, we agree to define at the same time \(n\) conjugates
\[\hat{\beta}_i^{(p)}=\sqrt[h_i]{\beta_i^{(p)}},\quad (p=1,2,\ldots,n)\]
by choosing the roots of the conjugate numbers \(\beta_i^{(p)}\) arbitrarily but once and for all, so that
\[\hat{\beta}_i^{(p)}\text{ is the complex conjugate of }\hat{\beta}_i^{(q)}\]
if
\[k^{(p)}\text{ is the complex conjugate of }k^{(q)}.\]
A domain \(\mathfrak{Z}\) defined in this way and its conjugates \(\mathfrak{Z}^{(1)}\), \(\ldots\), \(\mathfrak{Z}^{(n)}\) are now taken as fixed for the rest of the investigation. The numbers it contains will be marked with a hat \(\hat{}\) above them.

The division of ideals into classes carries over at once to the domain \(\mathfrak{Z}\). The domain \(\mathfrak{Z}\) falls into \(h\) classes of numbers. The numbers in any one class are closed under addition and subtraction. The principal class consists of all numbers in \(k\). The numbers in a class have a basis, that is, there is a system \(\hat{\omega}_1\), \(\ldots\), \(\hat{\omega}_n\) of \(n\) integers in the class such that every integer in the class can be written in the form
\[x_1\hat{\omega}_1+\ldots+x_n\hat{\omega}_n\]
with rational integers \(x_1\), \(\ldots\), \(x_n\). The determinant of the \(\hat{\omega}\) \NFolio{HE20}{19}and their conjugates is (as an ideal) equal to the square root of the discriminant of the field. For each number \(\hat{\mu}\) we define
\[N(\hat{\mu})=\hat{\mu}^{(1)}\hat{\mu}^{(2)}\ldots\hat{\mu}^{(n)}.\]
The absolute value of \(N(\hat{\mu})\) is a rational number, and for integral \(\hat{\mu}\) it is a rational integer.

The congruence
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\hat{\varphi}}}\]
will mean that \(\hat{\alpha}\), \(\hat{\beta}\) belong to the same class and that \(\hat{\alpha}-\hat{\beta}\) is divisible by \(\hat{\varphi}\). The number of incongruent integers \(\mkern-8mu\mon{\hat{\varphi}}\) belonging to one and the same class is \(|N(\hat{\varphi})|\). The theorems on the solvability of one or several linear congruences also carry over to the domain \(\mathfrak{Z}\) without difficulty.

With the integral modulus \(\mathfrak{f}=(\hat{\varphi})\), we divide the integers of \(\mathfrak{Z}\) prime to \(\mathfrak{f}\) into classes:

a) \emph{Broader concept of class:} \(\hat{\alpha}\) and \(\hat{\beta}\) are in the same class \(\mkern-8mu\mon{\hat{\varphi}}\) if
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}}.\]
These classes form an \Sp{Abel}ian group of order \(h\varphi(\mathfrak{f})\), which we denote by \(\mathfrak{Z}(\mathfrak{f})\).

b) \emph{Narrower concept of class:} \(\hat{\alpha}\), \(\hat{\beta}\) are in the same class if
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\alpha}}{\hat{\beta}}\text{ is totally positive}.\]
These classes form an \Sp{Abel}ian group of order \(2^{r_1}h\varphi(\mathfrak{f})\), which we denote by \(\mathfrak{Z}_0(\mathfrak{f})\).

In the sense of group theory, each class has certain group characters within its group. If \(\hat{\alpha}\) is an integer prime to \(\mathfrak{f}\), let the group character of the class of \(\hat{\alpha}\) be denoted
\[\text{in case a) by }\chi(\hat{\alpha})\text{ and in case b) by }\chi_0(\hat{\alpha}).\]
Thus, if \(\hat{\alpha}\), \(\hat{\beta}\) are prime to \(\mathfrak{f}\),
\[\begin{gathered}\chi(\hat{\alpha})=\chi(\hat{\beta}),\text{ if }\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}}, \\ \chi_0(\hat{\alpha})=\chi_0(\hat{\beta}),\text{ if }\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\alpha}}{\hat{\beta}}\text{ is totally positive,} \\ \chi(\hat{\alpha})\chi(\hat{\beta})=\chi(\hat{\alpha}\hat{\beta});\quad\chi_0(\hat{\alpha})\chi_0(\hat{\beta})=\chi_0(\hat{\alpha}\hat{\beta}).\end{gathered}\]
As is well known, these equations completely define all possible group characters. Every \(\chi\) is a \(\chi_0\), but not conversely. We also set
\[\chi_0\left(\frac{\hat{\alpha}}{\hat{\beta}}\right)=\frac{\chi_0(\hat{\alpha})}{\chi_0(\hat{\beta})}.\]
\NFolio{HE20}{20}The \(\chi\) and \(\chi_0\) are related as follows. For numbers
\[\alpha\equiv 1\ModB{\mon{\mathfrak{f}}},\]
we have \(\chi_0(\alpha)^{2}=\chi_0(\alpha^{2})=1\), so \(\chi_0(\alpha)=\pm 1\). It follows that (still only for \(\alpha\equiv 1\ModB{\mon{\mathfrak{f}}}\))
\[\chi_0(\alpha)=(\operatorname{sgn}\alpha^{(1)})^{a_1}(\operatorname{sgn}\alpha^{(2)})^{a_2}\ldots(\operatorname{sgn}\alpha^{(r_1)})^{a_{r_1}},\]
where \(a_1\), \(\ldots\), \(a_{r_1}\) take the values 0 or 1. For real \(\alpha\), we use
\[\operatorname{sgn}\alpha=\frac{\alpha}{|\alpha|}.\]
Consequently
\[g(\hat{\alpha})=\chi_0(\hat{\alpha})\left(\frac{\hat{\alpha}^{(1)}}{|\hat{\alpha}^{(1)}|}\right)^{-a_1}\ldots\left(\frac{\hat{\alpha}^{(r_1)}}{|\hat{\alpha}^{(r_1)}|}\right)^{-a_{r_1}}\]
is a character of the group \(\mathfrak{Z}(\mathfrak{f})\), hence identical with some \(\chi(\hat{\alpha})\), since it satisfies the defining equations. Thus for every \(\chi_0(\hat{\alpha})\) there is a \(\chi(\hat{\alpha})\) such that
\[\EqKey{en-eq-366-6}\chi_0(\hat{\alpha})=v(\hat{\alpha})\chi(\hat{\alpha}),\tag{6}\]
where
\[\EqKey{en-eq-366-7}v(\hat{\alpha})=\left(\frac{\hat{\alpha}^{(1)}}{|\hat{\alpha}^{(1)}|}\right)^{a_1}\ldots\left(\frac{\hat{\alpha}^{(r_1)}}{|\hat{\alpha}^{(r_1)}|}\right)^{a_{r_1}}\quad (a_i=0\text{ or }1)\tag{7}\]
is a function of \(\hat{\alpha}\) that it is convenient to call the \emph{sign character} of \(\hat{\alpha}\). Clearly \(v^{2}(\hat{\alpha})\) is a character of \(\mathfrak{Z}(1)\) independent of \(\mathfrak{f}\). Thus when we decompose \(\overline{\chi}_0\), we get the same \(v\), but with \(\frac{\overline{\chi}}{v^{2}}\) in place of \(\chi\).

\Head{\SecKey{7-s3}\HeadMark{7-h367}{§ 3. Group Characters and Größencharaktere for Ideals}§ 3.\NL Group Characters and \emph{Größencharaktere} for Ideals.}
Just as we divided the \emph{numbers} of \(\mathfrak{Z}\) into classes for the modulus \(\mathfrak{f}\), we can divide the \emph{ideals} \((\hat{\alpha})\) of \(\mathfrak{Z}\mon{\mathfrak{f}}\) into classes:

a) \emph{Broader concept of class} for ideals \(\mkern-8mu\mon{\mathfrak{f}}\). Two integral ideals \((\hat{\alpha})\) and \((\hat{\beta})\) prime to \(\mathfrak{f}\) are called equivalent \(\mkern-8mu\mon{\mathfrak{f}}\) if there is a unit \(\varepsilon\) in \(k\) such that
\[\hat{\alpha}\equiv\varepsilon\hat{\beta}\ModB{\mon{\mathfrak{f}}}.\]
Equivalent ideals form a class \(\mkern-8mu\mon{\mathfrak{f}}\), and the system of these finitely many classes forms an \Sp{Abel}ian group \(\mathfrak{J}(\mathfrak{f})\) of order \(h(\mathfrak{f})\).

b) \emph{Narrower concept of class:} \((\hat{\alpha})\) and \((\hat{\beta})\) are called equivalent \(\mkern-8mu\mon{\mathfrak{f}}\) if for some unit \(\varepsilon\) in \(k\) we have
\[\hat{\alpha}\equiv\hat{\beta}\varepsilon\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\alpha}}{\varepsilon\hat{\beta}}\text{ is totally positive}.\]
\NFolio{HE20}{21}Let \(\mathfrak{J}_0(\mathfrak{f})\) denote the group of ideal classes so defined, and \(h_0(\mathfrak{f})\) its order. We denote the corresponding group characters by
\[\chi((\hat{\alpha}))\text{ and }\chi_0((\hat{\alpha})),\]
respectively, and call them \emph{class or group characters of} \((\hat{\alpha})\). Of course, each of these characters already occurs among the characters \(\chi(\hat{\alpha})\) or \(\chi_0(\hat{\alpha})\) named in \Go{en-7-s2}{§ 2}.

Alongside these familiar class characters of ideals we now have something new: the \emph{Größencharaktere} of ideals, which arise from the functions \(\lambda(\hat{\alpha})\). From a \emph{Größencharakter} of the number \(\hat{\alpha}\mon{\mathfrak{f}}\), \(\lambda(\hat{\alpha})\), we are to derive a \emph{Größencharakter} \(\lambda((\hat{\alpha}))\) of the ideal \((\hat{\alpha})\mon{\mathfrak{f}}\) by imposing the requirements
\[\begin{aligned}&\text{1)}\quad\lambda((\varepsilon\hat{\alpha}))=\lambda((\hat{\alpha}))\text{ for every unit }\varepsilon\text{ in }k, \\ &\text{2)}\quad\lambda((\hat{\alpha}))=\lambda(\hat{\alpha}),\text{ if }\hat{\alpha}\equiv 1\ModB{\mon{\mathfrak{f}}}\text{ and is totally positive,} \\ &\text{3)}\quad\lambda((\hat{\alpha}))\lambda((\hat{\beta}))=\lambda((\hat{\alpha}\hat{\beta}))\end{aligned}\]
for any integers \(\hat{\alpha}\), \(\hat{\beta}\) prime to \(\mathfrak{f}\).

We can see at once that such a \(\lambda((\hat{\alpha}))\) exists by expressing the group \(\mathfrak{J}_0(\mathfrak{f})\) in terms of a basis and arguing as in \Go{en-7-s2}{§ 2}. Along with \(\lambda((\hat{\alpha}))\),
\[\lambda((\hat{\alpha}))\chi_0((\hat{\alpha}))\]
also has properties 1 to 3, where \(\chi_0((\hat{\alpha}))\) is any class character of \(\mathfrak{J}_0(\mathfrak{f})\). Moreover, for every \(\lambda((\hat{\alpha}))\) there is a \(\chi_0(\hat{\alpha})\) such that
\[\lambda((\hat{\alpha}))=\lambda(\hat{\alpha})\chi_0(\hat{\alpha}).\]
For the quotient
\[\frac{\lambda((\hat{\alpha}))}{\lambda(\hat{\alpha})}=g(\hat{\alpha})\]
does satisfy the defining equations of a \(\chi_0\). By \Go{en-eq-366-6}{(6)}, this \(\chi_0\) determines a sign character \(v(\hat{\alpha})\) of the form \Go{en-eq-366-7}{(7)}, and hence certain \(r_1\) exponents \(a_1\), \(\ldots\), \(a_{r_1}\) (\(=0\) or 1).

Every \emph{Größencharakter} of the ideal \((\hat{\alpha})\mon{\mathfrak{f}}\) therefore has the form
\[\EqKey{en-eq-373-8}\lambda((\hat{\alpha}))=\lambda(\hat{\alpha})\chi(\hat{\alpha})v(\hat{\alpha})\tag{8}\]
and thus uniquely determines certain \(n\) nonnegative integers \(a_1\), \(\ldots\), \(a_n\), namely
\[a_1,a_2,\ldots,a_{r_1},\]
the exponents in \(v(\hat{\alpha})\) (0 or 1), and
\[a_{r_1+1},\ldots,a_n,\]
the exponents so denoted in \(\lambda(\hat{\alpha})\), half of which always \NFolio{HE20}{22}have the value zero. We call the system of these \(n\) numbers the \emph{system of exponents of} \(\lambda((\hat{\alpha}))\). The reciprocal function
\[\EqKey{en-eq-373-9}\overline{\lambda}((\hat{\alpha}))=\frac{1}{\lambda((\hat{\alpha}))}=\overline{\lambda}(\hat{\alpha})\frac{\overline{\chi}(\hat{\alpha})}{v^{2}(\hat{\alpha})}\cdot v(\hat{\alpha}) \tag{9}\]
is clearly also a \emph{Größencharakter} of the ideal \((\hat{\alpha})\) \(\mkern-8mu\mon{\mathfrak{f}}\). Let its system of exponents be \(a_1'\), \(\ldots\), \(a_n'\). Then clearly
\[\begin{aligned} a_p'&=a_p, & &(1\leqq p\leqq r_1) \\ a_{p+r_2}'&=a_p,\quad a_p'=a_{p+r_2}, & &(r_1+1\leqq p\leqq r_1+r_2). \end{aligned}\]
To distinguish the exceptional case in which \(\lambda(\hat{\alpha})\) is identically \(1\) with a short expression, we speak of a \emph{genuine Größencharakter} \(\lambda((\hat{\alpha}))\) if the associated \(\lambda(\hat{\alpha})\) is not identically \(1\).

\Head{\SecKey{7-s4}\HeadMark{7-h374}{§ 4. Primitive and Imprimitive Characters}§ 4.\NL Primitive and Imprimitive Characters.}
A character \(\chi(\hat{\alpha})\) of the group \(\mathfrak{Z}(\mathfrak{f})\) is called a \emph{primitive} character \(\mkern-8mu\mon{\mathfrak{f}}\) if it does not agree with a character of \(\mathfrak{Z}(\mathfrak{f}_1)\), where \(\mathfrak{f}_1\) is a divisor of \(\mathfrak{f}\). That is, there must be no proper divisor \(\mathfrak{f}_1\) of \(\mathfrak{f}\) such that
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_1}}\]
already implies
\[\chi(\hat{\alpha})=\chi(\hat{\beta}).\]

If, on the other hand, there is a proper divisor \(\mathfrak{f}_1\) of \(\mathfrak{f}\), that is, one different from \(\mathfrak{f}\), such that
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_1}}\]
implies
\[\chi(\hat{\alpha})=\chi(\hat{\beta}),\]
then \(\chi\) is called an \emph{imprimitive} character \(\mkern-8mu\mon{\mathfrak{f}}\). Such a character defines a character \(\chi'\) of \(\mathfrak{Z}(\mathfrak{f}_1)\) as follows: If \(\hat{\alpha}\) is prime to \(\mathfrak{f}_1\), choose a \(\hat{\beta}\) with
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_1}}\]
but with
\[(\hat{\beta},\mathfrak{f})=1.\]
We then set
\[\chi'(\hat{\alpha})=\chi(\hat{\beta}).\]
The function \(\chi'(\hat{\alpha})\) is evidently a character of \(\mathfrak{Z}(\mathfrak{f}_1)\). It is uniquely determined by \(\chi\). We call \(\chi'\) the character generated by \(\chi\) modulo \(\mathfrak{f}_1\).

If \(\chi\) generates a character modulo \(\mathfrak{f}_1\) and one modulo \(\mathfrak{f}_2\), it also generates one modulo \(\mathfrak{f}_3\), where \(\mathfrak{f}_3=(\mathfrak{f}_1,\mathfrak{f}_2)\).

\NFolio{HE20}{23}For if
\[\hat{\alpha}\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_3}}\]
and \(\hat{\alpha}\), \(\hat{\beta}\) are prime to \(\mathfrak{f}\), we can choose a number \(\hat{\mu}\) such that
\[\begin{aligned} \hat{\mu}&\equiv\hat{\alpha}\ModB{\mon{\mathfrak{f}_1}}, \\ \hat{\mu}&\equiv\hat{\beta}\ModB{\mon{\mathfrak{f}_2}}. \end{aligned}\]
Thus by hypothesis \(\chi(\hat{\mu})=\chi(\hat{\alpha})\) and \(\chi(\hat{\mu})=\chi(\hat{\beta})\), hence also
\[\chi(\hat{\alpha})=\chi(\hat{\beta}),\]
that is, \(\chi\) generates a character \(\mkern-8mu\mon{\mathfrak{f}_3}\).

It follows that if \(\chi\) is an imprimitive character modulo \(\mathfrak{f}\) and all the characters it generates are modulo \(\mathfrak{f}_1\), \(\mathfrak{f}_2\), \(\ldots\), then \(\chi\) generates a primitive character \(\chi'\) modulo a uniquely determined \(\mathfrak{f}'\), namely
\[\mathfrak{f}'=(\mathfrak{f}_1,\mathfrak{f}_2,\ldots).\]

By the preceding theorem, \(\chi\) certainly generates a character \(\chi'\) modulo \(\mathfrak{f}'\). If this were imprimitive modulo \(\mathfrak{f}'\), it would in turn generate a character modulo a proper divisor \(\mathfrak{f}_0'\) of \(\mathfrak{f}'\), and that character would already have to be generated by \(\chi\). By hypothesis, \(\mathfrak{f}'\) would then divide \(\mathfrak{f}_0'\), which it does not.

We now complete the definition of the \(\chi(\hat{\alpha})\) by setting
\[\chi(\hat{\alpha})=0\]
if \(\hat{\alpha}\) and \(\mathfrak{f}\) are not coprime.

Using the primitive characters, we now form certain sums over complete residue systems in a class of ideal numbers. These generalize the \Sp{Lagrange} resolvents.

Let
\[\mathfrak{f}=(\hat{\varphi}),\]
and let
\[\mathfrak{d}=(\hat{\delta})\]
be the different of the field \(k\). The numbers \(\hat{\varphi}\), \(\hat{\delta}\) are determined up to units and are to be chosen arbitrarily but once and for all. By \(S(\alpha)\) we mean the trace of the number \(\alpha\) in the field,
\[S(\alpha)=\sum_{p=1}^{n}\alpha^{(p)}.\]
By \Sp{Dedekind}'s theorem it is a rational integer if
\[\alpha\cdot\hat{\delta}\]
is integral. So if \(\hat{\varrho}\) is an integral ideal number in the class of \(\hat{\varphi}\hat{\delta}\), \NFolio{HE20}{24}\[e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}\]
is a number that depends only on the residue class to which \(\hat{\varrho}\) belongs \(\mkern-8mu\mon{\mathfrak{f}}\).

Let \(\hat{\nu}\) be any integral ideal number, and let \(\hat{\varrho}\) run through a complete system of numbers incongruent \(\mkern-8mu\mon{\mathfrak{f}}\) in a class \(\mathfrak{K}\) such that
\[\frac{\hat{\nu}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\]
is a number in the field. Thus \(\mathfrak{K}\) depends on \(\hat{\nu}\). Since \(\hat{\varphi}\), \(\hat{\delta}\) are fixed, the sum of \(N(\mathfrak{f})\) terms
\[G(\hat{\nu},\chi)=\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\nu}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)} \tag{10}\]
depends only on \(\hat{\nu}\), \(\chi\). It has the following properties:
\[\EqKey{en-eq-384-11}G(\hat{\nu}_1,\chi)=G(\hat{\nu}_2,\chi) \tag{11}\]
if
\[\hat{\nu}_1\equiv\hat{\nu}_2\ModB{\mon{\mathfrak{f}}}.\]
If
\[(\hat{\alpha},\mathfrak{f})=1,\]
then
\[\EqKey{en-eq-384-12}G(\hat{\alpha}\hat{\nu},\chi)=\overline{\chi}(\hat{\alpha})G(\hat{\nu},\chi). \tag{12}\]
Here \(\overline{\chi}\) is the complex conjugate, that is, the reciprocal value of \(\chi\); it too is a character of \(\mathfrak{Z}(\mathfrak{f})\).

Indeed,
\[\EqKey{en-eq-385-13}\chi(\hat{\alpha})G(\hat{\alpha}\hat{\nu},\chi)=\sum_{\hat{\varrho}}\chi(\hat{\alpha}\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\nu}\hat{\alpha}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}; \tag{13}\]
here \(\hat{\varrho}\) runs through the incongruent numbers for which
\[\frac{\hat{\nu}\hat{\alpha}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}=\text{a number in the field}.\]
Thus
\[\hat{\sigma}=\hat{\alpha}\hat{\varrho}\]
runs through a system of incongruent numbers for which
\[\frac{\hat{\nu}\hat{\sigma}}{\hat{\varphi}\hat{\delta}}=\text{a number in the field}.\]
So the sum on the right in \Go{en-eq-385-13}{(13)} really is \(G(\hat{\nu},\chi)\).

Now if \((\hat{\nu},\mathfrak{f})=1\), choose \(\hat{\alpha}\) from
\[\hat{\alpha}\hat{\nu}\equiv 1\ModB{\mon{\mathfrak{f}}}.\]
Hence
\[\chi(\hat{\alpha})\cdot\chi(\hat{\nu})=1,\]
\NFolio{HE20}{25}\[G(\hat{\nu},\chi)=\chi(\hat{\alpha})G(\hat{\alpha}\hat{\nu},\chi)=\overline{\chi}(\hat{\nu})G(1,\chi)=\overline{\chi}(\hat{\nu})C(\chi,\hat{\varphi}\hat{\delta}),\]
where
\[C(\chi,\hat{\varphi}\hat{\delta})=\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}\quad\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}=\text{a number in the field}\right)\]
depends only on \(\chi\), \(\hat{\varphi}\hat{\delta}\), and no longer on \(\hat{\nu}\).

But if \((\hat{\nu},\mathfrak{f})\neq 1\) and \(\chi\) is a primitive character \(\mkern-8mu\mon{\mathfrak{f}}\), then, as we will show,
\[G(\hat{\nu},\chi)=0.\]
Indeed, let
\[\EqKey{en-eq-387-14}(\hat{\nu},\mathfrak{f})=\mathfrak{f}_1\neq 1;\quad \hat{\alpha}\equiv 1\left(\mon{\frac{\mathfrak{f}}{\mathfrak{f}_1}}\right),\quad (\hat{\alpha},\mathfrak{f})=1. \tag{14}\]
Then
\[\hat{\alpha}\hat{\nu}\equiv\hat{\nu}\ModB{\mon{\mathfrak{f}}}, \tag{15}\]
and by \Go{en-eq-384-12}{(12)},
\[G(\hat{\alpha}\hat{\nu},\chi)=\overline{\chi}(\hat{\alpha})G(\hat{\nu},\chi),\]
while by \Go{en-eq-384-11}{(11)},
\[G(\hat{\alpha}\hat{\nu},\chi)=G(\hat{\nu},\chi).\]
Consequently
\[\EqKey{en-eq-387-16}G(\hat{\nu},\chi)(1-\chi(\hat{\alpha}))=0. \tag{16}\]
As \(\hat{\alpha}\) runs through all numbers satisfying condition \Go{en-eq-387-14}{(14)}, we must have \(\chi(\hat{\alpha})\neq 1\) at least once. Otherwise \(\chi\) would generate a character \(\mkern-8mu\mon{\frac{\mathfrak{f}}{\mathfrak{f}_1}}\), contrary to the assumption that \(\chi\) is a primitive character \(\mkern-8mu\mon{\mathfrak{f}}\). Thus in \Go{en-eq-387-16}{(16)} we have \(G(\hat{\nu},\chi)=0\).

\emph{For a primitive character \(\chi\)} \(\mkern-8mu\mon{\mathfrak{f}}\) \emph{we therefore have, for every integral \(\hat{\nu}\),}
\[\EqKey{en-eq-388-17}G(\hat{\nu},\chi)=\overline{\chi}(\hat{\nu})C(\chi,\hat{\varphi}\hat{\delta}). \tag{17}\]
If, further,
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu})\]
is a character of the ideal \((\hat{\mu})\), so that for every unit \(\varepsilon\) we have
\[\lambda(\varepsilon)\chi(\varepsilon)v(\varepsilon)=1,\]
it follows at once that
\[\EqKey{en-eq-388-18}\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})C(\chi,\hat{\varphi}\hat{\delta}) \tag{18}\]
depends only on \(\chi\) and the ideal \((\hat{\varphi})=\mathfrak{f}\), not on \(\hat{\varphi}\) itself.

The distinction between primitive and imprimitive characters \(\chi\) carries over to the \emph{Größencharaktere} \(\lambda\). Let
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu})\]
be a \emph{Größencharakter} \(\mkern-8mu\mon{\mathfrak{f}}\). The \(\chi\) appearing here is a character \NFolio{HE20}{26}\(\mkern-8mu\mon{\mathfrak{f}}\). If \(\chi\) is a primitive (or imprimitive) character \(\mkern-8mu\mon{\mathfrak{f}}\), we likewise call \(\lambda\) a character of that kind \(\mkern-8mu\mon{\mathfrak{f}}\).

Now let \(\chi\) be an imprimitive character \(\mkern-8mu\mon{\mathfrak{f}}\) but a primitive one \(\mkern-8mu\mon{\mathfrak{f}_1}\), where \(\mathfrak{f}_1\) then divides \(\mathfrak{f}\). Then \(\lambda\) is already a \emph{Größencharakter} \(\mkern-8mu\mon{\mathfrak{f}_1}\). For if \(\eta\) is any unit \(\mkern-8mu\mon{\mathfrak{f}_1}\) (\Go{en-7-s1}{§ 1}), then
\[\begin{aligned} v(\eta)&=1, \\ \chi(\eta)&=1, \end{aligned}\]
and hence
\[1=\lambda((1))=\lambda(\eta).\]
Thus \(\lambda(x)\) has the property
\[\lambda(\eta x)=\lambda(x)\]
for every unit \(\eta\) \(\mkern-8mu\mon{\mathfrak{f}_1}\) and is therefore, by \Go{en-7-s1}{§ 1}, a \emph{Größencharakter} \(\mkern-8mu\mon{\mathfrak{f}_1}\). So there is a primitive \emph{Größencharakter} \(\lambda_1((\hat{\mu}))\) \(\mkern-8mu\mon{\mathfrak{f}_1}\) such that
\[\lambda_1((\hat{\mu}))=\lambda((\hat{\mu}))\]
for all \(\hat{\mu}\) prime to \(\mathfrak{f}\).

\Head{\SecKey{7-s5}\HeadMark{7-h391}{§ 5. A Theta Formula}§ 5.\NL A Theta Formula.}
I will now considerably generalize a theta formula I proved earlier and use ideal numbers to put it in a simpler form. In the place cited I proved the following formula:
\[\EqKey{en-eq-392-19}\left\{\begin{aligned} &\sum_{\mu}\exp\left\{-\pi\sum_{p=1}^{n}|\mu^{(p)}+u^{(p)}|^{2}t_p\right\} \\ &=\frac{1}{\sqrt{dN^{2}(\mathfrak{a})t_1t_2\ldots t_n}}\sum_{\nu}\exp\left\{-\pi\sum_{p=1}^{n}|\nu^{(p)}|^{2}\frac{1}{t_p}+2\pi i\sum_{p=1}^{n}\nu^{(p)}u^{(p)}\right\}. \end{aligned}\right. \tag{19}\]
The notation is as follows:
\[\begin{aligned} &t_1,t_2,\ldots,t_n>0,\quad t_{p+r_2}=t_p,\quad (p=r_1+1,\ldots,r_1+r_2) \\ &d\text{ is the absolute value of the discriminant of the field,} \\ &\mu\text{ runs through all numbers in the ideal }\mathfrak{a}, \\ &\nu\text{ runs through those in the ideal }\frac{1}{\mathfrak{a}\mathfrak{d}}, \\ &u^{(p)}=\sum_{q=1}^{n}\alpha_q^{(p)}x_q, \\ &x_1,\ldots,x_n\text{ are real variables,} \\ &\alpha_1,\alpha_2,\ldots,\alpha_n\text{ are a basis of }\mathfrak{a}. \end{aligned}\]
\NFolio{HE20}{27}If we write
\[\EqKey{en-eq-392-20}\sum_{p=1}^{r_1}(\mu^{(p)}+u^{(p)})^{2}t_p+2\sum_{p=r_1+1}^{r_1+r_2}(\mu^{(p)}+u^{(p)})(u^{(p+r_2)}+\mu^{(p+r_2)})t_p \tag{20}\]
in place of
\[\sum_{p=1}^{n}|\mu^{(p)}+u^{(p)}|^{2}t_p,\]
the corresponding formula, as an analytic formula, of course holds for arbitrary complex values of the independent variables \(u^{(1)}\), \(u^{(2)}\), \(\ldots\), \(u^{(n)}\).

Now, taking \(\varrho\) to be an arbitrary number in the field, we put in \Go{en-eq-392-19}{(19)}
\[u^{(p)}=v_p+\varrho^{(p)},\quad (p=1,2,\ldots,n),\]
where the \(v\) are again new variables, and get in place of \Go{en-eq-392-20}{(20)}
\[\EqKey{en-eq-393-21}\sum_{p=1}^{n}|\mu^{(p)}+\varrho^{(p)}|^{2}t_p+2\sum_{p=1}^{n}v_pt_p(\overline{\mu}^{(p)}+\overline{\varrho}^{(p)})+\sum_{p=1}^{r_1}v_p^{2}t_p+2\sum_{p=r_1+1}^{r_1+r_2}v_pv_{p+r_2}t_p. \tag{21}\]
Then, as before, let
\[a_1,a_2,\ldots,a_n\]
stand for the system of exponents of a \emph{Größencharakter} \(\lambda((\hat{\mu}))\) \(\mkern-8mu\mon{\mathfrak{f}}\), and let
\[a_1',a_2',\ldots,a_n'\]
stand for that of its reciprocal \(\overline{\lambda}((\hat{\mu}))\). The \(a\), \(a'\) are nonnegative integers. We now specialize the \(v\) in \Go{en-eq-393-21}{(21)} by setting
\[v_p=0,\quad\text{if}\quad a_p'=0.\]
This removes the last term in the exponent in any case. We then differentiate the formula that results from \Go{en-eq-392-19}{(19)}
\[a_1',\ a_2',\ \ldots,\ a_n'\text{ times}\]
with respect to \(v_1\), \(v_2\), \(\ldots\), \(v_n\), respectively, and afterwards set all \(v_p=0\).

This gives
\[\EqKey{en-eq-394-22}\left\{\begin{aligned} &\prod_{p=1}^{n}(-2\pi t_p)^{a_p'}\sum_{\mu}\prod_{p=1}^{n}(\overline{\mu}^{(p)}+\overline{\varrho}^{(p)})^{a_p'}\exp\{-\pi\sum_{p=1}^{n}|\mu^{(p)}+\varrho^{(p)}|^{2}t_p\} \\ &=\frac{\prod\limits_{p=1}^{n}(2\pi i)^{a_p'}}{\sqrt{dN^{2}(\mathfrak{a})t_1\ldots t_n}}\sum_{\nu}\prod_{p=1}^{n}(\nu^{(p)})^{a_p'}\exp\{-\pi\sum_{p=1}^{n}|\nu^{(p)}|^{2}\frac{1}{t_p}+2\pi iS(\nu\varrho)\}. \end{aligned}\right. \tag{22}\]
On the left we can also make the replacements
\[\begin{aligned} \prod_{p=1}^{n}(-2\pi t_p)^{a_p'}&=\prod_{p=1}^{n}(-2\pi t_p)^{a_p}, \\ \prod_{p=1}^{n}(\overline{\mu}^{(p)}+\overline{\varrho}^{(p)})^{a_p'}&=\prod_{p=1}^{n}(\mu^{(p)}+\varrho^{(p)})^{a_p}. \end{aligned}\]
\NFolio{HE20}{28}Finally, let us recast this equation using the ideal numbers of \(\mathfrak{Z}\). As in \Go{en-7-s4}{§ 4}, let
\[\mathfrak{f}=(\hat{\varphi}),\quad\mathfrak{d}=(\hat{\delta}),\quad\mathfrak{a}=(\hat{\alpha}),\]
so that
\[|N(\hat{\varphi})|=N(\mathfrak{f}),\quad|N(\hat{\delta})|=N(\mathfrak{d})=d,\quad|N(\hat{\alpha})|=N(\mathfrak{a}).\]
We also take
\[\varrho=\frac{\hat{\varrho}\hat{\alpha}}{\hat{\varphi}},\]
where the integer \(\hat{\varrho}\) belongs to the class of \(\frac{\hat{\varphi}}{\hat{\alpha}}\), and set
\[\mu+\varrho=\frac{\hat{\mu}\hat{\alpha}}{\hat{\varphi}},\quad\nu=\frac{\hat{\nu}}{\hat{\alpha}\hat{\delta}}.\]
Then \(\hat{\mu}\) runs through all integers in the class of \(\frac{\hat{\varphi}}{\hat{\alpha}}\) that are \(\equiv\hat{\varrho}\ModB{\mon{\mathfrak{f}}}\), and \(\hat{\nu}\) through all integers in the class of \(\hat{\alpha}\hat{\delta}\).

Finally we use
\[\frac{t_p}{|\hat{\alpha}^{(p)}|^{2}}\left|\frac{\hat{\varphi}^{(p)}}{\hat{\delta}^{(p)}}\right|\text{ in place of }t_p\quad(p=1,2,\ldots,n).\]
Equation \Go{en-eq-394-22}{(22)} then becomes
\[\EqKey{en-eq-395-23}\left\{\begin{aligned} &v^{2}(\hat{\alpha}\hat{\delta})\prod_{p=1}^{n}\left(\frac{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}\right)^{-a_p}\sum_{\hat{\mu}\equiv\hat{\varrho}(\mathfrak{f})}\prod_{p=1}^{n}(\hat{\mu}^{(p)})^{a_p}\exp\{-\pi\sum_{p=1}^{n}\frac{|\hat{\mu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}t_p\} \\ &=\frac{(-i)^{\Sigma a_p}}{\sqrt{N(\mathfrak{f})}}\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p}\sum_{\hat{\nu}}\prod_{p=1}^{n}(\hat{\nu}^{(p)})^{a_p'}\exp\left\{-\pi\sum_{p=1}^{n}\frac{|\hat{\nu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}\frac{1}{t_p}+2\pi iS\left(\frac{\hat{\nu}\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)\right\}. \end{aligned}\right. \tag{23}\]
From this we can now deduce the theta formula we set out to find. Let \(\lambda((\hat{\mu}))\) be a \emph{primitive Größencharakter} \(\mkern-8mu\mon{\hat{\varphi}}\), with its uniquely associated \(\chi\), \(v\) as in \Go{en-7-s3}{§ 3}:
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu}).\]
Let \(a_1\), \(a_2\), \(\ldots\), \(a_n\) be the corresponding exponents as in \Go{en-7-s3}{§ 3}. By \Go{en-eq-373-9}{(9)} the reciprocal character decomposes as
\[\overline{\lambda}((\hat{\mu}))=\overline{\lambda}(\hat{\mu})\frac{\overline{\chi}(\hat{\mu})}{v^{2}(\hat{\mu})}\cdot v(\hat{\mu}).\]
Set
\[\EqKey{en-eq-395-24}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})=\sum_{\hat{\mu}\text{ in }\mathfrak{K}}\chi(\hat{\mu})\prod_{p=1}^{n}\left(\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\right)^{a_p}\exp\{-\pi\sum_{p=1}^{n}\frac{|\hat{\mu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}t_p\}. \tag{24}\]
Here \(\hat{\mu}\) is to run through all integers of the class \(\mathfrak{K}\) of \(\mathfrak{Z}(1)\). If we multiply \Go{en-eq-395-23}{(23)} by \(\chi(\hat{\varrho})=\chi(\hat{\mu})\) and sum over all incongruent numbers \(\hat{\varrho}\) of \(\mathfrak{K}\), apply equation \Go{en-eq-388-17}{(17)} on the right, and recall that for every number \(\nu\) in the field, \NFolio{HE20}{29}\[\begin{aligned} &v^{2}(\nu)=1, \\ &\text{and hence }v^{2}(\hat{\nu})=v^{2}(\hat{\alpha}\hat{\delta})\text{ for every }\hat{\nu}\text{ on the right-hand side} \end{aligned},\]
we get
\[\EqKey{en-eq-395-25}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})=H(\lambda,\hat{\varphi}\hat{\delta})\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p}\vartheta\left(\frac{1}{t};\mathfrak{K}',\overline{\lambda},\hat{\varphi}\hat{\delta}\right). \tag{25}\]
Here
\[\mathfrak{K}\mathfrak{K}'\text{ is the class of }\hat{\varphi}\hat{\delta},\]
and
\[H(\lambda,\hat{\varphi}\hat{\delta})=(-i)^{\Sigma a_p}\frac{C(\chi,\hat{\varphi}\hat{\delta})}{\sqrt{N(\mathfrak{f})}}\prod_{p=1}^{n}\left(\frac{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}\right)^{a_p}.\]
Taking into account that by \Go{en-7-s1}{§§ 1} and \Go{en-7-s3}{3} we have
\[\prod_{p=1}^{n}\left(\frac{\hat{\alpha}^{(p)}}{|\hat{\alpha}^{(p)}|}\right)^{a_p}=\frac{\lambda(\hat{\alpha})}{\lambda(|\hat{\alpha}|)}\frac{v(\hat{\alpha})}{v(|\hat{\alpha}|)},\]
we get
\[H(\lambda,\hat{\varphi}\hat{\delta})=(-i)^{\Sigma a_p}\frac{\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})C(\chi,\hat{\varphi}\hat{\delta})}{\lambda(|\hat{\varphi}\hat{\delta}|)\sqrt{N(\mathfrak{f})}},\]
and by \Go{en-eq-388-18}{(18)} the product
\[W(\lambda)=(-i)^{\Sigma a_p}\frac{\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})}{\sqrt{N(\mathfrak{f})}}\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}\]
depends only on \(\lambda\), not on \(\lambda\) and \(\hat{\varphi}\hat{\delta}\). Formula \Go{en-eq-395-25}{(25)} therefore becomes
\[\EqKey{en-eq-395-26}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})=\frac{W(\lambda)}{\lambda(|\hat{\varphi}\hat{\delta}|)}\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p}\vartheta\left(\frac{1}{t};\mathfrak{K}',\overline{\lambda},\hat{\varphi}\hat{\delta}\right). \tag{26}\]
It can be shown that none of these functions \(\vartheta\) is identically zero in \(t\). So \(W(\lambda)\neq 0\) and
\[\EqKey{en-eq-395-27}W(\lambda)W(\overline{\lambda})=1. \tag{27}\]
On the other hand, the complex conjugate of \(W(\lambda)\) is
\[\begin{aligned} \overline{W(\lambda)}&=(-i)^{-\Sigma a_p}\frac{\overline{\lambda}(\hat{\varphi}\hat{\delta})\overline{v}(\hat{\varphi}\hat{\delta})}{\sqrt{N(\mathfrak{f})}}\sum_{\hat{\varrho}}\overline{\chi}(\hat{\varrho})e^{-2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)} \\ &=\chi(-1)(-1)^{\Sigma a_p}W(\overline{\lambda})=\lambda(-1)\chi(-1)v(-1)W(\overline{\lambda})=W(\overline{\lambda}). \end{aligned}\]
It therefore follows from \Go{en-eq-395-27}{(27)} that
\[\EqKey{en-eq-395-28}|W(\lambda)|=1. \tag{28}\]
Later we will derive equation \Go{en-eq-395-27}{(27)}, and hence \Go{en-eq-395-28}{(28)}, from the nonvanishing of the functions \(\zeta(s;\lambda)\), without using the fact that the \(\vartheta\) series are not identically zero.

\NFolio{HE20}{30}From \Go{en-eq-395-26}{(26)} and its complex conjugate it also follows that the series of absolute values, as the \(t\) tend to zero, is
\[<M\prod_{p=1}^{n}t_p^{-\frac{1}{2}-a_p},\]
where \(M\) is independent of the \(t\).

\Head{\SecKey{7-s6}\HeadMark{7-h397}{§ 6. Zeta Functions with Größencharaktere and Their Functional Equation}§ 6.\NL Zeta Functions with \emph{Größencharaktere} and Their Functional Equation.}
Let \(\lambda((\hat{\alpha}))\) be a \emph{Größencharakter} of the ideal \((\hat{\alpha})\) \(\mkern-8mu\mon{\mathfrak{f}}\). The series
\[\zeta(s,\lambda)=\sum_{\hat{\alpha}}\frac{\lambda((\hat{\alpha}))}{|N(\hat{\alpha})|^{s}}, \tag{29}\]
summed over all nonassociate integral ideal numbers \(\hat{\alpha}\), defines an analytic function of \(s\) when the real part of the complex variable satisfies \(s>1\). By the multiplication rule for \(\lambda\), it also admits the product representation
\[\zeta(s,\lambda)=\prod_{\hat{\pi}}\frac{1}{1-\lambda((\hat{\pi}))|N(\hat{\pi})|^{-s}}, \tag{30}\]
where \((\hat{\pi})\) runs through all distinct prime ideals in \(\mathfrak{Z}\).

If \(\lambda\) is an imprimitive character modulo \(\mathfrak{f}\), then by \Go{en-7-s4}{§ 4} \(\lambda\) induces a primitive character \(\lambda'\) modulo a divisor \(\mathfrak{f}_1\) of \(\mathfrak{f}\). The characters \(\lambda\) and \(\lambda'\) differ only on ideals that are prime to \(\mathfrak{f}_1\) but not to \(\mathfrak{f}\). Obviously,
\[\zeta(s,\lambda)=\zeta(s,\lambda')\prod_{(\hat{\pi})/\mathfrak{f}}(1-\lambda'((\hat{\pi}))|N(\hat{\pi})|^{-s}), \tag{31}\]
where the product runs over the finitely many prime factors \((\hat{\pi})\) of \(\mathfrak{f}\).

We therefore restrict ourselves in what follows to \emph{primitive} characters \(\lambda\). We now want to continue the corresponding \(\zeta(s,\lambda)\) to the whole complex \(s\)-plane and establish their functional equation.

First, by \Go{en-eq-373-8}{(8)},
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu}),\]
and by \Go{en-7-s1}{§ 1},
\[\EqKey{en-eq-401-32}\left\{\begin{aligned} \lambda(y)v(y)&=\prod_{p=1}^{r+1}|y_p|^{\sum\limits_{q=1}^{r}e_p^{(q)}(2\pi im_q-i\sum\limits_{k=r_1+1}^{n}a_k\vartheta_q^{(k)})}\prod_{p=1}^{n}\left(\frac{y_p}{|y_p|}\right)^{a_p}, \\ \frac{\lambda(y)v(y)}{|N(y)|^{s}}&=\prod_{p=1}^{n}(y_p)^{a_p}\prod_{p=1}^{r+1}|y_p|^{-z_p}, \end{aligned}\right. \tag{32}\]
\NFolio{HE20}{31}where
\[z_p=e_p\left(s+\frac{a_p+a_p'}{2}\right)-\sum_{q=1}^{r}e_p^{(q)}(2\pi im_q-i\sum_{k=1}^{n}a_k\vartheta_q^{(k)}).\]
To recast the second product in \Go{en-eq-401-32}{(32)}, we use the formula
\[\Gamma\left(\frac{z_p}{2}\right)|y_p|^{-z_p}=\int\limits_{0}^{\infty}e^{-t_p|y_p|^{2}}t_p^{\frac{z_p}{2}-1}dt_p.\]
This gives
\[\EqKey{en-eq-401-33}\prod_{p=1}^{r+1}\Gamma\left(\frac{z_p}{2}\right)|y_p|^{-z_p}=\underset{0}{\overset{\infty}{\int\ldots\int}}e^{-\sum\limits_{p=1}^{r+1}|y_p|^{2}t_p}\prod_{p=1}^{r+1}t_p^{\frac{z_p}{2}}\frac{dt_1\ldots dt_{r+1}}{t_1\ldots t_{r+1}}. \tag{33}\]
In this \((r+1)\)-fold integral we introduce new variables \(u\), \(x_1\), \(\ldots\), \(x_r\) by the equations
\[t_p=ue^{2\sum\limits_{q=1}^{r}x_q\log|\eta_q^{(p)}|},\quad(p=1,\ldots,r+1), \tag{34}\]
where the \(\eta\) denote, as before, a system of fundamental units \(\mkern-8mu\mon{\mathfrak{f}}\). The Jacobian determinant of the \(t\) with respect to \(u\), \(x\) is
\[\frac{t_1\cdot t_2\ldots t_{r+1}}{u}2^{r_1-1}nR(\mathfrak{f}),\]
where \(R(\mathfrak{f})\) is the regulator of the units \(\eta\). Furthermore,
\[\prod_{p=1}^{r+1}t_p^{\frac{z_p}{2}}=u^{\frac{1}{2}\sum\limits_{p=1}^{r+1}z_p}\exp\left\{\sum_{q=1}^{r}x_q\sum_{p=1}^{r+1}z_p\log|\eta_q^{(p)}|\right\}.\]
By the relation between the system \(e_p^{(q)}\) and \(\log|\eta_q^{(p)}|\) given in \Go{en-7-s1}{§ 1}, we have
\[\begin{aligned} &\exp\left\{\sum_{q=1}^{r}x_q\sum_{p=1}^{r+1}z_p\log|\eta_q^{(p)}|\right\} \\ &=\exp\left\{\sum_{q=1}^{r}x_q[-2\pi im_q+\sum_{p=1}^{n}a_p(\log|\eta_q^{(p)}|+i\vartheta_q^{(p)})]\right\} \end{aligned}\]
and
\[u^{\frac{1}{2}\sum\limits_{p=1}^{r+1}z_p}=u^{\frac{ns}{2}+\frac{1}{2}\sum\limits_{p=1}^{n}a_p}.\]
Thus for an individual term of our \(\zeta\) series we find, on substituting
\[y_p=\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\sqrt{e_p\pi}\quad(p=1,\ldots,n) \tag{35}\]
in \Go{en-eq-401-33}{(33)}, \NFolio{HE20}{32}\[\EqKey{en-eq-401-36}\left\{\begin{aligned} \prod_{p=1}^{n}y_p^{a_p}\prod_{p=1}^{r+1}|y_p|^{-z_p}&=\prod_{p=1}^{n}|\sqrt{e_p\pi}|^{a_p}\prod_{p=1}^{r+1}|\sqrt{e_p\pi}|^{-z_p}\cdot\frac{\lambda\left(\frac{\hat{\mu}}{|\sqrt{\hat{\varphi}\hat{\delta}}|}\right)v\left(\frac{\hat{\mu}}{|\sqrt{\hat{\varphi}\hat{\delta}}|}\right)}{\left|N\left(\frac{\hat{\mu}}{|\sqrt{\hat{\varphi}\hat{\delta}}|}\right)\right|^{s}} \\ &=\gamma(\lambda)A^{s}\frac{\lambda(\hat{\mu})v(\hat{\mu})}{|N(\hat{\mu})|^{s}}\cdot\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|) \end{aligned}\right., \tag{36}\]
with
\[\begin{aligned} \gamma(\lambda)&=\prod_{p=1}^{r+1}|\sqrt{e_p}|^{\sum\limits_{q=1}^{r}e_p^{(q)}(2\pi im_q-i\sum\limits_{k=1}^{n}a_k\vartheta_q^{(k)})}, \\ A&=\left|\sqrt{\frac{dN(\mathfrak{f})}{\pi^{n}}}\right|2^{-r_2}. \end{aligned}\]
Finally, let
\[\Gamma(s,\lambda)=\prod_{p=1}^{r+1}\Gamma\left(\frac{z_p}{2}\right)=\prod_{p=1}^{r+1}\Gamma\left[\frac{e_p}{2}\left(s+\frac{a_p+a_p'}{2}\right)-\sum_{q=1}^{r}e_p^{(q)}(\pi im_q-\frac{i}{2}\sum_{k=1}^{n}a_k\vartheta_q^{(k)})\right].\]
From \Go{en-eq-401-32}{(32)}, \Go{en-eq-401-33}{(33)}, and \Go{en-eq-401-36}{(36)} it follows that
\[\begin{aligned} &\Gamma(s,\lambda)\gamma(\lambda)A^{s}\frac{\lambda(\hat{\mu})v(\hat{\mu})}{|N(\hat{\mu})|^{s}}\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|)=\prod_{p=1}^{n}\left(\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\right)^{a_p}\prod_{p=1}^{r+1}|y_p|^{-z_p}\cdot\Gamma(s,\lambda)= \\ &=2^{r_1-1}nR(\mathfrak{f})\int\limits_{u=0}^{\infty}\underset{x_q=-\infty}{\overset{+\infty}{\int\ldots\int}}F(u,\hat{\mu},x_1,\ldots,x_r)u^{\frac{ns}{2}+\frac{1}{2}\sum\limits_{p=1}^{n}a_p}\frac{du}{u}dX \end{aligned},\]
with
\[dX=dx_1dx_2\ldots dx_r\]
and
\[\begin{aligned} &F(u,\hat{\mu},x_1,\ldots,x_r) \\ &=\prod_{p=1}^{n}\left(\frac{\hat{\mu}^{(p)}}{|\sqrt{\hat{\varphi}^{(p)}\hat{\delta}^{(p)}}|}\right)^{a_p}\cdot\exp\{-\pi\sum_{p=1}^{n}t_p\frac{|\hat{\mu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}-\sum_{q=1}^{r}x_q[2\pi im_q-\sum_{p=1}^{n}a_p(\log|\eta_q^{(p)}|+i\vartheta_q^{(p)})]\} \end{aligned}.\]
This function has the property
\[F(u,\hat{\mu},x_1,\ldots,x_l+1,x_{l+1},\ldots,x_r)=F(u,\eta_l\hat{\mu},x_1,\ldots,x_r),\quad(l=1,\ldots,r), \tag{37}\]
and when \(\xi\) is any of the \(w(\mathfrak{f})\) roots of unity \(\mkern-8mu\mon{\mathfrak{f}}\), it has the further property, by \Go{en-eq-346-2}{(2)}, that
\[F(u,\xi\hat{\mu},x_1,\ldots,x_r)=F(u,\hat{\mu},x_1,\ldots,x_r). \tag{38}\]
Thus, as \(\eta\) runs through all units \(\mkern-8mu\mon{\mathfrak{f}}\), we have
\[\begin{aligned} \underset{x_q=-\infty}{\overset{+\infty}{\int\ldots\int}}FdX&=\frac{1}{w(\mathfrak{f})}\sum_{\eta}\underset{-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}F(\eta\hat{\mu},x_1,\ldots,x_r)dX \\ &=\frac{1}{w(\mathfrak{f})}\underset{-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\sum_{\eta}F(\eta\hat{\mu},x_1,\ldots,x_r)dX, \end{aligned}\]
\NFolio{HE20}{33}since the series, as part of the theta series, converges uniformly in \(x\) for \(u>0\) in the region \(|x_q|\leqq\frac{1}{2}\). Finally, suppose that
\[\varepsilon_i\quad(i=1,2,\ldots,e(\mathfrak{f}))\]
is a system of units of the field such that
\[\varepsilon_i\eta,\quad(i=1,2,\ldots,e(\mathfrak{f})),\]
as \(\eta\) runs through all units \(\mkern-8mu\mon{\mathfrak{f}}\), represents each unit of the field exactly once. Then
\[\frac{\lambda(\hat{\mu})v(\hat{\mu})\chi(\hat{\mu})}{|N(\hat{\mu})|^{s}}=\frac{1}{e(\mathfrak{f})}\sum_{i=1}^{e(\mathfrak{f})}\frac{\lambda(\varepsilon_i\hat{\mu})v(\varepsilon_i\hat{\mu})\chi(\varepsilon_i\hat{\mu})}{|N(\varepsilon_i\hat{\mu})|^{s}},\]
and consequently
\[\begin{aligned} &\gamma(\lambda)\Gamma(s,\lambda)A^{s}\frac{\lambda((\hat{\mu}))}{|N(\hat{\mu})|^{s}}\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|) \\ &=\frac{2^{r_1-1}nR(\mathfrak{f})}{w(\mathfrak{f})e(\mathfrak{f})}\int\limits_{u=0}^{\infty}\underset{x_q=-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\sum_{\varepsilon}F(\varepsilon\hat{\mu},x_1,\ldots,x_r)u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\chi(\varepsilon\hat{\mu})\frac{du}{u}dX, \end{aligned} \tag{39}\]
where \(\varepsilon\) runs through all units of the field. We call the factor in front of the integral signs
\[M(\mathfrak{f})=\frac{2^{r_1-1}nR(\mathfrak{f})}{w(\mathfrak{f})e(\mathfrak{f})}.\]

Finally, if we sum over all distinct ideals \((\hat{\mu})\) of a class \(\mathfrak{K}\) and interchange this sum with the integrations on the right, we get on the right our theta series \Go{en-eq-395-24}{(24)} without the term with \(\hat{\mu}=0\). The interchange is easily justified: by the remark at the end of \Go{en-7-s5}{§ 5}, the series
\[\sum_{(\hat{\mu})}\sum_{\varepsilon}Fu^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\]
has a uniformly convergent majorant for all \(u\geqq 0\) when \(\mathfrak{R}(s)>1\), and the majorant also tends to zero fast enough at infinity.

We have been assuming that \(\lambda((\hat{\mu}))\) is a \emph{primitive} character \(\mkern-8mu\mon{\mathfrak{f}}\). If \(\mathfrak{f}\neq 1\), the term with \(\hat{\mu}=0\) drops out of the theta series automatically because of the factor \(\chi(\hat{\mu})\). If \(\mathfrak{f}=1\), the term remains if and only if all the exponents \(m_q\) and \(a_p\) are zero; in this case \(\lambda\) is not a genuine \emph{Größencharakter} but a class character of \(\mathfrak{Z}(1)\), and I have already dealt fully with these \(\zeta(s,\lambda)\) in earlier work\Fn{Cf. my notes in the Göttinger Nachrichten for 1917, and also the following note.}.

\NFolio{HE20}{34}We therefore assume that this special case does not occur, that is, that \(\mathfrak{f}\neq 1\) or that, if \(\mathfrak{f}=1\), at least one \(m_q\) or \(a_p\) is nonzero. Setting
\[\zeta(s;\lambda,\mathfrak{K})=\sum_{\hat{\mu}\text{ in }\mathfrak{K}}\frac{\lambda((\hat{\mu}))}{|N(\hat{\mu})|^{s}},\quad\xi(s;\lambda,\mathfrak{K})=\gamma(\lambda)\Gamma(s;\lambda)A^{s}\zeta(s;\lambda,\mathfrak{K}), \tag{40}\]
we get the following representation of \(\xi\) in terms of the theta series:
\[\begin{aligned} &\xi(s;\lambda,\mathfrak{K})\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|)= \\ &M(\mathfrak{f})\int\limits_{u=0}^{\infty}\underset{x_q=-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\vartheta(t,\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\exp\left\{-\sum_{q=1}^{r}x_q\left[2\pi im_q-\sum_{p=1}^{n}a_p(\log|\eta_q^{(p)}|+i\vartheta_q^{(p)})\right]\right\}\frac{du}{u}dX \end{aligned}. \tag{41}\]
We split the integral over \(u\) into one from \(u=0\) to \(1\) and one from \(u=1\) to \(\infty\), introduce \(\frac{1}{u}\), \(-x_1\), \(\ldots\), \(-x_r\) as new variables in the first, and apply the transformation formula \Go{en-eq-395-26}{(26)} for \(\vartheta\). A short calculation then gives
\[\EqKey{en-eq-404-42}\xi(s;\lambda,\mathfrak{K})=\lambda(|\sqrt{\hat{\varphi}\hat{\delta}}|)g(s;\lambda,\mathfrak{K})+W(\lambda)\overline{\lambda}(|\sqrt{\hat{\varphi}\hat{\delta}}|)g(1-s;\overline{\lambda},\mathfrak{K}'), \tag{42}\]
where we have set
\[\EqKey{en-eq-404-43}\begin{aligned} &\frac{g(s;\lambda,\mathfrak{K})}{M(\mathfrak{f})}= \\ &\int\limits_{u=1}^{\infty}\underset{x_q=-\frac{1}{2}}{\overset{+\frac{1}{2}}{\int\ldots\int}}\vartheta(t;\mathfrak{K},\lambda,\hat{\varphi}\hat{\delta})u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\exp\left\{-\sum_{q=1}^{r}x_q\left[2\pi im_q-\sum_{p=1}^{n}a_p(\log|\eta_q^{(p)}|+i\vartheta_q^{(p)})\right]\right\}\frac{du}{u}dX \end{aligned}. \tag{43}\]
This \(g\) is obviously an entire function of \(s\); hence \(\xi\), and therefore \(\zeta\), is also an entire function of \(s\). Next, \Go{en-eq-404-42}{(42)} gives the \emph{functional equation}
\[\EqKey{en-eq-404-44}\xi(1-s;\overline{\lambda},\mathfrak{K}')=W(\overline{\lambda})\xi(s;\lambda,\mathfrak{K}),\quad\mathfrak{K}\cdot\mathfrak{K}'\text{ the class of }(\hat{\varphi}\hat{\delta})=\mathfrak{f}\mathfrak{d}. \tag{44}\]
Indeed, if the theta series in \Go{en-eq-404-43}{(43)} is not identically zero, then by \Go{en-7-s5}{§ 5} \(W(\lambda)W(\overline{\lambda})=1\). But if it is zero, the transformed theta series, and hence \(g\), is identically zero as well, so both sides of \Go{en-eq-404-44}{(44)} are identically zero in \(s\).

Finally, we sum equations \Go{en-eq-404-44}{(44)} over all classes \(\mathfrak{K}\), so that \(\mathfrak{K}'\) also runs through all classes. If we include the result already known (when \(\lambda(\hat{\mu})=1\)), we get the following main theorem\Fn{For the case in which \(\lambda\) is a character \(\chi_0\) of \(\mathfrak{Z}_0(\mathfrak{f})\), the calculation has already been carried out by \Sp{Landau}, Über Ideale und Primideale in Idealklassen. (This journal, vol. II (1918), pp. 52--154.)}:

\emph{The function}
\[\xi(s;\lambda)=\gamma(\lambda)\Gamma(s;\lambda)A^{s}\zeta(s;\lambda)\]
\NFolio{HE20}{35}\emph{is an entire function of \(s\) for every character}
\[\lambda((\hat{\mu}))=\lambda(\hat{\mu})\chi(\hat{\mu})v(\hat{\mu})\]
\emph{for which we do not have both}
\[\lambda(\hat{\mu})v(\hat{\mu})\equiv 1,\chi\text{ the principal character }\mon{\mathfrak{f}}.\]

\emph{If \(\chi\) is also a primitive residue class character} \(\mkern-8mu\mo{\mathfrak{f}}\), \emph{then \(\xi\) satisfies the functional equation}
\[\EqKey{en-eq-407-45}\left\{\begin{aligned} \xi(1-s;\overline{\lambda})&=W(\overline{\lambda})\xi(s;\lambda), \\ W(\lambda)&=\frac{(-i)^{\Sigma a_p}}{\sqrt{N(\mathfrak{f})}}\lambda(\hat{\varphi}\hat{\delta})v(\hat{\varphi}\hat{\delta})\sum_{\hat{\varrho}}\chi(\hat{\varrho})e^{2\pi iS\left(\frac{\hat{\varrho}}{\hat{\varphi}\hat{\delta}}\right)}. \end{aligned}\right. \tag{45}\]
Since the function \(\xi\) does not vanish identically, as its product representation shows, we have \(W(\lambda)\neq 0\); and since by \Go{en-7-s5}{§ 5}
\[W(\lambda)\text{ is the complex conjugate of }W(\overline{\lambda}),\]
it follows from \Go{en-eq-407-45}{(45)} that
\[|W(\lambda)|=1.\]

\Head{\SecKey{7-s7}\HeadMark{7-h408}{§ 7. The Asymptotic Distribution of Characters for Prime Ideals}§ 7.\NL The Asymptotic Distribution of Characters for Prime Ideals.}
On the strength of the results of the preceding section, we can now transfer to the functions \(\zeta(s;\lambda)\), almost word for word, the whole theory that Mr. \Sp{Landau} developed for the \Sp{Dedekind} function \(\zeta_K(s)\) and for the \(\zeta(s;\chi)=L(s,\chi)\) formed with \emph{class characters}. A detailed account can be found in his book \emph{Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale} (Teubner, 1918), as well as in the paper cited in note\(^{3}\)).

I will confine myself here to stating the final result that his methods, applied to my \(\zeta(s;\lambda)\), give for the question that concerns us:

Let \(\lambda((\hat{\mu}))\) be any class character or \emph{Größencharakter} of the ideals \((\hat{\mu})\), except the principal character. Then
\[\EqKey{en-eq-411-46}\sum_{N(\mathfrak{p})<x}\lambda((\mathfrak{p}))=O(xe^{-c\sqrt{\log x}}). \tag{46}\]
Here the sum runs over the distinct prime ideals \(\mathfrak{p}\) whose norm is less than \(x\); \(c\) is a positive constant depending only on the character \(\lambda\). For the principal character, as we already know,
\[\pi(x)=\sum_{N(\mathfrak{p})<x}1=\int\limits_{2}^{x}\frac{du}{\log u}+O(xe^{-c\sqrt{\log x}}). \tag{47}\]

\NFolio{HE20}{36}My aim in this section is now to show that the values of the basic characters \(\lambda((\mathfrak{p}))\) \(\mkern-8mu\mon{\mathfrak{f}}\) are \emph{uniformly dense} everywhere on the \((n-1)\)-dimensional manifolds \(|\lambda|=1\). That they are everywhere dense can be shown fairly easily from the divergence of certain \Sp{Dirichlet} series, by the method I used in my first communication, if we know only that the \(\zeta(s;\lambda)\) are continuous and nonzero at \(s=1\). (For this, neither the functional equation nor the possibility of continuing the \(\zeta(s;\lambda)\) is needed insofar as they are formed with genuine \emph{Größencharaktere}.) The usual methods of the analytic theory of numbers alone did not suffice for me to prove that the distribution is \emph{uniformly} dense; I have since managed it by taking a different tack, as follows: Let \(\lambda\) now be a genuine \emph{Größencharakter} of ideals \(\mkern-8mu\mon{\mathfrak{f}}\), and let \(\hat{\varrho}\) be an integer coprime to \(\mathfrak{f}\). Then for every genuine ideal character
\[\lambda((\hat{\mu}))\chi_0((\hat{\mu})),\]
equation \Go{en-eq-411-46}{(46)} holds. If we multiply this equation by \(\overline{\chi}_0((\hat{\varrho}))\) and sum over all characters \(\chi_0\) \(\mkern-8mu\mon{\mathfrak{f}}\), we get on the left
\[\sum_{\chi_0}\overline{\chi}_0((\hat{\varrho}))\sum_{N(\mathfrak{p})\leqq x}\lambda((\mathfrak{p}))\chi_0((\mathfrak{p}))=\sum_{N(\mathfrak{p})\leqq x}\lambda((\mathfrak{p}))\sum_{\chi_0}\overline{\chi}_0((\hat{\varrho}))\chi_0((\mathfrak{p})).\]
But the inner sum over \(\chi_0\) is nonzero only when \(\mathfrak{p}\) and \((\hat{\varrho})\) belong to the same class of \(\mathfrak{J}_0(\mathfrak{f})\), and in that case its value is \(h_0(\mathfrak{f})\). If that is the case, we can set
\[(\mathfrak{p})=(\hat{\pi})\]
and choose \(\hat{\pi}\) so that
\[\EqKey{en-eq-412-48}\hat{\varrho}\equiv\hat{\pi}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\pi}}{\hat{\varrho}}\text{ totally positive.} \tag{48}\]
And for this choice we then have
\[\lambda((\mathfrak{p}))=\lambda((\hat{\pi}))=\lambda(\hat{\pi})\chi_0(\hat{\pi})=\lambda(\hat{\pi})\chi_0(\hat{\varrho}).\]
Thus we get:

\emph{If \(\lambda(\hat{\alpha})\) is a genuine \emph{Größencharakter} of the number \(\hat{\alpha}\) \(\mkern-8mu\mon{\mathfrak{f}}\), and \((\hat{\pi})\) runs through all distinct prime ideals satisfying the conditions} \Go{en-eq-412-48}{(48)} \emph{and \(|N(\hat{\pi})|\leqq x\), then}
\[\EqKey{en-eq-413-49}\sum_{\hat{\pi}}\lambda(\hat{\pi})=O(xe^{-c\sqrt{\log x}}). \tag{49}\]

The number of these \(\hat{\pi}\) is
\[\EqKey{en-eq-414-50}\frac{1}{h_0(\mathfrak{f})}\int\limits_{2}^{x}\frac{du}{\log u}+O(xe^{-c\sqrt{\log x}}). \tag{50}\]
\NFolio{HE20}{37}Let us now imagine these \(\hat{\pi}\) arranged in some order of increasing norm and numbered accordingly:
\[\hat{\pi}_1,\hat{\pi}_2,\ldots.\]
From \Go{en-eq-413-49}{(49)} and \Go{en-eq-414-50}{(50)} it then follows:

\emph{For every genuine \emph{Größencharakter}} \(\mkern-8mu\mon{\mathfrak{f}}\) \emph{we have}
\[\EqKey{en-eq-415-51}\lim_{N=\infty}\frac{1}{N}\sum_{h=1}^{N}\lambda(\hat{\pi}_h)=0. \tag{51}\]
Let us now recall that every genuine \emph{Größencharakter} \(\mkern-8mu\mon{\mathfrak{f}}\) can be written in the form
\[\lambda(\hat{\alpha})=e^{2\pi iw(\hat{\alpha})},\]
where \(w(\hat{\alpha})\) is a real (continuous) function of the \(n\) conjugate quantities \(\hat{\alpha}^{(p)}\), completely determined \(\mkern-8mu\mon{1}\). Likewise, \(\lambda(\hat{\alpha})\) can be expressed in terms of \(n-1\) basic characters
\[\begin{aligned} \lambda_k(\hat{\alpha})&=e^{2\pi iw_k(\hat{\alpha})},\quad(k=1,2,\ldots,n-1) \\ \lambda(\hat{\alpha})&=\lambda_1^{m_1}\cdot\lambda_2^{m_2}\ldots\lambda_{n-1}^{m_{n-1}} \end{aligned},\]
with rational integers \(m_1\), \(\ldots\), \(m_{n-1}\).

The limit equation \Go{en-eq-415-51}{(51)} therefore takes the form
\[\lim_{N=\infty}\frac{1}{N}\sum_{h=1}^{N}e^{2\pi i[m_1w_1(\hat{\pi}_h)+m_2w_2(\hat{\pi}_h)+\ldots+m_{n-1}w_{n-1}(\hat{\pi}_h)]}=0,\]
valid for every system of rational integer exponents \(m_1\), \(\ldots\) not consisting entirely of zeros.

Now Mr. \Sp{Weyl}\Fn{H. \Sp{Weyl}, Über die Gleichverteilung von Zahlen mod Eins. Math. Ann. vol. 77 (1916), p. 319.} has shown that these equations hold if and only if the infinitely many points \(P_h\) with coordinates
\[P_h:(w_1(\hat{\pi}_h),\ldots,w_{n-1}(\hat{\pi}_h))\quad(h=1,2,\ldots)\]
are distributed uniformly densely \(\mkern-8mu\mon{1}\) in \((n-1)\)-dimensional space.

Hence the following theorem holds: In \((n-1)\)-dimensional space, let \(\mathfrak{J}\) be a domain of volume \(\mathfrak{J}\) contained in the unit cube
\[0\leqq x_q\leqq 1\quad(q=1,2,\ldots,n-1).\]
Let \(z(N)\) be the number of those \(\hat{\pi}_h\) for \(h=1,\penalty300 2,\penalty300 \ldots,\penalty300 N\) whose corresponding points \(P_h\) with coordinates
\[x_q=w_q(\hat{\pi}_h)\quad(q=1,2,\ldots,n-1)\]
\NFolio{HE20}{38}belong to the region \(\mathfrak{J}\). Then
\[\lim_{N=\infty}\frac{z(N)}{N}=\mathfrak{J}.\]

Taking formula \Go{en-eq-414-50}{(50)} into account for \(N\), we get finally:

\emph{Let \(\pi_{\mathfrak{J}}(x;\hat{\varrho},\mathfrak{f})\) be the number of distinct prime ideals \((\hat{\pi})\) for which}
\[\hat{\pi}\equiv\hat{\varrho}\ModB{\mon{\mathfrak{f}}},\quad\frac{\hat{\pi}}{\hat{\varrho}}\text{ totally positive, }\quad|N(\hat{\pi})|\leqq x,\]
\emph{and for which the points with coordinates}
\[x_q=w_q(\hat{\pi})\quad(q=1,2,\ldots,n-1)\]
\(\mkern-8mu\mon{1}\) \emph{belong to \(\mathfrak{J}\). Then}
\[\EqKey{en-eq-420-52}\lim_{x=\infty}\frac{\pi_{\mathfrak{J}}(x,\hat{\varrho},\mathfrak{f})}{\frac{x}{\log x}}=\frac{\mathfrak{J}}{h_0(\mathfrak{f})}. \tag{52}\]

As explained in \Go{en-7-s1}{§ 1}, the basic characters uniquely determine the \(n\) numbers
\[\frac{\hat{\alpha}^{(p)}}{|\sqrt[n]{N(\hat{\alpha})}|}\quad(p=1,2,\ldots,n)\]
up to unit factors \(\mkern-8mu\mon{\mathfrak{f}}\), if we also know that \(\hat{\alpha}^{(1)}\), \(\hat{\alpha}^{(2)}\), \(\ldots\), \(\hat{\alpha}^{(r_1)}\) are positive. If we take \(\hat{\alpha}\) to be an integer such that \((\hat{\alpha})=\mathfrak{a}\) and
\[\hat{\alpha}\hat{\varrho}\equiv 1\ModB{\mon{\mathfrak{f}}}\text{ and totally positive,}\]
then, with the notation above, the \(\hat{\alpha}\hat{\pi}\) are totally positive numbers of the field divisible by \(\mathfrak{a}\) that have the decomposition \(\mathfrak{a}\mathfrak{p}\) (\(\mathfrak{p}\) a prime ideal). Thus, using a basis \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) of the ideal \(\mathfrak{a}\), we can write them in the form
\[\mu=z_1\alpha_1+z_2\alpha_2+\ldots+\alpha_nz_n,\]
and the numbers
\[\frac{\mu^{(p)}}{|\sqrt[n]{N(\mu)}|}\quad(p=1,2,\ldots,n)\]
uniquely determine the ratios of the rational integers \(z_1\), \(\ldots\), \(z_n\). The primitive integral form in \(n\) variables
\[\frac{1}{N(\mathfrak{a})}\prod_{p=1}^{n}(\alpha_1^{(p)}z_1+\alpha_2^{(p)}z_2+\ldots+\alpha_n^{(p)}z_n)=F(z_1,\ldots,z_n)\]
therefore represents infinitely many positive primes, even if we prescribe an arbitrarily small range for the ratios of the rational integer variables \(z\).

How the more precise theorems can be translated from the language of ideal theory into that of the theory of rational forms will be discussed in the next section \NFolio{HE20}{39}using quadratic fields as an example. The result can be expressed very simply in terms of the \Sp{Klein-Cayley} measure of angles.

\Head{\SecKey{7-s8}\HeadMark{7-h423}{§ 8. Linear Forms in Quadratic Fields}§ 8.\NL Linear Forms in Quadratic Fields.}
In this section we consider binary linear forms
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2.\]
The coefficients \(\hat{\alpha}\) are to be integral ideal numbers from a particular class \(\mathfrak{K}\) of a \emph{quadratic field \(k\)}, and the variables \(x\) run independently through all \emph{rational integers}. The only numbers \(L\) represents---we will take the restriction to these values of \(x\) for granted from now on---are numbers of the class \(\mathfrak{K}\). We further assume that \(L=0\) only when \(x_1=x_2=0\) and that the coefficients have no common divisor. A form with these properties will be called a \emph{primitive form from \(\mathfrak{K}\)}.

We want to show the following:

For every primitive form \(L(x)\) from \(\mathfrak{K}\) there is a rational integer \(Q\) and an integral ideal number \(\hat{\varrho}\) from \(\mathfrak{K}\) such that \(L\) represents all and only those integers \(\hat{\omega}\) for which, with some rational integer \(r\), we have
\[\hat{\omega}\equiv r\hat{\varrho}\ModB{\mon{Q}}.\]

In addition, \(\hat{\varrho}\) is prime to \(Q\), and \(Q\) is determined by the ideal equation
\[\EqKey{en-eq-427-53}(Q\sqrt{d})=(\hat{\alpha}_1\hat{\alpha}_2'-\hat{\alpha}_2\hat{\alpha}_1'). \tag{53}\]

Let \(\hat{\omega}_1\), \(\hat{\omega}_2\) be a basis for the numbers from \(\mathfrak{K}\). Then there are rational integers \(a_{ik}\) such that
\[\hat{\alpha}_i=a_{i1}\hat{\omega}_1+a_{i2}\hat{\omega}_2\quad(i=1,2),\]
and since by hypothesis the quotient of \(\hat{\alpha}_1\) by \(\hat{\alpha}_2\) is not rational, the determinant satisfies
\[Q=\begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix}\neq 0. \tag{54}\]
Since the determinant of the \(\hat{\omega}\) is \(=(\sqrt{d})\) as an ideal, equation \Go{en-eq-427-53}{(53)} holds for this \(Q\).

If \(\hat{\mu}\) is any integer from \(\mathfrak{K}\), then \(Q\hat{\mu}\) can be represented by \(L\).

For \(\hat{\mu}=\frac{x_1\hat{\alpha}_1+x_2\hat{\alpha}_2}{Q}\) with rational integers \(x\), as we see by working it out.

\NFolio{HE20}{40}It follows that if \(\hat{\mu}\) can be represented by \(L\) and \(r\) is any rational integer, then so can all numbers \(\hat{\omega}\) for which
\[\hat{\omega}\equiv r\hat{\mu}\ModB{\mon{Q}}.\]
For if \(\hat{\mu}=L(x)\), then \(r\hat{\mu}=L(rx)\); by what precedes, \(\hat{\omega}-L(rx)\), being a multiple of \(Q\), can be represented by \(L\), say as \(L(y)\), and hence \(\hat{\omega}=L(rx+y)\).

The form \(L\) can also represent numbers \(\hat{\varrho}\) that have no rational divisor in common with \(Q\). We need only choose the rational integers \(u_1\), \(u_2\) so that
\[\hat{\varrho}=u_1\hat{\alpha}_1+u_2\hat{\alpha}_2=(u_1a_{11}+u_2a_{21})\hat{\omega}_1+(u_1a_{12}+u_2a_{22})\hat{\omega}_2\]
and so that the three numbers
\[\EqKey{en-eq-432-55}Q\text{ and }U_i=u_1a_{1i}+u_2a_{2i}\quad(i=1,2) \tag{55}\]
have no common divisor. This can be done. For if \(p\) is any prime that divides \(Q\) to exactly the \(m\)th power (\(m>0\)), at least one of the four quantities \(a_{ik}\) must be prime to \(p\), since otherwise \(p\) would divide both \(\hat{\alpha}_1\) and \(\hat{\alpha}_2\). If, for instance, \(a_{11}\) is prime to \(p\), choose
\[u_1\equiv 1\ModB{\mon{p^{m}}},\quad u_2\equiv 0(p^{m}).\]
The resulting quantities \(U\) have no common divisor with \(p\). Proceeding in the same way with the other prime factors of \(Q\), we get a series of congruences for \(u_1\), \(u_2\) modulo the other \(p\); satisfying them all at once ensures that the \(U_1\), \(U_2\) so formed have a common divisor that is divisible by none of the \(p\) and hence is prime to \(Q\).

Now let \(\hat{\varrho}\) be a number represented by \(L\) in this way. Then there is a rational integer \(r_1\) with
\[\hat{\alpha}_1\equiv r_1\hat{\varrho}\ModB{\mon{Q}}.\]
This congruence is equivalent to the following two:
\[\EqKey{en-eq-433-56}\begin{aligned} a_{11}&\equiv r_1U_1 \\ a_{12}&\equiv r_1U_2 \end{aligned}\ModB{\mon{Q}}. \tag{56}\]
To find \(r_1\), take rational integers \(N_1\), \(N_2\), \(N\) such that
\[\EqKey{en-eq-433-57}N_1U_1+N_2U_2+NQ=1, \tag{57}\]
which is possible because \((U_1,U_2,Q)=1\). It then follows from \Go{en-eq-433-56}{(56)} that
\[r_1\equiv N_1a_{11}+N_2a_{12}\ModB{\mon{Q}}.\]
If we now choose \(r_1\) in any way in accordance with this congruence, we have by \Go{en-eq-432-55}{(55)} and \Go{en-eq-433-57}{(57)} \NFolio{HE20}{41}\[\begin{aligned} r_1U_1&\equiv N_1U_1a_{11}+N_2U_1a_{12}\equiv(1-N_2U_2)a_{11}+N_2U_1a_{12} \\ &\equiv a_{11}+N_2(U_1a_{12}-U_2a_{11})\equiv a_{11}\ModB{\mon{Q}}, \end{aligned}\]
and similarly for the second congruence in \Go{en-eq-433-56}{(56)}.

Likewise there is a rational integer \(r_2\) with
\[\hat{\alpha}_2\equiv r_2\hat{\varrho}\ModB{\mon{Q}}. \tag{58}\]

Thus every number \(L(x)\) is congruent to the product of \(\hat{\varrho}\) and a rational integer \(\mkern-8mu\ModB{\mon{Q}}\); and since \(\hat{\varrho}\) itself can be represented by \(L\), conversely every such number can in fact be represented by \(L\). This completes the proof of the theorem; \(\hat{\varrho}\) is obviously also prime to \(Q\), since \(L\) is primitive.

The converse is easy to prove:

If \(Q\) is a rational integer and \(\hat{\varrho}\) is an integer in a class \(\mathfrak{K}\), coprime to \(Q\), then the totality of integers \(\hat{\omega}\) from \(\mathfrak{K}\) that satisfy a congruence
\[\hat{\omega}\equiv r\hat{\varrho}\ModB{\mon{Q}}\]
for some rational integer \(r\) is exactly the set of numbers represented by a certain primitive linear form from \(\mathfrak{K}\).

For the numbers \(\hat{\omega}\) obviously form a module. Thus, by known theorems, it has a basis \(\hat{\alpha}_1\), \(\hat{\alpha}_2\); that is, all its numbers, and only those, are given for rational integers \(x_1\), \(x_2\) by
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2.\]

Here \(\hat{\alpha}_1\), \(\hat{\alpha}_2\) are prime to one another, since by definition the represented numbers \(\hat{\omega}\) have no common divisor.

Each form \(L(x)\) now gives rise to a \emph{quadratic form} with rational integer coefficients and determinant \(\pm Q^{2}d\). Indeed, let \(\hat{\omega}\) be any number that can be represented by \(L\) with rational \(x\). Then the expression
\[\EqKey{en-eq-440-59}F(x)=\left(\frac{\hat{\omega}}{|\hat{\omega}|}\frac{\hat{\omega}'}{|\hat{\omega}'|}\right)^{-1}(\hat{\alpha}_1x_1+\hat{\alpha}_2x_2)(\hat{\alpha}_1'x_1+\hat{\alpha}_2'x_2)=ax_1^{2}+bx_1x_2+cx_2^{2} \tag{59}\]
is a primitive quadratic form with rational integer coefficients. To see this, we must distinguish the cases of real and imaginary fields.

a) If the field \(k\) is imaginary, there is no need to introduce the \(\hat{\omega}\), since the first factor in \(F\) obviously always has the value \(+1\).

The coefficients of \(F\) are
\[\EqKey{en-eq-442-60}a=\hat{\alpha}_1\overline{\hat{\alpha}}_1,\quad b=\hat{\alpha}_1\overline{\hat{\alpha}}_2+\hat{\alpha}_2\overline{\hat{\alpha}}_1,\quad c=\hat{\alpha}_2\overline{\hat{\alpha}}_2. \tag{60}\]
They are integers because the \(\hat{\alpha}\) are integers, and they are rational because
\[\hat{\alpha}\overline{\hat{\alpha}}=|N(\hat{\alpha})|.\]
\NFolio{HE20}{42}Finally, \(a\), \(b\), \(c\) have no common divisor because \(L\) is primitive. The discriminant of \(F\) is
\[b^{2}-4ac=(\hat{\alpha}_1\overline{\hat{\alpha}}_2-\hat{\alpha}_2\overline{\hat{\alpha}}_1)^{2}<0,\]
and \(a\), \(c>0\).

b) If \(k\) is real, then by the definition of ideal numbers, each of
\[\frac{\hat{\omega}}{|\hat{\omega}|}\quad\text{and}\quad\frac{\hat{\omega}'}{|\hat{\omega}'|}\]
is a root of unity. The coefficients of \(F\) are
\[\begin{aligned} a&=\frac{\hat{\alpha}_1}{\hat{\omega}}\frac{\hat{\alpha}_1'}{\hat{\omega}'}\cdot|\hat{\omega}\hat{\omega}'|, \\ b&=\left(\frac{\hat{\alpha}_1}{\hat{\omega}}\frac{\hat{\alpha}_2'}{\hat{\omega}'}+\frac{\hat{\alpha}_2}{\hat{\omega}}\frac{\hat{\alpha}_1'}{\hat{\omega}'}\right)|\hat{\omega}\hat{\omega}'|, \\ c&=\frac{\hat{\alpha}_2}{\hat{\omega}}\cdot\frac{\hat{\alpha}_2'}{\hat{\omega}'}|\hat{\omega}\hat{\omega}'|. \end{aligned}\]
Since
\[|\hat{\omega}\hat{\omega}'|=|N(\hat{\omega})|\]
is rational and the \(\frac{\hat{\alpha}_i}{\hat{\omega}}\) are numbers of the field, the \(a\), \(b\), \(c\) are rational and, as above, are integers with no common divisor. The discriminant \(b^{2}-4ac\) is positive, and as an ideal it is given by
\[(b^{2}-4ac)=(\hat{\alpha}_1\hat{\alpha}_2'-\hat{\alpha}_2\hat{\alpha}_1')^{2}=(Q^{2}d).\]
Conversely, for every primitive integral form \(F\) of discriminant \(b^{2}-4ac=\pm Q^{2}d\) there are a form \(L\) and an \(\hat{\omega}\) for which \Go{en-eq-440-59}{(59)} holds, provided also that \(a>0\) if \(b^{2}-4ac<0\).

a) Let \(b^{2}-4ac=-Q^{2}d<0\), \(a>0\). To determine the \(\hat{\alpha}\) we use \Go{en-eq-442-60}{(60)}, which gives
\[\hat{\alpha}_1\overline{\hat{\alpha}}_2=\frac{b+Q\sqrt{-d}}{2},\quad\overline{\hat{\alpha}}_1\hat{\alpha}_2=\frac{b-Q\sqrt{-d}}{2}\]
(\(\sqrt{-d}\) means the same thing in both places). Now let \(\hat{\tau}\) be an ideal number such that
\[(\hat{\tau})=\left(\frac{b+Q\sqrt{-d}}{2},c\right).\]
Then
\[\begin{aligned} (\hat{\tau}\overline{\hat{\tau}})&=\left(\frac{b+Q\sqrt{-d}}{2},c\right)\left(\frac{b-Q\sqrt{-d}}{2},c\right)=\left(\frac{b^{2}+Q^{2}d}{4},c\frac{b+Q\sqrt{-d}}{2},c\frac{b-Q\sqrt{-d}}{2},c^{2}\right) \\ &=(c)\left(a,\frac{b+Q\sqrt{-d}}{2},\frac{b-Q\sqrt{-d}}{2},c\right). \end{aligned}\]
But the last ideal factor is \(1\), since it contains the coprime numbers \(a\), \(b\), \(c\). Thus
\[(\hat{\tau}\overline{\hat{\tau}})=(c)\]
\NFolio{HE20}{43}and hence
\[\hat{\tau}\overline{\hat{\tau}}=c,\]
since \(c>0\). The numbers
\[\hat{\alpha}_1=\frac{b+Q\sqrt{-d}}{2\hat{\tau}},\quad\hat{\alpha}_2=\frac{c}{\hat{\tau}}=\overline{\hat{\tau}}\]
defined in this way are therefore coprime integers and give a form \(L\) with the asserted properties.

b) Let \(k\) be real. We again set
\[(\hat{\tau})=\left(\frac{b+Q\sqrt{d}}{2},c\right),\]
so that
\[(\hat{\tau}\hat{\tau}')=(c).\]
Here, however, all we can conclude is
\[|\hat{\tau}\hat{\tau}'|=|N(\hat{\tau})|=|c|.\]
Thus
\[\hat{\tau}\hat{\tau}'=\zeta^{-1}c,\]
where \(\zeta\) is a root of unity. If we again set
\[\hat{\alpha}_1=\frac{b+Q\sqrt{d}}{2\hat{\tau}},\quad\hat{\alpha}_2=\frac{c}{\hat{\tau}},\]
then
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\]
is a primitive integral form, and the product of \(L\) and its conjugate is a quadratic form with coefficients
\[\zeta a,\quad\zeta b,\quad\zeta c.\]
If \(c>0\), we set
\[\hat{\omega}=\hat{\alpha}_2;\]
if \(c<0\), we set
\[\hat{\omega}=\hat{\alpha}_2\sqrt{d}.\]
In both cases
\[\frac{\hat{\omega}\hat{\omega}'}{|\hat{\omega}\hat{\omega}'|}=\operatorname{sgn}c\cdot\frac{\hat{\alpha}_2\hat{\alpha}_2'}{|\hat{\alpha}_2\hat{\alpha}_2'|}=\zeta,\]
and so equation \Go{en-eq-440-59}{(59)} holds with this \(\hat{\omega}\) and these \(\hat{\alpha}\).

By varying the choice of \(\hat{\omega}\) one obviously gets only two different forms \(F\) for the same \(L\); they differ in sign.

\Head{\SecKey{7-s9}\HeadMark{7-h447}{§ 9. Imaginary Quadratic Fields}§ 9.\NL Imaginary Quadratic Fields.}
In the imaginary quadratic field of discriminant \(-d\) there are only finitely many units \(\mkern-8mu\mon{\mathfrak{f}}\); their number \(g\) is in general \(=1\).

\NFolio{HE20}{44}Every character of numbers \(\mkern-8mu\mon{\mathfrak{f}}\) has the form
\[\lambda^{a}(\hat{\mu})=\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{ga}\quad(a=\pm 1,\pm 2,\ldots).\]
The zeta functions are
\[\zeta(s;\lambda^{a}\chi)=\frac{1}{g'}\sum_{\hat{\mu}}\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{ga}\frac{\chi((\hat{\mu}))}{|N(\hat{\mu})|^{s}},\]
where \(\hat{\mu}\) now runs through all the integral ideal numbers assigned to the field except zero. (Each ideal \((\hat{\mu})\) then occurs \(g'\) times in the sum, where \(g'\) is the number of all units in \(k\).) The \(\Gamma\) factor in the functional equation is
\[\Gamma(s;\lambda^{a}\chi)=\Gamma\left(s+\frac{|ga|}{2}\right);\quad\gamma(\lambda)=1,\quad A=\frac{1}{2\pi}|\sqrt{dN(\mathfrak{f})}|.\]

The sums over the individual classes \(\zeta(s;\lambda,\mathfrak{K})\) first appeared in a different connection in the work of Mr. \Sp{Herglotz}\Fn{\Sp{Herglotz}, Über die analytische Fortsetzung gewisser \Sp{Dirichlet}scher Reihen, Math. Ann. 61 (1905), pp. 551--560.} and were then first studied with particular attention to their functional equation by Mr. \Sp{Epstein}\Fn{P. \Sp{Epstein}, Zur Theorie allgemeiner Zetafunktionen II, Math. Ann. 63 (1906), pp. 205--216.}, who also gives a generalization to several variables. Incidentally, in both papers the number-theoretical significance of these functions developed above goes unnoticed. Now let \(F\) be a positive definite integral primitive quadratic form with discriminant \(-Q^{2}d\). By \Go{en-7-s8}{§ 8} there is a class \(\mathfrak{K}\) in the field \(k(\sqrt{-d})\) and a primitive linear form from \(\mathfrak{K}\),
\[L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2,\]
such that
\[L(x)\cdot\overline{L}(x)=(\hat{\alpha}_1x_1+\hat{\alpha}_2x_2)(\overline{\hat{\alpha}}_1x_1+\overline{\hat{\alpha}}_2x_2)=ax_1^{2}+bx_1x_2+cx_2^{2}=F(x_1,x_2).\]

It does not matter here to what extent \(F\) determines the \(\hat{\alpha}\). There is also an integer \(\hat{\varrho}\) (coprime to \(Q\)) from \(\mathfrak{K}\) such that \emph{the quadratic form \(F\) represents all and only those rational integers \(n\) for which the conditions}
\[\begin{aligned} n&=N(\hat{\mu}) \\ \hat{\mu}&\equiv r\hat{\varrho}\ModB{\mon{Q}} \end{aligned}\]
\emph{hold with some rational integer \(r\). Every pair of values \(x_1\), \(x_2\) with \(F(x_1,x_2)=n\) gives a unique \(\hat{\mu}\) of this kind, and conversely.}

If \(\hat{\mu}=L(x)\), \(\hat{\nu}=L(y)\), and \(\hat{\mu}\) and \(\hat{\nu}\) are associates, we also call the two pairs of rational numbers \(x_1\), \(x_2\) and \(y_1\), \(y_2\) associates.

Let us now take \(x_1\), \(x_2\) as rectangular \Sp{Cartesian} coordinates in the plane and construct the lattice of all points with \NFolio{HE20}{45}integer \(x_1\), \(x_2\). To each lattice point there corresponds exactly one \(\hat{\mu}=L(x)\), and conversely. We speak of the ``point \(\hat{\mu}\)'' and simply carry over to the points \(\hat{\mu}\) the terminology for the numbers \(\hat{\mu}\).

Now let
\[\lambda(\hat{\mu})=\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{g}=e^{2\pi iw(\hat{\mu})}\]
be the basic character \(\mkern-8mu\mon{Q}\). These functions \(\lambda(\hat{\mu})\) and \(w(\hat{\mu})\) are functions of position in the \(x_1\)-\(x_2\) plane. They have the same value at all points on the same ray drawn from the origin, since for every positive \(t\) we have
\[\lambda(t\hat{\mu})=\lambda(\hat{\mu}).\]
Among these rays there are \(g\) distinct ones (and no more) with the value \(\lambda=1\), that is, with \(w=0\) or a rational integer. Let us agree to assign the value \(w=0\) to the points on the ray that correspond to positive real values of \(\hat{\mu}\); call this ray the zero line. The \(g-1\) rays associated with the zero line \(\mkern-8mu\mon{Q}\), which also have \(\lambda=1\), are then assigned the values \(w=1,\penalty300 2,\penalty300 \ldots,\penalty300 g-1\) in a definite way, so that \(w(\hat{\mu})\) is a single-valued continuous function of position in the \(x_1\)-\(x_2\) plane cut along the zero line, whose values on the two banks of the cut differ by \(g\).

Two rays drawn from the origin through \(\hat{\mu}\) and \(\hat{\nu}\) are then assigned a definite number \(w(\hat{\mu})-w(\hat{\nu})\), and this difference is nothing other than the (in general) \emph{non-Euclidean angle} the rays make in a \Sp{Cayley-Klein} metric based on the form \(F(x_1,x_2)\). For in projective geometry \(F=0\) defines a pair of complex conjugate points on the line at infinity \(x_3=0\), and hence a degenerate conic. As is well known, the angle between two rays drawn from the origin through the two points \(x_1\), \(x_2\) and \(y_1\), \(y_2\) in the corresponding (parabolic) metric based on \(F\) is
\[\begin{aligned} &\frac{c}{i}\log\left(\frac{\hat{\alpha}_1x_1+\hat{\alpha}_2x_2}{\overline{\hat{\alpha}}_1x_1+\overline{\hat{\alpha}}_2x_2}\cdot\frac{\overline{\hat{\alpha}}_1y_1+\overline{\hat{\alpha}}_2y_2}{\hat{\alpha}_1y_1+\hat{\alpha}_2y_2}\right)=\frac{c}{i}\log\left(\frac{\hat{\mu}}{\overline{\hat{\mu}}}:\frac{\hat{\nu}}{\overline{\hat{\nu}}}\right)=\frac{2c}{gi}\log\left\{\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{g}:\left(\frac{\hat{\nu}}{|\hat{\nu}|}\right)^{g}\right\} \\ &=\frac{2c}{gi}(w(\hat{\mu})-w(\hat{\nu}))\cdot 2\pi i=\frac{4\pi c}{g}(w(\hat{\mu})-w(\hat{\nu})). \end{aligned}\]
If we set the real constant of proportionality \(c=\frac{g}{4\pi}\), then the measure of the angle is just \(w(\hat{\mu})-w(\hat{\nu})\); this means that a full turn has measure \(g\).

Now take any two rays from the origin that make a non-Euclidean angle \(\vartheta<1\) with each other. Let us call the \NFolio{HE20}{46}angular region \(J\). It contains no two points that are associates \(\mkern-8mu\mon{Q}\). Thus to say that \(\hat{\mu}\) lies in \(J\) is to say that \(w(\hat{\mu})\) belongs to a certain interval of length \(\vartheta\). The theorem of \Go{en-7-s7}{§ 7}, equation \Go{en-eq-420-52}{(52)}, therefore reads in this case:

\emph{If}
\[\hat{\pi}=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\]
\emph{runs through all primes for which \(\hat{\pi}\) belongs to the region \(J\) of size \(\vartheta<1\) and}
\[\hat{\pi}\equiv\hat{\varrho}\ModB{\mon{Q}},\quad N(\hat{\pi})\leqq t,\]
\emph{then for the number \(z(t;\hat{\varrho},Q)\) of these \(\hat{\pi}\) we have}
\[\lim_{t=\infty}\frac{z(t;\hat{\varrho},Q)}{\frac{t}{\log t}}=\frac{\vartheta}{h(Q)}.\]

If, further, \(r_1\), \(r_2\), \(\ldots\), \(r_m\) is a complete reduced residue system of rational numbers \(\mkern-8mu\mon{Q}\) (\(m=\varphi(Q)\)), then the number of all \(\hat{\pi}\) for which, for some \(k\),
\[\hat{\pi}\equiv\hat{\varrho}r_k\ModB{\mon{Q}},\quad N(\hat{\pi})\leqq t\]
and for which \(\hat{\pi}\) lies in \(J\) is asymptotically \(=\frac{\vartheta\cdot\varphi(Q)}{h(Q)}\frac{t}{\log t}\). All these primes, and only these, are represented by the linear form \(L(x)=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\) (apart from the finitely many primes dividing \(Q\)). Their norms and only their norms give the primes \(p\) represented by \(F(x_1,x_2)\), and each of these primes \(p\) may occur for several \(x_1\), \(x_2\). Thus we get finally:

\emph{The number of \((x_1,x_2)\) that belong to the angular region \(J\) of size \(\vartheta\) and for which the quadratic form satisfies}
\[F(x_1,x_2)=\text{\emph{prime number}}\leqq t,\]
\emph{is asymptotically equal to}
\[\vartheta\frac{\varphi(Q)}{h(Q)}\frac{t}{\log t}.\]
The angle \(\vartheta\) is to be measured in the non-Euclidean way given above, which is determined by the form \(F\) alone. In the form just stated, the theorem is clearly also true for arbitrary angular regions smaller than a full turn.

Consequently, the number of prime points \(\hat{\pi}\) for which, with \(k_1\), \(k_2\), \(\vartheta_1\), \(\vartheta_2\) fixed,
\[\begin{aligned} \vartheta_1&\leqq w(\hat{\pi})\leqq\vartheta_2, \\ k_1t&\leqq N(\hat{\pi})\leqq k_2t \end{aligned}\]
\NFolio{HE20}{47}is asymptotically equal to
\[\EqKey{en-eq-460-61}(\vartheta_2-\vartheta_1)(k_2-k_1)\frac{\varphi(Q)}{h(Q)}\frac{t}{\log t}. \tag{61}\]
Here \((\vartheta_2-\vartheta_1)(k_2-k_1)\) is the non-Euclidean area, measured with respect to \(F\), of the domain
\[\EqKey{en-eq-460-62}\left\{\begin{aligned} \vartheta_1&\leqq w(\hat{\alpha}_1x_1+\hat{\alpha}_2x_2)\leqq\vartheta_2, \\ k_1&\leqq F(x_1,x_2)\leqq k_2; \end{aligned}\right. \tag{62}\]
this area in turn equals
\[\frac{|g\sqrt{D}|}{2\pi}\int\int dx_1dx_2,\]
with the integral taken over the domain \Go{en-eq-460-62}{(62)}.

By familiar principles, a formula analogous to \Go{en-eq-460-61}{(61)} therefore holds for a domain \emph{of arbitrary shape}. We state it as follows:

Let \(V\) be a bounded two-dimensional domain in the \(x_1\)-\(x_2\) plane, whose Euclidean area is also denoted by \(V\). Let \(V_t\) be the corresponding domain formed by dilation about the origin in the ratio \(1:t\). \emph{The number \(\pi(t)\) of points \(x_1\), \(x_2\) in \(V_t\) for which \(F(x_1,x_2)\) is a prime is then asymptotically}
\[\pi(t)\sim V\cdot\frac{t^{2}}{\log t^{2}}\cdot\frac{g|\sqrt{D}|}{2\pi}\frac{\varphi(Q)}{h(Q)}.\]
Let \(z(t)\) be the number of \emph{all} lattice points in \(V_t\). For this we have
\[z(t)\sim V\cdot t^{2}.\]
So finally
\[\lim_{t=\infty}\frac{\pi(t)}{\frac{z(t)}{\log z(t)}}=\frac{g|\sqrt{D}|}{2\pi}\frac{\varphi(Q)}{h(Q)}. \tag{63}\]
Substituting the value of \(h(Q)\), we can write the constant on the right in the form
\[\frac{1}{\varkappa h}\cdot\frac{1}{\prod\limits_{q/Q}\left\{1-\left(\frac{-d}{q}\right)\frac{1}{q}\right\}}.\]
Here \(\varkappa\cdot h\) is the coefficient of \(\frac{1}{s-1}\) in the expansion of the zeta function of the field, and so is independent of \(Q\). The product runs over the distinct rational primes \(q\) dividing \(Q\).

We also want to examine how many primes are represented by the quadratic form when \(x_1\), \(x_2\) run only through the numbers in certain arithmetic progressions.

Let \(k\) be a rational integer and let
\[\hat{\sigma}=m_1\hat{\alpha}_1+m_2\hat{\alpha}_2=L(m_1,m_2)\]
\NFolio{HE20}{48}be a number representable by \(L\); we consider the numbers represented, for integers \(x_1\), \(x_2\), by
\[\hat{\mu}=L(kx_1+m_1,kx_2+m_2).\]
By what precedes, these are the numbers for which
\[\frac{\hat{\mu}-\hat{\sigma}}{k}\text{ is }L\text{ -representable,} \tag{64}\]
that is, for which
\[\EqKey{en-eq-464-65}\hat{\mu}\equiv\hat{\sigma}+kr\hat{\varrho}\ModB{\mon{kQ}} \tag{65}\]
holds with some rational integer \(r\). With \(r\), \(\hat{\sigma}\) fixed, the \(\hat{\mu}\) defined by \Go{en-eq-464-65}{(65)} either have a common divisor---in which case it divides \(kQ\)---or they do not, in which case by \Go{en-7-s7}{§ 7} there are also infinitely many primes among the \(\hat{\mu}\). The necessary and sufficient condition for this is
\[\left\{\begin{gathered} \hat{\sigma}\text{ is prime to }k,\quad s+kr\text{ is prime to }Q, \\ \text{where }\hat{\sigma}\equiv s\hat{\varrho}\ModB{\mon{Q}}. \end{gathered}\right. \tag{66}\]
We assume that these conditions hold for some \(r\). Elementary considerations show that the number of \emph{all} incongruent \(r\) \(\mkern-8mu\mon{Q}\) for which \(s+kr\) is prime to \(Q\) is then
\[\EqKey{en-eq-464-67}Q\prod_{\substack{p/Q \\ (p,k)=1}}\left(1-\frac{1}{p}\right). \tag{67}\]
Here \(p\) runs through all prime divisors of \(Q\) that do not divide \(k\). If among the numbers \(\hat{\mu}\) there are some prime to \(kQ\), as we are assuming, we may take \(\hat{\sigma}\) to be such a number from the outset; the totality of the numbers then represented by \(L(kx_1+m_1,kx_2+m_2)\) remains unchanged.

The number of primes \(\hat{\pi}\equiv\hat{\sigma}+kr\hat{\varrho}\ModB{\mon{kQ}}\) for which the points \((kx_1+m_1,kx_2+m_2)\) belong to an angular region of size \(\vartheta\) (measured as before), while their norm is \(\leqq t\), is therefore asymptotically
\[\frac{\vartheta}{g}\frac{w}{h}\cdot\frac{1}{k^{2}Q^{2}\prod\limits_{p/Qk}\left(1-\frac{1}{p}\right)\left(1-\left(\frac{-d}{p}\right)\frac{1}{p}\right)}\cdot\frac{t}{\log t}.\]
Here \(w\) is the number of all units of the field.

Since the linear function \(L(kx_1+m_1,kx_2+m_2)\) gives rise to as many distinct congruences as \Go{en-eq-464-67}{(67)} indicates, we have finally, as on p. 47:

The number of points \(kx_1+m_1\), \(kx_2+m_2\) that lie in a region \(V_t\) formed from \(V\) by stretching in the ratio \(1:t\) and for which
\[F(kx_1+m_1,kx_2+m_2)=\text{prime number},\]
\NFolio{HE20}{49}is asymptotically equal to
\[\frac{1}{\varkappa h}\cdot\frac{1}{k^{2}\prod\limits_{\substack{p/k \\ p\nmid Q}}\left(1-\frac{1}{p}\right)\prod\limits_{q/Qk}\left(1-\left(\frac{-d}{q}\right)\frac{1}{q}\right)}\frac{V\cdot t^{2}}{\log t^{2}}.\]
The only assumption is that there be a pair of integers \(x_1\), \(x_2\) at all for which \(F(kx_1+m_1,kx_2+m_2)\) is coprime to \(kQ\).

In connection with these investigations, the immediate question is \emph{what value the functions \(\xi(s;\lambda)\) have at the point \(s=1\).} Now it is quite remarkable that there are \emph{two quite different kinds} of numerical values here. One kind corresponds to those \(\lambda\) for which the exponent \(ga\) is even. These values can all be expressed in terms of elliptic modular functions whose argument is a number from \(k\). The other kind, for which \(ga\) is odd, leads instead to \emph{new transcendents}, namely ones I have since encountered on a quite different occasion, in determining the class numbers of certain number fields of higher degree. I have not yet been able to finish these investigations, however.

\Head{\SecKey{7-s10}\HeadMark{7-h469}{§ 10. Real Quadratic Fields}§ 10.\NL Real Quadratic Fields.}
In the real quadratic field of discriminant \(d\) the \emph{Größencharaktere} \(\mkern-8mu\mon{\mathfrak{f}}\) are
\[\EqKey{en-eq-470-68}\begin{aligned} \lambda^{m}(\hat{\mu})&=e^{2\pi iw(\hat{\mu})m}\quad(m=\pm 1,\pm 2,\ldots) \\ w(\hat{\mu})&=\frac{1}{2\log|\eta|}\log\left|\frac{\hat{\mu}}{\hat{\mu}'}\right|, \end{aligned} \tag{68}\]
where \(\eta\) (\(\eta>1\)) is the fundamental unit \(\mkern-8mu\mon{\mathfrak{f}}\). The number \(g\) of roots of unity \(\mkern-8mu\mon{\mathfrak{f}}\) is \(1\). Here, however, there are also sign characters
\[v(\hat{\mu})=\left(\frac{\hat{\mu}}{|\hat{\mu}|}\right)^{a_1}\left(\frac{\hat{\mu}'}{|\hat{\mu}'|}\right)^{a_2}\quad(a_1,a_2=0,1).\]

Every ideal character of \(\mathfrak{J}_0(\mathfrak{f})\) has the form
\[\lambda^{m}\cdot v\cdot\chi=\lambda((\hat{\mu})),\]
where \(\chi\) is a class character of \(\mathfrak{J}(\mathfrak{f})\). The \(\Gamma\) factor that appears in the functional equation of \(\zeta(s;\lambda)\) is
\[\begin{aligned} \Gamma(s;\lambda)&=\Gamma\left(\frac{s+a_1}{2}-\frac{\pi im}{2\log|\eta|}\right)\Gamma\left(\frac{s+a_2}{2}+\frac{\pi im}{2\log|\eta|}\right), \\ \gamma(\lambda)&=1, \\ A&=\frac{1}{\pi}|\sqrt{dN(\mathfrak{f})}|. \end{aligned}\]

\NFolio{HE20}{50}Now let \(F\) be a primitive integral quadratic form with discriminant \(Q^{2}d>0\). By \Go{en-7-s8}{§ 8} there are, for \(F\), a primitive linear form \(L\) in the field \(k(\sqrt{d})\) and an integer \(\hat{\omega}\) from \(L\) such that
\[\begin{aligned} L&=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2, \\ F&=LL'\left(\frac{N(\hat{\omega})}{|N(\hat{\omega})|}\right)^{-1}. \end{aligned}\]

The numbers \(\hat{\mu}\) representable by \(L\) are exactly those that satisfy the congruence
\[\hat{\mu}\equiv r\hat{\varrho}\ModB{\mon{Q}}\]
for some rational integer \(r\), where \(\hat{\varrho}\) denotes any number representable by \(L\) that is coprime to \(Q\). It is obviously no restriction to take the numbers \(\hat{\omega}\) and \(\hat{\varrho}\) to be the same.

The quantity \(w(\hat{\mu})\), which by \Go{en-eq-470-68}{(68)} appears in the characters \(\mkern-8mu\mon{Q}\), now has the meaning of a \emph{non-Euclidean measure of angle} in a metric based on \(F=0\). For the form \(F\) determines two distinct lines \(F=0\) in the \((x_1,x_2)\) plane, the asymptotes of the family of hyperbolas \(F=\text{const}\). We want to restrict the variables \(x_1\), \(x_2\) to one particular quadrant determined by the pair of asymptotes, namely the one in which
\[\frac{\hat{\mu}}{\hat{\omega}}>0,\quad\frac{\hat{\mu}'}{\hat{\omega}'}>0.\]
Call it the quadrant \((\hat{\omega})\). Let us now calculate the angle between two rays drawn from the origin through the points \(\hat{\mu}\), \(\hat{\nu}\) in this quadrant! We take as the absolute the degenerate conic \(F=0\), \(x_3=0\), that is, a pair of real points on the line at infinity. (This parabolic metric, incidentally, is the same one that underlies the old \Sp{Einstein-Minkowski} theory of relativity, defined by the \Sp{Lorentz} group in two variables.)

The measure of the angle is then
\[k\log\left(\frac{\hat{\mu}}{\hat{\nu}}:\frac{\hat{\mu}'}{\hat{\nu}'}\right).\]
If we choose the factor \(k\) so that the angle is \(=1\) for the rays through \(\hat{\mu}\) and \(\eta\hat{\mu}\), the measure of angle is just
\[w(\hat{\mu})-w(\hat{\nu}).\]

The asymptotic law proved in \Go{en-7-s7}{§ 7} thus reads here:

\NFolio{HE20}{51}The number of points \((x_1,x_2)\) that lie in the quadrant \((\hat{\varrho})\), belong to the angular region \(J\) of size \(\vartheta\), and satisfy
\[\hat{\mu}=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\equiv\hat{\varrho}\ModB{\mon{Q}},\quad|N(\hat{\mu})|=F(x_1,x_2)=\text{prime number}\leqq t\]
is asymptotically equal to
\[\frac{\vartheta}{h_0(Q)}\frac{t}{\log t};\]
\(\vartheta t\) is the non-Euclidean area of the part of \(J\) belonging to the region \(F\leqq t\), and this in turn is
\[\frac{Q\sqrt{d}}{\log|\eta|}\times\text{Euclidean area.}\]
From this it follows, finally, as in \Go{en-7-s9}{§ 9}:

Let \(V\) be a bounded two-dimensional domain in the \(x_1\)-\(x_2\) plane, of Euclidean area \(V\). Let \(V_t\) be the domain formed from \(V\) by dilation about the origin in the ratio \(1:t\). Suppose also that \(V\) is contained in the quadrant \((\hat{\varrho})\). The number of points \(x_1\), \(x_2\) in \(V_t\) for which
\[\hat{\mu}=\hat{\alpha}_1x_1+\hat{\alpha}_2x_2\equiv\hat{\varrho}\ModB{\mon{Q}}\text{ and }\hat{\mu}\text{ is prime,}\]
is asymptotically
\[\frac{Q\sqrt{d}}{h_0(Q)\log|\eta|}\frac{V_t}{\log V_t}.\]
The number of \(x_1\), \(x_2\) in \(V_t\) for which
\[|N(\hat{\mu})|=F(x_1,x_2)=\text{prime number}\]
(\(F\) is then \(>0\) because we are in the quadrant \((\hat{\varrho})\)) is asymptotically
\[\frac{Q\sqrt{d}}{h_0(Q)\log|\eta|}\cdot\varphi(Q)\frac{V_t}{\log V_t}.\]
We can also write \(z(t)\) in place of \(V_t\), if \(z(t)\) denotes the number of \emph{all} lattice points in \(V_t\).

\Right{\Sp{Göttingen}, April 1919.}
\Center{(Received April 29, 1919.)}
\selectlanguage{english}\frenchspacing
\UnitStart{8}{No. 8}{8. Modular functions, indefinite forms (1925)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1925), pp.~35--44}
\PaperTitle{\NFolio{HE25}{35}On a New Connection between Elliptic Modular Functions and Indefinite Quadratic Forms.}
\Center{By}
\Center{\textbf{E. Hecke} (Hamburg).}
\Center{Presented by E. \Sp{Landau} at the meeting of July 24, 1925.}
As is well known, the connection between elliptic modular functions and binary definite quadratic forms (that is, imaginary quadratic number fields) comes to light in two initially separate lines of thought. First, the one marked by the heading ``complex multiplication.'' Then again, definite quadratic forms serve to produce the most important individual modular functions. That is, to construct elliptic modular functions of a particular kind, whose existence may already be clear from general considerations, one gives series expansions whose terms are defined using integral definite quadratic forms in the summation variables as essential ingredients, as in theta series\Fn{It is a deeper fact that these functions of \Sp{one} variable also arise from the problem of complex multiplication for the double theta series, which originally have \Sp{three} independently varying moduli.}. In the classical system of elliptic modular functions created by \Sp{Klein}, \Sp{Fricke}, and \Sp{Hurwitz}, these series expansions play a decisive part, above all in constructing modular functions of higher level and the functions related to them, for example integrals of the first kind of level \(n\). The famous theory of class number relations due to \Sp{Hurwitz}, which shows us the significance of the coefficients of the expansions of these integrals, acquires concrete content only once we can give the integrals explicitly; so far this has been possible only for a few low levels, and precisely through series of the type just mentioned.

\NFolio{HE25}{36}It is quite different with \Sp{indefinite quadratic forms}. Here, so far, connections with the modular group and modular functions have been found only in isolated cases. They are rooted in the fact that real quadratic irrationalities occur as fixed points of the hyperbolic substitutions of the modular group. My investigations have now led me to the surprising fact \Sp{that the indefinite binary quadratic forms} (that is to say, \Sp{real quadratic fields}) \Sp{can be used to construct elliptic modular functions in just the same way as definite forms}; in particular, each real quadratic field yields infinitely many power series that, from the point of view of the theory of functions, are elliptic modular forms of dimension \((-1)\). The subgroup of the modular group to which they belong is a congruence subgroup mod. \(n\) (``subgroup of level \(n\)''), and the level \(n\) is divisible by the discriminant of the quadratic field. The situation is thus quite similar to that for definite forms. It is remarkable, incidentally, that nowhere in this theory does a real quadratic irrationality appear in its capacity as a fixed point of hyperbolic substitutions of the modular group.

This has very far-reaching consequences for arithmetic as well as for the theory of functions. For the latter, it gives us a second way of producing modular forms of dimension \((-1)\) (and hence of higher dimensions too), on an equal footing with the first, which uses definite forms. To produce modular forms of the second (and higher) negative dimensions---these are precisely the integrands of the first or third kind---we can also combine the two methods. On the other hand, general principles of the theory of functions tell us how many linearly independent forms there are of a given dimension and level. And so in certain cases we can infer that two functions arrived at in different ways are identical, which in turn yields arithmetical relations among the quadratic fields used to construct them. The relations involve either only real quadratic fields or only imaginary ones, or else---and this is what is new---they link real and imaginary fields in a way that is not yet understood. Of particular interest are the modular forms \NFolio{HE25}{37}of dimension \(-2\) produced by the new method. They give the integrals of the first kind directly; and so, by \Sp{Hurwitz}, their coefficients of expansion, formed with indefinite quadratic forms, must enter into the class number relations.

In what follows I would like to sketch the outlines of this theory and give two examples of the identities just mentioned. One, a new representation of the twelfth root of the discriminant, can also be derived after the fact by purely arithmetical means, but only by a very complicated argument; the other, by contrast, I cannot explain with only the arithmetical means available so far. A fuller account of the theory is to appear elsewhere.

It may make things easier to follow if I say at the outset that behind the transformation formulas for the new series lies the functional equation of the zeta functions of the quadratic field, though it does not appear explicitly.

Let a real quadratic field \(K(\sqrt{D})\) with discriminant \(D\) be given, and let \(Q\) be a positive rational integer. A ``unit mod. \(\lambda\)'' (where \(\lambda\) is an integer in \(K \neq 0\)) means any unit of \(K\) that is totally positive and \(\equiv 1 \Mod{\lambda}\); two numbers in \(K\) are called associates mod. \(\lambda\) if their quotient is a unit mod. \(\lambda\). Finally, let \(\alpha\) be any integer in \(K\). We then consider the following function of the complex variable \(\tau\):
\[\EqKey{en-eq-489-1}\vartheta(\tau; \alpha, Q\sqrt{D}) = \sum_{\substack{\mu\equiv\alpha\,(Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} e^{\frac{2\pi i\tau}{QD}|\mu\mu'|} \operatorname{sgn}\mu. \tag{1}\]
Here the summation variable \(\mu\) runs through the integers of \(K\) (\(\mu'\) is the conjugate) that are \(\equiv\alpha \Mod{Q\sqrt{D}}\), but only through nonassociate numbers of this kind mod. \(Q\sqrt{D}\); \(\operatorname{sgn}\mu\) is the sign \(\pm 1\) of \(\mu\), and \(\operatorname{sgn} 0 = 0\). (If \(\mu_1\) and \(\mu_2\) are associates mod. \(Q\sqrt{D}\), then \(\operatorname{sgn}\mu_1\) and \(\operatorname{sgn}\mu_2\) obviously have the same value.) The series thus has a well-defined value when the imaginary part of \(\tau\) is positive and represents an analytic function of \(\tau\) there, which, incidentally, may vanish identically. From this one series we isolate the two parts that result when we further restrict the numbers \(\mu\) by the additional condition ``\(\mu\mu' > 0\)'' or by the other condition ``\(\mu\mu' < 0\),'' and so arrive at the two functions \NFolio{HE25}{38}\[\begin{aligned} \vartheta_{+}(\tau; \alpha, Q\sqrt{D}) &= \frac{\vartheta(\tau; \alpha, Q\sqrt{D}) + \vartheta(\tau; \alpha', Q\sqrt{D})}{2} \\ &= \sum_{\substack{\mu\equiv\alpha\,(Q\sqrt{D}),\ \mu\mu' > 0 \\ (\mu)_{Q\sqrt{D}}}} e^{\frac{2\pi i\tau}{QD}|\mu\mu'|} \operatorname{sgn}\mu \end{aligned}\]
and
\[\begin{aligned} \vartheta_{-}(\tau; \alpha, Q\sqrt{D}) &= \frac{\vartheta(\tau; \alpha, Q\sqrt{D}) - \vartheta(\tau; \alpha', Q\sqrt{D})}{2} \\ &= \sum_{\substack{\mu\equiv\alpha\,(Q\sqrt{D}),\ \mu\mu' < 0 \\ (\mu)_{Q\sqrt{D}}}} e^{\frac{2\pi i\tau}{QD}|\mu\mu'|} \operatorname{sgn}\mu. \end{aligned}\]
For simplicity we will treat the two functions together from now on, reading formulas of the form
\[\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \frac{\vartheta(\tau; \alpha, Q\sqrt{D}) \pm \vartheta(\tau; \alpha', Q\sqrt{D})}{2} \tag{2}\]
with the understanding that we are to take either the upper signs throughout or the lower signs throughout.

We are now interested in how these functions of \(\tau\) behave under the substitutions of the modular group, and we first note that for every rational integer \(n\) we have
\[\EqKey{en-eq-490-3}\vartheta_{\pm}(\tau + n; \alpha, Q\sqrt{D}) = e^{\pm\frac{2\pi i n\alpha\alpha'}{QD}} \vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}). \tag{3}\]
The behavior of these functions under the substitution \(-\frac{1}{\tau}\) is described by the following fundamental theorem:

\emph{Main Theorem 1: The following transformation formula holds:}
\[\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \frac{-1}{\tau Q\sqrt{D}} \sum_{\varrho \text{ mod } Q\sqrt{D}} e^{-2\pi i S\left(\frac{\alpha\varrho}{QD}\right)} \vartheta_{\pm}\left(\frac{-1}{\tau}; \varrho, Q\sqrt{D}\right).\]
\emph{In this sum \(\varrho\) runs through any complete residue system} mod. \emph{\(Q\sqrt{D}\) in \(K\); \(S(\lambda)\) denotes the trace \(\lambda + \lambda'\); and by known theorems}
\[e^{2\pi i S\left(\frac{\alpha\varrho}{QD}\right)}\]
\emph{depends only on the residue class} mod. \emph{\(Q\sqrt{D}\) to which the number \(\alpha\varrho\) belongs. \(\sqrt{D}\) is always the positive value.}

\NFolio{HE25}{39}The proof of this theorem is of course at the heart of the whole theory. We prove it by going back to the functions \(\vartheta\) without subscripts (Eq. \Go{en-eq-489-1}{(1)}) and proving a similar transformation formula for them. In fact, these functions come from theta functions of two variables
\[\EqKey{en-eq-492-4}\sqrt{t} \sum_{\mu\equiv\alpha\,(Q\sqrt{D})} e^{-(t\mu^2 + t'\mu'^2)} \mu \tag{4}\]
when we form their Fourier expansion about the point \(t = t' = 0\), following the principle I have used so often: The function \Go{en-eq-492-4}{(4)} does not change if we replace \(t\), \(t'\) by \(\eta^2 t\), \(\eta'^2 t'\), where \(\eta\) is the fundamental unit mod. \(Q\sqrt{D}\). A Fourier expansion must therefore exist, and its constant term is precisely our function \(\vartheta\) from Eq. \Go{en-eq-489-1}{(1)}. Once we have reduced the problem to theta functions of two variables in this way, the main theorem follows at once from the known transformation formula for these theta functions.

This reduction is most easily made using the readily proved integral formula
\[e^{-2\pi u} = \sqrt{u} \int_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi u(e^{v} + e^{-v})} dv,\]
from which it follows further, for \(\mu\mu' \neq 0\), that
\[e^{-2\pi u|\mu\mu'|} = |\mu|\sqrt{u} \int_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi u(\mu^2 e^{v} + \mu'^2 e^{-v})} dv.\]
Multiplying by \(\operatorname{sgn}\mu\) turns \(|\mu|\) on the right into the factor \(\mu\). Then, when we substitute this value into each term of our series \(\vartheta\) and use the procedure familiar from the zeta function, it is precisely the double theta series \Go{en-eq-492-4}{(4)} that appears in the integrand; its transformation formula gives at once the main theorem just stated.

From this and Eq. \Go{en-eq-490-3}{(3)} we get a further equation for the behavior under arbitrary modular substitutions,
\[\EqKey{en-eq-494-5}\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \frac{1}{c\tau + d} \sum_{\varrho \text{ mod } Q\sqrt{D}} c_{\varrho}\left(\alpha; \begin{matrix} a & b \\ c & d \end{matrix}\right) \vartheta_{\pm}\left(\frac{a\tau + b}{c\tau + d}; \varrho, Q\sqrt{D}\right), \tag{5}\]
where \(a\), \(b\), \(c\), \(d\) are rational integers with determinant 1 and the coefficients \(c_{\varrho}(\ldots)\) are independent of \(\tau\).

If we introduce homogeneous variables \(\omega_1\), \(\omega_2\) in place of \(\tau\), this \NFolio{HE25}{40}means that the functions
\[\omega_2^{-1}\vartheta_{\pm}\left(\frac{\omega_1}{\omega_2}; \alpha, Q\sqrt{D}\right)\]
are homogeneous functions of \(\omega_1\), \(\omega_2\) of dimension \(-1\), and themselves undergo a homogeneous linear substitution under homogeneous modular substitutions of \(\omega_1\), \(\omega_2\). Thus for fixed \(Q\), \(D\), the \(|N(Q\sqrt{D})| = Q^2 D\) functions \(\vartheta_{+}(\tau; \alpha, Q\sqrt{D})\) for the different \(\alpha\) transform homogeneously among themselves, and likewise the functions \(\vartheta_{-}(\tau; \alpha, Q\sqrt{D})\) among themselves. A closer examination then shows:

\emph{For the subgroup of the modular group given by \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) with}
\[c \equiv 0 \Mod{QD},\]
\emph{we have}
\[\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}) = \left(\frac{D}{|d|}\right) \frac{e^{\mp 2\pi i\frac{bd\alpha\alpha'}{QD}}}{c\tau + d} \vartheta_{\pm}\left(\frac{a\tau + b}{c\tau + d}; d\alpha, Q\sqrt{D}\right).\]
Here \(\left(\frac{D}{n}\right)\) is the generalized Legendre residue symbol.

If we assume still more about the coefficients of the substitution, the last formula gives:

\emph{Main Theorem 2: If \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) is a substitution in the principal congruence subgroup \(\Gamma(QD)\)} mod. \emph{\(QD\), that is, if}
\[a \equiv d \equiv 1, \quad b \equiv c \equiv 0 \Mod{QD},\]
\emph{then}
\[\vartheta_{\pm}\left(\frac{a\tau + b}{c\tau + d}; \alpha, Q\sqrt{D}\right) = (c\tau + d)\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D}).\]
\emph{In homogeneous notation the functions \(\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D})\) are thus modular forms of dimension \(-1\) and level \(QD\).}

For a prime level \(n\), then, the only way to get modular forms by this method is to set \(n = QD\), with \(Q = 1\), \(D = n\). Now a simple arithmetical consideration shows \Sp{that all these functions vanish identically}. That is one reason why such modular forms do not appear at all at low levels. The arithmetical criteria a field must satisfy for the method above to give nonvanishing modular forms are easy to formulate, and we see in this way that at any rate, for every field \(K\), \NFolio{HE25}{41}we can construct infinitely many nonvanishing modular forms by suitable choices of \(Q\).

All these forms of dimension \(-1\) have another property in common: the constant term is absent from every \(\vartheta_{\pm}(\tau)\), so it follows from \Go{en-eq-494-5}{(5)} that these functions vanish at every rational boundary point. From this, in turn, we get the following

\emph{Theorem. The product of \(\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D})\) with any entire modular form of dimension \(-1\) and level \(QD\) that remains finite at all rational points is a modular form of dimension \(-2\) and level \(QD\) that vanishes at all rational points, and so yields, on integration with respect to \(\tau\), an integral of the first kind of level \(QD\).}

By ``integrals of the first kind of level \(n\)'' we mean the following. The group \(\Gamma(n)\) has a fundamental domain that, viewed in abstracto as a closed Riemann surface, has finite genus and thus defines an algebraic configuration. There are integrals of the first kind belonging to that configuration, and these are finally considered as functions of \(\tau\). As such they are regular in the interior of the upper half-plane and also at all rational boundary points, when expressed in the local uniformizing parameters fixed in the usual way, and they change by additive constants under the substitutions of \(\Gamma(n)\).

In finding integrals of the first kind we can also lower the level as follows. If 3 or 4 divides the discriminant \(D\), but 8 does not, the structure of the group of norm residues mod. 3 and mod. 4 lets us form linear combinations of the \(\vartheta_{\pm}(\tau; \alpha, Q\sqrt{D})\) that are already ``adjoint'' to the levels \(\frac{QD}{3}\) or \(\frac{QD}{4}\) or \(\frac{QD}{12}\), in the terminology of Klein-Fricke; that is, they change only by factors that are roots of unity under the groups of these levels. Suitable products of such functions are then absolutely invariant under these groups.

For a closer discussion of these functions it is convenient to include from the start the already known series arising from \Sp{imaginary quadratic} fields. For this purpose we may introduce, for a \Sp{negative} discriminant \(D\), the function
\[\EqKey{en-eq-504-6}\vartheta(\tau; \alpha, Q\sqrt{D}) = \sum_{\mu\equiv\alpha\,(Q\sqrt{D})} e^{\frac{2\pi i\tau}{|QD|}|\mu\mu'|} \quad (D < 0). \tag{6}\]
\NFolio{HE25}{42}Here \(\mu\) runs through all integers of the imaginary field \(K(\sqrt{D})\) that are \(\equiv\alpha \Mod{Q\sqrt{D}}\). These series have transformation properties very similar to those of the series above from the theory of real fields, except that they do not vanish at every rational boundary point. In combination with the other series, however, they can be used to construct integrals of the first kind of level \(|QD|\).

I will give two examples in closing.

1. \Sp{Example}: The function
\[\vartheta_{+}(\tau; 1, \sqrt{12}) = \sum_{\substack{\mu\equiv 1\,(\sqrt{12}),\ \mu\mu' > 0 \\ (\mu)_{\sqrt{12}}}} e^{\frac{2\pi i\tau}{12}|\mu\mu'|} \operatorname{sgn}\mu\]
is not identically 0, and the other series for the modulus \(\sqrt{12}\) differ from it only by a constant factor. From what was proved above we get the two equations
\[\begin{aligned} \vartheta_{+}(\tau + 1; 1, \sqrt{12}) &= e^{\frac{2\pi i}{12}} \vartheta_{+}(\tau; 1, \sqrt{12}) \\ \vartheta_{+}\left(-\frac{1}{\tau}; 1, \sqrt{12}\right) &= -i\tau\,\vartheta_{+}(\tau; 1, \sqrt{12}). \end{aligned}\]
But exactly the same equations hold for the twelfth root of the discriminant \(\sqrt[12]{\Delta(\tau)}\), where
\[\sqrt[12]{\Delta(\tau)} = e^{\frac{2\pi i\tau}{12}} \prod_{n=1}^{\infty} \left(1 - e^{2\pi in\tau}\right)^2.\]

A simple argument from the theory of functions therefore gives the \Sp{identity of the two functions}:
\[\sqrt[12]{\Delta(\tau)} = \vartheta_{+}(\tau; 1, \sqrt{12}). \tag{7}\]
But we have long known\Fn{Cf., for example, H. Weber, Ellipt. Funktionen und algebraische Zahlen, 2nd ed., 1908, § 34.} another series expansion of \(\sqrt[12]{\Delta}\):
\[\EqKey{en-eq-507-8}\sqrt[12]{\Delta(\tau)} = \sum_{m,n=-\infty}^{+\infty} (-1)^{m+n} e^{\frac{\pi i\tau}{12}((6m+1)^2 + (6n+1)^2)}. \tag{8}\]
Comparing the two series thus gives a relation between the representations of a rational integer \(k\) in the form \NFolio{HE25}{43}\[k = x^2 - 3y^2, \text{ where } x + \sqrt{3}\,y \equiv 1 \Mod{2\sqrt{3}}\]
and in the form
\[k = \frac{(6m+1)^2 + (6n+1)^2}{2} = \frac{1}{2} N((6m+1) + i(6n+1)).\]
This relation, and with it the identity of the two series, can also be derived arithmetically. In fact, using the law of quadratic reciprocity in \(K(\sqrt{3})\), we can show that the series \(\vartheta_{+}\) can also be written in terms of the quadratic residue symbol \(\{-\}\) in \(K(\sqrt{3})\) as follows:
\[\EqKey{en-eq-507-9}\vartheta_{+}(\tau; 1, \sqrt{12}) = \sum_{(\mu)} \left\{\frac{\sqrt{12}}{\mu}\right\} e^{\frac{2\pi i\tau}{12}|\mu\mu'|}, \tag{9}\]
where \(\mu\) runs through the distinct principal ideals in \(K(\sqrt{3})\). If we now consider the Dirichlet series \(\sum \frac{a_n}{n^s}\) instead of the power series \(\sum a_n x^n\), which of course comes to the same thing for the question of whether the identity holds, we see that the Dirichlet series corresponding to \Go{en-eq-507-9}{(9)} is the \(L\)-series that occurs when we express the zeta function of the field of degree 4, \(K(\sqrt[4]{12})\), in terms of the \(L\)-series of the field \(K(\sqrt{3})\). But the field \(K(\sqrt[4]{12})\) can also be obtained as the real subfield of its Galois field \(K(i, \sqrt[4]{12})\), which in turn is a relatively Abelian field over the field \(K(i)\). Since we know the decomposition laws for this field as well, we get a second representation of the zeta function of \(K(\sqrt[4]{12})\), and this leads to just the series \Go{en-eq-507-8}{(8)}.

The proof from the theory of functions is obviously considerably simpler.

2. \Sp{Example}: The second example is of a different kind. We consider the group \(\Gamma_0(21)\) of modular substitutions \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) with \(c \equiv 0\,(21)\). It has genus 1, and with the means developed above we get the corresponding integral of the first kind by integrating with respect to \(\tau\) the function
\[f(\tau) = \vartheta(\tau; -7 + \sqrt{-7}, 3\sqrt{-7})\cdot \vartheta_{+}(\tau; 7, \sqrt{21}).\]
This is the product of a series from the real field \(K(\sqrt{21})\) and one from the imaginary field \(K(\sqrt{-7})\) (Eq. \Go{en-eq-504-6}{(6)}). On the other hand, \Sp{Fricke}\Fn{R. Fricke, Die ellipt. Funktionen u. ihre Anwendungen, Leipzig, 1922, vol. II, p. 441.} represented this integrand of the first kind as a product \NFolio{HE25}{44}of two series from the imaginary field \(K(\sqrt{-21\cdot 4})\). Equating the corresponding coefficients gives a new relation between the three fields
\[K(\sqrt{-7}), \quad K(\sqrt{21}), \quad K(\sqrt{-21})\]
that, it seems, lies outside the scope of what is known so far about the multiplicative theory of numbers in these fields.

I will give a detailed account of generalizations and applications of the ideas sketched here in a more extensive publication.

\selectlanguage{english}\frenchspacing
\UnitStart{9}{No. 9}{9. On the Theory of Elliptic Modular Functions (1926)}
\Source{\emph{Math.\ Ann.} 97 (1926), pp.~210--242}
\PaperTitle{\NFolio{HE26a}{210}On the Theory of Elliptic Modular Functions.}
\Center{By}
\Center{E. Hecke in Hamburg.}
In the theory of modular functions, once the notion of an ``entire modular form of level \(n\) and dimension \(-k\)'' has been introduced, a principal problem is to construct a complete system of linearly independent modular forms of given dimension and level. As is well known, by an entire modular form of level \(n\) and dimension \(-k\) one means an analytic function \(F\) of \(\omega_1\), \(\omega_2\) with the following properties:

1. \(F(\omega_1, \omega_2)\) is regular and single-valued for all values of \(\omega_1\), \(\omega_2\) for which \(\tau = \frac{\omega_1}{\omega_2}\) has positive imaginary part.

2. \(F(\lambda\omega_1, \lambda\omega_2) = \lambda^{-k} F(\omega_1, \omega_2)\) for all \(\lambda \neq 0\).

3. \(F(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2) = F(\omega_1, \omega_2)\) if \(a\), \(b\), \(c\), \(d\) are rational integers with
\[\begin{gathered} ad - bc = 1, \\ a \equiv d \equiv 1, \quad b \equiv c \equiv 0\ \ModB{\mon{n}}. \end{gathered}\]
These linear substitutions form the ``principal congruence group of level \(n\),'' which we will call \(\Gamma(n)\) from now on; let the full modular group, that is, \(\Gamma(1)\), be called \(\Gamma\).

4. In addition, the behavior at the boundary of the upper half-plane of the variable \(\tau\) must be as follows. The function
\[F(\tau) = \omega_2^k F(\omega_1, \omega_2)\]
has, in a neighborhood of \(\tau = \infty\), a power series expansion
\[F(\tau) = \sum_{m=0}^{\infty} c_m e^{2\pi i\frac{m\tau}{n}}\]
in which no negative exponents \(m\) occur; and the corresponding condition is to hold at every rational boundary point \(\tau\): if \(a\), \(b\), \(c\), \(d\) are the coefficients \NFolio{HE26a}{211}of an arbitrary substitution in \(\Gamma\), then in a neighborhood of the rational point \(\tau = -\frac{d}{c}\) there must be a power series expansion
\[(c\omega_1 + d\omega_2)^k F(\omega_1, \omega_2) = (c\tau + d)^k F(\tau) = \sum_{m=0}^{\infty} c_m' e^{2\pi i\frac{m}{n}\frac{a\tau + b}{c\tau + d}}\]
in which again no negative exponents \(m\) occur. In short: at every rational point \(\tau = r\), the function \((\tau - r)^k F(\tau)\) is to be regular in the ``local uniformizing parameter'' belonging to \(r\).

When there is no risk of misunderstanding, we will also use the name ``modular form'' for the function \(F(\tau)\) written in inhomogeneous notation.

It is easy to find the upper bound
\[1 + \frac{\mu k}{12}\]
for the number of linearly independent entire modular forms of level \(n\) and dimension \(-k\), where \(\mu\) is the index of \(\Gamma(n)\) in \(\Gamma\). But the exact number is given only by the Riemann--Roch theorem applied to the algebraic configuration defined by \(\Gamma(n)\), and so requires a knowledge of the integrals of the first kind of this configuration. Now the integrals of the first kind, in turn, are precisely the functions of \(\tau\) that arise by integrating certain entire modular forms of dimension \(-2\) with respect to \(\tau\): namely, just those forms of level \(n\) that vanish at all rational points. Thus the number of linearly independent entire modular forms of dimension \(-2\) and level \(n\) that vanish at all rational points is equal to the genus \(p\) of the configuration \(\Gamma(n)\), which, incidentally, has the value\Fn{For the details of this theory, see the detailed account by Klein and Fricke, Vorlesungen über die Theorie der elliptischen Modulfunktionen, 2 vols., Leipzig 1890.}
\[p = 1 + \frac{\mu(n-6)}{12n},\]
where the index \(\mu\) of the group \(\Gamma(n)\) for \(n > 2\) is
\[\mu = \frac{n^3}{2} \prod_{q|n} \left(1 - \frac{1}{q^2}\right).\]
Here \(q\) runs through the distinct prime divisors of \(n\).

So far, complete systems of modular forms have been exhibited in transcendental form, by giving their power series expansions, only for a few low values of the dimension and level. The \NFolio{HE26a}{212}difficulty and significance of this problem show up already in the fact that the coefficients of the expansions of the integrals of the first kind, that is, of the forms of dimension \((-2)\), occur in Hurwitz's class number relations, which cannot be written out explicitly until the integrals of the first kind are known. This fact, like the examples found so far, suggests that the rule for forming such series is determined in essence by arithmetical notions, and that one must therefore try to find in higher arithmetic general principles for constructing modular forms. Until now, functions of this kind have either been put together from theta series of one variable (which in this context are to be called many-valued forms of dimension \(-\frac{1}{2}\)), or else one has made use of division values of the Weierstrass functions \(\wp\) and \(\wp'\). Klein, Fricke, and Hurwitz then took a more systematic path by investigating the functions \(X_{\lambda}(u, \omega_1, \omega_2)\), a generalization of the \(\sigma\)-function; this path leads in the end to theta series of two variables whose three moduli are in rational proportion. The simplest modular forms defined in this way are of dimension \(-1\). The double theta series bring definite binary quadratic forms with integer coefficients into the theory, and it now seems necessary to start from this side, that is, from the theory of imaginary quadratic number fields, and formulate the most general approach possible here. This has not yet been done. Rather, the Klein--Hurwitz series turn out to be only a fraction of a system of similarly formed series, though to master them one really does need the language and methods of algebraic number theory.

Alongside the division values of the functions \(\wp\) and \(\wp'\), the division values of the Weierstrass \(\zeta\)-function have an equal claim and in a certain respect are even more fundamental. These are modular forms of dimension \(-1\) which, curiously enough, are passed over altogether even in Klein and Fricke's systematic account and are otherwise used only occasionally. The rule for forming the power series of these division values belongs to the rational number field, and it is most remarkable that the function-theoretic problem of giving all the linear relations between these functions and the double theta series has an exact arithmetical counterpart in the theory of classes and genera in imaginary quadratic number fields. The most important links in this chain of reasoning are already to be found---though in another guise---in Dirichlet's classic papers; not until half a century later were these ideas taken up again by \NFolio{HE26a}{213}H. Weber\Fn{Zahlentheoretische Untersuchungen aus dem Gebiet der elliptischen Funktionen, Göttinger Nachr. 1893, I. II. III.}, who gives a systematic but by no means definitive account of the elements of this connection.

Recent investigations and findings in analytic number theory now suggest making arithmetic the starting point from the outset when we construct elliptic modular forms. Just as the Mellin integral takes us from the Riemann zeta function and its functional equation to the theta function (thus a modular form of dimension \(-\frac{1}{2}\)) and its transformation formula, so too the Mellin integral
\[e^{-t} = \frac{1}{2\pi i} \int\limits_{2-i\infty}^{2+i\infty} \frac{\Gamma(s)}{t^s} ds\]
takes us from the zeta functions \(\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\) of the higher number fields to power series \(\sum\limits_{n=1}^{\infty} a_n e^{-tn}\) with a functional property corresponding to the functional equation of the zeta functions. Now, as soon as the \(\Gamma\)-factor in this functional equation, which generally has the form
\[\Gamma\left(\frac{s}{2}\right)^a \Gamma\left(\frac{s+1}{2}\right)^b \Gamma(s)^c,\]
is essentially identical with \(\Gamma(s)\), the power series \(\sum a_n e^{-nt}\) will have the property of changing in a very simple way when we pass from \(t\) to \(\frac{1}{t}\). But this occurs only for the following fields:

1. The most immediate case is that of imaginary quadratic fields, where the \(\Gamma\)-factor already has the form \(\Gamma(s)\); the corresponding power series are the series
\[\sum_{\mu} e^{2\pi i\tau\mu\mu'},\]
where \(\mu\) runs through all the integers (or only certain residue classes) of an imaginary quadratic field (\(\mu'\) is the conjugate). The series turns out to be an elliptic modular form of dimension \(-1\) whose level is related to the discriminant of the field. These are the \emph{double theta series} mentioned above.

2. The functional equation of the \(L\)-series in the rational number field has as its \(\Gamma\)-factor either just \(\Gamma\left(\frac{s}{2}\right)\) or just \(\Gamma\left(\frac{s+1}{2}\right)\); since
\[\Gamma\left(\frac{s}{2}\right) \cdot \Gamma\left(\frac{s+1}{2}\right) = 2^{1-s}\sqrt{\pi}\,\Gamma(s),\]
\NFolio{HE26a}{214}products of \(L\)-series of different types give a power series that changes only by a factor const. \(\times \frac{1}{t}\) when we pass from \(t\) to \(\frac{1}{t}\), and that does in fact turn out to be an elliptic modular form of dimension \((-1)\). Its level is determined by the moduli of the two \(L\)-series. The series so formed are precisely the \emph{division values of the Weierstrass \(\zeta\)-function}.

3. Finally, in a real quadratic field there are only the following three possibilities for the \(\Gamma\)-factors in the functional equation of the zeta functions:
\[\Gamma\left(\frac{s}{2}\right)^2; \quad \Gamma\left(\frac{s+1}{2}\right)^2; \quad \Gamma\left(\frac{s}{2}\right) \cdot \Gamma\left(\frac{s+1}{2}\right).\]
While the first two are of no use for our question, the third does indeed give a power series whose rule of formation comes from the real quadratic field in question and which turns out to be a \emph{new elliptic modular form of dimension \(-1\)}.

This exhausts all the possibilities that come into consideration for our problem. And so it turns out that the two previously known types of modular forms arise systematically from this approach, but that it also defines a new class of functions.

In the present paper\Fn{I gave a sketch of the investigations presented here in detail in a note in Gött. Nachr. 1925: ``Über einen neuen Zusammenhang zwischen elliptischen Modulfunktionen und indefiniten quadratischen Formen.''} I now give---independently of the theory of zeta functions---the definition and basic properties of these functions. I also deal here with the already known functions from the rational and imaginary quadratic fields, both to have the necessary formulas at hand for later use and because the approach used up to now is not yet general enough. I carry the investigation to the point where we see that the three types of functions really are independent of one another: it is not possible to represent every series of the first type as a linear combination of series of the second type, or conversely. But the newly defined series from real quadratic fields, too, form a necessary and unavoidable part of the theory of elliptic modular forms, \emph{since they cannot be represented as linear combinations of series of the first and second types}.

Whether this gives the complete system of elliptic modular forms of dimension \((-1)\) for arbitrary level is still an open question, which in general can be decided only by constructing the integrals of the first kind, that is, the \NFolio{HE26a}{215}forms of dimension \((-2)\). But quadratic combinations of the forms of dimension \(-1\) are, of course, forms of dimension \((-2)\), so in any event the means developed here give new, previously unknown integrals of the first kind. They do not seem to me to exhaust the possibilities, however, for by a quite different approach, which seems to me to be of general significance for the theory of automorphic functions and which likewise comes from arithmetic, I have found elliptic modular forms that cannot all be reduced to those already known.

The significance of the new series of type 3 lies, on the one hand, in the proof they afford that the means used so far certainly do not suffice to construct all elliptic modular forms of dimension \(-1\); on the other hand, these functions also have a significance of their own, for the periods of certain integrals of the first kind turn out to be very closely related to the numerical values of these functions at arguments of the kind that occur in the theory of complex multiplication.

Modular forms of dimension \(-k\) with \(k \geqq 2\) will be investigated in a further paper.

\Head{\SecKey{9-s1}\HeadMark{9-h531}{§ 1. The Definition of the Series from Real Quadratic Fields and the Question of When They Vanish Identically}§ 1.\NL The Definition of the Series from Real Quadratic Fields and the Question of When They Vanish Identically.}
Let \(K(\sqrt{D})\) be a real quadratic field of discriminant \(D\), let \(\mathfrak{a}\) be an integral ideal in \(K\), let \(N(\mathfrak{a})\) be the norm of \(\mathfrak{a}\) in \(K\),
\[|N(\mathfrak{a})| = A, \quad \mathfrak{a} \neq 0,\]
and let \(\varrho\) be an integer in \(K\) with
\[\varrho \equiv 0\ \ModB{\mon{\mathfrak{a}}}.\]
Finally, let \(Q\) be a positive rational integer. A prime on a number or ideal denotes passage to its conjugate. By a ``unit mod \(Q\sqrt{D}\)'' we mean any unit in \(K\) that is totally positive and \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\). Correspondingly, two numbers in \(K\) are called ``associated mod \(Q\sqrt{D}\)'' if they differ only by a factor that is a unit mod \(Q\sqrt{D}\). The notation
\[(\mu)_{Q\sqrt{D}}\]
attached to a summation sign is to mean that the summation variable \(\mu\) runs only through a system of numbers nonassociated mod \(Q\sqrt{D}\) (possibly with further properties listed). Finally, for real \(x\) let \NFolio{HE26a}{216}\[\begin{aligned} \operatorname{sgn} x &= \frac{x}{|x|} = \pm 1 \quad (x \neq 0), \\ \operatorname{sgn} 0 &= 0. \end{aligned}\]
Now if we bear in mind that
\[\mu \equiv \lambda\ \ModB{\mon{Q\sqrt{D}}}, \quad \operatorname{sgn}\mu = \operatorname{sgn}\lambda \text{ and } \mu\mu' = \lambda\lambda'\]
whenever \(\mu\) and \(\lambda\) are associated mod \(Q\sqrt{D}\), we see that for every \(\tau\) with positive imaginary part the series
\[\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} \operatorname{sgn}\mu \cdot e^{\frac{2\pi i\tau|\mu\mu'|}{AQD}}\]
has a well-defined meaning and defines an analytic function of \(\tau\) here, which we denote by \(\Phi\). Thus, in the sum, \(\mu\) is to run through a complete system of integers in \(K\) that are nonassociated mod \(Q\sqrt{D}\) and are \(\equiv \varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}\). Our aim is to understand the function that arises from the series \(\Phi\) when we add the condition \(\mu\mu' > 0\) to the summation; this gives the function
\[\EqKey{en-eq-532-1}\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}},\ \mu\mu' > 0}} \operatorname{sgn}\mu \cdot e^{2\pi i\frac{\tau|\mu\mu'|}{AQD}}. \tag{1}\]
The analogous series with the summation condition \(\mu\mu' < 0\) gives nothing new, since we can plainly get it from \Go{en-eq-532-1}{(1)} in the form
\[\vartheta(\tau; \varrho\lambda, \mathfrak{a}\lambda, Q\sqrt{D}),\]
where \(\lambda\) is an integer of negative norm.

Plainly, the functions \(\Phi\), \(\vartheta\) depend on the arguments \(\varrho\), \(\mathfrak{a}\) (which, by convention, are always subject to the condition \(\varrho \equiv 0\ \ModB{\mon{\mathfrak{a}}}\)) in such a way that \(\varrho\) matters only mod \(\mathfrak{a}Q\sqrt{D}\) and \(\mathfrak{a}\) only through its narrow or ordinary ideal class. For clearly
\[\Phi(\tau; \varrho\lambda, \mathfrak{a}\lambda, Q\sqrt{D}) = \operatorname{sgn}\lambda \cdot\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D})\]
if \(\lambda\) is an integer or fraction \(\neq 0\) in the field such that \(\mathfrak{a}\lambda\) is an integral ideal, and
\[\vartheta(\tau; \varrho\lambda, \mathfrak{a}\lambda, Q\sqrt{D}) = \operatorname{sgn}\lambda \cdot \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) \tag{2}\]
if
\[\lambda\lambda' > 0, \quad \mathfrak{a}\lambda \text{ integral.}\]
\NFolio{HE26a}{217}If, further, \(\eta\) is an arbitrary unit in \(K\), then
\[\Phi(\tau; \varrho\eta, \mathfrak{a}, Q\sqrt{D}) = \operatorname{sgn}\eta \cdot \Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}). \tag{3}\]
By contrast, for a unit \(\eta\) we have
\[\EqKey{en-eq-533-4}\vartheta(\tau; \varrho\eta, \mathfrak{a}, Q\sqrt{D}) = \operatorname{sgn}\eta \cdot \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \text{ if } \eta\eta' = +1. \tag{4}\]

It is easy to see how \(\Phi\) and \(\vartheta\) are related: in the \(\Phi\)-series replace the summation variable \(\mu\) by \(\lambda'\) and then pass to \(\varrho'\), \(\mathfrak{a}'\). This gives
\[\EqKey{en-eq-534-5}\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) + \Phi(\tau; \varrho', \mathfrak{a}', Q\sqrt{D})}{2} \tag{5}\]
and, conversely,
\[\EqKey{en-eq-534-5a}\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) + \vartheta(\tau; \varrho\sqrt{D}, \mathfrak{a}\sqrt{D}, Q\sqrt{D}). \tag{5a}\]
For passage to the conjugate class we also have
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \vartheta(\tau; \varrho', \mathfrak{a}', Q\sqrt{D}).\]

The first and most important question is when the series \(\vartheta\) vanish identically.

\textbf{Theorem 1.} If there is a unit \(\varepsilon\) that is negative and \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\), then all the series \(\vartheta\) and \(\Phi\) for this \(Q\), \(D\) vanish identically. Conversely, if there is no such unit for \(Q\), \(D\), then at least one series \(\vartheta\) is not 0, namely \(\vartheta(\tau; 1, 1, Q\sqrt{D}) \not\equiv 0\).

For if \(\varepsilon\) is a negative unit and \(\equiv 1\,(Q\sqrt{D})\), then
\[\begin{aligned} &\varrho\varepsilon \equiv \varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}, \\ &\Phi(\tau; \varrho, \ldots) = \Phi(\tau, \varrho\varepsilon, \ldots) = \operatorname{sgn}\varepsilon \cdot \Phi(\tau, \varrho, \ldots); \end{aligned}\]
hence \(\Phi(\tau; \varrho \ldots)\), and so also all the \(\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D})\) for this \(Q\), \(D\), are identically 0. Conversely, if every unit that is \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\) is positive, then in
\[\vartheta(\tau; 1, 1, Q\sqrt{D}) = \sum_{\substack{\mu\equiv 1\,(Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}},\ \mu\mu' > 0}} \operatorname{sgn}\mu\, e^{2\pi i\frac{\tau|\mu\mu'|}{QD}}\]
the term with \(N(\mu) = 1\) occurs only once, and with a positive factor at that, so \(\vartheta(\tau; 1, 1, Q\sqrt{D}) \not\equiv 0\).

Thus if, for example, the norm of the fundamental unit \(\varepsilon\) in \(K(\sqrt{D})\) is \(-1\), then \(-\varepsilon^2 \equiv 1\,(\sqrt{D})\), so all the series with \(Q = 1\) vanish for these fields. We will show that the functions \(\vartheta\) are modular forms of level \(QD\), and it follows that \emph{at prime levels \(QD\) the \(\vartheta\) vanish identically.}

\NFolio{HE26a}{218}The condition in Theorem 1 for the \(\vartheta\) not all to vanish is equivalent to the following: ``\(\operatorname{sgn}\lambda\)'' is to be an ideal class character mod \(Q\sqrt{D}\). This is necessary and sufficient for at least one \(\vartheta\) for this \(Q\), \(D\) not to vanish identically.

We can now see as follows that in every real field \(K(\sqrt{D})\) there are infinitely many series \(\vartheta(\tau; 1, 1, Q\sqrt{D})\) that do not vanish identically:

Choose a prime ideal \(\mathfrak{p}\) of degree one in \(K(\sqrt{D})\) such that for the quadratic residue characters in \(K(\sqrt{D})\) we have
\[\left\{\frac{-1}{\mathfrak{p}}\right\} = -1, \quad \left\{\frac{\varepsilon}{\mathfrak{p}}\right\} = +1 \quad (\varepsilon \text{ the positive fundamental unit}),\]
which, as is well known, is possible. If \(Q\) is then any positive rational integer divisible by \(\mathfrak{p}\), the series \(\vartheta(\tau; 1, 1, Q\sqrt{D})\) is never identically 0. For one cannot have a power of \(\varepsilon \equiv -1\,(\mathfrak{p})\) (and so a fortiori not mod \(Q\sqrt{D}\)), since that would imply \(\left\{\frac{-1}{\mathfrak{p}}\right\} = +1\), contrary to the construction. So every unit that is \(\equiv 1\ \ModB{\mon{Q\sqrt{D}}}\) is positive; hence by Theorem 1 the series satisfies \(\vartheta \not\equiv 0\).

Whether a given \(\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D})\) vanishes identically depends on still deeper arithmetical properties of \(\varrho\), \(\mathfrak{a}\), \(Q\sqrt{D}\), and cannot be decided by a criterion that is easy to state.

The series with \(\varrho = 0\), however, is always identically 0:
\[\vartheta(\tau; 0, \mathfrak{a}, Q\sqrt{D}) \equiv 0.\]
A necessary---but not sufficient---condition for a \(\vartheta\) not to vanish, along the lines of Theorem 1, is the following:

\textbf{Theorem 2.} For \(\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D})\) not to vanish identically, it is necessary that every unit \(\varepsilon\) with \(\varepsilon\varepsilon' = +1\) and the property
\[\EqKey{en-eq-544-6}\varrho\varepsilon \equiv \varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}} \tag{6}\]
be positive.

Otherwise \Go{en-eq-533-4}{(4)} would give \(\vartheta \equiv 0\). Condition \Go{en-eq-544-6}{(6)} means
\[\varepsilon \equiv 1 \left(\mon{\frac{\mathfrak{a}Q\sqrt{D}}{\mathfrak{r}}}\right),\]
where
\[\mathfrak{r} = (\varrho, \mathfrak{a}Q\sqrt{D});\]
that is, ``\(\operatorname{sgn}\lambda\)'' must be an ideal character mod \(\frac{\mathfrak{a}Q\sqrt{D}}{\mathfrak{r}}\) on the numbers \(\lambda\) of positive norm.

\NFolio{HE26a}{219}\Head{\SecKey{9-s2}\HeadMark{9-h546}{§ 2. The Behavior of the Series from Real Quadratic Fields under the Substitutions τ + 1 and −1/τ}§ 2.\NL The Behavior of the Series from Real Quadratic Fields under the Substitutions \(\tau + 1\) and \(-\frac{1}{\tau}\).}
To investigate now how \(\vartheta(\tau)\) behaves under modular substitutions of \(\tau\), we first establish the following:

\textbf{Theorem 3.} For every rational integer \(n\), we have
\[\EqKey{en-eq-548-7}\vartheta(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) = e^{2\pi i\frac{n\varrho\varrho'}{AQD}} \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}). \tag{7}\]

Indeed, from
\[\mu \equiv \varrho\,(\mathfrak{a}Q\sqrt{D}), \quad \mu' \equiv \varrho'\,(\mathfrak{a}'Q\sqrt{D}), \quad \varrho \equiv 0\,(\mathfrak{a})\]
we get the congruence
\[\mu\mu' \equiv \varrho\varrho'\ \ModB{\mon{\mathfrak{a}\mathfrak{a}'QD}}\]
and with it assertion \Go{en-eq-548-7}{(7)}.

The behavior of the series \(\Phi\) is more complicated than that of \(\vartheta\) because of the absolute value \(|\mu\mu'|\) in the exponent; in any case, it can be read off from \Go{en-eq-534-5a}{(5a)}.

To determine now what happens to \(\vartheta\) under the substitution \(-\frac{1}{\tau}\), the arithmetical rule for forming the series suggests using the Mellin formula to express \(\vartheta(\tau)\) by a zeta series of the real field \(K(\sqrt{D})\):
\[\EqKey{en-eq-551-8}\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{1}{2\pi i} \int\limits_{3-i\infty}^{3+i\infty} \frac{\Gamma(s)(AQD)^s}{(-2\pi i\tau)^s} \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} \frac{\operatorname{sgn}\mu}{|N(\mu)|^s} ds. \tag{8}\]
But for series with such sign characters there is, as I have shown, a functional equation of the familiar type in which the \(\Gamma\)-product has the form
\[\Gamma\left(\frac{s+1}{2}\right) \Gamma\left(\frac{s}{2}\right),\]
so that it is essentially identical with \(\Gamma(s)\). The integrand in \Go{en-eq-551-8}{(8)} therefore behaves particularly simply when we pass from \(s\) to \(1 - s\), leading to a simple statement about \(\Phi\left(-\frac{1}{\tau}\right)\). Now if we use the familiar representation of the above zeta series by double theta series, \Go{en-eq-551-8}{(8)} gives a representation of \(\Phi\) by these theta series. We can get this connection directly by starting with the elementary formula
\[e^{-2\pi t} = \sqrt{t} \int\limits_{-\infty}^{+\infty} e^{+\frac{v}{2}} e^{-\pi t(e^{v} + e^{-v})} dv,\]
\NFolio{HE26a}{220}which holds for \(t\) with positive real part, and in it replacing \(t\) by \(t|\mu\mu'|\) and \(v\) by \(v + \log\left|\frac{\mu}{\mu'}\right|\):
\[e^{-2\pi t|\mu\mu'|} = \sqrt{t}\,|\mu| \int\limits_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{-v})} dv.\]
Multiplying by \(\operatorname{sgn}\mu\) and summing over \(\mu\) now gives the series \(\Phi\) on the left:
\[\Phi(itAQD; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sqrt{t} \sum_{\substack{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}} \mu \int\limits_{-\infty}^{+\infty} e^{\frac{v}{2}} e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{-v})} dv.\]
Now apply the procedure familiar from the zeta function in \(K(\sqrt{D})\): denote by \(\varepsilon\) the fundamental unit mod \(Q\sqrt{D}\) that is \(> 1\), and proceed according to the scheme
\[\int\limits_{-\infty}^{+\infty} F(e^{v}) dv = \sum_{n=-\infty}^{+\infty} \int\limits_{-\log\varepsilon}^{+\log\varepsilon} F(e^{v}\varepsilon^{2n}) dv\]
to find
\[\EqKey{en-eq-551-9}\Phi(itAQD; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sqrt{t} \int\limits_{-\log\varepsilon}^{+\log\varepsilon} e^{\frac{v}{2}} \sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} \mu\, e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{-v})} dv, \tag{9}\]
where the qualifier \((\mu)_{Q\sqrt{D}}\) has now disappeared, so that we do indeed have a double theta series. The integrand, we see, is a periodic function of \(v\) with period \(2\log\varepsilon\), and the integral is the constant term in the Fourier expansion of this function in powers of \(e^{\frac{\pi iv}{\log\varepsilon}}\).

We now have only to apply the transformation formula for this theta series to get the transformation formula for \(\Phi\). From the often-used formula
\[\begin{aligned} &\sum_{\lambda\equiv 0\,(\mathfrak{a})} e^{-\pi t((\lambda + u)^2 e^{v} + (\lambda' + u')^2 e^{-v})} \\ &= \frac{1}{t\sqrt{D} \cdot N(\mathfrak{a})} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{D}}\right)} e^{-\pi\frac{\nu^2 e^{-v} + \nu'^2 e^{v}}{t} + 2\pi i(\nu u + \nu' u')} \end{aligned},\]
we find, by differentiating with respect to \(u\) and then replacing \(\mathfrak{a}\) by \(\mathfrak{a}Q\sqrt{D}\) and \(u\), \(u'\) by \(\varrho\), \(\varrho'\), \NFolio{HE26a}{221}\[\EqKey{en-eq-552-10}\begin{aligned} &\sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} \mu\, e^{-\pi t(\mu^2 e^{v} + \mu'^2 e^{-v})} \\ &= \frac{-ie^{-v}}{t^2 Q^2 N(\mathfrak{a}) D\sqrt{D}} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}QD}\right)} \nu\, e^{-\frac{\pi}{t}(\nu^2 e^{-v} + \nu'^2 e^{v}) + 2\pi iS(\nu\varrho)} \\ &= \frac{-ie^{-v}}{t^2 Q^3 A^2 D^2\sqrt{D}} \sum_{\nu\equiv 0\,(\mathfrak{a}')} \nu\, e^{-\frac{\pi(\nu^2 e^{-v} + \nu'^2 e^{v})}{tA^2 Q^2 D^2} + 2\pi iS\left(\frac{\nu\varrho}{AQD}\right)}. \end{aligned} \tag{10}\]
Bearing in mind now that \(e^{2\pi iS\left(\frac{\nu\varrho}{AQD}\right)}\) depends only on the residue class of \(\nu\) mod \(\mathfrak{a}'Q\sqrt{D}\), since \(\varrho\) is divisible by \(\mathfrak{a}\), we find that expression \Go{en-eq-552-10}{(10)} is equal to
\[\frac{-ie^{-v}}{t^2 Q^3 A^2 D^2\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}'Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a}')}} e^{2\pi iS\left(\frac{\alpha\varrho}{AQD}\right)} \sum_{\mu\equiv\alpha\,(\mathfrak{a}'Q\sqrt{D})} \mu\, e^{-\pi\frac{\mu^2 e^{-v} + \mu'^2 e^{v}}{tA^2 Q^2 D^2}}.\]
Applying this transformation formula to \Go{en-eq-551-9}{(9)} and then interchanging \(v\) and \(-v\), we get
\[\begin{aligned} &\Phi(itAQD; \varrho, \mathfrak{a}, Q\sqrt{D}) \\ &= \frac{-i}{tQ^2 AD\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}'Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a}')}} e^{2\pi iS\left(\frac{\alpha\varrho}{AQD}\right)} \Phi\left(\frac{i}{tAQD}; \alpha, \mathfrak{a}', Q\sqrt{D}\right) \end{aligned}\]
or
\[\Phi(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{1}{\tau Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}'Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a}')}} e^{2\pi iS\left(\frac{\alpha\varrho}{AQD}\right)} \Phi\left(\frac{-1}{\tau}; \alpha, \mathfrak{a}', Q\sqrt{D}\right).\]
Finally, passing from \(\Phi\) to \(\vartheta\) by \Go{en-eq-534-5}{(5)} gives the main formula:

\textbf{Theorem 4.}
\[\vartheta\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) = \frac{-\tau}{Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}).\]
In the sum, \(\alpha\) runs through a complete system of numbers incongruent mod \(\mathfrak{a}Q\sqrt{D}\) that are \(\equiv 0\,(\mathfrak{a})\). If \(\mathfrak{a}\) is assumed coprime to \(Q\sqrt{D}\), we can also say: \(\alpha\) runs through a complete residue system mod \(Q\sqrt{D}\) divisible by \(\mathfrak{a}\).

Since \(\tau + 1\) and \(-\frac{1}{\tau}\) generate the modular group, Theorems 3 and 4 give the following for an arbitrary modular substitution \(\frac{a\tau + b}{c\tau + d}\):
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{c\tau + d}\]
\NFolio{HE26a}{222}is a homogeneous linear combination, with constant coefficients, of the \(\vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D})\) with the same \(\mathfrak{a}\), \(Q\sqrt{D}\).

We will calculate these coefficients by a method that makes no use of how many of these \(\vartheta(\tau)\) are linearly independent. Since this method also applies without change to the series arising from imaginary quadratic fields, we will first examine how those series behave under the transformations \(\tau + 1\) and \(-\frac{1}{\tau}\).

\Head{\SecKey{9-s3}\HeadMark{9-h556}{§ 3. The Series from Imaginary Quadratic Number Fields and Their Behavior under the Substitutions τ + 1 and −1/τ}§ 3.\NL The Series from Imaginary Quadratic Number Fields and Their Behavior under the Substitutions \(\tau + 1\) and \(-\frac{1}{\tau}\).}
Let \(K(\sqrt{D})\) in this section be an imaginary quadratic field of discriminant \(D\). Let \(Q\), \(\varrho\), \(\mathfrak{a}\), \(A\) have the corresponding meanings here as before in the real field. We now put
\[\EqKey{en-eq-557-11}\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} e^{2\pi i\tau\frac{\mu\mu'}{AQ|D|}}. \tag{11}\]
The great simplification is that here there is no restriction on the summation arising from the units. In \Go{en-eq-557-11}{(11)} we have a double theta series. Its behavior under modular substitutions of \(\tau\) has already been studied several times, especially in the case \(\varrho = 0\), but not yet in the generality we need. And since the methods of investigation in, for example, the paper cited above by H. Weber are also more complicated, it may be of some interest to derive all the formulas we need briefly, in a simpler, more direct way.

First, again, for every rational integer \(n\) we have
\[\vartheta(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) = e^{2\pi i\frac{n\varrho\varrho'}{AQ|D|}} \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}). \tag{12}\]

Further, for arbitrary complex \(u\), \(u'\) we have the familiar transformation formula:
\[\EqKey{en-eq-559-13}\sum_{\mu\equiv 0\,(\mathfrak{a})} e^{-2\pi t(\mu + u)(\mu' + u')} = \frac{1}{|\sqrt{DN(\mathfrak{a}^2)}|t} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{D}}\right)} e^{-\frac{2\pi}{t}\nu\nu' + 2\pi i(\nu u + \nu' u')}. \tag{13}\]
If we replace \(\mathfrak{a}\) here by \(\mathfrak{a}Q\sqrt{D}\) and then take \(u = \varrho\), \(u' = \varrho'\), a little rearrangement gives at once
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \frac{i}{\tau Q|\sqrt{D}|} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta\left(-\frac{1}{\tau}; \alpha, \mathfrak{a}, Q\sqrt{D}\right)\]
\NFolio{HE26a}{223}or

\textbf{Theorem 5.}
\[\vartheta\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) = \frac{-i\tau}{Q|\sqrt{D}|} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}). \tag{14}\]
None of these \(\vartheta\), incidentally, vanishes identically. They also satisfy the following relations:
\[\begin{aligned} \vartheta(\tau; \varepsilon\varrho, \mathfrak{a}, Q\sqrt{D}) &= \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) \quad \text{for every unit } \varepsilon \text{ of } K(\sqrt{D}). \\ \vartheta(\tau; \varrho_1, \mathfrak{a}, Q\sqrt{D}) &= \vartheta(\tau; \varrho_2, \mathfrak{a}, Q\sqrt{D}), \quad \text{if } \varrho_1 \equiv \varrho_2\,(\mathfrak{a}Q\sqrt{D}), \\ \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) &= \vartheta(\tau; \varrho', \mathfrak{a}', Q\sqrt{D}). \end{aligned}\]

For completeness we also define a \emph{second kind of function} for imaginary fields. Differentiating \Go{en-eq-559-13}{(13)} with respect to \(u'\), we get
\[\begin{aligned} &\sum_{\mu\equiv 0\,(\mathfrak{a})} (\mu + u) e^{-2\pi t(\mu + u)(\mu' + u')} \\ &= \frac{-i}{|\sqrt{DN(\mathfrak{a}^2)}|t^2} \sum_{\nu\equiv 0\left(\frac{1}{\mathfrak{a}\sqrt{D}}\right)} \nu' e^{-\frac{2\pi\nu\nu'}{t} + 2\pi i(\nu u + \nu' u')}. \end{aligned}\]
If we now introduce a new function symbol,
\[\vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{\mu\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})} \mu\, e^{2\pi i\tau\frac{\mu\mu'}{|AQD|}}, \tag{15}\]
we find for this function:

\textbf{Theorem 6.}
\[\vartheta_2\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) = \frac{-i\tau^2}{Q|\sqrt{D}|} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta_2(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}) \tag{16}\]
and, in addition, we have immediately
\[\begin{aligned} \vartheta_2(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) &= e^{2\pi i\frac{n\varrho\varrho'}{|AQD|}} \vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \\ \vartheta_2(\tau; \varepsilon\varrho, \mathfrak{a}, Q\sqrt{D}) &= \varepsilon\vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) \quad \text{for every unit } \varepsilon, \\ \vartheta_2(\tau; \varrho_1, \mathfrak{a}, Q\sqrt{D}) &= \vartheta_2(\tau; \varrho_2, \mathfrak{a}, Q\sqrt{D}), \quad \text{if } \varrho_1 \equiv \varrho_2\,(\mathfrak{a}Q\sqrt{D}), \\ \vartheta_2(\tau; \lambda\varrho, \lambda\mathfrak{a}, Q\sqrt{D}) &= \lambda\vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \quad \text{if } \lambda\mathfrak{a} \text{ integral.} \end{aligned}.\]

We will now show how all the functions defined in this way behave under arbitrary modular substitutions.

\NFolio{HE26a}{224}\Head{\SecKey{9-s4}\HeadMark{9-h564}{§ 4. The Behavior of the Two Classes of Functions under Arbitrary Modular Substitutions}§ 4.\NL The Behavior of the Two Classes of Functions under Arbitrary Modular Substitutions.}
Let \(K(\sqrt{D})\) now be either a real or an imaginary quadratic field of discriminant \(D\). We now write the formulas found above so as to cover \(D > 0\) and \(D < 0\) in one formula. Let
\[s = \operatorname{sgn} D, \quad \sqrt{D} \text{ is to be positive or lie on the positive imaginary axis.}\]
Then
\[\begin{aligned} \vartheta(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) &= e^{s2\pi i\frac{n\varrho\varrho'}{AQD}} \vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \\ \vartheta_2(\tau + n; \varrho, \mathfrak{a}, Q\sqrt{D}) &= e^{s2\pi i\frac{n\varrho\varrho'}{AQD}} \vartheta_2(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}), \end{aligned} \tag*{I.}\]
\[\EqKey{en-eq-565-II}\begin{aligned} \vartheta\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) &= \frac{-s\tau}{Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}), \\ \vartheta_2\left(-\frac{1}{\tau}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) &= \frac{\tau^2}{Q\sqrt{D}} \sum_{\substack{\alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \alpha\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta_2(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}). \end{aligned} \tag*{II.}\]
Finally, from the series for \(\vartheta\) we also have immediately:

For every positive rational integer \(n\),
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = C(n, Q\sqrt{D}) \sum_{\substack{\alpha\equiv\varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}} \\ \alpha \text{ mod } n\mathfrak{a}Q\sqrt{D}}} \vartheta(n\tau; \alpha, \mathfrak{a}, nQ\sqrt{D}). \tag*{III.}\]
Here \(C(n, Q\sqrt{D}) = 1\) if \(D < 0\). If \(D > 0\), \(C(n, Q\sqrt{D})\) is the number of units mod \(Q\sqrt{D}\) that are nonassociated mod \(nQ\sqrt{D}\). The formula merely expresses the fact that the residue class \(\varrho\) mod \(\mathfrak{a}Q\sqrt{D}\) consists of all the residue classes \(\alpha\) mod \(n\mathfrak{a}Q\sqrt{D}\) with \(\alpha \equiv \varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}\). Exactly the same formula holds for \(\vartheta_2\) as well.

Now finally let \(\frac{a\tau + b}{c\tau + d}\) be an arbitrary modular substitution. For \(c = 0\), formula I immediately gives the behavior of the \(\vartheta\) under this substitution.

So let \(c \neq 0\), and, without loss of generality, \(c > 0\). Assume further that the auxiliary ideal \(\mathfrak{a}\), which after all matters only through its class, is coprime to \(cQD\). By the identity
\[\frac{a\tau + b}{c\tau + d} = \frac{a}{c} - \frac{1}{c(c\tau + d)},\]
\NFolio{HE26a}{225}we now have, by III with \(n = c\),
\[\begin{aligned} \vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right) &= C(c, Q\sqrt{D}) \sum_{\substack{\alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \alpha \text{ mod } c\mathfrak{a}Q\sqrt{D}}} \vartheta\left(a - \frac{1}{c\tau + d}; \alpha, \mathfrak{a}, cQ\sqrt{D}\right) \\ &= C(c, Q\sqrt{D}) \sum_{\substack{\alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \alpha \text{ mod } c\mathfrak{a}Q\sqrt{D}}} e^{s\frac{2\pi i\alpha\alpha'a}{cAQD}} \vartheta\left(-\frac{1}{c\tau + d}; \alpha, \mathfrak{a}, cQ\sqrt{D}\right). \end{aligned}\]

By II this is, apart from the factor \(C(c, Q\sqrt{D})\),
\[\begin{aligned} &= \frac{-s(c\tau + d)}{cQ\sqrt{D}} \sum_{\substack{\alpha, \beta \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \beta\equiv 0\,(\mathfrak{a})}} e^{s2\pi i\frac{a\alpha\alpha'}{cAQD} + 2\pi iS\left(\frac{\alpha\beta'}{cAQD}\right)} \vartheta(c\tau + d; \beta, \mathfrak{a}, cQ\sqrt{D}) \\ &= \frac{-s(c\tau + d)}{cQ\sqrt{D}} \sum_{\substack{\alpha, \beta \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \beta\equiv 0\,(\mathfrak{a})}} e^{s2\pi i\frac{a\alpha\alpha'}{cAQD} + 2\pi iS\left(\frac{\alpha\beta'}{cAQD}\right) + s2\pi i\frac{d\beta\beta'}{cAQD}} \vartheta(c\tau; \beta, \mathfrak{a}, cQ\sqrt{D}). \end{aligned}\]

We now find that the coefficient
\[\varphi(\varrho, \beta) = \sum_{\substack{\alpha \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\ \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}}} e^{s2\pi i\frac{a\alpha\alpha'}{cAQD} + 2\pi iS\left(\frac{\alpha'\beta}{cAQD}\right) + s2\pi i\frac{d\beta\beta'}{cAQD}}\]
depends only on the value of \(\beta\) mod \(\mathfrak{a}Q\sqrt{D}\), not mod \(c\mathfrak{a}Q\sqrt{D}\). For a simple rearrangement, using \(ad - bc = 1\), gives
\[\varphi(\varrho - sd\beta, \beta) = \sum_{\substack{\alpha \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})}} \exp\left\{2\pi i\frac{sa\alpha\alpha'}{cAQD} - 2\pi i\frac{bS(\alpha'\beta) - sbd\beta\beta'}{AQD}\right\}.\]
But since \(\alpha \equiv \varrho\,(\mathfrak{a}Q\sqrt{D})\), this is
\[= e^{+2\pi i\frac{sbd\beta\beta' - bS(\varrho'\beta)}{AQD}} \sum_{\substack{\alpha \text{ mod } c\mathfrak{a}Q\sqrt{D} \\ \alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D})}} e^{2\pi i\frac{sa\alpha\alpha'}{cAQD}},\]
and here plainly only the value of \(\beta\) mod \(\mathfrak{a}Q\sqrt{D}\) matters. The last sum is again \(\varphi(\varrho, 0)\); thus
\[\varphi(\varrho - sd\beta, \beta) = e^{2\pi i\frac{sbd\beta\beta' - bS(\varrho'\beta)}{AQD}} \varphi(\varrho, 0), \tag{17}\]
\[\EqKey{en-eq-570-18}\varphi(\varrho, \beta) = e^{-2\pi i\frac{sbd\beta\beta' + bS(\varrho'\beta)}{AQD}} \varphi(\varrho + sd\beta, 0). \tag{18}\]
\NFolio{HE26a}{226}So we have found
\[\begin{aligned} \frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{-s(c\tau + d)\,C(c, Q\sqrt{D})} Q\sqrt{D} \cdot c &= \sum_{\substack{\beta\equiv 0\,(\mathfrak{a}) \\ \beta \text{ mod } c\mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \beta)\,\vartheta(c\tau; \beta, \mathfrak{a}, cQ\sqrt{D}) \\ &= \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma) \sum_{\substack{\beta\equiv\gamma\,(\mathfrak{a}Q\sqrt{D}) \\ \beta \text{ mod } c\mathfrak{a}Q\sqrt{D}}} \vartheta(c\tau; \beta, \mathfrak{a}, cQ\sqrt{D}). \\ &= \frac{1}{C(c, Q\sqrt{D})} \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma)\,\vartheta(\tau; \gamma, \mathfrak{a}, Q\sqrt{D}). \end{aligned}\]
Hence, finally,
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{-s(c\tau + d)} cQ\sqrt{D} = \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma)\vartheta(\tau; \gamma, \mathfrak{a}, Q\sqrt{D}); \tag{19}\]
and in just the same way we get for \(\vartheta_2\)
\[\frac{\vartheta_2\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{(c\tau + d)^2} cQ\sqrt{D} = \sum_{\substack{\gamma\equiv 0\,(\mathfrak{a}) \\ \gamma \text{ mod } \mathfrak{a}Q\sqrt{D}}} \varphi(\varrho, \gamma)\vartheta_2(\tau; \gamma, \mathfrak{a}, Q\sqrt{D}).\]

These general formulas take a very simple form if we make suitable assumptions about the substitution \(a\), \(b\), \(c\), \(d\). It turns out that for \(c \equiv 0\ \ModB{\mon{QD}}\) the only one of the \(\varphi(\varrho, \gamma)\) that is nonzero is \(\varphi(\varrho, -sa\varrho)\), and then by \Go{en-eq-570-18}{(18)} all that is left is to determine \(\varphi(0, 0)\). A trick simplifies the rather laborious calculations: we use the fundamental formulas \Go{en-eq-565-II}{(II)} once more, first inferring from \Go{en-eq-570-18}{(18)} that for
\[d \equiv 0\ \ModB{\mon{QD}}\]
we have
\[\varphi(\varrho, \beta) = e^{-2\pi i\frac{bS(\varrho\beta')}{AQD}} \varphi(\varrho, 0)\]
and hence
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{-s(c\tau + d)} cQ\sqrt{D} = \varphi(\varrho, 0) \sum_{\substack{\beta\equiv 0\,(\mathfrak{a}) \\ \beta \text{ mod } \mathfrak{a}Q\sqrt{D}}} e^{-2\pi i\frac{bS(\varrho\beta')}{AQD}} \vartheta(\tau; \beta, \mathfrak{a}, Q\sqrt{D}).\]

We now apply \Go{en-eq-565-II}{(II)} to this once more, writing \(-\frac{1}{\tau}\) in place of \(\tau\): \NFolio{HE26a}{227}\[\begin{aligned} \frac{\vartheta\left(\frac{b\tau - a}{d\tau - c}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{-s(d\tau - c)} c\tau Q\sqrt{D} &= \varphi(\varrho, 0) \sum_{\beta} e^{-2\pi i\frac{bS(\varrho\beta')}{AQD}} \vartheta\left(-\frac{1}{\tau}; \beta, \mathfrak{a}, Q\sqrt{D}\right) \\ &= \frac{-s\tau\varphi(\varrho, 0)}{Q\sqrt{D}} \sum_{\substack{\beta, \alpha \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \beta\equiv\alpha\equiv 0\,(\mathfrak{a})}} e^{-2\pi i\frac{bS(\varrho\beta')}{AQD} + 2\pi i\frac{S(\alpha'\beta)}{AQD}} \vartheta(\tau; \alpha, \mathfrak{a}, Q\sqrt{D}). \end{aligned}\]

But now
\[\sum_{\substack{\beta \text{ mod } \mathfrak{a}Q\sqrt{D} \\ \beta\equiv 0\,(\mathfrak{a})}} e^{2\pi iS\left(\frac{\beta(\alpha' - b\varrho')}{AQD}\right)} = \left\{\begin{aligned} &0, \text{ if } \alpha' - b\varrho' \not\equiv 0\,(\mathfrak{a}'Q\sqrt{D}), \\ &|N(Q\sqrt{D})|, \text{ if } \alpha' - b\varrho' \equiv 0\,(\mathfrak{a}'Q\sqrt{D}). \end{aligned}\right.\]
Thus for \(d \equiv 0\,(QD)\), \(c > 0\) we get
\[\EqKey{en-eq-573-20}\frac{\vartheta\left(\frac{b\tau - a}{d\tau - c}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{d\tau - c} = s\frac{\varphi(\varrho, 0)}{c} \vartheta(\tau; b\varrho, \mathfrak{a}, Q\sqrt{D}). \tag{20}\]
Here
\[\varphi(\varrho, 0) = \sum_{\substack{\alpha\equiv\varrho\,(\mathfrak{a}Q\sqrt{D}) \\ \alpha \text{ mod } c\mathfrak{a}Q\sqrt{D}}} e^{s\frac{2\pi ia\alpha\alpha'}{cAQD}}.\]
Since
\[bc \equiv -1\ \ModB{\mon{QD}} \text{ and } (c, A) = 1,\]
we can put
\[\alpha \equiv -\varrho bc + \lambda AQ\sqrt{D}\ \ModB{\mon{c\mathfrak{a}Q\sqrt{D}}},\]
with \(\lambda\) running through a complete residue system mod \(c\). This gives
\[\varphi(\varrho, 0) = e^{-s2\pi i\frac{ab\varrho\varrho'}{AQD}} \sum_{\lambda \text{ mod } c} e^{-s2\pi i\frac{aAQ\lambda\lambda'}{c}}.\]

First of all, the sum that occurs here turns out to be independent of \(aAQ\): since \(c\) is coprime to the discriminant, the familiar theorems on norm residues give an integer \(\gamma\) of the field coprime to \(c\) such that
\[\gamma\gamma' \equiv -saAQ\ \ModB{\mon{c}}.\]

Since \(\gamma\lambda\) runs through a complete residue system mod \(c\) along with \(\lambda\), the sum really is independent of \(a\), \(A\), \(Q\), and is evidently the product of the sums
\[F(p^m) = \sum_{\lambda \text{ mod } p^m} e^{2\pi i\frac{\lambda\lambda'}{p^m}},\]
where \(p^m\) is the highest power of the prime \(p\) dividing \(c\). Now the reduction from \(m\) to \(m - 1\) gives (\(m \geqq 2\)) \NFolio{HE26a}{228}\[\begin{aligned} F(p^m) &= \sum_{\lambda \text{ mod } p^{m-1}} \sum_{\omega \text{ mod } p} e^{2\pi i\frac{(\lambda + \omega p^{m-1})(\lambda' + \omega' p^{m-1})}{p^m}} \\ &= \sum_{\lambda \text{ mod } p^{m-1}} e^{2\pi i\frac{\lambda\lambda'}{p^m}} \sum_{\omega \text{ mod } p} e^{2\pi iS\left(\frac{\omega'\lambda}{p}\right)} \\ &= p^2 \sum_{\substack{\lambda \text{ mod } p^{m-1} \\ \lambda\equiv 0\,(p)}} e^{2\pi i\frac{\lambda\lambda'}{p^m}} = p^2 F(p^{m-2}). \end{aligned}\]
For even \(m\), then,
\[F(p^m) = p^m.\]
For odd \(m\),
\[F(p^m) = p^m \cdot \frac{F(p)}{p}.\]

First, if \(p\) splits into two factors \(\mathfrak{p}\), \(\mathfrak{p}'\) in \(K(\sqrt{D})\), choose an integer \(\varkappa\) in \(K\) that is divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}'\). We then get a complete residue system mod \(p\) in the form
\[\varkappa n_1 + \varkappa' n_2,\]
where \(n_1\), \(n_2\) each run through a complete residue system mod \(\mathfrak{p}'\) and mod \(\mathfrak{p}\), respectively, that is, through a complete system of rational residues mod \(p\). Since
\[N(\varkappa n_1 + \varkappa' n_2) \equiv (\varkappa'^2 + \varkappa^2) n_1 n_2\ \ModB{\mon{p}} \text{ and } \varkappa^2 + \varkappa'^2\]
is coprime to \(p\), we have
\[F(p) = \sum_{n_1 n_2 \text{ mod } p} e^{2\pi i\frac{n_1 n_2}{p}} = p, \text{ if } p \text{ splits.}\]
If, second, \(p\) is still a prime ideal in \(K(\sqrt{D})\), choose a primitive root \(\gamma\) mod \(p\) in \(K(\sqrt{D})\).

Since
\[\gamma^p \equiv \gamma'\ \ModB{\mon{p}},\]
we have
\[N(\gamma) \equiv \gamma^{p+1}\ \ModB{\mon{p}},\]
and when \(u\) runs through the numbers \(1\), \(2\), \(3\), \(\ldots\), \(p^2 - 1\),
\[N(\gamma^u) \equiv \gamma^{u(p+1)}\ \ModB{\mon{p}}\]
gives each rational residue class mod \(p\) prime to \(p\) exactly \((p + 1)\) times, because
\[\gamma^{u(p+1)} \equiv \gamma^{v(p+1)}\ \ModB{\mon{p}}\]
if
\[u(p + 1) \equiv v(p + 1), \text{ i.e. } u \equiv v \left(\mon{\frac{p^2 - 1}{p + 1}}\right).\]
Thus
\[F(p) = 1 + (p + 1) \sum_{n=1}^{p-1} e^{2\pi i\frac{n}{p}} = -p, \text{ if } p \text{ does not split in } K.\]
\NFolio{HE26a}{229}In either case, then, introducing Jacobi's general quadratic residue symbol, we have
\[\begin{aligned} F(p) &= \left(\frac{D}{p}\right) p, \\ F(p^m) &= \left(\frac{D}{p^m}\right) p^m, \\ \varphi(\varrho, 0) &= e^{-s\frac{2\pi iab\varrho\varrho'}{AQD}} \left(\frac{D}{c}\right) c \quad (c > 0, d \equiv 0\,(QD)) \end{aligned}\]
and finally, by \Go{en-eq-573-20}{(20)},
\[\frac{\vartheta\left(\frac{b\tau - a}{d\tau - c}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{d\tau - c} = s\left(\frac{D}{c}\right) e^{-s\frac{2\pi iab\varrho\varrho'}{AQD}} \vartheta(\tau; b\varrho, \mathfrak{a}, Q\sqrt{D}).\]

By carrying out the corresponding arguments for \(\vartheta_2\) as well and then relabeling the substitution coefficients, we finally arrive at

\textbf{Theorem 7.} Let \(\frac{a\tau + b}{c\tau + d}\) be a substitution in the congruence subgroup \(\Gamma_0(QD)\), defined by
\[c \equiv 0\ \ModB{\mon{QD}}.\]
Then
\[\begin{aligned} \frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{c\tau + d} &= \left(\frac{D}{d}\right) e^{s\frac{2\pi iab\varrho\varrho'}{AQD}} \vartheta(\tau; a\varrho, \mathfrak{a}, Q\sqrt{D}), \\ \frac{\vartheta_2\left(\frac{a\tau + b}{c\tau + d}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)}{(c\tau + d)^2} &= \left(\frac{D}{d}\right) e^{s\frac{2\pi iab\varrho\varrho'}{AQD}} \vartheta_2(\tau; a\varrho, \mathfrak{a}, Q\sqrt{D}). \end{aligned}\]
In this form the results hold for either sign of \(d\) if, in the familiar way, the symbol
\[\left(\frac{D}{n}\right) = \chi(n)\]
is defined for negative \(n\) so that
\[\chi(-n) = \operatorname{sgn} D \cdot \chi(n).\]
We then have \(\chi(n_1) = \chi(n_2)\) if \(n_1 \equiv n_2\ \ModB{\mon{D}}\), regardless of sign.

This gives

\textbf{Theorem 8.} The \(\omega_2^{-1}\vartheta\left(\frac{\omega_1}{\omega_2}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)\) are modular forms in \(\omega_1\), \(\omega_2\) of dimension \(-1\) that remain invariant under all homogeneous substitutions of the principal congruence subgroup of level \(|QD|\).

The \(\omega_2^{-2}\vartheta_2\left(\frac{\omega_1}{\omega_2}; \varrho, \mathfrak{a}, Q\sqrt{D}\right)\) are modular forms of the same level, but of dimension \(-2\).

\NFolio{HE26a}{230}\Head{\SecKey{9-s5}\HeadMark{9-h583}{§ 5. Numerical Examples}§ 5.\NL Numerical Examples.}
The lowest values of \(QD\) for which there are series from real fields that do not vanish identically are
\[\begin{array}{rrrrrrr} & QD = & 12, & 15, & 16, & 20, & 21\phantom{.} \\ \text{with} & D = & 12, & 5, & 8, & 5, & 21. \end{array}\]

Examining these series gives the following result:

1) \textbf{\(D = 12\). \(Q = 1\).} Among the series \(\vartheta(\tau; \varrho, 1, \sqrt{12})\), only those for which \(\varrho\) is coprime to 12 are not \(\equiv 0\), and these four, for \(\varrho = \pm 1\), \(\pm(2 + \sqrt{3})\), agree up to sign. Theorem 4 then gives
\[\begin{aligned} \vartheta\left(-\frac{1}{\tau}; 1, 1, \sqrt{12}\right) &= -i\tau\,\vartheta(\tau; 1, 1, \sqrt{12}), \\ \vartheta(\tau + 1; 1, 1, \sqrt{12}) &= e^{\frac{2\pi i}{12}} \vartheta(\tau; 1, 1, \sqrt{12}). \end{aligned}\]

Thus this function agrees up to a constant factor (which turns out to be \(= 1\)) with the twelfth root of the discriminant
\[\Delta(\tau) = e^{2\pi i\tau} \prod_{n=1}^{\infty} (1 - e^{2\pi in\tau})^{24},\]
and so we get a---formally new---series expansion for \(\sqrt[12]{\Delta}\), for which until now only the following representation, belonging to the field \(K(\sqrt{-1})\), was known:
\[\begin{aligned} \sqrt[12]{\Delta(\tau)} &= \vartheta(\tau; 1, 1, 3\sqrt{-4}) - \vartheta(\tau; 1 + 3(1 + i), 1, 3\sqrt{-4}) \\ &= \sum_{m,n=-\infty}^{+\infty} (-1)^{m+n} e^{\frac{\pi i\tau}{12}((6m+1)^2 + (6n+1)^2)} \end{aligned}.\]
The identity of the two representations can also be proved by purely arithmetical means.

2) \textbf{\(D = 5\). \(Q = 3\).} Among the series \(\vartheta(\tau; \varrho, 1, 3\sqrt{5})\), those for which \(\varrho\) has a common divisor with 15 other than 1 again vanish identically. Of the remaining 32 series, a further 16 vanish, while the last 16 agree up to sign in groups of 8. This leaves only \emph{two linearly independent} series; let
\[\begin{aligned} \vartheta_1(\tau) &= \vartheta(\tau; 1, 1, 3\sqrt{5}) \\ \vartheta_2(\tau) &= \vartheta(\tau; 2, 1, 3\sqrt{5}) \end{aligned}\]
\NFolio{HE26a}{231}denote them for short. Theorem 4 then gives
\[\begin{aligned} \vartheta_1(\tau + 1) &= e^{\frac{2\pi i}{15}} \vartheta_1(\tau) \\ \vartheta_2(\tau + 1) &= e^{\frac{2\pi i \cdot 4}{15}} \vartheta_2(\tau) \end{aligned}, \tag*{a)}\]
\[\begin{gathered} \begin{aligned} \frac{\vartheta_1\left(\frac{-1}{\tau}\right)}{\tau} \sqrt{5} &= (\zeta^{-1} - \zeta)\vartheta_1(\tau) + (\zeta^{-2} - \zeta^2)\vartheta_2(\tau) \\ \frac{\vartheta_2\left(\frac{-1}{\tau}\right)}{\tau} \sqrt{5} &= (\zeta^{-2} - \zeta^2)\vartheta_1(\tau) + (\zeta - \zeta^{-1})\vartheta_2(\tau) \end{aligned} \\ (\zeta = e^{\frac{2\pi i}{5}}). \end{gathered} \tag*{b)}\]

It follows that \(\vartheta_1(\tau) \cdot \sqrt[3]{\Delta}\) and \(\vartheta_2(\tau) \cdot \sqrt[3]{\Delta}\) transform by the substitutions of the homogeneous icosahedral group in two variables and belong to level 5. Under the substitutions of the modular group, the quotient \(\frac{\vartheta_1}{\vartheta_2}\) transforms by the 60 substitutions of the inhomogeneous icosahedral group and further turns out to be identical with Klein's Hauptmodul of level 5, the modular function that takes each value exactly once in the fundamental domain of the group \(\Gamma(5)\).

3) Finally I consider the case \textbf{\(Q = 1\), \(D = 21\).} The class number of \(K(\sqrt{21})\) in the ordinary sense is 1. Because
\[\vartheta(\tau; \varrho, \mathfrak{a}, \sqrt{21}) = \vartheta(\tau; \varrho', \mathfrak{a}', \sqrt{21})\]
and
\[\varrho \equiv -\varrho'\ \ModB{\mon{\mathfrak{a}\sqrt{21}}} \text{ for } \mathfrak{a} = (\sqrt{21}),\]
the series \(\vartheta\) whose ideal \(\mathfrak{a}\) does not belong to the narrow principal class vanish. So only the \(\vartheta\) with \(\mathfrak{a} = 1\) remain to be examined; for brevity we will from now on omit the third argument 1 from the notation \(\vartheta(\tau; \varrho, 1, \sqrt{21})\). For the fundamental unit \(\varepsilon\) we have
\[\varepsilon = \frac{5 + \sqrt{21}}{2} \equiv 13\ \ModB{\mon{\sqrt{21}}}; \quad \varepsilon^2 \equiv 1\ \ModB{\mon{\sqrt{21}}}.\]
Since
\[\varepsilon \equiv 13 \equiv -1\ \ModB{\mon{\sqrt{7}}},\]
all the \(\vartheta(\tau; \varrho, \sqrt{21})\) with \((\varrho, 3) \neq 1\) vanish. The 12 primitive residue classes mod \(\sqrt{21}\) give essentially the same functions \(\vartheta(\tau; \varrho, \sqrt{21})\) in groups of four whose classes differ by the factors \(\pm 1\), \(\pm\varepsilon\); among these, three really are linearly independent, for instance for
\[\varrho = 1, 2, 4.\]
In addition there are the residues \(\pm 7\) that are not coprime to 7, so that \NFolio{HE26a}{232}altogether there are exactly \emph{four linearly independent} \(\vartheta(\tau; \varrho, \sqrt{21})\), namely for \(\varrho = 1,\penalty300  2,\penalty300  4,\penalty300  7\).

In particular, by Theorem 7, for \(c \equiv 0\ \ModB{\mon{21}}\) we have
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; 7, \sqrt{21}\right)}{c\tau + d} = \left(\frac{21}{|d|}\right) e^{2\pi i\frac{ab}{3}} \vartheta(\tau; 7a, \sqrt{21}).\]
Since
\[a \equiv \pm 1\ \ModB{\mon{3}} \text{ we have } d \equiv a \equiv \left(\frac{d}{3}\right)\ \ModB{\mon{3}},\]
and hence
\[\frac{\vartheta\left(\frac{a\tau + b}{c\tau + d}; 7, \sqrt{21}\right)}{c\tau + d} = \left(\frac{d}{7}\right) e^{2\pi i\frac{ab}{3}} \vartheta(\tau; 7, \sqrt{21}).\]

If we consider alongside it the series
\[\varphi(\tau) = \vartheta(\tau; 7 + \sqrt{-7}, 1, 3\sqrt{-7})\]
from the imaginary field \(K(\sqrt{-7})\), then by Theorem 7 it satisfies the equation
\[\frac{\varphi\left(\frac{a\tau + b}{c\tau + d}\right)}{c\tau + d} = \left(\frac{-7}{d}\right) e^{2\pi i\frac{8ab}{3}} \varphi(\tau)\]
for \(c \equiv 0\,(21)\), since
\[a(7 + \sqrt{-7}) \equiv \pm(7 + \sqrt{-7})\ \ModB{\mon{3\sqrt{-7}}}.\]

Thus the product
\[\varphi(\tau) \cdot \vartheta(\tau; 7, 1, \sqrt{21})\]
remains invariant under \(\Gamma_0(21)\) and is an integrand of the first kind for this group. This property completely determines the function up to a constant factor, since \(\Gamma_0(21)\) has genus 1.

\Head{\SecKey{9-s6}\HeadMark{9-h594}{§ 6. The Division Values of the Weierstrass Function ζ(u)}§ 6.\NL The Division Values of the Weierstrass Function \(\zeta(u)\).}
A third method for constructing modular forms of dimension \((-1)\), the one that lies closest to the surface and yet has scarcely been used until now, is to use the division values of the Weierstrass zeta function. This function is defined, as is well known, by the series
\[\zeta(u) = \zeta(u; \omega_1, \omega_2) = \frac{1}{u} + \sum_{w}{}' \left\{\frac{1}{u - w} + \frac{1}{w} + \frac{u}{w^2}\right\},\]
where
\[w = m_1\omega_1 + m_2\omega_2;\]
\(m_1\), \(m_2\) run through all pairs of rational integers except 0, 0; \(u\) varies without restriction, and \(\omega_1\), \(\omega_2\) are such that \NFolio{HE26a}{233}\(\tau = \frac{\omega_1}{\omega_2}\) has positive imaginary part. If we put
\[\eta_1(\omega_1, \omega_2) = 2\zeta\left(\frac{\omega_1}{2}\right), \quad \eta_2 = 2\zeta\left(\frac{\omega_2}{2}\right),\]
then for all \(u\) we have
\[\EqKey{en-eq-595-21}\zeta(u + \omega_i) = \zeta(u) + \eta_i \quad (i = 1, 2), \tag{21}\]
and it follows for arbitrary modular substitutions that
\[\EqKey{en-eq-595-22}\begin{aligned} \eta_1(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2) &= a\eta_1(\omega_1, \omega_2) + b\eta_2(\omega_1, \omega_2), \\ \eta_2(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2) &= c\eta_1(\omega_1, \omega_2) + d\eta_2(\omega_1, \omega_2). \end{aligned} \tag{22}\]
Thus \(\eta_1\), \(\eta_2\) transform cogrediently with \(\omega_1\), \(\omega_2\). We now introduce the division values of \(\zeta(u)\) by putting, for a positive rational integer \(N\) and any two rational integers \(k_1\), \(k_2\) (the only restriction being that \(\frac{k_1}{N}\), \(\frac{k_2}{N}\) are not both integers),
\[Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right) = \zeta\left(\frac{k_1\omega_1 + k_2\omega_2}{N}; \omega_1, \omega_2\right) - \frac{k_1}{N}\eta_1 - \frac{k_2}{N}\eta_2.\]
From \Go{en-eq-595-21}{(21)} it follows first that
\[Z\left(\omega_1, \omega_2; \frac{k_1 + N}{N}, \frac{k_2}{N}\right) = Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right),\]
so in general \(Z\) depends only on the residue classes of \(k_1\), \(k_2\) mod \(N\). Since, further, for every modular substitution
\[\zeta(u, a\omega_1 + b\omega_2, c\omega_1+ d\omega_2) = \zeta(u, \omega_1, \omega_2),\]
it follows from \Go{en-eq-595-21}{(21)} and \Go{en-eq-595-22}{(22)} that
\[\begin{aligned} &Z\left(a\omega_1 + b\omega_2, c\omega_1 + d\omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right) \\ &= \zeta\left(\frac{(ak_1 + ck_2)\omega_1 + (bk_1 + dk_2)\omega_2}{N}; \omega_1, \omega_2\right) - \frac{ak_1 + ck_2}{N}\eta_1 - \frac{bk_1 + dk_2}{N}\eta_2 \\ &= Z\left(\omega_1, \omega_2; \frac{ak_1 + ck_2}{N}, \frac{bk_1 + dk_2}{N}\right). \end{aligned}\]

\textbf{Theorem 9.} The \(N^2 - 1\) functions
\[Z\left(\omega_1, \omega_2; \frac{k_2}{N}, \frac{k_1}{N}\right) \quad (k_1, k_2 = 0, 1, \ldots, N - 1, k_1 + k_2 > 0)\]
are merely permuted by arbitrary modular substitutions and in particular remain invariant under the substitutions of the principal congruence subgroup \(\Gamma(N)\) of level \(N\).

For \(N = 2\) these \(Z\) vanish identically; for \(N > 2\), on the other hand, at least one is different from 0.

\NFolio{HE26a}{234}To derive the expansion in powers of \(e^{\frac{2\pi i\tau}{N}}\) simply, we start from the fact that
\[\zeta(u) = \frac{\sigma'(u)}{\sigma(u)}\]
is the logarithmic derivative of the \(\sigma\)-function, which in turn is related to the Weierstrass function \(\vartheta_1(v, \tau)\) as follows:
\[\sigma(u, \omega_1, \omega_2) = \omega_2 e^{\frac{\eta_2 u^2}{2\omega_2}} \vartheta_1\left(\frac{u}{\omega_2}, \frac{\omega_1}{\omega_2}\right),\]
where
\[\vartheta_1(v, \tau) = A(e^{\pi iv} - e^{-\pi iv}) \prod_{n=1}^{\infty} (1 - e^{2\pi in\tau} e^{2\pi iv})(1 - e^{2\pi in\tau} e^{-2\pi iv}).\]
\(A\) is independent of \(u\), \(v\). It follows, on putting
\[v = \frac{u}{\omega_2},\]
that
\[\begin{aligned} \zeta(u, \omega_1, \omega_2)\omega_2 &= \eta_2\omega_2 \cdot v + \pi i\frac{e^{\pi iv} + e^{-\pi iv}}{e^{\pi iv} - e^{-\pi iv}} \\ &\quad - 2\pi i \sum_{n=1}^{\infty} \left\{\frac{e^{2\pi in\tau + 2\pi iv}}{1 - e^{2\pi in\tau + 2\pi iv}} - \frac{e^{2\pi in\tau - 2\pi iv}}{1 - e^{2\pi in\tau - 2\pi iv}}\right\}. \end{aligned}\]
Thus by the Legendre relation
\[\eta_2\omega_1 - \eta_1\omega_2 = 2\pi i\]
we get, on making the following definition,
\[\begin{gathered} \omega_2 Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right) = Z\left(\tau; \frac{k_1}{N}; \frac{k_2}{N}\right), \\ \frac{Z\left(\tau; \frac{k_1}{N}, \frac{k_2}{N}\right)}{2\pi i} = \frac{k_1}{N} + \frac{1}{2} \\ - \frac{1}{1 - e^{2\pi i\frac{k_1\tau + k_2}{N}}} - \sum_{n=1}^{\infty} (\psi_n(k_1, k_2) - \psi_n(-k_1, -k_2)), \end{gathered}\]
where
\[\psi_n(k_1, k_2) = \frac{e^{2\pi i\frac{nN + k_1}{N}\tau + 2\pi i\frac{k_2}{N}}}{1 - e^{2\pi i\frac{nN + k_1}{N}\tau + 2\pi i\frac{k_2}{N}}}.\]
If, first,
\[0 < k_1 \leqq N - 1,\]
we find
\[\frac{Z\left(\tau; \frac{k_1}{N}, \frac{k_2}{N}\right)}{2\pi i} = \frac{k_1}{N} - \frac{1}{2} - \sum_{\substack{m_1\equiv k_1\,(N) \\ m_1 m_2 > 0}} e^{2\pi i\tau\frac{m_1 m_2}{N} + 2\pi i\frac{m_2 k_2}{N}} \operatorname{sgn} m_1.\]
\NFolio{HE26a}{235}On the other hand, for
\[\begin{gathered} k_1 = 0 \text{ in which case } k_2 \not\equiv 0\ \ModB{\mon{N}}), \\ \frac{Z\left(\tau; 0, \frac{k_2}{N}\right)}{2\pi i} = \frac{1}{2i} \operatorname{cotg}\frac{k_2\pi}{N} - \sum_{m_1 \cdot m_2 > 0} e^{2\pi i\tau m_1 m_2 + 2\pi i\frac{m_2 k_2}{N}} \operatorname{sgn} m_1. \end{gathered}\]

For some purposes it is more convenient to work with a linearly equivalent system \(Z^*\), defined by
\[\EqKey{en-eq-599-23}\begin{aligned} \frac{Z^*(\tau; k_1, b)}{2\pi i} &= \frac{1}{2\pi iN} \sum_{k_2=0}^{N-1} e^{-2\pi i\frac{bk_2}{N}} Z\left(\tau; \frac{k_1}{N}, \frac{k_2}{N}\right) \\ &= c(k_1, b) - \sum_{\substack{\left.\begin{subarray}{l} m_1\equiv k_1 \\ m_2\equiv b \end{subarray}\right.\,\ModB{\mon{N}} \\ m_1 m_2 > 0}} e^{2\pi i\tau\frac{m_1 m_2}{N}} \operatorname{sgn} m_1 \\ &\quad \left(\begin{aligned} &b, k_1 = 0, 1, 2, \ldots, N - 1 \\ &k_1 + b > 0 \end{aligned}\right), \\ c(k_1, b) &= 0, \text{ if } 0 < k_1 \leqq N - 1, \quad 0 < b \leqq N - 1, \\ c(k_1, 0) &= \frac{k_1}{N} - \frac{1}{2}, \\ c(0, b) &= \frac{b}{N} - \frac{1}{2}. \end{aligned} \tag{23}\]

Finally, I note that we can get these functions, without using the \(\zeta\)- or \(\vartheta\)-function, directly from the generalized Poincaré series of dimension \(-1\), which are defined as the value of the analytic function of \(s\)
\[\sum_{\substack{m_1\equiv k_1\ \ModB{\mon{N}} \\ m_2\equiv k_2\ \ModB{\mon{N}}}} \frac{1}{(m_1\tau + m_2)|m_1\tau + m_2|^s} \text{ at } s = 0.\]

\Head{\SecKey{9-s7}\HeadMark{9-h601}{§ 7. Linear Relations among the Three Classes of Functions}§ 7.\NL Linear Relations among the Three Classes of Functions.}
The first basic question concerns the linear relations with constant coefficients that hold among the three kinds of elliptic modular forms of dimension \((-1)\) and given level. This question leads very deep into the arithmetic of number fields.

To begin with the linear dependences among the \(Z\left(\omega_1, \omega_2; \frac{k_1}{N}, \frac{k_2}{N}\right)\) alone, some of them can be given at once. For the formally simpler series \(Z^*\) from \Go{en-eq-599-23}{(23)}, we find the equations
\[\begin{aligned} Z^*\left(\frac{k_1}{N}, \frac{k_2}{N}\right) &= -Z^*\left(\frac{-k_1}{N}, \frac{-k_2}{N}\right), \\ Z^*\left(\frac{k_1}{N}, \frac{k_2}{N}\right) &= Z^*\left(\frac{k_2}{N}, \frac{k_1}{N}\right). \end{aligned}\]
\NFolio{HE26a}{236}A closer study of any further relations will draw on the exponents \(m_1\), \(m_2\) in the power series in \(e^{\frac{2\pi i\tau}{N}}\) that have as few factors as possible: they are either primes, or else have only the additional trivial factors required by the conditions \(m_1 \equiv k_1\ \ModB{\mon{N}}\) and \(m_2 \equiv k_2\ \ModB{\mon{N}}\). For this purpose we need to state a characteristic property of the coefficients:

\textbf{Theorem 10.} Let \(\sum\limits_{n=0}^{\infty} c\left(\frac{n}{N}\right) e^{2\pi i\tau\frac{n}{N}}\) be the expansion of an arbitrary linear combination of the \(Z^*\) of level \(N\). For any two positive primes \(p\), \(q\) that do not divide \(N\), and for every positive divisor \(N_0\) of \(N\), we then have
\[c\left(\frac{p}{N_0}\right) = c\left(\frac{q}{N_0}\right), \text{ if } p \equiv q\ \ModB{\mon{N}}.\]

The theorem evidently holds for each \(Z^*\), hence for every function in the linear family. It is in this theorem that the origin of the series in the rational number field and its associated \(L\)-series comes out most clearly.

There are also linear relations between the series from imaginary quadratic fields on the one hand and those from the rational number field on the other. That such relations exist at all is, after all, the point of Dirichlet's determination of the class number of definite integral quadratic forms in two variables. In modern terms it gives the equation (\(D < -4\))
\[\EqKey{en-eq-606-24}\sum_{\mathfrak{a}} \vartheta(\tau; 0, \mathfrak{a}, \sqrt{D}) = h + 2 \sum_{n,m\geqq 1} \chi(m) e^{2\pi i\tau nm}. \tag{24}\]
The sum is to extend over representatives \(\mathfrak{a}\) of the various ideal classes of \(K(\sqrt{D})\), \(h\) is the class number of \(K(\sqrt{D})\), and
\[\chi(m) = \left(\frac{D}{m}\right)\]
is the Jacobi--Kronecker quadratic residue symbol, with the property
\[\chi(m) = \pm\chi(n), \text{ if } m \equiv \pm n\ \ModB{\mon{D}}, \quad m, n > 0.\]
If we now extend the definition of \(\chi(m)\) to negative arguments by putting
\[\chi(-m) = -\chi(m),\]
\NFolio{HE26a}{237}the right side of \Go{en-eq-606-24}{(24)} can be written
\[\begin{aligned} &h + \sum_{n \cdot m > 0} \chi(m) \operatorname{sgn} m\, e^{2\pi i\tau nm} \\ &= h + \frac{1}{\sqrt{D}} \sum_{a=1}^{|D|-1} \chi(a) \sum_{\substack{m_1 \cdot m_2 > 0}} \operatorname{sgn} m_1\, e^{2\pi i\tau m_1 m_2 + 2\pi i\frac{am_2}{|D|}} \\ &= h + \sum_{a=1}^{|D|-1} \chi(a) \left\{\frac{a}{|D|} - \frac{1}{2} - \frac{Z\left(\tau; 0, \frac{a}{|D|}\right)}{2\pi i\sqrt{D}}\right\}. \end{aligned}\]
So we have the equation
\[\sum_{\mathfrak{a}} \vartheta(\tau; 0, \mathfrak{a}, \sqrt{D}) = -\sum_{a=1}^{|D|-1} \chi(a) \frac{Z\left(\tau; 0, \frac{a}{|D|}\right)}{2\pi i\sqrt{D}} + h + \sum_{a=1}^{|D|-1} \chi(a) \frac{a}{|D|}.\]
Now since the \(\vartheta\) and \(Z\) are modular forms of level \(|D|\), the constant on the right must be 0. This gives Dirichlet's class number formula and at the same time a linear relation between the \(Z\) and \(\vartheta\).

The search for any further relations of this kind leads to the theory of genera of quadratic forms, specifically in the form it takes in analytic number theory, which is likewise the work of Dirichlet. A fuller account of the relations that arise in this way, though without a proof that the system is complete, is to be found in H. Weber's papers\FnAgain{} of 1893. For these series, as well as for those from real quadratic fields, we have the following analogue of Theorem 10:

\textbf{Theorem 11.} In the series
\[\vartheta(\tau; \varrho, \mathfrak{a}, Q\sqrt{D}) = \sum_{n=0}^{\infty} c\left(\frac{n}{|QD|}\right) e^{2\pi i\tau\frac{n}{|DQ|}},\]
the coefficient
\[c\left(\frac{n}{|QD|}\right) = 0\]
if \(n\) contains to exactly the first power a prime (not dividing \(QD\)) that does not split in \(K(\sqrt{D})\).

What matters now in this connection is that the totality of the series from imaginary quadratic number fields and the totality of the \(Z\)-series are certainly not linearly equivalent. For we will prove the following two theorems:

\textbf{Theorem 12.} There are \(Z\)-series that cannot be represented as linear combinations of series from imaginary quadratic number fields, for example the series \(Z^*(\tau; \frac{1}{5}, \frac{1}{5})\).

\NFolio{HE26a}{238}For let \(D_1\), \(D_2\), \(\ldots\), \(D_r\) be the discriminants of \(r\) arbitrary imaginary quadratic number fields, and let \(Q_1\), \(\ldots\), \(Q_r\) be arbitrary positive rational integers. Then if \(p\) is a positive prime that divides none of the \(Q_i\), \(D_i\), Theorem 11 says that for the power
\[e^{2\pi i\tau\frac{p}{5}}\]
to have a nonzero coefficient in the power series expansion of a series \(\vartheta\) with modulus \(Q_i\sqrt{D_i}\), it is necessary (though not sufficient) that the prime \(p\) split in \(K(\sqrt{D_i})\), that is, that
\[\left(\frac{D_i}{p}\right) = +1.\]

We choose the prime \(p\) as follows. Let \(D_i^*\) denote the part of \(D_i\) left after dropping a factor 5 if there is one:
\[\begin{aligned} D_i^* &= \frac{D_i}{5}, \text{ if } D_i \text{ is divisible by 5,} \\ D_i^* &= D_i \text{ in the other cases.} \end{aligned}.\]
Then every \(D_i^*\) is a negative integer, so there are infinitely many rational primes \(q\) for which the \(r\) conditions
\[\left(\frac{D_i^*}{q}\right) = -1 \quad (i = 1, 2, \ldots, r)\]
hold. This is true even if the \(D_i^*\) are not independent modulo squares, since \(D_i^* < 0\). The law of quadratic reciprocity therefore guarantees at least one residue class mod \(4D_1^* D_2^* \ldots D_r^*\), say \(a\), such that all numbers \(m\) with the property
\[m \equiv a\ \ModB{\mon{4D_1^* \ldots D_r^*}} \quad (m > 0)\]
also satisfy the \(r\) conditions
\[\left(\frac{D_i^*}{m}\right) = -1.\]
Now 5 is not a factor of \(4D_1^* \ldots D_r^*\). So there are infinitely many primes \(p\) with the property
\[\begin{aligned} p &\equiv a\ \ModB{\mon{4D_1^* \ldots D_r^*}}, \\ p &\equiv 1\ \ModB{\mon{5}}, \quad p > 0. \end{aligned}\]

Since
\[\left(\frac{5}{p}\right) = \left(\frac{p}{5}\right) = +1,\]
we also have
\[\left(\frac{D_i}{p}\right) = \left(\frac{D_i^*}{p}\right) = -1.\]
\NFolio{HE26a}{239}If we take one of these \(p\) that divides none of \(Q_1\), \(Q_2\), \(\ldots\), \(Q_r\), then in \(Z^*\left(\tau; \frac{1}{5}, \frac{1}{5}\right)\) the power
\[e^{2\pi i\tau\frac{p}{5}}\]
has a nonzero coefficient, whereas in every series \(\vartheta(\tau,\penalty300  \varrho,\penalty300  \mathfrak{a},\penalty300  Q_i\sqrt{D_i})\) this term is missing. So this \(Z^*\) really cannot be represented as a linear combination of these \(\vartheta\) with constant coefficients.

Conversely, however, we also have

\textbf{Theorem 13.} There are series from imaginary quadratic fields that cannot be represented as linear combinations of \(Z\)-series, for example \(\vartheta(\tau; 1, 1, \sqrt{-23})\).

For in the field \(K(\sqrt{-23})\) the class number is odd and different from 1, namely \(= 3\). Let \(N\) be an arbitrary positive rational integer. First there is an ideal \(\mathfrak{a}\) that is prime to \(N\), is not a principal ideal in \(K(\sqrt{-23})\), and has the property
\[a = N(\mathfrak{a}) \equiv 1\ \ModB{\mon{23}}:\]
for example, the 22nd power of an ideal in that class prime to \(23N\). By Hilbert's theory of norm residues we can then find an integer \(\omega\) in \(K(\sqrt{-23})\) such that
\[a \cdot N(\omega) \equiv 1\ \ModB{\mon{23N}};\]
that is, there is an ideal
\[\mathfrak{r} = \mathfrak{a}\omega\]
in that class with the property
\[N(\mathfrak{r}) \equiv 1\ \ModB{\mon{23N}}.\]
We now choose two prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) of degree one as follows. Let \(\mathfrak{p}_1\) be a prime ideal of the principal class in \(K(\sqrt{-23})\), \(\mathfrak{p}_1 = (\pi_1)\), where the number \(\pi_1\) satisfies
\[\pi_1 \equiv 1\ \ModB{\mon{\sqrt{-23}N}}.\]
On the other hand, let \(\mathfrak{p}_2\) be a prime ideal such that
\[\mathfrak{p}_2\mathfrak{r}\]
is generated by a number \(\alpha\) with
\[\alpha \equiv 1\ \ModB{\mon{\sqrt{-23}N}}.\]
Then
\[p_1 = N(\mathfrak{p}_1), \quad p_2 = N(\mathfrak{p}_2)\]
are positive rational primes with
\[p_1 \equiv p_2 \equiv 1\ \ModB{\mon{23N}}.\]
\NFolio{HE26a}{240}Since by construction \(p_2\) is not the norm of a principal ideal in \(K(\sqrt{-23})\), the coefficient \(c(n)\) of the power
\[e^{2\pi i\tau\frac{n}{23}}\]
in \(\vartheta(\tau;1,1,\sqrt{-23})\) satisfies
\[\begin{aligned} c(p_2)&=0, \\ c(p_1)&=2, \end{aligned}\]
the second equation because \(\pi_1\equiv\pi_1'\equiv 1 \ModB{\mon{N\sqrt{-23}}}\).

In every series \(Z^{*}\left(\tau;\frac{k_1}{N},\frac{k_2}{N}\right)\), however, the coefficients of these two powers are equal, since \(p_1\equiv p_2 \ModB{\mon{N}}\). So no linear representation of \(\vartheta(\tau;1,1,\sqrt{-23})\) by the \(Z^{*}\) is possible.

Finally, an analogous theorem holds for the series from real quadratic fields as well, securing their independence from the other two types of series:

\textbf{Theorem 14.} There are series from real quadratic fields, for example \(\vartheta(\tau;1,1,29\sqrt{5})\), that cannot be represented as linear combinations of series from imaginary fields and from the rational number field.

First of all, the series \(\vartheta(\tau;1,1,29\sqrt{5})\) does not vanish identically, since for \(\varepsilon=\frac{1+\sqrt{5}}{2}\) the following congruences \(\mkern-8mu\mon{29}\) hold:
\[\begin{array}{lll} \varepsilon^{2}\equiv 1+\varepsilon, & \varepsilon^{3}\equiv 1+2\varepsilon, & \varepsilon^{4}\equiv 2+3\varepsilon, \\ \varepsilon^{5}\equiv 3+5\varepsilon, & \varepsilon^{6}\equiv 5+8\varepsilon, & \varepsilon^{7}\equiv 8+13\varepsilon, \\ \varepsilon^{8}\equiv 13-8\varepsilon, & \varepsilon^{9}\equiv -8+5\varepsilon, & \varepsilon^{10}\equiv 5-3\varepsilon, \\ \varepsilon^{11}\equiv -3+2\varepsilon, & \varepsilon^{12}\equiv 2-\varepsilon, & \varepsilon^{13}\equiv -1+\varepsilon, \\ & \varepsilon^{14}\equiv 1. & \end{array}.\]
By
\[\begin{aligned} \varepsilon&\equiv -2 \ModB{\mon{\sqrt{5}}}, \\ \varepsilon^{2}&\equiv -1 \ModB{\mon{\sqrt{5}}} \end{aligned},\]
there is therefore no positive unit that is \(\equiv -1 \mon{29\sqrt{5}}\). So by Theorem 1 the series \(\vartheta\) is not identically zero.

We now show that no relation
\[\EqKey{en-eq-621-25}\vartheta(\tau;1,1,29\sqrt{5})=\sum_{i=1}^{r}C_i\vartheta(\tau;\varrho_i,\mathfrak{a}_i,Q_i\sqrt{D_i})+\sum_{a,b}C(a,b)Z\left(\tau;\frac{a}{N},\frac{b}{N}\right) \tag{25}\]
is possible when the \(Q_i\), \(D_i\), \(N\) are chosen arbitrarily but with negative \(D_i\), and the \(C_i\), \(C(a,b)\) are constant. If we put again
\[D_i^{*}=\frac{D_i}{(D_i,5\cdot 29)},\]
\NFolio{HE26a}{241}with
\[\begin{gathered} (D_i^{*},5\cdot 29)=1, \\ N=N^{*}\cdot 5^{u}\cdot 29^{v},\quad \text{ where }\quad (N^{*},5\cdot 29)=1, \end{gathered}\]
then there is first of all an odd positive rational integer \(a\) such that
\[\left(\frac{D_i^{*}}{a}\right)=-1\quad (i=1,2,\ldots,r),\]
and consequently for all \(m\) we have the implication
\[\begin{gathered} m\equiv a \ModB{\mon{4D_1^{*}\cdot D_2^{*}\ldots D_r^{*}}},\quad m>0, \\ \left(\frac{D_i^{*}}{m}\right)=-1,\quad i=1,\ldots,r. \end{gathered}\]

Moreover, in \(K(\sqrt{5})\) every rational integer is a norm residue \(\mkern-8mu\mon{4D_1^{*}\cdot D_2^{*}\ldots D_r^{*}}\). So there is an integer \(\omega\) in \(K(\sqrt{5})\) such that
\[\omega\omega'\equiv a \ModB{\mon{4D_1^{*}\ldots D_r^{*}}},\]
and we now assume in addition that
\[\omega \text{ is prime to } Q_1\cdot Q_2\ldots Q_r\cdot N^{*}.\]

Finally, we now choose two primes \(\pi_1\), \(\pi_2\) of degree one in \(K(\sqrt{5})\) that do not divide \(Q_1\ldots Q_r\), so that
\[\begin{aligned} \pi_1&\equiv\pi_2\equiv\omega \ModB{\mon{4D_1^{*}\ldots D_r^{*}N^{*}}}, \\ \pi_1&\equiv\pi_2\equiv 1 \ModB{\mon{29^{1+v}\cdot 5^{1+u}}}, \end{aligned}\]
but
\[\begin{aligned} &\pi_1 \text{ totally positive,} \\ &\pi_2 \text{ totally negative.} \end{aligned}. \tag{26}\]
Then the norms
\[p_1=N(\pi_1),\quad p_2=N(\pi_2)\]
are positive rational primes with the properties
\[\begin{aligned} p_1&\equiv p_2\equiv\omega\omega'\equiv a \ModB{\mon{4D_1^{*}\cdots D_r^{*}N^{*}}}, \\ p_1&\equiv p_2\equiv 1 \ModB{\mon{29^{1+v}\cdot 5^{1+u}}}. \end{aligned}\]
From this it follows that
\[p_1\equiv p_2 \ModB{\mon{5^{u}\cdot 29^{v}\cdot N^{*}}},\quad \text{ hence }\quad \ModB{\mon{N}}.\]
Further,
\[\begin{gathered} \left(\frac{D_i^{*}}{p_1}\right)=\left(\frac{D_i^{*}}{p_2}\right)=-1\quad (i=1,2\ldots r), \\ \left(\frac{5}{p_1}\right)=\left(\frac{p_1}{5}\right)=+1,\quad \left(\frac{5}{p_2}\right)=+1, \\ \left(\frac{29}{p_1}\right)=\left(\frac{29}{p_2}\right)=+1, \end{gathered}\]
\NFolio{HE26a}{242}so also
\[\EqKey{en-eq-623-27}\left(\frac{D_i}{p_1}\right)=\left(\frac{D_i}{p_2}\right)=-1. \tag{27}\]
Now let us examine the coefficients \(c(n)\) of
\[e^{2\pi i\tau\frac{n}{5\cdot 29}}\]
on the left side of \Go{en-eq-621-25}{(25)}. We find
\[\EqKey{en-eq-623-28}\begin{aligned} c(p_1)&=2, \\ c(p_2)&=-2\neq c(p_1). \end{aligned} \tag{28}\]
On the right side, these powers do not occur at all in the \(\vartheta\)-series because of \Go{en-eq-623-27}{(27)}. But in the zeta series the two powers certainly have the same coefficients, so \Go{en-eq-623-28}{(28)} shows that the supposed linear relation is impossible.

\Right{(Received April 20, 1926.)}
\selectlanguage{english}\frenchspacing
\UnitStart{10}{No. 10}{10. Class number relations (1926)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1926), pp.~244--249}
\PaperTitle{\NFolio{HE26c}{244}A New Derivation of the Class Number Relations of Hurwitz and Kronecker.}
\Center{By}
\Center{E. Hecke (Hamburg).}
\Center{Presented at the meeting of February 25, 1927.}
As a particularly remarkable application of his beautiful theory of modular correspondences, \Sp{Hurwitz}\Fn{Über die Klassenzahlrelationen und Modularkorrespondenzen primzahliger Stufe, Ber. d. Sächs. Ges. d. Wiss. zu Leipzig (1885) and: Über Relationen zwischen Klassenzahlen \(\ldots\), Math. Ann. vol. 25 (1885).} established the class number relations for arbitrary prime levels by showing that sums of class numbers of binary quadratic forms with certain discriminants are, apart from elementary terms, the coefficients of the expansions of integrals of the first kind for a congruence subgroup of the modular group. This gives an unexpected and still very obscure connection between these class numbers and integrals of the first kind. The following is an example of what these relations look like:

Let \(H(m)\) denote the number of classes of integral quadratic forms \(ax^{2}+bxy+cy^{2}\) that are positive and have discriminant
\[-m=b^{2}-4ac.\]
Both primitive and imprimitive forms are counted, and forms with primitive discriminants \(-4\) and \(-3\) are to be counted with weights \(\frac{1}{2}\) and \(\frac{1}{3}\), respectively; \(H(0)=-\frac{1}{12}\). Further, let \(q\) be a rational prime \(>2\) and \(r_1\) a rational integer with the residue property
\[\begin{gathered} \left(\frac{r_1}{q}\right)=+1 \text{ or } 0,\quad \left(\frac{r_1-4}{q}\right)=-1. \\ \begin{aligned} \varepsilon_n&=1, \text{ if } (n,q)=1 \\ \varepsilon_n&=2, \text{ if } n\equiv 0 (q). \end{aligned} \end{gathered}.\]
\NFolio{HE26c}{245}Then for every positive quadratic residue \(n \mo{q}\),
\[\varepsilon_{r_1}(q+1)\sum_{\substack{0<k\leqq 2\sqrt{n} \\ k^{2}\equiv r_1n \Mod{q}}}H(4n-k^{2})=2\sum_{\substack{d/n \\ d>0}}d+c_n,\]
where the sequence of the \(c_n\) has the following property:
\[\sum_{n=1}^{\infty}\frac{c_n}{n}e^{2\pi i\frac{n\tau}{q}}=\varphi(\tau)\]
is an integral of the first kind of level \(q\) in the variable \(\tau\), that is,
\[\sum_{n=1}^{\infty}c_ne^{2\pi i\frac{n\tau}{q}}\]
is an entire modular form of dimension \(-2\) and level \(q\) that vanishes at all rational points.

I will show below that these relations can be derived with extraordinary simplicity from a familiar theorem on ternary quadratic forms, since the connection between the \(c_n\) and quaternary quadratic forms lies right on the surface. The passage from quaternary forms to integrals of the first kind, or to modular forms of dimension \(-2\), then follows from the familiar fact that fourfold theta series represent such modular forms.

Let \(a_3(n)\) be the number of solutions of
\[n=x^{2}+y^{2}+z^{2}\]
in rational integers \(x\), \(y\), \(z\), and likewise let \(a_4(n)\) be the number of such solutions of
\[n=x^{2}+y^{2}+z^{2}+u^{2}.\]
Then plainly
\[\EqKey{en-eq-631-1}a_4(n)=\sum_{u^{2}\leqq n}a_3(n-u^{2}). \tag{1}\]
Now on the one hand, by \Sp{Gauss}, there is a connection between the number \(a_3(n)\) and the class number of binary quadratic forms of negative discriminant \(-n\) or \(-4n\), while on the other hand \(a_4(n)\) can be expressed by divisor sums of \(n\):
\[a_4(n)=8\sum_{\substack{d/n \\ d\not\equiv 0(4),\ d>0}}d.\]

\NFolio{HE26c}{246}Putting the two statements together gives a class number relation at once. To write it down we need only the exact formula for \(a_3(n)\); as is well known, it reads\Fn{See, for example, P. \Sp{Bachmann}, Die Arithmetik der quadratischen Formen I. Leipzig 1898, p. 137 ff., and \Sp{Kronecker}, Über die Anzahl der verschiedenen Klassen quadratischer Formen von negativer Diskriminante, Crelle's Journal, vol. 57 (1860), p. 253.}:
\[\begin{aligned} a_3(n)&=0, \text{ if } n\equiv 7 \Mod{8}. \\ a_3(n)&=12H(4n), \text{ if } n\equiv 1 \text{ or } 2 \Mod{4} \\ a_3(n)&=6H(4n), \text{ if } n\equiv 3 \Mod{8} \\ a_3(4n)&=a_3(n) \text{ for all integers } n. \end{aligned}\]
The entirely elementary recurrence formula \Go{en-eq-631-1}{(1)} loses its simplicity of form when we substitute the expression for \(a_3(n)\) in terms of class numbers, so it seems better to me to work from now on with \(a_3(n)\) alone.

Now we can vary the rule for forming this formula in many ways by adding congruence conditions and coefficients, and so get relations of higher level. Let \(A\), \(B\) be positive coprime rational integers. Then if we start with the form
\[Q_4=A(x^{2}+y^{2}+z^{2})+Bu^{2},\]
plainly
\[\EqKey{en-eq-633-2}\sum_{u}a_3\left(\frac{n-Bu^{2}}{A}\right)=a(n,Q_4), \tag{2}\]
where \(a(n,Q_4)\) denotes the number of integral solutions \(x\), \(y\), \(z\), \(u\) of \(Q_4=n\) and \(a_3(m)=0\) if \(m\) is not an integer. Here \(u\) runs through all integers for which \(n-Bu^{2}\geqq 0\); we will not state this separately each time. A corresponding formula holds if we also prescribe a congruence condition modulo an arbitrary modulus for the fourth variable \(u\). Finally, without breaking the connection with class numbers, we can also impose congruence conditions of a certain kind on \(x\), \(y\), \(z\): in place of \(a_3(n)\) take the number of solutions of
\[n=x^{2}+y^{2}+z^{2}\]
for which \(x\), \(y\), \(z\) are allowed all those combinations of residue classes modulo a modulus \(N\) that \NFolio{HE26c}{247}make their sum of squares fall in an arbitrarily prescribed residue class \(\mkern-8mu\mo{N}\).

All the relations found in this way are purely arithmetical in both content and proof. But if we want to understand the meaning of the right side of \Go{en-eq-633-2}{(2)}, which depends on the quaternary form, and how it is connected with modular functions, we must look at the analytic function of \(\tau\)
\[\begin{aligned} \varphi(\tau)&=\sum_{n=0}^{\infty}a(n,Q_4)e^{2\pi i\frac{n\tau}{M}} \\ &=\sum_{x,y,z,u}e^{2\pi i\frac{A(x^{2}+y^{2}+z^{2})+Bu^{2}}{M}\tau} \end{aligned},\]
where \(M\) is a suitably chosen positive rational integer depending only on \(A\), \(B\) and the congruence conditions. This fourfold theta series is then an entire modular form of dimension \(-2\) and level \(M\). But as I have shown elsewhere\Fn{Theorie der Eisensteinschen Reihen höherer Stufe \(\ldots\) Abhdlg. a. d. Math. Seminar d. Hamburg. Univ. (1927).}, for every such theta series there is a linear combination of division values of \(p\) of level \(M\), say \(P(\tau)\), such that \(\varphi(\tau)-P(\tau)\) is an entire modular form that vanishes at all rational points, thus an integral of the first kind. Substituting the known rule for the coefficients of \(P(\tau)\) gives
\[a(n,Q_4)=\sum_{\substack{d/n \\ d>0}}x\left(d,\frac{n}{d}\right)d+c_n,\]
where \(\frac{c_n}{n}\) are the coefficients of the expansion of an integral of the first kind of level \(M\), and the \(x(a_1,a_2)\) are suitable numbers depending only on the values \(a_1\), \(a_2\) \(\mkern-8mu\mo{M}\).

The simplest cases arise for \(A=B=1\) if, say, we also prescribe a residue class for \(u\) modulo a prime \(q\), \(q>2\). Then \(M=4q\), and in \(\varphi(\tau)\) we have a form of level \(4q\):
\[\varphi(\tau)=\sum_{\substack{u\equiv r \Mod{q} \\ x,y,z,u}}e^{2\pi i\tau\frac{x^{2}+y^{2}+z^{2}+u^{2}}{4q}}=\vartheta_1(\tau)\cdot \vartheta_2(\tau).\]
\NFolio{HE26c}{248}Here, as I showed in a paper in the Riemann volume\Fn{Zur Theorie der elliptischen Modulfunktionen. Math. Ann. 97 (1926).} of Mathematische Annalen,
\[\begin{aligned} \vartheta_1(\tau)&=\sum_{x,y}e^{2\pi i\tau\frac{x^{2}+y^{2}}{4q}}=\vartheta\left(\frac{\tau}{4q},0,1,\sqrt{-4}\right) \\ \vartheta_2(\tau)&=\sum_{u\equiv r \Mod{q},u,z}e^{2\pi i\tau\frac{u^{2}+z^{2}}{4q}}=\sum_{\substack{\lambda \mo{2q} \\ \lambda\equiv r \Mod{q}}}\vartheta(\tau,\lambda,1,q\sqrt{-4}) \end{aligned}\]
are forms of level \(4q\) and dimension \(-1\). The same holds if we choose
\[Q_4=q(x^{2}+y^{2}+z^{2})+u^{2},\]
where congruence conditions \(\mkern-8mu\mo{q}\) may also be imposed on \(u\).

Putting the relations into exactly the form given by \Sp{Hurwitz} would probably take rather laborious calculations, but no longer seems to me quite so important, now that we have seen that it all comes down to the elementary recurrence relating ternary and quaternary forms. What seems desirable to me now, rather, is to determine \(a(n,Q_4)\) arithmetically by means of the theory of quaternion fields.

I would also like to mention a \emph{generalization of the class number relations} by the above approach: add a positive definite form \(Q_k(u_1,\ldots u_k)\) to the form \(x^{2}+y^{2}+z^{2}\), and we get the form
\[Q_{k+3}=x^{2}+y^{2}+z^{2}+Q_k(u_1,\ldots u_k)\]
in \(k+3\) variables. In readily understood shorthand it follows that
\[a(n,Q_{k+3})=\sum_{m=0}^{n}a_3(n-m)a(m,Q_k).\]
In particular, if we choose \(Q_k\) to be a sum of three squares as well, we have
\[\sum_{m=0}^{n}a_3(m)a_3(n-m)=a_6(n), \tag{3}\]
where \(a_6(n)\) is the number of representations of \(n\) as a sum of 6 \NFolio{HE26c}{249}squares, and has the value
\[a_6(n)=16\sum_{d/n;\ \frac{n}{d}\equiv 1(4)}d^{2}\operatorname{sgn}d-4\sum_{\substack{d/n \\ d>0}}\left(\frac{-4}{d}\right)d^{2}.\]
Thus we have a \emph{quadratic class number relation}.

Finally, we can apply the recurrence principle to the form \(Q_3\) itself and get
\[a_3(n)=\sum_{u}a_2(n-u^{2}),\]
where \(a_2(n)\) denotes the number of solutions of \(n=x^{2}+y^{2}\). If we substitute its known value, we get
\[a_3(n)=\sum_{\substack{d_1,d_2>0 \\ n-d_1\cdot d_2=\text{a square.}}}\left(\frac{-4}{d_1}\right).\]
This formula is perhaps noteworthy because it gives an expression, derived by purely arithmetical means, for the class number hidden in \(a_3(n)\), without using a limiting process as one has done up to now, following \Sp{Dirichlet}.

Hamburg, February 12, 1927.

\selectlanguage{english}\frenchspacing
\UnitStart{11}{No. 11}{11. Behavior under modular substitutions (1927)}
\Source{\emph{J.\ reine angew.\ Math.} 157 (1927), pp.~159--170}
\PaperTitle{\NFolio{HE27b}{159}On the Behavior of \(\sum\limits_{m,n}e^{2\pi i\tau\frac{|m^{2}-2n^{2}|}{8}}\) and Similar Functions under Modular Substitutions.}
\Center{By E. Hecke in Hamburg.}
For the \emph{Dirichlet} series \(\sum\limits_{n=1}^{\infty}\frac{a_n}{n^{s}}\) we still know of no general property that expresses what is special about this type of series: the bases of the powers \(n^{s}\) are the natural numbers \(n\). In the closely related series \(\sum\limits_{n=1}^{\infty}a_ne^{-nt}\), however, the fact that the \(n\) are integers is fully expressed by saying that this function of \(t\) is purely periodic with period \(2\pi i\). It therefore seems important for the theory of \emph{Dirichlet} series to find, for the series \(\Sigma a_ne^{-nt}\) associated with a series \(\sum\frac{a_n}{n^{s}}\), new properties that also make use of its periodicity. For \emph{Riemann}'s \(\zeta(s)\) and the \emph{Dedekind} zeta functions of imaginary quadratic number fields, this question leads to well-known and important functional properties, which say roughly that the corresponding power series are elliptic modular forms of a level that can be specified exactly. Thus, for example, for all substitutions in a certain congruence subgroup of the modular group they satisfy an equation of the type
\[f\left(\frac{a\tau+b}{c\tau+d}\right)=(c\tau+d)f(\tau).\]

I would like to show in what follows that power series arising from a real quadratic field, such as
\[D(\tau)=\sum_{1\leqq m+n\sqrt{2}<1+\sqrt{2}}e^{2\pi i\tau\frac{|m^{2}-2n^{2}|}{8}},\]
have similar properties too. For example, for the congruence group of level 8, this \(D(\tau)\) satisfies the equation
\[D\left(\frac{a\tau+b}{c\tau+d}\right)=(c\tau+d)D(\tau)+\Psi\left(\tau,\begin{matrix} ab \\ cd \end{matrix}\right)\quad (c>0),\]
\NFolio{HE27b}{160}where the additional term \(\Psi(\tau)\) has a property that \(D(\tau)\) lacks: it is regular throughout the \(\tau\)-plane slit along the half-line \(-\infty\cdots-\frac{d}{c}\), and it also has a simple asymptotic expansion at \(\tau=\infty\).

One may well grant this class of functions a certain venerable place in history, since \emph{Dirichlet}, as early as his classic paper of 1840\Fn{Crelle's Journal, vol. 21; Werke, vol. I, p. 467.}, points to these series without being able to give any simple property of them. They drew attention again and again in similar contexts later on, but no one could say anything about them then either\Fn{\emph{H. Weber}, Zahlentheoretische Untersuchungen aus dem Gebiet der elliptischen Funktionen II. Göttinger Nachrichten 1893, p. 150. --- The asymptotic behavior of these functions has recently been investigated in a paper by \emph{H. Petersson}: Über die Darstellung natürlicher Zahlen durch definite und indefinite quadratische Formen von \(2r\) Variabeln, Abhandlungen a. d. Math. Seminar der Hambg. Univers. vol. IV (1926).}. With the analytic tools we have today, treating them is almost a matter of course: pass to the \emph{Dirichlet} series by means of the \emph{Mellin} integral and apply the functional equation of the zeta functions of the real quadratic field. This gives the behavior under the substitution \(-\frac{1}{\tau}\). For arbitrary modular substitutions one then argues by a method I have set out elsewhere for binary theta series\Fn{In the Riemann memorial volume of Mathematische Annalen (1927).}.

\Head{\SecKey{11-s1}\HeadMark{11-h644}{§ 1. Recasting the Functional Equation of the Zeta Functions}§ 1. Recasting the Functional Equation of the Zeta Functions.}
In this section we will derive a form of the functional equation of the zeta functions of the real quadratic field that is clearer for many purposes. It comes from considering, instead of the functions
\[\sum_{\mathfrak{n}}\frac{\chi(\mathfrak{n})}{|N(\mathfrak{n})|^{s}},\]
where the sum runs over all integral ideals \(\mathfrak{n}\) of the field, only the sums over the ideals \(\mathfrak{n}\) in a particular residue class.

In the real quadratic field \(K(\sqrt{D})\) of discriminant \(D\), let \(\mathfrak{a}\) be an arbitrary nonzero integral ideal and \(A\) its (positive) norm. Let \(Q\) be a positive rational integer and \(\varrho\) an integer in \(K\) divisible by \(\mathfrak{a}\). We consider the functions
\[\zeta_0(s;\varrho,\mathfrak{a},Q\sqrt{D})=A^{s}\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}}|N(\mu)|^{-s} \tag{1}\]
\[\zeta_1(s;\varrho,\mathfrak{a},Q\sqrt{D})=A^{s}\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}}\mathit{sgn}N(\mu)\cdot|N(\mu)|^{-s}, \tag{2}\]
where the sum is to run over a complete system of integers \(\mu\) nonassociate \(\mkern-8mu\mo{Q\sqrt{D}}\) that are \(\equiv\varrho \Mod{\mathfrak{a}Q\sqrt{D}}\), excluding \(\mu=0\).

\NFolio{HE27b}{161}With the functional equations of the \emph{Dedekind} zeta functions in mind, we further define the following \(\xi\)-functions:
\[\begin{aligned} \xi_0(s;\varrho,\mathfrak{a},Q\sqrt{D})&=\Gamma\left(\frac{s}{2}\right)^{2}\left(\frac{QD}{\pi}\right)^{s}\zeta_0(s;\varrho,\mathfrak{a},Q\sqrt{D}) \\ \xi_1(s;\varrho,\mathfrak{a},Q\sqrt{D})&=\Gamma\left(\frac{s+1}{2}\right)^{2}\left(\frac{QD}{\pi}\right)^{s}\zeta_1(s;\varrho,\mathfrak{a},Q\sqrt{D}). \end{aligned} \tag{3}\]

These functions are regular for \(\mathfrak{R}(s)>1\). We will briefly derive their analytic continuation directly by the familiar procedure with the \(\Gamma\) integral, since reduction to functions with class characters is no simpler, given the distinction between primitive and imprimitive characters.

For this purpose we use the following two familiar theta formulas, which we need for positive \(t\), \(t'\):
\[\begin{aligned} \sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{-\pi\frac{t\mu^{2}+t'\mu'^{2}}{AQD}}&=\frac{1}{Q\sqrt{D}}\frac{1}{\sqrt{tt'}}\sum_{\lambda\equiv 0(\mathfrak{a})}e^{-\frac{\pi}{AQD}\left(\frac{\lambda^{2}}{t'}+\frac{\lambda'^{2}}{t}\right)+2\pi iS\left(\frac{\lambda'\varrho}{AQD}\right)} \\ &=\frac{1}{Q\sqrt{D}\sqrt{tt'}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}e^{-\frac{\pi}{AQD}\left(\frac{\mu^{2}}{t'}+\frac{\mu'^{2}}{t}\right)} \end{aligned} \tag{1}\]
\[\begin{aligned} &\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi\frac{t\mu^{2}+t'\mu'^{2}}{AQD}} \\ &\quad =\frac{-1}{Q\sqrt{D}(\sqrt{tt'})^{3}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\frac{\pi}{AQD}\left(\frac{\mu^{2}}{t'}+\frac{\mu'^{2}}{t}\right)}. \end{aligned} \tag{2}\]

By means of the \(\Gamma\) integral we can then express \(\xi_0\) and \(\xi_1\) in terms of these theta series as follows:
\[\begin{aligned} \xi_0(s,\varrho,\mathfrak{a},Q\sqrt{D})&=2\int\limits_{v=-l}^{+l}\int\limits_{u=0}^{\infty}u^{s}\sum'_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \\ \xi_1(s,\varrho,\mathfrak{a},Q\sqrt{D})&=\frac{2\pi}{AQD}\int\limits_{v=-l}^{+l}\int\limits_{u=0}^{\infty}u^{s+1}\sum'_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u}. \end{aligned}\]

Here we assume \(\mathfrak{R}(s)>1\), and \(l=l(Q\sqrt{D})\) is the logarithm of the fundamental unit \(\mkern-8mu\mo{Q\sqrt{D}}\). To get a representation valid for all \(s\), we split the interval of integration for \(u\) into the two subintervals \(u=0\ldots 1\) and \(u=1\ldots\infty\) and use the transformation formulas in the first part. We still have to take into account any constant term that may occur in the theta series. If we set
\[\delta(\varrho)=\delta(\varrho,\mathfrak{a},Q\sqrt{D})=\left\{\begin{aligned} &1, \text{ if } \varrho\equiv 0(\mathfrak{a}Q\sqrt{D}) \\ &0 \text{ otherwise} \end{aligned}\right\}, \tag{4}\]
the transformation just described gives: \NFolio{HE27b}{162}\[\begin{aligned} \xi_0(s;\varrho,\mathfrak{a},Q\sqrt{D})&=\frac{4l}{Q\sqrt{D}(s-1)}-\delta(\varrho)\frac{4l}{s} \\ &\quad +\frac{2}{Q\sqrt{D}}\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{1-s}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum'_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \\ &\quad +2\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{s}\sum'_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \end{aligned}\]
\[\begin{aligned} &\xi_1(s;\varrho,\mathfrak{a},Q\sqrt{D})= \\ &\quad -\frac{2}{Q\sqrt{D}}\frac{\pi}{AQD}\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{2-s}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)}\sum_{\mu\equiv\alpha(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u} \\ &\quad +\frac{2\pi}{AQD}\int\limits_{v=-l}^{+l}\int\limits_{u=1}^{\infty}u^{s+1}\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu\mu'e^{-\pi u\frac{\mu^{2}e^{v}+\mu'^{2}e^{-v}}{AQD}}\frac{du dv}{u}. \end{aligned}\]

These expressions define \(\xi_0\), \(\xi_1\) as analytic functions for all finite complex \(s\); of these, \(\xi_0\) has simple poles at \(s=0\), 1, while elsewhere \(\xi_0\), \(\xi_1\) are regular. Using the equation
\[\sum_{\substack{\varrho \mo{\mathfrak{a}Q\sqrt{D}} \\ \varrho\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho\beta'}{AQD}\right)}=\delta(\beta)\cdot Q^{2}D, \text{ if } \beta\equiv 0(\mathfrak{a}),\]
we then find that the functional property we sought takes the form
\[\xi_k(1-s;\beta;\mathfrak{a},Q\sqrt{D})=\frac{(-1)^{k}}{Q\sqrt{D}}\sum_{\substack{\varrho \mon{\mathfrak{a}Q\sqrt{D}} \\ \varrho\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho\beta'}{AQD}\right)}\xi_k(s;\varrho,\mathfrak{a},Q\sqrt{D})(k=0,1). \tag{5}\]

\Head{\SecKey{11-s2}\HeadMark{11-h653}{§ 2. The Behavior of the Power Series under the Substitution −1/τ}§ 2. The Behavior of the Power Series under the Substitution \(-\frac{1}{\tau}\).}
The functional properties of \(\xi_0\), \(\xi_1\) now reappear in a very remarkable form in the power series associated with \(\xi_0\), \(\xi_1\). If, for \(t\) with positive real part, we set
\[\Phi_k(t;\varrho,\mathfrak{a},Q\sqrt{D})=\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}}(\operatorname{sgn}\mu\mu')^{k}e^{-2\pi t\frac{|\mu\mu'|}{AQD}}\quad (k=0,1) \tag{6}\]
(so that the term with \(\mu=0\) is always to be omitted), then, as is well known, \emph{Mellin}'s formula gives
\[\begin{aligned} &2\pi i\Phi_k(t;\varrho,\mathfrak{a},Q\sqrt{D}) \\ &\quad =\int\limits_{\frac{3}{2}-i\infty}^{\frac{3}{2}+i\infty}\frac{\Gamma(s)}{(2\pi t)^{s}}(QD)^{s}\zeta_k(s;\varrho,\mathfrak{a},Q\sqrt{D})ds \end{aligned}\]
\NFolio{HE27b}{163}\[=\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)}{\Gamma\left(\frac{s+k}{2}\right)^{2}}\frac{1}{(2t)^{s}}\xi_k(s;\varrho,\mathfrak{a},Q\sqrt{D})ds.\]
Here \(t^{s}=e^{s\log t}\), where \(\log t\) denotes the unique branch in the right half-plane that is real for positive \(t\).

For \(k=0\), applying the functional equation of \(\xi_0\) and taking account of the sole pole \(s=1\) of the integrand, we then get further:
\[\begin{aligned} &2\pi i\Phi_0(t;\varrho,\mathfrak{a},Q\sqrt{D}) \\ &=\frac{1}{Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(-\frac{1}{2})}\frac{\Gamma(1-s)}{\Gamma\left(\frac{1-s}{2}\right)^{2}}\frac{1}{(2t)^{1-s}}\xi_0(s;\beta,\mathfrak{a},Q\sqrt{D})ds \\ &=2\pi i\cdot\frac{2l}{\pi Q\sqrt{D}}\frac{1}{t} \\ &+\frac{1}{Q\sqrt{D}}\sum_{\beta}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(1-s)\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma\left(\frac{1-s}{2}\right)^{2}(2t)^{1-s}}\left(\frac{QD}{\pi}\right)^{s}\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})ds. \end{aligned}\]
But since
\[\Gamma\left(\frac{s}{2}\right)\Gamma\left(\frac{s+1}{2}\right)=2^{1-s}\sqrt{\pi}\Gamma(s),\]
we have
\[\frac{\Gamma(1-s)\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma\left(\frac{1-s}{2}\right)^{2}}=2^{1-2s}\frac{\Gamma(s)\cos\frac{s\pi}{2}}{\sin\frac{s\pi}{2}}\]
\[\begin{aligned} &\Phi_0(t;\varrho,\mathfrak{a},Q\sqrt{D})=\frac{2l}{\pi Q\sqrt{D}}\frac{1}{t} \\ &+\frac{1}{2\pi i}\frac{1}{t}\frac{1}{Q\sqrt{D}}\sum_{\beta}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)(tQD)^{s}}{(2\pi)^{s}}\cot\frac{s\pi}{2}\cdot\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})ds. \end{aligned}\]

In the same way we get
\[\begin{aligned} &\Phi_1(t;\varrho,\mathfrak{a},Q\sqrt{D})= \\ &=\frac{-1}{2\pi iQ\sqrt{D}}\frac{1}{t}\sum_{\beta}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)(tQD)^{s}}{(2\pi)^{s}}\operatorname{tg}\frac{s\pi}{2}\cdot\zeta_1(s;\beta,\mathfrak{a},Q\sqrt{D})ds. \end{aligned}\]

Now at last we turn to the function \(D(\tau;\varrho,\mathfrak{a},Q\sqrt{D})\) that is the real object of our investigation:
\[\EqKey{en-eq-657-7}D(\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}},\ \mu\mu'>0}}e^{2\pi i\tau\frac{\mu\mu'}{AQD}}, \tag{7}\]
where \(\tau\) is a variable with positive imaginary part. The additional condition ``\(\mu\mu'>0\)'' on the sum is essential. Obviously, \NFolio{HE27b}{164}\[D(it;\varrho,\mathfrak{a},Q\sqrt{D})=\frac{\Phi_0(t,\varrho,\mathfrak{a},Q\sqrt{D})+\Phi_1(t,\varrho,\mathfrak{a},Q\sqrt{D})}{2},\]
and the equations proved above for \(\Phi_0\), \(\Phi_1\) give, when we write them with \(\frac{1}{t}\) in place of \(t\):
\[\begin{aligned} &\left[D\left(\frac{i}{t};\varrho,\mathfrak{a},Q\sqrt{D}\right)-\frac{l}{\pi Q\sqrt{D}}t\right]\cdot\frac{2\pi iQ\sqrt{D}}{t} \\ &=\frac{1}{2}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)(QD)^{s}}{(2\pi t)^{s}}\left[\cot\frac{s\pi}{2}\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})-\operatorname{tg}\frac{s\pi}{2}\cdot\zeta_1(s;\ldots)\right]ds. \end{aligned}\]

In this integral we have\Fn{In \(\sum\limits_{(\mu)}\) the summation conditions \(\mu\equiv\beta \Mod{\mathfrak{a}Q\sqrt{D}}\), \((\mu)_{Q\sqrt{D}}\) must always be added.}
\[\begin{aligned} &\frac{1}{2}\cot\frac{s\pi}{2}\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})-\frac{1}{2}\operatorname{tg}\frac{s\pi}{2}\zeta_1(s;\ldots) \\ &\quad =A^{s}\sum_{\substack{(\mu) \\ \mu\mu'>0}}N^{-s}\cot s\pi+A^{s}\sum_{\substack{(\mu) \\ \mu\mu'<0}}N^{-s}\frac{1}{\sin s\pi}, \end{aligned}\]
and by
\[\EqKey{en-eq-658-8}\cot s\pi=i+\frac{1}{e^{is\pi}\sin s\pi} \tag{8}\]
this is equal to
\[iA^{s}\sum_{\mu\mu'>0}N^{-s}+\frac{A^{s}e^{-is\pi}}{\sin s\pi}\sum_{\mu\mu'>0}N^{-s}+\frac{A^{s}}{\sin s\pi}\sum_{\mu\mu'<0}N^{-s}.\]
Here we have set \(N=|\mu\mu'|\).

This leads us to the following functions:
\[\EqKey{en-eq-659-9}\frac{1}{2\pi i}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)}{w^{s}\sin s\pi}F(s;\beta,\mathfrak{a},Q\sqrt{D})ds=M(w), \tag{9}\]
where \(F(s;\beta,\mathfrak{a},Q\sqrt{D})=\sum\limits_{\mu\mu'>0}N^{-s}\)\FnAgain{}.

\noindent For the complex variable \(w\), let \(w^{s}=e^{s\log|w|+is\arg w}\), where initially
\[-\frac{3}{2}\pi<\arg w<\frac{\pi}{2}.\]
Since
\[\frac{\Gamma(\frac{3}{2}+iv)}{\sin(\frac{3}{2}+iv)\pi}=O(e^{-\frac{3}{2}(\pi-\varepsilon)|v|})\]
for every \(\varepsilon>0\) as \(|v|\rightarrow\infty\), \(M(w)\) is regular throughout the plane slit in this way, but it can then be continued across the cut in one direction, so that it is many-valued in the domain
\[-\frac{3}{2}\pi<\arg w<\frac{3}{2}\pi.\]

\NFolio{HE27b}{165}The different branches \(M^{*}(w)\) and \(M(w)\) are related as follows: for \(-\frac{3}{2}\pi<\arg w<-\frac{\pi}{2}\), the identity
\[\frac{1}{e^{2is\pi}\sin s\pi}=\frac{1}{\sin s\pi}-2ie^{-is\pi}\]
makes the second branch equal to
\[\begin{aligned} M^{*}(w)&=M(w)-\frac{2i}{2\pi i}\int\limits_{\frac{3}{2}}\frac{\Gamma(s)F(s)}{e^{is\pi}w^{s}}ds \\ &=M(w)-2i\sum_{\mu\mu'>0}e^{+wN}=M(w)-2iD\left(-iw\frac{AQD}{2\pi};\beta,\mathfrak{a},Q\sqrt{D}\right). \end{aligned}\]
But the function \(D\), as follows among other things from the later formulas, cannot be continued beyond the domain \(-\frac{3}{2}\pi<\arg w<-\frac{\pi}{2}\), so \(M(w)\) cannot be continued beyond the boundary of the two-sheeted domain
\[-\frac{3}{2}\pi<\arg w<\frac{3}{2}\pi.\]
--- The combination
\[H(w)=M(e^{i\pi}w;\beta,\mathfrak{a})+M(\frac{w}{D};\beta\sqrt{D},\mathfrak{a}\sqrt{D})\]
is therefore regular in the domain
\[-\frac{3}{2}\pi<\arg w<\frac{\pi}{2}\]
and cannot be continued across the boundary half-line from either side. Thus, on introducing the variable \(\tau=iw\), \(H(w)\) is regular throughout the \(\tau\)-plane slit along the negative real axis and cannot be continued beyond it.

By shifting the contour of integration in \Go{en-eq-659-9}{(9)}, we can easily get an asymptotic representation of \(M(w)\) as \(|w|\rightarrow\infty\), namely
\[\EqKey{en-eq-662-10}M(-i\tau)=-\frac{1}{\pi}\sum_{n=2}^{p}\frac{(n-1)!}{i^{n}\tau^{n}}F(n;\beta,\mathfrak{a},Q\sqrt{D})+R_p(\tau), \tag{10}\]
where, for any fixed \(p\), \(\varepsilon(\varepsilon>0)\), we have
\[|R_p(\tau)|<\frac{K}{|\tau|^{p+1}}\quad \text{ for }\quad -(\pi-\varepsilon)<\arg\tau<\pi-\varepsilon\]
with a suitable constant \(K\).

Finally, we can also get another representation of \(M(w)\), more useful for some purposes, as follows. Since
\[\int\limits_{0}^{\infty}\frac{xdx}{(x+w)x^{s}}=\frac{-\pi w}{w^{s}\sin s\pi}\quad (1<\mathfrak{R}(s)<2,-\pi<\arg w<\pi),\]
\NFolio{HE27b}{166}we have
\[\begin{gathered} \frac{1}{2\pi i}\int\limits_{(\frac{3}{2})}\frac{\Gamma(s)ds}{w^{s}\sin s\pi}=\frac{-1}{\pi w}\int\limits_{0}^{\infty}\frac{xe^{-x}dx}{x+w} \end{gathered} \tag{11}\]
\[M(w)=\frac{-1}{\pi w}\int\limits_{0}^{\infty}\frac{x}{x+w}\sum_{\mu\mu'>0}e^{-Nx}dx\]
\[H(w)=\frac{1}{\pi w}\int\limits_{0}^{\infty}\frac{x}{x-w}\sum_{\mu\mu'>0}e^{-Nx}dx-\frac{1}{\pi w}\int\limits_{0}^{\infty}\frac{x}{x+w}\sum_{\mu\mu'<0}e^{-Nx}dx\]
for
\[-\pi<\arg w<0\]
if we take the positive real axis as the path of integration. Instead, in the first integral we can take the half-line \(\arg x=\frac{\pi}{2}-\varepsilon\) and in the second the half-line \(\arg x=-\left(\frac{\pi}{2}-\varepsilon\right)\); the formula then holds for
\[-\frac{3}{2}\pi+\varepsilon<\arg w<\frac{\pi}{2}-\varepsilon,\]
and so we finally get
\[\begin{aligned} &\frac{1}{2\pi i}\int\limits_{(\frac{3}{2})}\frac{1}{2}\frac{\Gamma(s)(QD)^{s}}{(2\pi t)^{s}}\left[\cot\frac{s\pi}{2}\cdot\zeta_0(s;\beta,\mathfrak{a},Q\sqrt{D})-\operatorname{tg}\frac{s\pi}{2}\cdot\zeta_1(s;\ldots)\right]ds \\ &\quad =iD(it;\beta,\mathfrak{a},Q\sqrt{D}) \\ &\quad +\frac{1}{\pi t}\int\limits_{0}^{\infty}\frac{x}{x-t}D(ix;\beta,\mathfrak{a},Q\sqrt{D})dx \\ &\quad -\frac{1}{\pi t}\int\limits_{0}^{\infty}\frac{x}{x+t}D(ix;\beta\omega,\mathfrak{a}\omega,Q\sqrt{D})dx, \end{aligned}\]
where \(\omega\) is any integer with negative norm.

This at last proves the basic formula:
\[\EqKey{en-eq-664-12}\begin{aligned} &D\left(-\frac{1}{\tau};\varrho,\mathfrak{a},Q\sqrt{D}\right)+\frac{l(Q\sqrt{D})}{\pi Q\sqrt{D}}i\tau \\ &\quad =\frac{\tau}{Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}D(\tau;\beta,\mathfrak{a},Q\sqrt{D}) \\ &\quad +\frac{1}{\pi Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{0}^{\infty}\frac{x}{x+i\tau}D(ix;\beta,\mathfrak{a},Q\sqrt{D})dx \\ &\quad -\frac{1}{\pi Q\sqrt{D}}\sum_{\substack{\beta \mo{\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}e^{2\pi iS\left(\frac{\varrho'\beta}{AQD}\right)}\int\limits_{0}^{\infty}\frac{x}{x-i\tau}D(ix;\beta\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx, \end{aligned}\tag{12}\]
valid for \(\tau=|\tau|e^{i\varphi}\) with \(\frac{\pi}{2}<\varphi<\pi\), \(|\tau|>0\).

\NFolio{HE27b}{167}Alongside this equation we have the one that follows immediately from definition \Go{en-eq-657-7}{(7)},
\[D(\tau+k;\varrho,\mathfrak{a},Q\sqrt{D})=e^{2\pi ik\frac{\varrho\varrho'}{AQD}}D(\tau;\varrho,\mathfrak{a},Q\sqrt{D}), \tag{13}\]
for all rational integers \(k\); combining these two statements thus gives the behavior of \(D(\tau)\) under arbitrary modular substitutions. To carry out the calculation along exactly the same lines as in the paper cited, we need only bear in mind that for \(D(\tau)\) too, and for all natural numbers \(n\), we have the relation
\[\EqKey{en-eq-665-14}D(\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\frac{l(Q\sqrt{D})}{l(nQ\sqrt{D})}\sum_{\substack{\alpha \mo{n\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}}D(n\tau;\alpha,\mathfrak{a},nQ\sqrt{D}). \tag{14}\]
The numerical factor in front of \(\Sigma\) is the number of distinct units \(\mkern-8mu\mo{Q\sqrt{D}}\) that are nonassociate \(\mkern-8mu\mo{nQ\sqrt{D}}\).

\Head{\SecKey{11-s3}\HeadMark{11-h666}{§ 3. Behavior under Arbitrary Modular Substitutions}§ 3. Behavior under Arbitrary Modular Substitutions.}
Let \(\frac{a\tau+b}{c\tau+d}\) now be a modular substitution,
\[c>0,\quad \frac{a\tau+b}{c\tau+d}=\frac{a}{c}-\frac{1}{c(c\tau+d)}.\]
In the calculation that follows, certain combinations of roots of unity again arise in connection with this substitution---the same as in the paper cited on p. 160, note 3. Let us first give their elementary properties:

If \(\beta\equiv 0(\mathfrak{a})\), we set, for fixed \(a\), \(b\), \(c\), \(d\),
\[\varphi(\varrho,\beta)=\sum_{\substack{\alpha \mo{c\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}}e^{2\pi i\frac{a\alpha\alpha'}{cAQD}+2\pi iS\left(\frac{\alpha'\beta}{cAQD}\right)+2\pi i\frac{d\beta\beta'}{cAQD}}.\]
For this we have
\[\varphi(\varrho+\lambda,\beta)=e^{-2\pi i\frac{ab\lambda\lambda'+bS(\lambda\beta')}{AQD}}\varphi(\varrho,\beta+a\lambda),\quad \text{ if } \lambda\equiv 0(\mathfrak{a}). \tag{15}\]
and
\[\EqKey{en-eq-668-16}\varphi(\varrho,\beta c)=e^{2\pi i\frac{cd\beta\beta'+S(\varrho'\beta)}{AQD}}\varphi(\varrho,0). \tag{16}\]
It follows, on taking \(\lambda=-d\beta\) and putting \(\varrho+d\beta\) in place of \(\varrho\), that
\[\EqKey{en-eq-668-17}\varphi(\varrho,\beta)=e^{-2\pi i\frac{bd\beta\beta'+bS(\varrho'\beta)}{AQD}}\varphi(\varrho+d\beta,0), \tag{17}\]
and hence
\[\EqKey{en-eq-668-18}\varphi(\varrho,\beta_1)=\varphi(\varrho,\beta_2),\quad \text{ if } \beta_1\equiv\beta_2 \Mod{\mathfrak{a}Q\sqrt{D}}. \tag{18}\]
If in addition \(c\equiv 0 \Mod{QD}\), then \Go{en-eq-668-17}{(17)}, \Go{en-eq-668-18}{(18)} give
\[\varphi(\varrho,\beta c)=\varphi(\varrho+d\beta c,0)=\varphi(\varrho,0),\]
and by \Go{en-eq-668-16}{(16)} we have
\[\varphi(\varrho,\beta c)=e^{2\pi i\frac{S(\varrho'\beta)}{AQD}}\varphi(\varrho,0).\]
\NFolio{HE27b}{168}Thus
\[\varphi(\varrho,0)=0, \text{ if } \varrho\not\equiv 0 \Mod{\mathfrak{a}Q\sqrt{D}},\ c\equiv 0 \Mod{QD},\]
and by \Go{en-eq-668-18}{(18)}
\[\begin{gathered} \varphi(\varrho,\beta)=0, \text{ if } \varrho+d\beta\not\equiv 0(\mathfrak{a}Q\sqrt{D}),\ c\equiv 0(QD), \\ \varphi(\varrho,-a\varrho)=e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}\varphi(0,0),\quad \text{ if } c\equiv 0(QD). \end{gathered}\]

When \(c\equiv 0(QD)\), an elementary, if somewhat involved, calculation using the formula for \emph{Gauss} sums gives the following value for \(\varphi(0,0)\):
\[\EqKey{en-eq-669-19}\varphi(0,0)=\left(\frac{D}{a}\right)|c|Q\sqrt{D},\quad \text{ if } c\equiv 0(QD). \tag{19}\]

Using these relations, we get from \Go{en-eq-664-12}{(12)}, for an arbitrary modular substitution with \(c>0\),
\[\begin{aligned} &D\left(\frac{a\tau+b}{c\tau+d};\varrho,\mathfrak{a},Q\sqrt{D}\right) \\ &=\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\substack{\alpha \mo{c\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}}D\left(a-\frac{1}{c\tau+d};\alpha,\mathfrak{a},cQ\sqrt{D}\right) \\ &=\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\alpha\equiv\varrho(\mathfrak{a}Q\sqrt{D})}e^{2\pi i\frac{a\alpha\alpha'}{cAQD}}D\left(\frac{-1}{c\tau+d};\alpha,\mathfrak{a},cQ\sqrt{D}\right) \\ &=\frac{-l(Q\sqrt{D})}{\pi cQ\sqrt{D}}i(c\tau+d)\varphi(\varrho,0)+\frac{c\tau+d}{cQ\sqrt{D}}\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\substack{\beta \mo{c\mathfrak{a}Q\sqrt{D}} \\ \beta\equiv 0(\mathfrak{a})}}\varphi(\varrho,\beta)D(c\tau;\beta,\mathfrak{a},cQ\sqrt{D}) \\ &+\frac{1}{\pi cQ\sqrt{D}}\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\beta \mo{c\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\beta)e^{-2\pi i\frac{d\beta\beta'}{cAQD}}L(c\tau+d;\beta,\mathfrak{a},cQ\sqrt{D}) \\ &-\frac{1}{\pi cQ\sqrt{D}}\frac{l(Q\sqrt{D})}{l(cQ\sqrt{D})}\sum_{\beta \mo{c\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\beta)e^{-2\pi i\frac{d\beta\beta'}{cAQD}}L(-(c\tau+d);\beta\sqrt{D},\mathfrak{a}\sqrt{D},cQ\sqrt{D}), \end{aligned}\]
where we have set
\[L(\tau;\alpha,\mathfrak{a},Q\sqrt{D})=\int\limits_{0}^{\infty}\frac{x}{x+i\tau}D(ix;\alpha,\mathfrak{a},Q\sqrt{D})dx.\]

Using \Go{en-eq-665-14}{(14)}, \Go{en-eq-668-18}{(18)}, we can also write this as
\[\EqKey{en-eq-671-20}\left\{\begin{aligned} &D\left(\frac{a\tau+b}{c\tau+d};\varrho,\mathfrak{a},Q\sqrt{D}\right)=-\frac{l(Q\sqrt{D})}{\pi cQ\sqrt{D}}i(c\tau+d)\varphi(\varrho,0) \\ &+\frac{c\tau+d}{cQ\sqrt{D}}\sum_{\gamma \mo{\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\gamma)D(\tau;\gamma,\mathfrak{a},Q\sqrt{D}) \\ &+\frac{1}{\pi cQ\sqrt{D}}\sum_{\gamma}\varphi(\varrho,\gamma)\int\limits_{i\frac{d}{c}}^{\infty}\frac{cx-id}{x+i\tau}D(ix;\gamma,\mathfrak{a},Q\sqrt{D})dx \\ &-\frac{1}{\pi cQ\sqrt{D}}\sum_{\gamma}\varphi(\varrho,\gamma)\int\limits_{-i\frac{d}{c}}^{\infty}\frac{cx+id}{x-i\tau}D(ix;\gamma\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx. \end{aligned}\right. \tag{20}\]
\NFolio{HE27b}{169}If in addition
\[c\equiv 0 \Mod{QD},\quad c>0,\]
then \Go{en-eq-669-19}{(19)} gives the following final result:
\[\begin{aligned} &D\left(\frac{a\tau+b}{c\tau+d};\varrho,\mathfrak{a},Q\sqrt{D}\right)=\frac{-l(Q\sqrt{D})}{\pi}i(c\tau+d)\delta(\varrho)\left(\frac{D}{a}\right) \\ &\quad +\left(\frac{D}{a}\right)e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}(c\tau+d)D(\tau;a\varrho,\mathfrak{a},Q\sqrt{D}) \\ &\quad +\left(\frac{D}{a}\right)\frac{e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}}{\pi}\int\limits_{i\frac{d}{c}}^{\infty}\frac{cx-id}{x+i\tau}D(ix;a\varrho,\mathfrak{a},Q\sqrt{D})dx \\ &\quad -\left(\frac{D}{a}\right)\frac{e^{2\pi i\frac{ab\varrho\varrho'}{AQD}}}{\pi}\int\limits_{-i\frac{d}{c}}^{\infty}\frac{cx+id}{x-i\tau}D(ix;a\varrho\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx. \end{aligned} \tag{21}\]

The formula closely resembles the formulas for the behavior of elliptic modular forms arising from imaginary or real quadratic number fields; it is only the terms containing integrals that are absent there. Even so, what we showed in \Go{en-11-s2}{§ 2} tells us that these terms are regular throughout the plane of the variable \(\tau\), except along the real axis from \(-\infty\) to \(-\frac{d}{c}\).

By letting \(\tau\) tend to infinity in \Go{en-eq-671-20}{(20)}, we can use the formula to study the behavior of \(D(\tau)\) near an arbitrary rational boundary point \(\frac{a}{c}\). For this we substitute the asymptotic expansions from \Go{en-11-s2}{§ 2} for the integrals. If we bear in mind that the numbers \(\varphi(\varrho,\gamma)c^{-1}\) take only finitely many different values (for fixed \(Q\sqrt{D}\)), since for modular substitutions that are congruent \(\mkern-8mu\mo{QD}\) the values of \(\frac{\varphi(\varrho,\gamma)}{c}\) agree, we can conclude the following from \Go{en-eq-662-10}{(10)}, \Go{en-eq-671-20}{(20)}: setting
\[\tau_1=\frac{-1}{c\tau+d}\quad (c>0),\]
we have
\[\begin{aligned} &D\left(\frac{a}{c}+\frac{\tau_1}{c};\varrho,\mathfrak{a},Q\sqrt{D}\right)=\frac{l(Q\sqrt{D})i\varphi(\varrho,0)}{\pi cQ\sqrt{D}\tau_1} \\ &\quad -\frac{1}{c\tau_1Q\sqrt{D}}\sum_{\gamma \mo{\mathfrak{a}Q\sqrt{D}}}\varphi(\varrho,\gamma)D\left(-\frac{d}{c}-\frac{1}{c\tau_1};\gamma,\mathfrak{a},Q\sqrt{D}\right)+\Psi(\tau_1)\frac{1}{\tau_1}, \end{aligned}\]
where
\[\Psi(\tau_1)=\sum_{n=2}^{p}u_n\cdot(n-1)!(c\tau_1)^{n}+K_pc^{p+1}\tau_1^{p+1}.\]

Here \(u_2\), \(u_3\), \(\ldots\), \(u_p\) are independent of \(\tau_1\), while \(K_p\) and the \(u_n\) are uniformly \NFolio{HE27b}{170}bounded in \(a\), \(b\), \(c\), \(d\), \(n\), \(p\), provided \(\tau_1\) belongs to the domain \(|\arg\tau_1|<\pi-\varepsilon\) with fixed positive \(\varepsilon\). In particular, then, \(\tau_1\) may also lie arbitrarily close to the positive real axis\Fn{If we replaced \(i\) by \(-i\) in formula \Go{en-eq-658-8}{(8)} and went on using this formula in place of \Go{en-eq-658-8}{(8)}, the other part of the real axis would of course be the singular line for the additional term \(\Psi(\tau_1)\).}.

Finally, let me add that quite analogous formulas must hold for all power series \(\Sigma a_ne^{-nt}\) whose associated \emph{Dirichlet} series \(\Sigma a_nn^{-s}\) satisfies a functional equation of the same type as \(\zeta_0(s)\) or \(\zeta_1(s)\), that is, where the \(\Gamma\)-factor likewise has the form \(\Gamma\left(\frac{s}{2}\right)^{2}\) or \(\Gamma\left(\frac{s+1}{2}\right)^{2}\). This applies in particular to the \emph{Lambert} series \(\sum\limits_{n=1}^{\infty}\frac{e^{-nt}}{1-e^{-nt}}\), where the \emph{Dirichlet} series is \(\zeta^{2}(s)\) (and to its generalization in which \(n\) must also satisfy congruence conditions). For this \emph{Lambert} series Mr. \emph{Wigert}\Fn{Acta mathematica vol. 41 (1917), pp. 197--218.} gave an asymptotic functional equation identical to the special case of our last formula for \(c=1\), \(a=d=0\), and Mr. \emph{Landau}\Fn{Archiv d. Math. und Physik, 3rd series, vol. 27 (1918), p. 144.} later gave a simpler proof of this equation, likewise based on the use of \emph{Mellin}'s formula.

\selectlanguage{english}\frenchspacing
\UnitStart{12}{No. 12}{12. Periods of certain integrals (1928)}
\Source{\emph{Math.\ Z.} 28 (1928), pp.~708--727}
\PaperTitle{\NFolio{HE28b}{708}Determining the Periods of Certain Integrals by Class Field Theory.}
\Center{By}
\Center{E. Hecke in Hamburg.}
In the theory of modular functions, by an integral of the first kind of level \(N\) we mean an analytic function \(f(\tau)\) of the complex variable \(\tau\) that is regular in the interior of the upper half-plane, that changes only by additive constants under all substitutions of the principal congruence group \(\Gamma(N)\) of level \(N\), that is,
\[f\left(\frac{a\tau+b}{c\tau+d}\right)=f(\tau)+\text{const.}\]
if
\[\begin{pmatrix} a & b \\ c & d \end{pmatrix}\equiv\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix} \ModB{\mon{N}},\]
and finally that is also regular at the rational points of the real axis in the corresponding local uniformizers. The number of linearly independent integrals of level \(N\) equals the genus of the algebraic configuration defined by the group \(\Gamma(N)\), which, as is well known, has the value
\[p(N)=1+\frac{\sigma(N)\cdot(N-6)}{12},\quad \sigma(N)=\frac{N^{2}}{2}\prod_{p/N}\left(1-\frac{1}{p^{2}}\right)\quad (N\geqq 3).\]
Here \(\sigma(N)\) is the number of rational points inequivalent under \(\Gamma(N)\); \(p\) runs through the distinct prime divisors of \(N\).

There is still no general theory of these integrals and their periods aimed, say, at determining the algebraic configuration from these periods by its transcendental moduli. The only statements about arbitrary (prime) levels are contained in Hurwitz's theory of modular correspondences, which shows that the algebraic configuration in question must be ``singular'' to a high degree among those of the same genus. There are also results for a few levels \(N\leqq 10\), but the way they are derived \NFolio{HE28b}{709}gives no grounds for conjecturing whether things will be similar at arbitrary levels.

In this paper I will now discuss the periods of a certain class of integrals with a particularly simple rule of formation. An unexpected connection with the theory of complex multiplication emerges\Fn{Complex multiplication enters through the analytic expression for the quantities \(P(\varrho)\) and its evaluation by equations \Go{en-eq-695-7}{(7)}, \Go{en-eq-695-8}{(8)}.}. The deeper algebraic properties of the fields of complex multiplication let us see exactly how the systems of periods of these integrals are arranged. In particular, the main result is as follows for all prime levels \(q\) with \(q\equiv 3 \ModB{\mon{4}}\), \(q>3\):

For each such level there are \(\frac{q-1}{2}\) systems of \(h\) integrals of the first kind each, where \(h\) is the class number of the number field \(K(\sqrt{-q})\), with the following properties. All the periods of these integrals---which, incidentally, are linearly independent---are algebraic numbers and belong to the absolute class field of \(K(\sqrt{-q})\). The simultaneous periods of each of these systems of \(h\) integrals are always conjugate numbers of this field over \(K(\sqrt{-q})\). Each system also contains at least one linear combination all of whose periods are already numbers of the quadratic field \(K(\sqrt{-q})\).

Moreover, one of the systems consists entirely of integrals that already belong to the group \(\Gamma_0^{0}(q)\)\Fn{By \(\Gamma_0^{0}(q)\) I denote the group of modular substitutions \(\tau'=\frac{a\tau+b}{c\tau+d}\) with \(b\equiv c\equiv 0 \ModB{\mon{q}}\).}, and the family of all the \(h\cdot\frac{q-1}{2}\) integrals just mentioned consists of the conjugate integrals of this particular system (under the full modular group).

\emph{As a corollary, it should be stressed that there are therefore always at least \(\frac{q-1}{2}\) elliptic integrals of level \(q\).}

The proof proceeds by showing that certain \(\frac{q-1}{2}\) integrals of the first kind, which under arbitrary modular substitutions transform linearly according to a well-known group discovered by F. Klein, with \(\frac{q(q^{2}-1)}{2}\) substitutions in \(\frac{q-1}{2}\) variables, have periods that turn out to be values of modular functions at ``singular'' arguments. They are numbers in the division field for the conductor \(\sqrt{-q}\) over \(K(\sqrt{-q})\). But this field can also be generated from the absolute class field of \(K(\sqrt{-q})\) by adjoining the \(q\)th roots of unity. \NFolio{HE28b}{710}A closer analysis of this connection, in which we make decisive use of Mr. Hasse's new results\Fn{H. Hasse, Neue Begründung der komplexen Multiplikation, Crelle's Journal \textbf{157} (1927), p. 116 ff.} from the theory of complex multiplication, then leads to the conclusion that certain linear combinations of the \(\frac{q-1}{2}\) integrals must have periods in the absolute class field. As a by-product, we also get a previously unknown representation of Klein's group with coefficients from \(K(\sqrt{-q})\) alone.

In \Go{en-12-s1}{§ 1}, equation \Go{en-eq-691-3}{(3)}, the integrals to be studied are defined by their power series expansion for composite levels as well. They are binary theta series in which the exponent in the general term is a definite integral binary quadratic form in the summation variables. Their functional properties are known. We then show that the integrals formed from them have periods belonging to a division field, precisely defined algebraically, from the theory of complex multiplication. In \Go{en-12-s2}{§ 2} we sharpen these results for the special case of prime level and at the same time prove them again by a simpler route. In \Go{en-12-s3}{§ 3} we then show that a suitable linear transformation of the integrals at hand changes the domain of rationality of the periods from that of the division fields to that of the absolute class field.

Let me add that determining the periods of a given integral involves two different problems: a) determining the full period lattice---which alone is dealt with in this paper---and b) determining the period belonging to a given substitution of the group \(\Gamma(N)\). It is problem b) that comes into consideration for applications to arithmetic. The nature of the relations here can be seen from the corresponding question for integrals of the third kind, where the periods turn out to be factors of class numbers of number fields that have so far been inaccessible\Fn{Cf. my paper: Darstellung von Klassenzahlen als Perioden von Integralen dritter Gattung \(\ldots\), Abh. aus d. Math. Seminar Hamburg \textbf{4} (1925), p. 211.}.

A theory of integrals of the first kind in full generality requires us to study the finite group of linear substitutions that the \(p\) integrals undergo under arbitrary modular substitutions. In fact, as I will show elsewhere, the methods of the algebraic theory of groups make it possible to determine this group completely for an arbitrary prime level.

\NFolio{HE28b}{711}\Head{\SecKey{12-s1}\HeadMark{12-h688}{§ 1. Definition and Main Properties of the Integrals for Arbitrary Composite Levels}§ 1.\NL Definition and Main Properties of the Integrals for Arbitrary Composite Levels.}
The derivative of an integral of the first kind with respect to \(\tau\) is an entire modular form of dimension \(-2\) and level \(N\) that vanishes at all rational points. Conversely, integrating such a form of dimension \((-2)\) always gives an integral of the first kind. The forms of dimension \((-2)\) on which the following investigation rests are defined by the following\Fn{I studied these series in more detail in Math. Ann. \textbf{97} (1926), p. 210.} binary theta series:

In an imaginary quadratic field of discriminant \(D\), let \(\mathfrak{a}\) be an arbitrary nonzero integral ideal of norm \(A\), \(\varrho\) an integer of the field divisible by \(\mathfrak{a}\), and finally \(Q\) a natural number. Now form the infinite series
\[\vartheta_2(\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\mu e^{2\pi i\tau\frac{\mu\mu'}{AQ|D|}}, \tag{1}\]
where the summation variable \(\mu\) is to run through all integers of the field\Fn{A prime on a number from \(K(\sqrt{D})\) always indicates that we pass to its conjugate.} satisfying the congruence. This series converges for every \(\tau\) in the upper half-plane and is an entire modular form of dimension \(-2\) and level \(|QD|\). It also vanishes at all rational points and so defines an integral of the first kind of level \(|QD|\) on integration with respect to \(\tau\) (provided it does not vanish identically). The following equations describe its behavior under the generating substitutions \(\tau'=\tau+1\) and \(\tau'=-\frac{1}{\tau}\) of the modular group:
\[\EqKey{en-eq-690-2}\begin{gathered} \vartheta_2(\tau+1;\varrho,\mathfrak{a},Q\sqrt{D})=\varepsilon^{\frac{\varrho\varrho'}{A}}\vartheta_2(\tau;\varrho,\mathfrak{a},Q\sqrt{D}), \\ \frac{\vartheta_2\left(\frac{-1}{\tau};\varrho,\mathfrak{a},Q\sqrt{D}\right)}{\tau^{2}}=\frac{1}{Q\sqrt{D}}\sum_{\substack{\alpha \mon{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}\varepsilon^{-S\left(\frac{\alpha'\varrho}{A}\right)}\vartheta_2(\tau;\alpha,\mathfrak{a},Q\sqrt{D}). \end{gathered} \tag{2}\]

In the sum, \(\alpha\) runs through a complete system of incongruent numbers \(\mkern-8mu\mon{\mathfrak{a}Q\sqrt{D}}\) that are \(\equiv 0 \ModB{\mon{\mathfrak{a}}}\). The symbol \(S(\omega)\) denotes the trace \(\omega+\omega'\) in the field, and
\[\varepsilon=e^{\frac{2\pi i}{Q|D|}};\quad \sqrt{D} \text{ is positive imaginary.}\]
\NFolio{HE28b}{712}Let us now turn to the integrals and set
\[\EqKey{en-eq-691-3}\begin{aligned} j(\tau;\varrho,\mathfrak{a},Q\sqrt{D})&=\frac{2\pi i}{AQ|D|}\int\limits_{\infty}^{\tau}\vartheta_2(\tau;\varrho,\mathfrak{a},Q\sqrt{D})d\tau \\ &=\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{1}{\mu'}e^{2\pi i\tau\frac{\mu\mu'}{AQ|D|}}\quad (\varrho\not\equiv 0 \ModB{\mon{\mathfrak{a}Q\sqrt{D}}}). \end{aligned} \tag{3}\]
It follows from \Go{en-eq-690-2}{(2)} that
\[\EqKey{en-eq-691-4}\begin{gathered} j(\tau+1;\varrho,\mathfrak{a},Q\sqrt{D})=\varepsilon^{\frac{\varrho\varrho'}{A}}j(\tau;\varrho,\mathfrak{a},Q\sqrt{D}), \\ j\left(-\frac{1}{\tau};\varrho,\mathfrak{a},Q\sqrt{D}\right)=\frac{1}{Q\sqrt{D}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}\varepsilon^{-S\left(\frac{\alpha'\varrho}{A}\right)}j(\tau;\alpha,\mathfrak{a},Q\sqrt{D})+P(\varrho), \end{gathered} \tag{4}\]
where the numbers \(P(\varrho)\), decisive for what follows, are constants independent of \(\tau\), depending only on \(\varrho\), \(\mathfrak{a}\), \(Q\sqrt{D}\). We will now determine them.

First note that, by definition, \(j(\tau;\varrho\ldots)\) and \(P(\varrho)\) are unchanged if \(\varrho\) is replaced by a number congruent to it \(\mkern-8mu\mon{\mathfrak{a}Q\sqrt{D}}\). Moreover,
\[\begin{gathered} j(\tau;-\varrho,\ldots)=-j(\tau;\varrho\ldots), \\ P(-\varrho)=-P(\varrho). \end{gathered}\]
Thus if
\[2\varrho\equiv 0 \ModB{\mon{\mathfrak{a}Q\sqrt{D}}},\]
\(j(\tau;\varrho\ldots)\) vanishes identically and \(P(\varrho)=0\) as well.

For an arbitrary modular substitution \(S=\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) it then follows from \Go{en-eq-691-4}{(4)} that
\[\EqKey{en-eq-693-5}j(S\tau;\varrho,\mathfrak{a},Q\sqrt{D})=\sum_{\substack{\alpha \mon{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}A_S(\varrho,\alpha)j(\tau;\alpha,\mathfrak{a},Q\sqrt{D})+C_S(\varrho), \tag{5}\]
where
\[\EqKey{en-eq-693-6}C_S(\varrho)=\sum_{\substack{\alpha \mon{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}G_S(\varrho,\alpha)P(\alpha). \tag{6}\]
Here \(A_S(\varrho,\alpha)\) and \(G_S(\varrho,\alpha)\) are polynomials in \(\varepsilon\) and \(\frac{1}{Q\sqrt{D}}\) with rational integer coefficients, depending only on \(S\), \(\varrho\), \(\alpha\). If in particular \(S\) is a substitution in the group \(\Gamma(Q|D|)\), the homogeneous part in \Go{en-eq-693-5}{(5)} equals \(j(\tau;\varrho,\mathfrak{a},Q\sqrt{D})\), since, as was proved earlier\FnAgain{}, these are integrals of level \(Q|D|\). We then have
\[j(S\tau;\varrho,\mathfrak{a},Q\sqrt{D})=j(\tau;\varrho,\mathfrak{a},Q\sqrt{D})+C_S(\varrho),\]
\NFolio{HE28b}{713}so that the ``period'' \(C_S(\varrho)\) belonging to \(S\) has the form \Go{en-eq-693-6}{(6)}. Hence we have

\Sp{Theorem} 1. \emph{For fixed \(\mathfrak{a}\), \(Q\sqrt{D}\), the integrals of the first kind of level \(Q|D|\) defined by} \Go{en-eq-691-3}{(3)}\emph{, of which at most \(Q^{2}|D|\) are linearly independent, have only periods that can be expressed as homogeneous linear combinations of the \(Q^{2}|D|\) quantities \(P(\varrho)\) with coefficients in the field of the \(|QD|\)th roots of unity.}

The value of \(P(\varrho)\) follows from \Go{en-eq-691-4}{(4)} if we let the imaginary part of \(\tau\) grow beyond all bounds and recall that by definition all the \(j(\tau)\) vanish at \(i\infty\):
\[\EqKey{en-eq-695-7}P(\varrho)=j(0;\varrho,\mathfrak{a},Q\sqrt{D})=\lim_{x=1}\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{x^{\mu\mu'}}{\mu'}, \tag{7}\]
where \(x\) is to approach 1 through increasing real values. The sum of the divergent series
\[\sum\frac{1}{\mu'},\]
defined by the above limiting process (that is, by summation by power series), can equally be found by summation by Dirichlet series:
\[\EqKey{en-eq-695-8}\lim_{x=1}\sum\frac{x^{\mu\mu'}}{\mu'}=\left(\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{1}{\mu'|\mu|^{s}}\right)_{s=0}, \tag{8}\]
where the symbol \((\ldots)_{s=0}\) is to denote the value at \(s=0\) of the analytic function of \(s\) in parentheses. Equation \Go{en-eq-695-8}{(8)} follows at once when we use the \(\Gamma\) integral to relate the Dirichlet series in it, which converges absolutely for \(R(s)>1\), back to the power series, and so, using the functional property \Go{en-eq-691-4}{(4)}, see that it can be continued to the whole \(s\)-plane. The easiest way to see that we are dealing with something familiar is to notice that
\[\sum\frac{1}{\mu'|\mu|^{s}}=\sum\frac{\mu}{|\mu|}\frac{1}{|\mu|^{s+1}}\]
is, after all, the function \(\zeta\left(\frac{s+1}{2};\lambda\right)\) from the field \(K(\sqrt{D})\), formed with the \emph{Größencharakter} \(\lambda(\mu)=\frac{\mu}{|\mu|}\). For what follows, though, we need to reduce it to a series in the theory of modular functions, from which equation \Go{en-eq-695-8}{(8)} then follows as well. If \(\omega_1\), \(\omega_2\) is a basis of the ideal \(\mathfrak{a}\) in \(K(\sqrt{D})\) with negative imaginary determinant, then, initially for \(\mathfrak{R}(s)>1\), \NFolio{HE28b}{714}\[\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\frac{1}{\mu'|\mu|^{s}}=\sum_{\substack{m_2\equiv r_2 \\ m_1\equiv r_1}\ModB{\mon{QD}}}\frac{-\sqrt{D}\cdot|D|^{\frac{s}{2}}}{(m_1\omega_1'+m_2\omega_2')|m_1\omega_1'+m_2\omega_2'|^{s}},\]
where we have set
\[\varrho\sqrt{D}=r_1\omega_1+r_2\omega_2\quad \text{ with rational integers } r_1,r_2.\]
But the series that occurs here is nothing other than a generalized Eisenstein series, a kind of series I have already studied systematically with \(\frac{\omega_1'}{\omega_2'}\) freely variable and of positive imaginary part\Fn{Theorie der Eisensteinschen Reihen höherer Stufe \(\ldots\) Abh. a. d. Math. Seminar Hamburg \textbf{5} (1927), p. 213.}. Its value at \(s=0\) is the Eisenstein series of dimension \(-1\) related to the division values of the Weierstrass \(\zeta\)-function, for the homogeneous pair of arguments \((\omega_1',\omega_2')\). Thus we finally get
\[\EqKey{en-eq-695-10}P(\varrho)=P\left(\frac{r_1\omega_1+r_2\omega_2}{\sqrt{D}}\right)=-\sqrt{D}G_1(\omega_1',\omega_2';r_1,r_2,Q|D|), \tag{10}\]
where
\[G_1(\tau,1;r_1,r_2,N)=\left.\sum_{m_i\equiv r_i(N)}\frac{1}{(m_1\tau+m_2)|m_1\tau+m_2|^{s}}\right|_{s=0}\]
is an entire elliptic modular form of dimension \(-1\) and level \(N\).

I proved the following properties of this modular form\FnAgain{}:

The function
\[\frac{1}{2\pi i}G_1(\tau,1;r_1,r_2,N)\]
has an expansion in nonnegative powers of \(e^{\frac{2\pi i\tau}{N}}\) whose coefficients are numbers in the field of the \(N\)th roots of unity.

For any modular substitution we have
\[\frac{G_1\left(\frac{a\tau+b}{c\tau+d},1;r_1,r_2,N\right)}{c\tau+d}=G_1(\tau,1;ar_1+cr_2,br_1+dr_2,N).\]
Thus the periods \(P(\varrho)\) appear as values of modular forms at arguments belonging to the imaginary quadratic number field \(K(\sqrt{D})\), and this is how the connection with complex multiplication comes about.

We will now prove the following theorem:

\Sp{Theorem} 2. \emph{By multiplying by a suitable common factor \(\lambda\) different from zero, we can make the numbers \(\lambda P(\varrho)\), for all \(\varrho\) (with \(\mathfrak{a}Q\sqrt{D}\) fixed), belong to the division field of the elliptic functions for the modulus \(Q\sqrt{D}\) over the field \(K(\sqrt{D})\), and so become algebraic numbers.}

\NFolio{HE28b}{715}For this it suffices to show that the quotient of any two nonzero numbers \(P(\varrho)\) always belongs to the division field just mentioned.

To show this, we first turn the modular form \(G_1(\tau,\ldots)\) into a modular function by multiplying it by a factor that is also accessible from another side. We put \(\tau=\tau_1:\tau_2\) and set
\[\EqKey{en-eq-702-11}f(\tau;r_1,r_2)=G_1(\tau_1,\tau_2;r_1,r_2,N)\cdot\wp'\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right)\cdot\frac{g_2^{2}}{\Delta}(\tau_1,\tau_2). \tag{11}\]
Here \(\wp'(u;\tau_1,\tau_2)\) is the derivative of Weierstrass's \(\wp\)-function with respect to \(u\), and \(g_2\), \(\Delta\), like \(g_3\) below, are the familiar quantities of Weierstrass's theory, homogeneous functions of \(\tau_1\), \(\tau_2\) alone. Thus \(f\) becomes a modular function regular in the interior of the upper half-plane and closely related to the division values of Weber's\Fn{H. Weber, Elliptische Funktionen und algebraische Zahlen. 2nd ed. (1908) § 153 and § 154.} \(\tau\)-function, which I will denote by \(T\):
\[\EqKey{en-eq-702-12}T(u;\tau_1,\tau_2)=\frac{g_2g_3}{\Delta}(\tau_1,\tau_2)\cdot\wp(u;\tau_1,\tau_2). \tag{12}\]
Under arbitrary modular substitutions, the division values \(T\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right)\) of level \(N\) undergo the same permutation as the quantities \(f\), and the usual argument gives
\[\EqKey{en-eq-702-13}f(\tau;r_1,r_2)=R\left(T\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right),J(\tau_1,\tau_2)\right), \tag{13}\]
where \(R\) is a rational function of \(T\), \(J\) depending only on \(N\), and \(J(\tau_1,\tau_2)\) denotes the absolute invariant \(\frac{g_2^{3}}{\Delta}\). The coefficients of \(R\) are rational numbers, and the denominator of \(R\) vanishes only where two division values \(T\) are equal in a nontrivial way, that is, for \(g_2=0\) or \(g_3=0\), that is, when \(\tau_1\), \(\tau_2\) are numbers from \(K(\sqrt{-3})\) or \(K(\sqrt{-4})\) with determinants \(\sqrt{-3}\) or \(\sqrt{-4}\), respectively.

So we first assume that the discriminant \(D\) of our number field is different from \(-3\) and \(-4\), and conclude from \Go{en-eq-702-13}{(13)} that for
\[N=Q|D|,\tau_1=\omega_1'\cdot \tau_2=\omega_2';r_1\tau_1+r_2\tau_2=-\varrho'\sqrt{D}\]
the values \(f(\tau;r_1,r_2)\) belong to the division field defined by the division value \(T\left(\frac{\varrho'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\). As is well known, this is the ray class field over \(K(\sqrt{D})\) belonging to the modulus (\(=\) conductor) \(Q\sqrt{D}\), or possibly already to a divisor of that conductor. According to the \NFolio{HE28b}{716}theory of the division field, the division values
\[T\left(\frac{\varrho'}{Q\sqrt{D}};\omega_1',\omega_2'\right) \text{ with fixed } \mathfrak{a} \text{ and } (\varrho',\mathfrak{a}'Q\sqrt{D})\]
are conjugate algebraic numbers over the absolute class field \(K(J(\omega_1',\omega_2'),\sqrt{D})\). In particular, this implies:

\Sp{Lemma}. \emph{If \(P(\varrho)=0\) and \((\varrho,\mathfrak{a}Q\sqrt{D})=(\varrho_1,\mathfrak{a}Q\sqrt{D})\), then \(P(\varrho_1)=0\) as well.}

This follows either from \Go{en-eq-702-13}{(13)} and the known zeros of the extra factors in \Go{en-eq-702-11}{(11)}, or directly by looking at the functions
\[\frac{G_1^{12}(\tau_1,\tau_2;r_1,r_2)}{\Delta(\tau_1,\tau_2)},\]
which can of course also be expressed in terms of the division values. Thus whether a \(P(\varrho)\) vanishes depends only on the greatest common divisor of \(\frac{\varrho}{\mathfrak{a}}\) and the modulus \(Q\sqrt{D}\).

The quotient of two nonzero values of \(f\) therefore also belongs to the division field for the modulus \(Q\sqrt{D}\), so Theorem 2 will be proved once we show that the quotients
\[\EqKey{en-eq-706-14}\wp'\left(\frac{\varrho'}{Q\sqrt{D}};\omega_1',\omega_2'\right):\wp'\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\tag{14}\]
also belong to the division field for the modulus \(Q\sqrt{D}\) if for \(\alpha\) we choose any number in \(\mathfrak{a}\) for which \(\frac{\alpha'}{Q\sqrt{D}}\) is not a half-period. But this follows from the theory of complex multiplication of the \(\wp\)-function. According to Weber\FnAgain{}, for an arbitrary integer \(\mu\) of \(K(\sqrt{D})\), \((\mu\neq 0)\), we have
\[\EqKey{en-eq-706-15}T(\mu u;\omega_1',\omega_2')=r_{\mu}(T(u;\omega_1',\omega_2')), \tag{15}\]
where \(r_{\mu}\) is a rational function of \(T\) whose coefficients belong to the absolute class field \(K(\sqrt{D};J(\omega_1',\omega_2'))\). The denominator of \(r_{\mu}\) vanishes only for \(u\) of the form \(\frac{\omega}{\mu}\), where \(\omega\) is an integer in \(\mathfrak{a}'=(\omega_1',\omega_2')\). Differentiating equation \Go{en-eq-706-15}{(15)}, which holds identically in \(u\), with respect to \(u\), we get, in view of \Go{en-eq-702-12}{(12)},
\[\frac{\wp'(\mu u;\omega_1',\omega_2')}{\wp'(u;\omega_1',\omega_2')}\mu=r_{\mu}'(T(u;\omega_1',\omega_2')).\]
Here we put \(u=\frac{\alpha'}{Q\sqrt{D}}\), where \((\alpha,\mathfrak{a}Q\sqrt{D})=\mathfrak{a}\). Then the function \(r_{\mu}'\) is defined provided \(\mu\) is not divisible by \(Q\sqrt{D}\). If in particular we choose \(\mu\) so that
\[\mu\alpha'\equiv\varrho'(\mathfrak{a}'Q\sqrt{D}),\quad \text{ with }\quad \varrho'\not\equiv 0(\mathfrak{a}'Q\sqrt{D}),\]
\NFolio{HE28b}{717}the number \Go{en-eq-706-14}{(14)} is equal to
\[\frac{1}{\mu}r_{\mu}'\left(T\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\right),\]
hence to a number in the division field, as was to be proved.

This proves Theorem 2 for the case \(D\neq -3\), \(-4\). For \(D=-3\), \(-4\) we must make the familiar modification to the definition of \(T(u)\), and for \(D=-3\), where \(g_2(\omega_1',\omega_2')\) vanishes, we must also replace \(f\) by
\[f^{*}(\tau;r_1,r_2)=G_1(\tau_1,\tau_2;r_1,r_2)\frac{\wp'\cdot\wp\left(\frac{r_1\tau_1+r_2\tau_2}{N};\tau_1,\tau_2\right)}{g_3(\tau_1,\tau_2)}.\]
The arguments are otherwise unchanged.

Theorems 1 and 2 now yield an elegant corollary if we bear in mind that, by class field theory, the \(Q|D|\)th roots of unity, hence also \(\sqrt{D}\), must always belong to the division field for the modulus \(Q\sqrt{D}\). The same is then true of the numbers \(G_S(\varrho,\alpha)\) in \Go{en-eq-693-6}{(6)}, and so we have

\Sp{Theorem} 3. \emph{For \(\mathfrak{a}\), \(Q\sqrt{D}\) there is a nonzero number \(\lambda\) such that the periods of all the integrals \(\lambda\cdot j(\tau;\varrho,\mathfrak{a},Q\sqrt{D})\) belong to the division field for the modulus \(Q\sqrt{D}\) over the field \(K(\sqrt{D})\).}

The situation is of course simplest when the level \(Q|D|\) of the integrals is a prime number, that is, \(Q=1\), \(D=-q\), with \(q\) a positive prime of the form \(4n+3\), \(q>3\). Here we can make a particularly simple choice of the normalization factor \(\lambda\), and here the division field for the modulus \(\sqrt{-q}\) is the same as the field obtained from the absolute class field by adjoining the \(q\)th roots of unity. In the next section we will discuss the periods in more detail for this case, proving Theorems 1 to 3 again at the same time.

\Head{\SecKey{12-s2}\HeadMark{12-h711}{§ 2. Normalization of the Integrals of the First Kind for Prime Level q = 4n + 3}§ 2.\NL Normalization of the Integrals of the First Kind for Prime Level \(q=4n+3\).}
We now specialize the results of the preceding section to the case in which \(-D=q\) is a positive prime number of the form \(4n+3\), assuming \(Q=1\). Then under arbitrary homogeneous modular substitutions in \(\omega_1\), \(\omega_2\) the differentials \(dj\), or equivalently the integrands written in homogeneous form
\[\omega_2^{-2}\vartheta_2\left(\frac{\omega_1}{\omega_2};\varrho,\mathfrak{a},\sqrt{-q}\right),\]
\NFolio{HE28b}{718}undergo homogeneous linear substitutions among themselves (for fixed \(\mathfrak{a}\), \(q\)). These form a finite group isomorphic to the modular group \(\mkern-8mu\mon{q}\) \(\left(\text{of order } q\frac{q^{2}-1}{2}\right)\), since those functions do, after all, remain absolutely invariant under \(\Gamma(q)\). This group in \(\frac{q-1}{2}\) variables was first written down by F. Klein\Fn{Math. Ann. \textbf{15} (1879), p. 275.}. Its generators, corresponding to the two substitutions \(\tau+1\) and \(\frac{-1}{\tau}\), are
\[\text{1.}\quad x_n'=\varepsilon^{n^{2}}x_n;\quad \text{2.}\quad x_n'=\frac{1}{\sqrt{-q}}\sum_{k=1}^{\frac{q-1}{2}}(\varepsilon^{-2nk}-\varepsilon^{2nk})x_k\]
for \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\). According to Frobenius\Fn{See the table in Frobenius, Über Gruppencharaktere, Sitzungsber. Berliner Akad. 1896, p. 1021.}, this group is irreducible.

We now want to choose the residue classes denoted thus far by \(\varrho\) in a particular way. First, the class number \(h\) of the field \(K(\sqrt{-q})\) is odd. Let \(\mathfrak{a}_1=(1)\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_h\) be integral ideals, one from each of the \(h\) ideal classes and all coprime to \(q\) as well, and let their norms be \(A_1=1\), \(A_2\), \(\ldots\), \(A_h\). All residue classes \(\mkern-8mu\mon{\sqrt{-q}}\) can be represented by rational numbers, so the residue classes \(\varrho\) can be chosen in the form \(A\cdot x\), where \(x\) is a rational integer. Now all the integrands \(\vartheta_2(\tau,\penalty300 \varrho,\penalty300 \mathfrak{a},\penalty300 \sqrt{-q})\) corresponding to the residue class \(\varrho=0\) are zero, and \(\varrho\) and \(-\varrho\) give the same series apart from sign. If \(r\) now denotes a rational primitive root \(\mkern-8mu\mon{q}\), then, since \(-1\) is a quadratic nonresidue \(\mkern-8mu\mon{q}\), all the residue classes \(\mkern-8mu\mon{q}\) coprime to \(q\) are represented by the numbers
\[\pm r^{2n},\quad n \mo{\frac{q-1}{2}}.\]
We now set, in notation that differs a little from \Go{en-12-s1}{§ 1},
\[j_n(\tau;\mathfrak{a})=\frac{2\pi i}{Aq}\int\limits_{\infty}^{\tau}\vartheta_2(\tau;r^{2n}A,\mathfrak{a},\sqrt{-q})d\tau,\quad n \mo{\frac{q-1}{2}},\]
and thus get
\[\EqKey{en-eq-713-16}\begin{gathered} j_n(\tau+1,\mathfrak{a})=\beta_nj_n(\tau,\mathfrak{a}), \\ j_n\left(-\frac{1}{\tau},\mathfrak{a}\right)=\sum_{k=1}^{\frac{q-1}{2}}\alpha_{nk}j_k(\tau,\mathfrak{a})+P(r^{2n}A,\mathfrak{a}), \end{gathered} \tag{16}\]
\NFolio{HE28b}{719}with
\[\alpha_{nk}=\frac{\varepsilon^{-2r^{2(n+k)}A}-\varepsilon^{+2r^{2(n+k)}A}}{\sqrt{-q}},\quad \beta_n=\varepsilon^{r^{4n}A},\quad n,k=1,2,\ldots,\frac{q-1}{2}.\]
The coefficients \(\alpha_{nk}\) are numbers in the real field \(K(\varepsilon+\varepsilon^{-1})\). Incidentally, the number \(\sqrt{-q}\) in the field \(K(\varepsilon)\) remains unchanged if \(\varepsilon\) is replaced by \(\varepsilon^{r^{2}}\)\Fn{Passing from \(\varepsilon\) to \(\varepsilon^{A}\) also leaves \(\sqrt{-q}\) unchanged, since every ideal norm \(A\) is a quadratic residue \(\mkern-8mu\mon{q}\).}, but changes sign when \(\varepsilon\) is replaced by \(\varepsilon^{-1}\).

Suppose now that relations \Go{en-eq-713-16}{(16)} hold, with some constants \(\alpha_{nk}\), \(\beta_n\), \(P\), for a system of \(\frac{q-1}{2}\) functions \(j_n(\tau)\). Then for an arbitrary modular substitution \(S\), by composing \(S\) from the two generators \(\tau+1\) and \(\frac{-1}{\tau}\), we get
\[\EqKey{en-eq-714-17}\begin{aligned} j_n(S\tau)&=\sum_{k=1}^{\frac{q-1}{2}}H_{n,k}^{(S)}\left(\alpha_{11},\alpha_{12},\ldots,\alpha_{\frac{q-1}{2},\frac{q-1}{2}},\beta_1,\ldots\right)j_k(\tau) \\ &\quad +\sum_{k=1}^{\frac{q-1}{2}}G_{n,k}^{(S)}(\alpha_{11},\ldots,\beta_1,\ldots)P(r^{2k}A,\mathfrak{a}). \end{aligned} \tag{17}\]
Here \(H^{(S)}\) and \(G^{(S)}\) form a system of twice \(\left(\frac{q-1}{2}\right)^{2}\) polynomials in the \(\alpha\), \(\beta\) with rational integer coefficients, determined solely by how \(S\) is composed from the generators. Now the system
\[j_n^{*}(\tau,\mathfrak{a})=j_{n+1}(\tau,\mathfrak{a})\]
formed from \(j_n(\tau,\mathfrak{a})\) by a cyclic permutation of the indices (the index, of course, is to be taken only \(\mkern-8mu\mon{\frac{q-1}{2}}\)) also satisfies a system of equations like \Go{en-eq-713-16}{(16)}, and we get the new coefficients \(\alpha_{nk}^{*}\), \(\beta_n^{*}\), \(P^{*}(r^{2n}A,\mathfrak{a})\) from the old ones simply by replacing the root of unity \(\varepsilon\) in \(\alpha\) and \(\beta\) by \(\varepsilon^{r^{4}}\) and setting
\[P^{*}(r^{2n}A,\mathfrak{a})=P(r^{2(n+1)}A,\mathfrak{a}).\]
If in particular we choose a substitution in the group \(\Gamma(q)\) for \(S\) in \Go{en-eq-714-17}{(17)}, we know that the matrix of the \(H_{nk}\) is the identity matrix, while the constant term is the period of \(j_n(\tau)\) belonging to \(S\). And from what we have just seen, the periods of all the \(j_n(\tau)\) can be found from the period of a single \(j_1(\tau)\) as follows:

\NFolio{HE28b}{720}\Sp{Theorem} 4. \emph{The period of \(j_0(\tau,\mathfrak{a}_1)\) belonging to \(S\) has the form}
\[j_0(S\tau,\mathfrak{a}_1)=j_0(\tau,\mathfrak{a}_1)+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon)P(r^{2k},\mathfrak{a}_1),\]
\emph{where \(g_k(\varepsilon)\) denotes a polynomial in \(\varepsilon\) with rational coefficients. For all \(h\cdot\frac{q-1}{2}\) integrals \(j\) with the same \(q\), we then have}
\[j_n(S\tau,\mathfrak{a})=j_n(\tau,\mathfrak{a})+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{4n}A})P(r^{2(k+n)}A,\mathfrak{a}).\]

We now want to choose the normalization factors \(\lambda(\mathfrak{a})\) in a particularly transparent way so that all the \(\lambda P\) occur as conjugate algebraic numbers. We note that \(\frac{q+1}{4}\) is an integer and that therefore the functions
\[\EqKey{en-eq-716-18}\begin{gathered} G_1(\tau_1,\tau_2;a_1,a_2)\cdot\left(\frac{g_2g_3}{\Delta}\right)^{\frac{q+1}{4}}\cdot\prod_{k=1}^{\frac{q-1}{2}}G_1(\tau_1,\tau_2;r^{2k}a_1,r^{2k}a_2) \\ =f(\tau_1,\tau_2;a_1,a_2) \end{gathered} \tag{18}\]
are homogeneous entire modular forms in \(\tau_1\), \(\tau_2\) of dimension 0, namely modular functions of \(\frac{\tau_1}{\tau_2}\) of level \(q\). Here, as before,
\[G_1(\tau_1\ \tau_2;a_1,a_2)=\left.\sum_{m_i\equiv a_i(q)}\frac{1}{(m_1\tau_1+m_2\tau_2)|\ldots|^{s}}\right|_{s=0},\]
with \(a_1\), \(a_2\) considered only \(\mkern-8mu\mon{q}\) and the pair of residues \(a_1=0\), \(a_2=0\) excluded. Under arbitrary modular substitutions these functions of level \(q\) undergo the same permutation as the system of division values \(T\left(\frac{a_1\tau_1+a_2\tau_2}{q};\tau_1,\tau_2\right)\), and so
\[\EqKey{en-eq-716-19}f(\tau_1,\tau_2;a_1,a_2)=\Phi\left(T\left(\frac{a_1\tau_1+a_2\tau_2}{q};\tau_1,\tau_2\right),J(\tau_1,\tau_2)\right), \tag{19}\]
where \(\Phi\) is a rational function of \(T\), \(J\) whose form depends only on \(q\) and not on \(a_1\), \(a_2\), and whose denominator is \(\neq 0\) when a basis of an ideal in \(K(\sqrt{-q})\) is substituted for \(\tau_1\), \(\tau_2\). The coefficients in \(\Phi\) are rational, by the known series expansions.

Now, as in \Go{en-12-s1}{§ 1}, we set \(\tau_1\), \(\tau_2\) equal to a basis \(\omega_1'\), \(\omega_2'\) of one of the ideals \(\mathfrak{a}'\) in \(K(\sqrt{-q})\) and define \(a_1\), \(a_2\) for each \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\) by
\[a_1\omega_1'+a_2\omega_2'=-r^{2n}A\sqrt{-q}.\]
\NFolio{HE28b}{721}Then, first, by \Go{en-eq-695-10}{(10)} of the preceding section,
\[\begin{gathered} P(r^{2(n+k)}A,\mathfrak{a})=-\sqrt{-q}G_1(\omega_1',\omega_2';r^{2k}a_1,r^{2k}a_2), \\ \prod_{k=1}^{\frac{q-1}{2}}P(r^{2(n+k)}A,\mathfrak{a})=-(\sqrt{-q})^{\frac{q-1}{2}}\prod_{k=1}^{\frac{q-1}{2}}G_1(\omega_1',\omega_2';r^{2k}a_1,r^{2k}a_2). \end{gathered}\]
But this product does not depend on \(n\) at all, since the exponent \(n+k\) on the left matters only \(\mkern-8mu\mon{\frac{q-1}{2}}\). Hence, if we set
\[\EqKey{en-eq-717-20}\lambda=\lambda(\mathfrak{a})=\left(\frac{g_2g_3}{-q\cdot\Delta}(\omega_1',\omega_2')\right)^{\frac{q+1}{4}}\cdot\prod_{k=1}^{\frac{q-1}{2}}P(r^{2k}A,\mathfrak{a}), \tag{20}\]
it follows from \Go{en-eq-716-18}{(18)}, \Go{en-eq-716-19}{(19)} that
\[\lambda(\mathfrak{a})\cdot P(r^{2n}A,\mathfrak{a})=\Phi\left(T\left(\frac{r^{2n}A}{\sqrt{-q}};\omega_1',\omega_2'\right),J(\omega_1',\omega_2')\right). \tag{21}\]
Together with Theorem 4 this gives

\Sp{Theorem} 5. \emph{The normalized integrals}
\[j_n^{*}(\tau,\mathfrak{a})=\lambda(\mathfrak{a})\cdot j_n(\tau,\mathfrak{a})\]
\emph{behave as follows: For each substitution \(S\) in \(\Gamma(q)\) there are \(\frac{q-1}{2}\) polynomials \(g_k^{(S)}(x)\) with rational coefficients such that}
\[\EqKey{en-eq-718-22}j_n^{*}(S\tau,\mathfrak{a})=j_n^{*}(\tau,\mathfrak{a})+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{4n}A})\Phi\left(T\left(\frac{r^{2(n+k)}A}{\sqrt{-q}};\omega_1',\omega_2'\right),J(\omega_1',\omega_2')\right). \tag{22}\]
\emph{Here \(\Phi\) is determined by \(q\) alone and is the rational function with rational coefficients from} \Go{en-eq-716-19}{(19)}.

Let us also check that the normalization factors \(\lambda(\mathfrak{a})\) are not zero. Otherwise, by \Go{en-eq-717-20}{(20)}, one of the \(P(r^{2n}A,\mathfrak{a})\) would have to be zero, and by the lemma in the preceding section all the \(P\) with the same \(\mathfrak{a}\) would then be zero. The \(\frac{q-1}{2}\) integrals \(j_n(\tau,\mathfrak{a})\) would thus have all their periods zero and so would be everywhere regular modular functions of level \(q\); as we know, they would have to vanish identically. But they do not. In fact, we have the more general statement:

\Sp{Theorem} 6. \emph{The \(h\cdot\frac{q-1}{2}\) integrands}
\[\vartheta_2(\tau;r^{2n}A_i,\mathfrak{a}_i,\sqrt{-q})\]
\emph{for \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 h\) and \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\) are linearly independent.}

\NFolio{HE28b}{722}For suppose there is a linear relation
\[\sum_{\substack{k=1,\ldots,h \\ n=1,\ldots,\frac{q-1}{2}}}c_{nk}\vartheta_2(\tau;r^{2n}A_k,\mathfrak{a}_k,\sqrt{-q})=0\]
with constant \(c_{nk}\), that is, coefficients independent of \(\tau\). We insert the power series for \(\vartheta_2\) and collect the powers of \(e^{\frac{2\pi i\tau}{q}}\) with a fixed prime exponent \(p\). If \(p\) splits in \(K(\sqrt{-q})\) into two distinct factors \(\mathfrak{p}\), \(\mathfrak{p}'\), such a term can occur only in the series \(\vartheta_2\) for the classes of \(\mathfrak{p}^{-1}\) and \(\mathfrak{p}'^{-1}\), say for \(\mathfrak{a}_k\) and \(\mathfrak{a}_l\) (where \(k=l\) is also allowed). If \(\mu=\mathfrak{p}\mathfrak{a}_k\equiv r^{2n_1}A_k \ModB{\mon{\mathfrak{a}_k\sqrt{-q}}}\) and \(\nu=\mathfrak{p}'\mathfrak{a}_l\equiv r^{2n_2}A_l \ModB{\mon{\mathfrak{a}_l\sqrt{-q}}}\), it follows that
\[c_{n_1k}\mu+c_{n_2l}\nu=0.\]
Unless both these \(c\) vanish, \(\frac{\mu}{\nu}=\frac{\mathfrak{p}}{\mathfrak{p}'}\frac{\mathfrak{a}_k}{\mathfrak{a}_l}\) would have to have a value independent of the choice of \(\mathfrak{p}\) within its class \(\mkern-8mu\mon{\sqrt{-q}}\), which is obviously not the case, since there are infinitely many prime ideals of degree one in each class \(\mkern-8mu\mon{\sqrt{-q}}\). Thus \(c_{nk}=0\) for all the coefficients.

According to Weber's theory of the division field, the \(h\cdot\frac{q-1}{2}\) numbers \(\Phi\) in \Go{en-eq-718-22}{(22)} are conjugate algebraic numbers in the division field over \(K(\sqrt{-q})\). This field also contains the roots of unity \(\varepsilon\) occurring in the coefficients \(g_k^{(S)}\). To show now that the \(h\cdot\frac{q-1}{2}\) periods that the \(h\cdot\frac{q-1}{2}\) integrals \(j^{*}\) have by \Go{en-eq-718-22}{(22)} under a substitution \(S\) in \(\Gamma(q)\) are conjugate as well, we need to look more closely at the algebraic structure of the division field. The decisive step is possible only by applying Mr. Hasse's deeper arithmetical theorems on complex multiplication of the \(\wp\)-function. This is shown in the following section.

\Head{\SecKey{12-s3}\HeadMark{12-h723}{§ 3. The Algebraic Nature of the Normalized Period Systems for a Prime Level q = 4n + 3}§ 3.\NL The Algebraic Nature of the Normalized Period Systems for a Prime Level \(q=4n+3\).}
We first have the following theorems about the division field:

\Sp{Theorem} 6 a. \emph{The division field for the modulus \(\sqrt{-q}\) over the field \(K(\sqrt{-q})\) (that is, the ray class field for the conductor \(\sqrt{-q}\) in \(K(\sqrt{-q})\)) is obtained from the absolute class field of \(K(\sqrt{-q})\) by adjoining the absolutely Abelian field \(K(\varepsilon+\varepsilon^{-1})\).}

\NFolio{HE28b}{723}For if \(K_T\) is this division field, the following decomposition theorems hold in it\FnAgain{}: A prime ideal \(\mathfrak{p}\) of the ground field \(K(\sqrt{-q})\) splits entirely into factors of degree one in \(K_T\) if and only if \(\mathfrak{p}\) is a principal ideal in \(K(\sqrt{-q})\) and \(\mathfrak{p}\equiv 1 \ModB{\mon{\sqrt{-q}}}\). The relative degree of the field over \(K(\sqrt{-q})\), incidentally, is \(h\cdot\frac{q-1}{2}\). But exactly the same law holds in the field obtained from the absolute class field \(K_k\) by adjoining \(\varepsilon\) (or, what amounts to the same thing, \(\varepsilon+\varepsilon^{-1}\), since \(K(\varepsilon)=K(\varepsilon+\varepsilon^{-1},\sqrt{-q})\)), as follows at once from the familiar decomposition law in \(K(\varepsilon)\) and in the class field \(K_k\). Thus the fields \(K_T\) and \(K(\varepsilon,K_k)\) are identical, and so \(K_T\) too is relatively Abelian over \(K(\sqrt{-q})\).

We will from now on denote the values of the \(T\)-function
\[T\left(\frac{\alpha}{\sqrt{-q}};\omega_1,\omega_2\right)\quad \text{ by }\quad T\left(\frac{\alpha}{\sqrt{-q}};\mathfrak{a}\right) \tag{23}\]
when \(\omega_1\), \(\omega_2\) is a basis of the integral ideal \(\mathfrak{a}\) of \(K(\sqrt{-q})\) with positive imaginary determinant and \(\alpha\) is an integer in \(\mathfrak{a}\). By homogeneity of dimension 0,
\[T\left(\frac{\lambda\alpha}{\sqrt{-q}};\lambda\mathfrak{a}\right)=T\left(\frac{\alpha}{\sqrt{-q}};\mathfrak{a}\right) \tag{24}\]
if \(\lambda\) is a number in the field. Similarly, for the absolute invariant---which defines the absolute class field---we put
\[J(\mathfrak{a})=J(\omega_1,\omega_2).\]
It has the same value for equivalent ideals. Following Mr. Hasse\Fn{loc. cit. \(^{3})\), pp. 130 and 134.}, we also assign a unique value of \(T\) to each ideal \(\mathfrak{a}\) of \(K(\sqrt{-q})\) coprime to \(q\)---initially to each integral ideal---by setting
\[T(\mathfrak{a})=T\left(\frac{\alpha}{\sqrt{-q}};\mathfrak{a}\right), \text{ where } \alpha\equiv 1(\sqrt{-q}) \text{ and } \alpha\equiv 0(\mathfrak{a}).\]
It follows that \(T(\lambda\mathfrak{a})=T(\mathfrak{a})\) if \(\lambda\) is an integer in \(K\) with \(\lambda\equiv 1(\sqrt{-q})\). Thus \(T(\mathfrak{a})\) has the same value for all integral ideals in the same ray class \(\mkern-8mu\mon{\sqrt{-q}}\), and so for ideal quotients \(\frac{\mathfrak{a}}{\mathfrak{b}}\), with \((\mathfrak{b},q)=1\), we also set
\[T\left(\frac{\mathfrak{a}}{\mathfrak{b}}\right)=T\left(\lambda\frac{\mathfrak{a}}{\mathfrak{b}}\right)\]
if \(\lambda\) is divisible by \(\mathfrak{b}\) and \(\lambda\equiv 1(\sqrt{-q})\).

\NFolio{HE28b}{724}Thus, for a rational integer \(n\) not divisible by \(q\),
\[T(n\mathfrak{a})=T\left(\frac{nx}{\sqrt{-q}};n\mathfrak{a}\right)=T\left(\frac{x}{\sqrt{-q}};\mathfrak{a}\right),\]
where
\[nx\equiv 1 \ModB{\mon{q}},\quad x\equiv 0(A).\]
In particular, if \(r\) denotes our earlier primitive root \(\mkern-8mu\mon{q}\), then
\[T(r^{-2n}\mathfrak{a})=T\left(\frac{r^{2n}tA}{\sqrt{-q}};\mathfrak{a}\right)\quad \left(n=1,2,\ldots,\frac{q-1}{2}\right),\]
where \(t\) is a rational integer with \(tA\equiv 1 \ModB{\mon{q}}\).

The numbers \(T(r^{2n}\mathfrak{a})\), for \(n=1,\penalty300 2,\penalty300 \ldots,\penalty300 \frac{q-1}{2}\) and with \(\mathfrak{a}\) running through the \(h\) ideals from the different ideal classes, form a system of conjugate numbers in the division field over \(K(\sqrt{-q})\).

Now, according to Mr. Hasse\FnAgain{}, the following congruences hold:

\Sp{Theorem} 7. \emph{For every prime ideal \(\mathfrak{p}\) of degree one in \(K(\sqrt{-q})\) with norm \(p\) we have}
\[\begin{aligned} J^{p}(\mathfrak{a})&\equiv J(\mathfrak{p}^{-1}\mathfrak{a}) \ModB{\mon{\mathfrak{p}}} \\ T^{p}(\mathfrak{a})&\equiv T(\mathfrak{p}^{-1}\mathfrak{a}) \ModB{\mon{\mathfrak{p}}} \end{aligned}.\]
By Theorem 6 the \(T(\mathfrak{a})\) can now be expressed rationally in terms of \(\varepsilon^{t}\) and \(J(\mathfrak{a})\):
\[\EqKey{en-eq-731-25}T(\mathfrak{a})=\varphi(\varepsilon^{t},J(\mathfrak{a})), \text{ where } tA\equiv 1 \ModB{\mon{q}}, \tag{25}\]
where \(\varphi\) is a polynomial with rational coefficients. If we replace \(\varepsilon\), \(J(\mathfrak{a})\) here by their algebraic conjugates, the value of \(\varphi\) must once again be one of the numbers \(T(\mathfrak{r})\). But only the theorem of Hasse just cited lets us decide which one:

\Sp{Theorem} 8. \emph{If equation} \Go{en-eq-731-25}{(25)} \emph{holds for a particular \(\mathfrak{a}\), then the equation with the same \(\varphi\) holds for every \(\mathfrak{a}\).}

For the proof, let \(\mathfrak{p}\) be a prime ideal as in Theorem 7 above. Then equation \Go{en-eq-731-25}{(25)}, valid for a particular \(\mathfrak{a}\), gives the congruence
\[T^{p}(\mathfrak{a})\equiv\varphi^{p}(\varepsilon^{t},J(\mathfrak{a}))\equiv\varphi(\varepsilon^{pt},J^{p}(\mathfrak{a})) \ModB{\mon{p}},\]
and applying Theorem 7 gives
\[T(\mathfrak{p}^{-1}\mathfrak{a})\equiv\varphi(\varepsilon^{pt},J(\mathfrak{p}^{-1}\mathfrak{a})) \ModB{\mon{\mathfrak{p}}}.\]
This \Sp{congruence} between the two numbers, which by what precedes depend only on the ray class of \(\mathfrak{p}\), holds for all the infinitely many prime ideals \(\mathfrak{p}\) in this class. So the two numbers are \Sp{equal}; but this means that \Go{en-eq-731-25}{(25)} also holds for \(\mathfrak{p}^{-1}\mathfrak{a}\) in place of \(\mathfrak{a}\), that is, that \Go{en-eq-731-25}{(25)} holds for every \(\mathfrak{a}\).

\NFolio{HE28b}{725}Using Theorem 8, we can now express the period systems of the \(j^{*}\) in \Go{en-eq-718-22}{(22)} in terms of \(\varepsilon\) and numbers of the class field alone. First, for rational integers \(n\), \(x\), we have
\[T\left(\frac{r^{2n}A}{\sqrt{-q}};\mathfrak{a}'\right)=T\left(\frac{x\cdot r^{2n}A}{\sqrt{-q}};x\cdot\mathfrak{a}'\right)=T(x\mathfrak{a}')\]
if we choose \(x\) so that
\[x\cdot r^{2n}A\equiv 1 \ModB{\mon{\sqrt{-q}}}.\]
But by \Go{en-eq-731-25}{(25)}
\[T(x\mathfrak{a}')=\varphi(\varepsilon^{t},J(x\mathfrak{a}')), \text{ where } tN(x\mathfrak{a}')\equiv x^{2}At\equiv 1 \ModB{\mon{q}}.\]
So finally
\[T\left(\frac{r^{2n}A}{\sqrt{-q}};\mathfrak{a}'\right)=\varphi(\varepsilon^{r^{4n}A},J(\mathfrak{a}')), \tag{26}\]
where \(\varphi\) is the polynomial from \Go{en-eq-731-25}{(25)}, independent of \(n\), \(A\). Substituting this into the polynomial \(\Phi\) in \Go{en-eq-718-22}{(22)} gives the following sharper statement from Theorem 5:

\Sp{Theorem} 9. \emph{For each substitution \(S\) in \(\Gamma(q)\) there are \(\frac{q-1}{2}\) polynomials \(g_k^{(S)}(x)\) with rational coefficients such that}
\[\EqKey{en-eq-735-27}j_n^{*}(S\tau;\mathfrak{a})=j_n^{*}(\tau;\mathfrak{a})+\sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{4n}A})\psi(\varepsilon^{r^{4(n+k)}A},J(\mathfrak{a}')), \tag{27}\]
where \(\psi\) is a polynomial with rational coefficients determined by the field \(K(\sqrt{-q})\) alone and independent of \(S\).

If we now choose the representative ideals \(\mathfrak{a}\) of the \(h\) ideal classes of \(K(\sqrt{-q})\) so that we always have
\[A=N(\mathfrak{a})\equiv 1 \ModB{\mon{q}}, \tag{28}\]
which is always possible, then we see from \Go{en-eq-735-27}{(27)} that the system of periods of the \(h\cdot\frac{q-1}{2}\) integrals \(j^{*}\) corresponding to a substitution \(S\) is always a system of conjugate algebraic numbers from \(K(\varepsilon+\varepsilon^{-1},K_k)\). More precisely, the \(h\) periods of the \(h\) integrals with the same index \(n\) are conjugate over \(K(\varepsilon+\varepsilon^{-1})\), whereas the \(\frac{q-1}{2}\) periods of the \(\frac{q-1}{2}\) integrals with the same \(\mathfrak{a}\) are conjugate over \(K_k\).

If, then, we form the symmetric combination
\[H(\tau,\mathfrak{a})=\sum_{n=1}^{\frac{q-1}{2}}j_n^{*}(\tau,\mathfrak{a}), \tag{29}\]
\NFolio{HE28b}{726}the periods of this \(H(\tau,\mathfrak{a})\) are symmetric in the \(\varepsilon^{r^{2n}}\) and so belong to the field \(K(\sqrt{-q},J(\mathfrak{a}))\), that is, to the absolute class field. More precisely,

\Sp{Theorem} 10. \emph{For every substitution \(S\) in \(\Gamma(q)\), the period system of the \(h\) integrals \(H(\tau,\mathfrak{a})\) consists of conjugate numbers of the class field \(K_k\) over \(K(\sqrt{-q})\). In particular, the periods of}
\[j(\tau)=\sum_{i=1}^{h}H(\tau,\mathfrak{a}_i)=\sum_{n,\mathfrak{a}}j_n^{*}(\tau,\mathfrak{a})\]
\emph{are symmetric in the \(J(\mathfrak{a})\), and so are numbers of the quadratic field \(K(\sqrt{-q})\).}

Exactly the same is true of the periods of the conjugate integrals \(H(L\tau;\mathfrak{a})\) and \(j(L\tau)\), where \(L\) is an arbitrary modular substitution.

Let me add that the explicit formulas for Klein's group show that each \(H(\tau,\mathfrak{a})\) already belongs to the group \(\Gamma_0^{0}(q)\)---whose coefficients \(\begin{pmatrix} a & b \\ c & d \end{pmatrix}\) satisfy the condition \(b\equiv c\equiv 0 \ModB{\mon{q}}\)---and that this property uniquely determines \(H(\tau,\mathfrak{a})\), up to a constant factor, within the linear family of the \(j_n(\tau;\mathfrak{a})\) with the same \(\mathfrak{a}\).

Through its conjugates under the full modular group, each \(H(\tau,\mathfrak{a})\) generates a system of \(\frac{q(q^{2}-1)}{2}\) functions, among whose differentials there are in each case exactly \(\frac{q-1}{2}\) linearly independent ones, since Klein's group in \(\frac{q-1}{2}\) variables is irreducible. Since, by what precedes, the periods of all the conjugate \(H\) lie in the same field over \(K(\sqrt{-q})\), which is disjoint from \(K(\varepsilon+\varepsilon^{-1})\), it is natural to conjecture that, with a suitable choice of variables, Klein's group has coefficients from \(K(\sqrt{-q})\) alone, unlike its traditional form, which requires adjoining \(\varepsilon\). In fact, we can give a transformation of the group into the desired form:

Write the generators of the group, then, in the following form, to make the calculations that follow easier to read. The indices matter only \(\mkern-8mu\mon{q}\), and the variables \(x_n\) satisfy the conditions
\[\EqKey{en-eq-742-30}x_n=-x_{-n}, \text{ so } x_0=0: \tag{30}\]
\[\EqKey{en-eq-742-31}\text{1.}\quad x_n'=\varepsilon^{n^{2}}x_n;\quad \text{2.}\quad x_n'=\frac{1}{\sqrt{-q}}\sum_{k}\varepsilon^{-2nk}x_k. \tag{31}\]
\NFolio{HE28b}{727}We now introduce new variables \(y_a\) by
\[\EqKey{en-eq-742-32}y_a=\sum_{n}(\varepsilon^{an^{2}}-\varepsilon^{-an^{2}})\chi(n)x_n, \tag{32}\]
where \(\chi(n)=\left(\frac{n}{q}\right)\) denotes the quadratic residue symbol \(\mkern-8mu\mon{q}\); the \(y_n\) also satisfy conditions \Go{en-eq-742-30}{(30)}, and all sums are always to run over a complete residue system \(\mkern-8mu\mon{q}\). Here is how to invert \Go{en-eq-742-32}{(32)}:
\[\begin{aligned} \sum_{a}y_a\varepsilon^{-ak^{2}}&=\sum_{a,n}(\varepsilon^{a(n^{2}-k^{2})}-\varepsilon^{-a(n^{2}+k^{2})})\chi(n)x_n \\ &=q(\chi(k)x_k+\chi(-k)x_{-k})=2q\cdot\chi(k)x_k. \\ x_k&=\frac{\chi(k)}{2q}\sum_{a}y_a\varepsilon^{-ak^{2}}. \end{aligned}\]
The substitutions of the \(y\) corresponding to 1. and 2. therefore take the following form:
\[y_a'=\sum_{n}(\varepsilon^{an^{2}}-\varepsilon^{-an^{2}})\chi(n)x_n'=\frac{1}{2q}\sum_{b}y_b\sum_{n}\chi^{2}(n)(\varepsilon^{(a-b+1)n^{2}}-\varepsilon^{(1-a-b)n^{2}}).\]
But, as is well known from the theory of Gauss sums,
\[\sum_{n}\varepsilon^{k\cdot n^{2}}=\chi(k)\sqrt{-q}, \text{ if } k\not\equiv 0.\]
Thus the first substitution in the \(y\) is
\[\EqKey{en-eq-742-33}\text{1.}\quad y_a'=\frac{1}{2\sqrt{-q}}\sum_{b}y_b(\chi(a+b+1)-\chi(a+b-1))+\frac{y_{a+1}+y_{a-1}}{2}. \tag{33}\]
Similarly, for substitution 2 we get
\[\EqKey{en-eq-742-34}\text{2.}\quad y_a'=\frac{1}{q}\sum_{b,k}y_b\chi(k)\cdot\chi(a-2k-bk^{2}). \tag{34}\]
This does indeed show that the change of variables \Go{en-eq-742-32}{(32)} takes the two generating substitutions \Go{en-eq-742-31}{(31)} to the substitutions \Go{en-eq-742-33}{(33)}, \Go{en-eq-742-34}{(34)}, whose coefficients already belong to \(K(\sqrt{-q})\). That such a transformation must exist follows, as Mr. J. Schur pointed out to me, from general theorems of Mr. Schur\Fn{J. Schur, Arithmetische Untersuchungen über endliche Gruppen linearer Substitutionen. Berliner Akad. Ber. 1906, p. 177, where Theorem IXa must be applied to the subgroup consisting of the powers of substitution 2.}, though they give no indication how to construct this transformation. I will take up more general consequences for the theory of integrals of level \(q\) elsewhere.

\Right{(Received May 4, 1928.)}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Hecke wrote these papers in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Numbers and divisibility}
\TermRow{1}{ganze Zahl}{integer}{HE17a-80}{1, p.~80. \Go{ref-13}{[13] Reid}, p.~13; \Go{ref-11}{[11] Mathews}, p.~13}
\TermRow{2}{ganze rationale Zahl; rationale ganze Zahl}{rational integer}{HE17c-301}{3, p.~301. \Go{ref-13}{[13] Reid}, p.~13; \Go{ref-11}{[11] Mathews}, p.~220}
\TermRow{3}{gebrochene Zahl}{fraction}{HE17c-301}{3, p.~301. \Go{ref-13}{[13] Reid}, p.~154; \Go{ref-11}{[11] Mathews}, p.~30}
\TermRow{4}{Primzahl}{prime number, prime}{HE17a-77}{1, p.~77. \Go{ref-13}{[13] Reid}, p.~13; \Go{ref-11}{[11] Mathews}, p.~18}
\TermRow{5}{zusammengesetzt}{composite}{HE26a-211}{9, p.~211. \Go{ref-13}{[13] Reid}, p.~20 (\emph{composite number}); \Go{ref-11}{[11] Mathews}, p.~198 (\emph{composite number})}
\TermRow{6}{teilbar}{divisible}{HE17a-81}{1, p.~81. \Go{ref-13}{[13] Reid}, p.~20; \Go{ref-11}{[11] Mathews}, p.~15}
\TermRow{7}{Teiler}{divisor}{HE17b-92}{2, p.~92. \Go{ref-13}{[13] Reid}, p.~20; \Go{ref-11}{[11] Mathews}, p.~13}
\TermRow{8}{aufgehen}{divide}{HE17b-91}{2, p.~91}
\TermRow{9}{Vielfaches; Multiplum}{multiple}{HE20-14}{7, p.~14. \Go{ref-13}{[13] Reid}, p.~37; \Go{ref-11}{[11] Mathews}, p.~13}
\TermRow{10}{größter gemeinsamer Teiler}{greatest common divisor}{HE20-18}{7, p.~18. \Go{ref-13}{[13] Reid}, p.~36; \Go{ref-11}{[11] Mathews}, p.~13}
\TermRow{11}{teilerfremd}{coprime}{HE18-374}{5, p.~374}
\TermRow{12}{prim zu}{prime to}{HE17a-77}{1, p.~77. The same as \emph{teilerfremd}, coprime; the two words are kept apart.}
\TermRow{13}{Zerlegung; Zerfällung}{decomposition}{HE17a-77}{1, p.~77. \Go{ref-16}{[16] Smith}, p.~223; \Go{ref-11}{[11] Mathews}, p.~71}
\TermRow{14}{irreduzibel; irreduzible}{irreducible}{HE28b-717}{12, p.~717. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~46; \Go{ref-12}{[12] Netto, tr. Cole}, p.~174}
\TermRow{15}{kongruent; inkongruent}{congruent, incongruent}{HE17a-81}{1, p.~81. \Go{ref-13}{[13] Reid}, p.~30; \Go{ref-11}{[11] Mathews}, p.~15}
\TermRow{16}{Kongruenz}{congruence}{HE17a-81}{1, p.~81. \Go{ref-13}{[13] Reid}, p.~30; \Go{ref-11}{[11] Mathews}, p.~13}
\TermRow{17}{Modul; modulo}{modulus, modulo; module}{HE17a-79}{1, p.~79. \Go{ref-13}{[13] Reid}, p.~30; \Go{ref-11}{[11] Mathews}, p.~13. A modulus of a congruence. A system of numbers that is closed under addition and subtraction is a module.}
\TermRow{18}{Rest}{residue}{HE17c-302}{3, p.~302. \Go{ref-13}{[13] Reid}, p.~33 (\emph{remainder}); \Go{ref-11}{[11] Mathews}, p.~274 (\emph{remainder}). Remainder of a division, residue for a modulus.}
\TermRow{19}{Restsystem; vollständiges Restsystem}{system of residues}{HE17c-302}{3, p.~302. \Go{ref-11}{[11] Mathews}, p.~33; \Go{ref-4}{[4] Dickson~I}, p.~83; \Go{ref-13}{[13] Reid}, p.~33 (\emph{complete residue system})}
\TermRow{20}{reduziertes Restsystem}{reduced system of residues}{HE20-46}{7, p.~46. \Go{ref-13}{[13] Reid}, p.~37 (\emph{reduced residue system})}
\TermRow{21}{Restklasse}{residue class}{HE17c-302}{3, p.~302}
\TermRow{22}{quadratischer Rest}{quadratic residue}{HE19-267}{6, p.~267. \Go{ref-13}{[13] Reid}, p.~121; \Go{ref-11}{[11] Mathews}, p.~33}
\TermRow{23}{Nichtrest}{nonresidue}{HE28b-718}{12, p.~718. \Go{ref-11}{[11] Mathews}, p.~33 (\emph{non-residue}); \Go{ref-4}{[4] Dickson~I}, p.~23 (\emph{non-residue})}
\TermRow{24}{Potenzrest}{power residue}{HE17b-92}{2, p.~92}
\TermRow{25}{Reziprozitätsgesetz}{law of reciprocity}{HE17b-92}{2, p.~92. \Go{ref-16}{[16] Smith}, p.~216; \Go{ref-11}{[11] Mathews}, p.~38. The quadratic one is the law of quadratic reciprocity.}
\TermRow{26}{Ergänzungssatz}{supplementary theorem}{HE19-276}{6, p.~276. The laws for \(-1\), 2 and the units that complete the law of reciprocity.}
\TermRow{27}{Einheitswurzel}{root of unity}{HE17b-92}{2, p.~92. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~20; \Go{ref-12}{[12] Netto, tr. Cole}, p.~64}
\TermRow{28}{Gauss’schen Summen; Gaußsche Summe}{Gauss sum}{HE19-265}{6, p.~265. \Go{ref-16}{[16] Smith}, p.~222}
\TermRow{29}{absoluter Betrag; absoluter Wert; absoluter Werth}{absolute value}{HE17c-300}{3, p.~300. \Go{ref-10}{[10] Harkness and Morley}, p.~13}
\TermRow{30}{Zahlentheorie; zahlentheoretisch}{theory of numbers, number-theoretical}{HE17a-78}{1, p.~78. \Go{ref-13}{[13] Reid}, p.~69; \Go{ref-11}{[11] Mathews}, p.~30}
\TermRow{31}{unendlich viele}{infinitely many}{HE17a-88}{1, p.~88}
\TermRow{32}{ganzzahlig}{integral, with integers}{HE17c-299}{3, p.~299}
\Subhead{Algebraic numbers and their fields}
\TermRow{33}{algebraische Zahl}{algebraic number}{HE17a-77}{1, p.~77. \Go{ref-13}{[13] Reid}, p.~42; \Go{ref-4}{[4] Dickson~I}, p.~86}
\TermRow{34}{Zahlkörper; Körper}{number field, field}{HE17a-77}{1, p.~77. Dedekind's word; Reid (1910) wrote \emph{realm}.}
\TermRow{35}{Grundkörper}{ground field}{HE17b-91}{2, p.~91. A field over which others are considered.}
\TermRow{36}{Unterkörper}{subfield}{HE25-42}{8, p.~42}
\TermRow{37}{Oberkörper}{extension field}{HE17d-371}{4, p.~371}
\TermRow{38}{Galoisscher Körper}{Galois field}{HE17b-94}{2, p.~94. A field that contains the conjugates of all its numbers; today it is called normal. It is not the finite field that English calls by this name.}
\TermRow{39}{relativ-Abelsch}{relatively Abelian}{HE17b-92}{2, p.~92. Abelian over the ground field.}
\TermRow{40}{Relativkörper}{relative field}{HE17d-372}{4, p.~372}
\TermRow{41}{Relativdiskriminante; Relativgrad}{relative discriminant, relative degree}{HE17b-92}{2, p.~92}
\TermRow{42}{Klassenkörper}{class field}{HE17a-78}{1, p.~78}
\TermRow{43}{Teilungskörper}{division field}{HE17b-91}{2, p.~91. The field that the division of the periods of elliptic functions generates.}
\TermRow{44}{konjugiert}{conjugate}{HE17a-79}{1, p.~79. \Go{ref-13}{[13] Reid}, p.~154; \Go{ref-11}{[11] Mathews}, p.~70}
\TermRow{45}{konjugiert imaginär}{complex conjugate}{HE17a-79}{1, p.~79}
\TermRow{46}{Norm}{norm}{HE17a-81}{1, p.~81. \Go{ref-13}{[13] Reid}, p.~154; \Go{ref-11}{[11] Mathews}, p.~105}
\TermRow{47}{Spur}{trace}{HE17c-301}{3, p.~301}
\TermRow{48}{Diskriminante}{discriminant}{HE17b-91}{2, p.~91. \Go{ref-13}{[13] Reid}, p.~221; \Go{ref-11}{[11] Mathews}, p.~59}
\TermRow{49}{Diskriminante des Körpers; Körperdiskriminante}{discriminant of the field}{HE17b-91}{2, p.~91. \Go{ref-13}{[13] Reid}, p.~229}
\TermRow{50}{Differente}{different}{HE17a-82}{1, p.~82}
\TermRow{51}{Grundzahl}{fundamental number}{HE17a-81}{1, p.~81. Dedekind's word for the discriminant of a field.}
\TermRow{52}{Basis}{basis}{HE17a-80}{1, p.~80. \Go{ref-13}{[13] Reid}, p.~83}
\TermRow{53}{Einheit}{unit}{HE17a-79}{1, p.~79. \Go{ref-13}{[13] Reid}, p.~13}
\TermRow{54}{Grundeinheit}{fundamental unit}{HE17a-79}{1, p.~79}
\TermRow{55}{Ideal}{ideal}{HE17a-78}{1, p.~78. \Go{ref-13}{[13] Reid}, p.~247}
\TermRow{56}{Primideal}{prime ideal}{HE17b-90}{2, p.~90. \Go{ref-13}{[13] Reid}, p.~254}
\TermRow{57}{Hauptideal}{principal ideal}{HE17a-80}{1, p.~80. \Go{ref-13}{[13] Reid}, p.~292}
\TermRow{58}{gebrochenes Ideal}{fractional ideal}{HE17a-80}{1, p.~80}
\TermRow{59}{Idealklasse}{ideal class}{HE17a-78}{1, p.~78. \Go{ref-13}{[13] Reid}, p.~426}
\TermRow{60}{Hauptklasse}{principal class}{HE17c-302}{3, p.~302. \Go{ref-11}{[11] Mathews}, p.~138; \Go{ref-13}{[13] Reid}, p.~432}
\TermRow{61}{Klassenzahl}{class number}{HE17a-79}{1, p.~79. \Go{ref-13}{[13] Reid}, p.~434}
\TermRow{62}{Klassenzahlrelation; Klassenzahlrelationen}{class number relation}{HE25-35}{8, p.~35. The relations of Kronecker and Hurwitz between class numbers and sums of divisors.}
\TermRow{63}{Klassenbegriff}{concept of class}{HE20-19}{7, p.~19}
\TermRow{64}{Ringklasse; Ringideale; Ringklassenkörper}{ring class, ring ideal, ring class field}{HE17a-78}{1, p.~78}
\TermRow{65}{Strahlideale; Strahlklasse; Strahl}{ray ideal, ray class, ray}{HE17b-91}{2, p.~91}
\TermRow{66}{Führer}{conductor}{HE17a-88}{1, p.~88}
\TermRow{67}{Geschlecht}{genus}{HE17a-88}{1, p.~88. \Go{ref-11}{[11] Mathews}, p.~135; \Go{ref-16}{[16] Smith}, p.~218}
\TermRow{68}{ideale Zahl}{ideal number}{HE17c-299}{3, p.~299. \Go{ref-13}{[13] Reid}, p.~253. Kummer's word. For Hecke they are numbers outside the field, roots of numbers of the field, that stand for its ideals.}
\TermRow{69}{Rationalitätsbereich}{domain of rationality}{HE17d-372}{4, p.~372. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~43}
\TermRow{70}{Zerlegungsgesetz}{decomposition law}{HE17b-90}{2, p.~90}
\TermRow{71}{total positiv}{totally positive}{HE18-375}{5, p.~375}
\TermRow{72}{reduziert}{reduced}{HE17d-366}{4, p.~366. \Go{ref-11}{[11] Mathews}, p.~66 (\emph{reduced form})}
\TermRow{73}{Maßzahl}{measure}{HE20-45}{7, p.~45. The number that tells how large something is when a unit is given.}
\TermRow{74}{Primteiler}{prime divisor}{HE20-47}{7, p.~47. \Go{ref-13}{[13] Reid}, p.~228; \Go{ref-11}{[11] Mathews}, p.~20}
\TermRow{75}{primär; primäre}{primary}{HE17d-372}{4, p.~372. In paper~4, p.~372, the relative discriminant is prime to \(l\). In paper~6, p.~276, a number of odd norm is primary if it is a square modulo~4. Compare \href{https://doi.org/10.1112/plms/s2-20.1.289}{L.~J.~Mordell, p.~296}.}
\Subhead{Quadratic forms and lattices}
\TermRow{76}{quadratische Form}{quadratic form}{HE17a-82}{1, p.~82. \Go{ref-11}{[11] Mathews}, p.~58; \Go{ref-16}{[16] Smith}, p.~212}
\TermRow{77}{positive quadratische; positiv definite}{positive quadratic form, positive definite}{HE17c-307}{3, p.~307}
\TermRow{78}{indefinite}{indefinite}{HE17d-368}{4, p.~368}
\TermRow{79}{binäre; ternäre}{binary, ternary}{HE20-13}{7, p.~13. \Go{ref-11}{[11] Mathews}, p.~58; \Go{ref-16}{[16] Smith}, p.~254}
\TermRow{80}{lineare Form; Linearform}{linear form}{HE20-39}{7, p.~39. \Go{ref-11}{[11] Mathews}, p.~60}
\TermRow{81}{Determinante}{determinant}{HE17a-80}{1, p.~80. \Go{ref-12}{[12] Netto, tr. Cole}, p.~153; \Go{ref-2}{[2] Chrystal}, p.~489}
\TermRow{82}{äquivalent; aequivalent; Äquivalenz}{equivalent, equivalence}{HE17b-91}{2, p.~91. \Go{ref-11}{[11] Mathews}, p.~13; \Go{ref-16}{[16] Smith}, p.~217. In paper~3 (pp.~299, 317) Hecke distinguishes the wider and narrower notions of equivalence. For the terms wide and narrow ideal classes see \href{https://people.mpim-bonn.mpg.de/zagier/files/doi/10.1007/BF01343950/KroneckerLimit.pdf}{D.~Zagier, pp.~154, 162}.}
\TermRow{83}{Fundamentalbereich}{fundamental domain}{HE17c-312}{3, p.~312}
\TermRow{84}{Gitterpunkt}{lattice point}{HE20-44}{7, p.~44}
\TermRow{85}{Gitter}{lattice}{HE20-44}{7, p.~44}
\TermRow{86}{Inhalt; Flächeninhalt}{area; volume}{HE20-51}{7, p.~51. \Go{ref-15}{[15] Salmon, space}, p.~19; \Go{ref-14}{[14] Salmon, curves}, p.~246}
\Subhead{Zeta functions, characters, prime numbers}
\TermRow{87}{Zetafunktion; Zetafunktionen}{zeta function}{HE17a-77}{1, p.~77. \Go{ref-17}{[17] Titchmarsh}, p.~21; \Go{ref-19}{[19] Whittaker and Watson}, p.~266}
\TermRow{88}{Dirichletsche Reihe}{Dirichlet series}{HE17c-316}{3, p.~316. \Go{ref-9}{[9] Hardy and Riesz}, p.~15 (\emph{Dirichlet's series})}
\TermRow{89}{Funktionalgleichung}{functional equation}{HE17a-77}{1, p.~77. \Go{ref-17}{[17] Titchmarsh}, p.~19}
\TermRow{90}{Nullstelle}{zero}{HE17a-88}{1, p.~88. \Go{ref-17}{[17] Titchmarsh}, p.~14 (\emph{zeros of}); \Go{ref-19}{[19] Whittaker and Watson}, p.~269 (\emph{zeros of})}
\TermRow{91}{Pol}{pole}{HE17a-78}{1, p.~78. \Go{ref-19}{[19] Whittaker and Watson}, p.~138; \Go{ref-10}{[10] Harkness and Morley}, p.~23}
\TermRow{92}{Residuum}{residue}{HE17d-363}{4, p.~363. \Go{ref-19}{[19] Whittaker and Watson}, p.~139; \Go{ref-10}{[10] Harkness and Morley}, p.~181}
\TermRow{93}{Halbebene}{half-plane}{HE17c-316}{3, p.~316. \Go{ref-9}{[9] Hardy and Riesz}, p.~19}
\TermRow{94}{Streifen}{strip}{HE17c-316}{3, p.~316. \Go{ref-17}{[17] Titchmarsh}, p.~19 (\emph{critical strip})}
\TermRow{95}{Fortsetzung; fortsetzbar}{continuation, that can be continued}{HE17a-78}{1, p.~78. \Go{ref-19}{[19] Whittaker and Watson}, p.~141 (\emph{analytic continuation}); \Go{ref-5}{[5] Forsyth}, p.~54}
\TermRow{96}{Dirichletscher Primzahlsatz}{Dirichlet's theorem on primes}{HE17c-299}{3, p.~299. The primes in question lie in an arithmetic progression. See \href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes18.pdf}{A.~V.~Sutherland, Lecture~18 (2021), Theorem~18.1}.}
\TermRow{97}{Verteilung der Primzahlen}{distribution of the prime numbers}{HE18-357}{5, p.~357}
\TermRow{98}{Vermutung}{conjecture}{HE18-367}{5, p.~367}
\TermRow{99}{asymptotisch}{asymptotically, asymptotically equal}{HE17c-318}{3, p.~318. \Go{ref-19}{[19] Whittaker and Watson}, p.~154}
\TermRow{100}{Abschätzung; abschätzen}{estimate, to estimate}{HE17a-88}{1, p.~88}
\TermRow{101}{Charakter; Charaktere}{character}{HE17b-92}{2, p.~92. \Go{ref-11}{[11] Mathews}, p.~14; \Go{ref-4}{[4] Dickson~I}, p.~32}
\TermRow{102}{Hauptcharakter}{principal character}{HE17b-93}{2, p.~93}
\TermRow{103}{eigentlicher Charakter; eigentliche Charaktere; uneigentlicher}{primitive character, imprimitive character}{HE17b-95}{2, p.~95. \emph{Eigentlich} and \emph{uneigentlich} are proper and improper; the words of today are used here.}
\TermRow{104}{Größencharakter; Größencharaktere}{\emph{Größencharakter}}{HE20-12}{7, p.~12. Hecke's own word, a character that depends on the magnitudes of the conjugates and not only on residue classes. English keeps the German word; today it is also called a Hecke character.}
\TermRow{105}{Klassencharakter; Klassencharaktere; Gruppencharakter; Gruppencharaktere}{class character, group character, residue character}{HE17b-92}{2, p.~92}
\TermRow{106}{Vorzeichencharakter}{sign character}{HE20-19}{7, p.~19}
\TermRow{107}{Grundcharakter; Grundcharaktere}{basic character}{HE18-361}{5, p.~361}
\TermRow{108}{Charakter nach den Einheiten; Charaktere nach den Einheiten}{character with respect to the units}{HE18-358}{5, p.~358. Hecke's first name for his \emph{Größencharaktere}.}
\TermRow{109}{Exponentensystem}{system of exponents}{HE20-21}{7, p.~21}
\TermRow{110}{Produktdarstellung}{representation as a product, Euler product}{HE17a-88}{1, p.~88}
\TermRow{111}{Grenzformel}{limit formula}{HE17d-363}{4, p.~363. Kronecker's formula for the constant term of a zeta function at \(s=1\).}
\TermRow{112}{überall dicht; gleichmäßig dicht}{everywhere dense, uniformly dense}{HE18-365}{5, p.~365. For Hecke's \emph{gleichmäßig dicht} the usual term is uniformly distributed, or equidistributed. See \href{https://arxiv.org/pdf/1705.07498v2}{Z.~Rudnick and E.~Waxman, pp.~1--2}.}
\TermRow{113}{Verteilungsgesetz}{law of distribution}{HE17c-318}{3, p.~318}
\Subhead{Elliptic and modular functions}
\TermRow{114}{elliptische Funktion; elliptischen Funktionen}{elliptic function}{HE17b-91}{2, p.~91. \Go{ref-8}{[8] Hancock}, p.~170; \Go{ref-7}{[7] Greenhill}, p.~16}
\TermRow{115}{Modulfunktion; Modulfunktionen; elliptische Modulfunktionen}{modular function}{HE17a-79}{1, p.~79}
\TermRow{116}{Modulform}{modular form}{HE17a-79}{1, p.~79}
\TermRow{117}{Modulgruppe}{modular group}{HE17d-368}{4, p.~368}
\TermRow{118}{Modulsubstitution; Modulsubstitutionen}{modular substitution}{HE25-39}{8, p.~39}
\TermRow{119}{Hauptkongruenzgruppe; Hauptkongruenzuntergruppe}{principal congruence group, principal congruence subgroup}{HE26a-210}{9, p.~210}
\TermRow{120}{Untergruppe}{subgroup}{HE25-36}{8, p.~36}
\TermRow{121}{Stufe}{level}{HE25-35}{8, p.~35. Klein's word: a function of level \(n\) is unchanged by the principal congruence group for the modulus \(n\).}
\TermRow{122}{Dimension}{dimension}{HE20-11}{7, p.~11. A form of dimension \(-k\) is what is now called a form of weight \(k\).}
\TermRow{123}{Transformationsformel}{transformation formula}{HE17a-79}{1, p.~79}
\TermRow{124}{Teilwert}{division value}{HE26a-211}{9, p.~211. The value of an elliptic function at a fraction of a period.}
\TermRow{125}{Eisensteinsche Reihe}{Eisenstein series}{HE26c-247}{10, p.~247}
\TermRow{126}{Thetafunktion; Thetafunktionen}{theta function}{HE17a-79}{1, p.~79. \Go{ref-19}{[19] Whittaker and Watson}, p.~463 (\emph{theta-function}); \Go{ref-1}{[1] Baker}, p.~303}
\TermRow{127}{Thetareihe; Thetaformel}{theta series, theta formula}{HE17a-79}{1, p.~79}
\TermRow{128}{komplexe Multiplikation}{complex multiplication}{HE17a-78}{1, p.~78. \Go{ref-7}{[7] Greenhill}, p.~203}
\TermRow{129}{Integral erster Gattung; Integrale 1. Gattung; Integral dritter Gattung; Integrale 3. Gattung}{integral of the first, second, third kind}{HE25-41}{8, p.~41. \Go{ref-1}{[1] Baker}, p.~16 (\emph{integral of the first kind}); \Go{ref-5}{[5] Forsyth}, p.~394 (\emph{integral of the first kind})}
\TermRow{130}{Periode; halbe Periode}{period, half-period}{HE17a-82}{1, p.~82. \Go{ref-1}{[1] Baker}, p.~297; \Go{ref-5}{[5] Forsyth}, p.~85}
\TermRow{131}{Nicht-Euklidisch}{non-Euclidean}{HE20-45}{7, p.~45}
\TermRow{132}{Fixpunkt}{fixed point}{HE17d-368}{4, p.~368}
\TermRow{133}{Index; Indizes}{index, indices}{HE17c-306}{3, p.~306}
\TermRow{134}{algebraisches Gebilde}{algebraic configuration}{HE25-41}{8, p.~41. Weierstrass's word; the totality of the pairs of values that satisfy an equation, now an algebraic curve or a Riemann surface.}
\TermRow{135}{Nullwerte der Argumente}{zero values of the arguments}{HE17a-89}{1, p.~89. The theta series for the arguments zero.}
\TermRow{136}{Kurve}{curve}{HE17d-368}{4, p.~368}
\TermRow{137}{Kegelschnitt}{conic}{HE20-45}{7, p.~45. \Go{ref-15}{[15] Salmon, space}, p.~14; \Go{ref-18}{[18] Veblen and Young}, p.~36}
\Subhead{Functions of a complex variable}
\TermRow{138}{Entwicklung}{expansion}{HE17b-91}{2, p.~91}
\TermRow{139}{Bereich}{domain; region}{HE17c-314}{3, p.~314}
\TermRow{140}{Stelle}{place}{HE17a-79}{1, p.~79. The place of a prime number corresponds to the point of a Riemann surface.}
\TermRow{141}{Nullpunkt; Nullpunct}{origin}{HE18-357}{5, p.~357. \Go{ref-15}{[15] Salmon, space}, p.~14; \Go{ref-18}{[18] Veblen and Young}, p.~13}
\TermRow{142}{periodisch}{periodic}{HE17a-82}{1, p.~82}
\TermRow{143}{Schar}{family}{HE20-11}{7, p.~11}
\TermRow{144}{Winkelraum}{angular region}{HE18-357}{5, p.~357. Also called a sector. See \href{https://arxiv.org/pdf/1705.07498v2}{Z.~Rudnick and E.~Waxman, p.~2}.}
\TermRow{145}{Begrenzung; Rand}{boundary}{HE27b-165}{11, p.~165}
\TermRow{146}{Entwicklungskoeffizient; Entwickelungskoeffizienten}{coefficient of the expansion}{HE26a-211}{9, p.~211}
\TermRow{147}{Funktion; Funktionen}{function}{HE17a-77}{1, p.~77}
\TermRow{148}{ganze Funktion; ganze Funktionen}{polynomial; entire function}{HE17a-77}{1, p.~77. \Go{ref-6}{[6] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-19}{[19] Whittaker and Watson}, p.~139 (\emph{integral function}). In algebra \emph{ganze Funktion} is a polynomial, in the theory of functions a function without a finite singular point.}
\TermRow{149}{ganze rationale Funktion}{polynomial}{HE28b-719}{12, p.~719. \Go{ref-12}{[12] Netto, tr. Cole}, p.~14; \Go{ref-11}{[11] Mathews}, p.~25}
\TermRow{150}{rationale Funktion}{rational function}{HE26a-210}{9, p.~210. \Go{ref-19}{[19] Whittaker and Watson}, p.~238; \Go{ref-10}{[10] Harkness and Morley}, p.~119}
\TermRow{151}{analytische Funktion}{analytic function}{HE17b-90}{2, p.~90. \Go{ref-19}{[19] Whittaker and Watson}, p.~83; \Go{ref-10}{[10] Harkness and Morley}, p.~101}
\TermRow{152}{eindeutig; mehrdeutig; vieldeutig}{single-valued, many-valued}{HE17b-94}{2, p.~94. \Go{ref-5}{[5] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-10}{[10] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{153}{Potenzreihe}{power series}{HE17b-92}{2, p.~92. \Go{ref-19}{[19] Whittaker and Watson}, p.~31; \Go{ref-10}{[10] Harkness and Morley}, p.~86}
\TermRow{154}{konvergent; divergent}{convergent, divergent}{HE17a-82}{1, p.~82. \Go{ref-19}{[19] Whittaker and Watson}, p.~13 (\emph{convergence}); \Go{ref-10}{[10] Harkness and Morley}, p.~62 (\emph{convergence})}
\TermRow{155}{gleichmäßig konvergent}{uniformly convergent}{HE20-30}{7, p.~30. \Go{ref-19}{[19] Whittaker and Watson}, p.~46; \Go{ref-10}{[10] Harkness and Morley}, p.~70}
\TermRow{156}{Gebiet}{domain}{HE18-366}{5, p.~366}
\TermRow{157}{Grenze}{boundary; limit; bound}{HE17d-363}{4, p.~363}
\TermRow{158}{Schnitt}{cut}{HE20-45}{7, p.~45. \Go{ref-5}{[5] Forsyth}, p.~329 (\emph{cross-cut})}
\TermRow{159}{Riemannsche Fläche}{Riemann surface}{HE25-41}{8, p.~41. \Go{ref-5}{[5] Forsyth}, p.~337 (\emph{Riemann's surface})}
\TermRow{160}{symmetrisch}{symmetric, symmetry}{HE18-370}{5, p.~370}
\TermRow{161}{Substitution; Substitutionen}{substitution}{HE17a-86}{1, p.~86. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~19; \Go{ref-12}{[12] Netto, tr. Cole}, p.~14}
\TermRow{162}{lineare Transformation; lineare Transformationen; lineare Substitution; linearen Substitutionen}{linear transformation, linear substitution}{HE17a-80}{1, p.~80. \Go{ref-5}{[5] Forsyth}, p.~595; \Go{ref-12}{[12] Netto, tr. Cole}, p.~27}
\TermRow{163}{Logarithmus}{logarithm}{HE17d-363}{4, p.~363}
\Subhead{Words of general use}
\TermRow{164}{System}{system}{HE17a-80}{1, p.~80}
\TermRow{165}{Kriterium}{criterion}{HE25-40}{8, p.~40}
\TermRow{166}{Satz}{theorem}{HE17a-77}{1, p.~77}
\TermRow{167}{Hilfssatz}{lemma}{HE17a-79}{1, p.~79}
\TermRow{168}{Zusatz}{corollary; addition}{HE17d-372}{4, p.~372}
\TermRow{169}{Beweis}{proof}{HE17a-78}{1, p.~78}
\TermRow{170}{Behauptung}{assertion}{HE17b-92}{2, p.~92}
\TermRow{171}{Voraussetzung}{hypothesis; assumption}{HE17c-305}{3, p.~305}
\TermRow{172}{Bedingung; notwendig und hinreichend}{condition, necessary and sufficient}{HE17c-309}{3, p.~309}
\TermRow{173}{Größe; Grösse}{quantity; magnitude}{HE17c-304}{3, p.~304. \Go{ref-10}{[10] Harkness and Morley}, p.~17; \Go{ref-6}{[6] Goursat~II}, p.~18}
\TermRow{174}{Veränderliche; Variable; Variabeln}{variable}{HE18-369}{5, p.~369. \Go{ref-19}{[19] Whittaker and Watson}, p.~42; \Go{ref-10}{[10] Harkness and Morley}, p.~13}
\TermRow{175}{Koeffizient}{coefficient}{HE17a-80}{1, p.~80}
\TermRow{176}{Reihe}{series}{HE17a-79}{1, p.~79}
\TermRow{177}{Glied}{term}{HE17a-82}{1, p.~82}
\TermRow{178}{Ableitung}{derivative}{HE17c-307}{3, p.~307. \Go{ref-19}{[19] Whittaker and Watson}, p.~439; \Go{ref-10}{[10] Harkness and Morley}, p.~13}
\TermRow{179}{Grenzwert; Grenzwerth; Limes}{limit}{HE18-363}{5, p.~363. \Go{ref-19}{[19] Whittaker and Watson}, p.~13; \Go{ref-10}{[10] Harkness and Morley}, p.~42}
\TermRow{180}{Mannigfaltigkeit}{manifold}{HE17b-91}{2, p.~91}
\TermRow{181}{Menge}{set}{HE20-11}{7, p.~11}
\TermRow{182}{Funktionentheorie; funktionentheoretisch}{theory of functions, function-theoretic}{HE18-371}{5, p.~371. \Go{ref-10}{[10] Harkness and Morley}, p.~18}
\TermRow{183}{Gesamtheit}{totality}{HE17a-80}{1, p.~80}
\TermRow{184}{Gruppe}{group}{HE17b-92}{2, p.~92. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~19; \Go{ref-12}{[12] Netto, tr. Cole}, p.~21}
\TermRow{185}{Matrix}{matrix}{HE17a-81}{1, p.~81}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. A stroke at a sum, \(\sum^{\prime}\), leaves out the term with \(0\). A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Number fields and ideals}
\KSym{HE17a-80}{1, p.~80}{\(k,\ k^{(1)},\ldots,\ k^{(n)}\)}{A number field of degree \(n\) and its conjugates. The number in brackets above a letter names the conjugate; the real ones come first.}
\KSym{HE17a-88}{1, p.~88}{\(r_1,\quad r_2\)}{The number of the real conjugate fields and of the pairs of imaginary ones.}
\KSym{HE17c-302}{3, p.~302}{\(\mathfrak{f},\quad \chi\)}{The modulus of the residue classes of ideals and a character of the group of these classes.}
\KSym{HE17a-82}{1, p.~82}{\(\mathfrak{d}\)}{The different of the field; its norm is the absolute value \(d\) of the discriminant.}
\KSym{HE19-266}{6, p.~266}{\(S(\omega),\quad N(\omega)\)}{Trace and norm.}
\KSym{HE19-267}{6, p.~267}{\(G(\omega)\)}{The generalized Gauss sum, also called a Hecke Gauss sum. See \href{https://doi.org/10.1016/j.jnt.2012.08.001}{H.~Boylan and N.-P.~Skoruppa, \emph{J.~Number Theory}~133 (2013), pp.~110--114}.}
\Subhead{Gr\"o{\ss}encharaktere}
\KSym{HE18-360}{5, p.~360}{\(\lambda(\mu)\)}{In the first communication: a \emph{character with respect to the units}, a function of the conjugates of \(\mu\) that is \(1\) for all units.}
\KSym{HE20-13}{7, p.~13}{\emph{Gr\"o{\ss}encharakter}}{The name since the second communication. The value depends on the magnitudes (\emph{Gr\"o{\ss}en}) of the conjugates and not only on a residue class. We retain the German term. Compare \emph{Gr\"ossencharacter} in \href{https://mathweb.tifr.res.in/Documents/Publications/Lectures/tifr23.pdf}{C.~L.~Siegel, p.~80}, and \emph{Grossen-character} in \href{https://doi.org/10.1017/S0027763000014471}{G.~Shimura, p.~199}.}
\KSym{HE20-17}{7, p.~17}{\(\hat{\alpha},\quad \mathfrak{Z}\)}{An ideal number, marked with a small roof, and the domain of all of them. Every ideal belongs to an ideal number, so that one can calculate with numbers in place of ideals.}
\Subhead{Modular forms}
\KSym{HE26a-210}{9, p.~210}{\(F(\omega_1,\omega_2),\quad F(\tau)\)}{A modular form of \emph{dimension} \(-k\): what is now called the weight \(k\).}
\KSym{HE26a-210}{9, p.~210}{\(\Gamma(n),\quad \Gamma\)}{The principal congruence group of level \(n\) and the full modular group.}
\KSym{HE26a-216}{9, p.~216}{\(\vartheta(\tau;\varrho,\mathfrak{a},Q\sqrt{D})\)}{A theta series that belongs to a residue class of the quadratic field \(K(\sqrt{D})\). The numbers of the residue class are counted only once up to units.}
\KSym{HE28b-708}{12, p.~708}{\emph{integral of the first kind}}{The integral of a form of dimension \(-2\) that vanishes at all rational points, now called a cusp form of weight~2. Its product with \(d\tau\) is a regular differential on the modular curve. See \href{https://people.math.harvard.edu/~gross/preprints/hecke.pdf}{B.~H.~Gross, p.~2}.}
\KSym{HE28b-709}{12, p.~709}{\(\Gamma_0^{0}(q)\)}{The substitutions with \(b\equiv c\equiv 0\) modulo \(q\).}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 30 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-HE17a-82}{1, p.~82}{\(\Hl{A^{(1)}}\)}{\(\Hl{A_1^{(1)}}\)}{the lower index 1 is missing; first column of the reciprocal matrix, p.~\Go{en-f-HE17a-81}{81}}
\Mis{2}{or-f-HE17a-84}{1, p.~84}{\(\displaystyle \Hl{\frac{\pi}{\sqrt[n]{|d|N(\mathfrak{a})^{2}}}}\sum_{p=1}^{n}\)}{\(\displaystyle \Hl{-\frac{\pi}{\sqrt[n]{|d|N(\mathfrak{a})^{2}}}}\sum_{p=1}^{n}\)}{the exponent is negative, as in the series for \(n=3\) on the same page}
\Mis{3}{or-f-HE17a-85}{1, p.~85}{\(\displaystyle \frac{2^{-s}\Hl{c^{-}}}{(\mu^{(2)}\mu^{(3)})^{s}}\)}{\(\displaystyle \frac{2^{-s}\Hl{c^{-s}}}{(\mu^{(2)}\mu^{(3)})^{s}}\)}{the integral is \((2c\mu^{(2)}\mu^{(3)})^{-s}\Gamma(s)\)}
\Mis{4}{or-f-HE17a-87}{1, p.~87}{\(\displaystyle \{\vartheta(\frac{e^{\Hl{-2v}}}{u},\frac{e^{-v}}{u};\mathfrak{a}\)}{\(\displaystyle \{\vartheta(\frac{e^{\Hl{2v}}}{u},\frac{e^{-v}}{u};\mathfrak{a}\)}{\(u\) replaced by \(\frac{1}{u}\) in \(\vartheta(e^{2v}u,e^{-v}u;\mathfrak{a})\); the next line follows from this by (3)}
\Mis{5}{or-f-HE17a-87}{1, p.~87}{\(\displaystyle \frac{3}{2}\Hl{\int\limits_{v=\frac{1}{2}\log\eta}^{-\frac{1}{2}\log\eta}}\int\)}{\(\displaystyle \frac{3}{2}\Hl{\int\limits_{v=-\frac{1}{2}\log\eta}^{+\frac{1}{2}\log\eta}}\int\)}{the limits are interchanged; compare the first formula of the page}
\Mis{6}{or-f-HE17a-89}{1, p.~89}{\(\displaystyle (\frac{1}{2}+\sqrt{u})|<e^{\Hl{u^{\frac{1}{2}+\varepsilon}}}\)}{\(\displaystyle (\frac{1}{2}+\sqrt{u})|<e^{\Hl{|u|^{\frac{1}{2}+\varepsilon}}}\)}{\(u\) is complex; the bound is in \(|u|\), as on p.~\Go{en-f-HE17a-88}{88} in \(|s|\)}
\Mis{7}{or-f-HE17b-93}{2, p.~93}{\(\displaystyle =\sum_{\mathfrak{a}}\frac{\chi(\mathfrak{a})}{\Hl{N}(\mathfrak{a})^{s}}\)}{\(\displaystyle =\sum_{\mathfrak{a}}\frac{\chi(\mathfrak{a})}{\Hl{n}(\mathfrak{a})^{s}}\)}{the norm in \(k\) is \(n\), as in the product; \(N\) is the norm in \(K\) (p.~\Go{en-f-HE17b-92}{92})}
\Mis{8}{or-f-HE17c-302}{3, p.~302}{\(\mathfrak{b}_2\mathfrak{a}_1\sim\Hl{\mathfrak{a}_1\mathfrak{b}_2}\Mod{\mathfrak{f}}\)}{\(\mathfrak{b}_2\mathfrak{a}_1\sim\Hl{\mathfrak{a}_2\mathfrak{b}_1}\Mod{\mathfrak{f}}\)}{as printed both sides are the same; cross products of the two fractions}
\Mis{9}{or-f-HE17c-303}{3, p.~303}{\(\chi(\Hl{o})=0\)}{\(\chi(\Hl{0})=0\)}{the digit zero is meant, not the letter}
\Mis{10}{or-f-HE17c-305}{3, p.~305}{verschiedene \Hl{ganzen} Ideale \(\mathfrak{m}\)}{verschiedene \Hl{ganze} Ideale \(\mathfrak{m}\)}{grammar}
\Mis{11}{or-f-HE17c-305}{3, p.~305}{\(\displaystyle 2\pi iS\left(\frac{\mathfrak{n}}{\Hl{f}\mathfrak{d}}\mathfrak{l}\mathfrak{l}_1\right)\)}{\(\displaystyle 2\pi iS\left(\frac{\mathfrak{n}}{\Hl{\mathfrak{f}}\mathfrak{d}}\mathfrak{l}\mathfrak{l}_1\right)\)}{the ideal \(\mathfrak{f}\), as in the next formula}
\Mis{12}{or-f-HE17c-306}{3, p.~306}{\(\Hl{k^{r_1}}\)}{\(\Hl{k^{(r_1)}}\)}{upper indices of the conjugate fields stand in brackets}
\Mis{13}{or-f-HE17c-307}{3, p.~307}{\(\displaystyle (x)=\sum_{\mu\Hl{=}0(\mathfrak{a})}\exp\{-\pi\sum_{p=1}^{n}\)}{\(\displaystyle (x)=\sum_{\mu\Hl{\equiv}0(\mathfrak{a})}\exp\{-\pi\sum_{p=1}^{n}\)}{congruence: \(\mu\) runs over all numbers of \(\mathfrak{a}\)}
\Mis{14}{or-f-HE17c-308}{3, p.~308}{\(\displaystyle \pi\sum_{p=1}^{n}|\Hl{\mu^{(p)}}|^{2}t_p-2\)}{\(\displaystyle \pi\sum_{p=1}^{n}|\Hl{u^{(p)}}|^{2}t_p-2\)}{by (4) and (4a), p.~\Go{en-f-HE17c-307}{307}; \(u^{(p)}\) depends on the \(x_q\)}
\Mis{15}{or-f-HE17c-308}{3, p.~308}{\(\displaystyle \int\limits_{-\infty}\cdots\int\exp\{-\pi\sum_{p,q}b_{pq}x_p\)}{\(\displaystyle \int\limits_{-\infty}^{+\infty}\cdots\int\exp\{-\pi\sum_{p,q}b_{pq}x_p\)}{the integral extends over the whole space}
\Mis{16}{or-f-HE17c-308}{3, p.~308}{\(\displaystyle \sum_{p}|\Hl{\mu^{(p)}}|^{2}t_p=\sum_{p,q,r}\)}{\(\displaystyle \sum_{p}|\Hl{u^{(p)}}|^{2}t_p=\sum_{p,q,r}\)}{as in the first integral; the right side is the form in the \(x_q\)}
\Mis{17}{or-f-HE17c-309}{3, p.~309}{\(\displaystyle +t_p\overline{\alpha}_r^{(p)}\Hl{a_q^{(p)}})=\sum_{p}\)}{\(\displaystyle +t_p\overline{\alpha}_r^{(p)}\Hl{\alpha_q^{(p)}})=\sum_{p}\)}{the basis numbers are \(\alpha_q\)}
\Mis{18}{or-f-HE17c-312}{3, p.~312}{\(\displaystyle \frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\}\Hl{t^{\frac{s}{2}-1}}dt_p\)}{\(\displaystyle \frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\}\Hl{t_p^{\frac{s}{2}-1}}dt_p\)}{the variable of integration is \(t_p\)}
\Mis{19}{or-f-HE17c-313}{3, p.~313}{\(\displaystyle \frac{N(\omega)^{\frac{s}{2}}c^{-\frac{ns}{2}}2^{-r_2s}}{|N(\mu)\Hl{|_s}}\)}{\(\displaystyle \frac{N(\omega)^{\frac{s}{2}}c^{-\frac{ns}{2}}2^{-r_2s}}{|N(\mu)\Hl{|^{s}}}\)}{exponent, not index; so in the next formula}
\Mis{20}{or-f-HE17c-313}{3, p.~313}{\(\displaystyle \Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{\Hl{r_1}}\)}{\(\displaystyle \Gamma\left(\frac{s}{2}\right)^{r_1}\Gamma(s)^{\Hl{r_2}}\)}{one factor for each of the \(r_2\) pairs of imaginary fields; so in (17)}
\Mis{21}{or-f-HE17c-313}{3, p.~313}{\(\displaystyle \frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\}t_1\ldots\)}{\(\displaystyle \frac{|\mu^{(p)}|^{2}}{|\omega^{(p)}|}t_p\}\Hl{(}t_1\ldots\)}{the opening bracket is missing; so in (16)}
\Mis{22}{or-f-HE17c-314}{3, p.~314}{\(t_1\), \(t_2\), \(\ldots\) \Hl{\(t_r\)} besitzt nun die}{\(t_1\), \(t_2\), \(\ldots\) \Hl{\(t_{r+1}\)} besitzt nun die}{the domain \(B\) of (21) and (22) lies in the space of the \(r+1\) variables}
\Mis{23}{or-f-HE17c-314}{3, p.~314}{\(\displaystyle w\Hl{G}(s;\chi,\mathfrak{a})=\int\limits_{(B)}\cdots\int\vartheta\)}{\(\displaystyle w\Hl{\mathrm{Z}}(s;\chi,\mathfrak{a})=\int\limits_{(B)}\cdots\int\vartheta\)}{the function defined in (17); so in the formula after (21)}
\Mis{24}{or-f-HE17c-315}{3, p.~315}{\(\displaystyle u^{\frac{n(1-s)}{2}}]\frac{du}{u}dx_1\ldots dx_r. \)}{\(\displaystyle u^{\frac{n(1-s)}{2}}]\frac{du}{u}dx_1\ldots dx_r. \quad\Hl{\text{(23)}}\)}{the number (23) is missing; the parallel formula for \(\mathfrak{f}=1\) is (23a)}
\Mis{25}{or-f-HE17c-315}{3, p.~315}{\(W(\Hl{x})W(\overline{\chi})=1\)}{\(W(\Hl{\chi})W(\overline{\chi})=1\)}{}
\Mis{26}{or-f-HE17c-316}{3, p.~316}{\(\displaystyle A^{s}\Gamma\left(\frac{s}{2}\right)^{\Hl{v_1}}\Gamma(s)^{r_2}L\)}{\(\displaystyle A^{s}\Gamma\left(\frac{s}{2}\right)^{\Hl{r_1}}\Gamma(s)^{r_2}L\)}{so in (17)}
\Mis{27}{or-f-HE17c-316}{3, p.~316}{\(\Hl{O}\leqq\mathfrak{R}(s)\leqq 1\)}{\(\Hl{0}\leqq\mathfrak{R}(s)\leqq 1\)}{letter O instead of zero}
\MisW{28}{or-f-HE17c-316}{3, p.~316}{jedes \Hl{einen} eigentlichen Charakter}{jedes \Hl{einem} eigentlichen Charakter}{entsprechen takes the dative}
\Mis{29}{or-f-HE17d-363}{4, p.~363}{\(b^{2}-4ac<\Hl{o}\)}{\(b^{2}-4ac<\Hl{0}\)}{letter o instead of zero}
\MisW{30}{or-f-HE17d-363}{4, p.~363}{Transformation der \Hl{\(\eta\)Funktion} lässt sich}{Transformation der \Hl{\(\eta\)-Funktion} lässt sich}{so on p.~\Go{en-f-HE17d-368}{368}}
\Mis{31}{or-f-HE17d-364}{4, p.~364}{\(\Hl{(^{1})}\)}{\(\Hl{(1)}\)}{formula (1), p.~\Go{en-f-HE17d-363}{363}, is meant, not note 1}
\Mis{32}{or-f-HE17d-366}{4, p.~366}{alle Zahlen (\Hl{\(\neq o\)}) des Ideals \(\mathfrak{a}\),}{alle Zahlen (\Hl{\(\neq 0\)}) des Ideals \(\mathfrak{a}\),}{letter o instead of zero}
\Mis{33}{or-f-HE17d-366}{4, p.~366}{System \Hl{assoziierten} Zahlen \(\pm\varepsilon^{n}\mu\)}{System \Hl{assoziierter} Zahlen \(\pm\varepsilon^{n}\mu\)}{genitive; so on p.~\Go{en-f-HE17d-364}{364}}
\Mis{34}{or-f-HE17d-366}{4, p.~366}{\(\Hl{-\mu(^{2}t}+\mu'^{2}t')\)}{\(\Hl{-(\mu^{2}t}+\mu'^{2}t')\)}{bracket and \(\mu\) interchanged; product of the two integrands above}
\Mis{35}{or-f-HE17d-366}{4, p.~366}{\(_{u=\Hl{o}}^{\infty}e^{-u(\mu^{2}e^{v}+\mu'^{2}e^{-v})}\)}{\(_{u=\Hl{0}}^{\infty}e^{-u(\mu^{2}e^{v}+\mu'^{2}e^{-v})}\)}{letter o instead of zero}
\Mis{36}{or-f-HE17d-366}{4, p.~366}{\(\displaystyle \frac{s}{2})^{2}|\mu\mu'|^{\Hl{=}s}=2\Gamma(s\)}{\(\displaystyle \frac{s}{2})^{2}|\mu\mu'|^{\Hl{-}s}=2\Gamma(s\)}{so in the formula before}
\Mis{37}{or-f-HE17d-366}{4, p.~366}{\((\mu^{2}e^{v}+\mu'^{2}e^{-v})^{-s}\}\Hl{d}\)}{\((\mu^{2}e^{v}+\mu'^{2}e^{-v})^{-s}\}\Hl{dv}\)}{the \(v\) has dropped out}
\MisW{38}{or-f-HE17d-367}{4, p.~367}{Entwickelung \Hl{unser} Funktion \(\frac{\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma(s)}f(s)\)}{Entwickelung \Hl{unserer} Funktion \(\frac{\Gamma\left(\frac{s}{2}\right)^{2}}{\Gamma(s)}f(s)\)}{}
\Mis{39}{or-f-HE17d-369}{4, p.~369}{\(\displaystyle -\sum\limits_{p=1}^{\Hl{m}}|\mu^{(p)}|^{2}t_p\)}{\(\displaystyle -\sum\limits_{p=1}^{\Hl{n}}|\mu^{(p)}|^{2}t_p\)}{the sum runs over all \(n\) conjugates; so on p.~\Go{en-f-HE17d-370}{370}}
\Mis{40}{or-f-HE17d-372}{4, p.~372}{\Hl{\(l\)-Einheitswurzel} enthalte}{\Hl{\(l\)-te Einheitswurzel} enthalte}{so further down the page}
\Mis{41}{or-f-HE18-360}{5, p.~360}{\(\displaystyle \sum\limits_{\Hl{p}=1}^{r}m_qe_p^{(q)}=0\)}{\(\displaystyle \sum\limits_{\Hl{q}=1}^{r}m_qe_p^{(q)}=0\)}{the sum runs over \(q\); \(p\) is the free index}
\Mis{42}{or-f-HE18-364}{5, p.~364}{\(|F(1+\varepsilon)|^{3}\cdot|F(1+\varepsilon\)}{\(|F(1+\varepsilon\Hl{;1})|^{3}\cdot|F(1+\varepsilon\)}{\(F\) has two arguments; so in the inequality before}
\Mis{43}{or-f-HE18-365}{5, p.~365}{\(\displaystyle \sum_{p=1}^{r+1}e_p\log|\alpha^{(p)}|=\log\sqrt[n]{|N(\alpha)|}\)}{\(\displaystyle \Hl{\frac{1}{n}}\sum_{p=1}^{r+1}e_p\log|\alpha^{(p)}|=\log\sqrt[n]{|N(\alpha)|}\)}{\(\sum e_p\log|\alpha^{(p)}|=\log|N(\alpha)|\); the first row of the matrix on p.~\Go{en-f-HE18-359}{359} is \(\frac{1}{n}e_p\)}
\Mis{44}{or-f-HE18-365}{5, p.~365}{\(\displaystyle =\left|\frac{\alpha^{(\Hl{p})}}{\sqrt[n]{N(\alpha)}}\right|\)}{\(\displaystyle =\left|\frac{\alpha^{(\Hl{1})}}{\sqrt[n]{N(\alpha)}}\right|\)}{first of the \(r\) numbers; the last has \(\alpha^{(r)}\)}
\Mis{45}{or-f-HE18-369}{5, p.~369}{\(\displaystyle =\frac{W(\chi)}{\sqrt{t_1\Hl{\ldots,t_n}}}\vartheta(\frac{1}{t}\)}{\(\displaystyle =\frac{W(\chi)}{\sqrt{t_1\Hl{\ldots t_n}}}\vartheta(\frac{1}{t}\)}{the product of the \(t_p\)}
\Mis{46}{or-f-HE18-369}{5, p.~369}{\(\displaystyle \frac{W(\chi)}{\sqrt{t_1\ldots,t_n}}\vartheta\left(\frac{1}{t};\Hl{\chi},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)\)}{\(\displaystyle \frac{W(\chi)}{\sqrt{t_1\ldots,t_n}}\vartheta\left(\frac{1}{t};\Hl{\overline{\chi}},\frac{1}{\mathfrak{a}\mathfrak{c}\mathfrak{d}}\right)\)}{so in formula (10) of the paper of 1917 and in (20) and (25) here}
\Mis{47}{or-f-HE18-369}{5, p.~369}{\(\displaystyle t_p=u\exp\{2\sum_{q=1}^{r}x_q\log|\varepsilon_q^{(p)}\)}{\(\displaystyle t_p=u\exp\{\Hl{-}2\sum_{q=1}^{r}x_q\log|\varepsilon_q^{(p)}\)}{With (3) the powers \(t_p^{-\pi i\sum m_qe_p^{(q)}}\) of p.~\Go{en-f-HE18-368}{368} then give \(\exp\{2\pi i\sum m_qx_q\}\), as in (18) and on pp.~\Go{en-f-HE18-370}{370}, \Go{en-f-HE18-374}{374}; as printed, \(-2\pi i\).}
\Mis{48}{or-f-HE18-370}{5, p.~370}{\(\displaystyle \Hl{\lambda}(\frac{1}{\mathfrak{a}\mathfrak{d}})\xi(1-s;\overline{\lambda},\overline{\chi}\)}{\(\displaystyle \Hl{\overline{\lambda}}(\frac{1}{\mathfrak{a}\mathfrak{d}})\xi(1-s;\overline{\lambda},\overline{\chi}\)}{from (20) with \(1-s,\overline{\lambda},\overline{\chi},\frac{1}{\mathfrak{a}\mathfrak{d}\mathfrak{f}^{-1}}\); the functional equation that follows needs it}
\Mis{49}{or-f-HE18-371}{5, p.~371}{sind. Aus (\Hl{21}) folgt aber weiter}{sind. Aus (\Hl{22}) folgt aber weiter}{the integral (22) for \(G\) is inverted}
\Mis{50}{or-f-HE18-373}{5, p.~373}{für die \Hl{Funktion} \(L\) ableiten,}{für die \Hl{Funktionen} \(L\) ableiten,}{the verb is plural}
\Mis{51}{or-f-HE18-373}{5, p.~373}{\((\nu v+\nu'v')\}\Hl{\chi}(\nu\mathfrak{a}\mathfrak{d})\)}{\((\nu v+\nu'v')\}\Hl{\overline{\chi}}(\nu\mathfrak{a}\mathfrak{d})\)}{so in (25), which is derived from it}
\MisW{52}{or-f-HE19-265}{6, p.~265}{in der Sitzung vom 28. \Hl{Marz} 1919.}{in der Sitzung vom 28. \Hl{März} 1919.}{}
\Mis{53}{or-f-HE19-265}{6, p.~265}{Bestimmung \Hl{einen} gewissen dabei}{Bestimmung \Hl{einer} gewissen dabei}{}
\Mis{54}{or-f-HE19-266}{6, p.~266}{\Hl{Bestimmnng} der Klassenzahl}{\Hl{Bestimmung} der Klassenzahl}{}
\Mis{55}{or-f-HE19-268}{6, p.~268}{\(\displaystyle \Hl{\exp\left\{2\pi iS\left(\frac{2\mu\varrho\beta}{\alpha^{a}\sqrt{d}}\right)\right.}\)}{\(\displaystyle \Hl{\exp\left\{2\pi iS\left(\frac{2\mu\varrho\beta}{\alpha\sqrt{d}}\right)\right\}}\)}{the cross term is \(2\mu\varrho\alpha^{a-1}\beta/\alpha^{a}\); the closing brace is missing as well}
\Mis{56}{or-f-HE19-269}{6, p.~269}{\(\mathfrak{p}_2\mathfrak{a}_2=\alpha_2,\)}{\(\mathfrak{p}_2\mathfrak{a}_2=\alpha_2,\Hl{\quad\ldots,}\)}{the row runs from 1 to \(r\)}
\MisW{57}{or-f-HE19-270}{6, p.~270}{zwei \Hl{ganz} durch \(\mathfrak{a}\) teilbare Zahlen,}{zwei \Hl{ganze} durch \(\mathfrak{a}\) teilbare Zahlen,}{two integers divisible by \(\mathfrak{a}\)}
\Mis{58}{or-f-HE19-271}{6, p.~271}{\(\displaystyle \frac{\mu+\varrho\alpha^{a-c-1})^{2}}{\alpha^{a}\sqrt{d}}\varkappa\)}{\(\displaystyle \frac{\Hl{(}\mu+\varrho\alpha^{a-c-1})^{2}}{\alpha^{a}\sqrt{d}}\varkappa\)}{the opening bracket of the square is missing}
\Mis{59}{or-f-HE19-271}{6, p.~271}{\(\displaystyle 2\pi i\Hl{S\left(\frac{\mu^{2}}{\alpha^{a}\sqrt{d}}\right)\varkappa\beta}\)}{\(\displaystyle 2\pi i\Hl{S\left(\frac{\mu^{2}\varkappa\beta}{\alpha^{a}\sqrt{d}}\right)}\)}{\(\varkappa\beta\) belongs under the trace, as in the next line}
\Mis{60}{or-f-HE19-274}{6, p.~274}{\(\displaystyle =\frac{1}{\sqrt{d}N(\Hl{\mathfrak{b}})}G(\frac{-\alpha}{4\beta}\)}{\(\displaystyle =\frac{1}{\sqrt{d}N(\Hl{\mathfrak{b}_1})}G(\frac{-\alpha}{4\beta}\)}{\(\mathfrak{b}_1\) is the denominator of \(\frac{\alpha}{4\beta}\) (p.~\Go{en-f-HE19-273}{273}), as in (14)}
\Mis{61}{or-f-HE19-274}{6, p.~274}{\(\displaystyle \frac{\beta\beta'}{\alpha\alpha'}|\frac{1}{\sqrt{d}N(\Hl{\mathfrak{b}})}G\)}{\(\displaystyle \frac{\beta\beta'}{\alpha\alpha'}|\frac{1}{\sqrt{d}N(\Hl{\mathfrak{b}_1})}G\)}{as in the formula before and in (14)}
\Mis{62}{or-f-HE19-274}{6, p.~274}{\(\displaystyle \frac{1}{\sqrt{d}\sqrt{\frac{-2i\beta}{\alpha\sqrt{d}}}\sqrt{\frac{+2i\beta'}{\alpha'\sqrt{d}}}}\frac{G\left(\frac{-\alpha}{4\beta}\right)}{N(\Hl{\mathfrak{b}})}\)}{\(\displaystyle \frac{1}{\sqrt{d}\sqrt{\frac{-2i\beta}{\alpha\sqrt{d}}}\sqrt{\frac{+2i\beta'}{\alpha'\sqrt{d}}}}\frac{G\left(\frac{-\alpha}{4\beta}\right)}{N(\Hl{\mathfrak{b}_1})}\)}{as in (14); \(\mathfrak{b}\) is only introduced in § 3, with another meaning}
\Mis{63}{or-f-HE20-16}{7, p.~16}{\(\displaystyle i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)\)}{\(\displaystyle \Hl{-}i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)\)}{\(s_k=2\pi im_k-i\sum a_p\vartheta_k^{(p)}\) by p.~\Go{en-f-HE20-15}{15}; p.~\Go{en-f-HE20-30}{30} has the right sign}
\Mis{64}{or-f-HE20-16}{7, p.~16}{\(\displaystyle i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)\)}{\(\displaystyle \Hl{-}i\sum\limits_{k=1}^{r}\vartheta_k^{(p)}c_k(x)\)}{as in the formula for \(F(x)\) above; otherwise \(\lambda(\eta x)=\lambda(x)\) fails}
\MisW{65}{or-f-HE20-18}{7, p.~18}{darstellbar ist. Die Determinante der \Hl{\(\hat{\alpha}\)}}{darstellbar ist. Die Determinante der \Hl{\(\hat{\omega}\)}}{the basis numbers are \(\hat{\omega}_1,\ldots,\hat{\omega}_n\)}
\Mis{66}{or-f-HE20-19}{7, p.~19}{\(=\hat{\mu}^{(1)}\hat{\mu}^{(2)}\ldots\Hl{,}\hat{\mu}^{(n)}\)}{\(=\hat{\mu}^{(1)}\hat{\mu}^{(2)}\ldots\hat{\mu}^{(n)}\)}{a product}
\Mis{67}{or-f-HE20-19}{7, p.~19}{ganzen Zahlen \Hl{\(\mon{\varphi}\)}, welche ein}{ganzen Zahlen \Hl{\(\mon{\hat{\varphi}}\)}, welche ein}{}
\Mis{68}{or-f-HE20-20}{7, p.~20}{\(a_{\Hl{r1}}\)}{\(a_{\Hl{r_1}}\)}{}
\Mis{69}{or-f-HE20-20}{7, p.~20}{\(\chi(\Hl{\alpha})\)}{\(\chi(\Hl{\hat{\alpha}})\)}{as in (6)}
\Mis{70}{or-f-HE20-21}{7, p.~21}{\(\Hl{\chi\cdot}((\hat{\alpha}))\)}{\(\Hl{\chi_0}((\hat{\alpha}))\)}{as in the formula before}
\MisW{71}{or-f-HE20-21}{7, p.~21}{\(\chi\cdot((\hat{\alpha}))\) \Hl{einem} beliebigen Klassencharakter}{\(\chi\cdot((\hat{\alpha}))\) \Hl{einen} beliebigen Klassencharakter}{}
\Mis{72}{or-f-HE20-22}{7, p.~22}{\(\displaystyle \hat{\alpha})\frac{\overline{\chi}(\Hl{(\hat{\alpha})})}{v^{2}(\hat{\alpha})}\cdot v\)}{\(\displaystyle \hat{\alpha})\frac{\overline{\chi}(\Hl{\hat{\alpha}})}{v^{2}(\hat{\alpha})}\cdot v\)}{the \(\chi(\hat{\alpha})\) of (8), a character of the number and not of the ideal}
\Mis{73}{or-f-HE20-22}{7, p.~22}{\((r_1+1\leqq p\leqq \Hl{r_2})\)}{\((r_1+1\leqq p\leqq \Hl{r_1+r_2})\)}{one index from each of the \(r_2\) pairs of conjugate fields}
\Mis{74}{or-f-HE20-23}{7, p.~23}{und \(\hat{\alpha}\), \Hl{\(\beta\)} zu \(\mathfrak{f}\) prim, so läßt}{und \(\hat{\alpha}\), \Hl{\(\hat{\beta}\)} zu \(\mathfrak{f}\) prim, so läßt}{}
\Mis{75}{or-f-HE20-25}{7, p.~25}{\(G(1,\chi)=\overline{\chi}(\hat{\nu})C(\chi\hat{\varphi}\hat{\delta})\)}{\(G(1,\chi)=\overline{\chi}(\hat{\nu})C(\chi\Hl{,}\hat{\varphi}\hat{\delta})\)}{two arguments, as in the next formula}
\Mis{76}{or-f-HE20-26}{7, p.~26}{\(\displaystyle u^{(p)}=\sum_{q=1}^{\Hl{p}}\alpha_q^{(p)}x_q\)}{\(\displaystyle u^{(p)}=\sum_{q=1}^{\Hl{n}}\alpha_q^{(p)}x_q\)}{\(\alpha_1,\ldots,\alpha_n\) is a basis of \(\mathfrak{a}\)}
\Mis{77}{or-f-HE20-27}{7, p.~27}{\(\displaystyle \sum_{\Hl{p+1}}^{n}|\mu^{(p)}+u^{(p)}|^{2}\)}{\(\displaystyle \sum_{\Hl{p=1}}^{n}|\mu^{(p)}+u^{(p)}|^{2}\)}{as in (19)}
\Mis{78}{or-f-HE20-30}{7, p.~30}{nach § \Hl{5} \(\lambda\) einen eigentlichen}{nach § \Hl{4} \(\lambda\) einen eigentlichen}{§ 4, at its end (p.~\Go{en-f-HE20-25}{25} and \Go{en-f-HE20-26}{26})}
\Mis{79}{or-f-HE20-32}{7, p.~32}{\(\displaystyle \sum_{p=1}^{n}t_p\Hl{|\hat{\mu}^{(p)}|^{2}}-\sum_{q=1}^{r}\)}{\(\displaystyle \sum_{p=1}^{n}t_p\Hl{\frac{|\hat{\mu}^{(p)}|^{2}}{|\hat{\varphi}^{(p)}\hat{\delta}^{(p)}|}}-\sum_{q=1}^{r}\)}{from (33) with (35); so in (24)}
\Mis{80}{or-f-HE20-33}{7, p.~33}{\(\displaystyle \frac{\lambda(\varepsilon_i\hat{\mu})v(\varepsilon_i\hat{\mu})\chi(\varepsilon_i\hat{\mu})}{|N(\varepsilon_i\hat{\mu}|^{s}}\)}{\(\displaystyle \frac{\lambda(\varepsilon_i\hat{\mu})v(\varepsilon_i\hat{\mu})\chi(\varepsilon_i\hat{\mu})}{|N(\varepsilon_i\hat{\mu}\Hl{)}|^{s}}\)}{}
\Mis{81}{or-f-HE20-33}{7, p.~33}{\(\displaystyle u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\chi(\varepsilon\Hl{\mu})\frac{du}{u}dX\)}{\(\displaystyle u^{\frac{ns}{2}+\frac{1}{2}\Sigma a_p}\chi(\varepsilon\Hl{\hat{\mu}})\frac{du}{u}dX\)}{}
\Mis{82}{or-f-HE20-34}{7, p.~34}{\(a_p(\log|\eta_{\Hl{p}}^{(p)}|+i\vartheta_q^{(p)}\)}{\(a_p(\log|\eta_{\Hl{q}}^{(p)}|+i\vartheta_q^{(p)}\)}{as in (41)}
\MisW{83}{or-f-HE20-34}{7, p.~34}{ist nach § \Hl{4} \(W(\lambda)W(\overline{\lambda})=1\). Ist sie}{ist nach § \Hl{5} \(W(\lambda)W(\overline{\lambda})=1\). Ist sie}{(27) stands in § 5}
\MisW{84}{or-f-HE20-35}{7, p.~35}{verschwindet, so ist \(W(\lambda)\neq 0\), und da nach § \Hl{4}}{verschwindet, so ist \(W(\lambda)\neq 0\), und da nach § \Hl{5}}{§ 5, after (27)}
\MisW{85}{or-f-HE20-35}{7, p.~35}{Größencharakter der Ideale \Hl{\(\hat{\mu}\)}, nur nicht der}{Größencharakter der Ideale \Hl{\((\hat{\mu})\)}, nur nicht der}{the ideal is \((\hat{\mu})\), \(\hat{\mu}\) is the ideal number}
\Mis{86}{or-f-HE20-36}{7, p.~36}{\(\chi_0(\hat{\pi})=\lambda(\hat{\pi})\Hl{\overline{\chi}_0}(\hat{\varrho})\)}{\(\chi_0(\hat{\pi})=\lambda(\hat{\pi})\Hl{\chi_0}(\hat{\varrho})\)}{by (48) \(\chi_0(\hat{\pi})=\chi_0(\hat{\varrho})\)}
\Mis{87}{or-f-HE20-38}{7, p.~38}{\(\displaystyle \lim_{x=\infty}\frac{\pi_{\mathfrak{J}}(x,\Hl{\varrho},\mathfrak{f})}{\frac{x}{\log x}}\)}{\(\displaystyle \lim_{x=\infty}\frac{\pi_{\mathfrak{J}}(x,\Hl{\hat{\varrho}},\mathfrak{f})}{\frac{x}{\log x}}\)}{as in the definition above}
\Mis{88}{or-f-HE20-38}{7, p.~38}{daß \Hl{\(\hat{\alpha}_1\), \(\hat{\alpha}_2\), \(\ldots\), \(\hat{\alpha}_r\)} positiv}{daß \Hl{\(\hat{\alpha}^{(1)}\), \(\hat{\alpha}^{(2)}\), \(\ldots\), \(\hat{\alpha}^{(r_1)}\)} positiv}{the \(r_1\) real conjugates are meant; the characters contain only their absolute values (p.~\Go{en-f-HE20-16}{16})}
\Mis{89}{or-f-HE20-39}{7, p.~39}{Determinante der \Hl{\(\omega\)} als Ideal}{Determinante der \Hl{\(\hat{\omega}\)} als Ideal}{the basis \(\hat{\omega}_1,\hat{\omega}_2\)}
\Mis{90}{or-f-HE20-41}{7, p.~41}{\(+N_2(U_1a_{\Hl{11}}-U_2a_{11})\)}{\(+N_2(U_1a_{\Hl{12}}-U_2a_{11})\)}{from the line before}
\Mis{91}{or-f-HE20-41}{7, p.~41}{Einführung der \Hl{\(\omega\)} überflüssig, da}{Einführung der \Hl{\(\hat{\omega}\)} überflüssig, da}{the \(\hat{\omega}\) of (59)}
\Mis{92}{or-f-HE20-42}{7, p.~42}{\(\displaystyle \hat{\alpha}_1\Hl{\hat{\alpha}_2}=\frac{b+Q\sqrt{-d}}{2}\)}{\(\displaystyle \hat{\alpha}_1\Hl{\overline{\hat{\alpha}}_2}=\frac{b+Q\sqrt{-d}}{2}\)}{from (60) and the discriminant}
\Mis{93}{or-f-HE20-43}{7, p.~43}{der \(\hat{\omega}\) \Hl{enthält} man bei demselben}{der \(\hat{\omega}\) \Hl{erhält} man bei demselben}{}
\Mis{94}{or-f-HE20-44}{7, p.~44}{\(-Q^{2}d\). Nach § \Hl{7} gibt es im Körper}{\(-Q^{2}d\). Nach § \Hl{8} gibt es im Körper}{}
\Mis{95}{or-f-HE20-45}{7, p.~45}{denn für jedes positive \Hl{\(A\)} ist}{denn für jedes positive \Hl{\(t\)} ist}{}
\MisW{96}{or-f-HE20-45}{7, p.~45}{Halbgeraden, \Hl{welche} reelle posisitive}{Halbgeraden, \Hl{welcher} reelle posisitive}{dative singular: the values correspond to the half-line}
\MisW{97}{or-f-HE20-45}{7, p.~45}{reelle \Hl{posisitive} \(\hat{\mu}\)-Werte entsprechen,}{reelle \Hl{positive} \(\hat{\mu}\)-Werte entsprechen,}{}
\Mis{98}{or-f-HE20-46}{7, p.~46}{Satz von § \Hl{6} Gleichung (52) lautet}{Satz von § \Hl{7} Gleichung (52) lautet}{}
\Mis{99}{or-f-HE20-46}{7, p.~46}{\(\displaystyle \frac{z(t;\hat{\varrho},Q)}{\frac{t}{\log t}}=\frac{\vartheta}{\Hl{hQ}}\)}{\(\displaystyle \frac{z(t;\hat{\varrho},Q)}{\frac{t}{\log t}}=\frac{\vartheta}{\Hl{h(Q)}}\)}{from (52); so in the next paragraph}
\MisW{100}{or-f-HE20-48}{7, p.~48}{kommen nach § \Hl{6} unter den \(\hat{\mu}\) auch}{kommen nach § \Hl{7} unter den \(\hat{\mu}\) auch}{(52) stands in § 7}
\Mis{101}{or-f-HE20-48}{7, p.~48}{\(\text{wobei }\Hl{\sigma}\equiv s\hat{\varrho}\ModB{\mon{Q}}\)}{\(\text{wobei }\Hl{\hat{\sigma}}\equiv s\hat{\varrho}\ModB{\mon{Q}}\)}{}
\Mis{102}{or-f-HE20-48}{7, p.~48}{\(\displaystyle \begin{array}{@{}l@{}}Q\prod_{\substack{p/Q \\ \Hl{p,k=1}}}(1-\frac{1}{p}\end{array}\)}{\(\displaystyle \begin{array}{@{}l@{}}Q\prod_{\substack{p/Q \\ \Hl{(p,k)=1}}}(1-\frac{1}{p}\end{array}\)}{\(p\) prime to \(k\), as the text below says}
\Mis{103}{or-f-HE20-49}{7, p.~49}{\(\displaystyle \begin{array}{@{}l@{}}k^{2}\prod\limits_{\substack{p/k \\ \Hl{p+Q}}}(1-\frac{1}{p}\end{array}\)}{\(\displaystyle \begin{array}{@{}l@{}}k^{2}\prod\limits_{\substack{p/k \\ \Hl{p\nmid Q}}}(1-\frac{1}{p}\end{array}\)}{the condition meant is that \(p\) does not divide \(Q\); on the condition itself see the other entry for this product}
\Mis{104}{or-f-HE20-49}{7, p.~49}{Körper der \Hl{Diskrimininante} \(d\) sind}{Körper der \Hl{Diskriminante} \(d\) sind}{}
\Mis{105}{or-f-HE20-49}{7, p.~49}{\(\displaystyle \frac{s+a_1}{2}\Hl{+}\frac{\pi im}{2\log|\eta|})\)}{\(\displaystyle \frac{s+a_1}{2}\Hl{-}\frac{\pi im}{2\log|\eta|})\)}{so by (68) and by the general formula on p.~\Go{en-f-HE20-32}{32}; the sign in the second factor changes too}
\Mis{106}{or-f-HE20-49}{7, p.~49}{\(\displaystyle \frac{s+a_2}{2}\Hl{-}\frac{\pi im}{2\log|\eta|})\)}{\(\displaystyle \frac{s+a_2}{2}\Hl{+}\frac{\pi im}{2\log|\eta|})\)}{so by (68) and by the general formula on p.~\Go{en-f-HE20-32}{32}; the sign in the first factor changes too}
\MisW{107}{or-f-HE20-50}{7, p.~50}{Diskriminante \(Q^{2}d>0\). Nach § \Hl{7} gibt es zu \(F\)}{Diskriminante \(Q^{2}d>0\). Nach § \Hl{8} gibt es zu \(F\)}{quadratic and linear forms are treated in § 8}
\MisW{108}{or-f-HE20-50}{7, p.~50}{welches in § \Hl{6} bewiesen wurde, lautet}{welches in § \Hl{7} bewiesen wurde, lautet}{the law is (52) in § 7}
\Mis{109}{or-f-HE20-51}{7, p.~51}{Hieraus folgt endlich wie in § \Hl{8}:}{Hieraus folgt endlich wie in § \Hl{9}:}{the passage to arbitrary regions is in § 9, p.~\Go{en-f-HE20-47}{47}}
\Mis{110}{or-f-HE20-51}{7, p.~51}{\(\Hl{N(\hat{\mu})}=F(x_1,x_2)=\text{Primzahl}\)}{\(\Hl{|N(\hat{\mu})|}=F(x_1,x_2)=\text{Primzahl}\)}{so at the top of the page; in the quadrant \(F>0\), but \(N(\hat{\mu})\) has the sign of \(N(\hat{\varrho})\)}
\Mis{111}{or-f-HE25-38}{8, p.~38}{\(\vartheta_{+}(\tau; \alpha, Q\sqrt{D}\)}{\(\vartheta_{+}(\tau; \alpha, Q\sqrt{D}\Hl{)}\)}{closing bracket missing}
\Mis{112}{or-f-HE26a-216}{9, p.~216}{\(\mathfrak{a}\lambda, Q\sqrt{D}) = \Phi(\tau; \varrho, \mathfrak{a}\)}{\(\mathfrak{a}\lambda, Q\sqrt{D}) = \Hl{\operatorname{sgn}\lambda \cdot}\Phi(\tau; \varrho, \mathfrak{a}\)}{replacing \(\mu\) by \(\lambda\mu\) multiplies \(\operatorname{sgn}\mu\) by \(\operatorname{sgn}\lambda\); so in (2) and (3)}
\Mis{113}{or-f-HE26a-217}{9, p.~217}{\(\varrho\varepsilon \equiv \varrho\ \ModB{\mon{Q\sqrt{D}}}\)}{\(\varrho\varepsilon \equiv \varrho\ \ModB{\mon{\Hl{\mathfrak{a}}Q\sqrt{D}}}\)}{the next line needs the congruence mod \(\mathfrak{a}Q\sqrt{D}\), as in (6); it holds because \(\mathfrak{a}\) divides \(\varrho\)}
\Mis{114}{or-f-HE26a-218}{9, p.~218}{\(\mathfrak{r} = (\varrho, \mathfrak{a}\Hl{, }Q\sqrt{D})\)}{\(\mathfrak{r} = (\varrho, \mathfrak{a}Q\sqrt{D})\)}{from (6): the greatest common divisor of \(\varrho\) and the modulus \(\mathfrak{a}Q\sqrt{D}\)}
\Mis{115}{or-f-HE26a-219}{9, p.~219}{\(\displaystyle \frac{\Gamma(s)(AQD)^s}{(\Hl{2\pi i\tau})^s}\)}{\(\displaystyle \frac{\Gamma(s)(AQD)^s}{(\Hl{-2\pi i\tau})^s}\)}{Mellin formula for \(e^{-x}\) with \(x=-2\pi i\tau|N(\mu)|/(AQD)\), whose real part is positive}
\Mis{116}{or-f-HE26a-220}{9, p.~220}{Differentiation \Hl{noch} \(u\), indem}{Differentiation \Hl{nach} \(u\), indem}{}
\Mis{117}{or-f-HE26a-221}{9, p.~221}{\(-\pi t(\mu^2 e^{v} + \mu'^2 \Hl{e^{v}})\)}{\(-\pi t(\mu^2 e^{v} + \mu'^2 \Hl{e^{-v}})\)}{so in (9)}
\Mis{118}{or-f-HE26a-221}{9, p.~221}{so wird der Ausdruck \Hl{(9)} gleich}{so wird der Ausdruck \Hl{(10)} gleich}{the theta series (10) is transformed here; only the next sentence applies it to (9)}
\Mis{119}{or-f-HE26a-221}{9, p.~221}{\(\displaystyle \frac{\Hl{-2i}e^{-v}}{t^2 Q^3 A^2 D^2\sqrt{D}}\)}{\(\displaystyle \frac{\Hl{-i}e^{-v}}{t^2 Q^3 A^2 D^2\sqrt{D}}\)}{so in (10) and in the result that follows}
\Mis{120}{or-f-HE26a-221}{9, p.~221}{\(\mu^2 e^{-v} + \mu'^2 \Hl{e^{-v}}\)}{\(\mu^2 e^{-v} + \mu'^2 \Hl{e^{v}}\)}{so in (10)}
\Mis{121}{or-f-HE26a-221}{9, p.~221}{\(\alpha \text{ mod } \Hl{\mathfrak{a}'}Q\sqrt{D}\)}{\(\alpha \text{ mod } \Hl{\mathfrak{a}}Q\sqrt{D}\)}{so in the sentence after the formula and in II. on p.~\Go{en-f-HE26a-224}{224}}
\Mis{122}{or-f-HE26a-223}{9, p.~223}{\(\displaystyle e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\Hl{\tau, \alpha; \mathfrak{a}}, Q\sqrt{D}\)}{\(\displaystyle e^{2\pi iS\left(\frac{\alpha'\varrho}{AQD}\right)} \vartheta(\Hl{\tau; \alpha, \mathfrak{a}}, Q\sqrt{D}\)}{semicolon and comma exchanged}
\Mis{123}{or-f-HE26a-223}{9, p.~223}{\Hl{Modulinstitutionen} verhalten.}{\Hl{Modulsubstitutionen} verhalten.}{}
\Mis{124}{or-f-HE26a-226}{9, p.~226}{\(\displaystyle \vartheta(\frac{a\tau + b}{c\Hl{t} + d}; \varrho, a, Q\)}{\(\displaystyle \vartheta(\frac{a\tau + b}{c\Hl{\tau} + d}; \varrho, a, Q\)}{}
\Mis{125}{or-f-HE26a-226}{9, p.~226}{\(\displaystyle \frac{a\tau + b}{ct + d}; \varrho, \Hl{a}, Q\sqrt{D})\)}{\(\displaystyle \frac{a\tau + b}{ct + d}; \varrho, \Hl{\mathfrak{a}}, Q\sqrt{D})\)}{the ideal, not the coefficient \(a\)}
\Mis{126}{or-f-HE26a-230}{9, p.~230}{\(\displaystyle = e^{\frac{2\pi \Hl{i\tau}}{12}} \vartheta(\tau; 1, 1\)}{\(\displaystyle = e^{\frac{2\pi \Hl{i}}{12}} \vartheta(\tau; 1, 1\)}{From (7) with \(n = 1\), \(\varrho = 1\): the factor is constant.}
\Mis{127}{or-f-HE26a-233}{9, p.~233}{\(\displaystyle \eta_1(\omega_1, \omega_2) = \zeta\left(\frac{\omega_1}{2}\right)\)}{\(\displaystyle \eta_1(\omega_1, \omega_2) = \Hl{2}\zeta\left(\frac{\omega_1}{2}\right)\)}{From (21) with \(u = -\frac{\omega_1}{2}\), since \(\zeta(u)\) is odd.}
\Mis{128}{or-f-HE26a-233}{9, p.~233}{\(\displaystyle \eta_2 = \zeta\left(\frac{\omega_2}{2}\right)\)}{\(\displaystyle \eta_2 = \Hl{2}\zeta\left(\frac{\omega_2}{2}\right)\)}{From (21) with \(u = -\frac{\omega_2}{2}\), since \(\zeta(u)\) is odd.}
\Mis{129}{or-f-HE26a-233}{9, p.~233}{\(+ b\omega_2, c\omega_1\Hl{,} d\omega_2) = \zeta(u\)}{\(+ b\omega_2, c\omega_1\Hl{+} d\omega_2) = \zeta(u\)}{The second period is \(c\omega_1 + d\omega_2\).}
\Mis{130}{or-f-HE26a-234}{9, p.~234}{\(\displaystyle = \eta_2 \cdot v + \pi i\frac{e^{\pi iv} + e^{-\pi iv}}{e^{\pi iv} - e^{-\pi iv}}\)}{\(\displaystyle = \eta_2\Hl{\omega_2} \cdot v + \pi i\frac{e^{\pi iv} + e^{-\pi iv}}{e^{\pi iv} - e^{-\pi iv}}\)}{The logarithmic derivative of the exponential factor of \(\sigma\), multiplied by \(\omega_2\), is \(\eta_2 u = \eta_2\omega_2 v\).}
\Mis{131}{or-f-HE26a-234}{9, p.~234}{\(\displaystyle Z\left(\Hl{\tau_1,} \frac{k_1}{N}, \frac{k_2}{N}\right)\)}{\(\displaystyle Z\left(\Hl{\tau;} \frac{k_1}{N}, \frac{k_2}{N}\right)\)}{So in the line before and at the foot of the page.}
\Mis{132}{or-f-HE26a-234}{9, p.~234}{\(\displaystyle \frac{Z\left(\tau_1, \frac{k_1}{N}, \frac{k_2}{N}\right)}{2\pi i} = \frac{k_1}{N} \Hl{-} \frac{1}{2}\)}{\(\displaystyle \frac{Z\left(\tau_1, \frac{k_1}{N}, \frac{k_2}{N}\right)}{2\pi i} = \frac{k_1}{N} \Hl{+} \frac{1}{2}\)}{From the formula for \(\zeta(u, \omega_1, \omega_2)\omega_2\) above; the minus sign is right only in the last formula of the page.}
\Mis{133}{or-f-HE26a-235}{9, p.~235}{\(\displaystyle = \frac{1}{\Hl{N}} \sum_{k_2=0}^{N-1} e^{-2\pi i\frac{bk_2}{N}}\)}{\(\displaystyle = \frac{1}{\Hl{2\pi iN}} \sum_{k_2=0}^{N-1} e^{-2\pi i\frac{bk_2}{N}}\)}{The left side and the expansion in the next line both contain the division by \(2\pi i\).}
\Mis{134}{or-f-HE26a-236}{9, p.~236}{diejenigen Exponenten \Hl{\(m_1\), }\(m_2\) in}{diejenigen Exponenten \Hl{\(m_1\)}\(m_2\) in}{\emph{Uncertain.} By (23) the exponents are the products \(m_1m_2\); perhaps only loosely put.}
\Mis{135}{or-f-HE26a-237}{9, p.~237}{\(\begin{array}{@{}l@{}}m_1\equiv a\,(D) \\ m_1 \cdot m_2 > 0\end{array}\)}{\(m_1 \cdot m_2 > 0\)}{The Gauss sum replaces \(\chi\); \(m_1\), \(m_2\) then run over all integers, as in the series for \(Z\left(\tau; 0, \frac{a}{|D|}\right)\).}
\Mis{136}{or-f-HE26a-237}{9, p.~237}{\(\displaystyle \frac{Z(\tau; 0, \frac{a}{\Hl{D}})}{2\pi i\sqrt{D}}\}\)}{\(\displaystyle \frac{Z(\tau; 0, \frac{a}{\Hl{|D|}})}{2\pi i\sqrt{D}}\}\)}{So in the next formula; \(D\) is negative and \(Z\) would change its sign.}
\Mis{137}{or-f-HE26a-239}{9, p.~239}{\(\displaystyle \Hl{c^{2\pi i\tau\frac{p}{5}}}\)}{\(\displaystyle \Hl{e^{2\pi i\tau\frac{p}{5}}}\)}{}
\Mis{138}{or-f-HE26a-240}{9, p.~240}{\(\varepsilon^{8}\equiv 13-8\Hl{s}\)}{\(\varepsilon^{8}\equiv 13-8\Hl{\varepsilon}\)}{}
\Mis{139}{or-f-HE26a-241}{9, p.~241}{\(4D_1^{*}\Hl{,D_2^{*},\ldots,}D_r^{*}\)}{\(4D_1^{*}\Hl{\cdot D_2^{*}\ldots}D_r^{*}\)}{The modulus is the product, as a little further down and on p.~\Go{en-f-HE26a-238}{238}.}
\Mis{140}{or-f-HE26c-244}{10, p.~244}{\(ax^{2}+bxy+\Hl{x}y^{2}\)}{\(ax^{2}+bxy+\Hl{c}y^{2}\)}{The discriminant is \(b^{2}-4ac\).}
\Mis{141}{or-f-HE26c-247}{10, p.~247}{also ein \Hl{Integral} 1. Gattung ist.}{also ein \Hl{Integrand} 1. Gattung ist.}{\emph{Uncertain.} The difference has the coefficients \(c_n\), its integral \(\frac{c_n}{n}\), as said below; perhaps only loosely put.}
\Mis{142}{or-f-HE26c-248}{10, p.~248}{\(\displaystyle e^{2\pi i\tau\frac{x^{2}+y^{2}}{4q}}=\vartheta(\frac{\tau}{\Hl{2q}},0,1\)}{\(\displaystyle e^{2\pi i\tau\frac{x^{2}+y^{2}}{4q}}=\vartheta(\frac{\tau}{\Hl{4q}},0,1\)}{By definition \(\vartheta(\tau,0,1,\sqrt{-4})=\sum e^{2\pi i\tau(x^{2}+y^{2})}\).}
\Mis{143}{or-f-HE27b-159}{11, p.~159}{\(\Hl{0<}m+n\sqrt{2}<1+\sqrt{2}\)}{\(\Hl{1\leqq}m+n\sqrt{2}<1+\sqrt{2}\)}{\emph{Uncertain.} As printed every value of the norm occurs infinitely often, through the powers of \(\sqrt{2}-1\). Some positive lower bound is needed; 1 is the likeliest.}
\Mis{144}{or-f-HE27b-160}{11, p.~160}{\(\displaystyle \begin{array}{@{}l@{}}\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}}|N(\mu)|^{-\Hl{1}}\end{array}\)}{\(\displaystyle \begin{array}{@{}l@{}}\sum'_{\substack{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}) \\ (\mu)_{Q\sqrt{D}}}}|N(\mu)|^{-\Hl{s}}\end{array}\)}{So in (2).}
\Mis{145}{or-f-HE27b-160}{11, p.~160}{\(\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}\)}{\(\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D}\Hl{)}\)}{}
\Mis{146}{or-f-HE27b-163}{11, p.~163}{\(\Phi_1(t;\Hl{\varrho_1},\mathfrak{a},Q\sqrt{D})\)}{\(\Phi_1(t;\Hl{\varrho},\mathfrak{a},Q\sqrt{D})\)}{The right side contains \(\varrho\); so in the formula for \(\Phi_0\).}
\Mis{147}{or-f-HE27b-165}{11, p.~165}{\(\beta,\mathfrak{a})+M(\Hl{w};\beta\sqrt{D},\mathfrak{a}\sqrt{D})\)}{\(\displaystyle \beta,\mathfrak{a})+M(\Hl{\frac{w}{D}};\beta\sqrt{D},\mathfrak{a}\sqrt{D})\)}{The norms of the numbers divisible by \(\mathfrak{a}\sqrt{D}\) are \(D\) times as large; so it agrees with the formula for \(H(w)\) on p.~\Go{en-f-HE27b-166}{166}.}
\Mis{148}{or-f-HE27b-165}{11, p.~165}{\(\displaystyle =\sum_{n=2}^{p}\frac{(n-1)!}{i^{n}\tau^{n}}\)}{\(\displaystyle =\Hl{-\frac{1}{\pi}}\sum_{n=2}^{p}\frac{(n-1)!}{i^{n}\tau^{n}}\)}{The residue of \(\frac{1}{\sin s\pi}\) at \(s=n\) is \(\frac{(-1)^{n}}{\pi}\), and the path is moved to the right.}
\Mis{149}{or-f-HE27b-165}{11, p.~165}{\((\Hl{1\leqq\mathfrak{R}(s)\leqq 2},-\pi<\arg w<\pi\)}{\((\Hl{1<\mathfrak{R}(s)<2},-\pi<\arg w<\pi\)}{At both ends the integral diverges.}
\Mis{150}{or-f-HE27b-166}{11, p.~166}{\(\displaystyle _{(\frac{3}{2})}\frac{\Gamma(s)ds}{\Hl{w_{s}}\sin s\pi}\)}{\(\displaystyle _{(\frac{3}{2})}\frac{\Gamma(s)ds}{\Hl{w^{s}}\sin s\pi}\)}{a power, as in (9) on p.~\Go{en-f-HE27b-164}{164}}
\Mis{151}{or-f-HE27b-166}{11, p.~166}{\(x;\beta\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx, \)}{\(x;\beta\sqrt{D},\mathfrak{a}\sqrt{D},Q\sqrt{D})dx, \quad\Hl{\text{(12)}}\)}{the number (12) is missing; p.~\Go{en-f-HE27b-168}{168} cites the formula by it}
\Mis{152}{or-f-HE27b-169}{11, p.~169}{\(\displaystyle \frac{-l(Q\sqrt{D})}{\pi}i\Hl{\left(\tau+\frac{d}{c}\right)}\delta\)}{\(\displaystyle \frac{-l(Q\sqrt{D})}{\pi}i\Hl{(c\tau+d)}\delta\)}{from (20) with \(\varphi(0,0)=\left(\frac{D}{a}\right)cQ\sqrt{D}\); a factor \(c\) is lost. Checked numerically.}
\Mis{153}{or-f-HE27b-169}{11, p.~169}{\(\tau_1)^{n}+K_pc^{\Hl{p-1}}\tau_1^{p+1}\)}{\(\tau_1)^{n}+K_pc^{\Hl{p+1}}\tau_1^{p+1}\)}{the remainder has the order of the next term \(u_{p+1}p!(c\tau_1)^{p+1}\); with \(c^{p-1}\) the \(K_p\) would not be bounded in \(c\)}
\Mis{154}{or-f-HE27b-170}{11, p.~170}{wo der \Hl{\(L\)-Faktor} auch die Gestalt}{wo der \Hl{\(\Gamma\)-Faktor} auch die Gestalt}{the factor meant is the gamma factor of the functional equation}
\Mis{155}{or-f-HE28b-709}{12, p.~709}{\(\displaystyle \tau'=\frac{a\tau+b}{\Hl{t}\tau+d}\)}{\(\displaystyle \tau'=\frac{a\tau+b}{\Hl{c}\tau+d}\)}{}
\Mis{156}{or-f-HE28b-712}{12, p.~712}{\(\displaystyle \begin{array}{@{}l@{}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}\varepsilon^{-\Hl{\varphi}\left(\frac{\alpha'\varrho}{A}\right)}j\end{array}\)}{\(\displaystyle \begin{array}{@{}l@{}}\sum_{\substack{\alpha \mo{\mathfrak{a}Q\sqrt{D}} \\ \alpha\equiv 0(\mathfrak{a})}}\varepsilon^{-\Hl{S}\left(\frac{\alpha'\varrho}{A}\right)}j\end{array}\)}{the trace, as in (2)}
\Mis{157}{or-f-HE28b-712}{12, p.~712}{\Hl{3}}{\Hl{5}}{note 5 names his own paper on these series; note 3 is Hasse}
\Mis{158}{or-f-HE28b-712}{12, p.~712}{\((\tau;\varrho,\mathfrak{a},Q\sqrt{D}+C_S(\varrho)\)}{\((\tau;\varrho,\mathfrak{a},Q\sqrt{D}\Hl{)}+C_S(\varrho)\)}{closing bracket missing}
\Mis{159}{or-f-HE28b-713}{12, p.~713}{\(\displaystyle Q\sqrt{D}=\lim_{x=1}\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\)}{\(\displaystyle Q\sqrt{D}\Hl{)}=\lim_{x=1}\sum_{\mu\equiv\varrho(\mathfrak{a}Q\sqrt{D})}\)}{closing bracket missing}
\Mis{160}{or-f-HE28b-715}{12, p.~715}{\(\displaystyle T\left(\frac{\varrho'}{\sqrt{D}};\omega_1',\omega_2'\right)\)}{\(\displaystyle T\left(\frac{\varrho'}{\Hl{Q}\sqrt{D}};\omega_1',\omega_2'\right)\)}{\(-\varrho'\sqrt{D}\) divided by \(N=Q|D|\); so on p.~\Go{en-f-HE28b-716}{716}}
\Mis{161}{or-f-HE28b-716}{12, p.~716}{\(\text{ mit festem } \mathfrak{a} \text{ und } (\varrho',\Hl{\mathfrak{a}}Q\sqrt{D})\)}{\(\text{ mit festem } \mathfrak{a} \text{ und } (\varrho',\Hl{\mathfrak{a}'}Q\sqrt{D})\)}{\emph{Uncertain.} \(\varrho'\) lies in \(\mathfrak{a}'\); perhaps \((\varrho,\mathfrak{a}Q\sqrt{D})\) was meant, as in the Hilfssatz, which says the same}
\Mis{162}{or-f-HE28b-716}{12, p.~716}{\(\displaystyle \wp'\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\)}{\(\displaystyle \wp'\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\quad\Hl{\text{(14)}}\)}{the number (14) is missing; p.~\Go{en-f-HE28b-717}{717} cites the quotient by it}
\Mis{163}{or-f-HE28b-717}{12, p.~717}{\(\displaystyle r_{\mu}'\left(T\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\right),\)}{\(\displaystyle \Hl{\frac{1}{\mu}}r_{\mu}'\left(T\left(\frac{\alpha'}{Q\sqrt{D}};\omega_1',\omega_2'\right)\right),\)}{from the formula on p.~\Go{en-f-HE28b-716}{716}, where \(\mu\) stands on the left; the conclusion is not touched}
\MisW{164}{or-f-HE28b-717}{12, p.~717}{also gleich \Hl{eine} Zahl des Teilungskörpers,}{also gleich \Hl{einer} Zahl des Teilungskörpers,}{}
\Mis{165}{or-f-HE28b-721}{12, p.~721}{\(\displaystyle )^{\frac{\Hl{q-1}}{4}}\cdot\prod_{k=1}^{\frac{q-1}{2}}\)}{\(\displaystyle )^{\frac{\Hl{q+1}}{4}}\cdot\prod_{k=1}^{\frac{q-1}{2}}\)}{as in (18); \(\frac{q-1}{4}\) is no integer}
\Mis{166}{or-f-HE28b-722}{12, p.~722}{\(\vartheta_2(\tau;r^{2n}A_k\mathfrak{a}_k,\sqrt{-q})\)}{\(\vartheta_2(\tau;r^{2n}A_k\Hl{,}\mathfrak{a}_k,\sqrt{-q})\)}{two arguments, as in Satz 6 on p.~\Go{en-f-HE28b-721}{721}}
\Mis{167}{or-f-HE28b-722}{12, p.~722}{von der \Hl{Anzahl} von \(\mathfrak{p}\) innerhalb}{von der \Hl{Auswahl} von \(\mathfrak{p}\) innerhalb}{the choice of \(\mathfrak{p}\) in its class is meant}
\MisW{168}{or-f-HE28b-722}{12, p.~722}{\Hl{6}. \emph{Der Teilungskörper für den Modul \(\sqrt{-q}\) bezüglich des Körpers \(K(\sqrt{-q})\) (d. h. der Strahlklassenkörper für den Führer \(\sqrt{-q}\) in \(K(\sqrt{-q})\)) entsteht aus dem absoluten Klassenkörper von \(K(\sqrt{-q})\) durch Adjunktion des absolut-Abelschen Körpers \(K(\varepsilon+\varepsilon^{-1})\).}}{\Hl{6 a}. \emph{Der Teilungskörper für den Modul \(\sqrt{-q}\) bezüglich des Körpers \(K(\sqrt{-q})\) (d. h. der Strahlklassenkörper für den Führer \(\sqrt{-q}\) in \(K(\sqrt{-q})\)) entsteht aus dem absoluten Klassenkörper von \(K(\sqrt{-q})\) durch Adjunktion des absolut-Abelschen Körpers \(K(\varepsilon+\varepsilon^{-1})\).}}{\emph{Uncertain.} The number 6 stands twice, here and on p.~\Go{en-f-HE28b-721}{721}; p.~\Go{en-f-HE28b-724}{724} cites this theorem. How he would have numbered them is not known.}
\Mis{169}{or-f-HE28b-723}{12, p.~723}{\(K(\sqrt{\Hl{=}q})\)}{\(K(\sqrt{\Hl{-}q})\)}{}
\Mis{170}{or-f-HE28b-724}{12, p.~724}{aus \(K(\sqrt{-q})\) mit der Norm \Hl{\(\mathfrak{p}\)} ist}{aus \(K(\sqrt{-q})\) mit der Norm \Hl{\(p\)} ist}{the norm is the rational prime}
\Mis{171}{or-f-HE28b-724}{12, p.~724}{\(T^{p}(\mathfrak{a})\equiv\varphi^{p}(\varepsilon^{\Hl{A}},J(\mathfrak{a}))\)}{\(T^{p}(\mathfrak{a})\equiv\varphi^{p}(\varepsilon^{\Hl{t}},J(\mathfrak{a}))\)}{from (25)}
\Mis{172}{or-f-HE28b-724}{12, p.~724}{\(\mathfrak{a}))\equiv\varphi(\varepsilon^{p\Hl{A}},J^{p}(\mathfrak{a}))\)}{\(\mathfrak{a}))\equiv\varphi(\varepsilon^{p\Hl{t}},J^{p}(\mathfrak{a}))\)}{from (25); the next formula has it right}
\Mis{173}{or-f-HE28b-725}{12, p.~725}{\(\displaystyle \sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{\Hl{2}n}A})\psi\)}{\(\displaystyle \sum_{k=1}^{\frac{q-1}{2}}g_k^{(S)}(\varepsilon^{r^{\Hl{4}n}A})\psi\)}{as in (22)}
\Mis{174}{or-f-HE28b-725}{12, p.~725}{\(K\sqrt{-q})\)}{\(K\Hl{(}\sqrt{-q})\)}{opening bracket missing}
\Mis{175}{or-f-HE28b-725}{12, p.~725}{\(K\sqrt{-q})\)}{\(K\Hl{(}\sqrt{-q})\)}{opening bracket missing}
\Mis{176}{or-f-HE28b-726}{12, p.~726}{\(x_n=\varepsilon^{n^{2}}x_n\)}{\(x_n\Hl{'}=\varepsilon^{n^{2}}x_n\)}{the new variable, as in 2. and on p.~\Go{en-f-HE28b-718}{718}}
\MisW{177}{or-f-HE28b-727}{12, p.~727}{2 \Hl{bestehenden} Untergruppe angewandt}{2 \Hl{bestehende} Untergruppe angewandt}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{The zeta function of a number field, 1917}
\KSym{HE17a-88}{1, p.~88}{The functional equation}{With this proof the zeta function of every number field was known in the whole plane. The new thought is to divide a theta series by the group of the units and to integrate over what remains. E.~Landau set out the theory again in 1918 (\href{https://doi.org/10.1007/bf01212899}{\emph{Math.~Z.}~2, 52--154}). J.~Tate gave the proof its present form in his thesis of 1950, with Fourier analysis on the group of the id\`eles (printed in J.~W.~S.~Cassels and A.~Fr\"ohlich, \emph{Algebraic Number Theory}, 1967, pp.~305--347); K.~Iwasawa found the same independently.}
\KSym{HE17b-95}{2, p.~95}{\(\zeta_K(s)=\prod L(s,\chi)\)}{Hecke first proves the product formula for class fields up to finitely many Euler factors. The functional equation shows that the remaining quotient is~1. Artin invokes this argument for relations between zeta functions. See \href{https://arxiv.org/pdf/2208.05014v2}{W.~E.~Aitken's paraphrase of Artin's paper of 1924, p.~14, note~7}. E.~Artin asked in 1924 for the corresponding series of non-abelian fields (\href{https://doi.org/10.1007/bf02954618}{\emph{Abh.\ Math.\ Sem.\ Hamburg}~3, 89--108}) and was led by it to his law of reciprocity of 1927 (\href{https://doi.org/10.1007/bf02952531}{\emph{ibid.}~5, 353--363}).}
\KSym{HE17c-299}{3, p.~299}{Primes in a progression}{Hecke proves the theorem for the wider equivalence of ideals (note~2). Over \(\mathbb Q\) the units are \(1\) and \(-1\), so for \(r\) prime to \(f\) the proof gives infinitely many primes in the two classes \(r,-r\bmod f\) taken together. On p.~317 Hecke sketches the extension to the narrower equivalence. \href{https://doi.org/10.1007/BF01212899}{E.~Landau} (\emph{Math.~Z.}~2 (1918), p.~53) carried it out, obtaining infinitely many primes in the prescribed class \(r\bmod f\) alone. Hecke credits Landau in paper~7, p.~13.}
\KSym{HE17d-365}{4, p.~365}{What the formula gives}{Hecke expresses the constant term by an integral. \href{https://mathweb.tifr.res.in/Documents/Publications/Lectures/tifr23.pdf}{C.~L.~Siegel} (\emph{On Advanced Analytic Number Theory}, pp.~49, 82--83) explains the difficulty of evaluating it and doubts that one can expect a formula in analytic functions of several complex variables in higher degree. \href{https://people.mpim-bonn.mpg.de/zagier/files/doi/10.1007/BF01343950/KroneckerLimit.pdf}{D.~Zagier} (p.~154 and note~1) reports B.~Schoeneberg's objection to calling this a solution and says that the details Hecke promised for the general case (pp.~365, 371) never appeared.}
\KSym{HE17d-368}{4, p.~368}{The limit formula}{In (5) the path runs along part of the semicircle joining two conjugate numbers. G.~Herglotz expressed the integral in terms of integrals of elementary functions in 1923. \href{https://people.mpim-bonn.mpg.de/zagier/files/doi/10.1007/BF01343950/KroneckerLimit.pdf}{D.~Zagier} (\emph{Math.\ Ann.}~213 (1975), pp.~154--155 and \S\S\,5--6) found a formula in terms of continued fractions before he knew of Herglotz's work. See \href{https://www.math.ucla.edu/~wdduke/preprints/kronecker.pdf}{W.~Duke, {\"O}.~{\.I}mamo\u{g}lu and {\'A}.~T\'oth, \emph{Kronecker's first limit formula, revisited}, p.~14}.}
\Subhead{Gr\"o{\ss}encharaktere and prime numbers, 1918 and 1920}
\KSym{HE20-16}{7, p.~16}{Gr\"o{\ss}encharaktere today}{They are the characters of the id\`ele class group (A.~Weil, \href{https://doi.org/10.2969/jmsj/00310001}{\emph{J.~Math.\ Soc.\ Japan}~3 (1951), 1--35}). The \(L\)-functions of elliptic curves with complex multiplication are Hecke's functions \(\zeta(s,\lambda)\), as M.~Deuring showed.}
\KSym{HE20-46}{7, p.~46}{Prime numbers in an angle}{The first law of its kind: a quadratic form represents prime numbers in every angle, and as often as the angle is large. For \(x^2+y^2\) it says that the prime numbers of Gauss's field are spread evenly over all directions.}
\KSym{HE20-37}{7, p.~37}{Zeros}{Hecke needs that his functions have no zero on the line \(\sigma=1\). In December 2026 the Riemann hypothesis was announced as proved for the \(L\)-functions of characters of finite order over every number field, by L.~Alp\"oge and a colleague with the AI model Claude and by OpenAI, both with formal proofs, and for the \(L\)-functions of all elliptic curves over the rational numbers (\href{https://math.mit.edu/~drew/openai-bsd/}{A.~Sutherland's check of the last}). The Gr\"o{\ss}encharaktere of curves with complex multiplication are covered by this; for all others we know of no proof.}
\Subhead{The law of reciprocity, 1919}
\KSym{HE19-265}{6, p.~265}{Reciprocity from theta functions}{\href{https://doi.org/10.1112/plms/s2-20.1.289}{L.~J.~Mordell} (\emph{Proc.\ London Math.\ Soc.}~(2) 20 (1922), pp.~289--296) explains Hecke's Gauss sums in English. His (4) on p.~291 is Hecke's (14) on p.~274. He uses Cauchy's theorem to treat imaginary as well as real quadratic fields. His paper was read in December 1920. Hecke gave a proof for arbitrary number fields in the last chapter of his \emph{Vorlesungen \"uber die Theorie der algebraischen Zahlen} (1923). See chapter~VIII of \href{https://doi.org/10.1007/978-1-4757-4092-9}{\emph{Lectures on the Theory of Algebraic Numbers}} (Springer, 1981), translated by G.~U.~Brauer and J.~R.~Goldman with the assistance of R.~Kotzen. There he draws from it that the ideal class of the different is always a square.}
\Subhead{Modular forms, 1925 to 1928}
\KSym{HE25-36}{8, p.~36}{Modular forms from indefinite forms}{Hecke obtains modular forms of weight~1 from real quadratic fields. Only in certain cases does the same series arise from an imaginary quadratic field. In the first example, pp.~42--43, he obtains \(\sqrt[12]{\Delta(\tau)}\) from \(\mathbb Q(\sqrt{3})\) and from \(\mathbb Q(i)\). For \(\tau=12z\) this is \(\eta(12z)^2\). \href{https://doi.org/10.1017/S0017089500006194}{J.-P.~Serre} (1985, \S\,2.1, pp.~208--209) also identifies \(\mathbb Q(\sqrt{-3})\) as a field for this series. \href{https://arxiv.org/pdf/2601.05708v2}{M.~Kumar and G.~Wiese} (2026, Theorem~4.1 and Remark~4.2) show that if a weight-one Hecke theta series attached to a character arises from two quadratic fields, it arises from a third. Of the three fields one is real and two are imaginary. They give a necessary and sufficient test for primitive characters. V.~G.~Kac and D.~H.~Peterson found the same series in the characters of infinite-dimensional Lie algebras (\href{https://doi.org/10.1016/0001-8708(84)90032-x}{\emph{Adv.\ Math.}~53 (1984), 125--264}). Theta series of indefinite forms are also a source of the mock theta functions of Ramanujan, as S.~Zwegers showed in 2002.}
\KSym{HE27b-159}{11, p.~159}{\(\sum e^{2\pi i\tau|m^{2}-2n^{2}|/8}\)}{Hecke computes the extra term in the transformation law of this series. H.~Maass dedicated his paper to Hecke's memory and cited this very example of coupled functional equations (pp.~141--142, note~2). H.~Maass found in 1949 functions that belong to the same zeta functions and are automorphic without any addition, but not analytic (\href{https://doi.org/10.1007/bf01329622}{\emph{Math.\ Ann.}~121, 141--183}): the Maass forms. H.~Cohen met one of them in a power series of Ramanujan's (\href{https://doi.org/10.1007/bf01388779}{\emph{Invent.\ Math.}~91 (1988), 409--422}).}
\KSym{HE26c-244}{10, p.~244}{The class number relations}{Sums of class numbers appear as coefficients of modular forms. Why this is so, became clear with the trace formula for Hecke's operators, which M.~Eichler and A.~Selberg found in the fifties; the operators themselves date from 1937 (\href{https://doi.org/10.1007/bf01594160}{\emph{Math.\ Ann.}~114, 1--28}) and are not yet in this paper.}
\KSym{HE28b-709}{12, p.~709}{Integrals with complex multiplication}{For a prime \(q>3\) with \(q\equiv 3\pmod 4\), Hecke relates these periods to elliptic curves with complex multiplication by \(\mathbb Q(\sqrt{-q})\). \href{https://people.math.harvard.edu/~gross/preprints/hecke.pdf}{B.~H.~Gross} (\S\S\,1 and 11) describes how the corresponding abelian variety splits over the Hilbert class field into \(h\) conjugate, isogenous elliptic curves, where \(h\) is the class number of this quadratic field. See also the \href{https://doi.org/10.1007/s40687-018-0121-9}{published article} (\emph{Res.\ Math.\ Sci.}~5 (2018), no.~1). G.~Shimura placed them in the general theory of the Jacobians of modular curves (\href{https://doi.org/10.1017/s0027763000014471}{\emph{Nagoya Math.~J.}~43 (1971), 199--208}).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-126}{126}, \Go{g-129}{129}, \Go{g-130}{130}}
\GRef{2}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-81}{81}}
\GRef{3}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}, \Go{g-27}{27}, \Go{g-69}{69}, \Go{g-161}{161}, \Go{g-184}{184}}
\GRef{4}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19}, \Go{g-23}{23}, \Go{g-33}{33}, \Go{g-101}{101}}
\GRef{5}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-95}{95}, \Go{g-129}{129}, \Go{g-130}{130}, \Go{g-152}{152}, \Go{g-158}{158}, \Go{g-159}{159}, \Go{g-162}{162}}
\GRef{6}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-148}{148}, \Go{g-173}{173}}
\GRef{7}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.}{\Go{g-114}{114}, \Go{g-128}{128}}
\GRef{8}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: John Wiley and Sons, 1910.\enspace\href{https://archive.org/details/lecturestheorell00hancrich}{\sffamily\footnotesize [Online]}}{\Go{g-114}{114}}
\GRef{9}{G.~H.~Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series} (Cambridge: University Press, 1915).\enspace\href{https://archive.org/details/generaltheoryofd029816mbp}{\sffamily\footnotesize [Online]}}{\Go{g-88}{88}, \Go{g-93}{93}}
\GRef{10}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-29}{29}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-150}{150}, \Go{g-151}{151}, \Go{g-152}{152}, \Go{g-153}{153}, \Go{g-154}{154}, \Go{g-155}{155}, \Go{g-173}{173}, \Go{g-174}{174}, \Go{g-178}{178}, \Go{g-179}{179}, \Go{g-182}{182}}
\GRef{11}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-30}{30}, \Go{g-44}{44}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-60}{60}, \Go{g-67}{67}, \Go{g-72}{72}, \Go{g-74}{74}, \Go{g-76}{76}, \Go{g-79}{79}, \Go{g-80}{80}, \Go{g-82}{82}, \Go{g-101}{101}, \Go{g-149}{149}}
\GRef{12}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}, \Go{g-27}{27}, \Go{g-81}{81}, \Go{g-149}{149}, \Go{g-161}{161}, \Go{g-162}{162}, \Go{g-184}{184}}
\GRef{13}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-22}{22}, \Go{g-30}{30}, \Go{g-33}{33}, \Go{g-44}{44}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}, \Go{g-68}{68}, \Go{g-74}{74}}
\GRef{14}{George Salmon, \emph{A Treatise on the Higher Plane Curves}, third edition (Dublin: Hodges, Foster, and Figgis, 1879).\enspace\href{https://archive.org/details/treatisehigherpl00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-86}{86}}
\GRef{15}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-86}{86}, \Go{g-137}{137}, \Go{g-141}{141}}
\GRef{16}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-13}{13}, \Go{g-25}{25}, \Go{g-28}{28}, \Go{g-67}{67}, \Go{g-76}{76}, \Go{g-79}{79}, \Go{g-82}{82}}
\GRef{17}{E.~C.~Titchmarsh, \emph{The Zeta-Function of Riemann} (Cambridge: University Press, 1930).}{\Go{g-87}{87}, \Go{g-89}{89}, \Go{g-90}{90}, \Go{g-94}{94}}
\GRef{18}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-137}{137}, \Go{g-141}{141}}
\GRef{19}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-87}{87}, \Go{g-90}{90}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-95}{95}, \Go{g-99}{99}, \Go{g-126}{126}, \Go{g-148}{148}, \Go{g-150}{150}, \Go{g-151}{151}, \Go{g-153}{153}, \Go{g-154}{154}, \Go{g-155}{155}, \Go{g-174}{174}, \Go{g-178}{178}, \Go{g-179}{179}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds twelve papers by Erich Hecke from the years 1917 to 1928. In the first seven he continues the zeta function of an arbitrary number field into the whole plane, proves its functional equation, and does the same for the \(L\)-functions. He invents a new kind of character, the \emph{Gr\"o{\ss}encharaktere}, and learns from it how prime ideals are spread in all directions; and he proves the law of quadratic reciprocity with Gauss sums and theta functions. The last five connect number fields with modular forms.\par
\Subhead{The author}
\noindent Erich Hecke was born in Buk near Posen on 20~September 1887. He took his doctorate with David Hilbert in G\"ottingen in 1910, was professor in Basel from 1915 and in G\"ottingen from 1918, and from 1919 to his death in Hamburg, where he helped to build up the new university. During the years of the National Socialists he stood by his persecuted colleagues. He died in Copenhagen on 13~February 1947.\par
\Subhead{Earlier translations}
\noindent We have found no English translation of these twelve papers. Several authors have explained parts of them in English. For paper~4, \href{https://mathweb.tifr.res.in/Documents/Publications/Lectures/tifr23.pdf}{C.~L.~Siegel} (notes by S.~Raghavan, pp.~77--85) and \href{https://people.mpim-bonn.mpg.de/zagier/files/doi/10.1007/BF01343950/KroneckerLimit.pdf}{D.~Zagier} (\S\,3, pp.~160--162) explain the limit formula. \href{https://doi.org/10.1112/plms/s2-20.1.289}{L.~J.~Mordell} takes up the Gauss sums of paper~6 and \href{https://people.math.harvard.edu/~gross/preprints/hecke.pdf}{B.~H.~Gross} the periods of paper~12. We compared these passages with the translation after it was made. Hecke's lectures on algebraic numbers (see the note to paper~6) and his \emph{Lectures on Dirichlet Series, Modular Functions and Quadratic Forms} (ed.~B.~Schoeneberg with W.~Maak, 1983) are separate books. We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles in both languages.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent When Hecke refers to a formula or a section of the same paper, the reference is a link.\par
\Subhead{The original text}
\noindent The text follows the first printings: the \emph{Nachrichten} of the Society of Sciences in G\"ottingen, the \emph{Verhandlungen der Naturforschenden Gesellschaft in Basel}, \emph{Mathematische Zeitschrift}, \emph{Mathematische Annalen} and the \emph{Journal f\"ur die reine und angewandte Mathematik}. This is a selection. It omits, among other papers, six in the Hamburg \emph{Abhandlungen} (vol.~1, pp.~54--76 and 102--126, vol.~3, pp.~213--236, vol.~4, pp.~211--223, vol.~5, pp.~199--224, and vol.~6, pp.~235--257), the paper on class numbers in the G\"ottingen \emph{Nachrichten} (1921), pp.~1--23, and the paper on solutions of Riemann's functional equation in \emph{Math.~Z.}~16, pp.~301--307.\par
\noindent The text is an AI transcription of 205 printed pages. Two AI models read each page independently of each other. On 159 pages the two readings were the same, apart from different ways of writing the same print; the 76 differences on the other 46 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of five others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them, and besides one difference from the print, in the spacing of a word. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 172 in all, and besides them 5 uncertain places.
\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Hecke, who is calm and clear and says in plain words where a thing leads and what is still missing. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 24 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29~December 2026. Claude Opus 5.6 at effort low, in five runs, made the first reading, Claude Sonnet 5.6 at effort low, in five runs, the second. Claude Opus 5.6 at effort medium decided the differences, in three runs. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in six runs, read the English beside the original; besides the words changed on purpose these readers had 25 suggestions, of which 22 were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in ten runs. OpenAI GPT-6.3 Astra in Codex at reasoning effort ultra checked selected passages against earlier accounts and prepared editorial wording and the English titles of papers~3 and~9. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{G\"ottingen digitization center} and the \href{https://archive.org}{Internet Archive}. The text was newly transcribed and typeset from them. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/hecke-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}